\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amssymb,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem,booktabs,longtable,array,tabularx}
\usepackage[dvipsnames]{xcolor}
\usepackage[breakable]{tcolorbox}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}\crefname{#1}{#2}{#2s}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedthm{proposition}{Proposition}
\sharedthm{lemma}{Lemma}
\newtheorem{planarlemma}{Lemma}[section]

\crefname{planarlemma}{Lemma}{Lemmas}
\newtheorem{planarproposition}[planarlemma]{Proposition}
\crefname{planarproposition}{Proposition}{Propositions}
\sharedthm{corollary}{Corollary}
\sharedthm{conjecture}{Conjecture}
\theoremstyle{definition}
\sharedthm{definition}{Definition}
\newaliascnt{hypothesis}{theorem}\newtheorem{hypothesis}[hypothesis]{Hypothesis}\aliascntresetthe{hypothesis}
\sharedthm{assumption}{Assumption}
\theoremstyle{remark}
\sharedthm{remark}{Remark}
\sharedthm{example}{Example}
\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{assumption}{Assumption}{Assumptions}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{corollary}{Corollary}{Corollaries}
\crefalias{paragraph}{subsubsection}

\makeatletter
\newcommand{\appendixsubsectionstatements}{%
  \renewcommand{\thetheorem}{\thesubsection.\arabic{theorem}}%
  \@for\statementalias:=proposition,lemma,corollary,conjecture,definition,hypothesis,assumption,remark,example\do{%
    \@namedef{the\statementalias}{\thetheorem}%
    \@namedef{theH\statementalias}{\theHtheorem}%
  }%
}
\makeatother

\newtcolorbox{status}{breakable,colback=black!2,colframe=black!35,boxrule=0.35pt,arc=1pt,
  left=4pt,right=4pt,top=2pt,bottom=2pt,fontupper=\small,before upper={\textbf{Status.}~}}

\providecommand{\Ls}{\mathsf l}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\newcommand{\dd}{\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cE}{\mathcal E}
\newcommand{\OT}{\operatorname{OT}}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\diver}{div}

\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\Per}{Per}
\DeclareMathOperator{\Scal}{Scal}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator*{\FP}{FP}
\DeclareMathOperator*{\Res}{Res}
\newcommand{\Exp}{\mathrm{Exp}}
\newcommand{\fint}{\mathop{\,\rlap{-}\!\!\int}\nolimits}

\usepackage{mathrsfs}
\newcommand{\cC}{\mathcal C}
\newcommand{\cQ}{\mathcal Q}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Lip}{Lip}
\newtheorem*{proofremark}{Remark}
\hypersetup{bookmarksdepth=3}

\title{Finite-size asymptotics and spectral geometry of random matching}
\author{Michael Goldman}
\address{LAMA, CNRS, Universit\'e Gustave Eiffel, Universit\'e Paris-Est Cr\'eteil,
  5 boulevard Descartes, 77454 Marne-la-Vall\'ee, France}
\email{michael.goldman@cnrs.fr}
\author{Francesco Grotto}
\address{Universit\`a di Pisa, Dipartimento di Matematica,
  Largo Bruno Pontecorvo 5, 56127 Pisa, Italia}
\email{francesco.grotto@unipi.it}
\author{Dario Trevisan}
\address{Universit\`a di Pisa, Dipartimento di Matematica,
  Largo Bruno Pontecorvo 5, 56127 Pisa, Italia}
\email{dario.trevisan@unipi.it}
\date{30 November 2026}
\hypersetup{pdftitle={Finite-size asymptotics and spectral geometry of random matching},
  pdfauthor={Michael Goldman, Francesco Grotto, Dario Trevisan},
  pdfsubject={Semi-discrete and bipartite matching on closed manifolds}}

\makeatletter
\DeclareRobustCommand*\cal{\@fontswitch\relax\mathcal}
\makeatother

\makeatletter
\newbox\aiusestatementbox
\newenvironment{aiusestatement}{%

  \abstract
}{\endabstract}
\newbox\acknowledgementsbox
\newenvironment{acknowledgements}{%

  \abstract
}{\endabstract}
\AddToHook{cmd/@setabstract/after}{%
  \begingroup
  
  \@setabstracta
  
  \@setabstracta
  \endgroup
}
\makeatother

\begin{document}

\begin{abstract}
We study how the geometry of a closed Riemannian manifold enters the
expected cost of random matching beyond the leading order. The leading
term does not depend on the shape of the manifold. The global geometry
enters through the finite part at $s=1$ of the spectral zeta function of
the Laplacian; in higher dimensions local curvature terms are expected to
precede this global term. Semi-discrete and bipartite matching are
treated in one marked model, using Xu's averaging identity.

On closed surfaces we obtain absolute expansions for every power $p>1$
and both models. The geometry enters through a heat finite part, with an
amplitude given by the derivative of the planar Bellman energy. In
dimensions $d\ge3$ we prove the bipartite expansion on the cubic torus for
$d\ge4$, $p>0$, and for $d=3$, $p\ge1$: the finite-size coefficient is
the spectral finite part divided by the effective conductivity of the
stationary optimal allocation. At $p=2$ this identifies the
coefficient predicted by Caracciolo, Lucibello, Parisi and Sicuro.

Comparison with a finite Riemannian cover cancels the local heat
coefficients. For quadratic cost on arbitrary finite covers in $d\ge2$,
the relative coefficient is the second moment of the marks times
$Z_D/r-Z_M$, where $Z_D$ and $Z_M$ are the spectral zeta finite parts of the
cover, with the pulled-back metric of volume $r$, and of the base, of
volume one. For strictly convex powers on
double covers in $d\ge3$, with exponential marks, it is the same
difference divided by the conductivity. This gives absolute quadratic
expansions on flat manifolds with a torus cover, and shows that two
locally isometric lens spaces have different mean costs at order $N^{-1}$.
On every closed three-manifold, a signed comparison with the flat torus at
the microscopic scale gives the absolute quadratic bipartite expansion
with exponential marks. We formulate a conjectural expansion of the mean
cost on curved manifolds and state which of its parts are established.
\end{abstract}

\begin{aiusestatement}
This work was carried out with extensive assistance from large language models (LLMs), both in the development of the mathematical arguments and in the preparation of the manuscript. Building in particular on our previous work with Armegioiu and on the recent advances of Xu, the proofs were developed through sustained and iterative interactions with LLMs. These interactions involved the exploration of proof strategies, the derivation of intermediate results, the identification of gaps and the search for ways to overcome them.

The writing of the manuscript was itself a substantial part of this process. Organizing the material into a coherent mathematical framework, identifying common mechanisms across different regimes, consolidating arguments and checking their consistency required considerable work, in which LLMs played an important role.

The authors directed the research, made the scientific decisions and take responsibility for the mathematical content of the paper.
\end{aiusestatement}

\begin{acknowledgements}
Part of the work with large language models used tools made available at no
cost. We thank OpenAI for its ChatGPT for Academic Researchers program,
Anthropic for its Claude Team plan for scientists, Google for making Google
Antigravity available, and the SAIR Foundation for providing Open Math OS
through its Open Math Model initiative.
\end{acknowledgements}

\subjclass[2020]{Primary 49Q22; Secondary 60D05, 58J50, 90C27, 35P20}
\keywords{random matching, optimal transport,  heat kernel, effective conductivity, homogenization}

\maketitle
\clearpage

\setcounter{tocdepth}{2}
\begingroup
\footnotesize
\makeatletter
\renewcommand{\l@section}{%
  \@tocline{1}{3pt}{1pc}{}{\ifnum\value{tocdepth}>1 \bfseries\fi}}
\renewcommand{\l@subsection}{\@tocline{2}{0pt}{2pc}{5pc}{}}
\makeatother
\tableofcontents
\endgroup
\clearpage

% Begin sections/intro
\section{Introduction}\label{sec:intro}

Let $(M,g)$ be a smooth closed connected Riemannian manifold of dimension
$d$ and volume one, and let $X_1,\dots,X_N$ and $Y_1,\dots,Y_N$ be
independent uniform samples of $M$. The random matching problem asks for
the behavior of
\[
 \E\min_{\sigma}\frac1N\sum_{i=1}^Nd_g(X_i,Y_{\sigma(i)})^p
\]
as $N\to\infty$, and of its semi-discrete analogue, in which the uniform
measure itself is transported onto the empirical measure of one sample.
The order of magnitude and the leading constant are well understood in
many settings. They depend on the dimension, on the exponent and on the
volume, but not on the shape of $M$. This paper studies how the geometry of
$M$ enters the expected cost beyond the leading order.

The geometry can enter in two ways. Local geometry, such as curvature, may
contribute through terms whose amplitudes are set at the microscopic
scale; in high dimensions such terms are expected to appear before any
global effect. The global geometry enters through a single spectral
quantity, the finite part at $s=1$ of the spectral zeta function of the
Laplace--Beltrami operator. We prove that this spectral term appears for
quadratic cost and for other strictly convex powers, with the same
invariant and an amplitude fixed by the microscopic structure of the
optimal allocation. In dimension two the amplitude comes from a nonlinear
Bellman problem; in dimensions three and higher it is the inverse of an
effective conductivity of the stationary optimal allocation. Some of the
results are absolute expansions. Others compare two manifolds without
resolving either one, and reach situations, such as curved manifolds in
every dimension, where absolute expansions remain open. The results fit
into a conjectural expansion of the mean cost on a curved manifold, which
we formulate and which organizes the discussion.

\subsection{Random matching and the leading order}\label{sec:intro-leading}

In dimension two the problem is critical. Ajtai, Koml\'os and
Tusn\'ady~\cite{AKT} showed that for the distance cost the bipartite
matching cost of $N$ uniform points of the unit square is of order
$(N\log N)^{1/2}$, a logarithm larger than the cost of moving each point by
the typical interparticle distance. Caracciolo, Lucibello, Parisi and
Sicuro~\cite{CLPS} proposed an approach based on a linearization of the
Monge--Amp\`ere equation and predicted, for quadratic cost, the expected
cost per point $\log N/(2\pi N)$ to leading order. This was proved by
Ambrosio, Stra and Trevisan~\cite{AST}, with refined estimates on compact
surfaces by Ambrosio and Glaudo~\cite{AmbrosioGlaudo}.

For other powers the corresponding PDE is nonlinear. Ambrosio, Vitillaro
and Trevisan~\cite{AVT} related bipartite matching with strictly convex
power costs on the flat two-dimensional torus to the energy of solutions of
the associated nonlinear equation, with sharp estimates connecting the two.
The leading constant is not given by a single linearization: in physical
coordinates at unit density, the displacements are of order
$(\log N)^{1/2}$ and are accumulated over all scales between the
interparticle distance and the size of the domain. Armegioiu, Goldman,
Grotto and Trevisan~\cite[Theorem~1.1]{AGGT} described this accumulation by a
Gaussian stochastic control problem with a nonlinear Bellman profile, and
obtained the leading asymptotics of bipartite matching on the flat torus for
every finite $p\ge1$. In our normalization the leading term of the scaled
bipartite cost $\beta_{N,p,\Exp}=N^{p/2}H_{N,p,\Exp}$ is
$q^{p/2}K_pb_N^p$ with $q=2$ and $b_N^2=(\log N)/(4\pi)$, where $K_p$ is the
planar Bellman constant. The corresponding semi-discrete leading term
$K_pb_N^p$ appears in Theorem~\ref{thm:intro-A}(i), whose proof uses the
Bellman profile of~\cite{AGGT}.

In dimensions $d\ge3$ the typical displacement is of the order of the
interparticle distance $N^{-1/d}$, and the expected cost is of order
$N^{-p/d}$. Dobri\'c and Yukich~\cite{DobricYukich} obtained the limit of
the rescaled cost for the distance cost on the cube, Barthe and
Bordenave~\cite{BartheBordenave} proved convergence for a class of
bipartite functionals extending these results, and Goldman and
Trevisan~\cite[Theorem~1.1]{GT} proved convergence of the scaled mean
bipartite cost for every $p\ge1$. The limit is a microscopic constant. It is
natural to identify it with the cost intensity of the stationary optimal
allocation of Lebesgue measure to a Poisson process in $\R^d$, studied by
Huesmann and Sturm~\cite{HS} and Huesmann~\cite{Hues}, but we keep the two
apart. Our expansions are stated with the bulk constant defined as a limit
of fixed-count costs on the cubic torus. For exponential marks we identify
it with the stationary cost intensity in the ranges of
Theorem~\ref{thm:intro-B}; for unit marks this identification is not
established here. In either case the bulk constant carries no information
about $M$ beyond its dimension and volume.

\subsection{The finite-size problem}\label{sec:intro-finite-size}

Since the leading order does not see the geometry, the geometry must
appear in the correction. For $d\ge3$ Caracciolo, Lucibello, Parisi and
Sicuro~\cite{CLPS} predicted that on the flat torus the scaled cost has a
correction of relative order $N^{-\gamma_d}$, with $\gamma_d=(d-2)/d$, and
argued that the same scaling holds for every exponent. The exponent
$\gamma_d$ indicates that the correction is not microscopic.

\paragraph{Quadratic cost.}
Let $0=\lambda_0<\lambda_1\le\lambda_2\le\cdots$ be the eigenvalues of
$-\Delta_g$ with orthonormal eigenfunctions $\varphi_k$, and let $\nu$ be a
random probability measure built from $N$ uniform sites carrying
independent masses $m_i$ of mean one and second moment $q=\E m^2$,
normalized by their sum. Linearizing the Monge--Amp\`ere equation replaces
the quadratic transport cost by the negative Sobolev norm
$\|\nu-\dd V_g\|_{\dot H^{-1}}^2=\sum_{k\ge1}\lambda_k^{-1}
|\int\varphi_k\,\dd\nu|^2$, and each mode has variance close to $q/N$.
Formally, therefore,
\begin{equation}\label{eq:intro-formal}
 \E\,W_2^2(\dd V_g,\nu)\approx\frac qN\sum_{\lambda_k>0}\frac1{\lambda_k}
 =\frac qN\,\zeta_M(1),\qquad
 \zeta_M(s)=\sum_{\lambda_k>0}\lambda_k^{-s}.
\end{equation}
The series diverges for $d\ge2$, but in two different ways. In dimension
two, by Weyl's law, each dyadic range of eigenvalues contributes the same
amount, and the sum up to $\lambda\approx N$ is $(\log N)/(4\pi)$ plus a
constant: every scale between the interparticle distance and the size of
$M$ contributes equally, and this logarithmic accumulation gives the
leading order. In dimensions $d\ge3$ the sum is dominated by frequencies
of the order of the inverse interparticle distance, where the
linearization is invalid. These frequencies produce the bulk term of order
$N^{-2/d}$, which must be computed from the microscopic problem, and the
large scales are a small perturbation of it. In both cases the term of
order $N^{-1}$ carrying the global geometry should be a regularized value
of $\zeta_M$ at one. A natural candidate is the finite part
\[
 Z_M=\FP_{s=1}\zeta_M(s),
\]
the constant term of the Laurent expansion at $s=1$. For $d$ odd,
$\zeta_M$ is regular at one and $Z_M=\zeta_M(1)$. For $d$ even, $\zeta_M$
may have a pole at one, with residue proportional to a heat coefficient:
the area for $d=2$, the total scalar curvature for $d=4$. This coefficient
can vanish, and then $Z_M=\zeta_M(1)$. For quadratic cost the
heuristic thus predicts the global contribution $qZ_M/N$.

\paragraph{Nonquadratic costs.}
For other powers the same spectral sum should appear, because it
describes the large-scale fluctuations of the random measure, which do not
depend on the cost. What changes is the response of the optimal transport
to these fluctuations, and this response differs in the two regimes just
described.

In dimension two the displacement field is built up over $\log N$ scales.
For quadratic cost its accumulated variance, in units where the leading
cost is $qb_N^2$, is $s_N=q(b_N^2+h_M)+c$, where $c$ does not depend on $M$
and
\[
 h_M=\lim_{u\downarrow0}\Bigl[\sum_{\lambda_k>0}\frac{e^{-u\lambda_k}}{\lambda_k}-\frac1{4\pi}\log\frac1u\Bigr]
\]
is the heat finite part of the Green function (\cref{sub:pla-setting}).
The geometry enters only through the largest scales, so it changes the
variance by an amount of order one, while the variance itself is of order
$\log N$. For the power $p$, the Bellman problem assigns to an accumulated
Gaussian variance $s$ the energy $K_ps^{p/2}$. An order-one perturbation
$\delta s=qh_M$ of the variance therefore changes the cost by
\[
 \frac{\dd}{\dd s}\bigl(K_ps^{p/2}\bigr)\Big|_{s=qb_N^2}\,qh_M
 =\frac{pK_p}2\,(qb_N^2)^{(p-2)/2}\,qh_M
 =q^{p/2}a_p\,h_M\,b_N^{p-2},\qquad a_p=\frac{pK_p}2 .
\]
The spectral invariant is unchanged; its amplitude is the derivative of the
Bellman energy at the accumulated variance. Corrections that originate at
microscopic scales do not see the global geometry and contribute constants
independent of $M$.

In dimensions $d\ge3$ the cost is carried by microscopic scales, and the
large-scale fluctuations perturb an allocation that has already been
optimized locally. Let $\delta\rho$ be a slowly varying change of the
target masses with zero total. The optimal cost is a convex function of the
masses, differentiable near the optimum, so its change consists of a linear
term and a quadratic form in $\delta\rho$. Heuristically, the linear term
does not contribute to the finite-size correction, because the dual
weights of a locally optimized allocation do not correlate with the slowly
varying $\delta\rho$. This quadratic form is given by the Hessian
of the cost with respect to the masses. It is quadratic in $\delta\rho$
for every exponent $p$; the nonlinearity of the cost only determines its
coefficients. The Hessian is the inverse of a Laplacian on the network of
optimal cells. Seen from large scales, this network behaves like a
homogeneous medium of effective conductivity $k_{d,p,m}$, and its inverse
Laplacian acts on slowly varying charges as
$k_{d,p,m}^{-1}(-\Delta_g)^{-1}$. The second-order term is then the
effective Green energy
\[
 \frac1{2k_{d,p,m}}\,\bigl\|\delta\rho\bigr\|_{\dot H^{-1}}^2 .
\]
Inserting the variance $q/N$ of each mode as in~\eqref{eq:intro-formal},
and taking into account the scaling of the cost with the interparticle
distance, gives a global term $q\,Z_M/(2k_{d,p,m})$ at order
$N^{-(p+d-2)/d}$ in $H_{N,p,m}$. For quadratic cost, with the conductance
normalization used below, $k_{d,2,\Exp}=1/2$, and this reduces
to~\eqref{eq:intro-formal}.

The two mechanisms differ in the object that responds. In dimension two
the scales that carry the cost and those that carry the geometry are not
separated, and the response is that of the accumulated large-scale
problem, described by the Bellman energy. In dimensions $d\ge3$ the cost
is carried by microscopic scales, and the response is that of a fixed
microscopic allocation, described by its conductivity. The arguments above
are heuristic. They are made rigorous in the settings of
Theorems~\ref{thm:intro-A}--\ref{thm:intro-D}, by different methods in the
two regimes. In particular, we do not identify the Bellman response of the
planar problem with a limit of cell-network responses; for $p\ne2$ the
relation between the two is open.

In both regimes the spectrum enters because it describes the large-scale
fluctuations of the masses; the Bellman energy or the effective
conductivity determines how the optimal transport responds to them.

The transient heuristic is close to the proposal of Caracciolo, Lucibello,
Parisi and Sicuro. Their Equation~(24) predicts the quadratic finite-size
coefficient on the torus, and their Equation~(26) proposes that for a
general power the correction is given by an effective quadratic response
with an unknown amplitude depending on $p$ and $d$. In the heuristic above
this amplitude is the ratio of the finite-size coefficients for the power
$p$ and for quadratic cost, namely $1/(2k_{d,p,m})$; in their notation,
$A_d^{(p)}=1/(2k_{d,p,\Exp})$ for exponential marks
(\cref{proof:powers}). Theorem~\ref{thm:intro-B} identifies this amplitude
on the cubic torus. It does not establish their effective functional for
arbitrary density perturbations.

Two further questions concern curved manifolds. Can the global spectral
term be separated from local curvature effects, whose microscopic
amplitudes are not determined by the heat coefficients? And can this be
done without computing the bulk constant? Comparisons under finite
Riemannian covers answer both questions for the global term.

\paragraph{The marked model.}
We treat semi-discrete and bipartite matching in one model. Let
$X_1,\dots,X_N$ be independent uniform points of $M$ and let
$m_1,\dots,m_N$ be independent positive marks of mean one, independent of
the sites. For the cost $d_g^p$ put
\[
  \nu_{N,m}=\frac{\sum_i m_i\delta_{X_i}}{\sum_i m_i},\qquad
  H_{N,p,m}(M)=\E\,\OT_{d_g^p}(\dd V_g,\nu_{N,m}),\qquad
  \beta_{N,p,m}=N^{p/d}H_{N,p,m}.
\]
Unit marks give the semi-discrete cost. The second primary law is the
exponential law of mean one. In that case the normalized masses
$m_i/\sum_jm_j$ are uniformly distributed on the simplex and independent of
their total, and Xu's averaging identity~\cite[Theorem~2]{Xu2026} states that
the expected transport cost onto Dirichlet-weighted targets equals the
expected bipartite matching cost per pair, conditionally on the targets.
Thus $H_{N,p,\Exp}$ is the mean bipartite cost per pair
(\cref{thm:resp-xu,prop:resp-normalization}). We write $q=\E m^2$, which is
$1$ for unit marks and $2$ for exponential marks; this is the factor $q$
in~\eqref{eq:intro-formal}.

Xu's identity converts a two-sample problem, in which the target of each
source point is another random point, into a one-sample problem with random
masses. The masses are continuous variables, and the transport cost is a
convex function of them with an explicit second derivative. Our
comparisons in dimensions $d\ge3$, and the quadratic cover comparison in
every dimension, are obtained by varying masses, which is not possible in
the bipartite problem directly. The identity holds only in expectation, and
only for the exponential law; it is used in this form throughout.

\subsection{Main results}\label{sec:intro-results}

\subsubsection*{Dimension two: absolute expansions for strictly convex powers}

Put $b_N^2=(\log N)/(4\pi)$ and $a_p=pK_p/2$. The geometry enters through
the heat finite part $h_M$, which differs from the spectral finite part by
a universal constant: for a surface of area one,
$Z_M-h_M=\gamma_{\rm E}/(4\pi)$, where $\gamma_{\rm E}$ is Euler's constant
(\cref{cor:cov-planar}).

\begin{maintheorem}[Closed surfaces]\label{thm:intro-A}
Let $M$ be a surface as above, $1<p<\infty$, $b_N^2=(\log N)/(4\pi)$ and
$a_p=pK_p/2$, where $K_p$ is the planar Bellman constant.
Let $h_M$ be the heat finite part of \cref{sub:pla-setting}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For unit marks, the expansion is
\[
 \beta_{N,p,1}(M)=K_pb_N^p+
 [B_p+a_p(h_M-h_{\T^2})]b_N^{p-2}+o(b_N^{p-2}).
\]
Here $B_p$ is the constant on the unit square torus.
\item For either primary mark law,
\[
 \beta_{N,p,m}(M)=q^{p/2}K_pb_N^p+
 (C_{p,m}+q^{p/2}a_ph_M)b_N^{p-2}+o(b_N^{p-2}).
\]
\end{enumerate}
\end{maintheorem}

At $p=2$ one has $K_2=a_2=1$, and the quadratic expansion
$\beta_{N,2,m}(M)=qb_N^2+\beta^{\rm Xu}_m+qh_M+o(1)$ is due to
Xu~\cite[Corollary~2]{Xu2026}. Theorem~\ref{thm:intro-A} extends it to
every $1<p<\infty$, and the coefficient of $h_M$ is the one given by the
Bellman heuristic. The calibration formula of \cref{thm:pla-main} makes the
structure precise:
\[
 \beta_{N,p,m}(M)=K_p\,\beta_{N,2,m}(M)^{p/2}
 +q^{p/2}\Bigl(\frac{\Gamma_p}{2\pi}+a_pc_p^{\rm shape}\Bigr)b_N^{p-2}
 +o(b_N^{p-2}),
\]
where the shell correction $\Gamma_p$ and the shape constant
$c^{\rm shape}_p$ (defined in \cref{sub:pla-setting}) do not depend on $M$.
Up to a universal correction at the order considered, the nonlinear cost is
the Bellman energy evaluated at the quadratic cost on the same surface.
Expanding $K_p\beta_{N,2,m}^{p/2}$ gives the amplitude $q^{p/2}a_p$ of
$h_M$. The constants $B_p$ and $C_{p,m}$ are explicit in terms of $K_p$,
$\Gamma_p$, $c_p^{\rm shape}$ and Xu's quadratic constants
(\cref{thm:pla-unit-torus,thm:pla-main}).

Two consequences separate what is geometric from what is not. Comparing
two surfaces of area one cancels the microscopic constant,
\[
 b_N^{2-p}\bigl(\beta_{N,p,m}(M)-\beta_{N,p,m}(M')\bigr)\longrightarrow
 q^{p/2}a_p\,(h_M-h_{M'}),
\]
while comparing the bipartite cost with $2^{p/2}$ times the semi-discrete
cost on the same surface cancels $h_M$: the limit of
$b_N^{2-p}(\beta_{N,p,\Exp}(M)-2^{p/2}\beta_{N,p,1}(M))$ is a constant
independent of $M$ (\cref{cor:pla-relative,cor:pla-bipartite}). The same
expansions hold for balanced Poisson sampling (\cref{prop:pla-poisson}).
The distance cost $p=1$ is not covered, and its next-order coefficient
remains open.

\subsubsection*{Dimensions three and higher: effective conductivity}

For $d\ge3$ the optimal allocation of Lebesgue measure to a marked Poisson
process of unit intensity has a stationary limit, whose typical
displacements are of the order of the interparticle distance. We establish
this for exponential marks, for $p>1$ and in the distance and concave
ranges of Theorem~\ref{thm:intro-B}; for unit marks it is an input that is
not established here (\cref{sec:tra-stationary}). Its cells
form a random network: two adjacent cells $C_i,C_j$ are joined by the
conductance
\[
 a_{ij}=\int_{C_i\cap C_j}\frac{\dd\mathcal H^{d-1}(x)}{|\nabla c_p(x-y_i)-\nabla c_p(x-y_j)|},
 \qquad c_p(\xi)=|\xi|^p,
\]
which is the rate at which volume passes between $C_i$ and $C_j$ when the
dual weights of the two sites move apart. The effective conductivity
$k_{d,p,m}$ is defined by the variational problem \eqref{eq:tra-kappa},
with each unoriented interface counted once. For quadratic cost
$\nabla c_2(\xi)=2\xi$, so the conductance of a face is its area divided by
twice the distance between the two sites, and the face is orthogonal to the
segment joining them. Applying the divergence theorem in each cell to the
field $(v\cdot(x-y_i))v$, for a unit vector $v$, one finds that the affine
trial field and the face fluxes of $v$ give upper and lower bounds for the
conductivity that are both equal to $1/2$. Hence $k_{d,2,\Exp}=1/2$; the
value $1/2$ reflects the full-gradient normalization of the conductances
(\cref{sec:tra-stationary}).

\begin{maintheorem}[Transient dimensions: cubic flat tori]\label{thm:intro-B}
Let $T=\R^d/\Z^d$, $\gamma_d=(d-2)/d$ and $Z_T=\FP_{s=1}\zeta_T(s)$,
where $\zeta_T$ uses the positive eigenvalues of $-\Delta_T$. Let the marks be
independent exponential of mean one, and let either $d\ge4$ and $p>0$, or $d=3$ and $p\ge1$.
Then
\[
 \beta_{N,p,\Exp}(T)=e_{d,p,\Exp}+\frac{q}{2k_{d,p,\Exp}}\,Z_T\,N^{-\gamma_d}
                         +o(N^{-\gamma_d}).
\]
Here $e_{d,p,\Exp}$ is the bulk cost and $k_{d,p,\Exp}$ is the effective
conductivity of \cref{eq:tra-kappa}, counting each unoriented interface once.
Here $q=2$, and in this convention $k_{d,2,\Exp}=1/2$.
\end{maintheorem}

The bulk cost $e_{d,p,\Exp}$ is the stationary cost intensity
(\cref{thm:tra-exp}). On the cubic torus $Z_T=Z_d(1)/(4\pi^2)$, where $Z_d$
is the meromorphic continuation of $\sum_{k\in\Z^d\setminus\{0\}}|k|^{-2s}$.
At $p=2$ the coefficient is $2Z_T=Z_d(1)/(2\pi^2)$, the value predicted by
Caracciolo, Lucibello, Parisi and Sicuro~\cite[Equation~(24)]{CLPS}. To our
knowledge this predicted quadratic coefficient had not previously been
identified rigorously. For general $p$ the theorem confirms the effective
quadratic response of~\cite[Equation~(26)]{CLPS}: the global invariant
$Z_T$ is the same for all $p$, and the ratio of the finite-size
coefficients for the powers $p$ and $2$ is $1/(2k_{d,p,\Exp})$.

The range includes the distance cost and, for $d\ge4$, the concave costs
$0<p<1$, which require separate arguments
(\cref{thm:tra-exp,proof:power-endpoints}). In $d=3$ the coefficient is
negative, since $Z_T<0$; for the distance cost the explicit bound
$k_{3,1,\Exp}\ge0.687\ldots$ of \cref{rem:tra-values} confines it to an
interval that contains the numerical value reported in~\cite{CLPS}. We also
compute the derivative of the coefficient in $p$ at $p=2$
(\cref{thm:tra-exp}). For unit marks the torus expansion is proved here
only at $p=2$ (\cref{cor:intro-flat} below).

\subsubsection*{Relative comparisons on covers}

On a curved manifold an absolute expansion faces two difficulties. The
bulk constant is known only as a microscopic limit, and in higher
dimensions the heuristic predicts local curvature terms whose microscopic
coefficients are not known. A finite Riemannian cover $D\to M$ avoids both.
The difference of the costs on $D$ and on $M$ reduces exactly to responses
between pairs of inserted sites. Pairs of independent sites contribute
nothing in the limit. The remaining pairs lie in one fiber of the cover, at
macroscopic distance from each other on $D$, and their response is
governed by the Green function of $D$. The heat kernels of $D$ and $M$ have
the same local coefficients per unit volume, and these cancel exactly in
the resulting spectral expression. The theorem below does not use any
absolute expansion. If an absolute expansion with local curvature terms of
the conjectured form exists, the theorem implies that those terms cancel
between $D$ and $M$ up to the order considered; this cancellation is not
proved independently.

\begin{maintheorem}[Relative spectral geometry]\label{thm:intro-C}
Let $D\to M$ be a connected $r$-sheeted Riemannian cover of a closed
connected smooth manifold $M$ of volume one. Give $D$ the pulled-back metric $g_D$,
of volume $r$, and put $Z_X=\FP_{s=1}\zeta_X(s)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \textup{(Quadratic cost, arbitrary finite covers.)} Let $d\ge2$. Let $H_{rN,2,m}(D,g_D)$ be the expected
quadratic cost for $rN$ sites on $(D,g_D)$ with source $\dd V_{g_D}/r$
and normalized target masses. For either primary mark law,
\[
 N\bigl(H_{rN,2,m}(D,g_D)-H_{N,2,m}(M)\bigr)
 =q\bigl(Z_D/r-Z_M\bigr)+o(1)\qquad(N\to\infty).
\]
\item \textup{(Strictly convex powers, double covers.)} Let $d\ge3$, $p>1$ and $r=2$. Let $D_1=(D,2^{-2/d}g_D)$, let the
marks be exponential of mean one, and put $\kappa_{d,p}=k_{d,p,\Exp}$. Then
\[
 \beta_{2N,p,\Exp}(D_1)-\beta_{N,p,\Exp}(M)
 =\frac{Z_D/2-Z_M}{\kappa_{d,p}}\,N^{-(d-2)/d}
     +o\bigl(N^{-(d-2)/d}\bigr).
\]
\end{enumerate}
\end{maintheorem}

In both parts $Z_D$ is computed in the pulled-back metric. The cover need
not be regular, and no curvature assumption is made. By heat lifting,
$rZ_M-Z_D$ is the integral over $D$ of the Green function of $D$ evaluated
between a point and the other points of its fiber (\cref{lem:cov-fiber}).
The residues satisfy $a_D=ra_M$, so $\zeta_D/r-\zeta_M$ is regular at one
even when the individual functions have poles. In terms of the volume-one
metric $D_1=(D,r^{-2/d}g_D)$,
\[
 \frac{Z_D}r-Z_M=r^{2/d-1}Z_{D_1}-Z_M+\frac2d\,a_M\log r,
 \qquad a_M=\Res_{s=1}\zeta_M(s)
\]
(\cref{lem:cov-homothety}). At $p=2$ part~(ii) agrees with part~(i), since
$1/\kappa_{d,2}=2=q$.

Part~(i) gives absolute expansions on flat manifolds. The cover of a flat
torus by $b^d$ copies of itself, rescaled to volume one, is isometric to
the torus, so part~(i) becomes a recurrence between the costs with $N$ and
$b^dN$ sites. Summing it along a dyadic sequence gives an expansion once
the scaled costs are known to converge along such sequences to a limit
independent of the starting count. This is proved in \cref{cor:cov-flat}
by a monotonicity argument, and the limit is the fixed-count bulk constant.

\begin{corollary}[Absolute quadratic expansion on flat manifolds]\label{cor:intro-flat}
Let $d\ge3$ and let $M$ be a unit-volume flat torus or a unit-volume flat
manifold admitting a Riemannian torus cover. For either primary mark
law, as $N\to\infty$ through the integers,
\[
 H_{N,2,m}(M)=e_{d,2,m}N^{-2/d}+\frac{qZ_M}{N}+o(N^{-1}),
\]
where $e_{d,2,m}$ is the fixed-count bulk limit on the cubic torus.
\end{corollary}

For exponential marks $e_{d,2,\Exp}$ coincides with the stationary cost
intensity of Theorem~\ref{thm:intro-B}. For unit marks the identification
of $e_{d,2,1}$ with a stationary cost intensity requires an input that is
not established here. For $p>1$, Theorem~\ref{thm:intro-B} is proved by the
same period-doubling summation from the double-cover comparison of
part~(ii).

Subtracting two instances of part~(i) compares manifolds that are not
covers of each other. If $M$ and $M'$ have volume one and a common finite
Riemannian cover, then
\begin{equation}\label{eq:intro-common}
 \lim_{N\to\infty}N\bigl(H_{N,2,m}(M)-H_{N,2,m}(M')\bigr)
       =q\bigl(Z_M-Z_{M'}\bigr)
\end{equation}
(\cref{cor:cov-common}). In particular the two costs differ by $O(N^{-1})$,
whatever their terms of larger order are.

\paragraph{An example.}
Round lens spaces show that the matching cost can distinguish spaces that
no local quantity distinguishes. Let $S^5_a\subset\mathbb C^3$ be the round
sphere of volume five, and let $M$ and $M'$ be its quotients by the cyclic
groups of order five generated by
$(z_1,z_2,z_3)\mapsto(\omega z_1,\omega z_2,\omega z_3)$ and
$(z_1,z_2,z_3)\mapsto(\omega z_1,\omega z_2,\omega^2z_3)$, with
$\omega=e^{2\pi i/5}$. Both actions are free and isometric, so $M$ and $M'$
have volume one and are locally isometric to the same round sphere; every
local invariant, in particular every heat coefficient, coincides. In
dimension five $\zeta$ is regular at one, and \eqref{eq:intro-common} with
$q=2$ gives
\[
 \lim_{N\to\infty}N\bigl(H_{N,2,\Exp}(M)-H_{N,2,\Exp}(M')\bigr)
 =2\bigl(\zeta_M(1)-\zeta_{M'}(1)\bigr)>0.
\]
The strict inequality follows from the monotonicity of the spherical Green
function in the cosine of the separation and a convexity argument over the
deck transformations (\cref{ex:cov-lens}). Thus for large $N$ the mean
quadratic bipartite cost on $M$ exceeds that on $M'$, by an amount of order
$N^{-1}$. The two costs differ by $O(N^{-1})$, although the bulk term and,
conjecturally, a curvature term of order $N^{-4/5}$ are of larger order.
Neither absolute expansion is known. Conversely, if two such quotients of
one round sphere are isospectral, as in Ikeda's examples~\cite{Ikeda}, the
right-hand side of \eqref{eq:intro-common} vanishes, and the mean costs
agree to order $o(N^{-1})$.

\subsubsection*{A curved absolute expansion in dimension three}

In dimension three the heat coefficients beyond the volume lead,
heuristically, to terms smaller than $N^{-1}$, so the expected absolute
expansion contains only the bulk term and the spectral term. A cover cannot
be used to prove it: the manifold must be compared with a flat reference of
the same volume, which is locally different. In the resulting recurrence
the two inserted masses sit at the same point and probe the Green function
of the cell network on its diagonal, whose singular part depends on the
local geometry of the optimized cells.

\begin{maintheorem}[Curved absolute expansion]\label{thm:intro-D}\label{thm:intro-three}
Let $M$ be a smooth closed connected Riemannian three-manifold of
volume one, and let the marks be exponential of mean one. Then, as $N\to\infty$ through the integers,
\[
 H_{N,2,\Exp}(M)=e_{3,2,\Exp}N^{-2/3}+\frac{2Z_M}{N}+o(N^{-1}),
\]
where $e_{3,2,\Exp}$ is the fixed-count bulk limit on the cubic torus.
\end{maintheorem}

Here $Z_M=\zeta_M(1)$, and no curvature or symmetry assumption is made. The
proof compares the actual optimal diagrams on $M$ and on the cubic torus
(\cref{sec:out-curvature,proof:curved-three-exp}). The case of unit marks
and the nonquadratic powers remain open; in both, the missing ingredient is
the signed comparison of the diagonal responses described in
\cref{sec:intro-ideas}.

\subsection{A conjectural expansion}\label{sec:intro-picture}

Write the heat trace of a unit-volume closed manifold as
$\Tr(e^{t\Delta})\sim(4\pi t)^{-d/2}\sum_{j\ge0}A_jt^j$, where $A_0=1$ and
$A_1$ is one sixth of the total scalar curvature. In the formal
computation~\eqref{eq:intro-formal}, cut off the heat time at the square of
the microscopic length $\varepsilon=N^{-1/d}$. The coefficient $A_j$ then
contributes a term of order $\varepsilon^{2j+2-d}$ as long as $2j<d-2$;
multiplied by the prefactor $N^{-1}$, this gives the order $N^{-(2+2j)/d}$.
At the threshold $2j=d-2$, which occurs only in even dimensions, a
logarithm appears, with coefficient given by the residue of $\zeta_M$ at
one. The heuristic predicts orders of magnitude only: the amplitudes of the
local terms are microscopic, like the bulk constant, and cannot be obtained
by imposing a continuum cutoff. With this caveat it leads to the following
expansion, stated as \cref{conj:intro-hierarchy} in \cref{sec:outlook}: for
quadratic bipartite matching on a smooth closed connected manifold of
volume one and dimension $d>2$,
\begin{equation}\label{eq:intro-conjecture}
\begin{aligned}
H_{N,2,\Exp}(M)={}&e_dN^{-2/d}+\sum_{0<2j<d-2}N^{-(2+2j)/d}\,\mathcal I_{2j}(M)\\
&+\mathbf 1_{d\text{ even}}\frac4d\,\Res_{s=1}\zeta_M(s)\,\frac{\log N}{N}
+\frac{2\,\FP_{s=1}\zeta_M(s)+\mathcal I^{\rm crit}_{d-2}(M)}{N}+o(N^{-1}).
\end{aligned}
\end{equation}
Here $e_d=e_{d,2,\Exp}$, the $\mathcal I_{2j}$ are conjectural local
invariants with microscopic coefficients, and the critical finite local
term $\mathcal I^{\rm crit}_{d-2}$ is allowed in even dimension and set to
zero in odd dimension. A change of renormalization convention can shift a
local finite term, but not the global term $2Z_M/N$. For general powers and
marks, \cref{conj:intro-general} predicts that in a nondegenerate
homogenization regime the global spectral term in $H_{N,p,m}$ appears at
order $N^{-(p+d-2)/d}$ with amplitude $q/(2k_{d,p,m})$, the local terms at
orders $N^{-(p+2j)/d}$, and, in even dimensions, a critical logarithmic
term with amplitude $q/(dk_{d,p,m})$ times $\Res_{s=1}\zeta_M(s)$. The
predicted scales in low dimensions are listed in \cref{tab:intro-scales}.
In dimension four the first curvature effect is the logarithmic term, whose
coefficient is proportional to the total scalar curvature. In dimension
five a term of order $N^{-4/5}$ is expected to depend on the manifold only
through its total scalar curvature.

The proved results fit into this picture as follows. In dimension two, by
Xu's expansion and \cref{cor:cov-planar}, the quadratic bipartite cost on a
surface of area one is
\[
 H_{N,2,\Exp}(M)=\frac42\,\Res_{s=1}\zeta_M(s)\,\frac{\log N}{N}+\frac{2Z_M+c}{N}+o(N^{-1}),
\]
with $\Res_{s=1}\zeta_M(s)=1/(4\pi)$ and a universal constant $c$; this is
the form of~\eqref{eq:intro-conjecture} with $d=2$, and
Theorem~\ref{thm:intro-A} gives the absolute expansion on surfaces for every
$1<p<\infty$. In dimension three~\eqref{eq:intro-conjecture} has no local
terms, and Theorem~\ref{thm:intro-D} is the conjecture for exponential
marks. On flat manifolds with a torus cover \cref{cor:intro-flat} proves it
in every dimension $d\ge3$, together with its analogue with $q=1$ for unit
marks. On arbitrary closed manifolds Theorem~\ref{thm:intro-C} proves the
relative form of the global term. Apart from surfaces and
Theorem~\ref{thm:intro-D}, absolute expansions on curved manifolds remain
open, as do the local terms $\mathcal I_{2j}$ and the logarithmic terms in
even dimensions $d\ge4$. The obstruction is the one met in
Theorem~\ref{thm:intro-D}: a signed comparison, at the microscopic scale,
between a curved and a flat optimal allocation. In dimensions four and five
it must resolve the logarithmic term and the term of order $N^{-4/5}$,
respectively. The same eigenvalues govern the fluctuations of the
quadratic cost on the flat torus~\cite{FengMordant2026,Feng2026}; see
\cref{sec:out-fluctuations}.

\subsection{Main ideas of the proofs}\label{sec:intro-ideas}

\paragraph{The mass Hessian.}
The proofs in dimensions $d\ge3$ and the quadratic cover comparison start
from an exact formula for the second variation of the optimal transport
cost with respect to the target masses. For fixed sites, the optimal
transport from the volume measure is described by dual weights and the
associated Laguerre cells. Moving the weights moves the interfaces, and the
derivative of the cell volumes is a graph Laplacian $A$ on the cells, with
the conductances $a_{ij}$ introduced above. Inverting this derivative gives
the Hessian of the cost in the masses:
\[
 \frac{\partial^2C}{\partial m_i\partial m_j}=\rho^{-1}(e_i-\pi)^{\mathsf T}A^+(e_j-\pi),
\]
where $\pi$ is the vector of normalized masses, $\rho$ the source density
and $A^+$ the inverse of $A$ on charges of zero sum
(\cref{thm:resp-hessian}). The Hessian is a Green function of the cell
network evaluated at the inserted sites. The formula holds under
regularity conditions on the diagram (short contacts and negligible
multiple ties), which are verified on the events used in the proofs; a
mass-slice identity integrates it along insertions
(\cref{prop:resp-slice}). For quadratic cost on the flat torus the same
cell-volume derivative appears in Feng's analysis of
fluctuations~\cite[Lemma~2.1]{Feng2026}.

\paragraph{Replacement identities.}
To compare the cost on a cover $D$ with $rN$ sites and the cost on $M$
with $N$ sites, we start from a configuration on $D$ consisting of $N$
lifted fibers: each base site is replaced by all its lifts, carrying the
same mark. The cost of this configuration on $D$ is exactly $r$ times the
cost on $M$. We then replace the lifted fibers, one at a time, by groups
of $r$ independent sites. In expectation, each replacement leaves only the
mixed responses between pairs of inserted sites
(\cref{prop:resp-replacement}). Independent pairs sample the network Green
function at two independent locations; pairs within a fiber sample it at
two distinct lifts of one point. The marks enter only through the laws of
the inserted masses, which produce the factor $q=\E m^2$ for pairs sharing
a mark (\cref{prop:resp-tags}). On a single manifold the same argument,
starting from doubled sites, gives a recurrence between the costs with $N$
and $2N$ sites, in which the shared pair sits at one point.

The proofs then differ according to what the response probes. We
distinguish three mechanisms.

\paragraph{Recurrent response: dimension two.}
The planar proof does not use the mass Hessian. It follows the
accumulation of the displacement over scales through a coarse Gaussian
problem whose value function is the nonlinear Bellman profile
of~\cite{AGGT}; its Hessian depends on the current, and the second-order
spectral error along the associated diffusion gives the constant
$\Gamma_p$. The coarse problem is compared with the empirical allocation at
the microscopic scale by calibration against the quadratic cost on the
same surface, for which Xu's expansion is available. This uses
quantitative linearization in the spirit of Goldman, Huesmann and
Otto~\cite{GHO} and a quadratic reference which we prove uniformly over
flat tori with bounded ellipticity (\cref{thm:pla-reference}). The geometry
enters through the quadratic reference only, which is why it appears
through $h_M$ (\cref{sec:pla-gaussian,sec:pla-compare,sec:pla-assembly}).
For quadratic cost, the planar cover comparison can also be obtained from
the discrete mass Hessians (\cref{cor:cov-planar}).

\paragraph{Separated response: covers and tori.}
In dimensions $d\ge3$ a pair of inserted sites in one fiber is at
macroscopic distance on $D$. At such distances the Green function of the
cell network on $D$ is approximated by the continuum Green function $G_D$
divided by the effective conductivity. For general powers this follows
from a homogenization argument: the cell networks converge locally to the
stationary allocation, their energies converge to the conductivity
\eqref{eq:tra-kappa}, and heat-kernel estimates for the walk on the cells
give convergence of the integrated response
(\cref{powers:prop:integrated-tag-response}). For quadratic cost a
separate quantitative argument works on arbitrary finite covers and in
every dimension $d\ge2$; it uses the harmonic approximation of Otto,
Prod'homme and Ried~\cite{OPR} to control the reach of the cells and a
Davies-type estimate of Bauer, Hua and Yau~\cite{BHY} on graphs
(\cref{proof:cover-graphs}). In both cases the independent pairs contribute
nothing in the limit, because the centered Green function $G_D$ has mean
zero against two independent uniform points. The fiber pairs leave the
integral of $G_D$ between distinct lifts, and the heat lifting identity
$\sum_{y\in\pi^{-1}(z)}K_D(t,x,y)=K_M(t,\pi x,z)$ converts it into the
difference of the heat traces of $D$ and $M$ with the constant modes
removed. All local heat coefficients cancel in this difference, and a
Mellin transform gives $rZ_M-Z_D$ (\cref{lem:cov-fiber}). On flat tori the
period-doubling comparisons are summed to the bulk limit
(\cref{prop:tra-transfer,cor:cov-flat}). The distance and concave costs
need different estimates for the dual potentials
(\cref{proof:power-endpoints}).

\paragraph{Diagonal response: curved manifolds.}
On a single manifold the doubling recurrence places the two inserted
masses at the same site, and the response is the diagonal of the network
Green function. Its short-time part is singular and depends on the local
structure of the optimized cells, which on a curved manifold differs from
that of the flat reference. At times longer than the microscopic scale, an
exterior heat normalization supplies the spectral term
(\cref{prop:diag-heat}). In dimension three the absolute expansion is
reduced to showing that the difference of the short-time diagonal
responses on $M$ and on the cubic torus tends to zero, a signed comparison
of two optimized diagrams. We prove it for exponential marks by a paired
Green comparison along an interpolation between the flat and the curved
cost in local charts, using a Campanato-type estimate for the affine
response and an integration by parts in the inserted mass
(\cref{proof:curved-three-exp}). Here, as for the finite-cover theorem, we
use quantitative estimates for the quadratic Laguerre graphs that are not
available for other powers.

\subsection{Organization of the paper}\label{sec:intro-organization}

\Cref{part:response} introduces the marked model and the exact response
identities. \Cref{part:critical} contains the planar theory and the proof
of Theorem~\ref{thm:intro-A}. \Cref{part:transient} treats the stationary
allocations in dimensions $d\ge3$, their conductivity and the tagged heat
response. \Cref{part:spectral} proves Theorem~\ref{thm:intro-C} and deduces
Theorem~\ref{thm:intro-B}, \cref{cor:intro-flat} and the examples.
\Cref{part:diagonal} reduces Theorem~\ref{thm:intro-D} to a signed
comparison, proved in the appendices. \Cref{part:scope} states the
conjectures and the open problems. The appendices contain the
homogenization for general powers, the quantitative quadratic graph
estimates, the quadratic torus expansion, the three-dimensional graph
estimates and the distance and concave costs.

% End sections/intro

\clearpage
\section{Exact variational response}\label{part:response}\label{sec:response}

% Begin sections/response
A group replacement changes both the sites available to the transport
and the masses allocated to them. To compute its expected cost, we
first vary the masses at fixed sites. The mixed derivative comes from
the inverse of the cell-volume derivative, and integrating on the two
insertion variables gives the mixed cost difference. This separates
the finite replacement identity from the estimates on the random
diagrams used to take its limit.

The graph formula on a manifold uses short active contacts and
surface-null multiple ties (\cref{hyp:resp-short,hyp:resp-triple}).
The periodic proofs establish the cell-volume derivative on their
lifted diagrams. For the planar coarse problem, the analogous
calculation is for a continuum divergence constraint at a uniformly
elliptic optimum (\cref{thm:resp-continuum,rem:resp-power}).

\subsection{The common marked model and its normalization}\label{sec:resp-model}

Let $(M,g)$ be a smooth closed connected manifold of dimension $d\ge2$ and unit volume. For
$N\ge1$ let $X_1,\dots,X_N$ be independent uniform points of $M$, and let $m_1,\dots,m_N$ be
independent nonnegative marks of law $m$ and mean one, independent of the sites. The two
primary laws are
\begin{itemize}[nosep]
\item $m\equiv1$ (unit marks; semi-discrete matching),
\item $m\sim\Exp(1)$ (exponential marks; bipartite matching in expectation, see below),
\end{itemize}
and we write $q=\E m^2$, so that $q=1$, respectively $q=2$. On the event $\sum_i m_i>0$, the probability-normalized marked
measure and cost are
\[
\nu_{N,m}=\frac{\sum_{i=1}^Nm_i\delta_{X_i}}{\sum_{j=1}^Nm_j},\qquad
H_{N,p,m}(M)=\E\,\OT_{d_g^p}(\dd\Vol_g,\nu_{N,m}),\qquad
\beta_{N,p,m}(M)=N^{p/d}H_{N,p,m}(M),
\]
where $p>0$ and $\OT_{d_g^p}$ is the minimal transport cost for the cost $d_g^p$. For $0<p<1$, $d_g^p$ is a metric, although the $1/p$-root of its transport cost need not satisfy the triangle inequality. For the two primary laws the total is positive almost surely; for general nonnegative marks the normalized quantities require positive total.

We distinguish two models. In the \emph{probability-normalized} model above, both marginals
are probability measures. In the \emph{raw balanced} model the source is the uniform measure
carrying the realized total mark $\sum_im_i$, that is, on a manifold $X$ of volume $V$ the
cost is
\begin{equation}\label{eq:resp-C}
C(\omega)=\OT_{d^p}\Bigl(\frac{\sum_im_i}{V}\,\dd\Vol,\ \sum_im_i\delta_{y_i}\Bigr),
\qquad\omega=\{(y_i,m_i)\}.
\end{equation}
The two models are related by the scaling identity of \cref{prop:resp-normalization}; this
relation uses the specific structure of the two primary laws and is not asserted for arbitrary
marks. In particular, in the raw balanced model the source density balances the realized total
mark, which is the model used in all insertion identities below.

\begin{theorem}[Averaging identity, {\cite[Theorem~2]{Xu2026}}]\label{thm:resp-xu}
For integrable costs, with ties allowed, the Dirichlet-weighted mean cost (over
$\mathrm{Dir}(1,\dots,1)$ shares) equals the expected bipartite matching cost per pair,
conditionally on the targets.
\end{theorem}
See \cite[Theorem~2]{Xu2026}. This identification of the Dirichlet-weighted mean with the expected bipartite cost per pair is used conditionally on the targets, for integrable costs with ties allowed; the applicability of the cited theorem in this form is an external input.

\begin{proposition}[Finite-volume normalization]\label{prop:resp-normalization}
(The source states this for $X$ of unit volume with physical metric $V^{2/d}g$; the
formulation below is equivalent.) Let $(X,g)$ be a closed connected manifold of volume $V$ and dimension $d\ge2$, let
$n\ge1$, and let $C$ be the raw balanced cost \eqref{eq:resp-C} for $n$ independent uniform
sites with independent marks of law $m\in\{\delta_1,\Exp(1)\}$ on $(X,g)$. Let
$H_{n,p,m}(X)$ be the expected probability-normalized cost on $(X,V^{-2/d}g)$ (unit volume).
Then
\begin{equation}\label{eq:resp-scale}
V^{-1}\E\,C=\frac nV\,V^{p/d}H_{n,p,m}(X).
\end{equation}
In particular, on volume $V=n$,
\begin{equation}\label{eq:resp-scale-n}
V^{-1}\E\,C=\beta_{n,p,m}(X).
\end{equation}
For balanced Poisson sampling, one conditions on the Poisson count and applies
\eqref{eq:resp-scale} to each fixed count, with the cost of the empty configuration set to
zero; \eqref{eq:resp-scale} and \eqref{eq:resp-scale-n} are not asserted verbatim for random
$n$.
\end{proposition}
\begin{proof}
The physical cost equals $V^{p/d}$ times the probability-normalized cost times the total mark
$\sum_im_i$. For unit marks the total mark is $n$. For exponential marks, the change of
variables from $(m_1,\dots,m_n)$ to the total $s=\sum_im_i$ and the shares
$m_i/s$ shows that the density is proportional to $e^{-s}s^{n-1}$ times the uniform density
on the simplex; hence $s$ is a gamma variable of mean $n$, independent of the share vector,
which has the law $\mathrm{Dir}(1,\dots,1)$. Therefore
$\E[C]=V^{p/d}\,n\,H_{n,p,m}$ for both laws, where for exponential marks
$H_{n,p,m}$ is the Dirichlet-weighted mean cost of \cref{thm:resp-xu} (this is how Xu's
identity enters: it identifies this mean with the expected bipartite cost per pair). Dividing
by $V$ gives \eqref{eq:resp-scale}, and putting $V=n$ gives \eqref{eq:resp-scale-n}.
\end{proof}
This uses \cref{thm:resp-xu}; the relation is not claimed for other mark laws.

\begin{remark}[Scope of the normalization]\label{rem:resp-scope}
For arbitrary marks the total mass and the normalized shares need not be independent, and the
identity \eqref{eq:resp-scale} is not available in this form. Only the two primary laws are
used throughout.
\end{remark}

\subsection{Finite transport: duality, uniqueness and insertion slices}\label{sec:resp-finite}

Let $(X,g)$ be a connected closed Riemannian manifold of dimension $d\ge2$ and volume $V$, and
let $y_1,\dots,y_N\in X$ be distinct sites. Put $c_i(x)=d(x,y_i)^p$ with $p>0$, and
$\kappa=\operatorname{diam}(X)^p$. For $m\in[0,\infty)^N$ let $C(m)$ be the minimal cost of
transporting $(\sum_im_i)\Vol/V$ to $\sum_im_i\delta_{y_i}$; the zero vector has cost zero.

\begin{lemma}[Duality and Lipschitz bound]\label{lem:resp-dual}
Kantorovich duality gives
\begin{equation}\label{eq:resp-dual}
C(m)=\sup_{w\in\R^N}\sum_im_i\Bigl(w_i+V^{-1}\!\int_X\min_j(c_j-w_j)\,\dd\Vol\Bigr).
\end{equation}
The supremum is attained and may be restricted to $w\in[-\kappa,0]^N$. Every optimizer in the gauge $\max_i w_i=0$ belongs to this cube if all masses are positive. At zero masses a bounded optimizing representative can be chosen, but other gauge-fixed optimizers may be unbounded. The cost $C$ is globally $\kappa$-Lipschitz in the $\ell^1$ norm on $[0,\infty)^N$.
\end{lemma}
\begin{proof}
Adding a constant to $w$ changes neither the summands nor the cells, so we may fix the gauge
$\max_iw_i=0$. Clipping every weight below $-\kappa$ at $-\kappa$ leaves $\min_j(c_j-w_j)$ unchanged, since a label of weight zero always has reduced cost at most $\kappa$. The objective does not decrease, and increases strictly if a clipped label has positive mass. Compactness gives an optimizer in the cube. On the cube each coefficient of $m_i$ in \eqref{eq:resp-dual} has absolute value at most $\kappa$, giving the Lipschitz bound. For example, when $m=(1,0)$, the vectors $(0,-L)$ are optimal for all $L>\kappa$.
\end{proof}

\begin{lemma}[Null pair levels]\label{lem:resp-null}
For distinct sites, every level set of $c_i-c_j$ is volume-null.
\end{lemma}
\begin{proof}
Away from sites and cut loci, for $p\ne1$ equality of the two radial gradients forces equality
of the sites. For $p=1$, equality of the unit radial gradients places the nearer site in the
interior of a minimizing segment to the farther site. The intersite minimizing geodesic is
unique, since an alternative would splice with that segment into a nonsmooth minimizing curve.
All such base points lie on the maximal continuation of this geodesic, a one-dimensional set
covered by countably many parameter intervals. The remaining points are regular level points.
Cut loci and sites are volume-null.
\end{proof}

Consequently the dual objective is $C^1$ in the weights, and at an optimum with
$M_{\rm tot}:=\sum_im_i>0$ the cell volumes are $V\pi_i$, where
\[
\pi_i=m_i/M_{\rm tot}
\]
are the normalized mass shares. (The symbol $b_i$ is reserved for the vertex speed.)

\begin{proposition}[Monotonicity, uniqueness and $C^{1,1}_{\rm loc}$ regularity]\label{prop:resp-monotone}
Suppose $N\ge2$, fix $\delta>0$, and let $w,w'\in\R^N$ be two weight vectors whose cell
volumes $v_i(w),v_i(w')$ are all at least $\delta$. Put $\xi=w'-w$. Then
\begin{equation}\label{eq:resp-monotone}
\bigl(\xi,\,v(w')-v(w)\bigr)\ge c_\delta\theta^2\ge c'_\delta\operatorname{osc}(\xi)^2,
\end{equation}
where $\theta$ is the gap defined in the proof and the constants $c_\delta,c'_\delta>0$ are
uniform for fixed sites and $\delta$. Consequently the optimal weights are unique modulo
constants, the inverse volume map is locally Lipschitz on positive-volume compact sets, and
\begin{equation}\label{eq:resp-grad}
\partial_{m_i}C=w_i+V^{-1}\!\int_X\min_j(c_j-w_j)\,\dd\Vol,
\end{equation}
where $w$ is an optimal weight. The gradient is continuous and locally Lipschitz on the open
positive orthant, so $C\in C^{1,1}_{\rm loc}$ there. For a single site the cost is linear in
the mass.
\end{proposition}
\begin{proof}
For one site there is a single coupling and the cost is linear. Let $N\ge2$. If $\xi$ is
constant there is nothing to prove, so let $\xi$ be nonconstant. Choose an upper block $S$ of
the ordered values of $\xi$ separated from its complement by a gap
$\theta\ge\operatorname{osc}(\xi)/(N-1)$, and put
\[
\Phi=\min_{i\in S}(c_i-w_i)-\min_{i\notin S}(c_i-w_i).
\]
Up to volume-null sets, the old union of the cells indexed by $S$ is $\{\Phi<0\}$, and the new
complement lies in $\{\Phi\ge\theta\}$. Every point of $\{0<\Phi<\theta\}$ switches into $S$.
Adding the old and new winner inequalities shows that every switch $i\to j$ satisfies
$\xi_j\ge\xi_i$.

For $p<1$, remove disjoint closed embedded geodesic balls around the fixed sites, with disjoint collars and total volume less than $\delta/2$. Their complement $\Omega$ is connected: paths can be detoured through the spherical collars, which are connected since $d\ge2$. On this fixed smooth domain the costs are Lipschitz for intrinsic distance, with bound $p r_{\min}^{p-1}$, where $r_{\min}>0$ is their minimum distance to the sites. For $p\ge1$ put $\Omega=X$ and use the bound $p\operatorname{diam}(X)^{p-1}$. Thus $\Phi$ has a fixed intrinsic Lipschitz bound $L$ independent of the weights.

For every $s\in(0,\theta)$, each side of the level set in $\Omega$ has volume at least $\delta/2$. Their relative perimeters are bounded below by a positive constant $c_{\Omega,\delta}$: otherwise BV compactness would give a set with both sides of positive volume and zero relative variation on the connected domain. The pair-level nullity gives null level sets of $\Phi$. Coarea then yields
\[
 L\,\Vol(\{0<\Phi<\theta\}\cap\Omega)\ge
 \int_0^\theta P(\{\Phi<s\};\Omega)\,\dd s\ge c_{\Omega,\delta}\theta.
\]
The switches across the cut contribute at least $\theta$ per unit volume to $(\xi,v(w')-v(w))$, and all other switches contribute nonnegatively. This proves \eqref{eq:resp-monotone}.

In the zero-sum gauge, $\operatorname{osc}(\xi)\ge\|\xi\|_2/\sqrt N$, so Cauchy--Schwarz gives uniqueness modulo constants and the Lipschitz inverse on fixed positive-volume compact sets. For positive masses the two supporting inequalities from \eqref{eq:resp-dual} bound $C(m+h)-C(m)$ between $L(w(m))\cdot h$ and $L(w(m+h))\cdot h$, where $L_i(w)=w_i+V^{-1}\int\min_j(c_j-w_j)$. Since $L$ is Lipschitz in $w$, their difference is $O(\|h\|^2)$ locally. This gives \eqref{eq:resp-grad} and the locally Lipschitz gradient.
\end{proof}

\paragraph{Insertion slices.} Fix any background capacities (masses at fixed sites) and two
further insertion sites, and denote the resulting cost by $f(s,t)$, where $s,t\ge0$ are the
masses at the two insertion sites.

\begin{proposition}[Mass slice identity]\label{prop:resp-slice}
Let $f$ be an insertion slice as above, with $d\ge2$ and every $p>0$. Then for all $a,b\ge0$,
\begin{equation}\label{eq:resp-slice}
f(a,b)-f(a,0)-f(0,b)+f(0,0)=\int_0^a\!\!\int_0^bf_{st}(s,t)\,\dd t\,\dd s,
\end{equation}
where on the open quadrant $f\in C^{1,1}_{\rm loc}$, so that $f_{st}$ exists almost everywhere,
and the double integral converges absolutely with
\[
\int_0^a\!\!\int_0^b|f_{st}|\,\dd t\,\dd s\le\kappa(a+b).
\]
This includes the empty background. If the two inserted sites coincide, then $f(s,t)=g(s+t)$
for a function $g$ with bounded derivative $g'$, and the same identity holds with
$f_{st}(s,t)$ replaced by $g''(s+t)$.
\end{proposition}
\begin{proof}
On the open quadrant, restriction to the insertion slice preserves the $C^{1,1}_{\rm loc}$
regularity of \cref{prop:resp-monotone}, after omitting zero background labels and combining
masses at the same site. The cost $C$ is convex in the masses, being a supremum of linear
functions by \eqref{eq:resp-dual}. Hence at almost every point the Hessian of $f$ is positive
semidefinite, so $|f_{st}|\le(f_{ss}+f_{tt})/2$. On a rectangle $[\varepsilon,a]\times[\varepsilon,b]$,
integrate each diagonal term in its own variable by absolute continuity; the resulting gradient
differences are bounded by $2\kappa$ by \cref{lem:resp-dual} and \eqref{eq:resp-grad}, which
gives $\int|f_{st}|\le\kappa(a+b)$. Integrating the mixed derivative over the same rectangles
and letting $\varepsilon\downarrow0$ gives \eqref{eq:resp-slice}, with the boundary values by
continuity of $f$.

If the two inserted sites coincide, merge them first: a coupling to the merged atom can be
split in the prescribed proportions, so $f(s,t)=g(s+t)$. The same argument applies, with
$g''(s+t)$ and bounded $g'$.
\end{proof}
The identity also holds for $d=2$ and with cut contacts; no shortness or triple-tie hypothesis is used here.

\subsection{Short-cell graph response}\label{sec:resp-hessian}

Throughout this subsection let the sites be distinct, the masses positive,
$M_{\rm tot}=\sum_im_i$, $\rho=M_{\rm tot}/V$, $\pi_i=m_i/M_{\rm tot}$, and let $w$ be the
optimal weight in the zero-sum gauge. The short-contact condition concerns compact sets of dual-active contacts in the local charts.

\begin{hypothesis}[Short contacts]\label{hyp:resp-short}
At the optimal weight, the maximal distance $H_\star$ from a point of an active cell to its
site is strictly less than the injectivity radius of $(X,g)$.
\end{hypothesis}

\begin{hypothesis}[Surface-null triple ties]\label{hyp:resp-triple}
For every pair $(i,j)$, the subset of the closed active pair set
$\{c_i-w_i=c_j-w_j=\min_\ell(c_\ell-w_\ell)\}$ at which a third label also attains the minimum has zero $\mathcal H^{d-1}$-measure. No assertion is made about inactive equalities.
\end{hypothesis}

Under \cref{hyp:resp-short} choose $H'$ strictly between $H_\star$ and the injectivity radius.
Compactness gives a positive reduced-cost gap for any label at distance at least $H'$, and the
same holds for sufficiently nearby weights. Thus all near-minimizers avoid the cut loci
uniformly. For a pair of labels $(i,j)$ sharing an active face, put
\[
F_{ij}=\{c_i-w_i=c_j-w_j<c_k-w_k\ (k\ne i,j)\},\qquad
a_{ij}=\int_{F_{ij}}\frac{\dd\mathcal H^{d-1}}{|\nabla(c_j-c_i)|},
\]
and define the graph Laplacian $A$ by $A_{ij}=-a_{ij}$ ($i\ne j$) and
$A_{ii}=\sum_{j\ne i}a_{ij}$. This is the \emph{general conductance convention} of the paper:
$a_{ij}$ is the face integral of the reciprocal of $|\nabla(c_j-c_i)|$, with no extra
normalization. Section-specific conventions are related to it explicitly where they are
introduced. For $p=2$,
\begin{equation}\label{eq:resp-a-quad}
a_{ij}=\int_{F_{ij}}\frac{\dd\mathcal H^{d-1}}{2\,|\log_xy_i-\log_xy_j|}.
\end{equation}
The doubled quadratic convention uses $\widetilde a_{ij}=2a_{ij}$ and
$\widetilde A=2A$, so that $A^+=2\widetilde A^+$. On corresponding diagrams for the
metrics $g$ and $L^2g$, with weights rescaled by $L^p$ and atom masses held fixed,
\[
 A_{\rm phys}=L^{d-p}A_{\rm mac},\qquad \rho_{\rm phys}=L^{-d}\rho_{\rm mac}.
\]
Indeed the face area scales by $L^{d-1}$ and the cost-gradient norm by $L^{p-1}$.
In particular the quadratic exponent in the matrix scaling is $d-2$.

\paragraph{From capacities to the mass Hessian.}
Suppose the cell-volume derivative at a positive-mass optimum is a graph
Laplacian $A$. By \eqref{eq:resp-monotone} it is invertible on the zero-sum subspace,
and $A^+$ denotes that inverse extended by zero on constants. The following
calculation uses the volume derivative, whether proved by the short-contact
argument below or on periodic lifts. Put $P=I-\pi\one^T$. Differentiating the volume
constraint $v=V\pi$ gives $\dd v=\rho^{-1}P\,\dd m$. The local Lipschitz bound
for the inverse weights in \cref{prop:resp-monotone} permits inversion of the
Fr\'echet expansion for $v$ at the optimum, yielding $\dd w=A^+\dd v$ in the
zero-sum gauge. By \cref{lem:resp-null}, the differential of the spatial
average in \eqref{eq:resp-grad} is $-\pi^T\dd w$. Thus
\begin{equation}\label{eq:resp-bilinear}
 D^2C(m)[h,k]=\rho^{-1}(Ph)^TA^+(Pk).
\end{equation}
For $h,k$ of zero total mass, $Ph=h$ and $Pk=k$. The density factor is
still $\rho^{-1}$. In the doubled quadratic convention it becomes
$2\rho^{-1}$ in front of the pairing with $\widetilde A^+$. Under the above
dilation, $\rho^{-1}A^+$ scales by $L^p$, as does the raw cost.

At physical density one for quadratic transport on a flat torus, Feng's
cell-mass derivative \cite[\S2.2, Lemma~2.1 and (20)]{Feng2026}
is the matrix $A$ in the full-gradient convention. Each periodic face
between distinct labels contributes its area divided by twice the distance
between the corresponding lifts. The heuristic discussion
\cite[\S1.2, (12)--(14)]{Feng2026} uses local Euclidean coordinates and
suppresses periodicity. Feng writes the spatial potential as
$\max_i(w_i-c_i)$, the negative of the envelope in \eqref{eq:resp-dual}.

\begin{theorem}[Hessian of the transport cost on short regular diagrams]\label{thm:resp-hessian}
Let $d\ge2$, $p>0$, let sites be distinct, masses positive, and suppose
\cref{hyp:resp-short,hyp:resp-triple} hold at the optimal weight $w$ for the masses $m$. Then:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item the cell volume map $w\mapsto v(w)$ is Fr\'echet differentiable at $w$ with derivative
the graph Laplacian $A$ (with the above convention), and $A$ is positive definite on the
zero-sum subspace;
\item in the zero-sum gauge the inverse weights are locally Lipschitz as functions of $m$, and
$\dd w=\rho^{-1}A^+(I-\pi\one^T)\,\dd m$;
\item the gradient \eqref{eq:resp-grad} is differentiable at $m$ and
\begin{equation}\label{eq:resp-graph}
\frac{\partial^2C}{\partial m_i\partial m_j}=\rho^{-1}(e_i-\pi)^TA^+(e_j-\pi),
\end{equation}
where $A^+$ is the inverse of $A$ on the zero-sum subspace and vanishes on constants.
\end{enumerate}
Moreover the face integrals $a_{ij}$ are continuous in the weights throughout any
neighborhood in which the same regularity conditions hold.
\end{theorem}
\begin{proof}
\emph{Pair levels.} For $p\le1$, the triangle inequality for $d^p$, the nullity of pair levels
(\cref{lem:resp-null}) and positivity of every cell give $|w_i-w_j|<d(y_i,y_j)^p$ for an active
pair; hence an active pair avoids its own sites. The pair gradient $\nabla(c_j-c_i)$ is nonzero
by injectivity of the radial-gradient map for $p\ne1$. For $p=1$, equality of the two radial
gradients would give a minimizing ray with $|c_i-c_j|=d(y_i,y_j)$, excluded by the strict
weight inequality. For $p>1$ the costs are $C^1$ at their own sites and the radial-gradient map
remains injective there.

\emph{Differentiability of $v$.} Cover the compact active pair sets by finitely many
precompact $C^1$ coordinate charts $(z,\tau)$ with $\tau=(c_j-w_j)-(c_i-w_i)$, bounded
Jacobians, and a partition of unity. Let $w_t=w+t\xi_t$ with $\|\xi_t\|=1$ and pass to a
subsequence $\xi_t\to\xi$. A switch $i\to j$ requires $0<\tau<t(\xi_{t,j}-\xi_{t,i})$ up to
null sets, and for small $t$ all switches lie in the charts, since every accumulation point
belongs to the active pair set. Substitute $\tau=ts$ in the switch-volume integral divided by
$t$. On the limiting slice $\tau=0$, strict double-minimum comparisons persist and inactive
points have a strict better competitor; the triple set is surface-null by
\cref{hyp:resp-triple}. Dominated convergence and the coarea Jacobian give the limit
$(\xi_j-\xi_i)_+a_{ij}$ for the volume gained by $j$ from $i$. Subtracting the reverse switch
and summing over $j$ yields $A\xi$. Compactness of the directions proves Fr\'echet
differentiability. Applying \eqref{eq:resp-monotone} to nearby weights shows that $A$ is
positive definite on the zero-sum subspace. The same charts with shifted levels give continuity
of the face integrals throughout any neighborhood satisfying the same regularity conditions.

\emph{Hessian.} The capacity-to-mass calculation \eqref{eq:resp-bilinear}
gives the claimed weight derivative and, with $h=e_i$ and $k=e_j$,
\eqref{eq:resp-graph}.
\end{proof}
This requires \cref{hyp:resp-short,hyp:resp-triple}; no claim is made for the singular power Hessian or configurations violating those hypotheses. The chart and dominated-convergence arguments use the short-contact and tie assumptions.

\begin{proposition}[Generic validity of the triple-tie hypothesis]\label{prop:resp-triple}
Let $d\ge3$. For independent groups of sites with absolutely continuous one-site marginals, almost surely the following holds simultaneously for every weight with positive cell volumes: if contacts are short and distinct sites in one group are separated by more than $2H_\star$, then \cref{hyp:resp-triple} holds.
\end{proposition}
\begin{proof}
At an active triple contact no two labels come from one group, by the separation condition. For $p\ne1$, discard the finitely many own-site points. In local tangent trivializations, any three distinct affinely dependent radial gradients have the form $u,v,u+\sigma(v-u)$ with $\sigma\ne0,1$. Inverting the smooth radial map and applying $\exp_x$, with distances restricted to the injectivity neighborhood, gives a smooth map from an open subset of a $(3d+1)$-dimensional parameter space to $X^3$. By Sard's theorem, outside a null set of site triples the fiber in each of countably many charts is empty or a one-dimensional manifold. Its projection to $x$ is $\mathcal H^{d-1}$-null.

At every other short nonsite point the map $x\mapsto(c_j-c_i,c_k-c_i)$ has rank two. Each of its levels is covered by countably many $(d-2)$-dimensional charts and is $\mathcal H^{d-1}$-null. The exceptional set is chosen before the levels, so it works for every weight. For $p=1$, the strict focal inequalities from the proof of \cref{thm:resp-hessian} exclude the sites and make the three active gradients distinct. Three distinct unit vectors cannot lie on an affine line, so the same rank-two level-set argument applies.

A triple drawn from distinct independent groups has product absolutely continuous law, even if sites within a group are dependent. Taking the finite union of the exceptional sets over triples proves the claim.
\end{proof}

\begin{remark}[What is and is not used]\label{rem:resp-scope-hessian}
The slice identity \eqref{eq:resp-slice} holds also in dimension two and with cut contacts.
The graph formula \eqref{eq:resp-graph} uses the short-contact and surface-null hypotheses.
\end{remark}

\subsection{Marked groups, covers and replacement identities}\label{sec:resp-replacement}

\subsubsection*{Fiber costs on covers}

Let $\varpi:(D,g_D)\to(X,g)$ be a connected $r$-sheeted Riemannian cover and
$D_1=(D,r^{-2/d}g_D)$ its volume-one rescaling when $\Vol(X)=1$. At physical scale $n^{1/d}$
the cover has volume $rn$. Give all lifts of each base site the same mass.

\begin{lemma}[Cost multiplier of a cover]\label{lem:resp-cover-cost}
Let each lift of a base site carry the mass of that base site (the mass is not divided among the lifts). Then the transport cost of the lifted configuration on the cover is exactly $r$ times the base cost.
\end{lemma}
\begin{proof}
To lift a base coupling, select measurably a shortest geodesic from its source to its target;
the compact sets of minimizing tangent velocities have closed graph and admit a Borel
selection. Lift the chosen path from each source lift, without dividing the mass. Path reversal
gives a bijection between the starting and terminal fibers. The lifted coupling has the
prescribed uniform source and the desired lifted atomic target, and its cost is at most $r$
times the base cost. Conversely, the projection of a cover coupling divided by $r$ is
admissible on the base and has cost at most the corresponding fraction of the cover cost. Hence
the cost multiplier is exactly $r$.
\end{proof}

\subsubsection*{Replacement identity}

Replace groups one at a time. For a background $\mathcal B$ containing $k$ independent groups of
iid sites and $n-1-k$ lifted groups (fibers of uniform base sites with a common mark), and an
inserted group $Z=\sum_iZ_i$ (a sum of marked atoms), write $\Delta_ZC(\mathcal B)$ for the
increment of the cost obtained by adding $Z$ to $\mathcal B$. The double telescope is
\begin{equation}\label{eq:resp-telescope}
\Delta_ZC(\mathcal B)=\sum_i\Delta_{Z_i}C(\mathcal B)
+\sum_{j<i}\Delta_{Z_i}\Delta_{Z_j}C\Bigl(\mathcal B+\sum_{\ell<j}Z_\ell\Bigr).
\end{equation}
The summands of the first sum cancel in expectation when a lifted group is replaced by an iid
group, because a uniform random ordering of the fiber of a uniform base site makes each lift
marginally uniform. Write $J^{\rm i}_{k,ji}$ and $J^{\rm r}_{k,ji}$ for the expected mixed
differences in the second sum for the two laws of the inserted group (independent and
repeated, i.e.\ shared-mark, respectively).

\begin{proposition}[Cover replacement identity]\label{prop:resp-replacement}
For $m\in\{\delta_1,\Exp(1)\}$, $p>0$, a connected $r$-sheeted Riemannian cover
$D\to X$ of a closed manifold of unit volume, and $D_1$ as above,
\begin{equation}\label{eq:resp-cover}
\beta_{rn,p,m}(D_1)-\beta_{n,p,m}(X)
=\frac1{rn}\sum_{k=0}^{n-1}\ \sum_{j<i}\bigl(J^{\rm i}_{k,ji}-J^{\rm r}_{k,ji}\bigr).
\end{equation}
There are $\binom r2$ pairs in each step. In a lifted group their positions are uniform
ordered distinct points of one uniform fiber; for a regular cover they have the law of
$(Y,\gamma Y)$ for $Y$ uniform on $D$ and an independent uniformly chosen nonidentity deck
transformation $\gamma$.
\end{proposition}
\begin{proof}
The lift identity (\cref{lem:resp-cover-cost}) and the scaling \eqref{eq:resp-scale} give
\eqref{eq:resp-cover}, as follows.
By \cref{lem:resp-cover-cost} the cost on the cover with lifted groups is $r$ times the base
cost; combined with the scaling \eqref{eq:resp-scale-n}, applied with volume $rn$ for the cover
and $n$ for the base (at the physical scale $n^{1/d}$), the left side of \eqref{eq:resp-cover}
is $(rn)^{-1}$ times the difference of the expected raw costs of the all-iid configuration on
$D$ and the all-lifted configuration. Replacing the $n$ lifted groups by iid groups one at a
time and applying \eqref{eq:resp-telescope}, the first sum cancels in expectation as explained
above, and the remaining mixed differences are summed over the $n$ steps ($k=0,\dots,n-1$ iid
groups already inserted).  The statement on the pair positions follows from the uniform random
ordering of the fiber, and for a regular cover from the transitivity of the deck group on
fibers.
\end{proof}

\subsubsection*{Finite graph Green pairings and fixed-total replacements}
\label{sec:resp-fixed-total}

For a connected conductance Laplacian $A$, choose a positive vertex speed $b$,
let $D_b=\operatorname{diag}(b)$, and use $\langle f,g\rangle_b=\sum_i b_if_ig_i$.
The negative of the walk generator is $L_b=D_b^{-1}A$. Write $P_t=e^{-tL_b}$,
let $p_t(i,j)=(P_t)_{ij}/b_j$ be its density, and let $\Pi_b$ be orthogonal
projection onto constants in this inner product. The inverse $R_b$ on the
$b$-mean-zero subspace, extended by zero on constants, satisfies
\[
 R_b=\int_0^\infty(P_t-\Pi_b)\,\dd t.
\]
If $h$ and $k$ have zero sum, solving $L_b u=D_b^{-1}k$ is equivalent to
$Au=k$, with the two inverses selecting representatives that differ by a
constant. Hence
\begin{equation}\label{eq:resp-finite-green}
 h^TA^+k=\langle D_b^{-1}h,R_bD_b^{-1}k\rangle_b
 =\int_0^\infty\sum_{i,j}h_i k_j\left(p_t(i,j)-\frac1{\sum_\ell b_\ell}\right)\dd t.
\end{equation}
This neutral pairing is independent of the speed at a fixed $A$.
For a $b$-mean-zero function $f$, the finite spectral decomposition also gives
\[
 \|R_b f\|_b^2=\langle f,R_b^2 f\rangle_b
 =\int_0^\infty t\,\langle f,(P_t-\Pi_b)f\rangle_b\,\dd t.
\]
Here the extra time factor integrates each positive eigenvalue $\lambda$
to $\lambda^{-2}$. The second inverse and its norm involve the chosen speed.

In Feng's quadratic replacement calculation
\cite[Lemma~3.4 and \S4.2, (50)]{Feng2026}, consider two transfers
with masses $(1-s,s)$ and $(1-t,t)$ between four distinct sites
$(p_1,q_1)$ and $(p_2,q_2)$, with the unit masses at the other sites held fixed.
In the interior the directions are $h=e_{q_1}-e_{p_1}$ and
$k=e_{q_2}-e_{p_2}$. The density is one on the volume-$N$ torus, so the
mixed derivative is $h^TA^+k$ by \eqref{eq:resp-bilinear}. In
\eqref{eq:resp-finite-green} this gives the signed sum of the four density
entries at $(q_1,q_2),(q_1,p_2),(p_1,q_2),(p_1,p_2)$, with signs
$+,-,-,+$. Its integral over the mass rectangle gives the four-corner
replacement difference, with the boundary integral interpreted by
truncating to interior rectangles and taking the limit as in Feng's
Lemma~3.4. The add-one slice \eqref{eq:resp-slice} varies the total mass
and uses the charges $e_i-\pi$ in the graph formula.

Feng's walk uses $b_i=m_i=|C_i|$ at density one
\cite[\S3.2, (25) and Lemma~3.5]{Feng2026}. Its density relative to the cell
masses is centered by $1/N$. For a transfer $h$, $R_b D_b^{-1}h$ gives the
weight derivative with mass mean zero. Its $b$-norm squared is the spatial
$L^2$ norm squared of the corresponding cellwise potential derivative.
The geometry-adjusted speed of \cref{def:cov-graph} adds a vertex flux to
the cell volume. Equation~\eqref{eq:resp-finite-green} identifies the
neutral pairing for a given conductance matrix. On the same flat periodic
diagram Feng's matrix is half the matrix of \cref{def:cov-graph}, so his
neutral inverse pairings are twice those for the doubled matrix. At fixed
speed, doubling the matrix doubles the walk rate. Point kernels and the
squared response also depend on the speed.

\subsubsection*{Laws of the tags}

By \cref{prop:resp-slice}, a mixed difference with endpoint masses $a,b$ averages
$ab\,f_{st}(aU,bU')$, where $U,U'$ are independent uniform variables on $(0,1)$. Its absolute
expectation is finite by the bound $\kappa(a+b)$ before averaging over the endpoint masses.

\begin{proposition}[Tag laws]\label{prop:resp-tags}
Let the marks have mean one and finite second moment $q=\E R^2\in(0,\infty)$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Independent tags.} $J^{\rm i}_{k,ji}$ is the expected slice Hessian under separate
size biases and the uniform scalings. The resulting capacities have density $e^{-s}$ for
exponential marks and are uniform on $(0,1)$ for unit marks. The first $j-1$ marks of the
same iid group retain their original law.
\item \emph{Repeated (shared-mark) tags.} $J^{\rm r}_{k,ji}$ is $q$ times the expected Hessian
under the $R^2/q$ tilt and conditional independent uniform capacities on $(0,R)$. All $j-1$
earlier sites of that group have the same mark $R$ under the tilt.
\item \emph{Exponential marks.} The repeated tag density is $e^{-\max(s,t)}/2$. Under merging
of the two sites, the density of $u=s+t$ is
\[
\frac12\int_0^ue^{-\max(s,u-s)}\,\dd s=e^{-u/2}-e^{-u}.
\]
\item \emph{Unit marks.} The repeated tag pair has uniform density on the unit square, and
$u=s+t$ has density $u$ for $0<u<1$ and $2-u$ for $1<u<2$.
\end{enumerate}
The separate coordinates $s,t$ have finite inverse moments of order less than $1$, while the
merged variable $u$ has finite inverse moments of order less than $2$.
\end{proposition}
\begin{proof}
We derive the densities (i)--(iv) from the mixed-difference formula. For independent
tags with mean-one marks, the size bias $m\,\dd\mathrm{P}(m)$ followed by an independent
uniform scaling gives capacity density $\int_{(s,\infty)}\mathrm P(\dd m)=\mathrm P(m>s)$; this is $e^{-s}$ for
$\Exp(1)$ and $\ind_{(0,1)}(s)$ for unit marks.  For a shared mark
$R$, the $R^2/q$ tilt arises from the product of the two size biases; conditionally on $R$ the
two capacities are independent uniform on $(0,R)$.  For $\Exp(1)$ the tilted density is
$R^2e^{-R}/2$ and the joint density of $(s,t)$ is
$\int_{\max(s,t)}^\infty\tfrac12R^2e^{-R}R^{-2}\,\dd R=e^{-\max(s,t)}/2$; the density of
$u=s+t$ is as displayed. For unit marks $R=1$. The inverse moments follow from the
densities near $0$.
\end{proof}

\subsubsection*{Doubling on a fixed manifold}

On one fixed manifold, start from $n$ coincident shared pairs on the physical metric
$(2n)^{2/d}g$. The initial cost is twice the cost of the $n$ unrepeated sites on that metric.
Thus the analogue of \eqref{eq:resp-cover} has left side
$\beta_{2n,p,m}(X)-2^{p/d}\beta_{n,p,m}(X)$ and the factor $(2n)^{-1}$ on the right, with one
mixed pair per step and the merged tag law of \cref{prop:resp-tags} for the repeated term.
The fixed-manifold identity is used here in the stated form.

\subsection{Continuum response under uniform ellipticity}\label{sec:resp-continuum}

Let $F(x,\cdot):T_xX\to\R$ be $C^2$ and measurable in $x$, with
\begin{equation}\label{eq:resp-ell}
\lambda I\le D^2F\le\Lambda I,\qquad F(x,0),\ DF(x,0)\ \text{bounded}.
\end{equation}
On a closed connected manifold, write $B=-\diver:L^2(TX)\to H^{-1}_0(X)$ and define
\[
E(f)=\min\Bigl\{\int_XF(x,J)\,\dd\Vol:\ BJ=f\Bigr\}.
\]

\begin{theorem}[Continuum source Hessian under uniform ellipticity]\label{thm:resp-continuum}
Assume \eqref{eq:resp-ell}. Then:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item the feasible set is nonempty and the minimizer $J=J(f)$ exists and is unique; there is a
mean-zero $\phi\in H^1$ with $DF(x,J)=\nabla\phi$, and $DE(f)[h]=\langle h,\phi\rangle$; the
map $f\mapsto J(f)$ is Lipschitz in $L^2$;
\item for $f$ and a direction $h$, put $A(x)=D^2F(x,J(f))$. The directional derivative
$W=\lim_{t\to0}(J(f+th)-J(f))/t$ exists in $L^2$, $W=A^{-1}\nabla\psi$ where $\psi$ is the
mean-zero solution of
\begin{equation}\label{eq:resp-psi}
-\diver(A^{-1}\nabla\psi)=h,
\end{equation}
and the Hessian on each finite-dimensional source slice is
$D^2E(f)[h,k]=\langle k,\psi\rangle$, continuous on such slices.
\end{enumerate}
For $F(J)=|J|^2$ the formula gives $D^2E=2(-\Delta)^{-1}$.
\end{theorem}
\begin{proof}
\emph{Existence, uniqueness, Lipschitz dependence.} The feasible set is nonempty by the lift
$Lh=\nabla(-\Delta)^{-1}h$. Uniform convexity gives a unique minimizer $J$. Stationarity on
$\ker B$, together with the Poincar\'e inequality and the closed range theorem, gives
$DF(x,J)=\nabla\phi$ for a mean-zero $\phi\in H^1$. The affine lower bound and the quadratic
upper bound along $J+tLh$ yield $DE(f)[h]=\langle h,\phi\rangle$. Monotonicity tested against
$J(f+h)-J(f)-Lh\in\ker B$ shows that $J$ depends Lipschitz continuously on $f$ in $L^2$.

\emph{Differentiability.} For $W_t=(J(f+th)-J(f))/t$ define
\[
H_t(x)=\int_0^1D^2F\bigl(x,J(f)+\sigma(J(f+th)-J(f))\bigr)\,\dd\sigma,\qquad
A(x)=D^2F(x,J(f)).
\]
Then $BW_t=h$ and $H_tW_t\perp\ker B$. Let $BW=h$ and $AW\perp\ker B$. Testing the difference
with $W_t-W\in\ker B$ gives
\[
\|W_t-W\|_2\le\lambda^{-1}\|(H_t-A)W\|_2\longrightarrow0.
\]
Indeed $J(f+th)\to J(f)$ in $L^2$, so $H_t\to A$ in measure and the matrices are uniformly
bounded. Consequently $W=A^{-1}\nabla\psi$ for a mean-zero $\psi$, with $\psi$ solving
\eqref{eq:resp-psi}. The directional derivative of $DE$, hence the Hessian on each
finite-dimensional source slice, is $D^2E(f)[h,k]=\langle k,\psi\rangle$: indeed $H_tW_t\to AW$
in $L^2$, so the mean-zero potential difference quotients converge in $H^1$ by the Poincar\'e
inequality. The same comparison with $A$ in place of $H_t$ gives continuity of the Hessian on
finite-dimensional source slices. For $F(J)=|J|^2$ one has $A=2I$, so $\psi=2(-\Delta)^{-1}h$.
\end{proof}
This holds for uniformly elliptic $F$ and regularizations of power energies satisfying \eqref{eq:resp-ell}; see \cref{rem:resp-power}.

\begin{remark}[Regularizations and the singular power energy]\label{rem:resp-power}
For $|J|^p$ with $p>1$, there are uniformly elliptic regularizations satisfying \eqref{eq:resp-ell}. For example, start with $\varphi(r)=(r^2+\varepsilon^2)^{p/2}-\varepsilon^p$, choose a smooth cutoff $\chi$ equal to one on $[0,R]$ and zero beyond $2R$, and prescribe the radial second derivative $\chi\varphi''+(1-\chi)a$, where
\[
 a=\frac{\int_0^{2R}\chi\varphi''}{\int_0^{2R}\chi}>0.
\]
With value and derivative zero at the origin, the resulting radial function has derivative $ar$ outside $2R$. Its radial Hessian eigenvalue and its tangential eigenvalue (the average of the radial eigenvalue over $[0,r]$) are bounded above and below by positive constants depending on $\varepsilon,R$. Hence \cref{thm:resp-continuum} applies to each regularization, without a uniform ellipticity assertion as the cutoffs are removed.

For a nonzero smooth mean-zero $h$, the unregularized energy is finite by a smooth lift. Every feasible $J$ satisfies
\[
 \int_X h^2=\int_X J\cdot\nabla h\le\|J\|_p\|\nabla h\|_{p/(p-1)},
\]
so $E(h)>0$. Scaling feasible currents gives $E(th)=|t|^pE(h)$. Thus the second derivative at zero is zero for $p>2$, while the second difference quotient diverges to $+\infty$ for $1<p<2$.
\end{remark}

\subsection{Heat kernels, Green functions and spectral zeta functions}\label{sec:resp-conventions}

We fix, once and for all, the spectral conventions used in the later sections. These are
definitions, not results.

Let $(X,g)$ be a closed connected Riemannian manifold of dimension $d$ and volume $V$, and let
$\Delta$ denote the (nonpositive) Laplace--Beltrami operator. The eigenvalues of $-\Delta$ are
$0=\lambda_0<\lambda_1\le\lambda_2\le\cdots$, repeated by multiplicity.

\begin{definition}[Heat kernel, heat trace]\label{def:resp-heat}
The heat kernel $K_t(x,y)$, $t>0$, is the integral kernel of the semigroup $e^{t\Delta}$ (not
$e^{t\Delta/2}$); thus $K_t(x,y)\to V^{-1}$ as $t\to\infty$. The heat trace is
$\Tr e^{t\Delta}=\int_XK_t(x,x)\,\dd\Vol(x)=\sum_{k\ge0}e^{-t\lambda_k}$.
\end{definition}

\begin{definition}[Spectral zeta function and finite part]\label{def:resp-zeta}
The positive spectral zeta function is
\[
\zeta_X(s)=\sum_{\lambda_k>0}\lambda_k^{-s},
\]
convergent for $\Re s>d/2$ and continued meromorphically. We write $\FP_{s=1}$ for the
constant term of the Laurent expansion at $s=1$, whether or not $\zeta_X$ has a pole there
(poles at $s=1$ can occur for $d=2$ and for even $d\ge4$), and $\Res_{s=1}\zeta_X$ for the
residue.
\end{definition}

\begin{definition}[Green function]\label{def:resp-green}
The mean-zero Green function of $X$ is the kernel $G_X$ of the inverse of $-\Delta$ on
mean-zero functions with mean zero in each variable; for $x\ne y$,
\[
G_X(x,y)=\int_0^\infty\bigl(K_t(x,y)-V^{-1}\bigr)\,\dd t,\qquad
-\Delta_xG_X(\cdot,y)=\delta_y-V^{-1},\quad\int_XG_X(x,y)\,\dd\Vol(x)=0.
\]
Formally $G_X(x,y)=\sum_{\lambda_k>0}\lambda_k^{-1}\varphi_k(x)\varphi_k(y)$ for an
orthonormal eigenbasis $(\varphi_k)$ of $-\Delta$.
\end{definition}

\begin{remark}[Graph units]\label{rem:resp-normwarn}
The quadratic Laguerre-graph convention of \cref{def:cov-graph} doubles
the matrix in \eqref{eq:resp-a-quad}. To express a physical graph pairing
in diffusive units, use $L^{2-d}A_{\rm phys}$ in \eqref{eq:resp-finite-green},
with the speed specified for the rescaled walk. Its inverse pairing is
$L^{d-2}$ times that for $A_{\rm phys}$. This rescaling of the form for
diffusive time is distinct from the dilation of a cost-gradient matrix
under a change of metric. We use \cref{def:resp-green} for the continuum
Green function.
\end{remark}

\paragraph{Example: a rectangular quadratic double cover.}
Let $D_0\to B_0$ be a rectangular flat double cover with nonzero deck
translation $a_0$. Write $F(LD_0)$ for the expected bipartite cost per
volume at unit intensity on the physical torus $LD_0$, and take
$L^d|B_0|$ integral. The quadratic comparison \eqref{quadratic:eq:central}
in fixed dimension $d\ge3$ reads
\[
 F(LD_0)-F(LB_0)=-2L^{2-d}G_{D_0}(0,a_0)+o(L^{2-d}).
\]
In each step of \eqref{eq:resp-cover} there is one independent pair and one
deck pair. The independent continuum pairing averages to zero by
Green centering. The deck contribution carries the tag multiplier $2$,
the doubled-convention Hessian factor $2$ at limiting density one, and
the count-to-volume factor $1/2$. Lifting the heat kernel
(\cref{lem:cov-fiber}) cancels the local heat coefficients and leaves
the separated Green entry. The quantitative passage from the graph
pairings to these continuum values is given in
\hyperref[proof:quadratic]{Appendix~\ref*{proof:quadratic}}.

% End sections/response

\clearpage
\setcounter{secnumdepth}{4}
\section{Recurrent planar theory and absolute expansions}\label{part:critical}

% Begin sections/planar
\subsection{Marked matching on closed surfaces}\label{sec:planar}

At unit site intensity on a surface the leading cost for fixed $p>1$
is of order $(\log n)^{p/2}$. The relative correction is of order
$(\log n)^{-1}$. To compute it, one must account for the response as
variance accumulates, together with the error made by passing from
the empirical allocation to a Gaussian current. The Bellman profile
and its relaxed shell correction describe the first part. Comparing
with quadratic matching on the same blocks controls the second.

On the unit square torus the direct unit-mark argument gives $B_p$
(\cref{thm:pla-unit-torus,sub:pla-torus-proof}). The surface argument
calibrates against the quadratic cost on the surface itself and
keeps the equal-weight and weighted block inputs in their respective
roles. The heat finite part $h_M$ carries the surface dependence.
The coarse Gaussian and shape terms carry $q^{p/2}$, with $q=1$ for
unit marks and $q=2$ for the bipartite mean
(\cref{thm:pla-unit-surface,thm:pla-main}).

\subsubsection{Setting and notation}\label{sub:pla-setting}

Let $m\equiv1$ or $m\sim\Exp(1)$ and put $q=\E m^2\in\{1,2\}$.
Let $(M,g)$ be a smooth closed connected surface of area one, let $n=L^2$ be an integer, and let $M_L=(M,L^2g)$.
Put
\[
 b^2=b_n^2=\frac{\log n}{4\pi}.
\]
For $n$ i.i.d.\ area-uniform sites $X_1,\dots,X_n$ and i.i.d.\ marks $m_1,\dots,m_n$ independent of the sites, give the atom at $X_i$ the mass $nm_i/\sum_jm_j$ in physical units (on $M_L$, which has area $n$).
The expected cost from the physical area measure $dA_L$ to this atomic measure, divided by $n$ and denoted $F_{p,m}$, is exactly
\[
 F_{p,m}=\beta_{n,p,m}=n^{p/2}\,\E W_{p,g}^p\Bigl(dA,\sum_i m_i\delta_{X_i}\Big/\sum_i m_i\Bigr),
\]
in the notation of \cref{sec:response}.
(The expectation is over sites and marks; for $m\equiv1$ this is the semi-discrete cost.)
We write $K_p$ for the Bellman constant, that is, the value $u(1,0)$ of the radial Bellman profile of \cref{proof:planar-s2}, and $a_p=pK_p/2$.
There $H(1,0)=pK_pI$, \eqref{planar:eq:hessian}, and $\sqrt{p-1}\,\E|X_1|^{p-2}=K_p$, \eqref{planar:eq:bellman-scalar-moment}; with $\det A(z)^{1/2}=(p/2)\sqrt{p-1}\,|z|^{p-2}$ this gives $\E\det A(X_1)^{1/2}=a_p$, the form in which (I2) below uses it.
We write
\[
 c_p^{\rm shape}=\frac1{2\pi}\log\frac{(p-1)^{1/4}+(p-1)^{-1/4}}2 ,
\]
and $\Gamma_p$ for the Gaussian shell correction, a time--frequency integral of the second-order spectral error along the Bellman diffusion, defined in \eqref{planar:eq:gaussian-Gamma}.
The same expression $\Gamma_p/(2\pi)$ is the coefficient in the closed-surface Gaussian expansion \eqref{surfaces:eq:sharp} of \cref{proof:surfaces-s4}, which identifies the surface shell defect with the torus one.
The constant $h_M$ is the heat finite part of the Green function of $M$,
\[
 h_M=\lim_{u\downarrow0}\Bigl[\sum_{\lambda_k>0}\frac{e^{-u\lambda_k}}{\lambda_k}-\frac1{4\pi}\log\frac1u\Bigr],
\]
where $0=\lambda_0<\lambda_1\le\cdots$ are the eigenvalues of $-\Delta_g$; this is the normalization of $h_A$ in \cref{thm:pla-reference} (flat case $A=I$ on $\T^2=\R^2/\Z^2$), and $h_{\T^2}$ is its value on the unit square torus.

We write $\beta^{\rm Xu}_{\rm sd}$ and $\beta^{\rm Xu}_{\rm bip}$ for the constants called $\beta_{\rm sd}$ and $\beta$ in Corollary~2 of \cite{Xu2026} (semi-discrete and bipartite, respectively), and $\beta^{\rm Xu}_m$ for the one belonging to the mark law $m$: $\beta^{\rm Xu}_m=\beta^{\rm Xu}_{\rm sd}$ if $m\equiv1$ and $\beta^{\rm Xu}_m=\beta^{\rm Xu}_{\rm bip}$ if $m\sim\Exp(1)$.
(The symbol $\beta_{n,p,m}$ is reserved for the normalized cost.)
Finally, $\mathcal C_{p,m}(t)$ will denote the cost of the coarse histogram problem defined in \cref{sub:pla-partitions}.

No graph or conductance is used in this section.
The quadratic cost enters only through the Monge--Amp\`ere/Kantorovich structure of the planar problem, so the factor-2 conductance conventions of \cref{sec:response} play no role here.
The symbol $D$ denotes $\sqrt{\det A}$ for a positive definite matrix $A$ (an area), $A(z)=D^2e_p(z)/2$ denotes the frozen Hessian matrix of the cost (not a graph Laplacian), and $e_p(z)=|z|^p$.

\subsubsection{Results}\label{sub:pla-statements}

\subparagraph{Direct square-torus expansion with unit marks.}
On $\T_L^2=(\R/L\Z)^2$ take $N=L^2\in\N$ independent uniform points $Y_1,\dots,Y_N$, put $\nu_L=\sum_i\delta_{Y_i}$ and
\begin{equation}\label{planar:eq:cost}
 F_p(L)=L^{-2}\E\OT_{d_{\T_L}^p}(\nu_L,dx),\qquad
 b_L^2=\frac{\log L}{2\pi}=\frac{\log N}{4\pi}.
\end{equation}
The cost is symmetric, so allocations may be described by the optimal map from Lebesgue measure to the cloud; every point has mass one and there are no random marks.
On the unit torus, with $\mu_N=N^{-1}\sum_i\delta_{Y_i/L}$, the equivalent identity is $F_p(L)=N^{p/2}\E W_p^p(dx,\mu_N)$.
For a unit-intensity Poisson process on $\T_L^2$ with $M$ points define the balanced cost
\begin{equation}\label{planar:eq:poisson}
 F_p^{\mathrm P}(L)=L^{-2}\E\OT_{d_{\T_L}^p}
 \Bigl(\sum_{i=1}^{M}\delta_{Y_i},\frac{M}{L^2}dx\Bigr),
\end{equation}
with value zero when $M=0$. Throughout, $\fint$ denotes integration divided by the volume of the domain.

\begin{theorem}[Unit marks on the square torus]\label{thm:pla-unit-torus}\label{planar:thm:matching}
For every fixed $1<p<\infty$,
\begin{equation}\label{planar:eq:target}
 F_p(L)=K_p b_L^p+B_p\,b_L^{p-2}+o(b_L^{p-2})\qquad(L\to\infty,\ L^2\in\N),
\end{equation}
where $K_p$ is the Bellman constant of \cref{proof:planar-s2} and
\[
 B_p=\frac{pK_p}{2}c_{\rm hist}+\frac{\Gamma_p}{2\pi}+\E H(A(X_1))\qquad\text{(this is \eqref{planar:eq:consolidated-B})}.
\]
Here $c_{\rm hist}$ is the constant in the expansion $G_2(L)=b_L^2+c_{\rm hist}+o(1)$ of the unit Gaussian histogram quadratic energy, $A(z)=D^2e_p(z)/2$ is the frozen Hessian matrix, $X_1$ is the terminal value of the Bellman diffusion, and $H(A)=B_2(A)-c_{\rm hist}(A)$, where $B_2(A)$ is the constant in $F_{2,A}(S)=\frac{\sqrt{\det A}}{2\pi}\log S+B_2(A)+o(1)$ (see \eqref{planar:eq:micro-xu-metric-input}, where it is given by Xu's Corollary~2 for unit marks) and $c_{\rm hist}(A)$ is the lattice/histogram finite part defined in \cref{planar:sec:micro-quadratic-reference}.
The same expansion holds for $F_p^{\mathrm P}(L)$ as $L\to\infty$.
\end{theorem}
The fixed-count proof is in \cref{sub:pla-torus-proof}. At $p=2$
the expansion follows directly from Xu's quadratic formula with
$K_2=a_2=1$ and $\Gamma_2=0$. The balanced Poisson case follows in
\cref{sub:pla-poisson-torus}.

\subparagraph{Calibration and marked expansion on closed surfaces.}
\begin{theorem}\label{thm:pla-main}\label{thm:pla-calibration}
Let $m\equiv1$ or $m\sim\Exp(1)$, $q=\E m^2$, $1<p<\infty$, and let
$(M,g)$ be a smooth closed connected surface of area one. As $n\to\infty$
through the integers,
\[
 \beta_{n,p,m}(M)=K_p\,\beta_{n,2,m}(M)^{p/2}
 +q^{p/2}\Bigl(\frac{\Gamma_p}{2\pi}+a_pc_p^{\rm shape}\Bigr)b_n^{p-2}
 +o(b_n^{p-2}).
\]
The quadratic expansion is
$\beta_{n,2,m}(M)=qb_n^2+\beta^{\rm Xu}_m+q\,h_M+o(1)$.
Consequently
\[
 \beta_{n,p,m}(M)=q^{p/2}K_p\,b_n^p
 +\bigl(C_{p,m}+q^{p/2}a_ph_M\bigr)b_n^{p-2}+o(b_n^{p-2}),
\]
where
\[
 C_{p,m}=a_p q^{(p-2)/2}\beta^{\rm Xu}_m
 +q^{p/2}\Bigl(\frac{\Gamma_p}{2\pi}+a_pc_p^{\rm shape}\Bigr).
\]
At $p=2$, $K_2=a_2=1$ and $\Gamma_2=c_2^{\rm shape}=0$.
In particular the quadratic spectral term for exponential marks carries
the factor $q=2$.
\end{theorem}
The quadratic expansion is Xu's formula in the normalization of
\cref{rem:pla-inputs}. The comparison with that expansion is proved in
\cref{sub:pla-calibration-proof} using the surface estimates of
\cref{sub:pla-surf}. The next-order coefficient at $p=1$ remains open.

\subparagraph{Closed surfaces with unit marks.}
Let $(M,g)$ be a smooth closed connected surface of area one, $\mu=dA$, $\mu_n$ the empirical measure of $n$ independent samples of $\mu$, $F_{p,M}(n)=n^{p/2}\E W_{p,g}^p(\mu,\mu_n)$ and $b_n^2=(\log n)/(4\pi)$ (for area $A$ use $g/A$ and multiply the result by $A^{p/2}$).

\begin{corollary}\label{thm:pla-unit-surface}
For each fixed $1<p<\infty$,
\begin{equation}\label{surfaces:eq:target}
 F_{p,M}(n)=K_p b_n^p+\bigl[B_p+a_p(h_M-h_{\T^2})\bigr]b_n^{p-2}+o(b_n^{p-2}),
 \qquad a_p=\frac{pK_p}{2},
\end{equation}
equivalently
\begin{equation}\label{surfaces:eq:renorm}
 F_{p,M}(n)=K_pF_{2,M}(n)^{p/2}+\bigl[B_p-a_pB_2(\T^2)\bigr]b_n^{p-2}+o(b_n^{p-2}).
\end{equation}
Here $B_p$ is the constant of \cref{thm:pla-unit-torus}, $\T^2$ is the unit square torus, and $h_M$ is the heat finite part of the inverse Laplacian in Xu's Corollary~2 \cite{Xu2026}; in particular \eqref{surfaces:eq:target} holds for $p=2$.
\end{corollary}
The specialization is proved in \cref{sub:pla-main-proof}.
The balanced Poisson case follows in \cref{sub:pla-poisson-surface}.

\begin{corollary}[Relative formula for two surfaces]\label{cor:pla-relative}
With the notation and laws of \cref{thm:pla-main}, for two smooth closed connected surfaces $M,M'$ of area one,
\[
 b_n^{2-p}\bigl(\beta_{n,p,m}(M)-\beta_{n,p,m}(M')\bigr)\longrightarrow q^{p/2}a_p\,(h_M-h_{M'})\qquad(n\to\infty).
\]
\end{corollary}

\begin{corollary}[Bipartite versus semi-discrete]\label{cor:pla-bipartite}
Write $S_{n,p}(M)=\beta_{n,p,1}(M)$ for the semi-discrete cost, and $B_{n,p}(M)=\beta_{n,p,\Exp}(M)$, which by the averaging identity \cref{thm:resp-xu} and the normalization \cref{prop:resp-normalization} is $n^{p/2}$ times the expected bipartite cost per pair on $(M,g)$ for the same exponent $p$ (equivalently, the expected cost per pair on $(M,ng)$).
With the notation and laws of \cref{thm:pla-main},
\[
 b_n^{2-p}\bigl(B_{n,p}(M)-2^{p/2}S_{n,p}(M)\bigr)\longrightarrow a_p\,2^{(p-2)/2}\bigl(\beta^{\rm Xu}_{\rm bip}-2\beta^{\rm Xu}_{\rm sd}\bigr),
\]
a limit independent of the surface $M$.
\end{corollary}

\begin{proposition}[Balanced Poisson variant]\label{prop:pla-poisson}
Let $N\sim\mathrm{Poi}(n)$ and let $u_k$ ($u_0=0$) be the expected probability cost $\E W_{p,g}^p(dA,\sum_{i\le k}m_i\delta_{X_i}/\sum_{i\le k}m_i)$ with $k$ marked sites.
The balanced Poisson model is the following: the physical area measure (on $M_L$, of area $n$) is rescaled to the realized total raw mass $R=\sum_{i\le N}m_i$ and the cost is multiplied by this total, normalized by $n$ as in \cref{sub:pla-setting}, with value zero when $N=0$; thus $\beta^{\rm P}_{n,p,m}(M)=n^{p/2-1}\E[R\,\tilde u]$ with $\tilde u$ the probability-normalized cost given the cloud. Since, given $N=k>0$, $R$ is independent of the normalized target and has mean $k$, $\beta^{\rm P}_{n,p,m}(M)=n^{p/2-1}\E[Nu_N]$.
With the notation and laws of \cref{thm:pla-main}, $\beta^{\rm P}_{n,p,m}(M)$ has the same expansion as $\beta_{n,p,m}(M)$ in \cref{thm:pla-main}.
\end{proposition}

\subsubsection{Analytic inputs and the uniform quadratic reference}\label{sub:pla-imports}

\begin{remark}[Analytic inputs for the planar expansion]\label{rem:pla-inputs}
The following estimates are used in the proof.
\begin{enumerate}[label=\textup{(I\arabic*)},leftmargin=*]
\item The surface Gaussian histogram expansion and its empirical
transfer are proved in \cref{proof:surfaces-s6,sub:pla-freezing}. A
deterministic change of the variance by a factor $c$ multiplies the
power and quadratic energies by $c^{p/2}$ and $c$, respectively.
\item The Gaussian histogram current in units of $b$ couples to $X_1$
at a polynomial rate in $L^p$ by the sharp trial and histogram
comparison of \cref{proof:surfaces-s3,proof:surfaces-s6}. In the
subquadratic covariance interpolation the coupling holds at fixed
spectral separation, uniformly in the interpolation and in the power
regularization. The radial moment identity
$\E\sqrt{\det A(X_1)}=a_p$ is
\eqref{planar:eq:bellman-scalar-moment} for $p>2$ and
\eqref{planar:eq:sub-negative} for $p<2$.
\item For $1<p<2$ the Gaussian small-ball bound with exponents
$\gamma,g>2-p$ is \eqref{surfaces:eq:hist-tail}. The physical cutoff
is retained in the negative moment used in \eqref{surfaces:eq:j-tail}.
\item The coarse compression is established in \cref{sub:pla-surf-coarse}.
The weighted gradient estimate is \eqref{surfaces:eq:weighted}.
The BV, contact and short-edge estimates and the background comparison
are proved for positive histograms in \cref{sub:pla-surf}, where the
variance and conditional moment bounds allow both mark laws.
\item The periodic Poisson test and primal and dual block repairs
are \cref{lem:pla-potential,lem:pla-repair}. The trace of the quadratic
histogram energy has the expansion
$G_{2,A}(u)=\frac{\sqrt{\det A}}{2\pi}\log u+c_{\rm hist}(A)+o(1)$,
uniformly on compact ellipticity classes, by
\cref{planar:sec:micro-quadratic-reference}.
\item Corollary~2 of \cite{Xu2026} applies to each fixed smooth closed
connected surface with the strictly positive smooth sampling density
$1$ relative to its unit-area volume. Multiplying its probability
cost by $n$ gives
\[
 F_{2,m}=qb^2+\beta^{\rm Xu}_m+q\,h_M+o(1)
\]
for unit masses and for the bipartite problem. For exponential marks
the latter applies to $F_{2,m}$ by Theorem~2 of \cite{Xu2026}, since the
normalized shares are Dirichlet and independent of the sites
(\cref{thm:resp-xu}). The same Corollary~2 applies to the coordinate
torus of metric $A$ with sampling density $1/\sqrt{\det A}$, in the
normalization of \eqref{planar:eq:micro-xu-metric-input}.
\end{enumerate}
\end{remark}

\begin{remark}[Xu estimates used in the uniform reference]\label{rem:pla-xu}
The following results of \cite{Xu2026}, in the forms in which they are used in the proof of \cref{thm:pla-reference} (constants uniform for the flat tori $\R^2/B\Z^2$ with $\lambda I\le A\le\Lambda I$); $\mathcal D_0$, $Z$, $S_t$, $E$, $\ell$, $r$, $\delta$ are as defined in that proof.
\begin{itemize}[leftmargin=*]
\item \emph{Concentration lemma and Lemma~B.3} (density and integrated Green-Hessian kernels): for kernels with sup norm and squared $L^2$ norm $\le C/t$ and Lipschitz constant $\le Ct^{-3/2}$, with $\delta=C_N\sqrt{\log(en)/(nt)}$ and a net of mesh $c\delta t^{3/2}$, the failure probability is $O_N(n^{-N})$ for both mass laws.
\item \emph{Lemma~B.2} (deterministic source comparison) and the \emph{rough bound} $n\E W_{2,A}^2(\mu,\nu_n)\le C\log(en)$ (Xu's square/torus bound), which together give \eqref{eq:pla-ref-source}.
\item \emph{Lemma~C.1}: on $E=\{\|S_t\nu_n-1\|_\infty\le\delta\}$ the maximal displacement $L_{\max}$ satisfies $L_{\max}^4\le Ct$ (given $\mathcal D_0\le Ct$ and the lower bound on ball volumes).
\item \emph{Lemma~C.3}: for the normalized optimal potential $\phi$, if $n\E\|\nu_n-S_t\nu_n\|_{-2}^2\le C\sqrt t$ then $n\E[\|\phi\|_2^2\mathbf1_E]\le C\delta^2\log(en)$.
\item \emph{Lemma~C.4}: $0\le\E(Z-n\mathcal D_0)\le C\sqrt{r/\ell}\,\log(en)$ for the cutoff width $r$, given square Poincar\'e constants $O(\ell^2)$, reflected heat displacement $O(s)$, Neumann resolvent diagonal $O(\log(en))$ and support mass $\kappa\le Cr/\ell$.
\item \emph{Xu's cell calculation and Theorem~4} (square smoothing cost): $\E Z=D'\,\E d^Q_K(t/\ell^2)$ with $K\sim\mathrm{Bin}(n,\ell^2/D')$, $d^Q_k$ the unit-square smoothing cost; on $K\asymp n\ell^2$ (so $Kt/\ell^2\asymp n^{1/6}$) the hypotheses of Theorem~4 hold uniformly and its error, averaged over these counts, is $O(\ell\log(en))$, with square constant $\kappa_m$, for both mass laws.
\end{itemize}
The proof in \cref{sub:pla-reference-proof} verifies the hypotheses of
these estimates on the rounded tori. In particular the cells in the
smoothing comparison are Euclidean squares, and the ambient metric
eigenvalues, shortest periods and local ball-volume bounds are uniform.
\end{remark}

\begin{theorem}[Uniform quadratic reference on flat tori]\label{thm:pla-reference}
Fix $0<\lambda\le\Lambda<\infty$.
Let $\lambda I\le A\le\Lambda I$ and $D=\sqrt{\det A}$.
On $\T^2=\R^2/\Z^2$ let $\mu$ be the uniform probability measure and use the squared distance $c_A(x,y)=\min_{z\in\Z^2}(x-y+z)^TA(x-y+z)$.
Let $\nu_n=\sum_{i=1}^nw_i\delta_{X_i}$, where the $X_i$ are independent with law $\mu$ and, independently, either $w_i=1/n$ or $(w_i)$ has the Dirichlet$(1,\dots,1)$ law.
Put $q=1$ in the first case and $q=2$ in the second.
Then, for constants $\beta^{\rm ref}_m$ depending only on the mass law ($\beta^{\rm ref}_m=\kappa_m+q\log2/(4\pi)$ in the proof; their identification with the constants $\beta^{\rm Xu}_m$ of Corollary~2 of \cite{Xu2026} is not part of this theorem, see \cref{cor:pla-ref-id}),
\begin{equation}\label{eq:pla-ref-main}
 n\E W_{2,A}^2(\mu,\nu_n)=\frac{qD}{4\pi}\log n+D\beta^{\rm ref}_m+q\Bigl(h_A-\frac D{4\pi}\log D\Bigr)+O_{\lambda,\Lambda}\bigl(n^{-1/180}\log(en)\bigr),
\end{equation}
where
\[
 h_A=\lim_{u\downarrow0}\Bigl[\sum_{\xi\in2\pi\Z^2\setminus\{0\}}\frac{e^{-u\xi^TA^{-1}\xi}}{\xi^TA^{-1}\xi}-\frac D{4\pi}\log\frac1u\Bigr].
\]
The implicit constant is uniform in $A$ and $n\ge2$.
\end{theorem}
The proof gives compact-family uniformity by applying the fixed-square and deterministic estimates of \cref{rem:pla-xu} after rounding the period lattice. The identification of $\beta^{\rm ref}_m=\kappa_m+q\log2/(4\pi)$ with Xu's constants $\beta^{\rm Xu}_m$ is derived at $A=I$ in \cref{cor:pla-ref-id}.

\begin{remark}[Scope]\label{rem:pla-scope}
All results hold for $p>1$; the case $p=1$ and $p<1$ are outside this section (see \cref{sec:outlook}).
The proofs treat only the two mark laws $m\equiv1$ and $m\sim\Exp(1)$.
For other laws the total mass and the normalized shares need not be independent, and the conditional Dirichlet structure used in \cref{sub:pla-conditional} is lost.
\end{remark}

\subsubsection{Scales and units}\label{sub:pla-partitions}

Throughout \cref{sec:pla-gaussian,sec:pla-machinery,sec:pla-compare,sec:pla-verify,sec:pla-assembly,sec:pla-poisson} we use the following nested partitions and scales (this is the one place where they are defined).
Parent cells have diameter $O(t)$ and area comparable to $t^2$, and the enlarged blocks have diameter $O(S)$, where
\[
 t\asymp b^{\mathsf K},\qquad S/t\asymp(\log t)^{\varsigma},\qquad \Ls=\log S\asymp\log b.
\]
(The exponents $\mathsf K$ and $\varsigma$ are fixed and chosen large in the course of the proof.)
On good enlarged blocks $B$, exact area coordinates give a square of side $S_B\asymp S$ divided into $M_0^2$ squares of side $t_B=S_B/M_0\asymp t$, with $M_0\asymp\Ls^{\varsigma}$.
Their metric differs from the identity by $O(S/L)$, orthonormal frames have derivatives $O(L^{-1})$, the seam fraction is $O(S/L)$, and seam parents still have the area and diameter bounds.
Let $\mathfrak m_t,\mathfrak m_S$ be the histogram densities (the normalized atomic masses of parents of side $t$, resp.\ $S$, with respect to physical area), and let $\mathcal C_{p,m}(t)$ be the expected normalized cost from the physical area to $\mathfrak m_t\,dA_L$.
All spatial expectations below use normalized physical area or the corresponding normalized plan mass.
On the flat torus $\T_L^2$ the partitions are the square grids, with no seams and no metric correction: $M=\lceil(\log b)^m\rceil$, $n_S=\lfloor L/(Mb^{\mathsf K})\rfloor$, $S=L/n_S$, $t=S/M$ (so $S/t=M$, $\varsigma=m$) and $\Ls=\log S\asymp\log b$; the enlarged blocks are squares of side $S$ and the parents are squares of side $t$.
Given the enlarged counts, the points of an enlarged block are i.i.d.\ uniform; if its intensity $\rho_B=n_B/S^2$ lies in $[\frac12,2]$ the coordinates are rescaled by $\sqrt{\rho_B}$ to the unit-intensity model of side $\sqrt{\rho_B}S$ and mesh $\sqrt{\rho_B}t$, which multiplies quadratic costs and block areas by the same factor.
Use the simultaneous density and count events of
\cref{sub:pla-conditional}. In particular $\|\mathfrak m_t-1\|_\infty
\le C_N b/t$ and on each enlarged block $|\rho_B-1|+|M_B/|B|-1|
\le C_N b/S$. The failure probabilities are $O(L^{-N})$ for each
prescribed $N$ by choosing $C_N$ large enough.

\subsubsection{Architecture of the proof}\label{sub:pla-plan}

The two expansion proofs start from the same coarse and microscopic decomposition.
Let $\nu$ denote the atomic measure of the sites with their weights, $F$ its expected normalized cost from the area measure, and $\mathcal C(t)$ the expected normalized cost of the \emph{coarse} problem, from the area measure to the histogram $\mathfrak m_t\,dA_L$ of $\nu$ on the parents of side $t$ (\cref{sub:pla-partitions}).
The proof splits $F=\mathcal C(t)+(F-\mathcal C(t))$.
The coarse cost is a Gaussian divergence problem to relative precision $o(b^{-2})$, with the Bellman profile and the shell correction $\Gamma_p$; the residual $F-\mathcal C(t)$ is a microscopic transport problem whose cost is, to the same additive precision, that of a quadratic reference problem in which the geometry enters through frozen Hessian matrices $A(z)=D^2e_p(z)/2$.
\Cref{sec:pla-gaussian} derives the coarse expansion, including the
relaxed shell term. \Cref{sec:pla-machinery} supplies the periodic
block repair and the quadratic reference. The nonlinear residual
comparison of \cref{sec:pla-compare} uses the flat and curved
verifications of \cref{sub:pla-flat,sub:pla-surf}.

\subparagraph{Square torus.}
The direct proof in \cref{sub:pla-torus-proof} cancels the logarithmic
term by Gaussian refinement for $p>2$ and uses the limiting block
coefficient for $1<p<2$. Its block expansion is the equal-weight
reference \eqref{planar:eq:micro-reference-expansion}. The quadratic
case uses Xu's formula.
The identification \eqref{eq:pla-torus-calibration} then expresses
the resulting $B_p$ in the constants of the surface calibration.

\subparagraph{Closed surfaces.}
The comparison in \cref{sub:pla-calibration-proof} subtracts the
$p=2$ residual on the same partition. The logarithmic block terms
cancel, leaving the shape contribution and the heat finite part
in the calibration. The weighted reference \cref{thm:pla-reference}
applies to both laws. For unit marks the equal-weight rounded-lattice
reference of \cref{planar:sec:micro-quadratic-reference} gives a separate
route to the residual. The constants agree by \cref{cor:pla-ref-id}.
\Cref{sub:pla-main-proof} gives the absolute expansions and comparisons.
\Cref{sec:pla-poisson} supplies the balanced Poisson transfer.

% End sections/planar

% Begin sections/planar_gaussian
\subsection{Bellman profile and the Gaussian coarse expansion}\label{sec:pla-gaussian}

The Bellman profile gives the leading constant. The relaxed shell
problem \eqref{planar:eq:gaussian-Gamma} gives the next coefficient,
with separate small-current estimates for $1<p<2$ in
\cref{planar:sec:subquadratic}. The surface calculation identifies the
same sharp Gaussian coefficient in \eqref{surfaces:eq:sharp}.
These are the coarse terms used in \cref{sec:pla-assembly}.

\subsubsection{Convexity of the power cost}\label{sub:pla-convex}

All divergence-energy comparisons of this part of the paper use the following elementary inequality for the Bregman divergence $D_{e_p}(x,y)=e_p(y)-e_p(x)-De_p(x)\cdot(y-x)$ of $e_p(z)=|z|^p$ on $\R^2$ (with $D_{e_p}(0,y)=|y|^p$). Throughout the planar theory the divergence is the two-point function $D_{e_p}(x,y)$; an increment $v$ at a base point $x$ is written $D_{e_p}(x,x+v)=e_p(x+v)-e_p(x)-De_p(x)\cdot v$, and no other convention is used.
\begin{planarlemma}[Uniform and weighted convexity]\label{lem:pla-convex}
Let $1<p<\infty$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $p\ge2$, $D_{e_p}(x,y)\ge c_p|y-x|^p$.
For $1<p<2$, $D_{e_p}(x,y)\ge c_p\,(|x|+|y|)^{p-2}|y-x|^2$ (the right side is read as $c_p|y|^p$ if $x=0$).
\item Let $(\Omega,\mu)$ be a probability space and $X,Y:\Omega\to\R^2$ with $\int|X|^p+|Y|^p\,d\mu\le\Lambda^p$. If $p\ge2$ then $\|Y-X\|_{L^p(\mu)}^p\le C_p\int D_{e_p}(X,Y)\,d\mu$. If $1<p<2$ then
\[
 \|Y-X\|_{L^p(\mu)}\le C_p\Bigl(\int D_{e_p}(X,Y)\,d\mu\Bigr)^{1/2}\Lambda^{(2-p)/2}.
\]
\item If $J$ minimizes $\int|J|^p$ among fields with $\diver J=f$ (periodic, or on a closed surface) and $J'$ is any field with $\diver J'=f$ and $\int|J'|^p<\infty$, then $\int De_p(J)\cdot(J'-J)=0$ and the gap $\int(|J'|^p-|J|^p)$ equals $\int D_{e_p}(J,J')$.
Hence the gap controls $\|J'-J\|_{L^p}$ as in \textup{(b)}, with $\Lambda$ a bound for the $L^p$ norms of $J,J'$.
\end{enumerate}
\end{planarlemma}
\begin{proof}
(a) For $p\ge2$ this is the standard monotonicity inequality $(|v|^{p-2}v-|w|^{p-2}w)\cdot(v-w)\ge2^{2-p}|v-w|^p$ integrated along the segment from $x$ to $y$.
For $1<p<2$ the Hessian satisfies $D^2e_p(z)\ge p(p-1)|z|^{p-2}I$, and $D_{e_p}(x,y)=\int_0^1(1-s)D^2e_p(x+s(y-x))[y-x,y-x]\,ds$; since $|x+s(y-x)|\le|x|+|y|$ and $p-2<0$, the integrand is at least $p(p-1)(|x|+|y|)^{p-2}|y-x|^2(1-s)$.
(b) For $p\ge2$ integrate (a). For $p<2$ write $|Y-X|^p=[(|X|+|Y|)^{p-2}|Y-X|^2]^{p/2}(|X|+|Y|)^{p(2-p)/2}$ and apply H\"older's inequality with exponents $2/p$ and $2/(2-p)$.
(c) $J'-J$ has zero divergence and $De_p(J)$ is a gradient, so the pairing vanishes; the identity is the definition of $D_{e_p}$.
\end{proof}
The applications to the regularized integrand $e_{p,\epsilon}$ and to the extra weights of \cref{planar:sec:sub-hist} are proved separately.

\subsubsection{Bellman profile}\label{proof:planar-s2}
\label{planar:sec:bellman-profile}
The radial Bellman profile satisfies
\[
 \partial_r u=\tfrac12\sqrt{\det D_z^2u},\quad u(0,z)=|z|^p,
 \quad u(r,z)=r^{p/2}u(1,z/\sqrt r).
\]
Set $K_p=u(1,0)$, $H=D_z^2u$, $\Pi=D_zu$, and
$G=\sqrt{\det H}\,H^{-1}$. Radial symmetry, scaling, and the equation give
\begin{equation}\label{planar:eq:hessian}
 H(1,0)=pK_p I.
\end{equation}
The profile is constructed in \cite[Appendix A.2]{AGGT}. Let $X_s$
start at zero and have instantaneous covariance $\tfrac12G(1-s,X_s)$,
where the index $s$ is elapsed variance time. The covariance is uniformly
bounded and uniformly positive definite. The diffusion exists uniquely
on each strip $s\le1-\epsilon$ by smoothness of the coefficients there,
and the martingale has a continuous extension to $s=1$. Its law is
rotation invariant, and it has moments of every finite order. Write
$\rho=|X_1|$. For $p>2$ the following identity follows directly.
Section~\ref{planar:sec:sub-moment} proves it for $1<p<2$.

\begin{equation}\label{planar:eq:bellman-scalar-moment}
 \sqrt{p-1}\,\E\rho^{p-2}=K_p .
\end{equation}
Indeed, $U=\partial_r u$ solves
$\partial_r U=\tfrac14 G:D^2U$ for $r>0$, so $U(1-s,X_s)$ is a
martingale on every positive remaining time strip. The radial ODE gives
$U(r,z)\lesssim_p(\sqrt r+|z|)^{p-2}$ and
$U(0+,z)=\tfrac p2\sqrt{p-1}|z|^{p-2}$. At zero the latter limit
follows from the same bound. The diffusion moment bounds give uniform
integrability, and $U(1,0)=pK_p/2$ by scaling.

\subsubsection{Coarse histograms}\label{proof:planar-s3}
Write $m_r$ for the count density on squares of side $r$, and put
\[
 C_p(r)=L^{-2}\E\OT_{d_{\T_L}^p}(dx,m_r\,dx),\qquad
 E_p(f)=\min_{\Div J=f}\fint_{\T_L^2}|J|^p .
\]
All currents are periodic and their means are free. For the coarse
mesh $t$, write $b=b_L$, $a^2=\log(L/t)/(2\pi)$, and suppose
$t/b^3\to\infty$, $t\le L^{1-\sigma}$ for a fixed $\sigma>0$.

\paragraph{Transport and divergence energies}
\label{planar:sec:histogram-refinement}
If $\|m-1\|_\infty\le d<1$, the dynamic transport formula gives
\[
 (1+d)^{1-p}E_p(m-1)\le L^{-2}\OT_{d_{\T_L}^p}(dx,m\,dx)
       \le(1-d)^{1-p}E_p(m-1).
\]
For the upper bound use the path $1+t(m-1)$ with flux $-J_{m-1}$.
For the lower bound use an optimal displacement interpolation with
density $\rho_t$ and velocity $v_t$. On the flat torus the Jacobian
interpolation inequality along $p$-Wasserstein geodesics
\cite[Theorem 3.13 and Lemma 3.14]{Kell} gives $\rho_t\le1+d$. The field
$-\int_0^1\rho_tv_t\,dt$ has the prescribed divergence. Jensen in time
and $\rho_t^p\le(1+d)^{p-1}\rho_t$ give the bound.

For each $N_0<\infty$, binomial concentration and a union bound give
$\|m_t-1\|_\infty\le C_{N_0}b/t$ except with probability
$O(L^{-N_0})$. The transport and flux energies admit polynomial bounds
in $L$ on the complement. For the flux one can integrate the discrepancy
minus its row average along each row, then integrate the row average
in the other coordinate. The expected transport energy is $O_p(b^p)$
by conditional Jensen and the planar bipartite upper bound in \cite{AGGT}
(Jensen also gives the one-cloud upper bound). It follows that
\begin{equation}\label{planar:eq:transport-flux}
 |C_p(t)-\E E_p(m_t-1)|\le C_p b^{p+1}/t+O_p(L^{-1})
 =o(b^{p-2}).
\end{equation}

% On the flat torus one can also obtain the interpolation density bound
% by regularizing the radial cost as in \cref{planar:sec:coarse-bv}.
% The interpolating map is injective modulo the period by two-point
% cyclic monotonicity and strict convexity. Apply the area formula to
% its Lipschitz pieces and determinant-root concavity to the two
% positive eigenvalues of the derivative of the optimal map. Then
% pass to the original cost by stability of the optimal couplings.

\paragraph{Gaussian replacement}
\label{planar:sec:super-endpoints}
For integer $m$, put
\[
 G_p(m)=\E\min_{\Div J=P_1\xi-\fint\xi}\fint_{\T_m^2}|J|^p ,
\]
where $\xi$ is standard white noise on $\T_m^2$ and $P_1$ is
averaging on unit squares. Its spatial mean is the pairing with the
constant function divided by area.

In this notation
\begin{equation}\label{planar:eq:coarse-gaussian-precision}
 C_p(t)=G_p(L/t)+o(b^{p-2}).
\end{equation}
The current comparison below is also needed for the coarse moment in the microscopic problem; it is the following lemma, which is stated once for the flat torus and for closed surfaces, for both mark laws and for fixed and Poisson sample sizes.

\begin{planarlemma}[Gaussian coupling of the histogram source]\label{lem:pla-gcoupling}
Let $X$ be the flat torus $\T_L^2$ or a closed surface $M_L=(M,L^2g)$ of area $n=L^2$, $b^2=\log n/(4\pi)$, and let $b^3\le t\le L^{1-\sigma}$ ($\sigma>0$ fixed).
Let $X$ be partitioned into cells $C$ of diameter $O(t)$ and area comparable to $t^2$ (the partitions of \cref{sub:pla-partitions} qualify).
Let $q\in\{1,2\}$ and let the sample consist of i.i.d.\ area-uniform sites with i.i.d.\ marks independent of the sites, $m\equiv1$ if $q=1$ and $m\sim\Exp(1)$ if $q=2$, either $n$ in number (fixed size) or $N$ in number, $N$ Poisson of mean $n$ independent of the list (Poisson size; zero cost if $N=0$).
Let $\mathfrak m_t$ be the histogram density of the sample (the total mass of a cell divided by its area, normalized by the raw total to total mass $n$), let $\xi$ be standard white noise on $X$ and $P_t\xi$ its average over the cells.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every fixed $r\ge2$ there are $c_r>0$ and a coupling of the sample with $\xi$, and a current $e$, with $\diver e=(\mathfrak m_t-1)-\sqrt q\,(P_t\xi-\fint\xi)$ and
\[
 \|e\|_{L^r(\Omega\times dA/n)}\le C_r\,b\,(t^{-1}+L^{-c_r}).
\]
\item Let $1<p<\infty$, let $J,J'$ minimize $\fint|J|^p$ under $\diver J=f$, resp.\ $\diver J=f'$, let $\diver e=f-f'$ with $\|e\|_{L^p}\le\epsilon b$, $\epsilon\le1$, and let $J,J'$ have annealed $L^p$ norms at most $\Lambda b$. Then
\[
 \bigl|\E\fint|J|^p-\E\fint|J'|^p\bigr|\le C_{p,\Lambda}\,b^p\epsilon,\qquad
 \|(J-J')/b\|_{L^p}\le C_{p,\Lambda}\,\epsilon^{\min(1/p,\,1/2)}.
\]
\end{enumerate}
In particular, with $f=\mathfrak m_t-1$, $f'=\sqrt q(P_t\xi-\fint\xi)$ and $\epsilon=t^{-1}+L^{-c}$, the normalized energies differ by $O(\epsilon)$ and the normalized minimizing currents by $O(\epsilon^{\min(1/p,1/2)})$ in annealed $L^p$.
\end{planarlemma}
The coupling and trial-gap argument applies to the marked surface, the unit-mark surface and the flat torus, using Bobkov's central limit theorem. The conditional Dirichlet structure and one-cell Bernstein bound of the marked case are not needed here.
\begin{proof}
(a) Use the physical inverse-gradient kernel $K_x(y)=\nabla_x\Delta^{-1}(x,y)$, with sign changed if needed to give the divergence of the source.
It has size $C/d(x,y)$ and first derivative in $y$ of size $C/d(x,y)^2$ (the fixed Green function of a surface, or the periodic one on the torus, under scaling); its averages over a cell have supremum $C/t$, and their squared integral is $O(1+b^2)$ (near the pole integrate the inverse-square gradient from $t$ to the diameter, and use the bound $C/t$ for the average inside $O(t)$).
Raw compound Poisson masses in the cells are independent of one another, with mean $|C|$ and variance $q|C|$.
For a fixed $r\ge2$ split each cell variable into $\lceil|C|\rceil$ independent identically distributed increments with rates in $[1/2,1]$; the moments of any fixed order of these increments are uniformly bounded, and the centered increments have variance uniformly positive.
Bobkov's theorem \cite[Theorem~1.1]{Bobkov} gives a coupling of the standardized centered variable with the standard Gaussian at $L^r$ distance $O_r(|C|^{-1/2})$.
Couple independently across cells; errors are centered, and the coefficients in the linear correction, $\sqrt{|C|}\fint_CK_x$, have squared sum $O(b^2)$.
Rosenthal's inequality \cite{Rosenthal} (using comparable areas) gives an annealed $L^r$ current error $O_r(b/t)$; removal of the constant mode changes no current.

For fixed and Poisson sample sizes, couple by the common i.i.d.\ marked list, independent of the Poisson count.
Given the count difference $k$, the kernel contributions of the extra entries are centered independent sums, and Rosenthal's inequality, the squared integral bound and the maximum kernel average give $L^r$ error at most
\[
 C_r\bigl\{(k/L^2)^{1/2}b+(k/L^2)^{1/r}t^{-(1-2/r)}b^{2/r}\bigr\}.
\]
Poisson count moments give $O(bL^{-c_r})$ after averaging.
Normalize by the raw totals divided by $L^2$, which are $1+O_{N_0}(b/L)$ except with probability $O(L^{-N_0})$ (exponential concentration, or the Poisson concentration for unit marks; for fixed-size unit marks the total is exactly $n$).
Centered raw linear currents have annealed high moments $O_r(b)$ by Rosenthal; on the exceptional event use these higher moments for the raw currents and the deterministic volume/density bound for the normalized samples.
A Poisson sample of zero count is assigned zero normalized cost and a constant source density for current comparison.
Thus the coupling to $\sqrt q$ times the unit Gaussian histogram has linear feasible difference $O_r(b(t^{-1}+L^{-c_r}))$; taking $r\ge2$ this suffices also for $p<2$.

(b) The field $J'+e$ is feasible for $f$ and $J-e$ for $f'$, so $\|J\|_p\le\|J'\|_p+\|e\|_p$ and symmetrically, and $|\E\fint|J'+e|^p-\E\fint|J'|^p|\le p\|\,|J'|+|e|\,\|_p^{p-1}\|e\|_p\le C_{p,\Lambda}b^p\epsilon$.
This gives the energy statement and shows that the gap of the trial $J'+e$ over the minimizer $J$ is at most $C_{p,\Lambda}b^p\epsilon$.
By \cref{lem:pla-convex}(b),(c), $\|(J'+e-J)/b\|_{L^p}\le C_{p,\Lambda}\epsilon^{\min(1/p,1/2)}$, and $\|e/b\|_p\le\epsilon$.
\end{proof}

By \cref{lem:pla-gcoupling} with $X=\T_L^2$, $q=1$ (note $a\asymp b$ since $t\le L^{1-\sigma}$), the histogram and Gaussian minimizers differ in energy by $O_p(a^p(t^{-1}+L^{-c_p}))$, which with \eqref{planar:eq:transport-flux} implies \eqref{planar:eq:coarse-gaussian-precision}.
Here rescaling by $t$ sends the centered projected white noise to the unit-mesh version on $\T_{L/t}^2$ and preserves the normalized divergence energy.
Moreover, the same lemma gives
\begin{equation}\label{planar:eq:coarse-current-coupling}
 \left\|(J_{m_t-1}-J_t^{\rm G})/a\right\|_{L^p(\Omega\times dx/L^2)}
 \le C_p(t^{-1}+L^{-c_p})^{\min(1/p,1/2)},
\end{equation}
which for $p\ge2$ is the exponent $1/p$.
\subparagraph{One-point law.}\label{planar:sec:freezing}
For $U$ uniform on the torus and independent,
\begin{equation}\label{planar:eq:histogram-point-law}
 J_{m_t-1}(U)/a\ \Rightarrow\ X_1,\qquad
 \E\fint|J_{m_t-1}/a|^p\longrightarrow K_p ,
\end{equation}
where $X_1$ is the terminal optimizer of the unit-time Bellman problem.
The Gaussian histogram is the projection of a single white noise
onto the cell constants, with the spatial mean removed. At the level
of its linear current it differs by $O_p(1)$ in annealed $L^p$ from
that same white noise smoothed at length $t$ by a compact smooth
unit-mass mollifier. Indeed the difference of the two kernels in the
white-noise variable has squared integral $O(1)$ uniformly in $x$:
use $C/t$ near the pole and $Ct/d(x,y)^2$ away from it. The smoothed
and sharp Fourier cutoffs at frequency $1/t$ differ by $O_p(1)$ as
well: in Plancherel the multiplier difference is $O(t|k|)$ for
$|k|\le 1/t$ and its smoothed part decays rapidly outside, against
$L^{-2}|k|^{-2}$ on the physical frequency lattice. Gaussian moments
give the $L^p$ claim. Upon scaling to the unit torus the sharp cutoff
has order $L/t$ and linear-current variance $a^2+O(1)$.

For the sharp Gaussian optimizer in units of its linear-current
standard deviation, \eqref{planar:eq:sharp-terminal-law} below gives the law of
$X_1$ and convergence of the $p$-energy. Adding the difference of the
linear currents transfers the sharp Gaussian optimizer to either
histogram constraint at annealed $L^p$ cost $o(a)$. Testing in both
directions gives the energy convergence in \eqref{planar:eq:histogram-point-law}.
The transferred optimizer differs from the histogram minimizer by
$o(a)$ in the same norm, by uniform convexity. This gives the one-point law.

\paragraph{Refinement of the divergence energy}
\label{planar:sec:multiscale-block}
Let $t\asymp b_L^K$ for fixed $K>3$ and take a nested finer square mesh
of side $\ell$ bounded above and away from zero. In this refinement and its consequence below, assume $p\ge2$. Write
$\mathcal G_p(L,r)=\E E_p(m_r-1)$, $a^2=\log(L/t)/(2\pi)$ and
$j=J_{m_t-1}/a$. Then
\begin{equation}\label{planar:eq:block-refinement}
 \frac{{\cal G}_p(L,\ell)-{\cal G}_p(L,t)}{a^{p-2}}
 =\frac{p\sqrt{p-1}}{4\pi}\log(t/\ell)\,
                 \E\fint |j|^{p-2}+o(1).
\end{equation}
The same formula holds for Gaussian projected sources with their own
coarse current. For $1<p<2$ the empirical formula is false: if each
parent contains exactly its expected number of points, an event of positive
probability for suitable dyadic meshes, then $m_t=1$ and the coarse current
vanishes, so the negative moment on the right is infinite while both energies
on the left are finite. The truncated version below allows this event.
\subparagraph{Planar flux regularity.}
We use the following estimate for both $h(z)=|z|^p$ and the Bellman
integrand $h(z)=u(r,z)$ with fixed $r>0$. Let $J$ minimize $\fint h(J)$
subject to $\Div J=f$ with $f$ bounded. For some $q_p>2$ depending
only on the Hessian condition-number bound,
\begin{equation}\label{planar:eq:all-p-flux-gradient}
 \|\nabla J\|_{L^q}\le C_p\|f\|_{L^q},\qquad 2\le q\le q_p
\end{equation}
in normalized spatial norms. For a smooth solution with positive
Hessian $H=D^2h(J)$, $H\nabla J$ is symmetric because $Dh(J)$ is a
gradient. In coordinates diagonalizing $H$, the off-diagonal
entries satisfy $H_{11}\partial_2J_1=H_{22}\partial_1J_2$. Thus
\[
 |\operatorname{curl}J|\le k_p
    |(\partial_1J_1-\partial_2J_2,\ \partial_1J_2+\partial_2J_1)|,
 \qquad k_p<1 .
\]
The norm of the pair on the right is rotation invariant. The Fourier
multiplier sending $(\Div J,\operatorname{curl}J)$ to that pair is
orthogonal at each nonzero frequency. It is bounded on $L^q$, with
operator norm tending to one as $q\downarrow2$ by interpolation.
Writing the input as $(f,0)+(0,\operatorname{curl}J)$ and absorbing
the curl yields an $L^q$ bound on the pair. The same Fourier multipliers
then bound the full derivative and give \eqref{planar:eq:all-p-flux-gradient}.

Here is an approximation giving the estimate for the minimizing
currents. For the power cost first replace it by
$(|z|^2+\varepsilon^2)^{p/2}-\varepsilon^p$. For either radial integrand
write $v(R)$ for the radial derivative at radius $R$. To bound the Hessian
globally, continue the ratio $Rv'(R)/v(R)$ smoothly to one beyond a
large radius and integrate this logarithmic derivative. The continued
ratio lies between $\alpha=\min(1,p-1)$ and $\max(1,p-1)$, by the radial profile estimate in
\cite[Lemma A.1]{AGGT} or by the formula for the regularized power.
The result is smooth and uniformly convex with bounded Hessian for
each regularization, and agrees with the given profile up to the cutoff.
Subtract its value at zero. The radial derivative at radius one is bounded below uniformly for
$0<r\le1$ and $0<\varepsilon<1$. Integrating the lower bound $\alpha$
on the logarithmic derivative gives the uniform coercivity
$h(z)\ge c_p|z|^{1+\alpha}-C_p$.
First take smooth mean-zero approximations of $f$. For each
regularization the scalar equation
$\Div (Dh)^{-1}(\nabla v_0)=f$ is uniformly elliptic. With smooth
data, difference quotients and the linear divergence-form H\"older
estimate give H\"older continuity of the first derivatives of $v_0$.
Schauder estimates then give smoothness. The resulting current is the
unique minimizer by convexity and first variation.

By comparison with $\nabla\Delta^{-1}f$, the regularized currents are
bounded in $L^{\min(p,2)}$ for fixed bounded $f$ and fixed torus. Indeed the
linear trials for smoothed $f$ are bounded by convolution with the
integrable gradient of the periodic Green kernel. Estimate
\eqref{planar:eq:all-p-flux-gradient} and Morrey's inequality now give
compactness in $C$ for the currents, independently of the
regularizations. The pointwise constitutive relation passes to the
limit by local uniform convergence of the first derivatives of the
integrands. The limiting field has divergence $f$ and $Dh(J)$ is a
periodic gradient. It is therefore the exact minimizer, and weak lower
semicontinuity gives \eqref{planar:eq:all-p-flux-gradient}. For smooth $f$
at $r>0$, boundedness of $J$ lets us choose the Hessian cutoff above its
range. The exact solution is therefore smooth.

For either coarse source, $\E\fint|f|^2\le t^{-2}$. The linear feasible
current and the kernel estimates in Section~\ref{planar:sec:freezing} give
$\E\fint |j|^p\le C_p$ (or use the leading energy bounds there).
In particular
\[
 \E\fint|\nabla j|^2\le C_p/(a^2t^2).
\]
For each parent $B$ put $z_B=\fint_Bj$. For $M\ge8$ let $MB$ be its
concentric enlargement, using periodic lifts. Poincar\'e on $MB$ and
comparison of its average with that on $B$ give
\[
 \int_{MB}|j-z_B|^2\le C M^4t^2\int_{MB}|\nabla j|^2.
\]
Since the enlarged parents have overlap at most $CM^2$,
\begin{equation}\label{planar:eq:block-exception}
 \E L^{-2}|\mathcal B|\le C_pM^6/(a^2\epsilon^2),\qquad
 \mathcal B=\bigcup_B\{x\in MB:|j(x)-z_B|>\epsilon\}.
\end{equation}
This controls an exceptional volume, rather than connected component
diameters or capacities.

\subparagraph{Conditional sources and compact quadratic trials.}
Set $\eta=m_\ell-m_t$ (or $(P_\ell-P_t)\xi$) and
$\eta_B={\bf1}_B\eta$. Given the coarse sigma-field, the $\eta_B$ are
independent and centered, and each has zero integral. Their covariance
operators in the unnormalized $L^2(B)$ pairing are
\[
 \lambda_B(P_\ell^B-P_t^B),\qquad
 \lambda_B=m_t|_B\ \text{in the iid case},\quad
 \lambda_B=1\ \text{in the Gaussian case}.
\]
In the iid case we work on the coarse-measurable event
$\max_B|\lambda_B-1|\le C_A b_L/t$, with its complement of probability
$O(L^{-A})$ for arbitrary fixed $A$ by binomial concentration.
All iid energies and the weighted
coarse moments on the complementary event have polynomial bounds in
$L$ by the row-average current construction and the deterministic
density bound $m_\ell\le L^2/\ell^2$. We take $A$ sufficiently large
to discard those contributions. In particular $1/2\le\lambda_B\le2$
on the event considered.

For a positive definite matrix $A$ with bounded condition number,
let $\phi_B$ be the plane solution of
$-\Div A^{-1}\nabla\phi_B=\eta_B$ and $W_B=-A^{-1}\nabla\phi_B$,
chosen with decay at infinity. Then
\begin{equation}\label{planar:eq:block-plane-trace}
 \E\left[\left.\int_{\R^2}W_B^TAW_B\right|\mathcal G\right]
 =\lambda_B t^2\frac{\sqrt{\det A}}{2\pi}\log(t/\ell).
\end{equation}
This is exact: insert the conditional covariance into the plane Green
trace and subtract its average over pairs of independent uniform points
in the fine square and in the parent. The kernel
$-(\sqrt{\det A}/2\pi)\log|A^{1/2}(x-y)|$ and dilation give the stated
difference. The matrix is allowed to be coarse-measurable.

We need quantitative estimates for compact trials when $t/\ell$ grows.
First take $A$ in a compact ellipticity class. The gradient of the
plane Green kernel, averaged over a fine square, is bounded by
$C/\ell$ near that square and by $C/d$ away from it. Its squared
integral over a parent, after subtracting its parent average, is
bounded by $C(1+\log(t/\ell))$, uniformly in the evaluation point.
Conditionally, the iid field is the sum of $n_B$ independent centered
kernel averages (one per point), and their total variance is bounded
by $C\lambda_B(1+\log(t/\ell))$. Rosenthal's inequality, using the
fixed lower bound on $\ell$, gives for any fixed $r\ge2$
\[
 \|W_B(x)\|_{L^r(\Omega|\mathcal G)}
 +\|\nabla\phi_B(x)\|_{L^r(\Omega|\mathcal G)}
 \le C_{p,r,\ell}(1+\log(t/\ell))^{1/2}.
\]
The Gaussian case follows by the same variance bound.
At distance $d\ge 2t$ from the center the centered kernel is bounded
by $Ct/d^2$ per point, so both gradient bounds improve to $C_rt^2/d^2$.
The potential itself is bounded there in conditional $L^r$ by
$C_rt^2/d$, either by the centered logarithmic kernel or by radial
integration. The stream function of $W_B$ outside the parent exists
since the total flux is zero and satisfies the same bound, by radial
integration from infinity. Cut off the potential and this stream
function between distances comparable to $Mt$ and $Mt/2$, obtaining
$\phi_B^M,W_B^M$ supported in $MB$, with $\Div W_B^M=\eta_B$.
They retain the conditional moment bounds, and
\[
 \E\left[\left.\int|W_B^M-W_B|^2+
                    |\nabla(\phi_B^M-\phi_B)|^2\right|\mathcal G\right]
 \le C t^2/M^2.
\]
The cutoff is linear in the source, hence preserves conditional
centering. The quadratic primal and dual value gaps are the corresponding
squared weighted errors by stationarity. If $A=d\widehat A$ with
$\widehat A$ in the compact ellipticity class, the current is unchanged
by $d$, the potential is multiplied by $d$, and the energy gaps
are multiplied by $d$.

\subparagraph{Nonlinear primal and dual tests.}
Write $D_h(z,w)=h(z+w)-h(z)-Dh(z)\cdot w$. Put $h(z)=|z|^p$, $A(z)=D^2h(z)/2$ for $z\ne0$ and
\[
 H_a(z,w)=a^2 D_h(z,w/a),\qquad
 H_a^*(z,v)=a^2D_{h^*}(Dh(z),v/a).
\]
First variation gives $Dh(J)=\nabla v_0$ for a periodic potential.
Its pairing with any increment of divergence $\eta$ is
$-\fint v_0\eta$, of conditional expectation zero.
Consequently the left side of \eqref{planar:eq:block-refinement} is
$\E\min_{\Div w=\eta}\fint H_a(j,w)$, exactly for the flux energies.
For $p>2$ and $q=p/(p-1)<2$ the following global bounds hold:
\begin{equation}\label{planar:eq:block-global-fenchel}
 H_a(z,w)\le C_p(|z|^{p-2}|w|^2+a^{2-p}|w|^p),\qquad
 H_a^*(z,v)\le C_pa^{2-q}|v|^q .
\end{equation}
The second uses the global $(q-1)$-H\"older continuity of $Dh^*$;
it holds even at $z=0$.

Call $B$ good if $\delta\le |z_B|\le H$, where the cutoffs will be
chosen below. On good parents use the compact quadratic trials with
$A=A(z_B)$; on other parents use $A=I$ for the primal trial and zero
for the dual. Periodize and sum the primal fields to get
$w=\sum_B W_B^M$ of divergence $\eta$. Use
$v=-2\sum_{B\ {\rm good}}\nabla\phi_B^M$ as the gradient dual test.
The conditional $L^r$ norms at a point of both sums are bounded by
powers of $\log a$ if $M,H,\delta^{-1}$ are powers of $\log a$, by
the bounds above and the overlap $CM^2$. The same holds for their
individual diagonal quadratic contributions on an annulus. All
the polynomial exponents in this proof may depend on $p$ and on
the fixed moment order. The scalar factor of $A(z_B)$ is
$|z_B|^{p-2}$ and its shape is in a compact ellipticity class.

On $\mathcal B$ from \eqref{planar:eq:block-exception}, the expected dual
cost is, by \eqref{planar:eq:block-global-fenchel} and conditional moments,
at most $a^{2-q}$ times the expected relative volume times a power
of $\log a$. This is $O(a^{-q}(\log a)^C)$ for logarithmic
cutoffs. The primal cost there is also $o(1)$: for its weighted
quadratic term use H\"older with $\E\fint|j|^p\le C$ to bound
$\E\fint_{\mathcal B}|j|^{p-2}\le C(\E L^{-2}|\mathcal B|)^{2/p}$;
the other term is $O(a^{2-p}(\log a)^C)$. This is the step that
avoids the singular inverse Hessian on exceptional small currents.

Off $\mathcal B$, on the union of good-parent supports, $j$ lies
in the annulus $\delta/2\le |j|\le H+1$ if $\epsilon<\delta/2$.
There we can replace the nonlinear primal and dual costs by
$w^TA(j)w$ and $v^TA(j)^{-1}v/4$ with total expected error $o(1)$.
For clarity, on $|w|,|v|\le a^{1/2}$ Taylor's theorem gives error
bounded by $a^{-1/2}$ times a polynomial in $\delta^{-1},H$ times
$|w|^2+|v|^2$. For the dual, $Dh(j)$ stays at least $c\delta^{p-1}$
away from zero and $v/a$ is smaller than this for large $a$.
On the tails use the global bounds \eqref{planar:eq:block-global-fenchel}
and arbitrarily high fixed conditional moments. All constants in the
quadratic comparison on the annulus grow at most polynomially in the
cutoffs, by the explicit homogeneous Hessians. This proves the
asserted $o(1)$ for logarithmic cutoffs.

Every cross term of the quadratic costs disappears in conditional
expectation, including on the coarse-measurable exceptional set or its
complement, because different parents have independent centered sources.
Off $\mathcal B$, the change from $A(j)$ or its inverse to the corresponding
matrix at $z_B$ in each good-parent diagonal term costs at most
$\epsilon$ times a polynomial in $\delta^{-1},H$ times
$C(1+\log(t/\ell))$ after normalized integration. This follows from
the local closeness and the integrated second-moment bound above.
The linear dual pairing equals $2\fint\sum_{B\ {\rm good}}\phi_B^M\eta$
and has only diagonal terms in expectation. These pairings are unchanged
by the cutoff since it equals one on $B$.

For the primal terms from parents that are not good, whether on the
good-support union or off it, use \eqref{planar:eq:block-global-fenchel} and
conditional centering in the quadratic bound. Off $\mathcal B$ the weight
$|j|^{p-2}$ on a given support is bounded by
$C_p(|z_B|^{p-2}+\epsilon^{p-2})$. Each diagonal current has integrated
conditional second moment at most $Ct^2(1+\log(t/\ell))$, independently
of $M$. Since $\E L^{-2}\sum_B t^2 |z_B|^p\le C$, the expected total
bad-parent contribution is bounded by
\[
 C_p(1+\log(t/\ell))
   (\delta^{p-2}+H^{-2}+\epsilon^{p-2})+o(1).
\]
The $a^{2-p}$ part of the primal bound is negligible globally by
the conditional moments. The missing reference quadratic energies
on bad parents have the same bound. The cutoff errors on good
parents are bounded by
$CM^{-2}\E L^{-2}\sum_B t^2|z_B|^{p-2}=O(M^{-2})$.
For the upper bound, extending the positive reference energies from
the nonexceptional region to the full supports can only increase the
bound. For the lower bound, bound the conjugate above by the full
reference dual quadratic energies plus the preceding errors; the
linear pairing remains the full one. Thus no estimate of the geometry
or capacity of the removed set is used.

Choose $M=H=(\log a)^2$, $\delta=(\log a)^{-D}$ with $D(p-2)>2$,
and $\epsilon=(\log a)^{-E}$ with $E$ sufficiently large depending
on $p,D$, so that the matrix freezing errors just described tend
to zero. All the displayed error terms are $o(1)$ because
$\log(t/\ell)=O(\log a)$. The two variational bounds and
\eqref{planar:eq:block-plane-trace} now give
\[
 \E\min_{\Div w=\eta}\fint H_a(j,w)
 =\frac{p\sqrt{p-1}}{4\pi}\log(t/\ell)
       \E L^{-2}\sum_B t^2\lambda_B |z_B|^{p-2}+o(1).
\]
The $L^2$ Poincar\'e bound with $M=1$ gives
$\|j-z_B\|_{L^2(\Omega\times dx/L^2)}=O(a^{-1})$.
Together with bounded $L^p$ norms this gives
$\E\fint ||j|^{p-2}-|z_B|^{p-2}|=O(a^{-c_p})$ for some $c_p>0$:
for $2<p\le3$ use the H\"older continuity of the power;
for $p>3$ use its difference inequality, H\"older with the
$L^p$ norm of $j,z_B$, and interpolation to bound the difference
in $L^{p/3}$. Remove $\lambda_B$ using the coarse count concentration
in the iid case (it is identically one in the Gaussian case).
The errors remain $o(1)$ after multiplying by $\log(t/\ell)$.
This proves \eqref{planar:eq:block-refinement}.

\subparagraph{Consequence: Gaussian comparison down to fixed microscopic mesh.}
Under the preceding nested-mesh hypotheses,
\begin{equation}\label{planar:eq:fixed-mesh-flux-gaussian}
 {\cal G}_p(L,\ell)=G_p(L/\ell)+o(b_L^{p-2}).
\end{equation}
Here $G_p$ is the unit-mesh Gaussian divergence energy of
Section~\ref{planar:sec:super-endpoints}. The coarse energy difference is $o(a^{p-2})$ by the Gaussian coupling,
and \eqref{planar:eq:coarse-current-coupling} bounds the distance between the
rescaled currents. The uniform
$L^p$ bounds then show that the two moments
$\E\fint |j|^{p-2}$ differ by
$O_p((t^{-1}+L^{-c_p})^{\min(1,p-2)/p})$.
In particular their difference times $\log(t/\ell)$ tends to zero.
Apply \eqref{planar:eq:block-refinement} to both models and subtract;
the coarse energies cancel to the desired precision. Rescale the
Gaussian fine energy by $\ell$ to obtain $G_p(L/\ell)$.

\subparagraph{Auxiliary refinement for $1<p<2$.}
This paragraph is an independent result on the fine-scale histogram
energy for $1<p<2$. It is not used in the proof of \cref{thm:intro-A}: for $1<p<2$ the
torus expansion evaluates the response at the coarse mesh
(\cref{sub:pla-torus-subquad}, \cref{prop:pla-eval}), and the fixed-mesh comparison
\eqref{planar:eq:fixed-mesh-flux-gaussian} is needed only for $p>2$.
Keep the nested meshes above and take $K$ sufficiently large. Put
$d=2-p$, $M=(\log a)^2$, $\delta_a=(\log a)^{-A_1}$ and
$H_a=(\log a)^{A_2}$ with $A_1(\gamma-d)>8$ and $A_2d>2$, where
$\gamma>d$ is the exponent in the coarse small-ball bound. Write
$\mathcal A=\{z:\delta_a\le |z|\le H_a\}$ and define the truncated
power to be zero off $\mathcal A$, including at zero. Then
\begin{equation}\label{planar:eq:sub-block-refinement}
 a^d(\mathcal G_p(L,\ell)-\mathcal G_p(L,t))
 =\frac{p\sqrt{p-1}}{4\pi}\log(t/\ell)
 \E L^{-2}\sum_B |B|\lambda_B |z_B|^{-d}\mathbf1_{\mathcal A}(z_B)+o(1).
\end{equation}
The weighted mean here equals $\E|X_1|^{-d}+o(1/\log t)$ in each
of the two source models.

Use the same compact trials and conditional covariance as above, with matrix
$A(z_B)$ on $\mathcal A$, and with $I$ in the primal and zero in the dual
off $\mathcal A$. Work on the coarse count event specified above in the
empirical case. The finite histogram energies are polynomially bounded
on its complement, as is the truncated coefficient. The identities
for $H_a$, its conjugate and the centered first variation still apply.
With $p'=p/(p-1)$ and $w_a(j)=(a^{-1}+|j|)^{-d}$, the global bounds are
\[
 H_a(j,w)\le C_p w_a(j)(1+|w|^2),\qquad
 H_a^*(j,v)\le C_p(|j|^d |v|^2+a^{2-p'}|v|^{p'}).
\]
For the first bound integrate the power Hessian along the segment when
$a|j|\ge1$, using $d<1$, and use $D_h(x,y-x)\lesssim|y-x|^p$
otherwise. For the second bound use the power Hessian of $h^*$ and
$|Dh(j)|^{p'-2}\lesssim |j|^d$.

Take $\epsilon=(\log a)^{-E}$ with $E$ large after the annulus and
enlargement have been chosen. On $\mathcal B$ of
\eqref{planar:eq:block-exception} the primal cost is bounded in
expectation by $C a^{d-2}(\log a)^C$ using $w_a\le a^d$ and the
conditional moments. The dual cost there tends to zero by H\"older
with $d<p$, the coarse $p$-moment and the conditional moments.
Off $\mathcal B$, if an active trial contributes, $j$ lies in the
annulus $[\delta_a/2,H_a+1]$. For $|w|,|v|\le a^{1/2}$ the
Taylor errors in the two quadratic costs are bounded by
$a^{-1/2}(\log a)^C(|w|^2+|v|^2)$. The global bounds and high fixed
conditional moments handle the complementary amplitudes. Conditional
centering removes cross terms, and replacing $j$ by $z_B$ in each
active quadratic term costs at most $\epsilon(\log a)^C$ in total.
The linear dual pairing is retained on the full torus and is unchanged
by the cutoff.

For the other primal terms, on the nonexceptional part of a support
with $|z_B|<\delta_a$ one has $|j|\le2\delta_a$. On the union of
active supports use the quadratic bound after Taylor expansion, and
off that union use the global bound, taking conditional expectation
of the squared current before summing its diagonal terms. Off the
active union the constant term in the global bound is charged to
the inactive parent containing the point. The small inactive
supports thus cost at most
\[
 C(1+M^2)(1+\log(t/\ell))
 \E\fint w_a(j)\mathbf1_{\{|j|\le2\delta_a\}}=o(1).
\]
By \eqref{planar:eq:sub-hist-tail} the Gaussian $j$ satisfies
$\P(|j|\le h)\le C(h^\gamma+a^{-g})$ for some $g>d$.
The same bound for the empirical $j$ follows by enlarging the radius
by $a^{-1}$ and using \cref{lem:pla-gcoupling} and weighted convexity.
For large $K$, Markov bounds the probability of a normalized coupling
error greater than $a^{-1}$ by $O(a^{-g})$. Integration down to
$a^{-1}$ bounds the last mean by $C(\delta_a^{\gamma-d}+a^{d-g})$.
On supports with $|z_B|>H_a$ the weight is at most $CH_a^{-d}$.
Here use the integrated conditional second moment
$Ct^2(1+\log(t/\ell))$ per inactive trial to obtain
$O(H_a^{-d}(1+\log(t/\ell)))$. The averaged active scalar
amplitude is bounded. In fact $\E\fint |j-z_B|^2=O(a^{-2})$ on the
parents. On agreement within $\delta_a/2$ compare the amplitude to
$Cw_a(j)$, and on disagreement use the bound
$C\delta_a^{-d}a^{-2}\delta_a^{-2}$ in expectation.
The sum of active quadratic cutoff gaps is therefore $O(M^{-2})$.
Using the full active reference quadratic integrals for the primal
upper bound and the conjugate upper bound, the plane trace
\eqref{planar:eq:block-plane-trace} gives \eqref{planar:eq:sub-block-refinement}.

To evaluate the coefficient, smooth the two annulus cutoffs between
$\delta_a/2$ and $2\delta_a$, and between $H_a/2$ and $2H_a$.
Their Lipschitz bounds are powers of $\log a$. Parent Poincar\'e,
Gaussian replacement and \eqref{planar:eq:sub-hist-law} then replace
$z_B$ by $X_1$ in the smoothed mean with error $O(a^{-c}(\log a)^C)$.
The changes from smoothing and removing the cutoffs cost at most
\[
 C\bigl(\delta_a^{\gamma-d}+\delta_a^{-d}a^{-g}
          +a^{-2}\delta_a^{-d-2}+H_a^{-d}\bigr).
\]
This uses the small-ball estimate for $j$ and the same parent
Poincar\'e bound, and \eqref{planar:eq:sub-negative} for $X_1$.
Removing $\lambda_B$ costs $O(b_L/t)$ by the coarse count event
and the bounded mean amplitude. Each error is $o(1/\log t)$.
Subtracting the refinements for the two laws now gives
\eqref{planar:eq:fixed-mesh-flux-gaussian} also for $1<p<2$,
since the coarse Gaussian coupling changes the energy by $o(a^{-d})$.
This extension of \eqref{planar:eq:fixed-mesh-flux-gaussian} is likewise
auxiliary and enters no other statement.

\subsubsection{Gaussian next-order expansion}\label{proof:planar-s4}
\label{planar:sec:gaussian-next-order}
\paragraph{Statement and conventions}
On the unit torus use wavevectors $k\in2\pi\mathbb Z^2$, and let
$\xi_\Lambda$ be mean-zero white noise truncated to $0<|k|\le\Lambda$.
Set
\[
 v_\Lambda=\sum_{0<|k|\le\Lambda}|k|^{-2},\qquad
 T=\log(\Lambda/(2\pi)),\qquad v_\Lambda=T/(2\pi)+O(1).
\]
The same sum is $\E\int|\nabla\Delta^{-1}\xi_\Lambda|^2$.
In this section the angular measure $\sigma$ has total mass one, and
Fourier integrals in physical space use $dq/(2\pi)^2$.
We prove
\begin{equation}\label{planar:eq:gaussian-next-final}
 G_p(m)=K_pG_2(m)^{p/2}
       +\frac{\Gamma_p}{2\pi}G_2(m)^{(p-2)/2}
       +o(G_2(m)^{(p-2)/2}) ,\qquad m\in\mathbb N,\ m\to\infty,
\end{equation}
where $G_p$ is as in Section~\ref{planar:sec:super-endpoints} and $\Gamma_p$
is specified by \eqref{planar:eq:gaussian-Gamma} below. In particular
$G_p(m)=K_p b_m^p+B_p^{\rm G}b_m^{p-2}+o(b_m^{p-2})$.
The analogous assertion with $v_\Lambda$ holds for the sharp Fourier
cutoff. For $p=2$ the square-completion error below vanishes.

\paragraph{Weighted planar estimate and the exact value function}
Write $H(r,z)=D_z^2u(r,z)$, with $u$ the Bellman profile in Section~\ref{planar:sec:bellman-profile}.
The radial profile estimates used below (from the radial ODE in
\cite[Appendix A.2]{AGGT}, together with scaling) are, for $r>0$,
\begin{align*}
 H(r,z)&\asymp_p (\sqrt r+|z|)^{p-2}I,\\
 |D_z H(r,z)|&\lesssim_p (\sqrt r+|z|)^{p-3}.
\end{align*}
Indeed the Hessian eigenvalues at unit time are $g(t)$ and
$h(t)^2g(t)$ for $t=|z|$, where $g=\partial_t u(1,t)/t$ and $h$
is the radial ODE variable of \cite[Lemma A.1]{AGGT}. There
$g(t)\sim pt^{p-2}$, $g'/g=(h^2-1)/t$, and the ODE and its
asymptotics give $h'=O_p(t^{-3})$ at infinity. At zero
$g$ and $h$ are smooth even functions. These formulas and scaling give
the stated derivative bounds. Put
\[
 a=\frac{H^{-1}\theta}{\theta^TH^{-1}\theta},\quad
 \lambda=(\theta^TH^{-1}\theta)^{-1},\quad
 a=\theta+c\theta^\perp,\quad \theta^\perp={\cal R}\theta,
\]
where ${\cal R}$ is the counterclockwise right-angle rotation. Thus
$Ha=\lambda\theta$, and $|a|\le C_p$,
$|D_za|\lesssim_p(\sqrt r+|z|)^{-1}$,
$|D_z\lambda|\lesssim_p(\sqrt r+|z|)^{p-3}$.
The angular identities are
\[
 \int a\otimes a\,d\sigma=\tfrac12\sqrt{\det H}\,H^{-1},\qquad
 \int\lambda\,d\sigma=\sqrt{\det H}.
\]

For a minimizer $J$ of $\fint u(r,J)$ with $\Div J=f$, we claim the
weighted extension of \eqref{planar:eq:all-p-flux-gradient}:
\begin{equation}\label{planar:eq:gaussian-weighted-jac}
 \fint w(J)|\nabla J|^2\le C_p\fint w(J)|f|^2
 \quad\text{for every continuous nonnegative }w.
\end{equation}
Indeed, with $M_{ij}=\partial_jJ_i$, the symmetry of $HM$ gives
$|M|^2\le C_p[(\operatorname{tr}M)^2-2\det M]$. The weighted determinant
integrates to zero: for smooth $w$ choose
$W(z)=\int_0^{z_1}w(t,z_2)dt$ and write
$w(J)dJ_1\wedge dJ_2=d(W(J)dJ_2)$. For bounded continuous $w$ pass from
smooth periodic approximants in $W^{1,2}$ using strong $L^1$ convergence
of their Jacobians and dominated convergence against the limiting
Jacobian. Approximation of the weight and then monotone truncation give
the stated formula. The estimate \eqref{planar:eq:all-p-flux-gradient} justifies the approximation.
At $r=0$ the derivative of $J$ vanishes almost everywhere on $\{J=0\}$,
and the symmetry argument applies on its complement.

Define
\[
 {\cal E}(r,f)=\min_{\Div J=f}\fint u(r,J),\qquad J=J(r,f).
\]
At positive remaining time the derivatives of the value function are
\begin{align}
 \partial_r{\cal E}(r,f)&=\fint\partial_ru(r,J),\notag\\
 D_f^2{\cal E}(r,f)[g,g]&=\min_{\Div B=g}\fint B^TH(r,J)B.
 \label{planar:eq:gaussian-value-hess}
\end{align}
For smooth $f$ and $r>0$, the smooth scalar potential solves
$\Div(D_zu(r,\cdot))^{-1}(\nabla v_0)=f$. At a fixed solution the
linearization on mean-zero H\"older spaces is the periodic operator
$\Div H(r,J)^{-1}\nabla$. It is uniformly elliptic, and it has an inverse
on mean-zero data by the energy estimate and Schauder theory. The
implicit function theorem gives smooth dependence locally in
$(r,f)$ for smooth finite-dimensional source parameters. The variation
$B$ of $J$ along $g$ has $\Div B=g$ and $HB$ is a gradient.
This is the quadratic Euler equation. First variation also cancels
the variation of $J$ at fixed $f$ when differentiating in $r$.
These facts give \eqref{planar:eq:gaussian-value-hess}. For It\^o's formula
on any positive-time strip, the derivatives have polynomial bounds
in the finite-dimensional source coordinates. To see this, test
the flux energy with the linear current to control $\int |J|^p$.
First derivatives in $f$ are pairings of $D_zu$ with the corresponding
linear current. For the Hessian use its quadratic minimum and the
same linear trial, and for $\partial_r$ use the radial growth bound.

% The value Hessian can also be recovered by second differences.
% For the upper bound add the linearized minimizing current to the
% background. For the lower bound use its gradient momentum in the
% Bregman conjugate. Smoothness and ellipticity at the fixed background
% justify the two Taylor limits.

Reveal the normalized source $f_s=\xi_{\Lambda,s}/\sqrt{v_\Lambda}$
through logarithmic shells $[R,eR]$, with a possible final partial shell.
Each pair of real modes $g_{k,1}=\cos(k\cdot x)$,
$g_{k,2}=\sin(k\cdot x)$, for one representative of $\pm k$, has
current increment $\theta_k g_{k,\alpha}\sqrt{\rho_k(s)}d\beta_{k,\alpha}$,
where $\theta_k=k/|k|$. The rates are supported on the active shell,
proportional to $|k|^{-2}$ within it, and satisfy $\sum_k\rho_k(s)=1$.
The integral of $\rho_k$ over time is $2/(v_\Lambda|k|^2)$; hence
$s\in[0,1]$ is exact normalized linear-current variance time. Define
\[
 J_s=J(1-s,f_s),\quad H_s=H(1-s,J_s),\quad
 E_\Lambda(s)=\E{\cal E}(1-s,f_s).
\]
For a pair of real modes write
$Q_H(k,\alpha)=\min_{\Div B=\Div(\theta_kg_{k,\alpha})}\fint B^THB$.
The Gaussian value evolution is exactly
\begin{equation}\label{planar:eq:gaussian-value-evolution}
 E_\Lambda'(s)=\tfrac12\E\sum_{k,\alpha}\rho_k(s)Q_{H_s}(k,\alpha)
              -\E\fint\partial_ru(1-s,J_s).
\end{equation}
This is It\^o's formula for the value function, not for an approximate
minimizing current. It removes the need for a terminal primal-dual gap
estimate. The endpoints are $K_p$ and
$\E\min_{\Div J=\xi_\Lambda/\sqrt{v_\Lambda}}\fint|J|^p$.
At fixed cutoff, continuity at $s=1$ follows by convex growth bounds,
convergence of $f_s$, and $u(r,z)\to|z|^p$ with the corresponding
polynomial bounds; the integral identity is first used for $s<1$.

\paragraph{Exact square completion and uniform terminal control}
For the primitive $\psi_\alpha$ satisfying
$\nabla\psi_\alpha=\theta_kg_{k,\alpha}$, we have
$\sum_\alpha\psi_\alpha g_{k,\alpha}=0$ and
$\sum_\alpha\psi_\alpha^2=|k|^{-2}$. If $B_\alpha$ is admissible put
$e_\alpha=B_\alpha-ag_{k,\alpha}$. Integration by parts, using
$\Div e_\alpha=-g_{k,\alpha}\Div a$, gives
\begin{equation}\label{planar:eq:gaussian-square}
 \sum_\alpha\fint |B_\alpha|_H^2-\fint\lambda
 =\sum_\alpha\fint|e_\alpha-H^{-1}\psi_\alpha\nabla\lambda|_H^2
   -|k|^{-2}\fint|\nabla\lambda|_{H^{-1}}^2.
\end{equation}
The sign is fixed by writing
$\lambda\theta_kg_{k,\alpha}=\nabla(\lambda\psi_\alpha)-\psi_\alpha\nabla\lambda$.
The explicit primal choice
$B_\alpha=\theta_kg_{k,\alpha}+{\cal R}\nabla(c\psi_\alpha)$
gives $e_\alpha=\psi_\alpha{\cal R}\nabla c$; discarding the square
gives the lower bound. Hence, with $r=1-s$,
\begin{align}
 |\sum_\alpha Q_{H_s}(k,\alpha)-\fint\lambda|
 &\le\frac{C_p}{|k|^2}\fint(\sqrt r+|J_s|)^{p-4}|\nabla J_s|^2\notag\\
 &\le\frac{C_p}{|k|^2}\fint(\sqrt r+|J_s|)^{p-4}|f_s|^2.
 \label{planar:eq:gaussian-shell-est}
\end{align}
On a shell of lower radius $R$, $\E|f_s(x)|^q\lesssim_q(R/\sqrt T)^q$
for each fixed finite $q$. Also $\E\fint|J_s|^p\le C_p$ by testing
with the linear Gaussian current. For $2<p<4$ bound the weight by
$r^{(p-4)/2}$; for $p\ge4$ use H\"older and the Gaussian moments.
Consequently
\begin{equation}\label{planar:eq:gaussian-terminal-dom}
 T\E|\sum_\alpha Q_{H_s}(k,\alpha)-\fint\lambda|
 \le C_p[1+(1-s)^{(p-4)/2}].
\end{equation}
This is integrable for every $p>2$. For the angular term in \eqref{planar:eq:gaussian-value-evolution}, the
unnormalized weighted sum over a complete shell differs from its
rotational average by $O_p(R^{-1})$ times a polynomial background
weight. This follows by comparison with lattice squares, including
the $O(R)$ boundary squares. The time-integrated error multiplied by
$T$ is uniformly bounded by the sum of these errors. For every fixed
initial shell it tends to zero, since $J_s\to0$ in $L^p$ there by
comparison with the linear current (whose variance is $O(T^{-1})$)
and $H(1,0)$ is isotropic. Thus the whole angular error is $o(T^{-1})$.
The same counting works for a final partial shell by estimating the
unnormalized sum before dividing by its possibly small weight.
It follows in particular that
\begin{equation}\label{planar:eq:gaussian-bounded-defect}
 |E_\Lambda(1)-K_p|\le C_p/T,\qquad
 \limsup_{\Lambda\to\infty}T|E_\Lambda(1)-E_\Lambda(1-\epsilon)|
 \le C_p(\epsilon+\epsilon^{(p-2)/2}).
\end{equation}
This rules out an unbounded $\log\log\Lambda$ correction in the sharp
Fourier model.

\paragraph{Intermediate optimizer law}
For the identification of the local limit, we need $J_s(U)\Rightarrow X_s$
at every interior time, including along sequences of times tending to
$s$, with $U$ uniform and independent. Convergence of values alone would
not imply this. Here is the recovery construction on $s\le1-\epsilon$.
Let $\mathbb P$ be the spatial solenoidal projection (including constants)
and $\mathbb Q=I-\mathbb P$. Define the exactly admissible stochastic
current $\widetilde J_s$ by the increments
\[
 B_{k,\alpha}=\theta_kg_{k,\alpha}+\mathbb P[(a-\theta_k)g_{k,\alpha}],
 \qquad d\widetilde J_s=\sum_{k,\alpha}\sqrt{\rho_k(s)}B_{k,\alpha}d\beta_{k,\alpha},
\]
with $a=a(1-s,\widetilde J_s,\theta_k)$ and zero initial current.
For each finite cutoff the feedback is bounded and Lipschitz on the
positive-time strip. The $L^q$ stochastic integral estimates and
vector-valued Calder\'on--Zygmund bounds give bounded moments for
$\widetilde J_s$ and, by differentiating or using difference quotients,
\[
 \|\nabla\widetilde J_s\|_{L^q(\Omega\times\T^2)}^2
 \le C_{p,q,\epsilon}\int_0^s\sum_k\rho_k(t)|k|^2dt
 \le C_{p,q,\epsilon}R^2/T.
\]
For example, the gradient inequality before Gronwall has on its right
an additional $C\int_0^s\|\nabla\widetilde J_t\|_q^2dt$.
The error from the unprojected increment $ag_{k,\alpha}$ equals
$\mathbb Q(\psi_\alpha{\cal R}\nabla c)$ by the same scalar-potential
identity as above. Its weighted square function in annealed $L^q$
is $O_{p,q,\epsilon}(T^{-1/2})$. Comparing the stochastic equation to
the pointwise equation with increments $ag_{k,\alpha}$, driven by the
same noises, gives an annealed $L^2$ difference $O(T^{-1/2})$ by
Gronwall. The pointwise equation has covariance
$\sum_k\rho_k a\otimes a$; the angular counting argument and uniqueness
of the positive-time martingale problem give the law of $X_s$ in the
limit. The moment bounds imply convergence of the trial energy to
$\E u(1-s,X_s)=K_p$. The exact optimizer has this limiting energy
by \eqref{planar:eq:gaussian-bounded-defect} (or its positive-time version).
Uniform convexity of $u(1-s,\cdot)$ now yields
$\E\fint|J_s-\widetilde J_s|^2=o(1)$, proving the claimed law.
For the terminal law, let $s=1-\epsilon$ and let $e$ be the
linear current of the remaining source $f_1-f_s$. It is independent
of $J_s$, centered and has pointwise variance $\epsilon$, so
$\|e\|_{L^p(\Omega\times dx)}\le C_p\sqrt{\epsilon}$. The profile
satisfies $0\le u(\epsilon,z)-|z|^p\le
C_p\epsilon(1+|z|^{p-2})$. The conditional Taylor upper bound for
$J_s+e$ and the energy bound show
$\E\fint|J_s+e|^p\le E_\Lambda(s)+C_p\epsilon$.
The square-completion and angular estimates above bound
$|E_\Lambda(s)-E_\Lambda(1)|\le C_p/T$ uniformly in $s$. Since
$J_s+e$ is feasible for $f_1$, uniform convexity gives
\[
 \E\fint|J_s+e-J_1|^p\le C_p(\epsilon+T^{-1}).
\]
The interior law, followed by $\epsilon\downarrow0$, gives
\begin{equation}\label{planar:eq:sharp-terminal-law}
 J_1(U)\Rightarrow X_1,\qquad \E\fint|J_1|^p\longrightarrow K_p.
\end{equation}

\paragraph{Local gradient limit at an interior shell}
Consider any sequence with $s\to s_0\in(0,1)$, shell radius $R\to\infty$,
and fraction of its variance already revealed $\tau\to\tau_0\in[0,1]$.
Below the limiting parameters are denoted simply by $s,\tau$.
On the wavelength scale define
\[
 U_\Lambda(y)=J_s(U+y/R),\quad
 M_\Lambda(y)=\sqrt T\,\nabla J_s(U+y/R)/R,\quad
 F_\Lambda(y)=\sqrt T\,f_s(U+y/R)/R.
\]
The desired local limit (in law, locally uniformly for $U_\Lambda$ and
strongly in $L^2_{\rm loc}$ for $M_\Lambda$) is
\begin{equation}\label{planar:eq:gaussian-local-law}
 (U_\Lambda,M_\Lambda,F_\Lambda)\Longrightarrow (X_s,M,F_\tau),
\end{equation}
where $F_\tau$ is independent of $X_s$ and has covariance
\[
 \E F_\tau(y)F_\tau(y')=\frac1{2\pi}\int e^{iq\cdot(y-y')}w_\tau(q)dq,
 \quad w_\tau(q)={\bf1}_{|q|<1}+\tau{\bf1}_{1\le |q|\le e}.
\]
Conditionally on $X_s=z$, put $H=H(1-s,z)$. The gradient multiplier is
\begin{equation}\label{planar:eq:gaussian-M-symbol}
 \widehat M(q)=\frac{H^{-1}q\otimes q}{q^TH^{-1}q}\widehat F_\tau(q).
\end{equation}
We detail the compactness and zero-mode issue because a local elliptic
identification alone would allow a random constant matrix.

By \eqref{planar:eq:all-p-flux-gradient} and the Gaussian forcing moments,
$\E\fint |M_\Lambda|^{q_p}\le C_p$.
The anchored primitives $\sqrt T(U_\Lambda(y)-U_\Lambda(0))$ are
locally bounded in $W^{1,q_p}$ in probability by Morrey's inequality.
Consequently $U_\Lambda$ tends locally uniformly in law to a constant
with the law of $X_s$.

Next truncate the source at $Re^{-N}$ for fixed $N$, keeping the
remaining Bellman time unchanged, and denote its optimizer by $J_s^{(N)}$.
The removed linear current is independent of the truncated source
and has variance $O((N+1)/T)$. Testing the full minimum with the coarse
optimizer plus this linear current and using conditional centering gives
an energy increase at most $C_{p,\epsilon}(N+1)/T$. Jensen gives the
opposite sign, and uniform convexity gives
\begin{equation}\label{planar:eq:gaussian-low-separation}
 \E\fint|J_s-J_s^{(N)}|^2\le C_{p,\epsilon}(N+1)/T.
\end{equation}
The low-frequency part of $F_\Lambda$ has variance $O(e^{-2N})$.
The coarse optimizer is independent of all remaining modes; hence,
first passing to the limit at fixed $N$ and then $N\to\infty$, the
local forcing is independent of the limiting background. Its covariance
and convergence on compact sets follow by lattice Riemann sums and
Gaussian derivative moment bounds.

Every limit satisfies $\operatorname{tr} M=F_\tau$, $HM$ symmetric,
and the compatibility conditions for a gradient. The joint limit is
stationary in the rescaled spatial variable (the center is uniform).
In the conditional spectral representation these equations identify
all nonzero frequencies as \eqref{planar:eq:gaussian-M-symbol}. To eliminate
a possible constant random matrix, let $\chi_A=A^{-2}\chi(\cdot/A)$
be a smooth averaging kernel. Integration by parts, the low-frequency
gradient estimate and \eqref{planar:eq:gaussian-low-separation} give
\[
 \left\|\int\chi_A M_\Lambda\right\|_2
 \le C_p e^{-N}+C_{p,\epsilon}\sqrt{N+1}/A.
\]
Pass to the limit and let $A\to\infty$, then $N\to\infty$. The constant
spectral component must be zero. This also shows why an identification
based only on the local differential equations would not suffice.

For strong local convergence, extract a joint Skorokhod representation
with locally uniformly convergent anchored primitives and weakly
convergent gradients (or use the corresponding deterministic compactness
criterion). The divergence converges strongly and the curl of $H$
times the primitive difference converges strongly, since the Hessian
converges uniformly on compact sets and the gradients are bounded in
$L^2$. Apply the constant-coefficient div-curl estimate to the
primitive difference times a compact cutoff. The additional cutoff
terms tend to zero by uniform convergence of the primitives. This
yields strong convergence of the gradients on smaller balls, proving
\eqref{planar:eq:gaussian-local-law}. The compactness/representation can use the locally uniform topology on the anchored
primitives and the local $H^{-1}$ topology on the gradients. The
latter is metrizable and compact on local $L^2$-bounded sets. After
representation, the gradients are then upgraded locally by the
div-curl estimate. To see the upgrade in probability, restrict to
balls where their $L^2$ norms are bounded, then send the bound to
infinity using the uniform $q_p$ moment estimate.
Finally, weighted energy is uniformly integrable: on bounded
backgrounds use $q_p>2$; on large backgrounds apply
\eqref{planar:eq:gaussian-weighted-jac} with a cutoff supported on $|J_s|>K/2$
and weight $(\sqrt r+|J_s|)^{p-4}$. This bounds the tail by
$C_p\E\fint_{|J_s|>K/2}(\sqrt r+|J_s|)^{p-4}|F_\Lambda|^2$,
which tends uniformly to zero by the $p$-moment of $J_s$ and Gaussian
moments of $F_\Lambda$.

\paragraph{Primal-dual localization lemma}
\label{planar:sec:gaussian-localization}
We record a useful abstract formulation. Let $R_n\to\infty$, let
$J_n,W_n$ be random periodic fields (the latter possibly complex),
and let $H_n=H(J_n)$, where $H$ is smooth positive definite with bounded
condition number, with $H,H^{-1}$ bounded on compact background sets.
Assume
\begin{enumerate}
 \item $\E\fint R_n^{-2}|\nabla J_n|^2\to0$;
 \item locally in $C\times L^2$, the centered rescaled fields
 $(J_n(U+\cdot/R_n),e^{-ik_n\cdot U}W_n(U+\cdot/R_n))$ converge in law
 to $(Z,W_Z)$, where $Z$ is spatially constant;
 \item $e_n=|W_n|_{H_n}^2$ satisfies
 $\lim_{K\to\infty}\sup_n\E\fint e_n{\bf1}_{\{|J_n|>K\}\cup\{|W_n|>K\}}=0$;
 \item conditionally on $Z=z$, $W_z$ is second-order stationary with
 matrix spectral measure $\Sigma_z$ and $\Sigma_z(\{0\})=0$.
\end{enumerate}
The same statement holds for $H_n=H(r_n,J_n)$ with $r_n\to r>0$ and
uniform smooth bounds on compact positive-time strips. Then
\begin{equation}\label{planar:eq:gaussian-localization-lemma}
 \lim_n\E\inf_{\Div S=0}\fint|W_n+S|_{H_n}^2
 =\E\int\frac{\eta^T\Sigma_Z(d\eta)\eta}{\eta^TH(Z)^{-1}\eta}.
\end{equation}
The mean of $S$ is free. Complex fields represent pairs of real fields;
scalar products in variational formulas are real parts of Hermitian
products. The spectral convention absorbs the Fourier normalization into
$\Sigma_z$.

\begin{proof}
For a frozen $H$, define the vector multipliers, at $\eta\ne0$,
\[
 U_H=\frac{H^{-1}\eta\eta^T}{\eta^TH^{-1}\eta},\qquad
 S_H=U_H-I,\qquad D_H=HU_H.
\]
The residual $U_Hw$ minimizes $|w+s|_H^2$ subject to $\eta\cdot s=0$.
The solenoidal correction $S_Hw$ and dual field $D_Hw$ are the rotated
gradient and gradient respectively of scalar potentials with row symbols
\[
 m_H^{\rm P}(\eta)=\frac{({\cal R}\eta)^TS_H(\eta)}{i|\eta|^2},
 \qquad m_H^{\rm D}(\eta)=\frac{\eta^T}{i\eta^TH^{-1}\eta}.
\]
Both vector multipliers are contractions in the appropriate norms:
$|S_Hw|_H^2\le |w|_H^2$ and $|D_Hw|_{H^{-1}}^2\le |w|_H^2$.
Use a smooth Fourier cutoff $\chi_{d,N}$ supported in a compact annulus
and converging pointwise to one away from zero. Its product with either
scalar symbol has a Schwartz inverse transform $K_z^\bullet$ depending
smoothly on $z$. Cut the kernel off smoothly in $B_A$ to obtain
$K_{z,A}^\bullet$; as $A\to\infty$ this converges in $W^{1,1}$ uniformly
on compact sets of $z$. Fix a smooth cutoff $\beta_K(z)$ supported on
$|z|\le2K$ and equal to one on $|z|\le K$, and a bounded continuous
radial truncation $\mathcal T_M$ of the input (phase-equivariant in the
complex case). Define the periodic scalar potentials
\[
 \Phi_n^\bullet(x)=R_n^{-1}\beta_K(J_n(x))
   \int K_{J_n(x),A}^\bullet(y)\mathcal T_M(W_n(x-y/R_n))dy.
\]
Then $S_n={\cal R}\nabla\Phi_n^{\rm P}$ is exactly solenoidal and
$D_n=\nabla\Phi_n^{\rm D}$ is exactly a periodic gradient. Differentiating
and moving the input derivative onto the convolution kernel gives
\begin{align*}
 \nabla\Phi_n^\bullet&=L_n^\bullet+E_n^\bullet,\\
 L_n^\bullet&=\beta_K(J_n)\int\nabla_yK_{J_n,A}^\bullet(y)
                  \mathcal T_M(W_n(x-y/R_n))dy,\\
 E_n^\bullet&=R_n^{-1}(\nabla J_n)^T\int
   D_z[\beta_K(z)K_{z,A}^\bullet(y)]_{z=J_n}
                     \mathcal T_M(W_n(x-y/R_n))dy.
\end{align*}
For fixed parameters, $L_n$ is bounded, while $|E_n|\le
C R_n^{-1}|\nabla J_n|{\bf1}_{|J_n|\le2K}$. Both weighted squared norms
of the latter errors tend to zero by the first assumption.

The primal and dual inequalities are
\begin{align*}
 Q_n:=\E\inf_{\Div S=0}\fint|W_n+S|_{H_n}^2
 &\le\E\fint|W_n+S_n|_{H_n}^2,\\
 Q_n&\ge\E\fint(2\operatorname{Re}(\overline{D_n}\cdot W_n)
                              -|D_n|_{H_n^{-1}}^2).
\end{align*}
The second inequality follows by pointwise Fenchel duality and periodic
orthogonality. Replace the trial gradients by $L_n$ at $o(1)$ cost,
using Cauchy--Schwarz and the third assumption. For fixed parameters
pass to the local limit in both bounds. To avoid point evaluation in
$L^2$, average the integrands over a unit ball in rescaled coordinates
about the uniform center. This does not change their expected spatial
average. The common complex phase cancels in the objectives and the
convolutions are phase-equivariant. The bounded truncated convolution
terms are continuous in the local topology; the term $|W_n|_{H_n}^2$
converges in expectation by the third assumption, by first truncating
$J_n,W_n$. The same argument or Cauchy--Schwarz controls the cross terms.
The resulting bounds have the frozen local trials
\[
 S_z=\beta_K(z){\cal R}\nabla K_{z,A}^{\rm P}*\mathcal T_M(W_z),\qquad
 D_z=\beta_K(z)\nabla K_{z,A}^{\rm D}*\mathcal T_M(W_z).
\]
Remove the cutoffs in the order $M\to\infty$, $A\to\infty$, then
$d\downarrow0,N\to\infty$, then $K\to\infty$. The first limit follows
by dominated convergence and the $L^1$ convolution bound on bounded
backgrounds; for the second use uniform $W^{1,1}$ convergence of kernels
and conditional second-order stationarity. The Fourier cutoffs can then
be removed by the contraction bounds in the spectral representation,
using $\Sigma_z(\{0\})=0$. There is no need for integrability of the
scalar potential itself at zero. At the last step, the primal objective
with $\beta_K S_H W_z$ exceeds the frozen optimum by
$(1-\beta_K)^2\E[|S_HW_z|_H^2\mid z]$. The dual objective with
$\beta_KD_HW_z$ is below it by
$(1-\beta_K)^2\E[|D_HW_z|_{H^{-1}}^2\mid z]$. Both errors vanish
by the same contraction bounds and integrability of the limiting energy.
The two frozen optima agree and equal the right side of
\eqref{planar:eq:gaussian-localization-lemma} by spectral integration.
\end{proof}

\paragraph{The relaxed shell coefficient}
Use a complex primitive $\psi_k=e^{ik\cdot x}/(i|k|)$ and define
\[
 W_\Lambda=\sqrt T\,\psi_k({\cal R}\nabla c-H^{-1}\nabla\lambda).
\]
Every admissible correction to the explicit primal field in
\eqref{planar:eq:gaussian-square} is solenoidal. Thus that identity gives
\begin{equation}\label{planar:eq:gaussian-relaxed-shell}
 T[\sum_\alpha Q_H(k,\alpha)-\fint\lambda]
 =\inf_{\Div S=0}\fint|W_\Lambda+S|_H^2
  -\frac{T}{|k|^2}\fint|\nabla\lambda|_{H^{-1}}^2.
\end{equation}
For $k/R\to\zeta$ with $1\le|\zeta|\le e$, the local limit of $W_\Lambda$
(after a common phase rotation) is
\[
 W_z(y)=\frac{e^{i\zeta\cdot y}}{i|\zeta|}
   [\mathcal R M(y)^TD_zc-H^{-1}M(y)^TD_z\lambda],
\]
where the coefficients are at $(r,z,\theta)$ with $r=1-s$,
$\theta=\zeta/|\zeta|$, and $M$ is given by
\eqref{planar:eq:gaussian-M-symbol}. The four hypotheses of the localization
lemma follow respectively from the gradient bound, the strong local
limit, the weighted uniform integrability at the end of the preceding
local-limit subsection, and absolute continuity of the Gaussian spectral
measure (shifted by $\zeta$). For the third hypothesis note explicitly that
$|W_\Lambda|_H^2\le C(\sqrt r+|J_s|)^{p-4}|M_\Lambda|^2$; on a compact
background set the unweighted $q_p$-bound controls the amplitude tail.
The explicit negative term in \eqref{planar:eq:gaussian-relaxed-shell} converges
by the same local limit and uniform integrability.

To give the coefficient, set, for $q\ne0$,
\[
 \begin{gathered}
 L_H(q)=\frac{H^{-1}q}{q^TH^{-1}q},\quad
 d_c(q)=D_zc\cdot L_H(q),\quad d_\lambda(q)=D_z\lambda\cdot L_H(q),\\
 V(q,\zeta)=\frac{\mathcal R q\,d_c(q)-H^{-1}q\,d_\lambda(q)}{i|\zeta|}.
 \end{gathered}
\]
Here $V$ is the multiplier of $W_z$ applied to the forcing at $q$.
Put
\begin{align*}
 {\cal K}_p(r,z,\zeta,q)
 &=\frac{|(q+\zeta)\cdot V(q,\zeta)|^2}
             {(q+\zeta)^TH^{-1}(q+\zeta)}
     -\frac{|d_\lambda(q)|^2}{|\zeta|^2}q^TH^{-1}q,\\
 {\cal C}_p(s,\tau,\zeta)
 &=\frac1{2\pi}\E\int w_\tau(q){\cal K}_p(1-s,X_s,\zeta,q)dq.
\end{align*}
The exceptional frequency $q=-\zeta$ has measure zero. The frozen
spectral formula proves, along the interior sequences above,
\[
 T\E[\sum_\alpha Q_{H_s}(k,\alpha)-\fint\lambda]
 \longrightarrow {\cal C}_p(s,\tau,\zeta).
\]
Define
\begin{equation}\label{planar:eq:gaussian-Gamma}
 \Gamma_p=\frac12\int_0^1\int_0^1
       \int_{1\le|\zeta|\le e}{\cal C}_p(s,\tau,\zeta)
                  \frac{d\zeta}{2\pi|\zeta|^2}\,d\tau\,ds.
\end{equation}
The weight $d\zeta/(2\pi|\zeta|^2)$ has mass one on the unit-width
logarithmic annulus. By \eqref{planar:eq:gaussian-terminal-dom}, the integrand
is dominated by $C_p[1+(1-s)^{(p-4)/2}]$. One may also see this directly
from the bounds on $D_zc,D_z\lambda$ and the Gaussian spectral formula.
The limiting coefficient is continuous in the parameters on compact
interior time strips: use continuity in law of $X_s$, smooth coefficients,
Gaussian spectral integration and dominated convergence, including the
single null frequency. Sequential convergence of the shell errors on
such strips therefore gives uniform convergence on compact parameter
sets. Lattice Riemann sums and the shell widths $T^{-1}(1+o(1))$
convert the weighted sum in \eqref{planar:eq:gaussian-value-evolution} to the
three integrals in \eqref{planar:eq:gaussian-Gamma}; within each shell $\tau$
is exactly its linear variance fraction. The endpoint contributions
are removed with \eqref{planar:eq:gaussian-terminal-dom}, and the angular
error is $o(T^{-1})$ as above. A final partial shell has time length
$O(T^{-1})$ and its rescaled contribution vanishes by terminal
integrability. Thus the assembled argument yields
\begin{equation}\label{planar:eq:gaussian-fourier-final}
 \E\min_{\Div J=\xi_\Lambda}\fint |J|^p
 =K_p v_\Lambda^{p/2}
   +\frac{\Gamma_p}{2\pi}v_\Lambda^{(p-2)/2}
   +o(v_\Lambda^{(p-2)/2}).
\end{equation}
For $p=2$, $c=0$ and $\lambda$ is constant in $z$, so $\Gamma_2=0$.
The coefficient includes the global relaxation, not just an error
computed on an approximate Bellman current.

\paragraph{From the sharp Fourier cutoff to the Gaussian histogram}
Work now on $\T_m^2$ with integer $m$ and physical frequencies
$q\in(2\pi/m)\mathbb Z^2$. Put $b=b_m$. Let $\delta\in(0,1)$ be fixed
and decompose the mean-zero white noise into independent parts
$\xi_<,\xi_>$ below and above physical frequency $\delta$. Denote by
$G_p^<$ the energy of $\xi_<$, by $\widetilde G_p$ the energy of
$\xi_<+P_1\xi_>$, and by $G_p$ the energy of $P_1\xi_<+P_1\xi_>$.
All energies are expected normalized spatial integrals. We first claim
\begin{equation}\label{planar:eq:gaussian-low-project}
 |G_p-\widetilde G_p|\le C_p\delta^2 b^{p-2}
 \quad(m\text{ sufficiently large at fixed }\delta).
\end{equation}
For a normalized real source Fourier mode $g_q$ the linear divergence
solution has sup norm $C/(m|q|)$. The source $d_q=P_1g_q-g_q$ has
mean zero in each cell and sup norm $C|q|/m$. It has a divergence
solution supported cellwise, with zero normal trace and sup norm
$C|q|/m$. For example, on each unit square first integrate the source
minus its first-coordinate average in that coordinate, then integrate
the average in the second coordinate. The total vector field has the
required normal trace on each side.

Interpolate the Gaussian covariances of the low-mode sources between
$g_q$ and $g_q+d_q$, leaving the independent projected high modes fixed.
For the convex value function ${\cal F}(f)=\min_{\Div J=f}\fint |J|^p$,
its Hessian as a quadratic form on a finite-dimensional source space
satisfies
\[
 0\le D^2{\cal F}(f)[g,g]\le\fint B_g^TD^2|\cdot|^p(J_f)B_g
\]
for every feasible $B_g$. The upper estimate is the centered second
variation obtained by using $J_f\pm tB_g$ as trials. Convexity and
local semiconcavity (using a finite-dimensional linear feasible right
inverse and the energy bound on bounded source sets) give the a.e.
Hessian and its bound. More explicitly, one may mollify the value
function in the finite-dimensional span of all sources and then pass
to the limit; the semiconcavity bound controls the mollified Hessian
also for possibly singular Gaussian covariances. Alternatively use
$u(r,\cdot)$ with $r>0$ and then let $r\downarrow0$ for fixed $m$.
The Gaussian differentiation formula involves the difference
$D^2{\cal F}[g_q+d_q,g_q+d_q]-D^2{\cal F}[g_q,g_q]$.
By positivity and Cauchy--Schwarz it is bounded in absolute value by
\[
 C_p\fint |J_f|^{p-2}(m^{-2}+|q|^2m^{-2}).
\]
The expected $p$-energy is $O_p(b^p)$ uniformly along the interpolation
by comparison with the linear current (the high component is bounded
at fixed $\delta$, and the total variance is $O(b^2)$ as $m\to\infty$).
The low-mode count is $O(m^2\delta^2)$, giving
\eqref{planar:eq:gaussian-low-project}. In the $p=2$ version the bound is
$C\delta^2$ with no factor $b$. This comparison uses covariance
interpolation, not a triangle inequality for the nonlinear energy.

\subparagraph{Microscopic Gaussian covariance.}
Let $\eta=P_1\xi_>$ and $W=\nabla\Delta^{-1}\eta$, independent of the
coarse optimizer. Write
\[
 S(q)=\prod_{i=1}^2\frac{\sin(q_i/2)}{q_i/2},
 \qquad \bar q=q\pmod{2\pi\mathbb Z^2}\ \text{in }[-\pi,\pi)^2.
\]
With Fourier coefficients normalized by $m^{-2}$, the diagonal covariance is
\begin{equation}\label{planar:eq:gaussian-hist-spectrum}
 \E|\widehat\eta(q)|^2=m^{-2}w_\delta(q),\quad
 w_\delta(q)=|S(q)|^2(1-{\bf1}_{|\bar q|\le\delta}|S(\bar q)|^2),\quad q\ne0.
\end{equation}
Indeed the cell-averaging projection in each alias class
$\bar q+2\pi\mathbb Z^2$ is rank one with coefficients $S(q)$ up to
phases; their squared sum is one by Parseval on the unit cell.
The omitted low white-noise mode subtracts its squared coefficient
from the rank-one covariance. At $\bar q=0$ the mean mode is omitted;
all nonzero aliases have $S(q)=0$, so the convention there is immaterial.
In particular $w_\delta(q)=O(|q|^2)$ at the origin. For each fixed
$\delta$ and finite $r$,
\begin{equation}\label{planar:eq:gaussian-micro-moments}
 \sup_{m,x}\E|W(x)|^r\le C_{\delta,r}.
\end{equation}
To see this, group aliases, use
$\sum_j |S(\bar q+2\pi j)|/|\bar q+2\pi j|\le C(1+|\bar q|^{-1})$
(with the zero mode omitted), and the extra covariance factor
$1-|S(\bar q)|^2=O(|\bar q|^2)$ for $|\bar q|\le\delta$. The alias
bound follows by splitting off $j=0$ and the two coordinate axes,
then using sinc decay in both coordinates and the additional denominator
$|j|$ on the remaining sum. Gaussian moments finish the estimate.

For fixed positive definite $A$, define
\[
 Q_{m,\delta}(A)=\E\min_{\Div V=\eta}\fint V^TAV.
\]
The exact constant-coefficient response and its limit are
\begin{equation}\label{planar:eq:gaussian-hist-quadratic}
 Q_{m,\delta}(A)=\frac1{m^2}\sum_{q\ne0}\frac{w_\delta(q)}{q^TA^{-1}q}
 \longrightarrow Q_\delta(A)=\frac1{(2\pi)^2}
 \int_{\R^2}\frac{w_\delta(q)}{q^TA^{-1}q}dq.
\end{equation}
Only the diagonal covariance enters this spatially integrated constant
matrix problem. The Riemann sums converge uniformly on compact ellipticity
classes by the bounded integrand near zero, the piecewise smooth spectrum
on bounded annuli, and the uniform high-frequency tail estimate from
$\sum_j|S(\bar q+2\pi j)|^2=1$ and the extra $|q|^{-2}$ factor.

\paragraph{Terminal nonlinear response to the microscopic noise}
Let $J_<$ be the exact low-frequency $p$-energy optimizer, $j=J_</b$,
$h(z)=|z|^p$, and $A(z)=\tfrac12D^2h(z)$ (zero at $z=0$). The claim is
\begin{equation}\label{planar:eq:gaussian-terminal-micro}
 \lim_{m\to\infty}\frac{\widetilde G_p-G_p^<}{b^{p-2}}
       =\E Q_\delta(A(X_1)),\qquad Q_\delta(A(0)):=0.
\end{equation}
The proof is a nonlinear terminal analogue of the primal-dual localization
lemma. Define the Bregman integrand and its exact conjugate in $w$ by
\begin{align*}
 H_b(z,w)&=b^2[h(z+w/b)-h(z)-Dh(z)\cdot w/b],\\
 H_b^*(z,D)&=b^2[h^*(Dh(z)+D/b)-h^*(Dh(z))-z\cdot D/b].
\end{align*}
Since $Dh(j)$ is a gradient, it is orthogonal to solenoidal corrections;
its pairing with $W$ vanishes in expectation by independence and centering.
Therefore
\begin{equation}\label{planar:eq:gaussian-terminal-bregman}
 \frac{\widetilde G_p-G_p^<}{b^{p-2}}
   =\E\inf_{\Div S=0}\fint H_b(j,W+S).
\end{equation}
The planar estimate and the leading-order optimizer law give
\[
 \E\fint|\nabla j|^2\le C_p\delta^2/b^2,\qquad
 j(U)\Rightarrow X_1,\qquad\E\fint|j|^p\le C_p.
\]
The law follows by \eqref{planar:eq:sharp-terminal-law}; the linear variance of the low
source is $b^2+O_\delta(1)$.
The background is stationary on the physical torus and independent of $W$;
$W$ itself need only be stationary under integer cell translations.

Fix $0<d<K$. To make trial fields bounded, choose a smooth radial clipping
$C_K$ of $j$ which is the identity on $|j|\le3K$ and whose radial norm
is at least $3K$ outside this ball. Let $j_K=\chi*C_K(j)$ for a smooth
compactly supported probability kernel of fixed physical scale. Then
\begin{equation}\label{planar:eq:gaussian-clipped-background}
 \|j_K\|_\infty+\|\nabla j_K\|_\infty\le C_K,\qquad
 \E\fint(|j_K-C_K(j)|^2+|\nabla j_K|^2)\le C_{p,K,\delta}/b^2.
\end{equation}
The $L^2$ bounds follow by the translation inequality for Sobolev fields
and the bounded derivative of $C_K$. Use smooth background cutoffs
supported in $d/2\le |j_K|\le 2K$ and equal to one on $d\le|j_K|\le K$.

For the primal bound use the scalar-potential construction in
Section~\ref{planar:sec:gaussian-localization} at physical scale one, with
background $j_K$, matrix $A$, compact potential kernels and amplitude
truncation of $W$. The trial $S_b$ is exactly divergence-free, uniformly
bounded for fixed parameters, and its coefficient-derivative error
is $O(b^{-1})$ in annealed $L^2$. The inequality
\[
 H_b(z,w)\le C_p(|z|^{p-2}|w|^2+b^{2-p}|w|^p)
\]
and the moments of $W,j$ show that replacing $H_b$ by $w^TA(z)w$ in the
trial energy costs $o(1)$ (first truncate $z,w$, then use the moment
bounds and independence for the unbounded part of $W$). The derivative
error can likewise be removed: on compact actual backgrounds use its
$L^2$ bound and boundedness; on their complements use the $p$-moment of
$j$, the uniform bound on the correction, and independence for $W$.
Replace the clipped/smoothed coefficients by those at $j(x)$ using
\eqref{planar:eq:gaussian-clipped-background} and the background cutoff.
For fixed parameters the remaining frozen trials can be averaged by
independence and stationarity of $j$: this is exactly an integral over
the one-point law of $j$ of the expected spatially averaged frozen
trial objective on $\T_m^2$.

For clarity, the cutoff removal in this last argument can be done uniformly
in $m$ at fixed $d,K,\delta$. Amplitude truncation is controlled by
\eqref{planar:eq:gaussian-micro-moments}. Spatial truncation of the kernels is
controlled by their $W^{1,1}$ tails and the same moment bound. Frequency
cutoffs are removed using the contraction estimate and the diagonal
spectrum in \eqref{planar:eq:gaussian-hist-spectrum}: the expected integrated
linear-current energy in $|q|\le\varepsilon$ is $O_\delta(\varepsilon^2)$
in the limit, while in $|q|\ge N$ it tends uniformly to zero as
$N\to\infty$. On the background annulus all matrix bounds are uniform.
The cutoff errors on $|j|<d$ or $|j|>K$ are bounded by the frozen trial
$S=0$ and independence, hence by $C_{p,\delta}d^{p-2}$ and
$C_{p,\delta}\E[|j(U)|^{p-2}{\bf1}_{|j(U)|>K}]$. The latter vanishes
uniformly as $K\to\infty$. Using \eqref{planar:eq:gaussian-hist-quadratic},
then the one-point law and uniform integrability, proves the limsup
in \eqref{planar:eq:gaussian-terminal-micro}.

The dual lower bound is the crucial point near zero displacement.
On a compact annulus in $z$ and for bounded $D$,
$H_b^*(z,D)\to\tfrac14D^TA(z)^{-1}D$ uniformly. Globally, since
$Dh^*$ is $(p'-1)$-H\"older for $p'=p/(p-1)<2$,
\begin{equation}\label{planar:eq:gaussian-terminal-dual-global}
 H_b^*(z,D)\le C_pb^{2-p'}|D|^{p'}.
\end{equation}
Construct an exactly gradient trial $D_b$ by the dual scalar potential
with clipped/smoothed background and bounded microscopic input as above
(use twice the linear quadratic dual multiplier because the quadratic
conjugate is $D^TA^{-1}D/4$). It is bounded at fixed approximation
parameters and supported in $d/2\le|j_K|\le2K$. The exceptional set
$\{|j_K-C_K(j)|>c d\}$ has expected volume fraction $O(b^{-2})$ by
\eqref{planar:eq:gaussian-clipped-background}, for sufficiently small fixed $c$.
Off it, wherever the dual field is nonzero, the actual $j$ lies in a
compact annulus: the clipping cannot hide large values because of the
choice of $C_K$. On the exceptional set the expected conjugate cost
is $O(b^{2-p'}b^{-2})=O(b^{-p'})$, by
\eqref{planar:eq:gaussian-terminal-dual-global}. Thus no inverse moment of $j$
is needed. The pairing on the exceptional set tends to zero by the
bounded trial and Gaussian moments. On its complement replace the
conjugate by its quadratic limit and remove coefficient-derivative errors
using \eqref{planar:eq:gaussian-clipped-background}. The exact inequality
\[
 \inf_{\Div S=0}\fint H_b(j,W+S)
 \ge\fint(D_b\cdot W-H_b^*(j,D_b))
\]
then reduces to the frozen quadratic dual objective, by the same
independence and cutoff-removal argument as for the primal upper bound.
The frozen quadratic dual is equal to $Q_{m,\delta}(A)$ and losing the
small/large backgrounds has vanishing cost as $d\downarrow0,K\to\infty$.
This proves the liminf and hence \eqref{planar:eq:gaussian-terminal-micro}.

\paragraph{Cutoff universality and the final Gaussian constant}
\label{planar:sec:gaussian-cutoff-universality}
Rotational invariance of $X_1$ and the angular identity for $A(X_1)$
give, for every $q\ne0$,
\[
 \E(q^TA(X_1)^{-1}q)^{-1}
 =|q|^{-2}\E\sqrt{\det A(X_1)}
 =|q|^{-2}\frac{pK_p}{2}.
\]
The last equality is \eqref{planar:eq:bellman-scalar-moment}; all expressions
are extended by zero at $X_1=0$. This identity is also used, in the same
form, in the surface histogram argument (\cref{proof:surfaces-s6}) and, for a determinant-one shape, in \cref{lem:pla-angular}. Consequently
\begin{equation}\label{planar:eq:gaussian-micro-universal}
 \E Q_\delta(A(X_1))=\frac{pK_p}{2}Q_\delta(I).
\end{equation}
The ultraviolet cutoff dependence is entirely quadratic after averaging
the random orientation of the terminal Hessian.

Let $v_<(m,\delta)=m^{-2}\sum_{0<|q|\le\delta}|q|^{-2}$, and let
$v_{\rm hist}(m)=G_2(m)$. Rescaling to the unit torus leaves the flux
energy invariant in dimension two and sends the cutoff to $m\delta$.
By \eqref{planar:eq:gaussian-fourier-final}, at fixed $\delta$,
\[
 G_p^<=K_p v_<^{p/2}+\frac{\Gamma_p}{2\pi}v_<^{(p-2)/2}
                         +o(b^{p-2}).
\]
Equations \eqref{planar:eq:gaussian-terminal-micro} and
\eqref{planar:eq:gaussian-micro-universal} give
$\widetilde G_p-G_p^<=(pK_p/2)Q_\delta(I)b^{p-2}+o(b^{p-2})$.
The quadratic comparison \eqref{planar:eq:gaussian-low-project} gives
$v_{\rm hist}=v_<+Q_{m,\delta}(I)+O(\delta^2)$; independence makes the
intermediate quadratic energies additive. Taylor expansion of
$K_p v_{\rm hist}^{p/2}$ at $v_<$ and the nonlinear comparison
\eqref{planar:eq:gaussian-low-project} imply
\[
 \limsup_{m\to\infty}\left|
 \frac{G_p(m)-K_pG_2(m)^{p/2}}{b^{p-2}}
                    -\frac{\Gamma_p}{2\pi}\right|\le C_p\delta^2.
\]
First $m\to\infty$ and then $\delta\downarrow0$ gives the
renormalized expansion \eqref{planar:eq:gaussian-next-final}.

The ordinary quadratic constant is given explicitly by
\begin{align*}
 c_{\rm F}&=\lim_{m\to\infty}\left[\sum_{\substack{k\in2\pi\mathbb Z^2\\
                       0<|k|\le m}} |k|^{-2}-\frac{\log m}{2\pi}\right],\\
 c_{\rm hist}&=c_{\rm F}+\frac1{(2\pi)^2}\int_{\R^2}
                 \frac{|S(q)|^2-{\bf1}_{|q|\le1}}{|q|^2}dq.
\end{align*}
The lattice constant exists by partial summation using the elementary
$O(R)$ disk-counting error. The integral and its Riemann sums converge
by the cancellation near zero and the alias tail bound. Hence
$G_2(m)=b_m^2+c_{\rm hist}+o(1)$, and the Gaussian defect in the original
logarithmic normalization is
\begin{equation}\label{planar:eq:gaussian-B-final}
 B_p^{\rm G}=\frac{pK_p}{2}c_{\rm hist}+\frac{\Gamma_p}{2\pi}.
\end{equation}

\subsubsection{The subquadratic range of the Gaussian expansion}\label{proof:planar-s8}
\label{planar:sec:subquadratic}
Fix $1<p<2$ and write $d=2-p\in(0,1)$. All constants below may depend
on this fixed $p$. We use the same Bellman profile and the same quadratic
reference problem. The point requiring new estimates is the probability
of a small current for the finite-cutoff minimizer. In particular, a
histogram can be exactly balanced with positive probability. All negative
powers of histogram currents used below have a cutoff.

\paragraph{A negative moment along the Bellman diffusion}
\label{planar:sec:sub-moment}
There is a $\gamma>d$, which we can take smaller than $2$, such that
\begin{equation}\label{planar:eq:sub-negative}
 \sup_{0\le s\le1}\E(\sqrt{1-s}+|X_s|)^{-\gamma}<\infty,
 \qquad \sqrt{p-1}\,\E|X_1|^{-d}=K_p.
\end{equation}
Here and below the negative powers at the origin are interpreted as
extended nonnegative functions when no cutoff is specified.
Write $U=\partial_r u$. The formulas for $h,g$ in
Section~\ref{planar:sec:gaussian-next-order} give
$U(r,x)\asymp (\sqrt r+|x|)^{-d}$ and
$|\nabla\log U|\le C/(\sqrt r+|x|)$. As in the proof of
\eqref{planar:eq:bellman-scalar-moment}, $M_s=U(1-s,X_s)/U(1,0)$ is a positive
martingale on each strip $s\le t<1$. Write $dM_s/M_s=\eta_s\cdot dW_s$.
Tilt on $[0,t]$ by the stochastic exponential of $a\int\eta\,dW$,
$1\le a\le2$. The integrand is bounded on this strip. Under the tilt,
in time $v=-\log(1-s)$ the process $Y=X_s/\sqrt{1-s}$ has bounded
uniformly elliptic covariance and drift $Y/2+e$ with
$|e|\le C/(1+|Y|)$.
There is a bounded positive radial $C^{1,1}$ function $V$ for which
every such generator satisfies $\mathcal LV\le-c/(1+|Y|^2)$.
Outside a sufficiently large fixed ball use $(1+|y|^2)^{-1}$.
The dilation gives $-|y|^2/(1+|y|^2)^2$ and the other terms are
$O(|y|^{-4})$. Inside take radial derivative $-A u_0\exp(k u_0^2)$
at radius $u_0$. After division by $A\exp(k u_0^2)$ ellipticity gives
an upper bound $-c(1+ku_0^2)+Cu_0$. Choose $k$ large and match first
derivative and value at the joining radius. Smoothing the join gives
It\^o's formula by bounded convergence of the Hessians off the joining
circle, which has zero occupation time by the one-dimensional occupation
formula for the radial process near that positive radius.
Dynkin's formula from every stopping time bounds the conditional
remaining integral of $|\eta|^2ds\lesssim (1+|Y|^2)^{-1}dv$ by a fixed
$K$. Integrating over ordered time simplices gives its $n$th moment
at most $n!K^n$. Therefore
\[
 \E M_t^a=\E_{\rm tilt}\exp\left(\tfrac12 a(a-1)
                     \int_0^t|\eta|^2ds\right)\le 2
\]
for $a>1$ sufficiently close to one, uniformly up to the endpoint.
Fatou and continuity of $X$ exclude an atom at zero at $s=1$.
Uniform integrability, the terminal value
$U(0+,x)=\tfrac p2\sqrt{p-1}|x|^{-d}$ off zero and the value
$U(1,0)=pK_p/2$ prove both assertions.

\paragraph{A feasible current coupled to the diffusion}
\label{planar:sec:sub-trial}
Use the sharp cutoff, rates, modes and primitives of
Section~\ref{planar:sec:gaussian-next-order}. In this subsection only, set
$b=\sqrt T$, $r=1-s$, and use probability times normalized area for
norms and probabilities of fields. The source $f_s$ is still divided
by $\sqrt{v_\Lambda}$. We construct a field $X_s(x)$ having at every
$x$ the Bellman diffusion law, and an exactly feasible current $Y_s$.
For any fixed finite $n\ge2$ the construction can be chosen so that
\begin{align}
 \sup_s\|Y_s-X_s\|_n&\le C_n b^{-1}\sqrt{1+\log b},
 \label{planar:eq:sub-trial-close}\\
 \sup_s\big|\E\fint u(r,Y_s)-K_p\big|
   &\le C_n b^{-2}(1+\log b).
 \label{planar:eq:sub-trial-value}
\end{align}
For the second estimate take $n$ also larger than $2\gamma/(\gamma-d)$.
Write $A_0=G/2$, $A_1=\sum_k\rho_k a_k\otimes a_k$,
$C=A_0^{1/2}A_1^{-1/2}$ at $(r,X_s(x))$. Even a partial shell has
uniformly elliptic $A_1$. Indeed the rates pair orthogonal directions
with equal weight and $a_k$ is a uniformly conditioned linear image
$H^{-1}\theta_k$ divided by $\theta_k^TH^{-1}\theta_k$.
Both $C$ and $C^{-1}$ are bounded, and their spatial-argument
derivatives have norm $O(r^{-1/2})$. On a complete shell of lower
radius $R$, $|C-I|\lesssim R^{-1}$ by angular lattice counting,
uniformly in the argument because the normalized Hessian shapes lie
in a compact ellipticity class.
Drive the field $X$ at each point by the increments
$C a_k g_{k,\alpha}\sqrt{\rho_k}\,d\beta_{k,\alpha}$.
Its covariance is exactly $A_0$. Smooth coefficients give the flow on
each positive-time strip and bounded quadratic variation gives the
terminal field in every finite annealed $L^n$. In particular
\eqref{planar:eq:sub-negative} applies pointwise.

Until $r=D_n/T$, with $D_n$ a sufficiently large fixed constant,
drive $Y$ by the increments with coefficients
\[
 B_{k,\alpha}=a_k g_{k,\alpha}
                  +\psi_{k,\alpha}{\cal R}\nabla_x c_k
 =\theta_k g_{k,\alpha}+{\cal R}\nabla_x(c_k\psi_{k,\alpha}).
\]
After this stopping time use $B_{k,\alpha}=\theta_k g_{k,\alpha}$.
Thus $\Div Y_s=f_s$ in distributions. Choose $D_n$ larger than the
upper bound on $T$ times the duration of any one shell. On the
unstopped interval,
\[
 \|\nabla_x X_s\|_n^2\le C_n R(s)^2/T.
\]
Indeed differentiation of the stochastic equation gives additive
coefficients with squared sum $O(R(s)^2)$ and multiplicative ones
with squared sum $O(r^{-1}|\nabla_x X_s|^2)$. It\^o's inequality for
the $n$th moment and H\"older give
$y'\le C_n R(s)^2+C_n y/r$ for $y=(\E\fint|\nabla_x X_s|^n)^{2/n}$.
One can first add a positive constant inside the norm and pass to zero.
Difference quotients give the same bound and justify differentiation.
The shell durations are at most $C_0/T$, so
$R(t)/R(s)\le C\exp[-cT(s-t)]$ for $t\le s$.
Gronwall gives the claim if $C_n/D_n<c$.
The martingale moment inequality and Minkowski now bound the squared
error norm by
\[
 C_n\left[\int_{r\ge D_n/T}
      \left(R(s)^{-2}+\frac{1}{Tr}\right)ds+D_n/T\right]
 \lesssim_n (1+\log T)/T .
\]
This proves \eqref{planar:eq:sub-trial-close} also at the endpoint.

For the linear energy error, $P_s=D_z u(1-s,X_s)$ is a martingale
with stochastic coefficients $H C a_k g_{k,\alpha}$. Differentiate
the Bellman equation to get the martingale equation. Its polynomial
growth and the bounded covariance of $X$ give the $L^2$ terminal
extension. In its bracket with $Y-X$, the entire derivative of $c_k$
drops out since $\sum_\alpha\psi_{k,\alpha}g_{k,\alpha}=0$.
On complete unstopped shells the remaining bracket density in expectation
is at most $C R^{-1}\E\|H\|$, and after stopping it is at most
$C\E\|H\|$. The latter expectation is bounded by \eqref{planar:eq:sub-negative}.
Thus $|\E\fint P_s\cdot(Y_s-X_s)|=O(T^{-1})$ uniformly.
The Bregman remainder at $X_s$ is bounded by
$C(\sqrt r+|X_s|)^{-d}|Y_s-X_s|^2$. Indeed the integral of
$(\sqrt r+|x+t v|)^{-d}$ on a unit segment is
$O((\sqrt r+|x|)^{-d})$. For $|v|\ge |x|/2$ this follows by projection
onto $v$ and $d<1$, and for smaller $|v|$ it is immediate.
H\"older and \eqref{planar:eq:sub-negative} give \eqref{planar:eq:sub-trial-value},
using $\E u(1-s,X_s)=K_p$.

\paragraph{Small currents of the exact optimizer}
\label{planar:sec:sub-bootstrap}
Let $K_s=\sqrt r+|J_s|$, where $J_s$ is the exact minimizer.
We claim that for some $\beta>d$, uniformly in $s$ and $0<h\le1$,
\begin{equation}\label{planar:eq:sub-ball}
 \mathbb P(K_s\le h)\le C(h^\gamma+b^{-\beta}),\qquad
 \sup_s|E_\Lambda(s)-K_p|\le C b^{-2}.
\end{equation}
The positive-time value Hessian and weighted Jacobian estimates used in
\eqref{planar:eq:gaussian-shell-est} apply also here. In the approximation
for \eqref{planar:eq:all-p-flux-gradient} the continued logarithmic derivative
lies in $[p-1,1]$. This gives a uniform lower bound $c|z|^p-C$ by
integration starting at radius one. An $L^p$ bound on the currents
therefore controls their means. The uniform gradient estimate and
Morrey compactness then work as before. On positive-time strips the
value Hessian is bounded above using $H\lesssim r^{-d/2}I$.
The fixed-cutoff endpoint continuity follows also from
$0\le u(r,z)-|z|^p\lesssim r^{p/2}$.

Write $D_s$ for the expected relaxed shell error, averaged with the
rates, before adding the angular counting error. The square completion
and, independently, the linear feasible trial and positivity give
\begin{equation}\label{planar:eq:sub-two-bounds}
 |D_s|\le C b^{-2}\E\fint K_s^{-2-d}|F_\Lambda|^2,
 \qquad |D_s|\le C\E\fint K_s^{-d},
 \quad F_\Lambda=(\sqrt T/R)f_s .
\end{equation}
The law of $F_\Lambda$ has bounded moments of every fixed order.
On complete shells the angular error is bounded by
$C R^{-1}\E\fint K_s^{-d}$, and on the final partial shell by
$C\E\fint K_s^{-d}$. These estimates also hold for partial time
integrals. Initially $K_s\ge\sqrt r$. Integrate the first bound for
$r\ge b^{-2}$ and the second below $b^{-2}$ to get
$\sup_s|E_\Lambda(s)-K_p|\le C b^{-p}$, including the angular term.
For the latter, $R$ grows exponentially in $T$ after $s=1/2$, and
the possible partial shell has duration $O(b^{-2})$.

Suppose that the value error is $O(b^{-e})$ for some $p\le e<2$.
By first variation and \eqref{planar:eq:sub-trial-value} the expected
Bregman distance of $Y_s$ from $J_s$ is $O(b^{-e})$. Its pointwise
lower bound is $c(\sqrt r+|Y_s|+|J_s|)^{-d}|Y_s-J_s|^2$ by the
Hessian bound, also at $r=0$ by continuity. Put
$H_*=\max(4h,b^{-e/(p+\gamma)})$. On
$K_s\le h$, $|X_s|\ge 4H_*$ and $|Y_s-X_s|\le H_*$ the distance
is at least $cH_*^p$. On $K_s\le h$ we also have $\sqrt r\le h$.
Using \eqref{planar:eq:sub-negative} for the diffusion and Markov's
inequality for \eqref{planar:eq:sub-trial-close} proves
\[
 \mathbb P(K_s\le h)\le C(h^\gamma+b^{-\beta_e}),
 \qquad \beta_e=e\gamma/(p+\gamma).
\]
Indeed $e/(p+\gamma)\le2/(p+\gamma)<1$; choose $n$ once so large
that the error probability from \eqref{planar:eq:sub-trial-close} is
$O(b^{-2})$ for all these choices.

Fix $0<\theta<1$ sufficiently close to one that
$2\theta\gamma/(p+\gamma)>d$; this is possible precisely because
$\gamma>d$ and $p=2-d$. H\"older bounds the measure of the same
sublevel set weighted by $|F_\Lambda|^2$ by
$C(h^{\theta\gamma}+b^{-\theta\beta_e})$.
Integrating the distribution function starting at $\sqrt r$ gives
\begin{align*}
 \E\fint K_s^{-2-d}|F_\Lambda|^2
 &\le C[1+r^{-(2+d-\theta\gamma)/2}
                 +b^{-\theta\beta_e}r^{-(2+d)/2}],\\
 \E\fint K_s^{-d}&\le C[1+b^{-\beta_e}r^{-d/2}].
\end{align*}
Here $d<\theta\gamma<2$. Splitting again at $b^{-2}$ improves the
value error to $O(b^{-2}+b^{-(p+\theta\beta_e)})$, also for the
partial-shell angular error. Iterate $e\mapsto
\min(2,p+\theta e\gamma/(p+\gamma))$. Its uncapped affine map
has fixed point strictly larger than two, so finitely many iterations
give exponent two. Reusing any $e<2$ sufficiently close to two gives
\eqref{planar:eq:sub-ball} with $\theta\beta>d$.

There is also terminal uniform integrability at the correction scale:
\begin{equation}\label{planar:eq:sub-shell-ui}
 \lim_{\epsilon\downarrow0}\limsup_{\Lambda\to\infty}
 T\int_{1-\epsilon}^1|D_s|\,ds=0 .
\end{equation}
Use the first estimate down to $r=h_0 b^{-2}$ at fixed $h_0>0$.
After multiplication by $T$, its residual term integrates to
$O(h_0^{-d/2}b^{d-\theta\beta})$. The other singularity is integrable.
On $0<r<h_0 b^{-2}$ the second estimate costs $O(h_0)+o(1)$ in
these units. Send $h_0$ to zero. For angular counting on a partial
shell let $m_0=T$ times its duration. Lattice-square comparison bounds
the relative angular error by $C\min(1,1/(R m_0))$, since the
unnormalized discrepancy is $O(R^{-1})$. Its contribution multiplied
by $T$ is at most $C/R+O(b^{d-\beta})$. On full shells in the
first half of the time interval use the summable $C/R$ bound.
For every fixed initial shell $Y_s,X_s,J_s\to0$ in probability,
by the trial, the value gap and weighted convexity. Thus isotropy at
the origin makes its angular error tend to zero. The remaining complete
shells after $s=1/2$ have exponentially large $R$ and the displayed
bound on $\E K_s^{-d}$ is integrable uniformly. The total angular error
is consequently $o(T^{-1})$.

The same estimates give a quantitative coupling, uniformly up to $s=1$:
\begin{equation}\label{planar:eq:sub-sharp-coupling}
 \|J_s-X_s\|_p\le C b^{-1}\sqrt{1+\log b}.
\end{equation}
Indeed H\"older with exponents $2/p,2/d$ converts the expected
weighted squared distance of $J_s,Y_s$ into an $L^p$ norm bounded
by its square root times a constant, using their bounded $p$-moments.
Apply \eqref{planar:eq:sub-trial-close} and \eqref{planar:eq:sub-ball}.
For the local gradient identification on a compact interior strip,
the same weighted convexity applied to the independent removed
linear current gives \eqref{planar:eq:gaussian-low-separation} with the
$L^2$ distance replaced by the $L^p$ distance (before squaring).
The trial gap is $O_\epsilon((N+1)/T)$ since $H$ is bounded above
on the strip. The zero-mode test with $\chi_A$ consequently holds
in $L^p$, which still excludes a nonzero constant component. All
gradient compactness estimates use the unchanged $q_p>2$ bound.
On this strip the weight $(\sqrt r+|J_s|)^{-2-d}$ is bounded.
Consequently the interior localization and spectral identification of
$\mathcal C_p$ apply. Equations \eqref{planar:eq:sub-shell-ui} and
\eqref{planar:eq:sub-negative} justify the terminal integration for the
prelimit and limiting coefficients, respectively (use the preceding
layer-cake bound with zero residual for $X_s$). This proves
\eqref{planar:eq:gaussian-fourier-final} for $1<p<2$.

\paragraph{Gaussian covariance comparison and histogram currents}
\label{planar:sec:sub-hist}
Return to the physical torus of side $m$ and write $b=b_m$.
For a normalized current $j$ put $w_b(j)=(b^{-1}+|j|)^{-d}$.
We give the comparison uniformly along the covariance interpolation
in \eqref{planar:eq:gaussian-low-project}. For fixed $0<\delta<1$ take two
independent low white noises and use
$\sqrt{1-v}\,\xi_<^{(1)}+\sqrt v\,P_1\xi_<^{(2)}$, $0\le v\le1$,
together with the independent $P_1\xi_>$. Include also the sharp
low-frequency source alone. Let $J$ minimize the energy for any of
these sources, with integrand either $h(z)=|z|^p$ or
$h_\epsilon(z)=(\epsilon^2+|z|^2)^{p/2}$, $0<\epsilon\le1$.
There exist $g>d$, $c>0$ such that
\begin{align}
 \mathbb P(|J|/b\le h_0)&\le C(h_0^\gamma+b^{-g}),\label{planar:eq:sub-hist-tail}\\
 \|(J/b)-X_1\|_p&\le C b^{-c}
 \quad\hbox{under a coupling}.\label{planar:eq:sub-hist-law}
\end{align}
Constants in these two estimates can depend on $\delta$ and are
uniform in $v$ and $\epsilon$. The letter $X_1$ in a coupling denotes
a field with the stated one-point law.

Here are the details. Split at physical frequency $b^{-4}<\delta$,
and retain below this frequency the unprojected combined white noise.
Its sharp power optimizer $J_0$ satisfies \eqref{planar:eq:sub-ball} and
\eqref{planar:eq:sub-sharp-coupling} in units of its true linear standard
deviation $b_0=b(1+O(b^{-2}\log b))$. Replacing $b_0$ by $b$ preserves
the bounds in \eqref{planar:eq:sub-ball} and gives a polynomial coupling rate.
The source difference has a feasible current $W+e$. Here $W$ comes
from the independent higher frequencies and has
$\sup_x\|W(x)\|_n\le C_n\sqrt{1+\log b}$ for fixed $n<\infty$.
For the unprojected middle frequencies this is the annular variance
sum. For their projection add the cellwise currents for $P_1-I$
of size $C|q|/m$ per mode from \eqref{planar:eq:gaussian-low-project}.
Their summed pointwise variance is $O(1)$. The remaining projected high
frequencies satisfy \eqref{planar:eq:gaussian-micro-moments}. The low projection
error $e$ need not be independent, but the same cellwise bounds give
$\sup_x\|e(x)\|_n\lesssim_n b^{-8}$ by summing $|q|^2/m^2$ up to $b^{-4}$.
All bounds apply as well at the ends of the interpolation.

The power Bregman bound in physical variables is
\begin{equation}\label{planar:eq:sub-bregman}
 b^d D_h(bj,w)\le C\min\{|j|^{-d}|w|^2,b^d|w|^p\}
          \le C w_b(j)(1+|w|^2),
\end{equation}
with the first term of the minimum omitted at zero. Integrating
\eqref{planar:eq:sub-ball} gives a bounded moment of order $1+\eta$ of
$w_b(J_0/b)$ for some $\eta>0$, since both $\gamma$ and $\beta$
exceed $d$. Thus $J_0+W$ has expected energy at most the sharp
minimum plus $C b^{-d}(1+\log b)$ by centering, independence and
\eqref{planar:eq:sub-bregman}. Adding $e$ changes the expected energy by
$O(b^{p-1}b^{-8})$, by H\"older and the power difference inequality.
The minimum with the full source is at least the sharp minimum minus
the same order of error: first omit $e$, use conditional Jensen for
the convex value function, then transfer minima by the linear
current $e$. All these trials and optimizers have annealed $L^p$
norm $O(b)$ by the linear-current test.

These upper and lower bounds on the trial gap hold also with
$h_\epsilon$, up to $O(b^{-d}(1+\log b)^C)$. The lower bound follows
from $h_\epsilon\ge h$. For the upper bound use
$h_\epsilon(z)-h(z)\le C\epsilon^2(\epsilon+|z|)^{-d}$.
At $|J_0|\ge2(1+|W|)$ the difference at $J_0+W$ is at most
$C b^{-d}w_b(J_0/b)$. On the complement use the bound $C$ and
\eqref{planar:eq:sub-ball} conditionally on $W(x)$, or truncate $|W|$ at
$b^a$ with $a>0$ so small that $(1-a)\gamma>d$, and apply a
sufficiently high moment. This costs $O(b^{-d})$.
The gradient bound $|Dh_\epsilon(z)|\lesssim 1+|z|^{p-1}$ handles $e$.

In units $b^p$ the expected Bregman distance of the trial from $J$
is consequently $O(b^{-2}(1+\log b)^C)$. Weighted convexity applies
with weight $(\epsilon/b+|J/b|+|(J_0+W+e)/b|)^{-d}$, also for
$\epsilon=0$. It gives \eqref{planar:eq:sub-hist-law}. For the tail use the
same comparison of a small optimizer and a large trial as in
Section~\ref{planar:sec:sub-bootstrap}, now with $J_0/b$ as reference.
Choose $e_0<2$ close enough to two, put
$H_*=\max(4h_0,b^{-e_0/(p+\gamma)})$, and use the high moments of
$(W+e)/b$ to bound the probability that it exceeds $H_*$ by
$O(b^{-2})$. Since $H_*>1/b$ for large $b$, the regularizing
$\epsilon/b$ preserves the lower Bregman bound $cH_*^p$ on the
disagreement. The new residual exponent can be taken to be
$g=\min(\beta,e_0\gamma/(p+\gamma))>d$. This proves
\eqref{planar:eq:sub-hist-tail}.

In particular for fixed $0<\epsilon\le1$,
\begin{equation}\label{planar:eq:sub-regularized-mean}
 \E\fint (\epsilon/b+|J|/b)^{-d}\ \longrightarrow\ \E|X_1|^{-d}
\end{equation}
uniformly in $v$, for either choice of integrand. To check uniform
integrability, integrate the tail down to $\epsilon/b$; below a
fixed radius $a$ the resulting bound is
$C a^{\gamma-d}+C_\delta\epsilon^{-d}b^{d-g}$.
Then use \eqref{planar:eq:sub-hist-law} away from zero. Thus the limiting
bound in \eqref{planar:eq:sub-regularized-mean} is independent of $\delta$
and $\epsilon$. For $h_\epsilon$ the finite-dimensional value Hessian
upper bound in the covariance interpolation uses the weight
$C(\epsilon+|J|)^{-d}$. This regularized Hessian is bounded on all
of current space. One may mollify the finite-dimensional value:
its Hessian is bounded above distributionally by the linear trials,
as follows by the symmetric second-difference inequality. More
explicitly, for fixed $m,\epsilon$, the mean-zero finite source span
has a bounded linear divergence right inverse. Convergence of source
coordinates implies strong $L^p$ convergence of the minimizers by
trial transfer and weighted convexity. Hence the upper quadratic
majorants obtained by integrating the bounded continuous Hessian
against the bounded linear trials are continuous in the source.
Convolution and passage to the limit preserve those bounds even at
a singular covariance. The projected high source depends on finitely
many cell coefficients. Interpolating and applying Cauchy--Schwarz for
the mixed Hessian as in \eqref{planar:eq:gaussian-low-project} gives in units
$b^{-d}$ a limsup error at most $C_p\delta^2$, by
\eqref{planar:eq:sub-regularized-mean}. At each endpoint the difference
of the regularized and power minima is at most the integral of
$C\epsilon^2(\epsilon+|J|)^{-d}$ at the power minimizer. Its
normalized limsup is $O_p(\epsilon^2)$. Sending $\epsilon$ to zero
gives the required low-projection estimate in limsup form.

For the terminal response at fixed $\delta$, use the compact
primal and dual trials of \eqref{planar:eq:gaussian-terminal-bregman}.
Here are the integrability changes in passing to the frozen limit.
For the primal trial the global bound is \eqref{planar:eq:sub-bregman};
$w_b(j)$ has a bounded $(1+\eta)$-moment by
\eqref{planar:eq:sub-hist-tail}. The independent microscopic field $W$
has all moments at fixed $\delta$. At fixed kernel, amplitude and
background cutoffs the solenoidal correction and its coefficient
derivative are bounded. On the exceptional set where the smoothed
clipped background differs by a fixed amount from the original
clipped background, its probability is $O(b^{-2})$ by
\eqref{planar:eq:gaussian-clipped-background}. H\"older therefore removes
its entire primal cost. On the complementary compact background
annulus Taylor convergence follows first at bounded $W$, and then
by its higher moments. Off the support of the background cutoff the
trial is $W$ alone; its small-background contribution is bounded by
$C_\delta\E[w_b(j)\mathbf1_{|j|<a}]$, with limsup $O_\delta(a^{\gamma-d})$.
The large-background contribution tends to zero by $d>0$.
For the dual use $p'=p/(p-1)>2$ and the bound
\[
 H_b^*(j,D)\le C_p(|j|^d |D|^2+b^{2-p'}|D|^{p'}).
\]
For a bounded dual trial its cost on the exceptional set tends
to zero by $d<p$ and the $p$-moment of $j$. On the annulus its
Taylor limit is the quadratic conjugate. In the frozen limits the
cutoff removal uses the same multiplier contractions, and the only
lost energies are bounded by the expected quadratic energy at
$X_1$ outside expanding annuli, integrable by \eqref{planar:eq:sub-negative}.
This proves \eqref{planar:eq:gaussian-terminal-micro}. The angular average,
the scalar moment \eqref{planar:eq:sub-negative}, and the low-projection
estimate just proved now give \eqref{planar:eq:gaussian-next-final} for
$1<p<2$ by the same cutoff subtraction.

\subsubsection{Gaussian shells on a surface}\label{proof:surfaces-s2}

Let $L_g=-\Delta_g$ and let $(e_j,\lambda_j)$ denote its real orthonormal
eigenfunctions and positive eigenvalues. Use sharp cutoffs with all shells
complete, of radii $[R,eR)$ for successive $R$ in a fixed geometric sequence.
Put $T=\log\Lambda$ and $v_\Lambda=\sum_{0<\lambda_j<\Lambda^2}\lambda_j^{-1}$.
Weyl's law and partial summation give
\begin{equation}\label{surfaces:eq:v}
 v_\Lambda=\frac{\log\Lambda}{2\pi}+h_M+\frac{\gamma_{\rm E}}{4\pi}
 +O_M(\Lambda^{-1}).
\end{equation}
Indeed, if $V(x)=\sum_{0<\lambda_j<x}\lambda_j^{-1}$, the heat sum is
$\int_0^\infty e^{-z}V(z/t)\,dz$. The shift between the sharp and heat
finite parts is determined by $\int_0^\infty e^{-z}\log z\,dz=-\gamma_{\rm E}$.

For a positive matrix field $H$ on $TM$ define
\[
 Q_H(f)=\min_{\Div B=f}\int_M |B|_H^2\,dA,\qquad
 \cQ_R(H)=\sum_{R\le\sqrt{\lambda_j}<eR} Q_H(e_j),\qquad
 m_R=\sum_{R\le\sqrt{\lambda_j}<eR}\lambda_j^{-1}.
\]
The complex version is the sum of the two real quadratic forms. For
$H=H(r,J)=D_z^2u(r,J)$ use the radial Bellman profile of \cref{proof:planar-s2} and write $K=\sqrt r+|J|$. Its estimates include
$H\asymp_p K^{p-2}I$ and $|D_zH|\lesssim_p K^{p-3}$.

\subparagraph{Curved weighted gradient estimate.}
If $\Div J=f$ and $\nabla(D_z u(r,J))$ is symmetric, then for smooth
nonnegative radial weights $w$,
\begin{equation}\label{surfaces:eq:weighted}
 \int_M w(|J|)|\nabla J|^2\,dA\lesssim_p
 \int_M w(|J|)|f|^2\,dA+
 \int_M |K_g|\int_0^{|J|}a w(a)\,da\,dA,
\end{equation}
where $K_g$ is Gauss curvature. In an oriented frame with connection $\omega$,
set $U(a)=\int_0^a t w(t)dt$ and let $\mathcal R$ be quarter-turn rotation.
The one-form $U(|J|)|J|^{-2}\langle\mathcal RJ,\nabla J\rangle$ is smooth
at $J=0$ for a smooth radial weight. Its exterior derivative is
$(w(|J|)\det\nabla J-K_g U(|J|))dA$, since $d\omega=-K_gdA$.
The symmetry of $H\nabla J$ gives
$|\nabla J|^2\lesssim_p (\tr\nabla J)^2-2\det\nabla J$ by similarity to a
symmetric matrix. Stokes now gives \eqref{surfaces:eq:weighted}. Use the orientation
double cover if necessary and smooth positive-$r$ weights by approximation.

We also use $\|\nabla J\|_q\lesssim_{p,M}\|f\|_q+\|J\|_p$ for some fixed
$q>2$. To obtain it, localize in conformal charts. The curl versus trace-free
derivative inequality from the torus proof holds in Euclidean coordinates
with an added $C|J|$ term from the conformal factor and the cutoff. The
Euclidean div--curl multiplier into the trace-free derivative has norm one
on $L^2$ and norm tending to one as $q\downarrow2$. Absorption and summation
give the bound with $\|J\|_q$ on the right. Compact interpolation on $M$
absorbs this into $\varepsilon\|\nabla J\|_q+C_\varepsilon\|J\|_p$.
In particular at each fixed positive $r$ one can regularize the profile
outside large $|J|$ as in \cref{planar:sec:multiscale-block}, use the estimate and Morrey
to get a bounded current independently of that regularization, and then
use smooth uniformly elliptic scalar regularity on the bounded range.
For the power integrand at $r=0$, regularize at the origin by
$(\varepsilon^2+|z|^2)^{p/2}$ and use the same condition number and
weak compactness. This gives the covariant $W^{1,q}$ estimate for the
power minimizer, including bounded histogram sources.

\subparagraph{Localized waves represent the exact shell covariance.}
At scale $R$, take normal charts of radius comparable to $\delta=R^{-1/3}$
with bounded overlap, and a partition $\sum_\alpha\chi_\alpha^2=1$ supported
strictly inside the charts, with $|\partial^k\chi_\alpha|\le C_k\delta^{-k}$.
Write $m_\alpha$ for the area density in normal coordinates. Let
\[
 g_{\alpha,\zeta}=\chi_\alpha m_\alpha^{-1/2}e^{i\zeta\cdot x_\alpha},
 \qquad d\nu(\zeta)=(2\pi)^{-2}d\zeta.
\]
By Plancherel these functions constitute a continuous Parseval frame in
$L^2(dA)$. If $P_R$ is the orthogonal projector on the shell, then
\begin{equation}\label{surfaces:eq:frame}
 \cQ_R(H)=\sum_\alpha\int Q_H(P_Rg_{\alpha,\zeta}),d\nu(\zeta).
\end{equation}
This trace identity is basis independent. For real forcing the integrand
represents the real and imaginary parts, with the same measure $d\nu$.

The inner annulus $I_R$ is obtained by deleting edge strips of width
$R^{3/4}$ from $[R,eR)$. On it one may replace $-L_g^{-1}P_Rg_{\alpha,\zeta}$
by
\[
 \psi_{\alpha,\zeta}=-|\zeta|^{-2}g_{\alpha,\zeta}.
\]
More precisely, for some $\eta>0$, the pointwise sum and integral over
$I_R$ of the squared gradient differences is $O(R^{-\eta})$, and the
pointwise sum and integral over its complement of
$|\nabla L_g^{-1}P_Rg_{\alpha,\zeta}|^2$ is $O(R^{-\eta})$.
Here is a derivation. With $q_0=|\zeta|^2$, conjugate $L_g-q_0$ by its
phase in normal coordinates. In scaled bump seminorms the resulting
operator is $O(R^2\delta^2+R/\delta+\delta^{-2})=O(R^{4/3})$, with a loss
of at most two seminorm orders at each application. Thus its $j$th
power on the bump has scaled seminorms $O_j(R^{4j/3})$.
The spectral gap from $q_0$ to the complement of the shell is at least
$cR^{7/4}$. Arbitrarily many powers bound the off-shell component of
each $(L_g-q_0)^jg_{\alpha,\zeta}$ by arbitrarily negative powers of $R$
in each fixed Sobolev norm. For example apply the spectral theorem to
$(1+L_g)^k(L_g-q_0)^{j+N}g_{\alpha,\zeta}$ and divide by the gap to
the power $N$. On the shell, expand the reciprocal $1/\lambda$ at $q_0$
to a fixed high order with the exact geometric-series remainder. The
terms after the first have supported amplitudes whose gradients have
squared integral over $I_R$ at most $CR^{-4/3}$ pointwise by bounded
overlap, and the remainder can be made negligible by Sobolev embedding.

For the complement, differentiated local Weyl asymptotics and partial
summation give, in orthonormal frames, uniformly in $x$,
\begin{equation}\label{surfaces:eq:tensor}
 \sum_{j\text{ in shell}}\lambda_j^{-2}\nabla e_j\otimes\nabla e_j
 =\frac1{4\pi}I+O_M(R^{-1}).
\end{equation}
For this annulus the ordinary $O(R^{n-1+j+k})$ local Weyl remainder with
derivatives suffices \cite[eqs.~(3)--(5)]{CH}. The principal gradient
part of the inner-annulus packets has the same tensor with error
$O_M(\delta^2+R^{-1/4})$, by angular integration and the partition of
unity. Its amplitude derivative costs $O((R\delta)^{-1})$ in square-root
covariance norm. Subtract the inner-annulus tensor from the full tensor
\eqref{surfaces:eq:tensor}. The difference is positive semidefinite for the exact
packet currents, yielding the stated bound on the discarded energy.

For arbitrary $H\asymp K^{p-2}I$, replacing \eqref{surfaces:eq:frame} by the sum
and integral of $Q_H(\Delta_g\psi_{\alpha,\zeta})$ over $I_R$ has error
at most $C R^{-\eta'}\int K^{p-2}$, with $\eta'>0$. Indeed the length
$Q_H^{1/2}$ obeys the triangle inequality, and the gradient inverse is an
admissible current. Apply Cauchy--Schwarz in the packet indices and use
the preceding uniform pointwise bounds.

\subparagraph{Square completion and a summable bound.}
For one localized wave write $\psi=e^{i\varphi}\alpha_0$ with compactly
supported amplitude, let $\theta=\nabla\varphi/|\nabla\varphi|$, and put
\[
 a=\frac{H^{-1}\theta}{\theta^TH^{-1}\theta}=\theta+c\mathcal R\theta,
 \quad \lambda=(\theta^TH^{-1}\theta)^{-1},\quad
 V=(I+c\mathcal R)\nabla\psi,\quad D=HV-\lambda\nabla\psi.
\]
The vector $D$ contains only the amplitude derivative. The field
$B^0=\nabla\psi+\mathcal R\nabla(c\psi)=V+\psi\mathcal R\nabla c$ is exactly
admissible for $\Delta_g\psi$. For $B=B^0+S$, $\Div S=0$, expansion and
integration by parts give the identity
\begin{align}\label{surfaces:eq:completion}
 \int|B|_H^2-\int|V|_H^2={}&
 \int|S+\psi\mathcal R\nabla c+H^{-1}(D-\psi\nabla\lambda)|_H^2
 -\int|D-\psi\nabla\lambda|_{H^{-1}}^2 \notag\\
 &-\int\lambda\,\mathcal R\nabla c\cdot\nabla|\psi|^2.
\end{align}
In fact $\Div(B-V)=\mathcal R\nabla c\cdot\nabla\psi$. The cross term
with $\nabla(\lambda\psi)$ integrates to the last line of
\eqref{surfaces:eq:completion}. The formula uses a local orientation on the support
and zero extension for the rotated gradient. It applies on nonorientable
surfaces as well.

Test with $S=0$ and drop the nonnegative square for the opposite bound.
The bounds on the two coefficient gradients are
$|\nabla c|\lesssim 1+|\nabla J|/K$ and
$|\nabla\lambda|\lesssim K^{p-2}+K^{p-3}|\nabla J|$.
The amplitude derivative costs $O((R\delta)^{-2})\int K^{p-2}$ after
summing its squared norm. Bound the last integral by Cauchy--Schwarz and
Young using the same two quantities as for the square. The principal
transport energy $\int|V|_H^2$ is evaluated by the angular identity
$\int(\theta^TH^{-1}\theta)^{-1}d\sigma(\theta)=\sqrt{\det H}$
for probability angular measure. The errors from the normal metric,
edge strips, and amplitude are polynomially small in $R$. Since
$m_R=(2\pi)^{-1}+O(R^{-1})$, the result is
\begin{equation}\label{surfaces:eq:shell}
 \left|m_R^{-1}\cQ_R(H)-\int_M\sqrt{\det H}\,dA\right|
 \le C R^{-2}\int_M K^{p-4}|\nabla J|^2\,dA
      +C R^{-\eta'}\int_M K^{p-2}\,dA.
\end{equation}
There is also the bound $C\int K^{p-2}$ for the left side by positivity,
\eqref{surfaces:eq:tensor}, and linear-current trials. This handles the lowest
shells with constants depending on $M$.

\subsubsection{Integration of the shell bound}\label{proof:surfaces-s3}

Reveal each shell by independent Brownian coefficients over a time
interval of length $m_R/v_\Lambda$, using the same variance fraction
for each eigenfunction in that shell. The normalized forcing $f_s$ starts
at zero and ends at $\xi_\Lambda/\sqrt{v_\Lambda}$. Let $J_s$ minimize
$\int u(1-s,J)$ under $\Div J=f_s$. Write $K_s=\sqrt{1-s}+|J_s|$ and
$E(s)=\E\cE(1-s,f_s)$ for this expected minimum. The derivative of the
minimum in $r$ is $\int\partial_r u(r,J)$ and its Hessian in the forcing
direction $f$ is $Q_H(f)$. The latter follows by differentiating the
Euler equation for the scalar potential on the mean-zero subspace,
where the uniformly elliptic linearization is invertible at each fixed
smooth positive-time solution. Thus It\^o gives $E'(s)$ as one half the
expected signed expression in \eqref{surfaces:eq:shell}. At fixed cutoff the
linear current of $f_1-f_s$ tends to zero in every finite annealed norm.
Adding or subtracting it from the two minimizers and using the
growth bounds on $u(r,z)-|z|^p$ gives convergence of the energies.
Those bounds are $Cr^{p/2}$ for $p<2$ and
$Cr(1+|z|^{p-2})$ for $p\ge2$. They also give convergence of
the integrand error on the minimizing fields. Uniform or weighted
convexity for $|z|^p$ then gives strong annealed $L^p$ convergence
to the terminal power minimizer. Thus the terminal estimates can
be taken at $s=1$.

Linear trials give bounded annealed $p$-moments of $J_s$ uniformly in
$s,\Lambda$. At a shell of radius $R$ the random field
$F_s=\sqrt T f_s/R$ has bounded annealed moments of every fixed order by
local Weyl estimates. For $p>2$, \eqref{surfaces:eq:weighted} and \eqref{surfaces:eq:shell}
give at $r=1-s$
\begin{equation}\label{surfaces:eq:super}
 |E'(s)|\lesssim T^{-1}\bigl(1+r^{\min(0,(p-4)/2)}\bigr)+R^{-\eta'}.
\end{equation}
For $p\ge 4$ use H\"older with the $p$-moment of $J_s$ and the Gaussian
moments of $F_s$. The curvature term in \eqref{surfaces:eq:weighted} is bounded by
moments of $1+|J_s|^p$ for all $p>2$.

For the lowest shells $R\le T^C$, the time interval has length
$s_*=O(\log T/T)$. Its integrated expected error is $O(s_*^2)$ for all
$1<p<\infty$. To see this, compare every $Q_H$ to $Q_{h_0I}$, with
$h_0I=H(r,0)$. The primal test uses the linear current and the dual test
its momentum at $h_0I$. The integrated differences are bounded by a
constant times $\int(|H-h_0I|+|H^{-1}-h_0^{-1}I|)$. The same bound
holds for the difference of the angular term. On $r\ge1/2$ the integrand
is bounded by $C(u(r,J)-u(r,0))$, by evenness and smoothness near zero
and the power bounds at infinity. The linear Gaussian trial has pointwise
variance $O(s)$ by \eqref{surfaces:eq:tensor}, including the finitely many lowest
shells. Its expected energy excess is $O(s)$. This proves the claim.
Take $C$ large so the $R^{-\eta'}$ error above $T^C$ is negligible.
Integrating \eqref{surfaces:eq:super} proves the bounded correction and terminal
uniform integrability for $p>2$.

\subparagraph{Subquadratic endpoint.}
Set $d=2-p\in(0,1)$. In \eqref{surfaces:eq:weighted} with $w=K_s^{-2-d}$ the curvature
term is at most $C r^{-d/2}$. Above $T^C$ the two resulting bounds are
\begin{equation}\label{surfaces:eq:sub}
 |E'(s)|\lesssim T^{-1}\E\int K_s^{-2-d}|F_s|^2 + R^{-\eta'}r^{-d/2},
 \qquad |E'(s)|\lesssim \E\int K_s^{-d}.
\end{equation}
The sine--cosine bracket cancellation used by the torus bootstrap can be
retained. Use a cylindrical Brownian motion on the real and imaginary
packet indices of \eqref{surfaces:eq:frame}, so its image under the exact shell
forcing operator is the given finite-rank Brownian forcing. Divide all
packet increments by $\sqrt{m_R}$. The uncorrected tangential diffusion
increment is $a\,i|\nabla\varphi|\psi$ on the inner annulus and zero on
the other indices. By the same pointwise angular integral its covariance
$A_1$ differs by $O(R^{-\eta'})$ from the Bellman covariance
$A_0=\tfrac12\sqrt{\det H}\,H^{-1}$, uniformly in the background argument.
Use $C_0=A_0^{1/2}A_1^{-1/2}$ to correct the noise. The resulting tangent
diffusion $X$ has the Bellman law in each fiber. For the feasible process
$Y$, start from the exact linear shell increments and add the rotated
gradient $\mathcal R\nabla(c\psi)$ on the inner annulus, with $c$ evaluated
at $X$. It is exactly feasible for the actual spectral forcing, even
though the compactly supported primitive used in the added term is only
an approximation to the exact primitive.

Use independent pointwise Bellman noise for $X$ on the lowest interval
and on $r<D_q/T$, and use the linear trial for $Y$ there. A fixed finite
family of local orthonormal frames multiplied by a square partition of
unity realizes the required independent noise. On the middle interval
the sum of the squared explicit spatial derivatives of the tangent noise,
with the background fixed, is $O_q(R^2)$. Indeed each derivative falls on
the phase, the bump, the metric or the frames. The covariance correction
has the same bound by uniform ellipticity. The sum of squares of fiber
derivatives is $O_q(r^{-1})$ by the profile bounds. Differentiating the
stochastic equation therefore gives, for
$y(s)=\|\nabla X_s\|_{L^q(\Omega\times M)}^2$,
$y'\le C_q(R^2+y/r)$. The low interval gives $y(s_*)\lesssim s_*$.
Successive shell widths $O(T^{-1})$ imply
$R(t)/R(s)\le C\exp[-cT(s-t)]$ for $s_*\le t\le s$.
Choosing $D_q$ large and integrating gives $y(s)\lesssim R(s)^2/T$.
These inequalities can also be obtained by difference quotients before
taking spatial derivatives. The square function for the difference of
$Y$ and $X$ on the middle interval is bounded in $L^{q/2}$ by the integral
of $C(R^{-\eta'}+1/(Tr))$, using the packet approximation and the bound
on $y$. The two omitted intervals cost $O((1+\log T)/T)$. Consequently
\begin{equation}\label{surfaces:eq:trial}
 \sup_s\|Y_s-X_s\|_q\lesssim_q \sqrt{(1+\log T)/T}.
\end{equation}

In the momentum bracket with $D_z u(r,X)$, the derivative term in the
feasible current vanishes pointwise after the two real noises are summed.
Indeed it is the real part of a product of $i|\nabla\varphi|\psi$ with
the conjugate of $\psi$, times real coefficients. The remaining bracket
terms on the middle interval are bounded by
$C R^{-\eta'/2}\E(\sqrt r+|X|)^{-d}$. The endpoint martingale negative
moment input from the torus proof depends only on the Bellman diffusion,
so it applies here with $\E(\sqrt r+|X|)^{-\gamma}\le C_p$ for some
$\gamma>d$. The lowest and last intervals therefore cost
$O((1+\log T)/T)$ in the bracket. The subquadratic Bregman bound at $X$
is $C(\sqrt r+|X|)^{-d}|Y-X|^2$, obtained by integrating the singular
Hessian along a segment, using $d<1$. With \eqref{surfaces:eq:trial} for sufficiently
large $q$ this bounds the expected trial value minus $K_p$ above by
$O((1+\log T)/T)$ uniformly in $s$.

For completeness the bootstrap exponents are as follows. Write $b=\sqrt T$.
Integrating \eqref{surfaces:eq:sub} with the split $r=b^{-2}$ first gives
$\sup_s|E(s)-K_p|=O(b^{-p})$. If this bound holds with exponent
$e<2$, first variation and the trial comparison bound the expected
Bregman distance of $Y$ to $J$ by $O(b^{-e})$. On $K_s\le h$, except when
$|X|\le4h_*$ or $|X-Y|>h_*$ with $h_*=\max(4h,b^{-e/(p+\gamma)})$,
this distance is at least $c h_*^p$. Hence
$\mathbb P(K_s\le h)\lesssim h^\gamma+b^{-\beta_e}$ with
$\beta_e=e\gamma/(p+\gamma)$. H\"older bounds the $|F_s|^2$-weighted
sublevel measure by $C(h^{\theta\gamma}+b^{-\theta\beta_e})$. Choose
$\theta<1$ close enough to one that $2\theta\gamma/(p+\gamma)>d$.
Layer cake in \eqref{surfaces:eq:sub}, splitting again at $r=b^{-2}$, improves
$e$ to $\min(2,p+\theta\beta_e)$. The affine iteration reaches two in
finitely many steps. With $\theta\beta_e>d$, split for terminal uniform
integrability at $r=h_0 b^{-2}$. The first bound in \eqref{surfaces:eq:sub} after
multiplication by $T$ has residual $O(h_0^{-d/2}b^{d-\theta\beta_e})$.
The second over $r<h_0 b^{-2}$ costs $O(h_0)+o(1)$. This gives
$\lim_{\epsilon\downarrow0}\limsup_{\Lambda\to\infty}
T\int_{1-\epsilon}^1|E'(s)|ds=0$.

Thus at complete-shell cutoffs the argument gives, for $1<p<\infty$,
\begin{equation}\label{surfaces:eq:O}
 G_{p,M}(\Lambda)=K_p v_\Lambda^{p/2}
                 +O_{M,p}(v_\Lambda^{(p-2)/2}),
 \qquad G_{p,M}(\Lambda)=\E\min_{\Div J=\xi_\Lambda}\int_M |J|^p.
\end{equation}
With the same trial, the terminal and interior one-point laws have a
polynomial coupling rate up to logarithms. For $p<2$ use weighted
convexity and the bounded $p$-moments to turn a quadratic Bregman bound
into an $L^p$ distance. For $p>2$ use the ordinary power convexity and
the Taylor bound $C(\sqrt r+|X|+|Y-X|)^{p-2}|Y-X|^2$ for the trial gap.

\subsubsection{Identifying the sharp Gaussian coefficient}\label{proof:surfaces-s4}

At an interior variance time $s$, use a wavelength chart centered at a
uniformly sampled point $U$, and choose its packet chart with conditional
probabilities $\chi_\alpha(U)^2$. All limits in this section are along
sequences of interior variance times converging to $s\in(0,1)$, and of
shell fractions converging to $\tau$. View currents in an orthonormalization
of the normal frame. The background, rescaled gradient and forcing have
the following joint local limit, with the gradient in strong local $L^2$:
\[
 \frac{\sqrt T}{R}\nabla J_s\ \longrightarrow M_{z,\tau},\qquad
 \widehat M_{z,\tau}(q)=
 \frac{H^{-1}q\otimes q}{q^TH^{-1}q}\widehat F_\tau(q),
 \quad z\sim X_s,
 \quad H=H(1-s,z).
\]
Here $F_\tau$ is the flat Gaussian forcing with frequency density
$(2\pi)^{-1}({\bf1}_{|q|<1}+\tau{\bf1}_{1\le|q|<e})$ relative to $dq$.
This density follows from the ordinary local Weyl law by scaling the
forcing kernel, uniformly in the center and its frame. Gaussian derivative
moments give tightness of the rescaled forcing locally in $C$.

For independence of $z,F_\tau$, remove the modes above $Re^{-N}$ from the
background optimizer, keeping the Bellman time fixed. The removed linear
current has pointwise variance $O((1+N)/T)$ and is independent of the
lower frequencies. Taylor's upper bound and conditional centering give
an expected energy increase at most $C_{p,s}(1+N)/T$ by adding this
current to the low optimizer as a trial. Jensen gives the opposite sign.
First variation at the full optimizer and convexity then bound the distance
between the two optimizers by $C_{p,s}\sqrt{(1+N)/T}$ in $L^{p\wedge2}$.
For $p<2$ this uses the bounded $p$-moments and weighted convexity.
The low part of the forcing has variance $O(e^{-2N})$ in wavelength
units. Conditional on the deterministic center and chart, the two bands
are independent, and the limiting Gaussian forcing law is uniform in
the center and chart. The one-point coupling of the background to $X_s$
holds in annealed $L^p$, with the Bellman law in every frame. These facts
give independence by taking $T\to\infty$ and then $N\to\infty$.

The anchored rescaled primitive
$\sqrt T[J_s(U+\cdot/R)-J_s(U)]$ is tight locally in $C$, by the covariant
$W^{1,q}$ estimate and Morrey. The notation $U+y/R$ here denotes the
coordinate shift in the selected chart. To transfer moment bounds to
these balls, change variables from $U$ to its shift and use bounded
overlap of the expanded chart supports. In this scaling, the coordinate
gradients and covariant gradients agree up to $o(1)$ locally in $L^q$ in
annealed norm. Indeed the frame coefficients differ from the coordinate
coefficients by $O(\delta^2)$, and the connection term is bounded by
$C\delta(\sqrt T/R)\|J_s\|_q=o(1)$ using the same $W^{1,q}$ estimate and
compact interpolation. In particular all limit fields are locally
gradients, have trace $F_\tau$, and have $HM$ symmetric for $H=H(1-s,z)$.
Changing the center by any fixed rescaled vector changes the deterministic
chart weights in $L^1(dA)$ by $O((R\delta)^{-1})$ by bounded overlap, and
the coordinate volume change tends to one. The resulting gradient and
forcing law is translation invariant jointly with $z$.

These linear relations identify the Fourier multiplier on nonzero
frequencies. To exclude a constant component, test the gradient against
a smooth averaging kernel on a rescaled ball of radius $A$. The low
optimizer's gradient has annealed norm at most $Ce^{-N}$ in wavelength
units. For the difference of optimizers integrate by parts against the
averaging kernel and use the bound above in $L^{p\wedge 2}$, obtaining
$C\sqrt{1+N}/A$. The chart connection error tends to zero as above. Pass
to the local limit, then send $A\to\infty$ and $N\to\infty$. Averaging a
stationary $L^2$ field converges in $L^2$ to its zero-frequency component
by its spectral representation. This component must vanish.

For the strong local limit take a joint representation in the locally
uniform topology for the anchored primitives and forcing, and the local
$H^{-1}$ topology for the gradients. Bounded sets in local $L^2$ on larger
balls are compact in the latter topology on smaller balls. On events
where the local $L^2$ norms are bounded, the curl of the frozen $H$ times
the difference of the two primitives tends to zero in $L^2$, since the
varying Hessian converges uniformly and the coordinate errors tend to
zero. The divergence tends to zero in $L^2$ by the strong forcing limit.
After multiplying the primitive difference by a spatial cutoff, its
new derivative terms tend to zero by local uniform convergence. The
constant-coefficient div--curl estimate for $(\Div v,\operatorname{curl}(Hv))$
now gives strong convergence of the gradients on smaller balls. The
estimate follows by Fourier transform and the positive definiteness of
$H$. Send the local norm bounds to infinity using the annealed $q>2$
estimate. This proves the claimed topology and identifies the law
on every interior sequence.

After multiplication by $T$, the amplitude part of \eqref{surfaces:eq:completion}
vanishes on each interior sequence. For the final term of that equation,
Cauchy--Schwarz gives the bound $C\sqrt T/(R\delta)+CT/(R^2\delta)$ on
an interior strip. For the square use the same estimate and the squared
amplitude cost $CT/(R\delta)^2$. Thus the vector in the relaxed square,
apart from the amplitude, uses exactly the two derivatives $D_zc$ and
$D_z\lambda$ contracted with $M_{z,\tau}$. The packet coefficient is
$e^{i\zeta\cdot x}\chi_\alpha/|\zeta|^2$. Rescale the packet vector by $R$
and the frequency variable by $R^{-1}$. On the wavelength scale this
gives the torus vector times $\chi_\alpha/|\zeta/R|$ and an immaterial
complex phase. Since $d\nu(\zeta)=R^2(2\pi)^{-2}d(\zeta/R)$ and
$m_R\to(2\pi)^{-1}$, the angular and radial measure for the torus kernel
is precisely $d\omega/(2\pi|\omega|^2)$, $1\le|\omega|\le e$.

Here are the primal and dual tests for the summed relaxed squares. In
the notation of the torus localization lemma use the scalar multipliers
for the weighted solenoidal correction and for the gradient dual,
with smooth annular frequency cutoffs. Truncate their kernels to a ball
of fixed rescaled radius $A$. Denote either resulting kernel by $K_z$.
Write the rescaled packet input in the relaxed square as
$\chi_\alpha\widehat W_{\alpha,\omega}$, with the bump factored out of the
explicit coefficient above, taking the leading phase and gradient terms.
That formula without the bump defines $\widehat W$ throughout the chart.
The approximation error in the summed annealed weighted $L^2$ norm tends
to zero by the estimates after \eqref{surfaces:eq:completion}. If $\beta$ is a
compact smooth background cutoff and $\mathcal T$ a bounded continuous
phase-equivariant input truncation, use the scalar potential
\[
 R^{-1}\chi_\alpha(x)\beta(J_s(x))
   \int K_{J_s(x)}(y)\,\mathcal T\bigl(
         \widehat W_{\alpha,\omega}(x-y/R)\bigr)\,dy.
\]
Its covariant gradient is an exact dual trial and its local rotated
gradient is an exact solenoidal correction, after zero extension. With
fixed truncations, the derivative of the bump costs $O((R\delta)^{-1})$
in the summed $L^2$ norm by bounded overlap. The coefficient derivatives
cost $O(R^{-1}\|\nabla J_s\|_2)$ with bounded weights. The difference of
the orthonormal and coordinate gradients in the principal term is
$O(\delta^2)$. Thus move the input derivative onto the kernel in coordinates
and retain only the principal terms. For both variational bounds the
remaining spatial expectations have exactly the law of the local fields
at $(U,\alpha)$ with weight $\chi_\alpha^2$, since both input and trial
have one factor $\chi_\alpha$. Pairing the trials with the input and
evaluating the objectives has vanishing error by Cauchy--Schwarz.

Pass to the interior local limit at fixed truncations, averaging the
objectives over a fixed rescaled ball to avoid point evaluation in local
$L^2$. Such averaging changes the weighted integrals by $o(1)$, by the
same chart-weight bound and uniform integrability. For this last property,
on bounded backgrounds use the annealed $q>2$ gradient estimate. On large
backgrounds apply \eqref{surfaces:eq:weighted} with a smooth weight supported on
$|J|>K_0/2$ and bounded by $(\sqrt r+|J|)^{p-4}$. Its curvature term after
multiplication by $T/R^2$ vanishes on interior sequences. The other term
is bounded by the weighted forcing square, whose tails vanish by the
$p$-moment of the background and the Gaussian forcing moments. This
controls the energy on large backgrounds, and then the gradient estimate
on bounded backgrounds controls the input truncation error. The complex
phase of the input at the center cancels from both objectives.

In the limit the kernels are ordinary flat frozen convolution kernels
applied to the Gaussian multiplier field from the local law. Remove the
input truncation and the spatial kernel truncation first, using the
weighted energy bounds and convergence of truncated kernels in $W^{1,1}$
on compact background sets. Then remove the annular frequency cutoff.
The relevant spectral measure is the absolutely continuous forcing
measure translated by $\omega$, so it has no mass at frequency zero.
The weighted contraction bounds for the primal correction and gradient
dual then give convergence by dominated convergence in the spectral
representation. Remove the background cutoff last. The trial losses
off this cutoff are bounded by the integrated weighted input energy
there, so tend to zero. The two flat variational objectives agree and
give the same relaxed multiplier as on the torus. The explicit negative
term in \eqref{surfaces:eq:completion} converges by the same strong local limit and
uniform integrability. Thus the limit of $T$ times the shell defect on
every interior sequence is the torus defect with the stated angular and
radial measure. Compactness of the interior variance and fraction
parameters and the same estimates justify shell averaging there. The
initial interval estimate and the interior shell bound control the limit
near $s=0$, and terminal uniform integrability controls it near $s=1$.
Integrating in variance time, using the same $T/v_\Lambda\to2\pi$ as on
the torus, proves
\begin{equation}\label{surfaces:eq:sharp}
 G_{p,M}(\Lambda)=K_p v_\Lambda^{p/2}
  +\frac{\Gamma_p}{2\pi}v_\Lambda^{(p-2)/2}
  +o(v_\Lambda^{(p-2)/2}).
\end{equation}
This argument uses complete shells throughout. That sequence suffices for
the histogram split by placing the cutoff in $[\delta/(e\ell),\delta/\ell]$, where $\ell=t/L$ is the mesh in the unit metric.

\subsubsection{Coarse transport and geometry on a surface}\label{sub:pla-surf-coarse}
For any optimal $p$-plan with the source area measure on the unit surface
and total cost $E$, its maximal displacement satisfies
$D_\infty\le C_{p,M}E^{1/(p+2)}$. For a support pair at distance $d$, look at
the source ball of radius $\varepsilon d$ about a geodesic midpoint.
If a pair starting there moved less than $\varepsilon d$, swapping the two
targets would give cost at most
$d^p[(1/2+\varepsilon)^p+(1/2+2\varepsilon)^p]<d^p$.
The source ball has mass $\gtrsim d^2$. This proves the bound via
two-cycle monotonicity. The same argument works for source density bounded
below. For a histogram $m$ with $\|m-1\|_\infty=\varepsilon_0$, the
linear density path and elliptic solution give $E\lesssim\varepsilon_0^p$.
Apply \cite[Theorems~3.10 and~3.13 and Lemma~3.14]{Kell} to the
$p$-optimal interpolation between the two absolutely continuous
endpoints, with Riemannian volume as reference measure. Multiplying
the cost by $1/p$ leaves the optimizer unchanged. On nonconstant rays
write $J_s$ for the volume Jacobian of the interpolation from the
source point at time $0$. The distortion coefficients in the
Jacobian inequality are $1+O(D_\infty^2)$ uniformly in $s$: the
short-ray Jacobi determinants divided by their Euclidean factors
are $1+O(D_\infty^2)$ at either endpoint and at intermediate times.
Since $J_1=\rho_0/\rho_1$, the inequality gives
\[
 J_s^{1/2}\ge(1-CD_\infty^2)\big[(1-s)+sJ_1^{1/2}\big].
\]
On the fixed-point set the density is unchanged. The change of
variables $\rho_0=\rho_s(\mathcal F_s)J_s$ on the other rays, for $0<s<1$,
is \cite[Proposition~3.12]{Kell} applied to $\mu_0$ and $\mu_s=(\mathcal F_s)_\#\mu_0$, where $\mathcal F_s$ is the time-$s$ interpolation map:
the pair $(\mathrm{id},\mathcal F_s)$ is $d^p$-optimal and $\mu_s$ is
absolutely continuous by \cite[Lemma~3.14]{Kell}. It gives
$\rho_s\le1+C(\varepsilon_0+D_\infty^2)$, also for the reverse
interpolation.

For the transport-to-divergence direction, the time integral of
$\rho_s v_s$ has the required divergence and by H\"older in time its
power energy is bounded by the interpolation cost times
$\sup_s\|\rho_s\|_\infty^{p-1}$. In the other direction the linear
density path with a minimizing current has cost at most
$(1-\varepsilon_0)^{1-p}$ times the divergence energy. On the good
count event the relative error is therefore $O((b_n/t)^\nu)$ with
$\nu=\min(1,2p/(p+2))$. Taking $(K-1)\nu>2$ makes it
$o(b_n^{-2})$. The Green-kernel and Gaussian replacement
estimates of the torus proof use $d^{-1}$ and $d^{-2}$ bounds, preserved
on a fixed surface after scaling. This yields the same choice of
polylogarithmic mesh, increasing $K$ if necessary.

\subsubsection{Gaussian histogram energy}\label{proof:surfaces-s6}

Use the partition of Xu's Lemma C.5 \cite{Xu2026} at the enlarged scale
$S/L$. Its good blocks have area coordinates on a square of physical
side $S_B\asymp S$, with Riemannian metric $I+O_M(S/L)$ after this
rescaling. The construction uses a smooth isothermal chart and
Xu's triangular density correction. Its Jacobian on the unit
reference square is $I+O_M(S/L)$, with the same bound on its first
derivatives by differentiating the density correction. Thus the
physical area coordinates also have metric derivatives $O_M(1/L)$.
Split each square into $m_0^2$ equal squares with
$m_0\asymp(\log t)^m$. The side lengths $t_B=S_B/m_0$ are comparable
to $t$. The remaining blocks have total normalized area $O_M(S/L)$,
and uniformly bi-Lipschitz reference squares or triangles. Subdivision
of the reference domains gives parents of area comparable to $t^2$,
diameter $O(t)$ and uniform bi-Lipschitz constants after rescaling.
The Piola formula on each reference domain is used for divergence
trials. No equal-area condition on the seam parents is needed.

\subparagraph{Covariance and local limit.}
Here use the unit surface with mesh $\ell=t/L$, histogram projection
$P_\ell$, and a complete-shell cutoff $\Lambda\in[\delta/(e\ell),\delta/\ell]$.
For an eigenfunction $e_j$ the correction $(P_\ell-I)e_j$ has zero mean
on each cell. The cellwise inverse defined by row integration on a
reference square, or its Piola pushforward on a uniformly bi-Lipschitz
cell, maps this correction to a field with zero normal component.
More precisely for an entire shell of radius $R$, the pointwise
square-root sum of the squared corrections is at most $C\ell R^2$,
since $\sum_{j\text{ in shell}}|\nabla e_j|^2\lesssim R^4$. Integrating
on a cell to build the current adds a factor $C\ell$. The linear
spectral currents have square-root sum $O(1)$ by \eqref{surfaces:eq:tensor}.
Thus the covariance interpolation estimate per shell is bounded by
$C\ell^2R^2$ at the correction scale, and the sum below the cutoff is
$O(\delta^2)$. For $p<2$ it requires the regularized negative-moment
bound for the interpolating histogram current. The torus proof (\cref{planar:sec:sub-hist}) splits off the modes below a much smaller cutoff
with $\ell R\asymp b_n^{-4}$. The error in projecting that smaller
ball is $O(b_n^{-8})$ by the same geometric shell summation, while
the independent intermediate bands have linear-current variance
$O(\log b_n)$. With the sharp optimizer estimate above, this supplies
the inputs for the torus small-current comparison.

For the independent high current let $K_x(y)=\nabla_x\Delta_g^{-1}(x,y)$.
Write $\overline P_\Lambda=P_\Lambda+P_{\rm const}$ for the
projector including the constant mode. The white-noise kernel is
$(1-\overline P_\Lambda)P_\ell K_x$. Split
$K_x$ at radius $A\ell$ by a smooth cutoff. If $u$ is the far part, its
gradient has $L^2$ norm at most $C/(A\ell)$, by the inverse-square
Green derivative bound. Therefore
\[
 \|(1-\overline P_\Lambda)P_\ell u\|_2
 \le \Lambda^{-1}\|\nabla u\|_2+\|P_\ell u-u\|_2
 \lesssim (1+\delta^{-1})/A .
\]
Here the second term uses cellwise Poincaré. Including the constant
mode matters for the two truncated pieces separately. Its kernel
has size $O(\ell^2)$ in the rescaled Weyl comparison. The bound is uniform in the
center and gives a Gaussian tail bound in every fixed annealed moment.
For the near part rescale a wavelength chart at the center. The kernel
$\ell K_x(x+\ell y)$ has the flat inverse-gradient singularity in the
limit, with an integrable $C/|y|$ bound on a bounded rescaled ball.
Cell averaging gives local strong $L^2$ convergence of the truncated
kernels by integrating that bound cell by cell. Discard the enlarged
block collars of width $O(A\ell)$ in this step. Their area tends to zero
at fixed $A$, and the seam cells have vanishing area. The normalized
grid size varies between two constants, which can be taken along
subsequences, and the phase in a cell is uniform for a uniform center.
The scaled spectral projector has the ordinary Weyl kernel on this
bounded ball, so the covariance of the projected kernels tends to the
flat covariance with the corresponding low frequencies removed.
This also gives convergence in law in local $L^2$ for the fields.
For detail, on a fixed rescaled observation ball regard the collection
of near kernels as an integral operator from the noise ball to the
observation ball. At fixed $A$ these operators converge in
Hilbert--Schmidt norm. The integrable gradient singularity gives a
uniform bound after cell averaging, and convergence follows cell by
cell, excluding the null set of cell faces. The low projector enters
the covariance through the scalar product of two such kernels against
$P_\Lambda$. Its rescaled kernel converges uniformly on the two bounded
balls by the local Weyl formula. Hence finite-dimensional Gaussian
covariances and their traces converge. Projection onto a finite set of
orthonormal tests followed by the trace bound proves tightness in
$L^2$ and identifies the limiting law. The far estimate is also an
$L^2$ estimate on the observation ball, so $A\to\infty$ gives the
claimed local topology. At every fixed $\delta$, the pointwise
variance is bounded uniformly in all centers, including collars and
seam cells, by taking $A=2$ and using the uniform area and diameter of
the parents to bound the averaged near singularity.

To identify the quadratic response, average the flat current over
the uniform phase. Its covariance is then translation invariant.
At fixed $A$ it is dominated as a quadratic form by $C_A I$ on
$L^2(\R^2)$: the truncated gradient kernel is integrable, cell
averaging and the spectral projector are contractions, and the
kernel and its transpose have uniformly bounded integrals at fixed
$A$. Its spectral measure is consequently absolutely continuous.
The uniform tail estimate above then rules out a zero-frequency
atom in the full current by mean-square convergence and the spectral
projection on that atom. The full limiting current is curl-free,
as the prelimit fields are gradients. Thus the covariance at nonzero
frequency is longitudinal. It can depend on the cell size and the
chosen cutoff, but these are deterministic geometric parameters
independent of the Bellman current. Uniform rotation of the terminal
Hessian turns the longitudinal quadratic response into $a_p$ times
the isotropic one at every frequency. We next justify putting this
calculation inside the nonlinear energy.

\subparagraph{Small currents and low-frequency covariance interpolation.}
Write $b=b_n$, let $G_p^\ell$ be the minimum expected power energy of
$P_\ell\xi$ and let $\widetilde G_p$ use the source
$P_\Lambda\xi+P_\ell(1-P_\Lambda)\xi$. White noise excludes the constant
mode. Along the interpolation use the independent high source and
the sum $\sqrt{1-v}\,P_\Lambda\xi_1+\sqrt v\,P_\ell P_\Lambda\xi_2$
of independent low sources. For the minimum value as a function of
the source, the second derivative in one direction lies between zero
and the Hessian of the integrand tested against any current with that
divergence. This follows from convexity and centered second differences
of the two shifted trials. One may mollify the value on its finite
source span before differentiating the Gaussian covariance. The
upper bounds pass to the limit by continuity of minimizers in $L^p$
under a bounded linear right inverse on this span and the regularized
Hessian bounds. Cauchy--Schwarz for the resulting positive Hessian
controls each mixed term between the linear and correcting currents.
The shell covariance estimates above imply
\begin{equation}\label{surfaces:eq:hist-low}
 \limsup_{n\to\infty} b^{2-p}|G_p^\ell-\widetilde G_p|
 \le C_p\delta^2 .
\end{equation}
For $p\ge2$, the annealed $p$-moment of $J/b$ suffices to bound the
expected Hessian, using the linear trial. Here and below the constant
in \eqref{surfaces:eq:hist-low} can depend on the fixed surface and the common
cell geometry, and is independent of $\delta$.

For $1<p<2$, put $d=2-p$. The following details give the weight needed
for \eqref{surfaces:eq:hist-low} and for the empirical comparison. Let $J_0$ be
the optimizer of the unprojected combined low source below a complete
shell cutoff of order $b^{-4}/\ell$. Its fluctuation variance differs
from $b^2$ by $O(\log b)$. The sharp bootstrap gives
$\mathbb P(|J_0|/b\le h)\le C(h^\gamma+b^{-\beta})$, where
$\gamma,\beta>d$, and the polynomial coupling to the Bellman current.
All probabilities are with respect to the sample and normalized
spatial volume. The rest of the interpolating source admits a current
$W+e$. The term $W$ is centered and independent of $J_0$ and has every
fixed pointwise Gaussian moment of order $O_\delta(\sqrt{\log b})$ in
norm, by the intermediate spectral bands, their cell corrections and
the high-kernel bound. The lowest-frequency correcting current $e$
has the corresponding norms $O(b^{-8})$ and can be dependent.
The same decomposition works at the endpoints, for the sharp low
source alone, and for a histogram with parent size $S_B$ in place of
$t_B$ by using its own mesh in the lower cutoff.

The subquadratic power remainder satisfies
\[
 b^{2-p}D_h(bz,w)\lesssim (b^{-1}+|z|)^{-d}(1+|w|^2).
\]
For $|z|\ge b^{-1}$ this follows by integrating the Hessian along
the segment, using $d<1$, and for $|z|<b^{-1}$ use $D_h(bz,w)\lesssim|w|^p$.
The sharp small-ball bound gives a bounded moment of order $1+\eta$
of $(b^{-1}+|J_0|/b)^{-d}$ for a fixed $\eta>0$. Conditional centering
then bounds the expected energy of $J_0+W$ by the sharp energy plus
$C_\delta b^{-d}(1+\log b)$. Convexity of the value and conditional
Jensen give the opposite bound on the full minimum without $e$.
Adding or removing $e$ costs $O(b^{p-1}b^{-8})$ in expected energy by
testing with the other optimizer plus or minus $e$.

For the integrand $h_\varepsilon(z)=(\varepsilon^2+|z|^2)^{p/2}$,
$0<\varepsilon\le1$, the lower bound uses $h_\varepsilon\ge h$.
The additional upper error at $J_0+W$ is $O_\delta(b^{-d})$. Indeed
$h_\varepsilon-h\lesssim\varepsilon^2(\varepsilon+|z|)^{-d}$.
On $|J_0|\ge2(1+|W|)$ use the weight at $J_0$, and on its complement
use the bound $C$. The latter event costs $O_\delta(b^{-d})$ by
truncating $|W|$ at $b^\alpha$ with $(1-\alpha)\gamma>d$ and then
using a high Gaussian moment. The same power-growth bound on
$Dh_\varepsilon$ handles the addition of $e$.
Consequently the trial gap, in units $b^p$, is
$O_\delta(b^{-2}(1+\log b)^C)$ for $h$ and $h_\varepsilon$.
Weighted convexity first gives a polynomial $L^p$ coupling of $J/b$
to $X_1$. For the small-ball bound compare the trial and the optimizer
on $|J|/b\le h$, $|J_0|/b>4h_*$, $|W+e|/b\le h_*$, where
$h_*=\max(4h,b^{-e_0/(p+\gamma)})$ and $e_0<2$ is sufficiently close to
two. The normalized Bregman cost there is at least $c h_*^p$,
including when $\varepsilon>0$ because $h_*>b^{-1}$.
The other events are bounded by the sharp small-ball estimate and
a high moment of $(W+e)/b$. This yields, uniformly in $v$ and $\varepsilon$,
\begin{equation}\label{surfaces:eq:hist-tail}
 \mathbb P(|J|/b\le h)\le C_\delta(h^\gamma+b^{-g}),
 \qquad g=\min(\beta,e_0\gamma/(p+\gamma))>d .
\end{equation}
For fixed $\varepsilon>0$, integration down to $\varepsilon/b$
and the polynomial coupling show that
$\E\fint(\varepsilon/b+|J|/b)^{-d}\to\E|X_1|^{-d}$ uniformly in $v$.
Indeed the integral below $a$ is bounded by
$C_\delta a^{\gamma-d}+C_{\delta,\varepsilon}b^{d-g}$.
Apply the interpolation to $h_\varepsilon$, whose Hessian is bounded
above by $C(\varepsilon+|J|)^{-d}$. At its endpoints comparison to $h$
at the power optimizer has normalized limsup $O(\varepsilon^2)$
by the same integrability estimate. This proves \eqref{surfaces:eq:hist-low}
by sending $\varepsilon\downarrow0$.

\subparagraph{Nonlinear response to the independent high current.}
Put $j=J_</b$, where $J_<$ is the sharp optimizer at $\Lambda$,
and let $W$ now denote the independent high linear current alone.
Use $A(z)=D^2h(z)/2$ away from zero. The exact energy difference is
\begin{equation}\label{surfaces:eq:hist-breg}
 b^{2-p}(\widetilde G_p-G_{p,M}(\Lambda))=
 \E\inf_{\Div S=0}\fint H_b(j,W+S),\qquad
 H_b(z,w)=b^2D_h(z,w/b).
\end{equation}
The momentum pairing with $S$ vanishes because $Dh(j)$ is a gradient,
and the pairing with $W$ has conditional mean zero. The conjugate is
$H_b^*(z,D)=b^2D_{h^*}(Dh(z),D/b)$.

First note that $\ell^2\E\fint|\nabla j|^2\lesssim_\delta b^{-2}$.
To see it, use the unweighted gradient estimate with absorption of
the curvature term by compact interpolation
$\|J\|_2\le a\|\nabla J\|_2+C_a\|J\|_p$ at small fixed $a$ on the
unit surface. The forcing has pointwise variance $O(\Lambda^2)$.
In charts clip $j$ radially at a large fixed level $K$ and smooth
at length $\ell$ to obtain $j_K$. The clipping equals the identity
on $|z|\le3K$ and its value has magnitude at least $3K$ outside that
ball. Local convolution and the preceding gradient bound show
\[
 \|j_K\|_\infty+\ell\|\nabla j_K\|_\infty\le C_K,\qquad
 \E\fint\bigl(|j_K-\operatorname{clip}_K(j)|^2+
                 \ell^2|\nabla j_K|^2\bigr)=O_{K,\delta}(b^{-2}).
\]
Use the compact scalar-potential trials from the sharp shell proof,
now at scale $\ell$ with matrix $A(z)$, the truncated microscopic
input, and a smooth cutoff supported in $a/2\le |j_K|\le2K$.
For the dual take twice the gradient trial, because the quadratic
conjugate is $D^TA^{-1}D/4$. Multiply each potential by a spatial
cutoff equal to one off the seam and off a collar of width
$C_0\ell$ at the edges of its enlarged square, and supported
strictly inside that square. Use $C_0$ larger than the support of
the truncated convolution kernels. This gives exact global
solenoidal and gradient fields with uniform bounds at fixed
truncations. The derivative of the spatial cutoff is bounded in
units $\ell^{-1}$ and lives on a set of area
$O(S/L+C_0\ell L/S)=o(1)$. The coefficient-derivative errors are
$O(b^{-1})$ in mean square in the same units. This construction
uses local orientation only on the supports of the potentials.

Here are the integrability details for the primal and dual objectives.
On the compact range of actual backgrounds selected by the cutoff,
both Taylor limits hold uniformly for bounded trial arguments.
The tails in $W$ are controlled by its uniform Gaussian moments.
For $p>2$ the primal has upper bound
$C(|j|^{p-2}|W+S|^2+b^{2-p}|W+S|^p)$, and for $p<2$ it has
$C(b^{-1}+|j|)^{-d}(1+|W+S|^2)$. These families are uniformly
integrable by the $p$-moment or by \eqref{surfaces:eq:hist-tail} and the
high moments of $W$. This also removes the collar contribution
and the exceptional event where the clipped background differs
by a fixed amount from $j_K$. For the dual that exceptional event
has area in expectation $O(b^{-2})$. If $p>2$ and $p'=p/(p-1)$,
the global bound $H_b^*(j,D)\lesssim b^{2-p'}|D|^{p'}$ costs
$O(b^{-p'})$ there, since the trial is uniformly bounded. If $p<2$,
use $C(|j|^d|D|^2+b^{2-p'}|D|^{p'})$ and $d<p$ to obtain
vanishing cost. Every point where the dual is nonzero off this
event has actual background in a compact annulus, by the choice
of clipping. Thus Fenchel's lower bound for \eqref{surfaces:eq:hist-breg}
and the primal upper bound both pass to their quadratic frozen limits
at fixed truncations.

For this passage sample a uniform center in the good blocks along
a subsequence on which the distributions of $S_B/(m_0t)$ and of
$\ell\Lambda$ converge. These parameters take values in compact sets,
and the cell phase is uniform conditional on the first parameter
because the area coordinates have unit density. Collars of any
fixed microscopic width may be deleted by the same argument.
The sharp background is asymptotically constant on bounded
wavelength balls by its gradient estimate, and is coupled in
annealed $L^p$ to a field with the law of $X_1$ in every frame.
The high field is independent of the entire low field and its
conditional local law in the frame is determined by the deterministic
center, cell phase and size. Consequently the limiting constant
background has the Bellman law independently of these parameters
and of the high field. The local $L^2$ convergence above applies
to the truncated convolution trials. To evaluate their integrals
one may first average over a fixed rescaled observation ball.
The change of center costs a vanishing fraction at the block
interfaces, and elsewhere is the coordinate translation with
unit area density. This avoids point evaluation of local $L^2$ fields.

Remove the input and spatial kernel truncations by the moment bounds
and $W^{1,1}$ convergence on the fixed background annulus. The
stationarized high spectral measure has no atom at zero, so the
frequency cutoffs can then be removed by the weighted contraction
bounds of the flat multipliers. Finally remove the background
cutoffs. The untested primal tails cost at most a constant times
the scalar Hessian energy off the retained annulus, by independence.
It tends to zero by the $p$-moment for $p>2$ and
\eqref{surfaces:eq:hist-tail} for $p<2$. The dual loss in the limiting
quadratic objective has the same bound by spectral contraction.
We obtain the quadratic frozen response in both variational bounds.
At nonzero frequency the current is longitudinal. If
$A(X_1)=D_0A_0$, $\det A_0=1$, then
$\E D_0=a_p$ and uniform orientation gives
$\E(q^TA(X_1)^{-1}q)^{-1}=a_p|q|^{-2}$
(the identity of \cref{planar:sec:gaussian-cutoff-universality}, which uses only
rotation invariance of the Bellman terminal law and $\E\sqrt{\det A(X_1)}=a_p$).
This proves, along every subsequence and hence along the full sequence,
\begin{equation}\label{surfaces:eq:hist-high}
 b^{2-p}(\widetilde G_p-G_{p,M}(\Lambda))
       -a_p\,\E\fint|W|^2\longrightarrow0 .
\end{equation}
In this argument subsequential limits of the last second moment agree
with the integral of the local spectral measure, by the uniform
pointwise Gaussian moments and local kernel convergence.

\subparagraph{Relative Gaussian and empirical histogram expansion.}
Let $V_\ell=G_2^\ell$. For $p=2$, by independence and
\eqref{surfaces:eq:hist-low}, $V_\ell=v_\Lambda+\E\fint|W|^2+O(\delta^2)$
in limsup. We compute its constant on the same partition that is used
for the nonlinear comparison. In the unit square lattice let $Q_\kappa$
be the phase-averaged quadratic trace of the high current with cutoff
$\kappa$ in mesh units. On a flat torus of side $m$ and mesh one,
the full histogram trace is $(\log m)/(2\pi)+c_{\rm hist}(I)+o(1)$
by \cref{planar:sec:micro-quadratic-reference}. The unprojected low trace is
$(\log m+\log\kappa)/(2\pi)+h_I+\gamma_{\rm E}/(4\pi)+o(1)$ by
\eqref{surfaces:eq:v}. Projecting these low modes changes their trace
by $O(\kappa^2)$ by the quadratic case of \eqref{surfaces:eq:hist-low}.
Independence of the two spectral parts, followed by the local kernel
limit above for the high part, gives
\[
 Q_\kappa=c_{\rm hist}(I)-h_I-\frac{\gamma_{\rm E}}{4\pi}
                 -\frac{\log\kappa}{2\pi}+O(\kappa^2).
\]
The high trace convergence is uniform for $\kappa$ in compact
positive intervals by the same near-kernel convergence and far bound.

On the surface set $s=\ell\Lambda$ and $a_B=t_B/t$. The local kernel
limit on a good square gives $Q_{a_Bs}$, since scaling the cell
leaves the quadratic current trace invariant in dimension two.
The collars and seams contribute $o(1)$ at fixed $\delta$ by the
uniform variance bound. Add the low trace
$v_\Lambda=b^2+(\log s-\log t)/(2\pi)+h_M+\gamma_{\rm E}/(4\pi)+o(1)$.
Since $\log t_B=\log t+\log a_B$ and the seam area times $\log t$
tends to zero, the error in the resulting identity has limsup at
most $C\delta^2$. Sending $\delta$ to zero gives
\begin{equation}\label{surfaces:eq:hist-quadratic-trace}
 V_\ell=b^2-\frac{\overline{\log t}}{2\pi}+h_M-h_I+c_{\rm hist}(I)+o(1),
 \qquad \overline{\log t}=L^{-2}\sum_{B\ {\rm good}}|B|\log t_B .
\end{equation}
Apply \eqref{surfaces:eq:sharp}, \eqref{surfaces:eq:hist-low} and \eqref{surfaces:eq:hist-high}
at fixed $\delta$ and Taylor expand at $v_\Lambda$. The error after
subtracting $K_p V_\ell^{p/2}+\frac{\Gamma_p}{2\pi}b^{p-2}$
and dividing by $b^{p-2}$ has limsup at most $C_p\delta^2$.
Send $\delta\downarrow0$. The coarse transport-to-divergence
comparison and Poisson-to-Gaussian count coupling transfer this
formula to $C_{p,M}(t)$, with error $o(b^{p-2})$ for large $K$.
These couplings use only area comparability of the parents.
Under the pullback from $M_L$ to $M$, physical white noise as a density
is $L^{-1}\xi$ and a physical trial current is $L^{-1}$ times the
corresponding unit-metric current. Its length in $L^2g$ agrees with
the original length, so normalized power energies agree.
By \cref{lem:pla-gcoupling} with $X=M_L$ and $q=1$ (on the physical surface the cell-averaged inverse-gradient kernel has supremum $O(t^{-1})$ and squared integral $O(1+b^2)$ by its $1/d$ singularity, and the coupling is that of the lemma, by area comparability of the parents) the feasible current error is $O(b(t^{-1}+L^{-c_p}))$, which gives the required expected energy error. At exponent two the
same estimates give $C_{2,M}(t)=V_\ell+o(1)$. Thus
\begin{equation}\label{surfaces:eq:coarse-final}
 C_{p,M}(t)=K_p C_{2,M}(t)^{p/2}
          +\frac{\Gamma_p}{2\pi}b^{p-2}+o(b^{p-2}).
\end{equation}

% End sections/planar_gaussian

% Begin sections/planar_machinery
\subsection{Quadratic reference and block machinery}\label{sec:pla-machinery}

The repair in \cref{sub:pla-repair} controls both primal and dual block
costs. The equal-weight reference of
\cref{planar:sec:micro-quadratic-reference} (unit marks) gives the block
expansion of the direct square-torus proof and a second route in the
surface calibration. The compact-uniform weighted anisotropic reference
(\cref{thm:pla-reference}) covers both mark laws. Their constants agree
as stated in \cref{cor:pla-ref-id}.

\subsubsection{Conditional laws, coarse coupling and Gaussian inputs}\label{sub:pla-conditional}

Let $\mathcal F_r$ be the $\sigma$-field generated by all counts and all raw mass totals in the $r$-partition ($r=t,S$).
Global normalization is measurable in either field, and we write $M_C$ for the resulting mass of the cell $C$.
Conditionally on the counts, positions in each cell are i.i.d.\ uniform, independently across cells after listing sites cell by cell; this is unchanged if one also conditions on the raw mark totals.
In the exponential case, the normalized shares in a cell of positive count $k$ are Dirichlet$(1^k)$, independent of the sum and of the locations (change of variables from exponentials to sum and proportions); share vectors of distinct cells are conditionally independent.
In the unit case every capacity equals one.
In particular $\E[\nu\mid\mathcal F_t]=\mathfrak m_t\,dA_L$ and $\E[\mathfrak m_t\mid\mathcal F_S]=\mathfrak m_S$, where $\nu$ denotes the atomic measure.

\subparagraph{Variance and tail of weighted sums.}
For deterministic bounded $f_C$ on $C$ put $g_C=f_C-\fint_Cf_C$.
At fixed shares the off-diagonal terms vanish by independence and centering of the positions. The Dirichlet second moment gives $\E\sum_{i=1}^{k_C}\pi_i^2=2/(k_C+1)$ for shares $\pi_i$ within a nonempty cell.
The centered weighted sum over cells has variance exactly $\sum_C[2M_C^2/(k_C+1)]\fint_C|g_C|^2$ for exponential marks, and $\sum_CM_C\fint_C|g_C|^2$ for unit marks; the complex version is the squared modulus variance.
For a tail, represent the shares by $E_i/\sum E_i$ with independent exponentials $E_i$ of mean one.
Multiplying the cell sum by $U_C=\sum E_i/k_C$ gives the independent marked sum with mark scale $M_C/k_C$.
Since the $U_C$ are independent of positions and share vectors and have mean one, Jensen's inequality bounds the moment generating function of the original sum by that of the independent marked sum.
If $M_C/k_C\le\bar A$ on all nonempty cells, the tail has Bernstein variance proxy $C\bar A\sum_CM_C\fint_C|g_C|^2$ and jump scale $C\bar A\max_C\|g_C\|_\infty$: indeed each independent term has $j$-th absolute moment at most $j!(\bar A\|g_C\|_\infty)^{j-2}(M_C/k_C)^2\fint_C|g_C|^2$ for $j\ge2$, and empty cells contribute zero.
The deterministic-weights case follows from the ordinary bounded Bernstein inequality, and the argument applies with a single cell equal to the whole surface.
(We call this the \emph{one-cell Bernstein bound}.)

\subparagraph{Histogram densities.}
For fixed $n$ and either law the normalized capacities $a_i=n\pi_i$ satisfy $\E a_i=1$ and $\E a_i^2=\chi_n$, with $\chi_n=1$ (unit marks) or $\chi_n=2n/(n+1)$ (exponential marks).
Position cross terms vanish for any area-centered test, so the centered histogram covariance is precisely $\chi_n$ times white noise projected onto the histogram space and orthogonal to constants (with its physical-area normalization).
In particular $\E\fint|\mathfrak m_r-1|^2\lesssim r^{-2}$.
Apply the one-cell Bernstein bound to every histogram cell with $f=\mathbf1_C$, and the binomial bound to the counts.
A union bound over at most $O(L^2)$ cells gives, for arbitrary $N_0$, failure probability $O(L^{-N_0})$ for both $\|\mathfrak m_r-1\|_\infty\le C_{N_0}b/r$ and the corresponding relative count bound.
On the complement the normalized atomic mass equals $L^2$, the histogram density is deterministically polynomial in $L$, and diameter and linear divergence bounds give polynomial bounds for all normalized costs and coarse current norms used below.

\subparagraph{Gaussian coupling.}
The histogram sources are coupled to $\sqrt q$ times the unit Gaussian histogram, and the minimizing currents to those of the Gaussian problem, by \cref{lem:pla-gcoupling} (here with $X=M_L$ or the flat torus, fixed or Poisson sample size).
The linear feasible difference is $O_r(b(t^{-1}+L^{-c_r}))$, and the trial gap with \cref{lem:pla-convex} gives an annealed $L^p$ distance $O((t^{-1}+L^{-c})^{\min(1/p,1/2)})$ between the normalized minimizing currents.
The same argument applies to the enlarged histogram.
The normalized current mean uses no linearization of the nonlinear source map; the linear estimate is for the feasible difference only.

\subparagraph{Gaussian inputs and homogeneity.}
The analytic Gaussian inputs are (I1) (the unit-variance relative histogram expansion), the polynomial one-point coupling of the Gaussian histogram optimizer to the radial Bellman law $X_1$ (I2), and, for $1<p<2$, (I3) with $\delta_p=2-p$.
Arbitrarily small changes in the deterministic variance normalization by $1+O(b^{-2}\log b)$ preserve these claims.
They apply to the deterministic partitions above, including seam geometry.
They scale exactly by homogeneity: the divergence functional satisfies $\mathcal E_p(\sqrt qf)=q^{p/2}\mathcal E_p(f)$ and its minimizer scales by $\sqrt q$.
The optimizer law in units of $b$ is therefore $\sqrt qX_1$, while the Bellman variance time is normalized as in the unit-noise proof and is not changed by replacing $q$ by $1$ in a physical coefficient.

\subsubsection{Weighted periodic block repair}\label{sub:pla-repair}

Condition on $\mathcal F_S$ and fix a good square with $k=n_B$ sites in area $S_B^2$ and total mass $M_B$.
Dilate by $\sqrt k/S_B$ to the period $S'=\sqrt k$ and mesh $t'=S'/M_0$, and renormalize the capacities to total $k$.
The conditional sites and shares now have the fixed-count unit-intensity law.
The physical normalized quadratic value is the unit-intensity normalized value multiplied by $M_B/k$, and a displacement is multiplied by $S_B/\sqrt k$ on restoring physical units; all ratios are bounded on the enlarged good event, and $M_B/k=1+O(b/S)$, $\sqrt k/S_B=1+O(b/S)$.
Below we suppress primes and work at unit intensity, mass $S^2$.

\subparagraph{Block model and the block lemmas.}
The rest of this subsection is stated for the unit-intensity block in a form that can be applied to each of the two mark laws separately.
A \emph{block model} of side $S$ ($S^2=k\in\mathbb N$), with $M_0\in\mathbb N$ and $t=S/M_0$, consists of the following data.
The points $X_1,\dots,X_k$ are i.i.d.\ uniform on $\T_S^2=(\R/S\Z)^2$.
The weights $(w_i)$ are independent of the $X_i$ and either $w_i=1$ (\emph{equal weights}) or $w_i=k\pi_i$ with $\pi\sim\mathrm{Dirichlet}(1^k)$ (\emph{Dirichlet weights}).
Put $\nu=\sum_iw_i\delta_{X_i}$ (mass $S^2$), and let $\mathfrak m\,dx=P_t\nu$ be its average on the $M_0^2$ grid squares of side $t$.
Write $\Ls=\log S$ (as in \cref{sub:pla-partitions}) and $\langle F\rangle=S^{-2}F$.
For a symmetric positive definite $A$ let $c_A(x,y)=\min_{d\in y-x+S\Z^2}d^TAd$ be the periodic quadratic cost, and $c_A^{\rm box}(x,y)=(x-y)^TA(x-y)$ the cost in the box $Q=[0,S)^2$.
For $\kappa_0\ge1$ let $\mathcal A_{\kappa_0}$ be the set of symmetric positive definite $A$ with $\|A\|=1$ and condition number at most $\kappa_0$ (the shapes $D^2e_p/2$ of \cref{sub:pla-residual} have condition number $\max\{p-1,(p-1)^{-1}\}$).
Let $\mathcal N_S\subset\mathcal A_{\kappa_0}$ be a net with $|\mathcal N_S|\le S^{C_0}$ such that each $A\in\mathcal A_{\kappa_0}$ has some $A'\in\mathcal N_S$ with $(1-S^{-2})A'\le A\le(1+S^{-2})A'$.
For a fixed $U\ge1$ the \emph{hierarchy} $\mathrm H(U)$ consists of integers $B>2U+30$, $C>2B+30$, $\varsigma>4C+2B+2U+30$ and
\[
 M_0\asymp\Ls^{\varsigma},\qquad\lambda=\tau=\Ls^{-B},\qquad\kappa=\Ls^{-C},\qquad w=\kappa S,\qquad\mathfrak h=\Ls.
\]

\begin{planarlemma}[Zero-flux interpolation]\label{lem:pla-interp}
Let $Q\subset\R^2$ be a square and $\rho_0,\rho_1\ge c_0\lambda>0$ bounded densities on $Q$ of equal mass.
Let $J\in L^\infty(Q;\R^2)$ have zero normal trace and $\diver J=\rho_0-\rho_1$.
Then there is a coupling $\pi$ of $\rho_0\,dx$ and $\rho_1\,dx$ with
\[
 \int|x-y|^2\,d\pi\le(c_0\lambda)^{-1}\int_Q|J|^2,\qquad|x-y|\le(c_0\lambda)^{-1}\|J\|_\infty\quad\pi\text{-a.e.}
\]
\end{planarlemma}
Deterministic. It is used for the within-parent plans in the singular range $1<p<2$ (\cref{sub:pla-flat}) as well as in the repair.

\begin{planarlemma}[Quadratic potential estimate]\label{lem:pla-potential}
Let $A$ be symmetric positive definite with $\lambda_AI\le A\le\Lambda_AI$.
Let $\mathfrak m$ be a density of mean one on $\T_S^2$ with $\|\mathfrak m-1\|_\infty\le\varepsilon\le\tfrac12$, and let $\nu\ge0$ be a measure of mass $S^2$.
Let $T(y)=y+d(y)$ be the optimal map for $\OT_{c_A}(\mathfrak m\,dx,\nu)$ in minimizing lifts, with source potential $u$ ($\fint u=0$, $\nabla u=-2Ad$ a.e.) and target potential $v$ ($v(T(y))=d(y)^TAd(y)-u(y)$).
Put $\mathscr D=\fint\mathfrak m\,d^TAd$, $\ell_*=\|d\|_\infty$, $\eta=\nu-\mathfrak m\,dx$ and
\[
 \|\eta\|_{\dot H^{-2}}^2=\sum_{\xi\in(2\pi/S)\Z^2\setminus\{0\}}|\widehat\eta(\xi)|^2|\xi|^{-4},\qquad\widehat\eta(\xi)=S^{-2}\int e^{-i\xi\cdot x}\,d\eta(x).
\]
Then, with $C_A$ depending only on $\lambda_A,\Lambda_A$,
\[
 \fint u^2+S^{-2}\int v^2\,d\nu\le C_A\Bigl[\|\eta\|_{\dot H^{-2}}^2+(\varepsilon^2S^2+\ell_*^2)\mathscr D\Bigr].
\]
\end{planarlemma}
Deterministic; no mark law enters. It is the Poisson test used in the quadratic potential estimate of \cref{planar:sec:micro-boundary-repair}.

\begin{planarlemma}[Quadratic block repair]\label{lem:pla-repair}
Fix $\kappa_0\ge1$, $U\ge1$, $N_0\ge1$ and a hierarchy $\mathrm H(U)$, and consider the block model of side $S$ with either equal weights or Dirichlet weights.
Put $\varepsilon=C_{N_0}\sqrt\Ls/t$ and $\mathcal P=C\Ls^{5/2}$.
For $S$ large there are an event $\mathcal G$ and nonnegative random variables $\Xi_{\rm rep},\Xi_{\rm dual}$, all functions of $(X_i,w_i)$ only, and an exponent $C_1$ depending only on $(B,C)$, such that $\P(\mathcal G^c)=O(S^{-N_0})$ and the following hold simultaneously for all $A\in\mathcal N_S$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Displacement.} On $\mathcal G$ every optimal periodic plan for $\OT_{c_A}(\mathfrak m\,dx,\nu)$, in minimizing lifts, moves points by at most $\mathcal P$.
Its dual potentials $u,v$ ($\fint u=0$) satisfy $\operatorname{Lip}(u),\operatorname{Lip}(v)\le C\mathcal P$ and $\|u\|_\infty+\|v\|_\infty\le CS\mathcal P$.
\item \emph{Repair.} On $\mathcal G$ there is a coupling $\pi_A$ of $\mathfrak m\,dx|_Q$ and $\nu|_Q$ with maximal displacement at most $\Ls^{C_1}$ and
\[
 \Bigl\langle\int c_A^{\rm box}\,d\pi_A\Bigr\rangle\le\bigl\langle\OT_{c_A}(\mathfrak m\,dx,\nu)\bigr\rangle+\Xi_{\rm rep}.
\]
\item \emph{Localized dual.} On $\mathcal G$ there are $u^*,v^*$ on $Q$ vanishing within distance $w$ of $\partial Q$, with $u^*(x)+v^*(y)\le c_A^{\rm box}(x,y)$ for $x,y\in Q$, $\operatorname{Lip}(u^*),\operatorname{Lip}(v^*)\le\Ls^{C_1}$, $\|u^*\|_\infty+\|v^*\|_\infty\le S\Ls^{C_1}$, and
\[
 \Bigl\langle\int u^*\mathfrak m\,dx+\int v^*\,d\nu\Bigr\rangle\ge\bigl\langle\OT_{c_A}(\mathfrak m\,dx,\nu)\bigr\rangle-\Xi_{\rm dual}.
\]
\item \emph{Within-parent plan} (independent of $A$). On $\mathcal G$ there is a coupling of $\mathfrak m\,dx$ and $\nu$ that moves mass only within the original parents (squares of side $t$), with maximal displacement at most $\Delta_0=C_{N_0}\Ls^{3/2}$ and normalized quadratic cost $O(\Ls^3)$.
\end{enumerate}
Moreover, with $V_*=C[t^2(1+\log M_0)+(\varepsilon^2S^2+\mathcal P^2)\mathcal P^2]$,
\begin{align}
 \E[\Xi_{\rm rep}\mathbf1_{\mathcal G}]&\le C\bigl\{\mathfrak h^2(\lambda+\kappa)+\lambda^{-1}(\lambda^2+\kappa)(\Ls+\mathfrak h^2)\notag\\
 &\qquad+\lambda^{-1}(w^{-2}+S^2w^{-4})V_*+\lambda^{-1}S^2(\varepsilon^2w^{-2}+\mathcal P^2w^{-4})\mathcal P^2\bigr\},\notag\\
 \E[\Xi_{\rm dual}\mathbf1_{\mathcal G}]&\le C\bigl[\tau\mathcal P^2+\kappa\mathcal P^2+w^{-1}\sqrt{V_*\mathcal P^2}+V_*/(\tau w^2)\bigr],\notag
\end{align}
the maximal displacement in \textup{(b)} is at most $D_{\rm rep}=C[\mathfrak h+\mathcal P+\lambda^{-1}(\Ls+\mathfrak h+\mathcal P/\kappa)]$, and the right sides satisfy $\E[\Xi_{\rm rep}\mathbf1_{\mathcal G}]=o(\Ls^{-U})$ and $\E[\Xi_{\rm dual}\mathbf1_{\mathcal G}]=o(\Ls^{-U})$ as $S\to\infty$.
The constants depend on $\kappa_0,U,N_0,\varsigma$ but not on $A$.
For a scalar $a>0$ the same holds for $aA$ with the costs, potentials and errors multiplied by $a$. At $a=0$ use the within-parent plan of (d) and zero potentials.
\end{planarlemma}
The lemma uses the harmonic-approximation induction of \cite{GHO} and applies separately to equal and Dirichlet weights. It does not use (I5); the Poisson test and regularity items are proved below from \cite{GHO}. For equal weights it is applied in \cref{sub:pla-flat} (condition number $p-1$ for $p>2$; arbitrary compact shape class and amplitude exponent $U=a\delta_p$ for $1<p<2$) and in \cref{sub:pla-surf}.

\begin{proofremark}[Where the mark law enters \cref{lem:pla-repair}]
Only in the following three places of the proof below; everything else is deterministic or concerns the uniform positions.
\emph{(M1)} Simultaneous concentration of $\nu(U)$ and $(P_t\nu)(U)$ over the polynomial family of regions $U$ (the one-cell Bernstein bound of \cref{sub:pla-conditional}).
For equal weights this is the bounded Bernstein inequality.
For Dirichlet weights it uses the representation by independent exponentials, the independence of the normalized shares from their sum and from the positions, and Jensen's inequality.
\emph{(M2)} The second-moment identity for the Fourier modes of $\eta$, with the factor $\chi_{S^2}=1$ (equal weights) or $2S^2/(S^2+1)$ (Dirichlet weights), and the conditional covariance bound for the current $J_1$ below: its variance is $\sum_CM_C\fint|g_C|^2$ for equal weights and $\sum_C2M_C^2/(k_C+1)\fint|g_C|^2$ for Dirichlet weights, with $M_C/k_C\lesssim1$ on the good parent event ($M_C=k_C$ for equal weights).
\emph{(M3)} Pointwise Bernstein bound for $\|J_1\|_\infty$ (the same one-cell bound).
The two verifications are kept separate and are not identified.
\end{proofremark}

The proofs of \cref{lem:pla-interp,lem:pla-potential} follow the statements below.
The proof of \cref{lem:pla-repair} is the remainder of this subsection.

\begin{proof}[Proof of \cref{lem:pla-interp}]
Put $\rho_s=(1-s)\rho_0+s\rho_1\ge c_0\lambda$ and give the path velocity $J/\rho_s$; it solves the continuity equation.
Its kinetic energy is $\int_0^1\!\int|J|^2/\rho_s\le(c_0\lambda)^{-1}\int|J|^2$ and its speed is at most $(c_0\lambda)^{-1}\|J\|_\infty$.
To justify the flow, extend the densities evenly and the current with odd normal and even tangential components across the faces, and convolve to obtain smooth flows with zero normal flux.
The speed bound is preserved and the kinetic energy does not increase by convexity of $(J,\rho)\mapsto|J|^2/\rho$.
Passing to a weak limit of the endpoint couplings gives the two asserted bounds.
\end{proof}

\begin{proof}[Proof of \cref{lem:pla-potential}]
All norms are normalized spatial norms.
Let $H_0$ solve $-\diver(A^{-1}\nabla H_0)=u$ with mean zero.
Elliptic estimates give $\|D^2H_0\|_2\le C_A\|u\|_2$ and $\|\nabla H_0\|_2\le C_AS\|u\|_2$.
In dimension two $H^2$ embeds in the continuous functions, so the following calculation, done for smooth test functions, extends to $H_0$ by elliptic approximation.
Since $T_\#(\mathfrak m\,dy)=\nu$, $\fint H_0\,d\eta=\fint\mathfrak m[H_0(T(y))-H_0(y)]\,dy$.
The first-order Taylor term is $-\tfrac12\fint\mathfrak m\,A^{-1}\nabla u\cdot\nabla H_0$, because $d=-\tfrac12A^{-1}\nabla u$.
The part with $\mathfrak m$ replaced by $1$ is $-\tfrac12\fint u^2$, and the difference is at most $C_A\varepsilon S\sqrt{\mathscr D}\|u\|_2$.
The lift $T$ is monotone in the $A$ inner product by quadratic cyclic monotonicity. Thus $y\mapsto(1-s)y+sT(y)$ expands $A$-distances by at least $1-s$ on the cover. The map is lattice-equivariant, so its inverse on the image has the same Lipschitz bound in the periodic distance, and the interpolation density is at most $C(1-s)^{-2}$. In the Taylor remainder the integral factor $1-s$ cancels the square root of this bound after Cauchy--Schwarz.
The remainder is therefore at most $C_A\ell_*\sqrt{\mathscr D}\|D^2H_0\|_2$.
The left side is at most $\|\eta\|_{\dot H^{-2}}\|D^2H_0\|_2\le C_A\|\eta\|_{\dot H^{-2}}\|u\|_2$.
Collecting terms and dividing by $\|u\|_2$ gives the bound for $\fint u^2$.
Finally $v(T(y))=d^TAd-u$ on the optimal plan, so $S^{-2}\int v^2d\nu=\fint\mathfrak m(d^TAd-u)^2\le C_A[\ell_*^2\mathscr D+\fint u^2]$.
\end{proof}

\subparagraph{Proof of \cref{lem:pla-repair}: common good event and displacement.}
Fix a matrix net of mesh $S^{-2}$ on the normalized positive definite shape family (uniformly bounded condition number), including $I$.
It has polynomial cardinality and approximates forms multiplicatively to $1+O(S^{-2})$.
Each shape is moved by the determinant-one linear map $(\det A)^{-1/4}A^{1/2}$ to a Euclidean parallelogram torus of uniformly bounded shape.
For each shape and each integer lattice center in a region of diameter $CS$ in its cover, use the balls $B_{6R_j}$ centered there, for geometric radii $R_j=\vartheta^jR_0$, $R_0=cS$, down to comparable $\Ls^{3/2}$.
In each ball use dyadic subdivisions pulled back by a scaled uniformly bi-Lipschitz map from a square onto the ball, down to cell size $C_{N_0}\sqrt\Ls$.
Include the balls themselves, each dyadic region of those balls, similar subdivisions of the fundamental domain and of each original parent in its coordinate square, each original parent, and net balls of radius comparable to $\mathfrak h=\Ls$ centered at a unit net in the box (for centers near the boundary use interior subsets of area comparable to $\mathfrak h^2$).
There are polynomially many regions, uniformly in $S$.
The fixed region of lattice centers can be made larger than the transformed fundamental domain by a fixed multiple of $S$, and will contain all cumulative translations below.
(Here and below $\mathfrak h$ denotes the smoothing radius of the repair; it is unrelated to $h_M$.)

For every such region $U$ the lifted observable is $f_U(x)=\sum_{\ell\in\mathcal L}\mathbf1_U(x+\ell)$ for the atomic measure, and $P_tf_U$ for the histogram, where $\mathcal L$ is the period lattice and $P_t$ is the original grid-average projection, conjugated by the determinant-one map if appropriate.
Every observable has bounded multiplicity (diameter $O(S)$ and shortest lattice vector $\gtrsim S$), integral $|U|$ and $\int f_U^2\lesssim|U|$.
The projection preserves the mean, contracts the squared integral and does not increase the maximum.
The one-cell Bernstein bound gives, simultaneously for the two measures, mass error $C_{N_0}\sqrt{\Ls|U|}$ on every region, with failure probability $O(S^{-N_0})$; counts have the same estimate by bounded Bernstein.
These bounds ensure positive density for every histogram in the dyadic hierarchies once $C_{N_0}\sqrt\Ls$ is chosen sufficiently large, and ensure that parent masses and counts are comparable to their areas.
They also ensure $\|\mathfrak m_t-1\|_\infty\le\varepsilon=C_{N_0}\sqrt\Ls/t$.
Continuous functions or boundaries of measure zero are allowed, and a large choice of $C_{N_0}$ absorbs the polynomial size of the simultaneous family.

To see the transport consequences: consecutive dyadic histogram densities within a region at scale $r$ differ by $O_{N_0}(\sqrt\Ls/r)$ and have equal masses on the parent.
On a square of side $r$, let $f$ be the pulled-back density difference and $\bar f(x_2)$ its first-coordinate average. Take the horizontal primitive of $f-\bar f$ and the vertical primitive of $\bar f$, each starting at its lower face. Both primitives vanish on the corresponding opposite face by the two mean-zero identities. The supremum of this current is at most $2r\|f\|_\infty$ up to a numerical constant. For a ball, the interpolants are constant with respect to Euclidean area on each image cell. Their pullbacks include the area Jacobian of the bi-Lipschitz parametrization, which preserves the equal mass and the supremum bound up to fixed constants. The Piola transform preserves divergence and the zero normal trace on returning to the ball.
Linear density interpolation realizes its transport with displacement $O_{N_0}(\sqrt\Ls)$, and direct coupling at the last scale has the same displacement bound.
Thus both restricted marginals locally have normalized quadratic transport to their constant mean densities $O_{N_0}(\Ls^3)$ and $R^2|\bar\rho_R-1|^2=O_{N_0}(\Ls)$.
On original parents, composing these couplings gives a within-parent plan from $\mathfrak m_t\,dx$ to $\nu$ of displacement $\Delta_0=C_{N_0}\Ls^{3/2}$ (part~(d) of \cref{lem:pla-repair}).
On the fundamental domain this supplies a periodic trial with energy per area $O_{N_0}(\Ls^3)$.

For each net shape lift an optimal periodic plan in minimizing lifts.
After the shape change and a constant rescaling of the cost, the periodic dual inequality is feasible for every Euclidean lift, with equality on the chosen pairs. A finite restriction containing all pairs touching $B_{6R}$ is therefore Euclidean optimal for its own marginals. The restriction exists because displacements at each finite stage are bounded, and both marginal restrictions to $B_{6R}$ are unchanged. Translating the target preserves Euclidean cyclic monotonicity, so the same restriction argument applies after each translation.
Apply \cite[Theorem~1.4 and Lemma~2.9]{GHO}. Their energy $E_R$ counts pairs touching $B_{6R}$. For each of the two marginal restrictions the discrepancy includes its normalized squared transport to the constant density $\kappa_R$ of the same mass and the term $R^2(\kappa_R-1)^2/\kappa_R$. The dyadic trials give the former bound, and the count estimate and $\kappa_R\in[1/2,2]$ give the latter.
Initially $E_{R_0}\lesssim\Ls^3$ since $R_0\asymp S$, and $D_R\lesssim\Ls^3$.
If $(E_R+D_R)/R^2$ is small, the Neumann potential on the selected ball of radius between $3R$ and $4R$ has constant Laplacian. Its gradient has approximation gap $\tau E_R+C_\tau D_R$ on pairs touching $B_R$, normalized by $|B_{6R}|$, and its supremum plus $R$ times its derivative supremum on $B_{2R}$ is bounded by $C(E_R+D_R)^{1/2}$.
Lemma~2.9 of \cite{GHO} gives displacement $\lesssim R[(E_R+D_R)/R^2]^{1/4}$ for pairs touching $B_{5R}$.
Round the central harmonic gradient to an integer vector and translate the target by its negative.
For $R\ge C_*\Ls^{3/2}$, with $C_*$ fixed large, every pair touching $B_{6\vartheta R}$ after translation had old endpoints $O(\vartheta R)$ from the center within $B_R$; this follows by the displacement bound and the size $O(\Ls^{3/2})$ of the shift, by increasing $C_*$ at fixed $\vartheta$.
Dividing the approximation energy by $|B_{6\vartheta R}|$ costs $C\vartheta^{-2}$. On those pairs the harmonic gradient oscillates by at most $C\vartheta(E_R+D_R)^{1/2}$, and the recentered local mass is $O((\vartheta R)^2)$ by concentration of both marginal restrictions. Including the bounded rounding error yields
\[
 E'_{\vartheta R}\le C(\vartheta^{-2}\tau+\vartheta^2)E_R+C_{\vartheta,\tau}D_R+C.
\]
Choose $\vartheta$ small and then $\tau$ small so that the coefficient of $E_R$ is below $1/2$. Fix the induction bound $E_R\le K_0\Ls^3$ with $K_0$ large enough to absorb the discrepancy and the rounding term. Then choose $C_*$ sufficiently large relative to $K_0$ to ensure the smallness and reach bounds at every scale in the induction.
The discrepancy remains controlled because every shift is integer and all translated centers in question were included.
Iterating over $O(\Ls)$ stages gives total shifts $O(\Ls^{5/2})$, validating the prescribed region of centers.
The displacement bound at the terminal radius and the cover by lattice-centered balls give, simultaneously over the net, $\mathcal P=C_{N_0}\Ls^{5/2}$ for each optimal displacement in the original coordinates.
The two periodic quadratic potentials $u,v$ then have Lipschitz bound $C\mathcal P$, by the contact gradient identity and invariance of quadratic $c$-transforms under translations.
Normalize $\fint u=0$; their amplitudes are $O(S\mathcal P)$.

\subparagraph{Proof of \cref{lem:pla-repair}: potential, reserve and currents.}
With $\eta=\nu-\mathfrak m_t\,dx$, on the \emph{whole} unit-intensity block the normalized Fourier mode $\widehat\eta(\xi)$ is the normalized weighted sample sum of $e^{-i\xi x}-P_te^{-i\xi x}$.
This test has global area mean zero, so the unconditional covariance identity with factor $\chi_{S^2}$ gives
\[
 \E|\widehat\eta(\xi)|^2\lesssim S^{-2}\min(1,t^2|\xi|^2),\qquad\E\|\eta\|^2_{\dot H^{-2}}\lesssim t^2(1+\log M_0).
\]
The last inequality sums the $|\xi|^{-4}$ multiplier at frequencies $\xi\in(2\pi/S)\Z^2\setminus0$.
Apply \cref{lem:pla-potential} to each $A\in\mathcal N_S$, with $\varepsilon$ as above, $\ell_*\le\mathcal P$ by (a), and $E=\fint\mathfrak m_t|d_T|^2$, $V_u=\fint u^2$ for the quadratic optimizer $T$, $d_T=T-y$ (the shapes in $\mathcal A_{\kappa_0}$ have $\kappa_0^{-1}|d|^2\le d^TAd\le|d|^2$, so $E$ and $\mathscr D$ are comparable).
It gives
\[
 V_u+S^{-2}\int v^2\,d\nu\lesssim\|\eta\|^2_{\dot H^{-2}}+(\varepsilon^2S^2+\mathcal P^2)E.
\]
Since $E\lesssim\mathcal P^2$, the right side has a common majorant of expected size
\[
 V_*=C\bigl[t^2(1+\log M_0)+(\varepsilon^2S^2+\mathcal P^2)\mathcal P^2\bigr].
\]

Choose the strip width $w=\kappa S$ and $\theta=\lambda+(1-\lambda)\chi$ with $\chi=1$ within distance $w$ of the boundary and $0$ beyond $2w$, $\|D^j\chi\|_\infty\lesssim w^{-j}$, $j=1,2$.
Retain the fraction $1-\theta(z)$ of every optimal allocation to $z$; since $\mathcal P\ll w$, these edges stay in the box.
The remaining source and target are $\rho_0=\mathfrak m_t\,\theta(T)$ and $\zeta=\theta\nu$.
Reflect an even nonnegative smoothing kernel at the faces at scale $\mathfrak h=\Ls$ and write $\rho_1=K_{\mathfrak h}\zeta$.
The kernel is at least $c\mathfrak h^{-2}$ on a ball of radius $c\mathfrak h$; the good net ball events give $K_{\mathfrak h}\nu\ge c$, and reflection preserves mass.
Thus both densities are bounded below by $c\lambda$.
The expected normalized reserve mass is $O(\lambda+\kappa)$ by the conditional weighted first moment, and the smoothing coupling costs at most $C\mathfrak h^2$ times the reserve mass with displacement $O(\mathfrak h)$.

Split
\[
 \rho_1-\rho_0=K_{\mathfrak h}(\theta\eta)+[K_{\mathfrak h}(\theta\mathfrak m_t)-\theta\mathfrak m_t]+\mathfrak m_t(\theta-\theta\circ T),
\]
and subtract the spatial means of the three terms (which sum to zero).
Construct zero-flux currents $J_1,J_2,J_3$ in the square.
For the first, let $G_{\mathfrak h}$ be the Neumann Green kernel smoothed in the target variable.
Even reflection expresses the unsmoothed kernel as a sum over reflected poles of the Green kernel on the doubled torus. Subtract a cutoff logarithmic fundamental solution on the unit doubled torus and rescale. The gradient is bounded by $C/S$ plus the sum of inverse distances to these poles. Averaging a pole at scale $\mathfrak h$ bounds each inverse distance by $C/(d+\mathfrak h)$. Radial integration gives $\|\nabla_xG_{\mathfrak h}\|_\infty\lesssim1$ and the squared integral $O(\Ls)$ in either variable, uniformly in the other. The unsmoothed gradient has integral $O(S)$ in the pole variable. The smoothed derivatives have polynomial bounds by convolution on the doubled torus.
Then at fixed $x$, $J_1$ is the conditional centered sum for the test $f_x(z)=\theta(z)\nabla_xG_{\mathfrak h}(x,z)$, with the test centered by its average separately in each fine parent.
Conditionally on fine counts and totals on the good parent event, $M_C/k_C\lesssim1$ and its covariance is bounded by $C\int\mathfrak m_t|f_x|^2$.
The average over $x$ gives $\E[\fint|J_1|^2\mathbf1_{\rm good\ parents}]\lesssim(\lambda^2+\kappa)\Ls$.
Pointwise Bernstein on a fine polynomial net gives $\|J_1\|_\infty\lesssim_{N_0}\Ls$ except with probability $O(S^{-N_0})$ by the $O(\Ls)$ proxy and bounded jump scale; the derivative bound plus the deterministic total mass controls between net points.
This extra event is common to all shape choices.
For the second term use the segment current of the even reflection smoothing, whose normal trace is zero by reflection symmetry; its averaged square and supremum bounds are $C\mathfrak h^2(\lambda^2+\kappa)$ and $C\mathfrak h$, from $\|\theta\mathfrak m_t\|_2\lesssim(\lambda^2+\kappa)^{1/2}$ in normalized norms and the $L^\infty$ bound.

For the third term expand with the periodically extended cutoff:
\[
 \mathfrak m_t(\theta-\theta\circ T)=-\nabla\theta\cdot d_T+e,\qquad|e|\lesssim\varepsilon|d_T|/w+|d_T|^2/w^2.
\]
The principal term is $\tfrac12\diver(uA^{-1}\nabla\theta)-\tfrac12u\,\diver(A^{-1}\nabla\theta)$.
The explicit current has zero normal trace, and Neumann Poincar\'e is used for the centered remainder.
The minimum-$L^2$ Neumann current therefore has
\[
 \fint|J_3|^2\lesssim(w^{-2}+S^2w^{-4})V_u+S^2(\varepsilon^2w^{-2}+\mathcal P^2w^{-4})E,\qquad\|J_3\|_\infty\lesssim\mathcal P/\kappa.
\]
The last bound uses the uniform kernel $L^1(dz)$ bound $CS$ of the Neumann gradient inverse, applied to the original divergence data of supremum $O(\mathcal P/w)$ (the same Neumann current as for the first bound).

Apply \cref{lem:pla-interp} to $J=J_1+J_2+J_3$, $\rho_0=\mathfrak m_t\theta(T)$ and $\rho_1=K_{\mathfrak h}\zeta$, both bounded below by $c\lambda$.
The interpolation costs $C\lambda^{-1}\fint|J_1+J_2+J_3|^2$ and has displacement bounded by $C\lambda^{-1}\|J_1+J_2+J_3\|_\infty$.
Compose this interpolation with the reverse smoothing coupling on the reserve. The bound $|d_1+d_2|_A^2\le2(|d_1|_A^2+|d_2|_A^2)$ affects only the reserve energy. The retained pairs keep their original periodic cost. Thus the repair adds an expected energy per area of at most
\[
 C\bigl\{\mathfrak h^2(\lambda+\kappa)+\lambda^{-1}(\lambda^2+\kappa)(\Ls+\mathfrak h^2)+\lambda^{-1}(w^{-2}+S^2w^{-4})V_*+\lambda^{-1}S^2(\varepsilon^2w^{-2}+\mathcal P^2w^{-4})\mathcal P^2\bigr\},
\]
and the maximum displacement is $C[\mathfrak h+\mathcal P+\lambda^{-1}(\Ls+\mathfrak h+\mathcal P/\kappa)]$.
The sign of the constructed current is chosen to match the continuity equation.

\subparagraph{Localized dual.}
Use the cutoffs $\phi=0$ within $4w$ and $1$ beyond $8w$, and $\widetilde\phi=0$ within $w$ and $1$ beyond $2w$, with derivatives $O(w^{-1})$.
Take $u^*=(1-\tau)\phi u$ and $v^*=(1-\tau)\phi v-C(\tau w^2)^{-1}\widetilde\phi v^2$.
To check the box inequality, multiply the original dual constraint by $(1-\tau)\phi(y)$. The remaining term in the dual sum is $(1-\tau)(\phi(z)-\phi(y))v(z)$ minus the squared penalty. For $z$ beyond $2w$, Young's inequality bounds the cross term by $\tau c_A^{\rm box}(y,z)+C(\tau w^2)^{-1}v(z)^2$, absorbed by the available slack and the penalty. For $z$ within $2w$, the cross term vanishes if $\phi(y)=0$. Otherwise $|y-z|\ge2w$ and the entire source term is $O(S\mathcal P)=o(w^2)$, so the box inequality holds there as well.
Its loss on the periodic plan is at most
\[
 C\bigl[\tau\mathcal P^2+\kappa\mathcal P^2+w^{-1}\sqrt{V_*\mathcal P^2}+V_*/(\tau w^2)\bigr]
\]
in expectation, by boundary volume and the density bound for lost edge energy, Cauchy--Schwarz for the cutoff difference, and the target potential estimate for the penalty.
Both potentials vanish near the boundary, and their Lipschitz bound is $C(\mathcal P+S\mathcal P/w+S\mathcal P^2/(\tau w^2)+S^2\mathcal P^2/(\tau w^3))$.
The bounds on losses use common majorants for the entire net.

\subparagraph{Closing the hierarchy.}
Fix an amplitude exponent $U$ first.
Choose $B>2U+30$, $C>2B+30$, $\varsigma>4C+2B+2U+30$, and $\lambda=\tau=\Ls^{-B}$, $\kappa=\Ls^{-C}$, $\mathfrak h=\Ls$, $M_0\asymp\Ls^{\varsigma}$.
In the repair the worst infrared term is $\Ls^{B+4C-2\varsigma}(1+\log M_0)$; the other infrared terms are smaller.
Terms with $\varepsilon$ or $\mathcal P/S$ decay at a power of $t$ up to fixed logarithms, and the remaining terms are negative powers of $\Ls$ by the hierarchy.
The repair loss is $o(\Ls^{-U})$: after the displayed bound, its non-infrared terms are at most $C(\Ls^{2-B}+\Ls^{2+B-C})$ plus terms decaying as a power of $t$ up to fixed logarithms, and $B>2U+30$, $C>2B+30$ make both powers of $\Ls$ smaller than $\Ls^{-U}$.
The dual loss is $o(\Ls^{-U})$: its two infrared terms are bounded by $\Ls^{5/2+C-\varsigma}\sqrt{1+\log M_0}$ and $\Ls^{B+2C-2\varsigma}(1+\log M_0)$, and the boundary and slack terms have powers $5-C$ and $5-B$.
All displacements and Lipschitz bounds, including active amplitudes at most $C_p\Ls^U$, are fixed powers of $\Ls$.
The conditional failure probability of the good event is $O(S^{-N_0})$ for any fixed $N_0$, uniformly for all good enlarged counts and totals after returning to original units.
These are the assertions of \cref{lem:pla-repair}.

\subsubsection{Uniform weighted anisotropic reference and subtraction}\label{sub:pla-subtraction}

\begin{planarlemma}[Quadratic subtraction on a periodic block]\label{lem:pla-subtract}
Consider the block model of side $S$ of \cref{sub:pla-repair} with $n=S^2$, $M_0\asymp\Ls^{\varsigma}$ and either equal weights ($\chi_n=1$) or Dirichlet weights ($\chi_n=2n/(n+1)$).
Fix $0<\lambda_0\le\Lambda_0$, and let $A$ range over symmetric matrices with $\lambda_0I\le A\le\Lambda_0I$.
Put $F^m_{2,A}(S)=S^{-2}\E\OT_{c_A}(dx,\nu)$, let $\epsilon=C(\log t)/t$, and let $G_{2,A}(u)=\E\min_{\diver J=P_1\xi-\fint\xi}\fint_{\T_u^2}J^TAJ$ be the unit Gaussian histogram quadratic divergence energy of \cref{rem:pla-inputs}\textup{(I5)}.
Then
\begin{align*}
 S^{-2}\E\OT_{c_A}(\mathfrak m_t\,dx,\nu)&=F^m_{2,A}(S)-S^{-2}\E\OT_{c_A}(dx,\mathfrak m_t\,dx)+o(1),\\
 S^{-2}\E\OT_{c_A}(dx,\mathfrak m_t\,dx)&=\chi_nG_{2,A}(M_0)+o(1),
\end{align*}
where both $o(1)$ are $O(\epsilon^2S^{3/2}+\epsilon S^{1/2}\Ls^3+\epsilon\Ls^{3/2}+\epsilon\log M_0)$, uniformly in $A$.
\end{planarlemma}
No Xu input or input of \cref{rem:pla-inputs} enters: the expansions of $F^m_{2,A}$ (\cref{thm:pla-reference}) and of $G_{2,A}$ (I5) are applied afterwards. For equal weights it is applied in \cref{planar:sec:micro-quadratic-reference}. The mark law enters only through the parent-measurable exceptional event $E_t$, the exact conditional mean $\E[\nu\mid\mathcal F_t]=\mathfrak m_t\,dx$, and the covariance factor $\chi_n$; the two laws are not identified.

\begin{proof}[Proof of \cref{lem:pla-subtract}]
Now subtract the parent source exactly at additive $o(1)$ precision.
On the parent density event $E_t=\{\|\mathfrak m_t-1\|_\infty\le\epsilon\}$ with $\epsilon=C(\log t)/t$, which has arbitrary polynomially small failure by \cref{sub:pla-conditional}, let $\rho$ be the periodic smoothing of $\mathfrak m_t$ at physical radius one.
The feasible segment current gives $S^{-2}W_{2,A}^2(\rho,\mathfrak m_t)\lesssim\epsilon^2$.
In coordinates of the unit torus, $\|\rho(S\,\cdot)-1\|_{C^{1/2}}\lesssim\epsilon S^{1/2}=o(1)$.
Solve near the identity
\[
 \det(I-A^{-1}D^2\psi_0/2)=\rho
\]
by the mean-zero H\"older implicit function theorem.
The derivative at zero is a uniformly elliptic constant-coefficient isomorphism on mean-zero H\"older spaces, and the determinant has mean one by change of variables (the small-Hessian degree-one map is a diffeomorphism).
After restoring physical units, $\|D^2\psi_0\|_\infty\lesssim\epsilon S^{1/2}$ and $\|\nabla\psi_0\|_\infty\lesssim\epsilon S^{3/2}$.
Strict convexity on the cover shows that this is the target potential for transport from $dx$ to $\rho\,dx$, with branch inverse $y\mapsto y-A^{-1}\nabla\psi_0(y)/2$.
Pulling back the first marginal by this inverse and subtracting the potentials yields the exact per-realization identity
\[
 \OT_{c_A}(dx,\nu)=\OT_{c_A}(dx,\rho\,dx)+\int\psi_0\,(d\nu-\rho\,dx)+\OT_{k_0}(\rho\,dx,\nu),
\]
where $k_0(y,z)=\min_{v\in z-y+S\Z^2}\bigl(v^TAv-\psi_0(y+v)+\psi_0(y)+\nabla\psi_0(y)\cdot v\bigr)$.
Hence $k_0=c_A(1+O(\epsilon S^{1/2}))$ in two-sided form bounds for all lifts.
The conditional mean of the first signed term given the fine parents replaces $\nu$ by $\mathfrak m_t\,dx$; integration against the smoothing segment current bounds it by $C\epsilon^2S^{3/2}$ per area.
This remains valid with $\mathbf1_{E_t}$ since that is parent-measurable.

The dyadic within-parent plan of \cref{lem:pla-repair}(d) provides an expected fine reference cost $O(\log^3S)$ per area, using a diameter bound on the arbitrary polynomially small exceptional event.
Thus the residual relative error is $O(\epsilon S^{1/2}\log^3S)=o(1)$.
Smoothing the fine marginal costs $O(\epsilon\log^{3/2}S+\epsilon^2)=o(1)$ in expected cost by the triangle inequality.
The unsmoothed coarse cost on $E_t$ has the crude deterministic bound $O(S^2\epsilon^2)$ per area by the linear feasible inverse and density interpolation, so smoothing its marginal only costs $O(S\epsilon^2+\epsilon^2)=o(1)$.
Outside $E_t$ use diameter bounds with the fixed total mass, and define the smoothing comparison only on the event.
The resulting identity is
\[
 S^{-2}\E\OT_{c_A}(\mathfrak m_t\,dx,\nu)=F^m_{2,A}(S)-S^{-2}\E\OT_{c_A}(dx,\mathfrak m_t\,dx)+o(1).
\]

The linear density path gives the upper bound by $(1-C\epsilon)^{-1}$ times the quadratic divergence energy on $E_t$. In the other direction the quadratic displacement interpolation has density at most $1+C\epsilon$ by the flat determinant inequality for the two positive endpoint densities. Integrating its flux gives the required divergence, and Cauchy--Schwarz in time bounds the current energy by $1+C\epsilon$ times the path energy. Off $E_t$ the divergence energy is polynomially bounded.
Exact covariance gives its expectation $\chi_nG_{2,A}(M_0)$, with $G_{2,A}$ the unit Gaussian histogram quadratic divergence energy.
Thus the coarse cost error is $O(\epsilon\log M_0)=o(1)$.
\end{proof}

\subparagraph{Application to the weighted reference.}
In the unit-intensity periodic reference of side $S$ and total mass $n=S^2$, let $F^m_{2,A}(S)=S^{-2}\E\OT_{c_A}(dx,\nu)$.
On the coordinate torus of side $1$ with metric $A$ and area $D=\sqrt{\det A}$, this is precisely $n$ times the expected probability cost; the Riemannian sampling density is $D^{-1}$.
By \cref{thm:pla-reference} (which supplies the uniformity in $A$ over compact ellipticity classes that Corollary~2 of \cite{Xu2026} does not state; Dirichlet shares are as in Theorem~2 of \cite{Xu2026}),
\[
 F^m_{2,A}(S)=q\frac D{2\pi}\log S+D\beta^{\rm Xu}_m+q\Bigl(h_A-\frac D{4\pi}\log D\Bigr)+o(1),
\]
uniformly on compact ellipticity classes, with $h_A$ as in \cref{thm:pla-reference} and $\beta^{\rm Xu}_m=\beta^{\rm ref}_m$ by \cref{cor:pla-ref-id}.
Also $h_A$ is uniformly Lipschitz in $A$ on such classes (see the proof of \cref{thm:pla-reference}), which gives continuity of the finite part in $A$.

Combining \cref{lem:pla-subtract} with the expansion of $F^m_{2,A}$ above and with the uniform compact-class expansion $G_{2,A}(M_0)=D(2\pi)^{-1}\log M_0+c_{\rm hist}(A)+o(1)$ of input (I5) (the anisotropic multiplier is $(\xi^TA^{-1}\xi)^{-1}$; the finite part is continuous), and replacing $\chi_n$ by $q$ at cost $O(n^{-1}\log M_0)$, gives the following.
\begin{equation}\label{eq:pla-HmA}
 S^{-2}\E\OT_{c_A}(\mathfrak m_t\,dx,\nu)=q\frac D{2\pi}\log t+\mathcal H_m(A)+o(1),\quad \mathcal H_m(A)=D\beta^{\rm Xu}_m+q\Bigl(h_A-\frac D{4\pi}\log D-c_{\rm hist}(A)\Bigr).
\end{equation}
Metric scalar amplitudes factor out by homogeneity.
In original block units the right side is multiplied by $M_B/n_B$ and $t$ is replaced by $t_B\sqrt{n_B}/S_B$.
With a bounded expected scalar amplitude these modifications, beyond replacing $t$ by $t_B$, are $o(1)$, since $b\log t/S\to0$.

%%%% reference proof
\subsubsection{Proof of the uniform quadratic reference}\label{sub:pla-reference-proof}

\begin{proof}[Proof of \cref{thm:pla-reference}]
Write $F_A(u)$ for the spectral sum in the definition of $h_A$, and $P_u$ for the heat semigroup of the flat metric $A$.
Constants below depend only on $\lambda,\Lambda$ and the mass law.
(The letter $\varpi$ below denotes the sampling mass of a square; the symbol $\kappa_m$ is the square constant of Theorem~4 of \cite{Xu2026}.)

\emph{Step 1: source comparison.}
Set $t=n^{-5/6}$.
The compact family of flat tori has uniformly bounded diameter, injectivity radius bounded away from zero, and a uniform spectral gap.
Periodic Gaussian sums give, for the density and the integrated Green-Hessian kernels used in Lemma~B.3 of \cite{Xu2026}, sup norms and squared $L^2$ norms at most $C/t$, and Lipschitz constants at most $Ct^{-3/2}$.
A net of mesh $c\delta t^{3/2}$ and Xu's concentration lemma, applied with $\delta=C_N\sqrt{\log(en)/(nt)}$, give failure probability $O_N(n^{-N})$ for both mass laws.
Xu's deterministic source comparison (Lemma~B.2), the common geometric bounds, and the rough estimate $n\E W_{2,A}^2(\mu,\nu_n)\le C\log(en)$ therefore yield
\begin{equation}\label{eq:pla-ref-source}
 n\E W_{2,A}^2(\mu,\nu_n)=n\E W_{2,A}^2(P_t\nu_n,\nu_n)+\chi_n\bigl(2F_A(t)-F_A(2t)\bigr)+O\bigl(n^{-1/12}\log^{3/2}(en)\bigr),
\end{equation}
where $\chi_n=1$ for equal masses and $\chi_n=2n/(n+1)$ for Dirichlet masses.
For the rough estimate compare the cost with the identity metric and apply Xu's square/torus bound; the corresponding linearized energy has expectation $\chi_nF_A(2t)/n\le C\log(en)/n$.
Exceptional events are negligible by the common diameter bound.
This also specifies the uniformity needed in the use of Lemmas~B.2--B.3.

\emph{Step 2: reduction to a rounded lattice.}
We next evaluate the smoothing cost uniformly.
Put $\ell=n^{-1/180}$ and round each entry of $A^{1/2}$ to a multiple of $\ell$, obtaining $B$.
For all sufficiently large $n$, $B$ is invertible with uniformly bounded inverse and $\|B^TB-A\|\le C\ell$.
Write $A'=B^TB$ and $D'=|\det B|$.
Comparing every lifted displacement gives $(1-C\ell)c_A\le c_{A'}\le(1+C\ell)c_A$.
The rough bound consequently changes the expected matching cost by at most $C\ell\log(en)$.
Thus it suffices to evaluate it for $A'$; the finitely many smaller $n$ are absorbed in the constant.
In Euclidean coordinates the torus is $\R^2/B\Z^2$ and, because the entries of $B$ lie in $\ell\Z$, it is exactly tiled by Euclidean squares of side $\ell$.
Each square has sampling mass $\varpi=\ell^2/D'$.

\emph{Step 3: the smoothing cost by square tiling.}
Let $S_t$ denote heat smoothing reflected independently in these squares and let $Z$ be $n$ times the sum of the intrinsic square costs from $S_t\nu_n$ to $\nu_n$.
Put $\mathcal D_0=W_2^2(S_t\nu_n,\nu_n)$ on the torus, and choose
\[
 r=n^{-1/60},\qquad\delta=n^{-1/24},\qquad s=1/n.
\]
The rescaled square Neumann kernels relative to the global probability measure have sup norm and squared $L^2$ norm $O(u^{-1})$, Lipschitz norm $O(u^{-3/2})$, and mean squared displacement $O(u)$ for $u\le\ell^2$.
Hence Lemma~B.3 of \cite{Xu2026} and a polynomial net imply $\P(E^c)=O_N(n^{-N})$ for $E=\{\|S_t\nu_n-1\|_\infty\le\delta\}$: indeed $nt\delta^2=n^{1/12}$.
The heat coupling gives $\mathcal D_0\le Ct$, while the conditional square law and Xu's rough square bound give $n\E\mathcal D_0\le\E Z\le C\log(en)$.
On $E$, Lemma~C.1 of \cite{Xu2026} and the uniform lower bound on ball volumes give $L^4\le Ct$ for the maximal displacement $L$, so $L<r/2$ for large $n$.

The Fourier inverse Laplacian has a uniform $H^2$ bound on these tori.
The direct-sum Neumann form comparison, followed by the torus spectral estimate, gives
\[
 n\E\|\nu_n-S_t\nu_n\|_{-2}^2\le C\sum_{k\ne0}\frac{\min(1,t\lambda_k)}{\lambda_k^2}\le Ct\log(e/t)\le C\sqrt t.
\]
For a normalized global eigenfunction $\phi_k$, spectral calculus for the
reflected semigroup gives
\[
 \|(I-S_t)\phi_k\|_2^2\le\langle\phi_k,(I-S_t)\phi_k\rangle
 \le\min\{1,t\mathcal E_{\mathcal B}(\phi_k)\}
 =\min\{1,t\lambda_k\}.
\]
The covariance identity, summed with weights $\lambda_k^{-2}$, gives the
first inequality. No commutation of the two semigroups is used.
Lemma~C.3 of \cite{Xu2026} then implies, for the normalized optimal potential $\phi$,
\[
 n\E[\|\phi\|_2^2\mathbf1_E]\le C\delta^2\log(en).
\]
For Lemma~C.4 of \cite{Xu2026}, square Poincar\'e constants are $O(\ell^2)$, the reflected heat displacement at time $s$ is $O(s)$, and the positive Neumann resolvent diagonal is $O(\log(en))$.
A periodic grid cutoff of width $r$ has derivatives $O(r^{-1}),O(r^{-2})$ and support mass $\kappa\le Cr/\ell$.
Since $t=r^{50}$ and $\delta^2=r^5$,
\[
 \kappa+r^{-4}(\delta^2+\sqrt t)\le Cr/\ell.
\]
Thus Lemma~C.4 yields $0\le\E(Z-n\mathcal D_0)\le C\sqrt{r/\ell}\log(en)\le C\ell\log(en)$.
All constants here are common to the family: the cells are actual Euclidean squares and the ambient flat tori have the uniform bounds stated above.

Couple global and reflected Brownian motions until the first square-boundary hit.
Gaussian tails and the collar area give
\[
 \Delta:=n\E W_2^2(P_t\nu_n,S_t\nu_n)\le Cnt^{3/2}/\ell.
\]
The triangle inequality and $\E Z\le C\log(en)$ bound the change in the expected smoothing cost by $C\sqrt{\Delta\log(en)}+C\Delta$, which is $O(\ell\log(en))$.

Conditioning on the number $K$ of points in a cell and using independence of normalized Dirichlet shares from their sum, Xu's cell calculation gives
\[
 \E Z=D'\,\E d^Q_K(t/\ell^2),\qquad K\sim\mathrm{Bin}(n,\ell^2/D'),
\]
with $d^Q_0=0$ and $d^Q_k$ Xu's unit-square smoothing cost.
On $K\asymp n\ell^2$ the hypotheses of Xu's quantitative Theorem~4 hold uniformly, and $Kt/\ell^2\asymp n^{1/6}$.
Its three errors are bounded by $C(K^{-1/120}\log(en)+n^{-1/12}\log^{3/2}(en)+\sqrt t/\ell)=O(\ell\log(en))$; the complementary counts are controlled by binomial tails and the rough square bound.
Also $\E[\mathbf1_{K>0}\log K]=\log(n\varpi)+O((n\varpi)^{-1})$.
Consequently, with $\kappa_m$ the square constant of Theorem~4,
\begin{equation}\label{eq:pla-ref-smoothing}
 n\E W_{2,A'}^2(P_t\nu_n,\nu_n)=D'\Bigl[\frac q{4\pi}\log\frac{nt}{D'}+\kappa_m\Bigr]+O(\ell\log(en)).
\end{equation}

\emph{Step 4: the finite part and conclusion.}
Poisson summation gives, uniformly in the ellipticity class,
\[
 \sum_{\xi\in2\pi\Z^2}e^{-u\xi^TA^{-1}\xi}=\frac D{4\pi u}\sum_{k\in\Z^2}e^{-k^TAk/(4u)},\qquad F_A(u)=\frac D{4\pi}\log\frac1u+h_A+O(u).
\]
Differentiating this representation and integrating away from zero also shows that $h_A$ is uniformly Lipschitz in $A$ on the class.
Hence $D'=D+O(\ell)$ and $h_{A'}=h_A+O(\ell)$.
Inserting \eqref{eq:pla-ref-smoothing} and the spectral expansion into \eqref{eq:pla-ref-source}, applied to $A'$, and replacing $\chi_n$ by $q$, gives \eqref{eq:pla-ref-main}, with $\beta^{\rm ref}_m=\kappa_m+q\log2/(4\pi)$.
The comparison of $c_A$ and $c_{A'}$ transfers the result back to $A$.
\end{proof}

This step uses the cited heat and net bounds uniformly in $A$. The combination $2F_A(t)-F_A(2t)$ contributes $q\log 2/(4\pi)$ in the reference normalization. The comparison with Xu's constant is \cref{cor:pla-ref-id}.

\begin{remark}[Role in the transfer]\label{rem:pla-ref-role}
\cref{thm:pla-reference} is used in \cref{sub:pla-subtraction} with $n=S^2$ and the periodic cell as the unit torus of metric $A$, to supply the expansion of the quadratic reference cost with a remainder uniform over compact ellipticity classes.
It is obtained by a route different from checking the uniformity of every estimate in the proof of Corollary~2 of \cite{Xu2026}: the proof above uses only Lemmas~B.2, B.3, C.1, C.3, C.4, the concentration lemma, the rough bound and Theorem~4 of \cite{Xu2026} (\cref{rem:pla-xu}), on an exactly square-tiled rounded lattice.
Only the uniform expansion \eqref{eq:pla-ref-main} and the Lipschitz continuity of $h_A$ are used in the transfer.
\end{remark}

\begin{corollary}[Identification of the reference constants]\label{cor:pla-ref-id}
$\beta^{\rm ref}_m=\beta^{\rm Xu}_m$ for $m\equiv1$ and for $m\sim\Exp(1)$.
\end{corollary}
\begin{proof}
Take $A=I$ in \cref{thm:pla-reference}. Then $D=1$, $c_I(x,y)=d_{\T^2}(x,y)^2$ on $\T^2=\R^2/\Z^2$ (area one), $\log D=0$, and $h_I$ is the limit defining $h_M$ in \cref{sub:pla-setting} for $M=\T^2$ (the eigenvalues of $-\Delta$ on $\T^2$ are $|\xi|^2$, $\xi\in2\pi\Z^2$), so $h_I=h_{\T^2}$.
The measure $\nu_n=\sum_iw_i\delta_{X_i}$ of \cref{thm:pla-reference} is $\frac1n\sum_i\delta_{X_i}$ for $m\equiv1$ ($q=1$), and for $m\sim\Exp(1)$ ($q=2$) it is $\sum_i\bigl(m_i/\sum_jm_j\bigr)\delta_{X_i}$, because the normalized exponential variables form a Dirichlet$(1,\dots,1)$ vector independent of the sites.
Hence $n\E W_{2,I}^2(\mu,\nu_n)=\beta_{n,2,m}(\T^2)$ in the notation of \cref{sub:pla-setting}, the same sequence of real numbers.
Since $qD\log n/(4\pi)=qb_n^2$, \eqref{eq:pla-ref-main} gives
\[
 \beta_{n,2,m}(\T^2)=qb_n^2+\beta^{\rm ref}_m+q\,h_{\T^2}+O\bigl(n^{-1/180}\log(en)\bigr),
\]
while \textup{(I6)(i)} for the closed surface $M=\T^2$ of area one gives $\beta_{n,2,m}(\T^2)=qb_n^2+\beta^{\rm Xu}_m+q\,h_{\T^2}+o(1)$.
Subtracting the two expansions of the same sequence gives $\beta^{\rm ref}_m-\beta^{\rm Xu}_m=o(1)$, and both are constants.
\end{proof}
The two formulas concern the same law of $(X_i,w_i)$ on the unit
square torus with cost $d^2_{\T^2}$ and the same heat and logarithmic
normalizations.

%%%% C 5.5 quadratic reference cost
\subsubsection{The quadratic reference cost}
\label{planar:sec:micro-quadratic-reference}
The single-parent periodic problem can have an artificial order-one
boundary correction. Instead take a square of side $S=Mt$ with
$M\asymp(\log t)^m$ an integer for a fixed $m>0$, divided into $M^2$
parents. In the reference problem take $S^2$ iid uniform points on
$\T_S^2$, with $S^2$ an integer. For a fixed
positive definite matrix $A$ use the periodic quadratic cost
$c_A(y,z)=\min_{d\in z-y+S\mathbb{Z}^2}d^TAd$, and put
\[
 \mathcal K_A(S,t)=S^{-2}\E\OT_{c_A}(P_t\nu,\nu).
\]
Let $F_{2,A}(S)=S^{-2}\E\OT_{c_A}(dx,\nu)$ and
$G_{2,A}(M)$ be the unit-histogram quadratic Gaussian divergence energy
with matrix $A$. Its elementary spectral expansion is
\[
 G_{2,A}(M)=\frac{\sqrt{\det A}}{2\pi}\log M+c_{\rm hist}(A)+o(1).
\]
Write $q=2\pi k/M$, $L_A(q)=q^TA^{-1}q$, and
$S(q)=\prod_{i=1}^2\operatorname{sinc}(q_i/2)$. The covariance of the
histogram and quadratic Fourier minimization give
\[
 G_{2,A}(M)=M^{-2}\sum_{q\ne0}\frac{|S(q)|^2}{L_A(q)}.
\]
For $A$ in a compact ellipticity class define
\[
 c_{\rm F}(A)=\lim_{R\to\infty}\left[\sum_{\substack{\xi\in2\pi\mathbb Z^2\\0<|\xi|\le R}}
 \frac1{L_A(\xi)}-\frac{\sqrt{\det A}}{2\pi}\log R\right].
\]
To prove the limit uniformly, compare each lattice square away from zero
with the integral over that square divided by $4\pi^2$. The gradient of
$L_A(\xi)^{-1}$ is bounded by $C|\xi|^{-3}$, uniformly in $A$, so the
sum of comparison errors outside radius $R$ is $O(R^{-1})$. The $O(R)$
incomplete boundary squares have total contribution $O(R^{-1})$. The
angular integral of $L_A(\theta)^{-1}$ is $2\pi\sqrt{\det A}$, giving
the logarithmic coefficient. The uniform remainder also proves continuity
of $c_{\rm F}$.

Subtracting the sharp cutoff $|q|\le1$ leaves the Riemann sum for
$(|S(q)|^2-\mathbf1_{|q|\le1})/L_A(q)$. Its integrand is uniformly
bounded near zero, since $|S(q)|^2-1=O(|q|^2)$. For $R>1$ the tail of
the sum is at most $C/R^2$: indeed the alias identity gives
$M^{-2}\sum_q|S(q)|^2=1$. The integral has the same tail bound. On a
fixed annulus, away from the cutoff circle, the integrands are uniformly
equicontinuous in $A$; a finite net in the matrix class gives uniform
Riemann convergence. Consequently
\[
 c_{\rm hist}(A)=c_{\rm F}(A)+\frac1{(2\pi)^2}
 \int_{\mathbb R^2}\frac{|S(q)|^2-\mathbf1_{|q|\le1}}{L_A(q)}\,dq
\]
is continuous and the displayed expansion holds uniformly on compact
ellipticity classes. It therefore also holds after conditioning on random
matrices and counts in such a class. Scalar amplitudes factor by homogeneity.
For $A$ in a compact class of positive definite matrices, Xu's
equal-mass expansion gives, uniformly in $A$,
\begin{equation}\label{planar:eq:micro-xu-metric-input}
 F_{2,A}(S)=\frac{\sqrt{\det A}}{2\pi}\log S+B_2(A)+o(1).
\end{equation}
Indeed $F_{2,A}(S)$ equals the probability cost multiplied by $n=S^2$
on the unit coordinate torus with Riemannian metric $A$. Its area is
$D_A=\sqrt{\det A}$ and the sampling density relative to Riemannian
area is $D_A^{-1}$. Thus \cite[Corollary 2]{Xu2026} gives
\[
 B_2(A)=D_A\beta_{\rm sd}+h_A-\frac{D_A}{4\pi}\log D_A ,
 \qquad
 h_A=\lim_{\varepsilon\downarrow0}
 \left[\sum_{k\in2\pi\mathbb Z^2\setminus\{0\}}
       \frac{e^{-\varepsilon k^TA^{-1}k}}{k^TA^{-1}k}
       -\frac{D_A}{4\pi}\log(1/\varepsilon)\right].
\]
Poisson summation in the heat trace gives a common small-time
error for this limit on any compact ellipticity class. In particular
$h_A$ is continuous.

For the uniform remainder, apply the rounded-lattice argument in the proof
of \cref{thm:pla-reference}, in its equal-weight case. It uses Xu's
deterministic and fixed-square estimates with the uniform bounds established
there; the resulting error is $O(n^{-1/180}\log(en))$. In particular the
uniformity is a consequence of that argument, rather than of pointwise
convergence in Corollary~2 alone.

With this input the reference cost satisfies
\begin{equation}\label{planar:eq:micro-reference-expansion}
 \mathcal K_A(S,t)=\frac{\sqrt{\det A}}{2\pi}\log t
               +B_2(A)-c_{\rm hist}(A)+o(1).
\end{equation}
All errors here are uniform on compact ellipticity classes.
The lattice comparison on complete annuli and the sinc tail
estimate in Section~\ref{planar:sec:gaussian-next-order}, with
$|q|^2$ replaced by $q^TA^{-1}q$, also give continuity of
$c_{\rm hist}(A)$ on these classes.

\subparagraph{Proof of quadratic subtraction.}
This is the equal-weight case ($\chi_n=1$, $M_0=M$) of
\cref{lem:pla-subtract}, applied with the argument of its proof (smoothing of $m_t$ at physical radius one, solution of the
periodic constant-metric Monge--Amp\`ere equation near the identity for the
target potential $\psi_0$, the exact identity for $k_0$ with
$|k_0-c_A|\le C_A\|D^2\psi_0\|_\infty c_A$ on all edges, the vanishing of the
marginal term after conditioning on the parents, and the bounds for the smoothing
of the two marginals). The lemma gives, uniformly on the compact class,
\begin{equation}\label{planar:eq:micro-quad-subtract}
 \mathcal K_A(S,t)=F_{2,A}(S)-S^{-2}\E\OT_{c_A}(dx,m_tdx)+o(1)
\end{equation}
and $S^{-2}\E\OT_{c_A}(dx,m_tdx)=G_{2,A}(M)+o(1)$: the quadratic divergence
energy has exactly the same expectation as its Gaussian analogue, since the
centered histogram covariance is identical. Rescaling by $t$ gives
$G_{2,A}(M)$, proving \eqref{planar:eq:micro-reference-expansion} under
\eqref{planar:eq:micro-xu-metric-input}.

% End sections/planar_machinery

% Begin sections/planar_comparison
\subsection{Nonlinear microscopic comparison}\label{sec:pla-compare}

The enlarged blocks let us condition the fine comparison on a
coarser histogram before freezing the Hessian. The resulting
quadratic residual enters the block evaluation in \cref{sub:pla-eval}
and the direct torus cancellation in \cref{sub:pla-torus-proof} for $p>2$.

\subsubsection{Decoupling by a second scale and the freezing rate}\label{sub:pla-decouple}

Set $\Lambda=\log(S/t)$, $z_B=-\fint_BJ_S/b$ and $z^Q_B=\fint_Bj$.
Here $J_t,J_S$ minimize $\fint|J|^p$ under $\diver J=\mathfrak m_t-1$ and
$\diver J=\mathfrak m_S-1$, respectively, so $z_B$ is
$\mathcal F_S$-measurable. The enlarged-scale background allows us to
condition the fine reference costs on $\mathcal F_S$.

\begin{planarlemma}[Second-scale decoupling and freezing rate]\label{lem:pla-decouple}
Let $1<p<\infty$.
On the enlarged good count event (its complement being negligible as in \cref{sub:pla-conditional}) assume the following.
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item \emph{Centered refinement current.} There is a current $W$, linear in $\mathfrak m_t-\mathfrak m_S$, with $\diver W=\mathfrak m_t-\mathfrak m_S$, $\E[W\mid\mathcal F_S]=0$, and $\E\fint|W|^{\varrho}\le C_\varrho(1+\Lambda)^{\varrho/2}$ for every fixed $\varrho<\infty$, uniformly in the counts and masses of the enlarged good event.
\item \emph{Energies and conditional mean.} $\E\fint(|J_t|^p+|J_S|^p)\le Cb^p$ and $\E[\mathfrak m_t\mid\mathcal F_S]=\mathfrak m_S$.
\item \emph{Poincar\'e scale.} $\E\fint|\nabla J_S|^2\le C(S^{-2}+b^2/L^2)$ in the block frames (whose derivatives are $O(L^{-1})$; there are no frames on the flat torus).
\item \emph{Map and current.} $\E\fint_{\rm good}|j+J_t/b|\le\varepsilon_1$ and $\E\fint_{\rm good}|j-z^Q_{B(y)}|\le\varepsilon_2$.
\end{enumerate}
Then the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $J_S+W$ is feasible for $\mathfrak m_t-1$ and $\E\fint|J_t|^p\ge\E\fint|J_S|^p$.
Its normalized gap over the minimizer satisfies $b^{-p}\E\fint(|J_S+W|^p-|J_t|^p)\le\delta_{\rm gap}$ with
\[
 \delta_{\rm gap}=C_p\bigl[b^{-2}(1+\Lambda)+b^{-p}(1+\Lambda)^{p/2}\bigr]\ (p\ge2),\qquad
 \delta_{\rm gap}=C_pb^{-p}(1+\Lambda)^{p/2}\ (p<2).
\]
\item $\|(J_t-J_S)/b\|_{L^p}\le C_p\,\delta_{\rm dec}$ in the annealed normalized norm, where $\delta_{\rm dec}=\delta_{\rm gap}^{1/p}+b^{-1}(1+\Lambda)^{1/2}$ for $p\ge2$ and $\delta_{\rm dec}=\delta_{\rm gap}^{1/2}+b^{-1}(1+\Lambda)^{1/2}$ for $p<2$.
\item $\displaystyle\E\fint_{\rm good}\bigl(|j-z_B|+|z_B-z^Q_B|\bigr)\le C_p\bigl[\varepsilon_1+\varepsilon_2+\delta_{\rm dec}+b^{-1}+S/L\bigr].$
\end{enumerate}
In particular, if $\varepsilon_1,\varepsilon_2$ are bounded by $b^{-c}\Ls^C$ for some $c>0$, then the left side of \textup{(c)} is $O(b^{-c_p})$ after reducing $c_p>0$ to absorb fixed logarithms.
\end{planarlemma}
The hypotheses are verified in \cref{sec:pla-verify}.

\begin{proof}
Since $\diver(J_S+W)=(\mathfrak m_S-1)+(\mathfrak m_t-\mathfrak m_S)$, the current $J_S+W$ is feasible for $\mathfrak m_t-1$.
By (E2), $\E[J_t\mid\mathcal F_S]$ is feasible for $\mathfrak m_S-1$, so conditional Jensen gives $\E\fint|J_t|^p\ge\E\fint|\E[J_t\mid\mathcal F_S]|^p\ge\E\fint|J_S|^p$.
This is the reverse expected energy inequality; it reduces the gap over $J_t$ to the gap over $J_S$.
Expand $|J_S+W|^p$.
The linear term $De_p(J_S)\cdot W$ vanishes in expectation since
$J_S$ is $\mathcal F_S$-measurable and $\E[W\mid\mathcal F_S]=0$.
The same is true with the enlarged good-event indicator, which is
$\mathcal F_S$-measurable. Conditional Jensen also holds with that
indicator, and the omitted complement is negligible.
For $p=2$ the quadratic remainder is $|W|^2$.
For $p>2$ the power Taylor remainder is at most $C_p(|J_S|^{p-2}|W|^2+|W|^p)$, and H\"older with exponents $p/(p-2)$ and $p/2$ together with (E1), (E2) bounds its mean by $C_p[b^{p-2}(1+\Lambda)+(1+\Lambda)^{p/2}]$.
For $p<2$ the global remainder bound $D_{e_p}(x,x+W)\le C|W|^p$ gives the mean $C_p(1+\Lambda)^{p/2}$.
Dividing by $b^p$ proves~(a).

For (b), a minimizer satisfies $\fint De_p(J_t)\cdot(J-J_t)=0$ for every feasible $J$, because $De_p(J_t)$ is a gradient.
Hence the gap of $J=J_S+W$ equals $\fint D_{e_p}(J_t,J)$, which is at least $c_p\fint|J-J_t|^p$ for $p\ge2$ (\cref{lem:pla-convex}(a)); for $p<2$ \cref{lem:pla-convex}(b) bounds $\|(J-J_t)/b\|_{L^p}$ by a multiple of the square root of the normalized gap, since $J_t$ and $J$ have bounded $p$-moments by (E1), (E2).
Then add $\|W/b\|_{L^p}\le C b^{-1}(1+\Lambda)^{1/2}$ from (E1).

For (c), write $j-z_B=(j+J_t/b)+(J_S-J_t)/b+(\fint_BJ_S-J_S)/b$.
By (E3) and Poincar\'e on each $S$-square, the last term has normalized $L^2$ norm $O(b^{-1}+S/L)$, the frame derivatives contributing the $S/L$.
The first term is bounded by $\varepsilon_1$, and the middle one by (b) since $L^1\le L^p$ for normalized measures.
Finally $|z_B-z^Q_B|\le|z_B-j|+|j-z^Q_B|$ and (E4) bounds the last term by $\varepsilon_2$.
\end{proof}

\subsubsection{Residual comparison}\label{sub:pla-residual}

The following comparison reduces the fine excess to quadratic block costs.
\Cref{sec:pla-verify} verifies its hypotheses on the square torus
with unit marks and on closed surfaces with either law.

\subparagraph{Setting.}
$X$ is the flat torus $\T_L^2$ (the blocks are squares of the torus and there is no seam) or the closed surface $M_L=(M,L^2g)$ with the partitions of \cref{sub:pla-partitions}.
The parameters $b$, $t$, $S$, $M_0$, $\Ls=\log S$, the histograms $\mathfrak m_t,\mathfrak m_S$ and the $\sigma$-fields $\mathcal F_t,\mathcal F_S$ are those of \cref{sub:pla-partitions,sub:pla-conditional}; $\nu$ is the physical atomic measure of the sites with their weights, so that $\E[\nu\mid\mathcal F_t]=\mathfrak m_t\,dA_L$.
Write $F$ for the expected normalized fine cost and $\mathcal C(t)$ for the coarse cost from the area to $\mathfrak m_t\,dA_L$ ($F_{p,m}$ and $\mathcal C_{p,m}(t)$ in \cref{sub:pla-setting}; $F_{p,M}(n),C_{p,M}(t)$ in \cref{thm:pla-unit-surface}; $F_p(L),C_p(t)$ in \cref{thm:pla-unit-torus}).
Let $T_0$ be the coarse optimal map from $dA_L$ to $\mathfrak m_t\,dA_L$ on the coarse good event $\|\mathfrak m_t-1\|_\infty\le C_{N_0}b/t$, $\psi$ its target potential, $Q(y)=-\log_yT_0^{-1}(y)$ the reverse displacement and $j=Q/b$.
Put $e_p(z)=|z|^p$, $A(z)=D^2e_p(z)/2$, and let $z_B,z^Q_B$ be the block backgrounds of \cref{lem:pla-decouple}.
For a symmetric positive definite $A$ let $\mathcal K_B(A)$ be the random periodic quadratic block cost $\OT_{c_A}(\mathfrak m_t\,dx,\nu)$ on the good square $B$, in the block units of \cref{sub:pla-repair}, and $\mathcal K_B(0)=0$.

\begin{planarlemma}[Nonlinear microscopic comparison]\label{lem:pla-compare}
Let $1<p<\infty$ and assume the following inputs, all on the coarse good event and with exceptional events negligible as in \cref{sub:pla-conditional}.
\begin{enumerate}[label=\textup{(N\arabic*)}]
\item \emph{Coarse structure.} The optimal plan from $dA_L$ to $\mathfrak m_t\,dA_L$ is induced by $T_0$, invertible almost everywhere; coarse contacts (equality in coarse duality) hold at $\nu$-almost every atom conditionally on $\mathcal F_t$, by conditional absolute continuity of the atoms given the counts; the exceptional global count event has normalized expected cost $O(L^{-N})$ for every $N$.
\item \emph{Backgrounds.} (a) $\E\fint(|j|^p+|z_B|^p+|z^Q_B|^p)\le C$. (b) $\E\fint_{\rm good}(|j-z_B|+|z_B-z^Q_B|)\le C b^{-c_p}\Ls^C$ for some $c_p>0$. (c) $\E\fint_{\rm good}|j-z^Q_{B(y)}|\le C(S/(bt)+L^{-c})$. (d) If $p<2$ and $\delta_p=2-p$: $\P(|j|\le\mathfrak r)\le C(\mathfrak r^\gamma+b^{-g})$ and $\E\fint(b^{-1}+|j|)^{-\delta_p(1+\eta)}\le C$ for some $\gamma,g>\delta_p$, $\eta>0$.
\item \emph{Short edges.} Let $\mathsf D$ be a fixed power of $\Ls$, $d(y,z)\le\mathsf D$ and $v=\log_yz$ (the shortest lift of $z-y$ on the torus). Then $b^{2-p}k(y,z)=b^{2-p}D_{e_p}(Q(y),Q(y)+v)+\omega(y,z)$, with $k$ as in the proof, $D_{e_p}(x,x+v)=e_p(x+v)-e_p(x)-De_p(x)\cdot v$ the Bregman divergence of $e_p$ (\cref{sub:pla-convex}) and $|\omega(y,z)|\le e(y)+e(z)+\omega_{\rm geo}(y,z)$. Here $e\ge0$ is $\mathcal F_t$-measurable with $\E\fint\mathfrak m_te\le C\mathsf Db^{1-\theta}(\mathsf D/t)^\theta$, $\theta=1/(p-1)$, for $p\ge2$ and $\le Cb^{2-p}\mathsf D(\mathsf D/t)^{p-1}$ for $p<2$. The geometry term has normalized expectation $O(\mathsf D^2b^2/L^2+\mathsf D^2b/L)$ (curvature and chart increment; $O(\mathsf Db^2/L)$ for a change of shortest lift on the torus), and replacing the geodesic quadratic form by the block-frozen area-coordinate form costs $O((S/L)\mathsf D^2)$ times the retained amplitude.
\item \emph{Long edges.} For every radius $r$ with $\mathsf D\le r\le c_0L$ ($c_0$ small and fixed) there is an exceptional set $\mathfrak E_r$ with $\E L^{-2}|\mathfrak E_r|\le C(t^{-2}+L^{-c})$ such that $k(y,z)\ge c\,r\,s\,(|Q(y)|+s)^{p-2}$ whenever $y\notin\mathfrak E_r$ and $s=d(y,z)\ge r$.
\item \emph{Blocks.} \cref{lem:pla-repair} applies to the unit-intensity rescaling of every good square given $\mathcal F_S$ (equal or Dirichlet weights), with $\kappa_0=\max\{p-1,(p-1)^{-1}\}$, every fixed $N_0$ and $U$ and the hierarchy $\mathrm H(U)$; its event has conditional probability $1-O(S^{-N_0})$ on the enlarged good count event.
\item \emph{Seams, failures, patching.} (a) The seam parents together with the blocks on which the event of (N5) fails carry expected normalized mass $O(S/L)+O(S^{-N_0})$ ($O(S^{-N_0})$ on the torus). (b) If $\varphi_B$ is $L_*$-Lipschitz in the area-coordinate metric of the good square $B$ and vanishes within $w$ of $\partial B$, the extension of the family by zero is $2L_*$-Lipschitz for the distance of $X$.
\end{enumerate}
Then, with $A_B=A(z_B)$ for $p>2$, its annular truncation $\mathbf1_{\{d_0\le|z_B|\le d_1\}}A(z_B)$ for $p<2$ (with $d_0,d_1$ as in the proof), and $A_B=I$ for $p=2$,
\begin{equation}\label{eq:pla-residual}
 b^{2-p}\bigl(F-\mathcal C(t)\bigr)=L^{-2}\,\E\sum_{B\ \rm good\ squares}\mathcal K_B(A_B)+o(1).
\end{equation}
In particular the right-side matrices are $\mathcal F_S$-measurable.
\end{planarlemma}
The verification for the closed surface uses the deterministic
contact geometry for positive histograms and the conditional block laws
of \cref{sub:pla-conditional,sub:pla-repair}.

\begin{proof}
On the coarse good event invert the coarse transport $T_0$ of (N1) and let $\psi$ be its target potential.
The cost
\[
 k(y,z)=d(T_0^{-1}(y),z)^p-d(T_0^{-1}(y),y)^p-\psi(z)+\psi(y)
\]
is nonnegative, with vanishing diagonal.
Pulling back the first marginal and subtracting the dual gives the exact difference of the fine and coarse costs as the $k$-cost plus $\int\psi(d\nu-\mathfrak m_t\,dA_L)$.
This last integral vanishes after conditioning on $\mathcal F_t$, also with the good-event indicator, since $\E[\nu\mid\mathcal F_t]=\mathfrak m_t\,dA_L$; the exceptional global event has negligible normalized expected cost by (N1).
Normalize the residual cost by $b^{2-p}$ throughout this subsection.

Given $\mathsf a$ large, let $d_0=\Ls^{-\mathsf a}$ and $d_1=\Ls^{\mathsf a}$.
Take $\mathsf a\min(p-2,2)>6$ for $p>2$ and $\mathsf a\min(\gamma-\delta_p,\delta_p)>6$ for $p<2$.
Put $A(z)=D^2e_p(z)/2$ (away from zero when singular).
For $p>2$ the primal freezes at every $z_B$ and the dual freezes at $z^Q_B$ on the active annulus $[d_0,d_1]$.
For $p<2$ both freeze at $z_B$ on that annulus.
The inactive matrix is zero where a truncation is used.
For $p=2$ take $I$ everywhere.
Scalar amplitude condition numbers are common and depend only on $p$.
For $p<2$, on active blocks with $|j-z_B|\le d_0/2$ the matrix amplitude is bounded by $C(b^{-1}+|j|)^{-\delta_p}$; on disagreement its cap $C\Ls^{\mathsf a\delta_p}$ times the probability $O(b^{-c}\Ls^{\mathsf a})$ is negligible.
Thus the retained $\mathcal F_S$-measurable amplitudes have bounded expected area average for all $p$; for the other choice of background at $p>2$ the $p$-moment gives the bound directly.
Choose $U$ for the active caps and use the hierarchy $\mathrm H(U)$ of \cref{lem:pla-repair}, as in (N5).
An unbounded superquadratic primal scalar causes no displacement error since it does not alter the normalized plan.
The expected repair energy is $o(1)$ by conditioning on $\mathcal F_S$ and multiplying the uniform repair estimate by its bounded mean amplitude; the dual cutoff loss times the cap is $o(1)$.
Net rounding costs at most $O(S^{-2})$ times retained squared displacement and expected amplitude, hence $o(1)$.
All plans on good blocks have displacement at most a fixed power of $\Ls$, and all localized duals have global Lipschitz bound $L_*=\Ls^{C_4}$ for the target and amplitude $O(S\Ls^{C_4})$, after patching with zero across boundary strips.
By (N6)(b) the patched duals are globally Lipschitz, including across seam regions.
The diagonal dual sum is nonpositive, so the sum is at most $L_*d(y,z)$.

Choose $\mathsf D$ a power of $\Ls$ above all these displacement bounds and the long-edge requirements below, then take $\mathsf K$ sufficiently large.
On $d(y,z)\le\mathsf D$ (N3) approximates the normalized residual by $b^{2-p}D_{e_p}\bigl(Q(y),Q(y)+\log_yz\bigr)$ up to the nonnegative endpoint errors $e(y)+e(z)$ and the geometry term, where $D_{e_p}$ is the Bregman divergence of $e_p$.
The endpoint terms are measurable under $\mathcal F_t$; integrating over the actual atomic marginal uses the exact conditional mean $\E[\nu\mid\mathcal F_t]=\mathfrak m_t\,dA_L$, so their normalized integrated expectation on any fine plan is at most $2\E\fint\mathfrak m_te=o(1)$ by the bounds in (N3) ($t\asymp b^{\mathsf K}$ with $\mathsf K$ large).
If used only on selected edges of an atom-dependent plan, the estimate follows by positivity and the full marginals.
The geometry term of (N3) is $o(1)$ for $\mathsf D$ a power of $\Ls$, and the use of frozen area coordinates for the quadratic term costs $O((S/L)\mathsf D^2)$ times the retained amplitude.
On an active annulus, Taylor expansion about $Q$ and replacement of $A(j)$ by $A(z_B)$ or $A(z^Q_B)$ cost $o(1)$: all fixed powers of $\Ls$ multiply a negative power of $b$, from the Taylor length $\mathsf D/b$ and the freezing rates.
For $p>2$, the Hessian modulus also works globally in mean via H\"older continuity when $p\le3$ and interpolation with the bounded $p$-moments when $p>3$, and its Taylor remainder near zero is controlled by that same modulus.
For $p<2$ the matrix derivative on the active annulus is $O(d_0^{-\delta_p-1})$.
The global bound
\[
 b^{2-p}D_{e_p}(bj,bj+v)\le C(b^{-1}+|j|)^{-\delta_p}(1+|v|^2)
\]
follows by integration of the Hessian along the segment when $b|j|\ge1$ (the line singularity is integrable as $\delta_p<1$), and the global power remainder when $b|j|<1$.
This controls the active mismatch by H\"older with the negative moment of (N2)(d) and the freezing rate on an event of polynomially small probability.
On good inactive blocks use the dyadic within-parent plan with displacement $O(\Ls^{3/2})$.
Its expected short cost is bounded by
\[
 C(1+\Ls^3)\bigl(d_0^{\gamma-\delta_p}+b^{\delta_p-g}+d_1^{-\delta_p}\bigr)+O(b^{-c}\Ls^C)=o(1),
\]
by comparing $j$ with $z_B$, using the layer-cake formula for the small weights and H\"older on their mismatch.
All metric-freezing statements apply on good squares, and the separation of active/mismatch uses the source variable $y$ only.

On seam or reference-failure blocks use direct within-parent allocation (exact equality of masses), of length $O(t)$.
At two coarse contacts the power difference inequality gives $k(y,z)\lesssim t[(|Q(y)|+t)^{p-1}+(|Q(z)|+t)^{p-1}]$.
Coarse contacts hold at almost all atom positions by (N1).
By (N6)(a) the seam and failed block masses have expected normalized total $O(S/L)+O(S^{-N_0})$; all realized block masses are fixed by the corresponding coarse field.
Apply H\"older separately to the two restricted marginals. Each is
dominated by the corresponding full marginal, and for the $p$-moment
at the atomic endpoint use $\E[\nu\mid\mathcal F_t]=\mathfrak m_t\,dA_L$
on that full marginal. The mass factor in H\"older uses the seam and
failure estimate. This bounds the normalized expected fallback by $Cb^{2-p}t(b+t)^{p-1}(S/L+S^{-N_0})^{1/p}=o(1)$ for $N_0$ large.
This proves the upper comparison by the sum of periodic values with the primal matrices.

For the lower bound, patch the localized duals.
On short edges within an active square, use the dual pair of the net
matrix multiplied by a scalar that minorizes the desired frozen form.
This loses at most a relative $O(S^{-2})$ in the quadratic value.
Subtract the short-edge endpoint errors and the source freezing and
coordinate errors.
For $p<2$ on the disagreement set subtract $L_*\mathsf D$ from the source instead, using nonnegativity of the residual.
Short edges crossing block interfaces meet zero potentials as $\mathsf D\ll w$.
These decrements have expected cost $o(1)$ from the preceding bounds.
For long edges, (N4) states that for a radius $r$ below a fixed small multiple of $L$ and $s=d(y,z)\ge r$,
\[
 k(y,z)\ge c\,rs\,(|Q(y)|+s)^{p-2}
\]
outside the exceptional set $\mathfrak E_r$, whose expected normalized measure is at most $C(t^{-2}+L^{-c})$ per tested radius.
For $p>2$ use $r=\mathsf D$ on active sources with $|j|\ge d_0/2$ (choose $\mathsf D\gg L_*d_0^{2-p}$), and use $R=C_p(b^{p-2}L_*)^{1/(p-1)}$ universally for $s\ge R$.
At intermediate distances $\mathsf D<s<R$, inactive/seam/failed blocks cannot meet nonzero target potentials since $R\ll w$.
The mismatch of an active $z^Q_B$ with $|j|<d_0/2$ is handled by a source decrement $L_*R$, costing at most $CL_*RS/(btd_0)+O(L^{-c})=o(1)$ by (N2)(c); here $R/b=b^{-1/(p-1)}\Ls^{O(1)}$.
For $p=2$ the single radius $\mathsf D$ works globally.

For $p<2$ use dyadic radii starting at $\mathsf D$ through a fixed small multiple of $L$, so that each $s$ has an admissible radius comparable to it.
The contact lemma then gives the normalized lower bound $cs^2/(|j|+s/b)^{\delta_p}$.
If it is less than $L_*s$, then either $s\lesssim L_*|j|^{\delta_p}$ or $b^{\delta_p}s^{p-1}\lesssim L_*$; the latter is excluded by choosing $\mathsf D\gg(1+L_*)^{1/(p-1)}$.
For $s<c'w$, where $c'$ is small fixed, an inactive or failed source or a seam cannot meet a nonzero target potential.
On a retained active block choose $\mathsf D\gg L_*(1+d_1)^{\delta_p}$; the offending inequality then forces $|j|>2d_1$, hence disagreement.
A source decrement $CL_*^2|j|^{\delta_p}$ covers all offending edges below $c'w$, and its expectation is $o(1)$ by H\"older, $\delta_p<p$, the bounded $p$-moment and the disagreement probability.
For $s\ge c'w$ the offending inequality implies $|j|^{\delta_p}\gtrsim w/L_*$, so decreasing the source by twice the global dual amplitude costs $O(S\Ls^C(w/L_*)^{-p/\delta_p})=o(1)$, since $p/\delta_p>1$ and $w=S\Ls^{-C}$.
For all $p$ decrease the source by twice the global amplitude on the union of contact exceptional sets from all tested radii; the cost is $O(S\Ls^C(1+\log L)(t^{-2}+L^{-c}))=o(1)$ for $\mathsf K>3$.
These source/target changes are all nonnegative decrements, so constraints already satisfied are preserved.

The resulting dual objective is at least the retained periodic costs with loss $o(1)$ by the cutoff estimate.
Missing failed-block reference values are negligible by the polynomial failure bound, cap or H\"older, and the deterministic $Ct^2$ bound per area on the enlarged good density event from a within-parent trial.
For $p>2$ the omitted small and large amplitudes on good blocks have expected error $O(\Ls^5(d_0^{p-2}+d_1^{-2}))=o(1)$ by $\mathcal P^2$ and $p$-moments.
For the two backgrounds compare periodic minima by testing the two optima: uniform shape condition numbers give $|\mathcal K_B(A_1)-\mathcal K_B(A_2)|\le C_p\|A_1-A_2\|\,\mathcal K_B(I)$, also if a matrix is zero.
On the common good event $\mathcal K_B(I)/|B|\lesssim\Ls^5$, and off it use the deterministic $Ct^2$ bound with conditional failure and H\"older.
The expected matrix difference is polynomially small by the freezing-rate interpolation.
This proves \eqref{eq:pla-residual}.
\end{proof}

We use the block-cost interpretation of $\mathcal K_B(A)$ given above.

For deterministic $A$, the conditional expectation of $\mathcal K_B(A)$ is the marked analogue of $\mathcal K_A(S,t)=S^{-2}\E\OT_{c_A}(P_t\nu,\nu)$ of \cref{planar:sec:micro-quadratic-reference}, whose expansion is $\mathcal K_A(S,t)=\frac{\sqrt{\det A}}{2\pi}\log t+B_2(A)-c_{\rm hist}(A)+o(1)$; the corresponding conditional expansion is \eqref{eq:pla-HmA}.
Here ``good squares'' denotes the deterministic non-seam blocks, with probabilistic bad reference events estimated and then restored where necessary.

% End sections/planar_comparison

% Begin sections/planar_verify
\subsection{Verification of the geometric and probabilistic inputs}\label{sec:pla-verify}

The estimates in \cref{sub:pla-flat} supply the direct square-torus
proof for unit marks and are reused in \cref{sub:pla-surf}.
The surface verification uses deterministic estimates for positive
histograms and the conditional laws of \cref{sub:pla-conditional} for
their random sources. The equal-weight block reference supplies the
direct square-torus proof and the unit-mark route in the surface
calibration, which also uses the weighted reference for both mark laws
(\cref{sub:pla-calibration-proof}).

\subsubsection{Flat torus}\label{sub:pla-flat}\label{proof:planar-s5}\label{planar:sec:microscopic-transport}

The flat torus $\T_L^2$ is a closed surface without frames, curvature or seams, and the sample is the unit-mark one ($q=1$, equal weights). The estimates below verify (N1)--(N6) and (E1)--(E4) in this setting, first for $p>2$ and then, in the last subsubsections, for $1<p<2$.
\paragraph{Exact subtraction and the required scale of precision}
Write $b=b_L$, choose a nested histogram mesh $t\asymp b^K$, with
$K>\max(p,3)$, and let $m_t=P_t\nu_L$, $\mathcal G_t$ be the parent count
sigma-field. We use the same normalization $C_p(t)=L^{-2}\E\OT_c(dx,m_tdx)$
as in Section~\ref{planar:sec:super-endpoints}. By
\eqref{planar:eq:coarse-gaussian-precision},
\[
 C_p(t)=G_p(L/t)+o(b^{p-2}).
\]
Let $(\phi,\psi)$ be a coarse optimal pair for $(dx,m_tdy)$, and let $S_t$
transport $m_tdy$ back to Lebesgue. Put $q(y)=y-S_t(y)$ in shortest lifts,
$j=q/b$, and $h(z)=|z|^p$. On the event $\|m_t-1\|_\infty\le C_{N_0}b/t$, the density is positive.
Differentiability of the conjugate potentials and strict convexity
of the lifted power cost give uniqueness of the two coarse maps
and of their minimizing displacements almost everywhere. The maps
are inverse on sets of full marginal measure. The residual cost
in coarse target coordinates is
\begin{equation}\label{planar:eq:micro-residual-cost}
 k(y,z)=c(S_t(y),z)-c(S_t(y),y)-\psi(z)+\psi(y).
\end{equation}
It satisfies $k\ge0$, $k(y,y)=0$, and $Dh(q)=\nabla\psi$ almost everywhere.
For a given count vector, subtracting $\phi$ and $\psi$ from
every coupling cost subtracts the same two marginal integrals.
In expectation the target integral is the one against $m_tdy$, since
$\E[\nu_L\mid\mathcal G_t]=m_tdy$. By coarse duality the subtracted
cost equals $C_p(t)$ in expectation. On the positive-density event use
the inverse coarse maps to change the source coordinate to $y$. This yields
\begin{equation}\label{planar:eq:micro-exact-excess}
 F_p(L)-C_p(t)=L^{-2}\E\OT_k(m_tdy,\nu_L),
\end{equation}
where on the exceptional count event the cost can equivalently be written
as the original dual gap $c(x,z)-\phi(x)-\psi(z)$ with source $dx$.
The original costs on that event are polynomially bounded in $L$.
Define the frozen quadratic matrix
\begin{equation}\label{planar:eq:micro-matrix}
 A(z)=\tfrac12D^2h(z)=\tfrac p2|z|^{p-2}
 \left(I+(p-2)\frac{z\otimes z}{|z|^2}\right),\quad A(0)=0.
\end{equation}
Its condition number away from zero is $p-1$ and
$\sqrt{\det A(z)}=\tfrac p2\sqrt{p-1}|z|^{p-2}$.

\paragraph{Finite differences, exceptional volume, and short edges}
By \eqref{planar:eq:coarse-bv-area}, every spatial increment $|h_0|\le D$
satisfies
\begin{equation}\label{planar:eq:micro-finite-diff}
 \E\fint\Phi\left(\frac{|q(y+h_0)-q(y)|}{D}\right)dy\le C_p t^{-2}.
\end{equation}
For smooth $q$ this follows from Jensen's inequality along line segments,
then translation invariance of the integral. Mollification in BV is valid
because $\Phi(v)=\sqrt{1+v^2}-1$ is convex with recession function $v$;
the singular part costs at most $|D^sq|$. Fatou's lemma and the estimate
$\E H_{m_t}\le t^{-2}$ prove the claim. Consequently, with
\[
 \mathcal M_D(y)=\fint_{B_D(0)}\Phi\left(\frac{|q(y+h_0)-q(y)|}{D}\right)dh_0,
 \qquad \mathcal B_D=\{\mathcal M_D>\eta\},
\]
we have
\begin{equation}\label{planar:eq:micro-bad-volume}
 \E L^{-2}|\mathcal B_D|\le C_p\eta^{-1}t^{-2}.
\end{equation}
This quadratic exceptional-volume estimate is important for dual trials
whose oscillation may grow with the parent side.

\subparagraph{Endpoint-error estimate.}
Take $D=(\log b)^C$ for any fixed $C>0$. There are nonnegative functions
$e_L$, measurable with respect to $\mathcal G_t$, with
\begin{equation}\label{planar:eq:micro-endpoint-error}
 \E\fint m_te_L=o(1),\qquad
 |b^{2-p}k(y,z)-d^TA(j(y))d|\le e_L(y)+e_L(z)
 \quad (|d|\le D),
\end{equation}
where $d$ is a shortest periodic lift of $z-y$ and the inequality is on
the good count event and almost every source point. The functions may be
chosen with suitable representatives at target points. Here is the proof.
Set $g=Dh(q)=\nabla\psi$. From \eqref{planar:eq:coarse-bv}, the $p$-moment of
$q/b$, and the bounds on $m_t$, interpolation gives, with
$\theta=1/(p-1)$,
\begin{align*}
 \E\fint|q(y+h_0)-q(y)|&\lesssim |h_0|/t,\\
 b^{2-p}\sup_{|h_0|\le 2D}\E\fint|g(y+h_0)-g(y)|
 &\lesssim_p b^{1-\theta}(D/t)^\theta.
\end{align*}
Indeed use $|Dh(v)-Dh(w)|\lesssim (|v|+|w|)^{p-2}|v-w|$,
H\"older in the annealed product measure with exponents $p/(p-2)$ and
$p/2$, and interpolate $L^{p/2}$ between $L^1$ and $L^p$.
Let $\psi_D=\chi_D*\psi$ with an even smooth mollifier of radius $D$.
The affine part cancels, so
\[
 \E\fint|\psi_D-\psi|\lesssim D\sup_{|h_0|\le D}
                           \E\fint|g(y+h_0)-g(y)|.
\]
For $|d|\le D$, integrating the smoothed gradient along the segment gives
\begin{align*}
 |\psi(y+d)-\psi(y)-g(y)\cdot d|
 &\le |\psi_D-\psi|(y+d)+|\psi_D-\psi|(y)\\
 &\quad+C D\fint_{B_{2D}}|g(y+h_0)-g(y)|dh_0.
\end{align*}
The normalized expected integral is
$O(D^{1+\theta}b^{1-\theta}t^{-\theta})=o(1)$.
Let $\alpha=\min(1,p-2)$. Taylor's formula for the power cost yields
\begin{align*}
 &\left|b^{2-p}[h(q+d)-h(q)-Dh(q)\cdot d]-d^TA(j)d\right|\\
 &\qquad\lesssim_p b^{-\alpha}D^{2+\alpha}
                [1+|j|^{p-2-\alpha}],\qquad D\le b.
\end{align*}
Its integral tends to zero by the coarse moment bound. A switch of the
shortest lift of $S_t(y)$ to $z$ can only occur for $|q|\gtrsim L$ when
$D\ll L$; the resulting Taylor comparison error is bounded by
$C_p b^{2-p}DL^{p-1}{\bf1}_{|q|\gtrsim L}$, with expected integral
$O(Db^2/L)$. The sum of these endpoint errors proves the assertion.

For every fine coupling $\pi$ of $m_tdy$ and $\nu_L$, even one depending
on the microscopic cloud, the expected error satisfies
\begin{equation}\label{planar:eq:micro-endpoint-integral}
 L^{-2}\E\int[e_L(y)+e_L(z)]d\pi=2\E\fint m_te_L=o(1),
\end{equation}
by the conditional mean identity. The same is an upper bound if the plan
is restricted to short edges. This endpoint form avoids evaluating BV
derivatives along arbitrary microscopic trajectories.

\paragraph{Coercivity for long residual edges}
For sufficiently small fixed $\eta=\eta(p)>0$, outside
$\mathcal B_D\cup\{|q|\ge L/4\}$ we
have the following pointwise lower bound on the good count event:
\begin{equation}\label{planar:eq:micro-long-coercive}
 k(y,z)\ge c_p D\,d_{\T_L}(y,z)(|q(y)|+d_{\T_L}(y,z))^{p-2}
 \quad(d_{\T_L}(y,z)\ge D).
\end{equation}
For $p\ge2$ this gives $b^{2-p}k\ge c_p |j(y)|^{p-2}D d_{\T_L}(y,z)$.
To prove this, let $x=S_t(y)$ and choose another coarse contact
$x'=S_t(y')$. The coarse dual inequalities give
\[
 k(y,z)\ge c(x,z)-c(x',z)+c(x',y')-c(x,y').
\]
Choose a shortest lift $v=z-x$ and write $d=v-q(y)$, so
$|d|\ge d_{\T_L}(y,z)$. Since $y\notin\mathcal B_D$, the fraction of
increments $h_0\in B_D$ with $|q(y+h_0)-q(y)|>\epsilon_p D$ is at most
$\eta/\Phi(\epsilon_p)$. Choose $\eta$ smaller than a fixed multiple of
$\epsilon_p^2\Phi(\epsilon_p)$; there is then an increment in the ball of
radius $\epsilon_pD$ about $(D/4)d/|d|$ for which the displacement difference
is at most $\epsilon_pD$ and the contact holds. Set $y'=y+h_0$ and
$e=x'-x=h_0+q(y)-q(y')$. Thus $e$ is nearly parallel to $d-h_0$ and
$|e|\asymp D$, $|d-h_0|\asymp |d|$. For the two negative terms in the
four-point inequality we can use the chosen lifts rather than minimizing
lifts; the positive terms are evaluated in shortest lifts. Indeed $v$ is shortest
by choice, and the lift $q+h_0-e=q(y')$ is shortest by the coarse
contact at $y'$. Since $|q|<L/4$ and $|q(y')-q(y)|\le\epsilon_p D$,
both coarse lifts are within the same lift chart. This gives
\begin{align*}
 k(y,z)&\ge h(v)-h(v-e)+h(q+h_0-e)-h(q+h_0)\\
 &=\int_0^1\!\int_0^1 e^TD^2h(q+h_0-\tau e+s(d-h_0))(d-h_0)\,ds\,d\tau.
\end{align*}
For sufficiently small $\epsilon_p$, the condition-number bound for
$D^2h$ gives a lower bound by $c_pD|d|$ times the integral of
$|q+h_0-\tau e+s(d-h_0)|^{p-2}$. For $p\ge2$ either the background dominates the segment increment
or projection in the increment direction gives a subinterval of
fixed length where the norm is at least a constant times the increment.
For $p<2$ bound the segment norm above by $C(|q|+|d|)$, using
$|d|\ge D$, and regularize the power before integrating through the
origin. The function $u\mapsto u(|q|+u)^{p-2}$ is increasing for
$p>1$. These bounds prove \eqref{planar:eq:micro-long-coercive}. The extra excluded set $\{|q|\ge L/4\}$ has expected volume fraction
$O_p((b/L)^p)$ on the positive-density event, by the coarse $p$-moment.

\paragraph{Metric freezing and comparison of the coarse backgrounds}
Let $J_t$ be the divergence minimizer for $m_t-1$, with the sign convention
$\Div J_t=m_t-1$. The logarithmic coefficient requires a quantitative comparison.
The following estimate suffices:
\begin{equation}\label{planar:eq:micro-map-flux}
 \E\fint|q+J_t|/b\lesssim_p (b/t)^{1/p}+t^{-1}.
\end{equation}
On the good event, put $d_t=\|m_t-1\|_\infty\lesssim b/t$ (choose the constant in this bound large enough for any fixed polynomial exceptional-event estimate needed here), and consider the
interpolation from $m_tdy$ to $dy$ with $x_s(y)=y-sq(y)$,
$v_s(x_s(y))=-q(y)$ and $\rho_s\le1+d_t$. Then
$\overline J=\int_0^1\rho_s v_sds$ has divergence $m_t-1$. Since
$Dh(J_t)$ is a gradient, $\fint Dh(J_t)\cdot\overline J=p\fint|J_t|^p$.
Integrate the Bregman divergence in $(s,x)$ against $\rho_s$:
\begin{align*}
 &\int_0^1\fint\rho_s[h(v_s)-h(J_t)-Dh(J_t)\cdot(v_s-J_t)]ds\\
 &\qquad=L^{-2}\OT_c(m_tdy,dy)+(p-1)\int_0^1\fint\rho_s|J_t|^pds
                    -p\fint|J_t|^p\\
 &\qquad\lesssim_p d_t\fint |J_t|^p.
\end{align*}
The last line uses the upper transport-to-flux comparison in
Section~\ref{planar:sec:histogram-refinement}. Uniform convexity bounds the
expected integral of $m_t|q(y)+J_t(x_s(y))|^p$ by $C_pd_tb^p$ (using a
deterministic upper bound for $d_t$ on the good event). To replace the
current at $x_s(y)$ by that at $y$, apply
\eqref{planar:eq:all-p-flux-gradient}, giving $\E\fint|\nabla J_t|^2\lesssim t^{-2}$.
Integration along the segments and Cauchy--Schwarz, with bounded
intermediate densities, give
\[
 \E\fint m_t(y)|J_t(x_s(y))-J_t(y)|dy\lesssim_p b/t.
\]
The line integral can be justified by mollifying $J_t$ and using the
compression bound to pass to the limit. This proves
\eqref{planar:eq:micro-map-flux}; the exceptional count events are handled as in
the coarse comparison. Interpolation with the uniform $p$-moments yields
\begin{equation}\label{planar:eq:micro-log-moment}
 \log t\left|\E\fint |q/b|^{p-2}-\E\fint|J_t/b|^{p-2}\right|=o(1).
\end{equation}
Replacing the second $b$ by $a=\sqrt{\log(L/t)/(2\pi)}$ changes the expression by $o(1)$ as well.

\paragraph{The quadratic potential estimate}
\label{planar:sec:micro-boundary-repair}
For the enlarged reference problem write $\eta=\nu-m_tdx$. With physical
wavevectors $k\in(2\pi/S)\mathbb{Z}^2$ and normalized Fourier coefficients,
\[
 \E|\widehat\eta(k)|^2\lesssim S^{-2}\min(1,t^2|k|^2),\qquad
 \E\|\eta\|_{\dot H^{-2}}^2\lesssim t^2(1+\log M).
\]
The first inequality is the conditional covariance of the centered
parent fluctuations (the identity of the proof of
\cref{lem:pla-repair}, with $\chi_{S^2}=1$); the second follows by
summation with multiplier $|k|^{-4}$. The logarithm arises from the range
$S^{-1}\lesssim |k|\lesssim t^{-1}$. For the potential bound use the
periodic quadratic optimizer $T(y)=y+d(y)$ in shortest metric lifts,
$\mathscr D=\fint m_t d^TAd$, $\ell_*=\|d\|_\infty$, and source potential
$u$ with mean zero and $\nabla u=-2Ad$. Lemma~\ref{lem:pla-potential}
(the deterministic Poisson test, proved in \cref{sub:pla-repair} by testing $\eta$ against the
solution $H_0$ of $-\Div(A^{-1}\nabla H_0)=u$ and Taylor expanding along the
optimal allocation) gives
\[
 \fint u^2\lesssim_A\|\eta\|_{\dot H^{-2}}^2
             +(\epsilon_t^2S^2+\ell_*^2)\mathscr D.
\]
On the optimal plan $v(T(y))=d(y)^TAd(y)-u(y)$, so
$S^{-2}\int v^2d\nu$ has the same bound, with a change of constant.
\paragraph{Decoupling the metric by a second coarse scale}
Take nested scales $t\asymp b^K$, $S=Mt$ with $M\asymp(\log t)^m$,
and let $J_S$ denote the divergence minimizer for $m_S-1$. In the original
large torus the centered refinement $m_t-m_S$ admits a current $W$ with
annealed $r$-moment $O_r((1+\log M)^{r/2})$, using the conditional kernel
estimates of Section~\ref{planar:sec:multiscale-block}. Choose $W$ linearly in the
source, so that $\E[W\mid\mathcal G_S]=0$. This is hypothesis (E1) of
\cref{lem:pla-decouple} with $\Lambda=\log M$. Hypothesis
(E2) is the energy bound $\E\fint|J_r|^p\lesssim b^p$ (the leading energy bounds of
Section~\ref{planar:sec:freezing}) with $\E[m_t\mid\mathcal G_S]=m_S$, (E3)
is $\E\fint|\nabla J_S|^2\lesssim S^{-2}$ from \eqref{planar:eq:all-p-flux-gradient}
(there are no frames or curvature on the torus), and (E4) is
\eqref{planar:eq:micro-map-flux} together with the BV Poincar\'e estimate of
Section~\ref{planar:sec:consolidated-primal}.
Parts (a) and (b) of the lemma (test with $J_S+W$, conditional Jensen for the
reverse expected energy inequality, Taylor's bound and uniform convexity) give the trial gap $C_p[b^{-2}(1+\log M)+b^{-p}(1+\log M)^{p/2}]$ in
units $b^p$, which for $p>2$ is at most $C_pb^{-2}(1+\log M)$ because $\log M\asymp\log b$, and hence
\begin{equation}\label{planar:eq:micro-decouple}
 \E\fint |(J_t-J_S)/b|^p\lesssim_p(1+\log M)/b^2 .
\end{equation}

\paragraph{Scales and application of the block lemma}\label{proof:planar-s6}\label{planar:sec:consolidation}\label{planar:sec:consolidated-reg}
The scales are those of \cref{sub:pla-partitions} for the flat torus (nested square grids, $\Ls=l=\log S\asymp\log b$); write $\langle f\rangle_B=|B|^{-1}\int_Bf$.
Given the enlarged counts $\mathcal G_S$ the block is rescaled to unit intensity, and returning to the original units changes bounds by uniform constants.
After rescaling, the enlarged block is the equal-weight block model of \cref{lem:pla-repair} with side $S$, mesh $t$, $M_0=M$, $\log S=l$ and $\varsigma=m$, for the $S^{-2}$-net of normalized shapes of condition number at most $\kappa_0=p-1$ (at most $(p-1)^{-1}$ in \cref{planar:sec:subquadratic}), with amplitude exponent $U=a(p-2)$ and the hierarchy $\mathrm H(U)$ (for $1<p<2$, $U=a\delta_p$); the density events of the block (regions of area comparable to $r^2$, $r\ge C_N\sqrt l$, have density error $O_N(\sqrt l/r)$ except with probability $O(S^{-N})$) are part of the lemma.
Its conclusions (a)--(d) give, with probability $1-O(S^{-N})$ uniformly on the net: in shortest metric lifts the displacement bound
\begin{equation}\label{planar:eq:consolidated-P}
 \|T_A-\operatorname{Id}\|_\infty\le P=C_Nl^{5/2}
\end{equation}
and the Lipschitz bounds $\operatorname{Lip}(u),\operatorname{Lip}(v)\lesssim P$, $\|u\|_\infty+\|v\|_\infty\lesssim SP$ for the periodic dual potentials; repaired box plans of maximal displacement $D_{\rm rep}\le l^{C_1}$ whose extra energy $\Xi_{\rm rep}$ has expectation tending to zero; localized dual pairs vanishing within $w$ of the boundary, with Lipschitz bounds $l^{C_1}$ and loss $\Xi_{\rm dual}$ of expectation $o(l^{-U})$; and the within-parent plan of displacement $O_N(l^{3/2})$.
The common majorants permit random selection of a normalized matrix from the net, and for a metric measurable with respect to the enlarged counts homogeneity and the conditional estimates allow multiplication by its scalar amplitude using the moment bound.
The reserve displacement and localized Lipschitz constants, even after multiplication by $H_0^{p-2}$, are polylogarithmic; the exponents $a$, $d$ and the radii $D$ and $R=C_p(b^{p-2}L_*)^{1/(p-1)}$ are chosen in the proof of \cref{lem:pla-compare} so that $D\ll b$, $D\ll w$ and, for large $b$, $D\ll R\ll b\ll w\ll S$, and all endpoint and metric-freezing errors for $D$ remain $o(1)$ since they carry a strictly negative power of $b$ times fixed logarithmic powers.

\paragraph{Primal transfer and rare-block fallback}
\label{planar:sec:consolidated-primal}
Let $j=q/b$, $j_B=\langle j\rangle_B$ (the background $z^Q_B$ of \cref{lem:pla-decouple}), and $j'_B=-\langle J_S\rangle_B/b$ with the sign of Section~\ref{planar:sec:microscopic-transport} (the background $z_B$). The BV bound and the map--flux and refinement comparisons give
\begin{align*}
 \E\fint|j-j_{B(y)}|&\lesssim M/b,\\
 \E\fint|j-j'_{B(y)}|&\lesssim (b/t)^{1/p}+t^{-1}+[(1+\log M)/b^2]^{1/p}+b^{-1}.
\end{align*}
The first is BV Poincar\'e on the squares of side $S=Mt$ with \eqref{planar:eq:coarse-bv-rate}; the second follows from \eqref{planar:eq:micro-map-flux} and \eqref{planar:eq:micro-decouple} by Lemma~\ref{lem:pla-decouple}(c). All three fields have bounded annealed $p$-moments.

The primal and dual transfer is \cref{lem:pla-compare} for $X=\T_L^2$ with equal weights (its proof consists of: the primal comparison with the reference matrix $A(j'_B)$ rounded to the net, the repaired short box plans, the rare-block fallback with the within-parent allocation (displacement at most $Ct$, $0\le k(y,z)\le C_pt[(|q(y)|+t)^{p-1}+(|q(z)|+t)^{p-1}]$ and the bound $C_pb^{2-p}t(b+t)^{p-1}\mathbb P_{\rm mass}(\text{bad block})^{1/p}$), and, for the dual with $A(j_B)$, the localized pairs of \cref{lem:pla-repair}(c) patched across blocks, the decrements at the radii $D$ and $R=C_p(b^{p-2}L_*)^{1/(p-1)}$, and the stability estimate $|\mathcal Q(A_1)-\mathcal Q(A_2)|\le C_p\|A_1-A_2\|\mathcal Q(I)$).
Its hypotheses are verified for the flat torus as follows.
(N1): the coarse map $S_t$ with its inverse and potential $\psi$, $k\ge0$, $k(y,y)=0$, \eqref{planar:eq:micro-residual-cost}--\eqref{planar:eq:micro-exact-excess}, and $\E[\nu_L\mid\mathcal G_t]=m_tdy$.
(N2): (a) the $p$-moment bounds just stated; (b) and (c) the two displays above (polynomially small in $b$, since $t\asymp b^K$ and $M\asymp(\log t)^m$); (d) is void for $p>2$.
(N3), in the Bregman form of the statement: the cost increment against its first-order term is the Bregman increment $D_{e_p}(Q(y),Q(y)+v)$ by definition, so no Taylor step to $d^TA(j)d$ is needed; the remaining error is the $\mathcal F_t$-measurable endpoint error given by the potential-increment display in the proof of \eqref{planar:eq:micro-endpoint-error}, namely the bound for $|\psi(y+d)-\psi(y)-g(y)\cdot d|$ of normalized expected size $D^{1+\theta}b^{1-\theta}t^{-\theta}$ (not the quadratic-form estimate that follows it), together with the change of shortest lift, $O(Db^2/L)$; there is no other geometry on the torus.
(N4): \eqref{planar:eq:micro-long-coercive}, whose proof applies at every radius $D\le r\le L/8$, in particular at $R$, with the exceptional sets $\mathcal B_r\cup\{|q|\ge L/4\}$ of expected fraction $O(t^{-2}+(b/L)^p)$ by \eqref{planar:eq:micro-bad-volume}.
(N5): Lemma~\ref{lem:pla-repair} for equal weights, applied in the preceding subsubsections with $\kappa_0=p-1$, $U=a(p-2)$ and the hierarchy $\mathrm H(U)$.
(N6): there is no seam; the failure probability of the block event is $O(S^{-N})$ given the enlarged count, and the global coarse count failure is controlled separately by the polynomial-in-$L$ diameter bound; patching of localized duals vanishing within $w$ of the boundary of the squares of the torus is trivial.

\paragraph{From the Gaussian histogram to the coarse map}
\label{planar:sec:sub-map}
Take $b=b_L$, $t\asymp b^K$ with $K$ a sufficiently large fixed
number depending on $p$. Write $a^2=\log(L/t)/(2\pi)$, so
$a/b=1+O(b^{-2}\log b)$. The count coupling and the transport--flux
comparison give \eqref{planar:eq:coarse-gaussian-precision} for $p>1$:
both estimates for the energies used only the $L^p$ norm and a linear
feasible current. For the normalized iid and Gaussian currents,
weighted convexity changes the exponent $1/p$ in
\eqref{planar:eq:coarse-current-coupling} to $1/2$. Indeed the normalized
trial gap is $O(t^{-1}+L^{-c_p})$, and the trial and optimizer have
bounded $p$-moments. The bound also applies with parent side $S=Mt$.

We record the comparison for $j=q/b$, where $q$ is the exact coarse
reverse displacement. On the good count event and with the interpolation
of \eqref{planar:eq:micro-map-flux}, weighted convexity gives
\[
 \E\int_0^1\fint m_t\,|q(y)+J_t(x_s(y))|/b\,dy\,ds
       \lesssim (b/t)^{1/2}
\]
with the good-event indicator understood. Here the integrated $p$-moments
of the velocities and the current (evaluated under bounded compression)
are $O(b^p)$. To move the current from $x_s(y)$ to $y$, restrict first
to $|q|\le bV$. Integrating the Sobolev gradient along the segments,
using bounded compression and $\E\fint|\nabla J_t|^2\lesssim t^{-2}$,
costs at most $CV/t$ after normalization. Mollification justifies the
segment calculation. On the complementary set H\"older and the moment
bounds cost $CV^{-(p-1)}$, since its probability is $O(V^{-p})$.
Choosing $V=t^{1/p}$ gives a polynomial rate with exponent growing
linearly in $K$ in units of $b$. The exceptional count event costs
an arbitrarily high inverse power of $L$ by the deterministic
diameter bound and currents of polynomially bounded energy.

It follows that $j$ can be coupled to the negative of the normalized
Gaussian histogram current at annealed $L^1$ distance $O(b^{-A})$
for any prescribed fixed $A$, taking $K$ sufficiently large; here
the Gaussian current uses the same units $b$. The deterministic
ratio $a/b$ is handled by rescaling both the ball estimate and the
coupled limiting field. Thus, reducing $g>d$ if necessary, for $j$
and for the normalized $t$- and $S$-histogram currents,
\begin{align}
 \mathbb P(|j|\le h)&\le C(h^\gamma+b^{-g}),\qquad
 \E\fint w_b(j)^{1+\eta}\le C, \label{planar:eq:sub-map-tail}\\
 \|j-X_1\|_1&\le C b^{-c}\quad\text{in a coupling}
 \label{planar:eq:sub-map-rate}
\end{align}
for some $\eta,c>0$. Reflection of $X_1$ leaves its law invariant.
For example transfer the ball estimate by increasing the radius by
$b^{-1}$ and applying Markov to the coupling error. Integration of
the ball estimate gives, for $b^{-1}\le a_0\le1$,
\begin{equation}\label{planar:eq:sub-map-trunc}
 \E\fint w_b(j)\mathbf1_{|j|\le a_0}
 \le C(a_0^{\gamma-d}+b^{d-g}).
\end{equation}
The good-event factors $m_t$ may be inserted at bounded cost.

We will freeze at $z_B=-\langle J_S\rangle_B/b$ in the enlarged blocks.
In the normalized annealed measure,
\begin{equation}\label{planar:eq:sub-block-close}
 \E\fint |j-z_{B(y)}|\le C b^{-c}(1+\log b)^C .
\end{equation}
This is \cref{lem:pla-decouple}(c) (with $\Lambda=\log M$): the conditionally centered
linear increment $W$ of Section~\ref{planar:sec:consolidation} has $L^p$ norm
$O(\sqrt{1+\log M})$, the normalized trial gap of $J_S+W$ is
$O((\sqrt{1+\log M}/b)^p)$, weighted convexity bounds the normalized
$L^p$ distance to the minimizer by its square root, and Poincar\'e on each $S$-square with the
$L^2$ bound on $\nabla J_S$ gives
$\|(J_S-\langle J_S\rangle_B)/b\|_2\lesssim b^{-1}$.
With the map comparison this gives \eqref{planar:eq:sub-block-close}.

\paragraph{Microscopic transport in the singular Hessian metric}
\label{planar:sec:sub-micro}
We verify the hypotheses (N1)--(N6) of \cref{lem:pla-compare} and (V1)--(V3) of \cref{prop:pla-eval} on the flat torus for $1<p<2$; the resulting formula \eqref{planar:eq:sub-response} is derived in \cref{sub:pla-torus-subquad}.
The exact subtraction \eqref{planar:eq:micro-exact-excess} and the BV estimate
in \cref{planar:sec:coarse-bv} already hold for $1<p<2$. For each
$D$ bounded by a fixed power of $l=\log S\asymp\log b$, the linear
potential error on $|z-y|\le D$ can be charged to both endpoints with
total normalized expected cost $o(1)$. Indeed
$|Dh(q')-Dh(q)|\le C|q'-q|^{p-1}$, so the mollification proof in
\eqref{planar:eq:micro-endpoint-error} gives the bound
$C b^d D(D/t)^{p-1}$. Choose $K$ also so that $K(p-1)>d$.
Possible changes of shortest lift contribute
$O(Db^2/L)$ by the displacement $p$-moment as there. Consequently,
away from those endpoint errors the normalized residual on short edges
is $b^dD_h(q,z-y)$. The global upper bound $Cw_b(j)(1+|z-y|^2)$
(see \eqref{planar:eq:sub-bregman}), the Taylor expansion on active annuli and the
integration of the endpoint errors over plans depending on the atoms
(compare \eqref{planar:eq:micro-endpoint-integral}) are part of Lemma~\ref{lem:pla-compare}.

The remaining steps are \cref{lem:pla-compare} for $X=\T_L^2$, equal weights and $1<p<2$ with the activity thresholds $\delta_0=l^{-a}$, $H_0=l^a$ (any $a$ with $a\min(\gamma-d,d)>6$, as required by \cref{lem:pla-compare}) and the frozen matrix $A(z_B)$ on active blocks and zero elsewhere.
Its hypotheses are verified for the flat torus as follows.
(N1): as for $p>2$, valid for $1<p<2$ by the first paragraph of this section.
(N2): (a) the $p$-moment bounds; (b) \eqref{planar:eq:sub-block-close}, which is Lemma~\ref{lem:pla-decouple}(c), with (E1)--(E3) as for $p>2$ and (E4) given by the map comparison of this subsubsection and the BV Poincar\'e estimate $\E\fint|j-j_B|\lesssim M/b$ of the primal-transfer subsubsection (valid for $1<p<\infty$); (c) that BV Poincar\'e estimate; (d) \eqref{planar:eq:sub-map-tail}.
(N3): the preceding paragraph (the singular H\"older bound $|Dh(q')-Dh(q)|\le C|q'-q|^{p-1}$ and the change of lift).
(N4): the singular contact bound below.
(N5): Lemma~\ref{lem:pla-repair} with shape condition number $(p-1)^{-1}$, the hierarchy of Section~\ref{planar:sec:consolidation} with amplitude exponent $U=ad$ in place of $a(p-2)$, and part~(d) of that lemma, the plan inside each individual parent moving points at most $D_0=C_Nl^{3/2}$ on a block event of probability $1-O(S^{-N})$, uniformly given a good enlarged count.
(N6): as for $p>2$; the rare-block fallback uses only $p>1$.
In particular the inactive-block estimate used in the proof of the lemma (layer-cake formula with \eqref{planar:eq:sub-map-trunc}, the bound $CH_0^{-d}$ for large $|j|$, and H\"older on the disagreement set with \eqref{planar:eq:sub-map-tail} and \eqref{planar:eq:sub-block-close}) reads
\begin{equation}\label{planar:eq:sub-inactive}
 (1+D_0^2)\,\E\fint w_b(j)\mathbf1_{\{B\ {\rm inactive}\}}=o(1),
\end{equation}
where $D_0$ is fixed before choosing $a$.

\emph{Verification of (N4) for $1<p<2$ (the singular contact bound).}
For long edges let $u_0=d_{\T_L}(y,z)\ge D$. Apply the contact argument
of \eqref{planar:eq:micro-long-coercive} at dyadic radii $D,2D,\ldots$
up to $L$, choosing a radius between $u_0/8$ and $u_0$ (for the
first interval use $D$). Radii may be stopped at $L/8$ to keep a
single chart for the test increments; the chosen radius is still
comparable to $u_0$, since $u_0\le L/\sqrt2$. Off the union of the
contact exceptional sets and $|q|\ge L/4$, the four-point inequality
now gives
\begin{equation}\label{planar:eq:sub-long}
 b^d k(y,z)\ge c\frac{b^d u_0^2}{(|q(y)|+u_0)^d}.
\end{equation}
Indeed the mixed Hessian has positive pairing for the two nearly
parallel vectors by its fixed condition number. Along the integration
segment the norm of its argument is at most $C(|q|+|v-q|)$ in the
lifts of the contact proof. The one-dimensional singularity is
integrable since $d<1$ (equivalently regularize the power first in
the four-point difference). The function $x/(|q|+x)^d$ is increasing
and $|v-q|\ge u_0$. These facts give \eqref{planar:eq:sub-long}.
The excluded sources have expected volume fraction
$O(t^{-2}\log L+(b/L)^p)$ by \eqref{planar:eq:micro-bad-volume}.
Together with the radii and exceptional sets above, this gives (N4) with dyadic radii, the total exceptional volume being $O((1+\log L)(t^{-2}+L^{-c}))$.
Lemma~\ref{lem:pla-compare} therefore gives
\[
 b^d(F_p-C_p(t))=L^{-2}\E\sum_B\OT_{c_{A_B}^{\rm per}}
                         (m_tdy|_B,\nu_L|_B)+o(1),
\]
where a zero matrix costs zero.

\paragraph{BV estimate for the coarse map}\label{proof:planar-s9}
\label{planar:sec:coarse-bv}

Let $V=L^2$, let $m\ge0$ on $\T_L^2$ satisfy $\int m=V$, and let $S$
transport $m\,dy$ optimally to $dy$ for the periodic $p$-power cost,
$1<p<\infty$. The map $S$ is prescribed $m\,dy$-almost everywhere.
There is a periodic displacement $q\in BV(\T_L^2;\R^2)$ extending its
shortest displacement $y-S(y)$ from the occupied set. Define
\[
 H_m=\fint_{\T_L^2}(\sqrt m-1)^2\,dy,\qquad
 \Phi(t)=\sqrt{1+t^2}-1 .
\]
For this representative, with $Dq=\nabla q\,dy+D^s q$ and Frobenius
matrix norm, one has the deterministic estimates
\begin{align}
 \fint\Phi(|\nabla q|)\,dy+V^{-1}|D^sq|(\T_L^2)
       &\le C_p H_m, \label{planar:eq:coarse-bv-area}\\
 V^{-1}|Dq|(\T_L^2)&\le C_p\sqrt{H_m}. \label{planar:eq:coarse-bv}
\end{align}
The constants are independent of the period and of both the upper
and the lower bounds of the density. The construction selects the
values on empty cells by compactness.

\begin{proof}
For $0<\epsilon<1$ regularize the cost on the cover and the source by
\[
 h(z)=(\epsilon^2+|z|^2)^{p/2}-\epsilon^p,\qquad
 n=(1-\epsilon)m+\epsilon .
\]
The cost on the torus is the minimum of $h$ over the lifts.
The Hessian is positive definite. The ratio of the radial eigenvalue to
the tangential one is $1+(p-2)|z|^2/(\epsilon^2+|z|^2)$, so its condition
number is at most $\Lambda_p=\max(p-1,(p-1)^{-1})$.

\emph{The lift and its derivative.}
Choose conjugate Kantorovich potentials and denote the source potential by
$\psi$. On the cover it is the infimum of translates of $h$ minus target
potential values. The minimizing lifts are shortest by radial monotonicity.
Locally it suffices to keep branches with bounded displacement, so
$\psi$ is Lipschitz and semiconcave with a constant $C=C_{\epsilon,L,p}$.
At a differentiability point all touching branches have the same gradient.
Strict convexity makes their displacement unique, including the choice
of lift. Thus $q_\epsilon=F(\nabla\psi)$, $F=(Dh)^{-1}$, is periodic
and bounded by $L/\sqrt2$. Write $S_\epsilon(y)=y-q_\epsilon(y)$ on
the cover, and interpret $DS_\epsilon=I\,dy-Dq_\epsilon$ as a periodic
measure. Applying the same differentiability argument to the reverse
potential gives essential injectivity modulo the period.

At almost every point Alexandrov's theorem gives the Hessian $D^2_A\psi$.
At such a point $H=D^2h(q_\epsilon)$ dominates $D^2_A\psi$ by upper
contact. The density $M$ of $DS_\epsilon$ is
\[
 M=I-H^{-1}D^2_A\psi,\qquad
 H^{1/2}MH^{-1/2}=I-H^{-1/2}D^2_A\psi H^{-1/2}\ge0 .
\]
The density formula follows by approximate differentiation since $F$ is
smooth. The BV property also follows from semiconcavity and composition,
or directly from the mollification below. The area formula gives
$\det M=n$ almost everywhere. Indeed restrict the approximately
differentiable map to its countably many Lipschitz pieces on a
full-measure injectivity set. The pushforward identity gives
$|S_\epsilon(E)|=\int_E n$ for every measurable subset of this set,
and the area formula gives $|S_\epsilon(E)|=\int_E|\det M|$ in torus
charts. The sign follows from the displayed similarity. Since $n>0$,
the injectivity set has full Lebesgue measure.

\emph{The singular part.}
We show the measure inequality
\begin{equation}\label{planar:eq:coarse-sing-trace}
 |D^s S_\epsilon|\le \sqrt{\Lambda_p}\,\operatorname{tr}D^s S_\epsilon .
\end{equation}
Mollify $\psi$ periodically to $\psi_\delta$ and put
$S_\delta(y)=y-F(\nabla\psi_\delta(y))$ with $\epsilon$ fixed.
Set $B=DF(\nabla\psi_\delta)>0$ and $P=CI-D^2\psi_\delta\ge0$.
Since $\operatorname{cond} B\le\Lambda_p$,
\[
 |BP|\le\sqrt{\Lambda_p}\operatorname{tr}(BP).
\]
Indeed $BP$ is similar via $B^{1/2}$ to the symmetric nonnegative
matrix $B^{1/2}PB^{1/2}$. Its Frobenius norm is bounded by the latter
matrix's trace times the condition number of $B^{1/2}$. Now
$DS_\delta=I-CB+BP$, where $I-CB$ is bounded at this fixed $\epsilon,L$
because $\nabla\psi_\delta$ is bounded. Consequently
$|DS_\delta|\le \sqrt{\Lambda_p}\operatorname{tr}DS_\delta+C_{\epsilon,L,p}$
pointwise. The trace integrates to $2V$. The lifts converge in local
$L^1$ since $\nabla\psi_\delta\to\nabla\psi$ almost everywhere.
Total variation is lower semicontinuous against nonnegative continuous
tests and the traces converge as measures. Taking the singular part of
the resulting measure inequality proves \eqref{planar:eq:coarse-sing-trace}.
In particular the singular trace is nonnegative, and its coefficient
in \eqref{planar:eq:coarse-sing-trace} is uniform in the regularizations.

\emph{The trace identity and coercivity.}
Let $\lambda_1,\lambda_2$ be the eigenvalues of $M$. Their product is
$n$ and they are positive. Periodicity gives the exact accounting
\begin{equation}\label{planar:eq:coarse-deficit}
 \int(\sqrt{\lambda_1}-\sqrt{\lambda_2})^2\,dy
 +(\operatorname{tr}D^sS_\epsilon)(\T_L^2)
 =\int(\sqrt n-1)^2\,dy.
\end{equation}
Indeed the first integrand is $\operatorname{tr}M-2\sqrt n$,
the full trace has mass $2V$, and $\int n=V$.
Similarity by $H^{1/2}$ yields
$|I-M|\le\sqrt{2\Lambda_p}\max_i|\lambda_i-1|$.
For $\lambda\ge0$, $\Phi(|\lambda-1|)\le C(\sqrt\lambda-1)^2$,
as is seen separately for $|\lambda-1|\le1$ and $\lambda>2$.
Also $\Phi(at)\le\max(a,a^2)\Phi(t)$ for $a>0$. Since $n^{1/4}$
lies between $\sqrt{\lambda_1}$ and $\sqrt{\lambda_2}$, we obtain
\[
 \Phi(|I-M|)\le C_p\big[
  (\sqrt{\lambda_1}-\sqrt{\lambda_2})^2+(\sqrt n-1)^2\big].
\]
Together with \eqref{planar:eq:coarse-sing-trace} and \eqref{planar:eq:coarse-deficit}
this proves \eqref{planar:eq:coarse-bv-area} for $q_\epsilon,n$.
The identity $t=\sqrt{\Phi(t)^2+2\Phi(t)}$ and Cauchy--Schwarz give
the bound $C_p(\sqrt{H_n}+H_n)$ for normalized total variation. Since
$H_n=2(1-\fint\sqrt n)\le2$, this implies \eqref{planar:eq:coarse-bv}.

\emph{Passage to the power cost and the histogram.}
At fixed $L$, BV compactness and the shortest-lift bound give a
subsequence $q_\epsilon\to q$ in $L^1(dy)$ and almost everywhere.
Since $n\to m$ in $L^1$, bounded continuous tests give convergence of
the transport plans to $(y,y-q(y))_\#(m\,dy)$ modulo the period.
The costs converge uniformly on the torus product. The limit plan is
optimal by compact-space stability (alternatively, the normalized
conjugate potentials are uniformly Lipschitz and pass to a dual pair
with equality on the limit plan). The power cost has a unique optimal
lift $m\,dy$-almost everywhere by the same first-derivative contact
argument with $h(z)=|z|^p$. Thus $q$ extends the desired displacement.
Moreover $H_n\to H_m$, since
$\|\sqrt n-\sqrt m\|_2^2\le\|n-m\|_1$. The left side of
\eqref{planar:eq:coarse-bv-area}, multiplied by $V$, equals the total variation
of the joint measure $(dy,Dq)$ minus $V$, with the Euclidean product
norm. Its lower semicontinuity proves both estimates.
\end{proof}

\subparagraph{Histogram rate.}
For the iid histogram of side $R$ with $L/R\in\mathbb N$,
$m_B=R^{-2}\operatorname{Bin}(L^2,R^2/L^2)$ in distribution. Hence
$\E H_m\le\E\fint(m-1)^2=(1-R^2/L^2)/R^2$. The finite set of possible
count vectors allows one fixed choice of extension for each vector.
In particular,
\begin{equation}\label{planar:eq:coarse-bv-rate}
 V^{-1}\E|Dq|(\T_L^2)\le C_p/R,\qquad
 V^{-1}\E|D^s q|(\T_L^2)\le C_p/R^2 .
\end{equation}

\subsubsection{Closed surfaces}\label{sub:pla-surf}\label{proof:surfaces-s5}

Let $(M,g)$ be a smooth closed surface of area one. The deterministic
estimates below concern the optimal reverse map from a uniformly positive
histogram to area. They will be used for both mark laws after applying
the density concentration of \cref{sub:pla-conditional}.
\subparagraph{Covariant BV estimate on the good count event.}
Write $q(y)=-\log_y S(y)$ and denote normalized area by $\fint$. Then
\begin{equation}\label{surfaces:eq:bv}
 \fint\Phi(|\nabla q|)+|M_L|^{-1}|D^sq|(M_L)
 \lesssim_{p,M} \fint \bigl[(\sqrt m-1)^2+|q|^2/L^2\bigr],
 \qquad \Phi(v)=\sqrt{1+v^2}-1.
\end{equation}
Here $Dq=\nabla q\,dA+D^sq$ is the covariant BV derivative.
First regularize the radial power as in the torus proof \cref{planar:sec:coarse-bv} and approximate
$m$ by positive smooth densities $m_\varepsilon$ with the same upper and
lower bounds. The midpoint swap of \cref{sub:pla-surf-coarse} has a strict margin
of order $d^p$ for a jump of length $d$. At fixed $L$ this margin is
uniform for $d$ above any fixed positive threshold. Uniform approximation
of the cost on the diameter range preserves the margin there. The
positive lower density bound and the upper cost bound from the linear
density trial therefore give uniformly short regularized contacts for
small $\varepsilon$.

Set $\epsilon(y)=|q(y)|^2/L^2$ in the scaled metric. After parallel
transport, the approximate differential of $S(y)=\exp_y(-q(y))$ is
$\mathsf A-\mathsf B\nabla q$. The Jacobi matrices $\mathsf A,\mathsf B$
of the base and velocity variations both equal $I+O_M(\epsilon(y))$.
For fixed target, differentiating the logarithm gives
$\mathsf B^{-1}\mathsf A$. Upper contact of the potential with the
cost to the fixed target therefore gives nonnegativity of
$H^{1/2}(\mathsf B^{-1}\mathsf A-\nabla q)H^{-1/2}$, where
$H=D^2h(q)$ is the fiber cost Hessian. Indeed the contact inequality
compares the Hessian of the potential with that of the fixed-target
cost. Their difference is $H(\mathsf B^{-1}\mathsf A-\nabla q)$,
since the base-derivative terms of the fiber gradient cancel at
contact.

The regularized potential is semiconcave in charts by upper contact with
the smoothly bounded short branches. At fixed regularization, express
$q$ as the smooth fiber inverse of its gradient. Mollify the potential
in each chart and write its Hessian as a fixed scalar upper bound minus
a nonnegative matrix. The latter contribution to $-Dq$ is a product of
the positive inverse fiber Hessian and that nonnegative matrix. Its norm
is bounded by its trace times the square root of the fiber condition
number, by similarity in an orthonormal frame. The other terms are
locally bounded at fixed regularization, including the metric derivative
terms. Lower semicontinuity gives $|D^sq|\le C_p\tr(-D^sq)$ as measures.

The inverse contact determines the original point uniquely almost
everywhere, since both densities are positive and the strictly increasing
radial derivative determines each short contact. The BV map is
approximately differentiable almost everywhere, so its restriction to a
full area set decomposes into countably many Lipschitz pieces.
For a measurable subset $U$ of such a piece, essential injectivity and
$S_\#(m_\varepsilon dA)=dA$ give $|S(U)|=\int_U m_\varepsilon\,dA$.
The area formula and positivity of the contact matrix then give
$\det DS=m_\varepsilon$ almost everywhere. Dividing by $\det\mathsf B$
gives the claimed contact determinant.

Let $\lambda_1,\lambda_2$ be the eigenvalues of
$\mathsf B^{-1}\mathsf A-\nabla q$. The full trace of $Dq$ integrates
to zero by the divergence theorem. Therefore
\begin{align*}
 \int (\sqrt{\lambda_1}-\sqrt{\lambda_2})^2+\tr(-D^sq)(M_L)
 &=\int\bigl[\tr(\mathsf B^{-1}\mathsf A)
                -2\sqrt{m_\varepsilon/\det\mathsf B}\bigr]\\
 &\le \int\bigl[(\sqrt{m_\varepsilon}-1)^2+C\epsilon\bigr].
\end{align*}
For the inequality use the Jacobi bounds and $m_\varepsilon\in[1/2,2]$.
To estimate $\nabla q$, first subtract $I$ from the contact matrix.
Similarity bounds the resulting norm by $C_p\max_i|\lambda_i-1|$.
The geometric mean of the two square roots lies between them and equals
$(m_\varepsilon/\det\mathsf B)^{1/4}$. Hence the squared deviations
of the two square roots from one are bounded by a constant times their
squared difference plus $(\sqrt{m_\varepsilon}-1)^2+\epsilon$.
Use $\Phi(|a-1|)\lesssim(\sqrt a-1)^2$ for $a\ge0$.
The difference $\mathsf B^{-1}\mathsf A-I=O(\epsilon)$ contributes at
most $C\epsilon$ to the area functional. Together with the singular
trace bound this gives \eqref{surfaces:eq:bv} at the regularized level. BV compactness and stability of
the plans identify the limit as the short optimal $q$. Apply lower
semicontinuity to the variation of the joint measure $(dA,Dq)$, and
pass to the limit on the right. In normalized expectation its curvature
term is negligible by the $p$-moment and diameter bound, also for $p<2$.

For $D$ below a fixed fraction of the injectivity radius, \eqref{surfaces:eq:bv}
controls the spatial integral of the averaged increment appearing in
the next paragraph. Write $y'=\exp_y(v)$ and majorize normalized volume
on $B_D(y)$ by $CD^{-2}dv_y$ on $|v|\le D$. Integrate $\nabla q$ along
the geodesic with parallel transport and use convexity of $\Phi$.
Liouville measure $dA(y)\,dv_y$ is invariant under the geodesic flow.
Since the flow preserves $|v|$, integration in $(y,v)$ and in time
bounds the averaged increment by $C\fint\Phi(|\nabla q|)$ for smooth $q$.
For a BV section, chart convolution and a partition of unity give smooth
approximation with convergence of the area functional in \eqref{surfaces:eq:bv}.
The derivatives of the partition contribute vanishing $L^1$ errors
since the overlapping local approximations converge to the same section.
Fatou then gives the estimate with $|D^s q|$ included. Applying the same
argument to linear variation gives an annealed mean increment of order
$D/t$, up to a polynomially small error in $L$.

\subparagraph{Long-edge contact bound given the coarse displacement control.}
Use the physical metric on $M_L=(M,L^2g)$ and write $c=d_{M_L}^p$.
Let $S$ and $\psi$ be the coarse inverse map and target potential.
At a coarse contact $y$, with $x=S(y)$, put
\[
 k(y,z)=c(x,z)-c(x,y)-\psi(z)+\psi(y).
\]
Suppose $\sup_y|q(y)|/L=o(1)$ and at $y$ the estimate
\[
 \fint_{B_D(y)}\Phi\left(
  \frac{|q(y')-\mathsf P_{y\to y'}q(y)|}{D}\right)dA(y')\le\eta,
 \qquad \Phi(v)=\sqrt{1+v^2}-1,
\]
holds, where $\mathsf P$ is parallel transport along the short geodesic.
For sufficiently small fixed $D/L$ and $\eta$, and all $u=d(y,z)\ge D$,
\begin{equation}\label{surfaces:eq:long}
 k(y,z)\ge c_{p,M} D u (|q(y)|+u)^{p-2}.
\end{equation}
Both small constants can depend on $p,M$. Indeed, coarse duality at any
second contact $(x',y')=(S(y'),y')$ gives
\begin{equation}\label{surfaces:eq:four}
 k(y,z)\ge c(x,z)-c(x',z)+c(x',y')-c(x,y').
\end{equation}
Use normal coordinates at $x$ on a ball of radius $c_0L$. The small
constants below are chosen after fixing $c_0$. If $h$ is the coordinate
increment from $y$ to $y'$, and $q(y')$ differs from parallel transport
of $q(y)$ by at most $\varepsilon D$, the coordinate increment $e$ from
$x$ to $x'$ satisfies $|e-h|\le C(\varepsilon+c_0^2)D$. This follows by
differentiating the map $y'\mapsto\exp_{y'}(-\mathsf P_{y\to y'}q(y))$
in the short ball. The derivative in coordinates is $I+O(c_0^2)$ by
the base-point Jacobi estimate and the connection bound $O(c_0/L)$.
Perturbing the velocity by $\varepsilon D$ changes the image by
$O(\varepsilon D)$. By the assumed average and Markov's inequality, $h$
can be chosen in any prescribed ball of radius $\varepsilon D$ centered
at a vector of length $D/4$. That ball has a fixed positive area fraction
of $B_D(y)$, while the bad fraction is at most
$\eta/\Phi(\varepsilon)$.

If $z$ is within a smaller fixed fraction of $c_0L$ of $y$, choose $h$
nearly parallel to the coordinate vector from $y$ to $z$, so that $e$
and $d_1=z-y'$ are nearly parallel, with $|e|\asymp D$, $|d_1|\asymp u$.
For all coordinate pairs $v,w$ in the ball,
\[
 -D_{vw}^2d(v,w)^p=D^2|w-v|^p+O(c_0^2)|w-v|^{p-2}
 \quad (v\ne w).
\]
To check the relative error, rescale the chart to radius one. Its metric
is $C^k$-close to the Euclidean metric by $O(c_0^2)$ for fixed $k$.
The inverse exponential map gives the same $C^2$ estimate for half the
squared distance on a smaller ball. Its first derivatives vanish on
the diagonal, so the corresponding gradient errors are
$O(c_0^2)|w-v|$. Differentiating the power of the squared distance gives
the displayed estimate. For $p<2$ the same derivation with the radial
regularization $(\epsilon^2+d^2)^{p/2}$ gives the estimate with weight
$(\epsilon^2+|w-v|^2)^{(p-2)/2}$ and uniform condition number.
The two-variable integral in \eqref{surfaces:eq:four} of this mixed derivative
is bounded below by $c_p D u$ times the segment integral of
$|y'-\xi e+s d_1|^{p-2}$, where $x$ is the coordinate origin.
For $p<2$ bound the segment norm above by $C(|q(y)|+u)$ and pass to the
limit in the regularized four-point expression. For $p\ge2$ either
$|q(y)|\gg u$, so the norm stays comparable to $|q(y)|$, or projecting
on $d_1$ gives a subinterval of fixed relative length with norm
at least $c u$. This gives \eqref{surfaces:eq:long} in the local case.

If $z$ is farther away, take $h$ near $D/4$ times the initial direction
of a chosen shortest geodesic from $x$ to $z$. The contact $x'$ is then
within $C(\varepsilon+c_0^2)D$ of the point at distance $D/4$ on that
geodesic. The first two terms in \eqref{surfaces:eq:four} are at least
$c_p D u^{p-1}$ by the triangle inequality and the mean-value formula.
The last two terms cost at most $C_pD(|q(y)|+D)^{p-1}$. Choose the cap
on $D/L$ small compared with the lower bound on $u/L$ in this case,
and take $\sup |q|/L$ sufficiently small. The near-contact cost is then
absorbed. This proves \eqref{surfaces:eq:long} without using derivatives at the
cut locus. For $p<2$ one can take dyadic radii up to that fixed cap,
so that for each $u$ the chosen $D$ is comparable to $u$ and the loss
in the exceptional set is only logarithmic.

\subparagraph{Geometry errors on short edges.}
Let $d=d(y,z)\le D$ with $D$ a fixed power of $\log b_n$, and write
$v=\log_y z$. Within a good block the power-cost Taylor expression
in tangent coordinates is $D_h(q(y),v)=h(q+v)-h(q)-Dh(q)\cdot v$.
Its difference from $c(S(y),z)-c(S(y),y)-Dh(q)\cdot v$ is bounded by
\[
 C\frac{d^2}{L^2}(|q|+d)^p .
\]
Indeed the relative Hessian estimate used above also holds for the
target Hessian in normal coordinates at $y$, with the chart radius
comparable to $|q|+d$. Its error is bounded by
$C(|q|+d)^2 L^{-2}|q+s v|^{p-2}$. The integral along the segment is
at most $C_p(|q|+d)^{p-2}$, including for $1<p<2$. In the latter case,
if $|q|\le2d$ project on the segment direction and use $p-2>-1$, and
if $|q|>2d$ use pointwise comparability. The regularized cost gives the
same limiting inequality. Consequently the expected normalized
geometry error is $O(D^2 b_n^2/L^2)$ in units $b_n^{p-2}$. Replacing
$v$ by the coordinate increment on an area chart adds a Taylor error
$O(D^2/L)|Dh(q)|$ at first order, and a relative $O(S/L)$ error when
the short displacement is measured in the block's frozen metric.
The expectation of the first error in the same units is $O(D^2 b_n/L)$.

In the potential term use even mollifiers in the original fixed charts,
rescaled to length $D$ in $M_L$. The linear Taylor term cancels under
the even mollifier. The local mean increments of the coordinate
gradient $Dh(q)=\nabla\psi$ are bounded by the intrinsic mean increments
from \eqref{surfaces:eq:bv}, with an added $O(D/L)|Dh(q)|$ for variation of the
frame. For $p>2$, interpolate the $L^1$ bound $O(D/t)$ on the
increments of $q$ with its $L^p$ bound, as in the endpoint-error estimate \eqref{planar:eq:micro-endpoint-error}, to obtain
\[
 b_n^{2-p}\E\fint\fint_{B_D(y)}
    |Dh(q(y'))-\mathsf P_{y\to y'}Dh(q(y))|\,dA(y')dA(y)
 \lesssim b_n^{1-\theta}(D/t)^\theta,\qquad \theta=(p-1)^{-1},
\]
up to a polynomially small error in $L$. For $1<p<2$ the corresponding
bound is $C b_n^{2-p}(D/t)^{p-1}$ by the Hölder continuity of $Dh$.
After multiplication by the Taylor length $D$, both tend to zero
for sufficiently large $K$. The smoothed Taylor remainder is bounded
by the mean of these gradient increments in the ball of radius $2D$
about the source, by differentiating the mollifier. The two smoothing
errors at the endpoints have this same integrated bound. Thus the
short-edge comparison has the endpoint-error form in the torus proof.
The conditional expectation of the atomic endpoint integral is the
one against the histogram, so the same error bound works for arbitrary
fine couplings that use these edges.

\paragraph{Empirical microscopic transport}\label{proof:surfaces-s7}

The partitions, histograms $m_t,m_S$, $\sigma$-fields $\mathcal F_t,\mathcal F_S$ and minimizers $J_t,J_S$ are those of \cref{sub:pla-partitions,lem:pla-decouple}; write $j=q/b$, use in each good square the components in the orthonormal frame of its area coordinates, and set $z_B=-\fint_BJ_S/b$, $z_B^q=\fint_Bj$.
All norms and sums over blocks are normalized by $L^2$.
The moments of the physical currents and of the transport displacement are bounded by $C_pb^p$ in normalized $p$-energy, by the linear Green current test and the coarse transport comparison.
Both histograms are within $C_Nb/t$ of one except with probability $O(L^{-N})$ for arbitrary fixed $N$ (binomial concentration), and the polynomial bounds on the exceptional event follow from the diameter and the linear right inverse of the divergence on bounded densities of polynomial size; in conditional expectations the enlarged count event alone, which is $\mathcal F_S$-measurable, is used, and the terms lost are negligible by these bounds.

\subparagraph{Comparison of the coarse backgrounds.}
On $M_L$ the unweighted form of \eqref{surfaces:eq:weighted} and rescaled
compact interpolation give for $r=t,S$
\[
 \E\fint |\nabla J_r|^2\lesssim r^{-2}+b^2/L^2 .
\]
Indeed the curvature contribution is $CL^{-2}\fint|J_r|^2$,
which is absorbed using
$\|J_r\|_2\le a L\|\nabla J_r\|_2+C_a\|J_r\|_p$ at fixed small $a$.
For the remaining curvature term we need $\E\|J_r\|_p^2=O(b^2)$
in normalized spatial norms. When $p\ge2$ this follows from the
annealed $p$-moment. When $p<2$, compare the minimizing $p$-norm with
the $p$-norm of the linear Green trial, bounded above by its $L^2$
norm. The expected squared $L^2$ norm of this trial is $O(b^2)$
by the exact histogram covariance and the quadratic histogram trace.
The variance identity of \cref{sub:pla-conditional} gives
$\E\fint(m_r-1)^2\lesssim r^{-2}$ for both laws.
The estimate for $q$ in \eqref{surfaces:eq:bv} gives
$\E L^{-2}|Dq|(M_L)\lesssim t^{-1}+O(L^{-c})$ for some $c>0$.
Consequently BV Poincaré in the area-coordinate squares yields
\begin{equation}\label{surfaces:eq:map-mean}
 \E\fint_{\rm good}|j-z_{B(y)}^q|\lesssim S/(bt)+O(L^{-c}).
\end{equation}
The frame derivatives are $O(L^{-1})$ and add $O(S/L)$.
This particular rate will be used in the lower bound for $p>2$.

The map can be coupled to the flux at arbitrarily high polynomial
precision in $b$ by increasing $K$. Use the optimal interpolation
from $m_t\,dA$ to $dA$ with velocity $v_s$ and density $\rho_s$.
The velocity is the parallel transport of $-q$ along each ray.
If $\varepsilon_0=\|m_t-1\|_\infty$ and $D_\infty$ is the largest
displacement measured in the unit metric, then
$\rho_s\le1+C(\varepsilon_0+D_\infty^2)$. The integrated flux has
divergence $m_t-1$. The pairing of the integrated flux with $Dh(J_t)$ equals
$\fint Dh(J_t)\cdot J_t=p\fint|J_t|^p$, since the two fluxes have
the same divergence and $Dh(J_t)$ is a gradient. Thus the integrated
Bregman gap is the coarse transport energy minus $p\fint|J_t|^p$
plus $(p-1)\int_0^1\fint\rho_s|J_t|^p$. The upper compression bound
and the coarse energy comparison bound its expectation by
$Cb^p(\varepsilon_0+D_\infty^2)$, with the deterministic good-event
bounds on the two factors. Ordinary or weighted convexity
gives an annealed $L^1$ distance, after division by $b$, of order
$(\varepsilon_0+D_\infty^2)^{c_p}$.
To compare parallel transports of $J_t$ along the rays, restrict
to $|q|\le bV$. Bounded compression and the gradient estimate above
give a normalized $L^1$ error $C V(t^{-1}+b/L)$. The complement
costs $C V^{-(p-1)}$ by the annealed $p$-moments. Take $V=t^{1/p}$
and use the displacement bound and $t\asymp b^K$. This proves the
claimed precision for $\|j+J_t/b\|_1$, with the good-count
complement negligible.

The centered refinement source $m_t-m_S$ has a linear current $W_0$
with conditional mean zero and annealed $L^r$ norm
$O_r(\sqrt{1+\log(S/t)})$ for any fixed $r$. Indeed, the kernel
of this current is $(P_t-P_S)K_x$, where $K_x$ is the physical
inverse-gradient kernel. Near the pole, its squared integral is
bounded by integrating from $t$ to $CS$ and using the cell average
bound $C/t$ for shorter distances. On the complement each
subtraction is bounded by $CS/d(x,y)^2$ using the mean-value
bound on a parent. Its squared integral there is bounded.
The kernel is centered on each enlarged block. Conditionally on
$\mathcal F_S$, for equal weights use Rosenthal's inequality for the
independent uniform points in each block. For Dirichlet weights use the
Bernstein estimate of \cref{sub:pla-conditional}, with squared
integral $O(1+\log(S/t))$ and jump bound $O(t^{-1})$. The variance proxy
is uniform because the enlarged density and mass-to-count ratio are bounded.
The conditional mean stays zero on the enlarged good event, which is
$\mathcal F_S$-measurable. This is
hypothesis (E1) of Lemma~\ref{lem:pla-decouple} of Section~\ref{sec:planar}
(with $W=W_0$). Hypothesis (E2) is the energy bound at the start of this
section together with $\E[m_t\mid\mathcal F_S]=m_S$, (E3) is the
gradient estimate above, and (E4) is the map-to-current comparison just
proved (at an arbitrary fixed polynomial precision in $b$ for $\varepsilon_1$)
together with \eqref{surfaces:eq:map-mean} for $\varepsilon_2$.
\Cref{lem:pla-decouple}
gives the normalized trial gap $O(b^{-2}(1+\log(S/t)))$ for $p>2$ and
$O((\sqrt{1+\log(S/t)}/b)^p)$ for $p<2$, the polynomial closeness in
annealed $L^p$ of $J_t/b$ and $J_S/b$, and, with the Poincaré bound for
$J_S/b$ on the squares ($O(b^{-1}+S/L)$ in $L^2$, from its gradient
bound), the following.
\begin{equation}\label{surfaces:eq:freeze-rate}
 \E\fint_{\rm good}\bigl(|j-z_B|+|z_B-z_B^q|\bigr)=O(b^{-c_p})
\end{equation}
after reducing $c_p>0$ to absorb logarithms.

The Poisson--Gaussian current coupling transfers the normalized
histogram minimizers in $L^p$ at a rate that is a fixed power of
$t^{-1}+L^{-c_p}$, by convexity of a shifted trial. Together with
the map-to-current comparison this transfers \eqref{surfaces:eq:hist-tail}
to $j$ when $1<p<2$. In detail enlarge the small-ball radius by
$b^{-1}$ and use Markov on the comparison error, with $K$ large.
Thus for some $g,\gamma>d=2-p$ and $\eta>0$,
\begin{equation}\label{surfaces:eq:j-tail}
 \mathbb P(|j|\le h)\le C(h^\gamma+b^{-g}),\qquad
 \E\fint(b^{-1}+|j|)^{-d(1+\eta)}\le C .
\end{equation}
The integrated bound follows by layer cake with cutoff $b^{-1}$.
The same comparison gives a polynomial $L^1$ coupling to the
rotation-invariant law of $X_1$ for all $p$. For $p<2$ this was
shown by the small-current comparison. For $p>2$, compare the
sharp and histogram sources using the same low and high current
decomposition at a fixed $\delta$. Their current difference has
bounded annealed $L^r$ norm for every fixed $r$. Shifted trials
give a normalized energy gap $O(b^{-1})$ and ordinary convexity
gives a polynomial coupling to the sharp optimizer. In the sharp coupling the trial diffusion, at each deterministic
location and in each deterministic frame, has the Bellman covariance
by construction. The empirical and Gaussian histogram couplings can
be joined by conditioning on the intervening fields and the spatial
point, preserving this conditional Bellman law. Its terminal value in
units of $b$ has law $\sqrt q X_1$ for the variance-$q$ source.
Together with \eqref{surfaces:eq:freeze-rate} this gives the coupling
of $z_B$ needed for deterministic side weights in \cref{prop:pla-eval}.

\subparagraph{Application to the two mark laws.}\label{sub:pla-freezing}
For either law the covariance and Gaussian coupling of
\cref{sub:pla-conditional}, the relative expansion
\eqref{surfaces:eq:coarse-final} and power homogeneity give
\begin{equation}\label{eq:pla-coarse}
 \mathcal C_{p,m}(t)=K_p\mathcal C_{2,m}(t)^{p/2}
          +q^{p/2}\frac{\Gamma_p}{2\pi} b^{p-2}+o(b^{p-2}),
 \qquad \mathcal C_{2,m}(t)=qV_\ell+o(1).
\end{equation}
The deterministic compression and Gaussian replacement errors are
$o(b^{p-2})$ for large $\mathsf K$. The variance-$q$ scaling also
preserves the small-ball and cutoff moment estimates
\eqref{surfaces:eq:j-tail}. The transfer uses the polynomial
precision of coupling to the Gaussian \emph{histogram} optimizer
before using its small-ball bound.

\subparagraph{Flat reference problems and uniformity.}
On a good block use its area coordinates, periodize its square, and transport the parent histogram to the atoms with constant quadratic matrix $A$; write $\mathcal K_B(A)$ for the unnormalized periodic minimum.
The flat block estimates (displacement, repaired square plan, localized dual pair with loss $o(l^{-U})$, common majorants for a polynomial shape net, with probability $1-O(S_B^{-N})$ for a normalized compact shape class) follow from \cref{lem:pla-repair} for equal and Dirichlet weights with condition number $\kappa_0=\max\{p-1,(p-1)^{-1}\}$ (so $p-1$ for $p\ge2$ and $(p-1)^{-1}$ for $p<2$), as in \cref{sub:pla-flat}; its displacement estimate applies the harmonic approximation and displacement lemma of \cite[Theorem 1.4 and Lemma 2.9]{GHO}.
They apply after conditioning on the enlarged counts and mass totals
by the rescaling of \cref{sub:pla-repair}. The period becomes
$\sqrt{N_B}$ and the number of parents along an edge is still $m_0$.
The concentration of both $N_B/|B|$ and $M_B/|B|$ gives bounded
rescaling factors and a conditional failure bound uniform on the
enlarged good event.
The cutoff exponents, reserve mass and $m$ are chosen in the order of the torus construction after $U$, and all ensuing powers of $l$ are fixed before increasing $\mathsf K$ if necessary.

For either law the conditional cost expectation is given by
\eqref{eq:pla-HmA} with the physical mass and mesh factors of
\cref{sub:pla-subtraction}. For unit marks this reads
\begin{equation}\label{surfaces:eq:ref-mean}
 \frac{\E[\mathcal K_B(A)\mid\mathcal F_S]}{|B|}
 =\frac{\sqrt{\det A}}{2\pi}\log(\sqrt{\rho_B}\,t_B)
       +H_{\rm flat}(A)+o(1)\|A\|,
 \qquad H_{\rm flat}(A)=B_2(A)-c_{\rm hist}(A).
\end{equation}
This scaling is exact before using the expected expansion: transport cost and coordinate area are both multiplied by $\rho_B$ under dilation by $\sqrt{\rho_B}$.
The error is uniform on the fixed shape class: the uniformity of the Xu input is checked for compact classes of matrices in \cref{planar:sec:micro-quadratic-reference} (paragraph following \eqref{planar:eq:micro-xu-metric-input}), and here one removes scalar amplitudes first and considers area-one flat parallelogram tori, whose injectivity radii, coordinate metric eigenvalues and spectral gaps are bounded away from zero uniformly.
The histogram quadratic trace and local transport subtraction (\cref{lem:pla-subtract}) use only this class and the common scale ratio $m_0$.
This proves the uniform version of \eqref{surfaces:eq:ref-mean}.

\subparagraph{Primal and dual transfer.}
On the global good event $\mathcal E$ of \cref{sub:pla-conditional},
pull back by the coarse inverse map and subtract the two coarse
potentials. The marginal term involving $\psi$ has zero mean given
$\mathcal F_t$, including with $\mathbf1_{\mathcal E}$. Thus
\begin{equation}\label{surfaces:eq:exact-transfer}
 b^{2-p}(F_{p,m}-\mathcal C_{p,m}(t))
 =L^{-2}\E\big[\mathbf1_{\mathcal E}
    \operatorname{OT}_{b^{2-p}k}(m_t\,dA,\nu)\big]+o(1).
\end{equation}
The error is bounded by the diameter cost on the exceptional event.
Here $\nu$ has either physical mark law and $m_t$ is its normalized
histogram density.

Apply \cref{lem:pla-compare} with $X=M_L$ and either mark law; the exponents $a,U,D,R,L_*$ and the
active annulus $[d_0,H_0]=[d_0,d_1]$ are chosen there. Its hypotheses are
verified from the preceding results of this subsection.
(N1): the coarse optimal map $S$ with its inverse and potential, the
displacement and compression bounds of \cref{sub:pla-surf-coarse}, and $\E[\nu\mid\mathcal F_t]=m_t\,dA$ by \cref{sub:pla-conditional}.
The inverse contact equation holds on a full area set. Given $\mathcal F_t$
the atom locations are absolutely continuous, so almost surely every
atom belongs to that set.
(N2): (a) the $C_pb^p$ moment bounds at the start of this section;
(b) \eqref{surfaces:eq:freeze-rate}; (c) \eqref{surfaces:eq:map-mean};
(d) \eqref{surfaces:eq:j-tail} for $1<p<2$ (with $d=2-p$).
(N3): the paragraph \emph{Geometry errors on short edges} above,
which gives the endpoint errors with the potential-increment bounds
$b^{1-\theta}(D/t)^\theta$ ($p>2$) and $b^{2-p}(D/t)^{p-1}$ ($p<2$) and the
geometry errors $O(D^2b^2/L^2+D^2b/L)$, $O((S/L)D^2)$.
(N4): \eqref{surfaces:eq:long} at each radius, applicable since $\sup|q|/L=o(1)$,
with exceptional sets of expected volume $O(t^{-2}+L^{-c})$ per radius
($O((1+\log L)(t^{-2}+L^{-c}))$ over the dyadic radii used for $p<2$) by
\eqref{surfaces:eq:bv} and its increment bound.
(N5): the flat estimates of \emph{Flat reference problems and uniformity}
above, using the equal-weight or Dirichlet law conditional on the enlarged
counts and totals.
(N6): the seam fraction is $O(S/L)$ and the failure probabilities of the
flat block event are $O(S^{-N})$ given the enlarged count; the patched
localized duals are globally Lipschitz for the geodesic distance because the
local metrics are uniformly comparable to the area-coordinate metric and
the potentials vanish on boundary strips (integrate the local Lipschitz bound
along a geodesic, also across seams).
We have proved
\begin{equation}\label{surfaces:eq:micro-final}
 b^{2-p}(F_{p,m}-\mathcal C_{p,m}(t))
   = L^{-2}\E\sum_{B\ {\rm good}}\mathcal K_B(A_B)+o(1),
\end{equation}
where $A_B=A(z_B)$ for $p>2$, its annular truncation for
$p<2$, and $I$ for $p=2$. The geometric seam contribution
has been included in the errors, so the sum is only over
the area-coordinate squares of the deterministic partition.

% End sections/planar_verify

% Begin sections/planar_assembly
\subsection{Quadratic calibration and assembly}\label{sec:pla-assembly}

The angular block evaluation is used in two ways. The direct
square-torus proof constructs $B_p$ and then identifies it in
\eqref{eq:pla-torus-calibration}. The surface proof calibrates the
residual against the quadratic cost on the same partition and then
deduces the absolute marked expansion.

\subsubsection{Angular averages and evaluation of the block coefficient}\label{sub:pla-eval}

Let $\sigma$ denote the uniform probability measure on the unit circle, $\lambda=\sqrt{p-1}$, $A_0=\operatorname{diag}(\lambda,\lambda^{-1})$, and for a rotation $R$ put $A_R=RA_0R^{T}$ (so $\det A_R=1$); $\E_R$ is the average over a uniform rotation.
Recall the shape constant $c_p^{\rm shape}=\frac1{2\pi}\log\frac{(p-1)^{1/4}+(p-1)^{-1/4}}2$ and, for $\lambda I\le A\le\Lambda I$ and $D=\sqrt{\det A}$, the heat finite part $h_A$ of \cref{thm:pla-reference} and the histogram finite part $c_{\rm hist}(A)$ of \cref{planar:sec:micro-quadratic-reference}.

\begin{planarlemma}[Angular averages]\label{lem:pla-angular}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\xi\ne0$, $\E_R(\xi^TA_R^{-1}\xi)^{-1}=|\xi|^{-2}$. Equivalently $\int(\theta^TA_0^{-1}\theta)^{-1}d\sigma(\theta)=1$.
\item For a scalar $s>0$, $h_{sA}=s\,h_A+\frac{s\sqrt{\det A}}{4\pi}\log s$ and $c_{\rm hist}(sA)=s\,c_{\rm hist}(A)$. The quantity $h_A-\frac{D}{4\pi}\log D$ with $D=\sqrt{\det A}$ is homogeneous of degree one in $A$.
\item $\E_R\,h_{A_R}=h_I+c_p^{\rm shape}$.
\item $\E_R\,c_{\rm hist}(A_R)=c_{\rm hist}(I)$.
\end{enumerate}
\end{planarlemma}
(a) is the angular identity of \cref{planar:sec:gaussian-cutoff-universality,proof:surfaces-s6}; (b)--(d) are the angular heat-sum and histogram averages used in the three settings. Two inputs are used: (i) the uniform Poisson-summation expansion $F_A(u)=\frac{\sqrt{\det A}}{4\pi}\log\frac1u+h_A+O(u)$ on compact ellipticity classes, in Step~4 of the proof of \cref{thm:pla-reference}; and (ii) the uniform expansion of $G_{2,A}(M_0)$ with $c_{\rm hist}(A)$ continuous, in the form stated in \cref{planar:sec:micro-quadratic-reference}. The latter is proved in that subsection. Both expansions are deterministic.
\begin{proof}
Put $\alpha(\theta)=\theta^TA_0^{-1}\theta$ and $B=A_0^{-1/2}$.
The angular Jacobian of $\theta\mapsto n=B\theta/|B\theta|$ is $|\det B|/|B\theta|^2=1/\alpha(\theta)$ (as $\det B=1$ and $|B\theta|^2=\alpha$), so $d\sigma(n)=d\sigma(\theta)/\alpha(\theta)$.
Also $\alpha(\theta)=|A_0^{1/2}n|^{-2}$.
Since $\xi^TA_R^{-1}\xi=|\xi|^2\alpha(\theta)$ with $\theta=R^{-1}\xi/|\xi|$ uniform, $\E_R(\xi^TA_R^{-1}\xi)^{-1}=|\xi|^{-2}\int d\sigma/\alpha=|\xi|^{-2}\int d\sigma(n)=|\xi|^{-2}$.
This is (a).

(b) For $A\mapsto sA$ one has $\xi^T(sA)^{-1}\xi=s^{-1}\xi^TA^{-1}\xi$, so $F_{sA}(u)=sF_A(u/s)$ for the spectral sum $F_A(u)=\sum_{\xi\in2\pi\Z^2\setminus0}e^{-u\xi^TA^{-1}\xi}/(\xi^TA^{-1}\xi)$. With $F_A(u)=\frac{\sqrt{\det A}}{4\pi}\log\frac1u+h_A+O(u)$ this gives $F_{sA}(u)=\frac{s\sqrt{\det A}}{4\pi}\log\frac1u+\frac{s\sqrt{\det A}}{4\pi}\log s+sh_A+O(u)$, that is $h_{sA}=sh_A+\frac{s\sqrt{\det A}}{4\pi}\log s$, where $\sqrt{\det(sA)}=s\sqrt{\det A}$ has been used for the leading coefficient. Subtracting $\frac{\sqrt{\det(sA)}}{4\pi}\log\sqrt{\det(sA)}=\frac{s\sqrt{\det A}}{4\pi}(\log s+\log\sqrt{\det A})$ shows that $h_A-\frac{\sqrt{\det A}}{4\pi}\log\sqrt{\det A}$ is homogeneous of degree one. The histogram energy $G_{2,A}(M_0)=\sum_\xi w_{M_0}(\xi)(\xi^TA^{-1}\xi)^{-1}$ has weights $w_{M_0}$ independent of $A$, hence is linear in the multiplier and $c_{\rm hist}(sA)=sc_{\rm hist}(A)$.

(c) Since $F_A(u)=\frac1{4\pi}\log\frac1u+h_A+O(u)$ uniformly for $\det A=1$ and $A$ in a compact class, $\E_Rh_{A_R}-h_I=\lim_{u\downarrow0}\E_R[F_{A_R}(u)-F_I(u)]$.
By (a)'s computation,
\[
 \E_R[F_{A_R}(u)-F_I(u)]=\sum_{\xi\in2\pi\Z^2\setminus0}\frac{\psi(u|\xi|^2)}{|\xi|^2},\qquad
 \psi(s)=\int\Bigl[\frac{e^{-s\alpha(\theta)}}{\alpha(\theta)}-e^{-s}\Bigr]d\sigma(\theta).
\]
By (a), $\psi(0)=0$, and $\psi'(0)=\int(-1+1)\,d\sigma=0$, so $\psi(s)=O(s^2)$ near $0$; since $\alpha$ takes values between $\lambda$ and $\lambda^{-1}$ ($\alpha\in[\lambda^{-1},\lambda]$ for $p\ge2$, $\alpha\in[\lambda,\lambda^{-1}]$ for $p<2$), $|\psi(s)|\le Ce^{-s\min(\lambda,\lambda^{-1})}$.
Hence $G(\eta)=\psi(|\eta|^2)/|\eta|^2$ (with $G(0)=0$) is continuous, bounded and integrable on $\R^2$, and the sum equals $u\sum_{\xi\in2\pi\Z^2}G(\sqrt u\,\xi)$, a Riemann sum for the lattice $2\pi\sqrt u\Z^2$ of cell area $4\pi^2u$.
It converges to $(4\pi^2)^{-1}\int_{\R^2}G=(4\pi)^{-1}\int_0^\infty\psi(s)\,ds/s$.
For $\varepsilon>0$, $\int_\varepsilon^\infty\psi(s)\,ds/s=\int\alpha^{-1}\int_\varepsilon^\infty(e^{-s\alpha}-e^{-s})\frac{ds}s\,d\sigma+\int(\alpha^{-1}-1)\,d\sigma\int_\varepsilon^\infty e^{-s}\frac{ds}s$; the second term vanishes by (a), and by Frullani's integral $\int_0^\infty(e^{-s\alpha}-e^{-s})\,ds/s=-\log\alpha$, with dominated convergence in $\theta$.
Therefore, using $d\sigma(n)=d\sigma(\theta)/\alpha$ and $\alpha=|A_0^{1/2}n|^{-2}$,
\[
 \E_Rh_{A_R}-h_I=-\frac1{4\pi}\int\frac{\log\alpha}{\alpha}\,d\sigma(\theta)=\frac1{4\pi}\int\log|A_0^{1/2}n|^2\,d\sigma(n).
\]
Finally $|A_0^{1/2}n|^2=a+b\cos2\varphi$ with $a=(\lambda+\lambda^{-1})/2$, $b=(\lambda-\lambda^{-1})/2$, $a^2-b^2=1$, and the circle average $\frac1{2\pi}\int\log(a+b\cos2\varphi)\,d\varphi=\log\frac{a+\sqrt{a^2-b^2}}2=\log\frac{a+1}2=2\log\frac{\lambda^{1/2}+\lambda^{-1/2}}2$ (note $(\lambda^{1/2}+\lambda^{-1/2})^2=2(a+1)$).
So $\E_Rh_{A_R}-h_I=\frac1{2\pi}\log\frac{(p-1)^{1/4}+(p-1)^{-1/4}}2=c_p^{\rm shape}$.

(d) $G_{2,A_R}(M_0)-\frac1{2\pi}\log M_0\to c_{\rm hist}(A_R)$ uniformly in $R$ by the uniform expansion of $G_{2,A}(M_0)$ in \cref{planar:sec:micro-quadratic-reference}, and $\E_RG_{2,A_R}(M_0)=G_{2,I}(M_0)$ termwise by (a), since the weights $w_{M_0}$ do not depend on $R$.
\end{proof}

\subparagraph{The block coefficient.}
Work in the setting of \cref{lem:pla-compare}, with $q\in\{1,2\}$ ($q=1$ for unit marks), $\mathcal K_B(A)$ the block value of that setting and $a(A)=\sqrt{\det A}/(2\pi)$.
Put $\mathcal H_m(A)=D\beta^{\rm Xu}_m+q\bigl(h_A-\frac D{4\pi}\log D-c_{\rm hist}(A)\bigr)$, $D=\sqrt{\det A}$ (for unit marks and $q=1$ this is $H(A)=B_2(A)-c_{\rm hist}(A)$ of \cref{thm:pla-unit-torus}), and let $\zeta$ have, in every deterministic orthonormal frame and conditionally on the spatial point, the law $\sqrt q\,X_1$ (for $p<2$ with the annular truncation of \cref{lem:pla-compare}).

\begin{planarproposition}[Evaluation of the block coefficient]\label{prop:pla-eval}
Let $1<p<\infty$ and assume the conclusion \eqref{eq:pla-residual} of \cref{lem:pla-compare} together with:
\begin{enumerate}[label=\textup{(V\arabic*)}]
\item \emph{Block expansion.} On the enlarged good event the conditional
mean, for physical normalized block cost, is
\[
 \frac{\E[\mathcal K_B(A)\mid\mathcal F_S]}{|B|}
 =\frac{M_B}{n_B}\bigl[q\,a(A)\log(\sqrt{\rho_B}\,t_B)
                      +\mathcal H_m(A)+o(1)\|A\|\bigr].
\]
The error is uniform on compact classes of normalized positive shapes,
and $\mathcal K_B(sA)=s\mathcal K_B(A)$ for $s\ge0$.
Here $\rho_B=1+O(b/S)$, $M_B/n_B=1+O(b/S)$ and the seam fraction
is $o(1/\log t)$.
\item \emph{Freezing and coupling.} $\E\fint_{\rm good}|z_B-\zeta|\le Cb^{-c}\Ls^C$ for a field $\zeta$ as above, and $\E\fint|z_B|^p\le C$.
\item \emph{Small balls for $p<2$.} With $\delta_p=2-p$, $\P(|z_B|\le\mathfrak r)\le C(\mathfrak r^\gamma+b^{-g}+b^{-c}\Ls^C\mathfrak r^{-1})$ for some $\gamma,g>\delta_p$ (obtained from (N2)(b),(d) of \cref{lem:pla-compare}); the exponent $\gamma$ is also required to satisfy $\E|X_1|^{-\gamma}<\infty$ for the limiting law $X_1$ (used to remove the truncation of $\zeta$ in (V3)); that is, $\gamma$ is the minimum of the small-ball exponent of $z_B$ and an exponent for $X_1$, both exceeding $\delta_p$. Take $d_0=\Ls^{-a}$, $d_1=\Ls^{a}$ with $a\min(\gamma-\delta_p,\delta_p)>6$.
\end{enumerate}
Put $\overline{\log t}=L^{-2}\sum_{B\,\mathrm{good}}|B|\log t_B$, where $L^2$ is the area of the full physical domain. Then, as $n\to\infty$, (a) holds, and (b) holds without \textup{(V1)--(V3)}. For (c), assume in addition the quadratic identity on the same partition,
\[
 F_{(2)}-\mathcal C_{(2)}(t)=\frac{q\overline{\log t}}{2\pi}+\beta^{\rm Xu}_m+q(h_I-c_{\rm hist}(I))+o(1).
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\displaystyle b^{2-p}\bigl(F-\mathcal C(t)\bigr)=\frac{q\overline{\log t}}{2\pi}\,\E\sqrt{\det A(\zeta)}+\E\,\mathcal H_m\bigl(A(\zeta)\bigr)+o(1)$, with $\E\sqrt{\det A(\zeta)}=q^{(p-2)/2}a_p$.
\item $\E\,\mathcal H_m(A(\zeta))=q^{(p-2)/2}a_p\bigl[\beta^{\rm Xu}_m+q(h_I-c_{\rm hist}(I))+q\,c_p^{\rm shape}\bigr]$.
\item \textup{(calibration)}
\begin{equation}\label{eq:pla-calib-diff}
 b^{2-p}\bigl(F-\mathcal C(t)\bigr)=a_pq^{(p-2)/2}\bigl(F_{(2)}-\mathcal C_{(2)}(t)\bigr)+q^{p/2}a_pc_p^{\rm shape}+o(1),
\end{equation}
where $F_{(2)},\mathcal C_{(2)}(t)$ are the fine and coarse costs at $p=2$ in the same setting.
\end{enumerate}
\end{planarproposition}
This applies to the marked surface, the unit-mark surface and the torus for $1<p<2$. The torus coefficient for $p>2$ is evaluated by exact cancellation with the Gaussian refinement in \cref{sub:pla-torus-proof}. The hypotheses (V1)--(V3) are verified in each setting where it is applied.
\begin{proof}
(a) Condition on $\mathcal F_S$.
The distance rescaling to unit intensity contributes $\rho_B^{-1}$ and replaces $t_B$ by $\sqrt{\rho_B}\,t_B$ (\cref{sub:pla-partitions}); after normalizing mass and dividing by original block area the multiplier is $M_B/n_B=1+O(b/S)$. With these bounds and a scalar amplitude of bounded mean, both intensity corrections are $o(1)$, also when multiplied by $\log t_B$, and the seam fraction is negligible by (V1).
By \eqref{eq:pla-residual} and (V1) it remains to evaluate $\E\fint_{\rm good}[q\,a(A_B)\log t_B+\mathcal H_m(A_B)]$ with $A_B=A(z_B)$ ($p>2$), $A_B=\mathbf1_{\{d_0\le|z_B|\le d_1\}}A(z_B)$ ($p<2$), $A_B=I$ ($p=2$); for $p=2$ there is nothing to replace.

The coefficient of each $\log t_B$ must be evaluated with error $o(1/\log t)$, in annealed absolute difference before multiplication by deterministic block weights bounded independently of $L$.
Here $\sqrt{\det A(z)}=(p/2)\sqrt{p-1}\,|z|^{p-2}$.
For $p>2$ use (V2) with the bounded $p$-moments: H\"older continuity of $|z|^{p-2}$ for $2<p\le3$, and the power difference inequality $\bigl||x|^s-|y|^s\bigr|\le s|x-y|(|x|+|y|)^{s-1}$ with interpolation for $p>3$, give a polynomial error.
For $p<2$ compare the hard annular truncation of $|z_B|^{-\delta_p}$ with a smooth radial truncation, equal to the singular power on $[2d_0,d_1/2]$ and zero outside $[d_0/2,2d_1]$, whose Lipschitz norm is a fixed power of $\Ls$; (V2) transfers its mean to $\zeta$ with error $O(b^{-c}\Ls^C)$, and by (V3) the mismatch between the hard and smooth truncations and the omitted tails of $\zeta$ cost $O(d_0^{\gamma-\delta_p}+d_0^{-\delta_p}b^{-g}+d_1^{-\delta_p}+b^{-c}\Ls^C)$, still $o(1/\log t)$ by the choice of $a$.
Since the one-point law of $\zeta$ is rotation invariant in each deterministic frame conditionally on the spatial point, the evaluation works in the varying area-chart frames and with deterministic side $t_B$.
For the finite part, homogeneity in the scalar amplitude, continuity on compact shape classes, the moment bound and convergence in probability under (V2) give uniform integrability and hence convergence of the mean (the same tail bounds apply for $p<2$).
Finally $\E\sqrt{\det A(X_1)}=a_p$, by \eqref{planar:eq:bellman-scalar-moment} for $p>2$ and \cref{planar:sec:sub-moment} for $p<2$ (these are the unit-mark facts, recorded in \cref{sub:pla-setting}; they are the content of (I2) for the marked theorem), so $\E\sqrt{\det A(\sqrt qX_1)}=q^{(p-2)/2}a_p$.

(b) Write $A(\zeta)=D_\zeta A_0'$ with $D_\zeta=\sqrt{\det A(\zeta)}$ and $\det A_0'=1$.
For $A(z)=\frac p2|z|^{p-2}\bigl(I+(p-2)\hat z\otimes\hat z\bigr)$ the shape $A_0'$ has eigenvalues $\sqrt{p-1}$ (along $\hat z$) and $1/\sqrt{p-1}$, so, conditionally on the radius, $A_0'$ is a uniform rotation $A_R$ of $A_0$, and $\E D_\zeta=q^{(p-2)/2}a_p$.
By \cref{lem:pla-angular}(b) (the homogeneity of $h_A-\frac{\sqrt{\det A}}{4\pi}\log\sqrt{\det A}$ and of $c_{\rm hist}$, and $\det A_R=1$), $\mathcal H_m(DA_R)=D\mathcal H_m(A_R)$ and $\mathcal H_m(A_R)=\beta^{\rm Xu}_m+q(h_{A_R}-c_{\rm hist}(A_R))$, so by \cref{lem:pla-angular}(c),(d), $\E\mathcal H_m(A(\zeta))=\E D_\zeta\,[\beta^{\rm Xu}_m+q(h_I+c_p^{\rm shape}-c_{\rm hist}(I))]$.
In the applications, the quadratic identity on the same partition follows independently from Xu's fixed-surface formula and the Gaussian histogram trace with the actual block sides.

(c) Subtract $a_pq^{(p-2)/2}$ times the $p=2$ identity from (a), using (b): the terms in $\overline{\log t}$ and the identity-shape finite parts $a_pq^{(p-2)/2}[\beta^{\rm Xu}_m+q(h_I-c_{\rm hist}(I))]$ cancel at additive scale $o(1)$, and $q^{(p-2)/2}a_p\cdot q\,c_p^{\rm shape}=q^{p/2}a_pc_p^{\rm shape}$ remains.
The subtraction also cancels any variation of the physical side lengths $t_B$ across the partition.
\end{proof}

\subsubsection{Unit marks on the square torus}\label{sub:pla-torus-proof}\label{proof:planar-s7}

\paragraph{Conditional evaluation and cancellation of the logarithmic coefficient}
The two transfers give
\[
 b^{2-p}(F_p-C_p(t))=\E\frac1{L^2}\sum_B
 \OT_{c_{A(j'_B)}^{\rm per}}(m_tdx|_B,\nu|_B)+o(1).
\]
Condition on $\mathcal G_S$. Rescaling by $\sqrt{\rho_B}$ gives the
unit-intensity comparison \eqref{planar:eq:micro-reference-expansion}, with the
same normalized cost and mesh $\sqrt{\rho_B}t$. Define
$H(A)=B_2(A)-c_{\rm hist}(A)$ and $a(A)=\sqrt{\det A}/(2\pi)$,
both extended by zero at $A=0$. The conditional normalized cost is
\[
 a(A(j'_B))\log(\sqrt{\rho_B}t)+H(A(j'_B))+o(1)\|A(j'_B)\|.
\]
The error is uniform on normalized shapes. Since $\rho_B\to1$ uniformly
on the global count event, the intensity correction tends to zero in
expectation by homogeneity and the moment bound. The polynomial-rate
background comparison allows replacement of $j'_B$ by $j$ in the
coefficient of $\log t$. Homogeneity, continuity on the compact shape
class and the $p$-moment bound give uniform integrability of the finite
part. By \eqref{planar:eq:micro-map-flux} and \eqref{planar:eq:histogram-point-law},
$j(U)$ converges in law to $-X_1$, which has the law of $X_1$. Thus
\begin{equation}\label{planar:eq:consolidated-response}
 b^{2-p}(F_p(L)-C_p(t))=\log t\,\E\fint a(A(q/b))
                       +\E H(A(X_1))+o(1).
\end{equation}

\begin{proofremark}[An alternative to harmonic approximation]
The comparison uses \eqref{planar:eq:consolidated-P} to obtain short primal
trials and Lipschitz duals. One possible elementary route is to introduce
an intermediate histogram mesh $r=(\log S)^{K_0}$ in each reference
block and smooth the two histogram densities at physical radius one.
The coarse current $A^{-1}\nabla\varphi$ between the smoothed
histograms has a polylogarithmic supremum bound from concentration of
the gradient Green kernel. The quadratic identity for composing the
coarse flow and the fine plans reduces the cross term to a difference
of $\varphi$ at the two endpoints. This term cancels in expectation
conditional on the $r$-counts. One can then try to localize the fine
problem to boxes of side $r(\log r)^{m_0}$, where the diameter itself
gives a polylogarithmic displacement bound. This route also requires
a no-flux coarse interpolation and a uniform box repair for both the
primal and dual problems.
\end{proofremark}

\paragraph{Direct expansion for \texorpdfstring{$p>2$}{p > 2}}
For $p>2$, take $\ell=t/\lceil t\rceil$, so $\ell\to1$ and the grids are
nested at every $L$ with $L^2\in\mathbb N$. By
\eqref{planar:eq:micro-log-moment} the coefficient of $\log t$ in
\eqref{planar:eq:consolidated-response} can be written with $J_t/b$.
Equation \eqref{planar:eq:block-refinement} gives the same coefficient for
$\log(t/\ell)$ in units $b^{p-2}$, since
$(a/b)^{p-2}|J_t/a|^{p-2}=|J_t/b|^{p-2}$. The difference is $o(1)$
by the moment bound and $\log\ell\to0$. Equations
\eqref{planar:eq:transport-flux} and \eqref{planar:eq:fixed-mesh-flux-gaussian}
therefore give
\[
 b^{2-p}(F_p(L)-G_p(L/\ell))=\E H(A(X_1))+o(1).
\]
Use \eqref{planar:eq:gaussian-next-final} and
$G_2(L/\ell)=b_L^2+c_{\rm hist}+o(1)$ to get \eqref{planar:eq:target} with
\begin{equation}\label{planar:eq:consolidated-B}
 B_p=\frac{pK_p}{2}c_{\rm hist}+\frac{\Gamma_p}{2\pi}
                      +\E H(A(X_1)).
\end{equation}

\paragraph{The range \texorpdfstring{$1<p<2$}{1<p<2}}\label{sub:pla-torus-subquad}
For $1<p<2$ the logarithmic coefficient is evaluated at the limiting law through \cref{prop:pla-eval}, in the notation $H(A)=B_2(A)-c_{\rm hist}(A)$ of \eqref{planar:eq:consolidated-response}.
After the verification of (N1)--(N6) in \cref{planar:sec:sub-micro}, \cref{lem:pla-compare} gives the analogue of the two transfers above, and conditioning on enlarged counts gives the uniform quadratic expansion \eqref{planar:eq:micro-reference-expansion}, which is hypothesis (V1) of \cref{prop:pla-eval} with $q=1$; (V2) is \eqref{planar:eq:sub-block-close} together with \eqref{planar:eq:sub-map-rate}, and (V3) is \eqref{planar:eq:sub-map-tail} with the activity thresholds $d_0=\delta_0=l^{-a}$, $d_1=H_0=l^a$ of that verification.
\Cref{prop:pla-eval}(a) with $q=1$ evaluates the logarithmic coefficient at the limiting law with error $o(1/\log t)$ and the finite part by $\E H(A(X_1))$, and \eqref{planar:eq:sub-negative} gives $\E\sqrt{\det A(X_1)}=a_p$.
This proves
\begin{equation}\label{planar:eq:sub-response}
 b^{2-p}\bigl(F_p(L)-C_p(t)\bigr)=\frac{pK_p}{4\pi}\log t+\E H(A(X_1))+o(1).
\end{equation}
Finally $C_p(t)=G_p(L/t)+o(b^{p-2})$ and the Gaussian histogram expansion of \cref{planar:sec:sub-hist} give
\[
 C_p(t)=K_p b^p+
 \left(B_p^{\rm G}-\frac{pK_p}{4\pi}\log t\right)b^{p-2}
       +o(b^{p-2}).
\]
Indeed $b_{L/t}^2=b^2-(\log t)/(2\pi)$ and $(\log t)^2/b^2\to0$.
Adding \eqref{planar:eq:sub-response} gives \eqref{planar:eq:target} with exactly \eqref{planar:eq:consolidated-B}.
In this range the quantitative coupling and truncated negative moment permit direct cancellation at the coarse mesh; the balanced Poisson statement is \cref{sub:pla-poisson-torus}.

\paragraph*{Identification of $B_p$}
For every fixed $p>1$, \cref{prop:pla-eval}(b) gives the angular average
at $q=1$. Using $B_2(\T^2)=\beta^{\rm Xu}_{\rm sd}+h_{\T^2}$
from \eqref{planar:eq:micro-xu-metric-input}, this reads
$\E H(A(X_1))=a_p[B_2(\T^2)-c_{\rm hist}+c_p^{\rm shape}]$.
Inserting it in \eqref{planar:eq:consolidated-B} gives
\begin{equation}\label{eq:pla-torus-calibration}
 B_p=a_pB_2(\T^2)+\frac{\Gamma_p}{2\pi}+a_pc_p^{\rm shape}.
\end{equation}
At $p=2$, $K_2=1$, $A=I$ and $\Gamma_2=0$, so the two histogram
constants cancel and the formula gives $B_2(I)$.

\subsubsection{Quadratic calibration on closed surfaces}\label{sub:pla-calibration-proof}

Use the uniform weighted reference of \cref{sub:pla-subtraction} conditionally on $\mathcal F_S$: this is hypothesis (V1) of \cref{prop:pla-eval} (the expansion \eqref{eq:pla-HmA}, with $\beta^{\rm Xu}_m=\beta^{\rm ref}_m$ by \cref{cor:pla-ref-id}).
Hypotheses (V2) and (V3) are (N2)(b),(c),(d) as verified for the marked surface in \cref{sub:pla-freezing}: the coupling of $j$ to $\sqrt qX_1$, the freezing rate of \cref{lem:pla-decouple}(c), and \eqref{surfaces:eq:j-tail}.
For the quadratic identity on the same partition, subtract
$\mathcal C_{2,m}(t)=qV_\ell+o(1)$ from Xu's formula
$F_{2,m}=qb^2+\beta_m^{\rm Xu}+qh_M+o(1)$. By
\eqref{surfaces:eq:hist-quadratic-trace} this gives
\begin{equation}\label{surfaces:eq:quadratic-residual}
 F_{2,m}-\mathcal C_{2,m}(t)=\frac{q\,\overline{\log t}}{2\pi}
      +\beta_m^{\rm Xu}+q(h_I-c_{\rm hist}(I))+o(1).
\end{equation}
The residual at power $p$ is \eqref{surfaces:eq:micro-final}.
Apply \cref{prop:pla-eval}(c) to obtain \eqref{eq:pla-calib-diff}.
Both quadratic arguments equal $qb^2+O(\log t)$, by Xu's surface
formula and \eqref{eq:pla-coarse}.
Taylor's formula with quadratic remainder $O(b^{p-4}(\log t)^2)=o(b^{p-2})$, together with the relative coarse expansion \eqref{eq:pla-coarse}, gives the calibration in \cref{thm:pla-calibration}.
The quadratic expansion is the formula of
\cite[Corollary~2]{Xu2026} in the units of \cref{sub:pla-setting}.
\subparagraph{The equal-weight reference.}\label{sub:pla-surface-proof}\label{proof:surfaces-s8}

For unit marks one may also use \eqref{surfaces:eq:ref-mean} in \eqref{surfaces:eq:micro-final}: this is hypothesis (V1) of \cref{prop:pla-eval} with $q=1$, $\mathcal H_1(A)=H_{\rm flat}(A)$ (the matrix $A_B$ is as in \cref{lem:pla-compare}).
On the enlarged good event $\rho_B=1+O(b/S)$, the error in \eqref{surfaces:eq:ref-mean} has the same property, and the seam area is $o(1/\log t)$.
Hypotheses (V2), (V3) are \eqref{surfaces:eq:freeze-rate} together with the polynomial $L^1$ coupling of $j$ to the rotation-invariant law of $X_1$ and the bounded $p$-moments in \cref{sub:pla-surf}, and, for $p<2$, \eqref{surfaces:eq:j-tail}.
The quadratic identity needed in \cref{prop:pla-eval}(c) is
\eqref{surfaces:eq:quadratic-residual} with $q=1$. Thus
\begin{equation}\label{surfaces:eq:relative-micro-final}
 b^{2-p}(F_{p,M}-C_{p,M}(t))
   =a_p(F_{2,M}-C_{2,M}(t))+a_p c_p^{\rm shape}+o(1).
\end{equation}

The same Taylor argument then gives the calibration at $q=1$.

\subsubsection{Absolute surface expansions and comparisons}\label{sub:pla-main-proof}

Inserting the quadratic expansion into the calibration and expanding
$x\mapsto K_px^{p/2}$ at $qb^2$ gives
\[
 K_p\beta_{n,2,m}(M)^{p/2}
 =K_pq^{p/2}b^p
 +a_pq^{(p-2)/2}(\beta^{\rm Xu}_m+qh_M)b^{p-2}
 +o(b^{p-2}).
\]
Adding the shell and shape terms gives $C_{p,m}$ and the coefficient
$q^{p/2}a_ph_M$ of the marked expansion.

For unit marks, the independent torus calculation gives
\eqref{eq:pla-torus-calibration}. Since
$B_2(\T^2)=\beta^{\rm Xu}_{\rm sd}+h_{\T^2}$, it follows that
$B_p=C_{p,1}+a_ph_{\T^2}$. The marked expansion at $q=1$ now
gives \eqref{surfaces:eq:target}. The calibration at $q=1$ gives
\eqref{surfaces:eq:renorm} using the same torus identity.

As normalization checks, at $p=2$ the Bellman Hessian is
$2I$, the relaxed shell error and the shape term vanish,
and $a_2=1$. On the unit-area round sphere the eigenvalues
are $4\pi k(k+1)$ with multiplicity $2k+1$. Summing the
reciprocals with multiplicity through degree $m$ gives
$(\mathsf H_m+\mathsf H_{m+1}-1)/(4\pi)$, where $\mathsf H_m$
is the $m$th harmonic number. Thus the sharp finite part is
$(2\gamma_{\rm E}-1-\log(4\pi))/(4\pi)$, and \eqref{surfaces:eq:v}
gives $h_M=(\gamma_{\rm E}-1-\log(4\pi))/(4\pi)$ with the
heat convention in \eqref{surfaces:eq:target}.

\begin{proof}[Proof of \cref{cor:pla-relative}]
Subtract the expansions of \cref{thm:pla-main} for $M$ and $M'$; the constants $K_p$, $C_{p,m}$ and the leading term are the same, so only the term $q^{p/2}a_p(h_M-h_{M'})b_n^{p-2}$ survives.
\end{proof}

\begin{proof}[Proof of \cref{cor:pla-bipartite}]
By \cref{thm:pla-main} with $q=2$ and with $q=1$,
\[
 B_{n,p}-2^{p/2}S_{n,p}=\bigl[C_{p,\Exp}-2^{p/2}C_{p,1}\bigr]b_n^{p-2}+o(b_n^{p-2}),
\]
because the leading terms $2^{p/2}K_pb_n^p$ cancel and the $h_M$ terms $2^{p/2}a_ph_M$ cancel.
The shell and shape terms in $C_{p,\Exp}$ cancel their counterparts in
$2^{p/2}C_{p,1}$. The remaining difference is
\[
 C_{p,\Exp}-2^{p/2}C_{p,1}
 =a_p2^{(p-2)/2}\bigl(\beta^{\rm Xu}_{\rm bip}-2\beta^{\rm Xu}_{\rm sd}\bigr).
\]
The identification of the exponential-mark cost with the expected bipartite cost is \cref{thm:resp-xu} (input (I6)(ii)) and \cref{prop:resp-normalization}.
\end{proof}

% End sections/planar_assembly

% Begin sections/planar_variants
\subsection{Fixed-count and balanced Poisson variants}\label{sec:pla-poisson}

One size-bias argument transfers the fixed-count expansions of
\cref{sec:pla-assembly} to balanced Poisson counts. The square-torus
unit-mark case also uses leave-one-out monotonicity for the converse.
The final subsection isolates the open next-order question for the
square torus at $p=1$.

\subsubsection{Size bias and the balanced Poisson model}\label{sub:pla-poisson-lemma}

\begin{planarlemma}[Poisson size bias]\label{lem:pla-poisson}
Let $1<p<\infty$, $s=p/2$, and let $u_k\in[0,\Delta^p]$ for $k\ge1$, $u_0=0$ (the expected $p$-th power cost between probability measures on a space of diameter $\Delta<\infty$).
Put $b(x)^2=\log x/(4\pi)$ and $H(x)=A_1b(x)^p+A_2b(x)^{p-2}$ for $x>1$ with constants $A_1,A_2$, and let $N$ be Poisson of mean $n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $n^{s-1}\E[Nu_N]=n^s\E u_{1+N}$. If $k^su_k=H(k)+o(b(k)^{p-2})$ as $k\to\infty$, then $n^s\E u_{1+N}=H(n)+o(b(n)^{p-2})$.
\item If in addition $u_{k+1}\le u_k$ for all $k\ge1$, then $n^s\E u_{1+N}=H(n)+o(b(n)^{p-2})$ implies $n^su_n=H(n)+o(b(n)^{p-2})$.
\end{enumerate}
\end{planarlemma}
Part (b) is the converse for the torus only, where monotonicity of the mean cost holds.
\begin{proof}
(a) By size bias for the Poisson law, $\E[Nu_N]=n\E[u_{1+N}]$.
On the window $|1+N-n|\le2n^{2/3}$ put $m=1+N$: then $n^su_m=(n/m)^s[H(m)+o(b(m)^{p-2})]$ with the little-oh uniform in the window, $(n/m)^s=1+O(n^{-1/3})$ and $|H(m)-H(n)|\le Cn^{-1/3}b(n)^{p-2}$, so $n^su_m=H(n)+O(n^{-1/3}b(n)^p)+o(b(n)^{p-2})=H(n)+o(b(n)^{p-2})$.
Outside the window the Poisson tail is $O(\exp(-cn^{1/3}))$ and $n^su_{1+N}\le n^s\Delta^p$ is polynomial in $n$.
(b) Take $n_\pm=n\pm\lfloor n^{2/3}\rfloor$. Except with probability $O(\exp(-cn^{1/3}))$, $1+\mathrm{Pois}(n_-)\le n\le1+\mathrm{Pois}(n_+)$ in their respective comparisons, so by monotonicity and boundedness $u_n$ is squeezed between the corresponding Poisson averages up to exponentially small errors; multiplying by $n^s$ and using the estimate on $H$ of (a) proves the claim.
\end{proof}

\subsubsection{The three settings}\label{sub:pla-poisson-settings}

\subparagraph{The square torus.}\label{planar:sec:poisson-transfer}\label{sub:pla-poisson-torus}
Put $n=L^2$ and $u_m=\E W_p^p(dx,\mu_m)$ on the unit torus ($\Delta=\sqrt2/2$), so that $F_p(\sqrt m)=m^su_m$.
For Poisson $M$ of mean $n$, scaling and size bias give exactly $F_p^{\mathrm P}(\sqrt n)=n^{s-1}\E[Mu_M]=n^s\E u_{1+M}$.
Also $u_{m+1}\le u_m$ by convexity in the target and averaging the $m+1$ leave-one-out empirical measures.
With $H(x)=K_pb(x)^p+B_pb(x)^{p-2}$, \cref{lem:pla-poisson}(a) and (b) show that the expansion \eqref{planar:eq:target} of $F_p$ and the corresponding expansion of $F_p^{\mathrm P}$ are equivalent in the normalization \eqref{planar:eq:poisson}, with the same $B_p$; in particular the balanced Poisson part of \cref{thm:pla-unit-torus} follows from its fixed-count part.

\subparagraph{Closed surfaces, unit marks.}\label{sub:pla-poisson-surface}
For the balanced Poisson model on the unit surface let $N$ have mean $n$, sample $N$ i.i.d.\ uniform points and balance the continuous mass with the realized $N$.
With $u_k=\E W_{p,g}^p(\mu,\mu_k)$ and total mass in the cost, the normalized expression is $n^{p/2-1}\E[Nu_N]=n^{p/2}\E u_{1+N}$, and $k^{p/2}u_k=F_{p,M}(k)$.
\Cref{lem:pla-poisson}(a) with $\Delta=\operatorname{diam}(M,g)$ and $H(x)=K_pb(x)^p+[B_p+a_p(h_M-h_{\T^2})]b(x)^{p-2}$ gives the same expansion in the balanced Poisson model (connectedness gives the finite intrinsic geodesic cost; no orientation is needed).

\subparagraph{Marked surface: proof of \cref{prop:pla-poisson}.}
Conditionally on $N=k>0$, after normalizing the target to a probability the total mass is independent of it and has mean $k$ (exactly $k$ for unit marks); hence the expected balanced cost, normalized as in \cref{sub:pla-setting}, equals $n^{p/2-1}\E[Nu_N]$, with $u_k$ the expected probability cost with $k$ marked sites.
Here $k^{p/2}u_k=\beta_{k,p,m}(M)=H(k)+o(b_k^{p-2})$ with $H(x)=q^{p/2}K_pb(x)^p+(C_{p,m}+q^{p/2}a_ph_M)b(x)^{p-2}$ by \cref{thm:pla-main}, and $u_k\le\operatorname{diam}(M,g)^p$.
\Cref{lem:pla-poisson}(a) gives the same expansion for $\beta^{\rm P}_{n,p,m}(M)$, with no monotonicity assumption on normalized marks.\qed

% End sections/planar_variants

\clearpage
\setcounter{secnumdepth}{3}
\section{Transient allocations}\label{part:transient}\label{sec:transient}

% Begin sections/transient
In $d\ge3$ the strictly convex exponential-mark allocations considered
here have a stationary Euclidean limit at unit intensity. Their
displacements remain microscopic. The macroscopic response is
determined by the effective conductivity of that allocation, obtained
from the convergence of graph energies. The passage from that
conductivity to the response at two inserted sites also requires
positive-time heat convergence and bounds for the time integral.

The two integrated tag laws use the same stationary form. The deck
law keeps the insertions separated, and the independent law requires
short-time averaging over stages. The quantitative quadratic
estimates in \cref{proof:cover-graphs} use a separate reach argument
and give error bounds down to shrinking scales. Those bounds enter
the quadratic cover and diagonal proofs.

\subsection{Setting and conventions}\label{sec:tra-setting}

Throughout, $d\ge3$ and $T=\T^d=\R^d/\Z^d$ is the cubic torus of volume one with its shortest-lift distance $d_T$. For $L>0$ we write $LT$ for the torus of side $L$. For an amount of mass $m$ at a site we write $m_i$ for the mark of the site $y_i$; the marks are independent of the sites. The cost is $c_p(\xi)=|\xi|^p$ with $g_p(\xi)=\nabla c_p(\xi)=p|\xi|^{p-2}\xi$. We write $\beta_{N,p,m}=N^{p/d}H_{N,p,m}(T)$ as in \cref{sec:response}; for $m\sim\Exp(1)$ it is the bipartite quantity of \cref{thm:tra-exp} (the identification is made in \cref{sec:response}, via Xu's identity \cite{Xu2026}).

\paragraph{Stationary allocations and conductances.}\label{sec:tra-stationary}
Let $\Phi$ be a Poisson process of unit intensity on $\R^d$ with independent
marks of law $m$, either $\Exp(1)$ or $\delta_1$. The stationary optimum
allocates Lebesgue measure to the marked process $\sum_i m_i\delta_{y_i}$,
so $|C_i|=m_i$. For exponential marks, \cref{powers:sec:hybrid-recovery}
proves existence, uniqueness and the equivariant factor property for
$d>2$ and $p>1$. The distance and concave ranges use
\cref{proof:powers-s13,proof:powers-s23}.
For unit marks the identification of the stationary optimum is an input that is not established here. Write $\xi_i(x)=x-y_i$. For two cells with common interface $F_{ij}$, counted once as an unoriented contact, put
\[
 \tau_{ij}=|g_p(x-y_i)-g_p(x-y_j)|,\qquad
 a_{ij}=\int_{F_{ij}}\frac{\dd\mathcal H^{d-1}(x)}{\tau_{ij}(x)}.
\]
These full-gradient conductances are those of \cref{sec:resp-hessian}.
In particular $g_2(\xi)=2\xi$. The matrix $A$ is the unnormalized Laplacian,
and the form sums $a_{ij}(\phi_j-\phi_i)^2$ over unoriented faces.

Write $\langle\sum_e\cdot\rangle$ for expected intensity per physical unit
volume, assigning half of each edge to each endpoint. Take $z_i=y_i$
for $1<p<3$, and also in the distance and concave ranges where the
conductivity is identified. For $p\ge3$, join pairs within a fixed
sufficiently small physical radius and let $z_i$ be the centroid of the
finite cluster containing $y_i$. The affine increment vanishes on edges
within a cluster. On the other edges the original separation is bounded
below by the joining radius, which gives finite affine trial energy
even for singular conductances. For a unit vector $v$ define
\begin{equation}\label{eq:tra-kappa}
 k_{d,p,m}=\inf_\psi\ \Big\langle\sum_{ij}a_{ij}\big(v\cdot(z_j-z_i)+\psi_j-\psi_i\big)^2\Big\rangle ,
\end{equation}
where the infimum is over bounded translation-covariant site observables
with finite gradient energy, or their gradients' closure in the
conductance-weighted edge space. In the centroid regime the value is
independent of the sufficiently small joining radius, by the
stationary comparison in
\hyperref[powers:par:stationary-centroid-closure]{\ref*{proof:powers-s8}},
for exponential marks.
Rotation invariance of the optimum makes the tensor $k_{d,p,m}I$ for exponential marks.
The positivity bound uses the flux comparison in
\cref{powers:sec:power-stiffness} and the finite-form identification
in the relevant regime, for exponential marks.
We write $k_{d,p,\Exp}$ and $k_{d,p,\mathrm{unit}}$ for the
conductivities for $\Exp(1)$ and $\delta_1$, respectively.
At $p=2$ the affine and flux bounds give
$k_{d,2,\Exp}=1/2$.
In the established exponential-mark regimes the bulk constant
$e_{d,p,\Exp}$ is the expected stationary optimal $p$-cost per unit volume.
For quadratic unit-mark matching, $e_{d,2,\mathrm{unit}}$ in
\cref{cor:cov-flat} denotes the fixed-count bulk limit. Its identification
with a stationary cost intensity is conditional.

\emph{Notation.} The conductivity is denoted $k_{d,p,m}$, the normalized mass shares $\pi_i$, and the vertex speed $b_i$; $\tau_{ij}$ is the face quantity $|g_p(x-y_i)-g_p(x-y_j)|$ (the letter $h$ being reserved for the microscopic length). The displacement vector is denoted $\xi_i(x)=x-y_i$, and the index of the background type in \cref{eq:tra-tel-exp} is denoted $\mathsf j$, so as not to clash with the conductivity $k$.

\subsection{Local recovery and displacement bounds}

The construction starts with the Euclidean stationary allocation and its
source repair (\cref{proof:powers-s4,proof:powers-s5}). The local-limit
argument identifies the bulk costs on flat rectangular tori and in the
curved double-cover arrays. For the two integrated exponential
replacement laws, the relative-error approximation yields all fixed
displacement moments and two-ended contact bounds
(\cref{proof:powers-s6}). The separate three-dimensional iid
single-Gamma result supplies displacement moments in its own ensemble.

\subsection{Form convergence and tagged heat response}

Affine recovery uses the site coordinates for $1<p<3$ and cluster
centroids for $p\ge3$ (\cref{proof:powers-s7,proof:powers-s8}). These
proofs identify the limiting form with conductivity
\eqref{eq:tra-kappa}, including the passage through local frames in the
curved arrays. With the geometry-adjusted speeds, the intrinsic metric
and the heat estimates give positive-time point-kernel convergence
(\cref{proof:powers-s9,proof:powers-s10}).

The two heat integrals used later have different averaging requirements.
The deck pair stays at positive macroscopic separation and its response
converges uniformly in the replacement stage. Independent insertions
can be close. Their short-time estimate uses exchangeability after
averaging the stages. Both limits, with the normalization of the
centered inverse, are stated in \cref{powers:prop:integrated-tag-response}.
They supply the strictly convex exponential comparisons in
\cref{sec:cov-exp,sec:tra-exp}. The derivative of the
exponential conductivity at the quadratic power uses the stationary
Dirichlet and Thomson bounds in \cref{proof:powers-s12}.
The distance and concave-cost arguments are given in \cref{proof:power-endpoints}.

% End sections/transient

\clearpage
\setcounter{secnumdepth}{4}
\section{Separated response and spectral geometry}\label{part:spectral}

% Begin sections/covers
\subsection{Spectral comparisons under finite covers}\label{sec:covers}

The replacement identity reduces the cost difference to two types of
pairs, those formed by independent insertions and those lying in one
fiber. Centering cancels the independent continuum contribution.
The remaining Green entries are off the diagonal. Heat lifting turns
their fiber sum into a spectral difference because the cover and
the base have the same local heat coefficients per unit volume.

Both the quadratic finite-cover proof and the strictly convex
exponential double-cover proof use this cancellation. The former
uses quantitative estimates on the quadratic graphs of the complete
replacement families. The latter uses the integrated tagged response
from the stationary conductivity. The same homothety converts both
answers from the pulled-back metric to volume one.

\subsubsection{The relative spectral invariant}\label{sec:cov-main}

Throughout, $(M,g)$ is a smooth closed connected Riemannian manifold of dimension $d\ge2$ with $\vol(M)=1$, and $\pi:D\to M$ is a connected $r$-sheeted Riemannian cover, where $D$ carries the pulled-back metric, so that $\vol(D)=r$. We write $D_1=(D,r^{-2/d}g_D)$ for its volume-one rescaling. The cover is not assumed to be regular. For a closed Riemannian manifold $X$, let $0=\lambda_0<\lambda_1\le\lambda_2\le\cdots$ be the eigenvalues of $-\Delta_X$, and let
\[
\zeta_X(s)=\sum_{\lambda_k>0}\lambda_k^{-s},\qquad a_X=\Res_{s=1}\zeta_X(s),\qquad Z_X=\FP_{s=1}\zeta_X(s).
\]
For the pulled-back metric on $D$, the relative invariant is
\[
 \mathcal Z_r(D,M)=Z_D/r-Z_M.
\]
The heat kernel $K_X(t,x,y)$ is the kernel of $e^{t\Delta_X}$ with respect to the Riemannian volume, and
\begin{equation}\label{eq:cov-green-norm}
G_X(x,y)=\int_0^\infty\Bigl(K_X(t,x,y)-\frac1{\vol(X)}\Bigr)\dd t\qquad(x\ne y)
\end{equation}
is the Green function of $-\Delta_X$ normalized by $\int_XG_X(x,y)\,\dd y=0$. The marks are either all equal to one or i.i.d.\ $\Exp(1)$, and $q=\E m^2$ equals $1$, respectively $2$. The quantities $H_{N,2,m}(\cdot)$ and $\beta_{N,2,m}(\cdot)=N^{2/d}H_{N,2,m}(\cdot)$ are those of \cref{sec:response}.

\subsubsection{The spectral identity for covers}\label{sec:cov-spectral}

\begin{lemma}[Heat lifting and the fiber Green sum]\label{lem:cov-fiber}
Let $\pi:D\to M$ be a connected $r$-sheeted Riemannian cover of a smooth
closed connected manifold, with the pulled-back metric on $D$.
For every $t>0$, $x\in D$ and $z\in M$,
\begin{equation}\label{eq:cov-lift}
 \sum_{y\in\pi^{-1}(z)}K_D(t,x,y)=K_M(t,\pi x,z).
\end{equation}
This holds for regular and nonregular covers. Distinct points of a fiber
are uniformly separated, and the sum over ordered distinct fiber pairs
satisfies
\begin{equation}\label{eq:cov-fiber-sum}
\int_D\sum_{\substack{y\in\pi^{-1}(\pi x)\\y\ne x}}
 G_D(x,y)\,\dd V_D(x)=rZ_M-Z_D .
\end{equation}
\end{lemma}

\begin{proof}
The Laplacian commutes with lifting along a local isometry. Applying
uniqueness of the heat equation to lifted data and changing variables
in the heat integral gives the lifting identity for every base endpoint.
A minimizing geodesic between distinct points of a fiber projects to a
loop. A loop shorter than the base injectivity radius lies in a
contractible normal ball and cannot switch lifts. This gives uniform
separation.

Taking $z=\pi x$ in \eqref{eq:cov-lift} and integrating in $x$ gives
\[
 r\Tr e^{t\Delta_M}-\Tr e^{t\Delta_D}
 =\int_D\sum_{\substack{y\in\pi^{-1}(\pi x)\\y\ne x}}
 K_D(t,x,y)\,\dd V_D(x).
\]
The Gaussian upper bound at the fiber separation makes this difference
$O(t^{-d/2}e^{-c/t})$ at zero, so every local heat coefficient cancels.
Centering each off-diagonal kernel by $1/\vol(D)$ subtracts $r-1$
from the integral. The resulting difference
\[
 F(t)=r(\Tr e^{t\Delta_M}-1)-(\Tr e^{t\Delta_D}-1)
\]
is bounded at zero and decays exponentially at infinity. Its Mellin
transform is holomorphic on $\Re s>0$ and equals
$\Gamma(s)(r\zeta_M(s)-\zeta_D(s))$ for $\Re s>d/2$. Thus $r\zeta_M-\zeta_D$ is
regular at one and $a_D=ra_M$. Even when the individual zeta functions
have poles, the value of the difference at one is the difference of the
finite parts. Since $\Gamma(1)=1$, we obtain
$\int_0^\infty F(t)\,\dd t=rZ_M-Z_D$.
Absolute integrability of the centered kernels on the separated fiber
set allows the time integration inside the fiber integral, giving
\eqref{eq:cov-fiber-sum}.
\end{proof}

For $r\ge2$, take a uniform base point and a uniform ordered pair of
distinct points in its fiber. The mean of $G_D$ is the integral in
\eqref{eq:cov-fiber-sum} divided by $\vol(D)(r-1)$.
A uniform unordered pair gives the same mean by symmetry. A regular
cover allows the inner sum to be indexed by nonidentity deck
transformations. In particular, if $\vol(M)=1$ then
\[
 \mathcal Z_r(D,M)
 =-\frac1r\int_D\sum_{\substack{y\in\pi^{-1}(\pi x)\\y\ne x}}
   G_D(x,y)\,\dd V_D(x).
\]

\begin{lemma}[Homothety]\label{lem:cov-homothety}
For a cover as in \cref{lem:cov-fiber} with $\vol(M)=1$,
let $D_1=(D,r^{-2/d}g_D)$. Then
\[
 \zeta_{D_1}(s)=r^{-2s/d}\zeta_D(s),\qquad
 Z_{D_1}=r^{-2/d}\Bigl(Z_D-\frac2d\,a_D\log r\Bigr),\qquad a_D=ra_M.
\]
Consequently,
\[
 \mathcal Z_r(D,M)=r^{2/d-1}Z_{D_1}-Z_M+\frac2d\,a_M\log r.
\]
For a dilation $\lambda X$ of a closed connected $d$-manifold $X$ by
a length factor $\lambda$, its Green kernel in the corresponding points
is $\lambda^{2-d}G_X$.
\end{lemma}

\begin{proof}
Rescaling the metric by $r^{-2/d}$ multiplies the eigenvalues by
$r^{2/d}$. The linear term in the expansion of $r^{-2s/d}$ at one
multiplies the pole of $\zeta_D$ and contributes
$-r^{-2/d}(2/d)a_D\log r$ to the finite part. Substitution of
$a_D=ra_M$ gives the relative formula. For the Green kernel, a length
dilation by $\lambda$ scales the Laplacian by $\lambda^{-2}$ and the
volume by $\lambda^d$. Thus $\lambda^{2-d}G_X$ solves the dilated
Green equation with its volume mean still zero.
\end{proof}

\subsubsection{The quadratic comparison on finite covers}

\begin{theorem}\label{thm:cov-main}
Let $\pi:D\to M$ be a connected $r$-sheeted Riemannian cover of a closed
connected smooth $d$-manifold $M$ with $\vol(M)=1$, $d\ge2$. Give $D$ the
pulled-back metric $g_D$. Write $H_{rN,2,m}(D,g_D)$ for the expected
quadratic cost for $rN$ sites on $(D,g_D)$ with source $\dd V_{g_D}/r$
and normalized target masses. For either unit marks or independent
exponential marks of mean one, with $q=\E m^2$,
\[
 N\bigl(H_{rN,2,m}(D,g_D)-H_{N,2,m}(M)\bigr)
 =q\mathcal Z_r(D,M)+o(1)\qquad(N\to\infty).
\]
\end{theorem}

The proof uses the complete-family reach estimate \cref{prop:cov-reach}
and the quantitative graph Green estimates of \cref{prop:cov-green}.
The analytical inputs include the harmonic approximation of
Otto--Prod'homme--Ried~\cite{OPR}, the graph Davies estimate of~\cite{BHY},
and heat-kernel and Rosenthal bounds.

\begin{remark}\label{rem:cov-main}
Since $H_{rN,2,m}(D,g_D)=r^{2/d}H_{rN,2,m}(D_1)$, the left-hand side is
$N^{(d-2)/d}(\beta_{rN,2,m}(D_1)-\beta_{N,2,m}(M))$. Thus the theorem
is equivalent to
\begin{equation}\label{eq:cov-main}
 \beta_{rN,2,m}(D_1)-\beta_{N,2,m}(M)
 =qN^{-(d-2)/d}\mathcal Z_r(D,M)+o\bigl(N^{-(d-2)/d}\bigr).
\end{equation}
The formula in terms of the two unit-volume spectra is given by
\cref{lem:cov-homothety}.
Comparisons between two covers of a common base, or between two manifolds
with a common cover and equal volume, follow by subtraction. In dimension
two the logarithmic term accounts for the change from $\log N$ to
$\log(rN)$ (\cref{cor:cov-planar}).
\end{remark}

\subsubsection{The Laguerre graph and conductance conventions}\label{sec:cov-graph}

Let $D$ be a closed connected smooth Riemannian $d$-manifold of volume $V$, $d\ge2$, and let $\{C_i\}$ be the Laguerre partition of $D$ for the cost $d_g^2$, with distinct sites $y_i$, positive volumes $v_i=|C_i|$ and weights $w_i$. We assume, as in \cref{thm:resp-hessian}, that all active contacts are shorter than the injectivity radius and that multiple ties have null surface measure. Let $H$ denote the maximal length of an active contact, let $F_{ij}$ be the common face of $C_i$ and $C_j$, and put $\ell_{ij}(x)=|\log_xy_i-\log_xy_j|$.

\begin{definition}[Laguerre graph]\label{def:cov-graph}
The \emph{conductances}, the \emph{vertex flux}, the \emph{vertex speed} and the \emph{total speed} are
\begin{equation}\label{eq:cov-graph-def}
a_{ij}=\int_{F_{ij}}\ell_{ij}^{-1}\,\dd\mathcal H^{d-1},\qquad
\vartheta_i=\frac1{2d}\sum_{j}\int_{F_{ij}}\ell_{ij}\,\dd\mathcal H^{d-1},\qquad
b_i=v_i+\vartheta_i,\qquad B=\sum_ib_i .
\end{equation}
The conductance Laplacian $A$ acts by $(Af)_i=\sum_ja_{ij}(f_i-f_j)$, with Dirichlet form $\cE(f)=\frac12\sum_{i,j}a_{ij}(f_i-f_j)^2$. The graph generator is $\mathcal L=-b^{-1}A$ with semigroup $P_t=e^{t\mathcal L}$; $P_t(i,j)$ denotes the density of $P_t$ relative to $b$, so that $P_tf(i)=\sum_jP_t(i,j)\,b_jf_j$. Norms are $\|f\|_{p,b}^p=\sum_ib_i|f_i|^p$, and $b(S)=\sum_{i\in S}b_i$. For the volume shares $p_i=v_i/V$ the \emph{$p$-centered graph Green pairing} is
\[
G^p_{ij}=\Bigl\langle\frac{e_i-p}{b},(-\mathcal L)^{-1}\frac{e_j-p}{b}\Bigr\rangle_b ,
\]
the inverse being taken on the $b$-mean-zero subspace.
\end{definition}

\begin{remark}[Conductance convention]\label{rem:cov-convention}
The conductances in \eqref{eq:cov-graph-def} use the doubled quadratic convention
of \eqref{eq:resp-a-quad}. Thus $A=2A^{\rm resp}$, where $A^{\rm resp}$ is the
cell-volume derivative. At the optimum $p_i=v_i/V=\pi_i$ is the mass share.
By \eqref{eq:resp-finite-green}, $G^p_{ij}=(e_i-p)^TA^+(e_j-p)$, so
\eqref{eq:resp-graph} gives the Hessian $2\rho^{-1}G^p_{ij}$ for the cost on
this metric, where $\rho=\sum_jm_j/V$. Here $p$ in $G^p$ denotes the volume
shares and the cost exponent is $2$.
\end{remark}

The quantitative estimates for the Laguerre graphs above are proved in
\cref{proof:cover-graphs}. We use complete-family reach, followed by
heat and Green convergence on the resulting diagrams.

\subsubsection{Proof of the quadratic comparison}\label{sec:cov-proof}

We now assemble the proof of \cref{thm:cov-main}. For $r=1$ the two costs
are equal. Take $r\ge2$ and set $h=N^{-1/d}$.

\subparagraph{Replacement and generic diagrams.}
Apply \cref{prop:resp-replacement} at length scale $h^{-1}$.
The lift of the raw balanced cost identifies the all-fiber endpoint
with the base problem. Replacing a shared-mark fiber by $r$
independent marked sites preserves each single-label marginal, so
the first-order increments cancel in expectation. The remaining
terms in \eqref{eq:resp-cover} are the independent-minus-shared
mixed increments. Splitting a group difference into pairs gives a conditional background consisting of $k$ complete independent groups, $N-1-k$ complete fiber groups, and at most $r-2$ earlier labels of the active group. Complete groups are independent, each site is uniform, and their multiplicity is bounded. Tags are integrated under the two ordinary pair laws of \cref{prop:resp-tags}; the shared-mark law carries the factor $q$. By the slice estimate of \cref{prop:resp-slice}, the exact absolute slice-Hessian mass over a rectangle of side lengths $a,b$ is at most $K(a+b)$, uniformly in the background. Hence background marks, or exponential endpoint marks, exceeding $C_A\log N$ can be discarded at the level of the cost with error $O(N^{-A})$, for any prescribed $A$, after increasing $C_A$. For a repeated exponential pair the original shared mark is tilted by
its square divided by $q$, so earlier labels of that family retain a
Gamma$(3,1)$ mark before the jitter. This law has the same required
exponential upper tail up to a polynomial factor.

Independently jitter every existing background capacity, including earlier active labels, by a uniform variable on $(0,N^{-4})$, using the same jitter in all four evaluations of the mixed difference and leaving the two endpoint capacities unchanged. The macroscopic cost is globally Lipschitz in capacities, so the change per term is $O(NN^{-4})$; after physical scaling and the fixed-$r$ averaged telescope it is $o(h^{d-2})$. Jitter preserves the reach estimate of \cref{prop:cov-reach}, whose statement already includes it. Conditional on sites and original capacities, the full positive capacity vector has a density after integration in the two tags.

For fixed distinct sites and weights with all active distances shorter than the injectivity radius, pair levels are smooth in short charts. On a fixed pair level, only countably many levels of a third cost difference can have positive hypersurface measure. Fubini in two independent weight differences shows that positive-measure triple ties occur for a null set of weights. The cell-volume map is locally Lipschitz, including at multiple ties, by the finite short pair-strip charts and their $O(\text{width})$ volume bound. Consequently $(S,w)\mapsto Sv(w)/|D|$ maps the exceptional weights, with arbitrary $S>0$, to a null set of capacities. The graph Hessian formula of \cref{thm:resp-hessian} therefore holds almost everywhere in the integrated jittered laws. Cell boundaries have finite perimeter and triple ties are surface-null, so cellwise divergence is legitimate. For a coincident diagonal variant, merge the tags first; their sum has a density.

\subparagraph{Reach and density on the complete families.}
Constants may depend on $D$, $r$, $d$ and the moment orders, but not on the replacement fraction. The stages of the replacement scheme, together with the tags and jitters just described, are covered by \cref{prop:cov-reach}. Its proof chooses the good event from the complete families alone, simultaneously over any prescribed polynomial number of balls and scales. Adding any bounded number of arbitrary tags of masses at most $C_A\log N$ changes the density numerator by at most $C\log N$, and the squared $H^{-1}$ contribution by at most $C\log^2N$ times that of a single atom. Thus the same event works uniformly over all endpoint tag masses at most $C_A\log N$ and all integration rectangles. Since $NR^d\ge ch^{-d\delta}$, these additions are negligible. Taking moments arbitrarily high, \eqref{eq:cov-good} and a global cost bound $\le h^{2-\delta/2}$ hold on this event with arbitrary polynomial failure probability, and \cref{prop:cov-reach} gives, uniformly through the replacement and tag rectangles,
\[
H:=\max\{\text{active contact length}\}\le h^{1-\varepsilon}
\]
with arbitrarily high polynomial probability. Bernstein and moment bounds also give $|S-rN|\le C_A\sqrt N\log N$ except with probability $O(N^{-A})$, where $S$ is the total mass.

\subparagraph{Graph estimates.}
On this event the Laguerre graph of \cref{def:cov-graph}, in the conductance convention of \cref{rem:cov-convention}, satisfies \cref{hyp:cov-diagram} as soon as the minimum-speed condition holds; \cref{prop:cov-green} then gives (in its proof) the uniform heat bounds \eqref{eq:cov-ultra} and \eqref{eq:cov-davies}, the heat convergence \eqref{eq:cov-heat}, and separated Green convergence, namely $G^p_{ij}\to G_D(y_i,y_j)$ for $d(y_i,y_j)\ge h^\alpha$. Integrating \eqref{eq:cov-heat} as in \hyperref[step:cov-green-integration]{Step~4} of that proof, the spectral gaps make the centered tails beyond $T$ an arbitrarily high power of $h$ after increasing its constant.

For Green pairings with $p_i=v_i/|D|$ replaced by $b_i/B$: by \eqref{eq:cov-speed}, bounded $\ell^1$ centered charges incur only $O(H)$ error when $b/B$ is replaced by $p$, as in \hyperref[step:cov-green-volume-centering]{Step~5} of the proof of \cref{prop:cov-green}.

\subparagraph{Averaging the tags.}
Since $b_i\ge v_i$, the lower tail $\P(\text{mark}\le a)$ of the raw positive mark is $O(a)$ for ordinary and integrated marks, including earlier size-biased shared marks. With $O(N)$ sites and total mass comparable to $N$, the condition $b_{\min}\ge h^\beta$ fails with arbitrarily small polynomial probability if the fixed exponent $\beta$ is chosen large enough. On the reach and density event but without this minimum-speed condition, use only the uniform spectral gap. For $p_i=v_i/|D|$,
\[
\|(e_i-p)/b\|_{2,b}\le b_i^{-1/2}+C,\qquad
|G^{\rm graph}_{ij}|\le CN(1+s_i^{-1/2})(1+s_j^{-1/2}),
\]
where $s_i,s_j$ are the two tag masses and the total-mass bound is used. The product belongs to $L^u$ for every $1<u<2$. For the repeated
exponential law, its joint density is bounded by
$\tfrac12e^{-(s_i+s_j)/2}$ since $\max(s_i,s_j)\ge(s_i+s_j)/2$.
The product of inverse powers $s_i^{-u/2}s_j^{-u/2}$ is integrable
against this bound. The independent exponential and fractional unit
laws have product densities, and the same inverse powers are integrable. H\"older's inequality and arbitrary polynomial control of the speed-bad probability therefore remove that event. On failure of the complete-family reach and density event, use instead the global rectangle bound $K(a+b)$ of \cref{prop:resp-slice} before insertion; mark tails were already removed at the cost level. Genericity exceptions are null by the jitter argument.

Choose $\varepsilon<2/(d+2)$. For independent tags the hypotheses of
the averaged early-time estimate in \cref{prop:cov-green} hold.
Indeed their integrated masses are independent of their iid uniform
positions, the inverse half-moments are finite, and $b_i\ge v_i\ge cN^{-1}s_i$
on the good event, likewise for $j$. \hyperref[step:cov-green-early-times]{Step~6} of the graph proof gives $o(1)$ for the
centered integral up to $\tau$, also after multiplication by the
bounded factor $\rho^{-1}$. The change of centering to $p$ costs $O(H)$.
From $\tau$ onward the integrated uniform heat error and the centered
tails are $o(1)$. The continuum centered heat kernel has exactly zero
mean for an independent uniform pair at each time. Moreover its
expected absolute integral is uniformly bounded, including as
$\tau\downarrow0$: before time one use positivity and the constant
mean of the uncentered kernel, and afterwards use the spectral gap.
The uniform bound $|\rho^{-1}-1|\le C N^{-1/2}\log N$ on the good event
therefore allows us to replace $\rho^{-1}$ by one. Removing the
good-event indicator from the continuum integral above $\tau$ costs
$o(1)$ by its uniform bound $C(1+\tau^{-d/2})$ and the arbitrary
polynomial failure bounds. Thus the independent-pair contribution
tends to zero. For repeated tags the fiber separation in
\cref{lem:cov-fiber} allows us to apply the uniform separated Green estimate of \cref{prop:cov-green}, and
$G_D$ is uniformly bounded at those separations. The same density and
good-event bounds give the mean of $G_D$ for a uniform ordered pair
of distinct fiber points, for both integrated mark laws.

\subparagraph{Spectral calculation.}
In the doubled convention of \cref{rem:cov-convention}, the physical
Hessian is $2h^{d-2}/\rho$ times the centered graph pairing on $D$.
Indeed, conductances scale by $h^{2-d}$ under the length dilation
$h^{-1}$. On the good event $\rho$ tends to one, and the preceding
estimates leave only the continuum shared-pair term. There are
$\binom r2$ pairs per stage, each with survival mass $q$ and the mean
for a uniform ordered pair. Dividing the sum over the $N$ stages by
$rN$ gives
\[
 -\frac{q h^{d-2}}{r}\int_D
     \sum_{\substack{y\in\pi^{-1}(\pi x)\\y\ne x}}
        G_D(x,y)\,\dd V_D(x)+o(h^{d-2}).
\]
Here the factor two in the Hessian converts $\binom r2$ to the
$r(r-1)$ ordered pairs used in the mean. The sign is the subtraction
of the shared increment in \eqref{eq:resp-cover}. By
\cref{lem:cov-fiber}, this is $q h^{d-2}\mathcal Z_r(D,M)+o(h^{d-2})$,
which gives \eqref{eq:cov-main} and \cref{thm:cov-main}. \qed

\subsubsection{Exponential marks on double covers}\label{sec:cov-exp}

\subparagraph{Response at physical scale.}
For either reference geometry in
\cref{powers:prop:integrated-tag-response} in \cref{proof:powers-s11},
write $X\to B$ for the reference double cover, $v=\vol(X)$ and
$\gamma$ for its deck involution. Take $L$ with $V=vL^d=2n$ and
$n\in\mathbb N$. Let $F_p(S)$ be the expectation of the raw balanced cost
per volume for the iid exponential model with $\vol(S)$ sites on $S$.
On $LX\to LB$, the lift doubles the raw cost and the physical volume.
The endpoint costs per volume are therefore $F_p(LX)$ and $F_p(LB)$.
If $B_1$ is the volume-one rescaling of $B$, then $LB=n^{1/d}B_1$
since $|B|L^d=n$. Thus
\eqref{eq:resp-cover} gives
\[
 F_p(LX)-F_p(LB)
 =\frac{1}{V}\sum_{\mathsf j=0}^{n-1}
       \bigl(J_{\mathsf j}^{\rm i}-J_{\mathsf j}^{\rm r}\bigr),
\]
with one mixed pair per stage.

The slice Hessian in \eqref{eq:resp-bilinear} is the full-gradient
inverse graph pairing between $e_i-\pi$ and $e_{i'}-\pi$, times
$\rho^{-1}$ for the realized mass density. The independent and shared
marks integrate that pairing with survival masses one and two,
respectively (\cref{prop:resp-tags}). For fixed $p>1$, the tagged-response proof in
\cref{powers:prop:integrated-tag-response} in \cref{proof:powers-s11}
uses capacity centering,
the separated short-time and large-time estimates and the full-slice
exceptional-event bound for these two laws. The centered continuum
kernel is $b_0^{-1}[K_X(\kappa_{d,p}t/b_0;x,y)-1/v]$, whose time
integral is $\kappa_{d,p}^{-1}G_X$. The density $\rho$ tends to one. The independent
response vanishes after stage averaging and the deck response is
uniform in stage. Using $n/V=1/2$ against the shared survival mass two
gives
\begin{equation}\label{eq:cov-exp-physical}
 F_p(LX)-F_p(LB)
 =-\frac{L^{2-d}}{\kappa_{d,p}v}
      \int_X G_X(x,\gamma x)\,\dd V_X(x)+o(L^{2-d}).
\end{equation}
The conductivity $\kappa_{d,p}=k_{d,p,\Exp}$ is in the full-gradient
units of \eqref{eq:tra-kappa}, with each unoriented contact counted once.

\begin{theorem}[Exponential double-cover comparison]\label{thm:cov-exp}
Fix $d\ge3$ and $p>1$. Let $\pi:D\to M$ be a connected two-sheeted
Riemannian cover of a smooth closed connected unit-volume $d$-manifold,
with the pulled-back metric $g_D$ on $D$ and volume-one rescaling $D_1$.
For independent uniform sites and independent $\Exp(1)$ marks, let
$\beta_{n,p,\Exp}$ be the scaled expected cost of \cref{sec:resp-model}.
Then
\begin{equation}\label{eq:cov-exp}
 \beta_{2N,p,\Exp}(D_1)-\beta_{N,p,\Exp}(M)
 =\frac{\mathcal Z_2(D,M)}{\kappa_{d,p}}\,N^{-(d-2)/d}
     +o\bigl(N^{-(d-2)/d}\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Take $X=D_1$ and $B=(M,2^{-2/d}g_M)$ in
\eqref{eq:cov-exp-physical}, with $L=(2N)^{1/d}$. The physical metrics
are $N^{2/d}g_D$ on $LX$ and $N^{2/d}g_M$ on $LB$, of volumes
$2N$ and $N$. At the iid endpoint on $LX$, the total exponential mass
has mean $2N$ and is independent of the normalized shares and sites.
By \cref{prop:resp-normalization}, $F_p(LX)$ is
$L^p H_{2N,p,\Exp}(D_1)=\beta_{2N,p,\Exp}(D_1)$.
At the lifted endpoint, the factor two in the cost cancels
the factor two in the volume. The base total mass has mean $N$
and the same total-share independence, giving
$F_p(LB)=N^{p/d}H_{N,p,\Exp}(M)=\beta_{N,p,\Exp}(M)$.

A connected two-sheeted cover has one nonidentity deck map, and
$\gamma x$ is the other point of the fiber. Its positive separation
and the trace identity of \cref{lem:cov-fiber} apply to the pulled-back
metric $g_D$. By \cref{lem:cov-homothety},
$G_{D_1}(x,\gamma x)=2^{(d-2)/d}G_D(x,\gamma x)$ and
$\dd V_{D_1}=\dd V_D/2$. As $v=1$ and
$2^{(d-2)/d}L^{2-d}=N^{-(d-2)/d}$, the leading term of
\eqref{eq:cov-exp-physical} is
\[
 -\frac{N^{-(d-2)/d}}{2\kappa_{d,p}}
    \int_D G_D(x,\gamma x)\,\dd V_D(x)
 =\frac{\mathcal Z_2(D,M)}{\kappa_{d,p}}N^{-(d-2)/d}.
\]
The common heat coefficients cancel in the pulled-back metric.
In terms of $Z_{D_1}$ the finite homothety correction gives
$\mathcal Z_2(D,M)=2^{2/d-1}Z_{D_1}-Z_M+(2/d)a_M\log 2$.
\end{proof}

For $d=3$ the zeta functions are regular at one. Thus the
three-dimensional relative comparison has coefficient
$(\zeta_D(1)/2-\zeta_M(1))/\kappa_{3,p}$ in the pulled-back metric.
The iid three-dimensional displacement-moment result with at most
one Gamma replacement mark is given separately in
\cref{powers:thm:iid-three-moments} in \cref{proof:powers-s6}. At $p=2$,
$\kappa_{d,2}=1/2$, and the coefficient in
\eqref{eq:cov-exp} agrees with \eqref{eq:cov-main} for $r=2$, $q=2$.

\subsubsection{The planar quadratic response}\label{sec:cov-cor}

\begin{corollary}[Discrete planar quadratic response]\label{cor:cov-planar}
Take $d=2$, so $a_M=1/(4\pi)$. If $h_X$ denotes the heat finite part of $X$ (see \cref{sec:planar}), then $Z_X-h_X$ is Euler's constant times $a_X$, and
\[
\beta_{rN,2,m}(D_1)-\beta_{N,2,m}(M)
=q\Bigl(h_{D_1}-h_M+\frac{\log r}{4\pi}\Bigr)+o(1).
\]
\end{corollary}

\begin{proof}
In dimension two, \eqref{eq:cov-main} has leading term $q\mathcal Z_r(D,M)$.
By \cref{lem:cov-homothety}, $\mathcal Z_r(D,M)=Z_{D_1}-Z_M+a_M\log r$
and $a_{D_1}=a_D/r=a_M=1/(4\pi)$. Thus the Euler constant terms in
$Z_{D_1}-Z_M$ cancel, leaving $h_{D_1}-h_M$. The remaining term
$q\log r/(4\pi)$ records the count shift from $N$ to $rN$.
\end{proof}
The planar cover response follows directly from the discrete mass
Hessians and is independent of the nonlinear Bellman expansion.

% End sections/covers

% Begin sections/flat_expansions
\subsection{From rectangular comparisons to absolute torus expansions}\label{sec:flat-expansions}

On a rectangular torus, translation invariance turns the separated
deck response into a difference of Robin constants. Successive
coordinate doublings yield the increment from a cube to a larger
cube. Summing that increment to the bulk limit gives the absolute
expansion along all integer counts. The transfer below specifies the
required averaged tag limits and the summability of the errors.
At $p=2$, the independent cubic-torus proof in \cref{proof:quadratic}
supplies its own graph estimates and bulk limit.

\subsubsection{Robin constants and the doubling transfer}\label{sec:tra-robin}

For a rectangular torus $S$ of volume $v_S$, let $G_S$ be
the Green function of $-\Delta$ with integral zero against volume.
Write $R_S$ for its Robin constant, the value at the pole after
subtracting $\Gamma(d/2-1)|x|^{2-d}/(4\pi^{d/2})$. By
\cref{lem:cov-homothety} and the scaling of the subtracted singularity,
$R_{LS}=L^{2-d}R_S$. If $K_S(t)=\operatorname{Tr}e^{t\Delta_S}$
and $\zeta_S$ sums the powers of the positive Laplace eigenvalues,
then
\[
 R_S=\int_0^\infty
 \left[\frac{K_S(t)-1}{v_S}-(4\pi t)^{-d/2}\right]\,dt
     =\frac{1}{v_S}\FP_{s=1}\zeta_S(s).
\]
Indeed the diagonal heat kernel is $K_S(t)/v_S$ by translation
invariance. Subtracting the Euclidean heat kernel in the Green
integral removes the singular term before taking the limit to
the pole. In the spectral Mellin integral the Euclidean term on
$(0,1)$ has continuation $(4\pi)^{-d/2}/(s-d/2)$ after division
by $v_S$ and before division by $\Gamma(s)$. At $s=1$ it equals
the negative integral of the Euclidean term over $(1,\infty)$.
For the unit cube $T$ this yields
$R_T=\FP_{s=1}\zeta_T(s)=Z_d(1)/(4\pi^2)$, where $Z_d$ is the
meromorphic continuation of $\sum_{k\in\Z^d\setminus\{0\}}|k|^{-2s}$.

\begin{proposition}[Conditional cover transfer]\label{prop:tra-transfer}
Let $d>2$, $q>0$ and $k>0$. Let $F$ be an intensive cost on the tori obtained by successively doubling the coordinate periods of $LT$, for $L>0$. For each double cover $D=LD_0\to B=LB_0$ in this family, write $a_0$ for the nonzero deck translation on $D_0$. Suppose that for all sufficiently large $L$ with $n=|B|\in\mathbb N$, the two arrays of replacement terms $(J_{\mathsf j}^{\rm i})_{\mathsf j=0}^{n-1}$ and $(J_{\mathsf j}^{\rm r})_{\mathsf j=0}^{n-1}$ satisfy, with $V=|D|=2n$,
\begin{equation}\label{eq:tra-tel-exp}
 F(D)-F(B)=\frac1V\sum_{\mathsf j=0}^{n-1}\big(J_{\mathsf j}^{\rm i}-J_{\mathsf j}^{\rm r}\big).
\end{equation}
Assume that as $L\to\infty$ along these sizes,
\[
 \frac1n\sum_{\mathsf j=0}^{n-1}L^{d-2}J_{\mathsf j}^{\rm i}\to0,\qquad
 \frac1n\sum_{\mathsf j=0}^{n-1}L^{d-2}J_{\mathsf j}^{\rm r}\to\frac{q}{k}G_{D_0}(a_0).
\]
Suppose also that $F(LT)\to e$ for $L^d\in\mathbb N$. Then
\[
 F(LT)=e+\frac{qR_T}{2k}L^{2-d}+o(L^{2-d})
 \qquad(L^d\in\mathbb N).
\]
\end{proposition}
\begin{proof}
With $a=La_0$, the replacement identity and the two limits give
$F(D)-F(B)=-qG_D(a)/(2k)+o(L^{2-d})$. Apply the heat lift of
\cref{lem:cov-fiber} with the source at the base origin.
The two cover lifts of that origin are $0$ and $a$. The constants
in the centered heat kernels match since $1/|B|=2/|D|$.
Integrating away from the poles gives
$G_B(\pi x)=G_D(x)+G_D(x+a)$. Subtracting the common Euclidean
singularity at $x=0$ gives $R_B=R_D+G_D(a)$.

Starting at $L^d=N\in\mathbb N$, the base counts in successive
coordinate doublings are $2^\ell N$, $0\le\ell<d$, and
the cover counts are $2^{\ell+1}N$. Summing the increments and
using the Robin scaling gives
\[
 F(2LT)-F(LT)=\frac{qR_T}{2k}(2^{2-d}-1)L^{2-d}+o(L^{2-d}).
\]
For each of the $d$ reference steps, take its absolute error
$|F(D)-F(B)+qG_D(a)/(2k)|$ multiplied by $L^{d-2}$.
Let $\epsilon_*(L)$ be the maximum, over the finite family of
steps, of the supremum of these normalized errors over
admissible sizes $L'\ge L$. The hypotheses give
$\epsilon_*(L)\to0$. At scale $2^mL$ the counts are multiplied by
$2^{md}$ and the sum of step errors is bounded by
$d\epsilon_*(L)(2^mL)^{2-d}$. Summing in $m$ bounds the full error
by $d\epsilon_*(L)L^{2-d}/(1-2^{2-d})$. Taking the endpoint of
the telescope to the bulk limit gives the claim along all integers.
\end{proof}

The allocation and conductivity limits, tagged Green convergence, and the short- and long-time and exceptional-event integrability estimates are used to verify the two displayed limits; they are not consequences of this proposition. For exponential marks the independent-tag limit is obtained after averaging replacement steps by exchangeability. The verifications are in \cref{proof:powers-s11}.

\subsubsection{The theorem for exponential marks}\label{sec:tra-exp}

\begin{theorem}[Bipartite torus expansion and the derivative at $p=2$]\label{thm:tra-exp}
Let $\beta_{N,p,\Exp}$ be as in \cref{sec:tra-setting}, that is, the scaled expected bipartite cost, $\beta_{N,p,\Exp}=N^{p/d}\,\E\min_{\sigma}N^{-1}\sum_i d_T(X_i,Y_{\sigma(i)})^p$ for independent uniform points.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose either $d\ge4$ and $0<p<\infty$, or $d=3$ and $1\le p<\infty$. Then there are constants $e_{d,p,\Exp}$ and $0<k_{d,p,\Exp}<\infty$ such that
\[
 \beta_{N,p,\Exp}=e_{d,p,\Exp}+\frac{R_T}{k_{d,p,\Exp}}\,N^{-(d-2)/d}+o\big(N^{-(d-2)/d}\big).
\]
Here $k_{d,p,\Exp}$ is given by \cref{eq:tra-kappa} for exponential marks, and $e_{d,p,\Exp}$ is the stationary cost intensity.
\item $k_{d,2,\Exp}=1/2$.
\item Let $R_2$ denote the length of the stationary quadratic optimal displacement at a uniform location in the unit-intensity exponential-marked model. For $d\ge3$, $p\mapsto R_T/k_{d,p,\Exp}$ is differentiable at $p=2$ and
\[
 \frac{\dd}{\dd p}\frac{R_T}{k_{d,p,\Exp}}\Big|_{p=2}
 =\frac{Z_d(1)}{2\pi^2}\Big(\frac12+\frac1d+\E\log R_2\Big)
 =R_T\Big(1+\frac2d+2\,\E\log R_2\Big).
\]
\end{enumerate}
\end{theorem}
For $p>1$, part (a) follows from the period-doubling argument below.
Part (b) uses the stationary quadratic computation of
\cref{sec:tra-stationary}. The differentiability in part (c) follows
from (A1) in
\cref{proof:powers-s12},
which uses the stationary Dirichlet and Thomson bounds and continuity
at $p=2$. Statement (A1) imposes no separate hypothesis on $d$.
In the notation of Appendix~\ref{proof:powers},
$\alpha_{d,p}=R_T/\kappa_{d,p}$.

The range $0<p\le1$ in part (a) uses the distance and concave-power
arguments of \crefrange{proof:powers-s13}{proof:powers-s26}.
For $d=3$ and $p=1$ the proof is in \crefrange{proof:powers-s13}{proof:powers-s22} and the reach
estimate uses the exponential mass distribution. The corresponding
unit-mark problem remains open.

Appendix~\ref{proof:quadratic} gives an independent proof at $p=2$
in every $d\ge3$, with correction $2R_T$ in the scaled cost. This proof
proceeds independently of the
general-power homogenization and endpoint arguments. The general-power
proof is independent of Appendix~\ref{proof:quadratic}.
The quadratic bulk constant is the limit of the fixed-count costs, identified
with $e_{d,2,\Exp}$ by the stationary recovery in
\cref{proof:powers-s4,proof:powers-s5}.

\begin{remark}[Values]\label{rem:tra-values}
For $d=4$ one has $Z_4(s)=8(1-4^{1-s})\zeta(s)\zeta(s-1)$, so $R_{\T^4}=-2\log2/\pi^2$ \cref{proof:powers-s1}. In $d=3$, $R_T<0$ and \hyperref[proof:powers]{Appendix~\ref*{proof:powers}} gives $k_{3,1,\Exp}\ge0.68718\ldots$ by an explicit Thomson-type bound. At $p=2$ the coefficient of \cref{thm:tra-exp}(a) is $R_T/k_{d,2,\Exp}=2R_T=2\FP\zeta_T(1)$.
\end{remark}

\subparagraph{Period doublings for $p>1$.}
\label{powers:par:exp-rectangular-recurrence}
Take the successive coordinate doublings of the cube. At step
$\ell=0,\ldots,d-1$, the reference base $B_0$ has $\ell$ sides
of length two and the others of length one. The cover $D_0$
doubles the next side. Its volume is $v=2^{\ell+1}$ and the
base count at scale $L$ is $n=2^\ell L^d$.
Translation invariance makes the deck Green average
$v^{-1}\int_{D_0}G_{D_0}(x,x+a_0)\,\dd V_{D_0}(x)$ equal to
$G_{D_0}(a_0)$. Thus \eqref{eq:cov-exp-physical} gives
\begin{equation}\label{powers:eq:exp-rectangular-increment}
 F_p(LD_0)-F_p(LB_0)
 =-\kappa_{d,p}^{-1}L^{2-d}G_{D_0}(a_0)+o(L^{2-d}).
\end{equation}
By the image identity in the proof of \cref{prop:tra-transfer},
$-G_{D_0}(a_0)=R_{D_0}-R_{B_0}$. In spectral units this is
$Z_{D_0}/|D_0|-Z_{B_0}/|B_0|$.

For these $d$ reference steps, the tagged-response result in
\cref{powers:prop:integrated-tag-response} in \cref{proof:powers-s11}
gives the two hypotheses of \cref{prop:tra-transfer} with $q=2$
and $k=\kappa_{d,p}$. The stationary recovery in
\cref{powers:sec:hybrid-recovery} gives the bulk limit
$e_{d,p,\Exp}$. At $L^d=N\in\mathbb N$, the normalization
\eqref{eq:resp-scale-n} gives $F_p(LT)=\beta_{N,p,\Exp}$.
The finite-shape summation in \cref{prop:tra-transfer} now gives
the expansion along all integer counts.

\subsubsection{Absolute quadratic expansions on flat manifolds}

\begin{corollary}[Absolute flat expansion, $d>2$]\label{cor:cov-flat}
Let $d>2$. For every volume-one flat torus and every volume-one flat manifold admitting a Riemannian torus cover,
\[
\beta_{N,2,m}(M)=e_{d,2,m}+qZ_MN^{-(d-2)/d}+o\bigl(N^{-(d-2)/d}\bigr),
\]
where $e_{d,2,m}$ is independent of the flat manifold and the marks are as in \cref{thm:cov-main}.
\end{corollary}

\begin{proof}
For a torus $T$, take the cover by $b$ periods in each coordinate. Then $r=b^d$, $D_1=T$, and $Z_D=b^2Z_T$, with zero residue. Putting $\gamma=(d-2)/d$ in \eqref{eq:cov-main} gives, for all integer $N$,
\[
\beta_{b^dN}-\beta_N=q\bigl(b^{-d\gamma}-1\bigr)Z_TN^{-\gamma}+o(N^{-\gamma}).
\]
For $b=2$, absolute summability gives the orbit limit $\ell_N=\lim_{j\to\infty}\beta_{2^{dj}N}$ for each fixed $N$. Comparison with any $b$ gives $\ell_{b^dN}=\ell_N$. The normalized cost $H_n$ decreases by convex leave-one-out: for normalized weights $w$, use mixture coefficients $(1-w_i)/(n-1)$ on the leave-one-out probability measures; the remaining normalized Dirichlet shares are independent of $w_i$, while the unit case is immediate. Hence $\beta_a\le(a/b)^{2/d}\beta_b$ for $a\ge b$. For starts $N,M$, apply this inequality at counts $2^{dj}u^dN$ and
$2^{dj}v^dM$ and send $j$ to infinity. The two limits are $\ell_N$ and
$\ell_M$. Taking $u/v$ to $(M/N)^{1/d}$ from each side gives
$\ell_N=\ell_M$. If $r_n=o(n^{-\gamma})$ denotes the remainder in
the recurrence for $b=2$, then
\[
 N^\gamma\sum_{j\ge0}|r_{2^{dj}N}|
 \le \frac{\sup_{n\ge N}n^\gamma|r_n|}{1-2^{-d\gamma}}
 \longrightarrow0.
\]
Summing the dyadic recurrence gives the claimed expansion for all integer $N$.

Rational determinant-one lattices have a common period cover with a cubic torus, giving the same leading constant. Approximate any determinant-one basis by rational determinant-one bases, adjusting an entry with nonzero cofactor; linear pullbacks give multiplicative cost bounds tending to one. This extends the leading constant to all tori. Finally insert the torus expansion into \eqref{eq:cov-main} for a finite torus cover of $M$, obtaining the same $e_{d,2,m}$ and coefficient $qZ_M$.
\end{proof}

\subsubsection{Common covers and examples}\label{sec:cov-examples}

\begin{corollary}[Common-cover comparison]\label{cor:cov-common}
Let $d\ge2$ and let $D$ be a connected $r$-sheeted Riemannian cover of each of two
closed connected smooth unit-volume $d$-manifolds $M$ and $M'$, with the same metric $g_D$ on $D$. For either primary mark law,
\[
 \lim_{N\to\infty}N\bigl(H_{N,2,m}(M)-H_{N,2,m}(M')\bigr)
       =q\bigl(Z_M-Z_{M'}\bigr).
\]
\end{corollary}

\begin{proof}
Apply \cref{thm:cov-main} to $D\to M$ and to $D\to M'$ and subtract. The terms
$N\,H_{rN,2,m}(D,g_D)$ and $qZ_D/r$ are common to the two instances and cancel.
\end{proof}

For exponential marks the spectral factor $q$ is $2$.
The exponent $(d-2)/d$ of \eqref{eq:cov-main} is $1/3$ in dimension three and $3/5$ in dimension five.

\begin{example}[A round quotient in dimension three]\label{ex:cov-lowdim}
In dimension three take the round double cover $S^3_a\to\mathbb{RP}^3$
with $\pi^2a^3=1$, so that the base has volume one. In the separation
angle $\theta$, the zero-mean Green function on the sphere is
$[(\pi-\theta)\cot\theta-1/2]/(4\pi^2a)$.
Indeed the radial Laplacian off the pole is $1/(2\pi^2a^3)$,
the singular term is $1/(4\pi a\theta)$, and $(\pi-\theta)\cot\theta$
has mean $1/2$ against the angular density $(2/\pi)\sin^2\theta$.
The antipodal value is $-3/(8\pi^2a)$, so \cref{lem:cov-fiber}
gives $\mathcal Z_2=3/(8\pi^2a)$.
With each cost evaluated in its unit-volume metric the bipartite formula is
\[
 \beta_{2N,2,\Exp}(S^3)-\beta_{N,2,\Exp}(\mathbb{RP}^3)
 =\frac{3}{4\pi^{4/3}}\,N^{-1/3}+o(N^{-1/3}).
\]
\end{example}
The example follows from \cref{thm:cov-main}.

\begin{example}[A strict comparison on round lens spaces]\label{ex:cov-lens}
For two closed unit-volume five-manifolds $M,M'$ with a common finite
Riemannian cover, \cref{cor:cov-common} with $d=5$ and $q=2$
gives
\[
 \lim_{N\to\infty}N\bigl(H_{N,2,\Exp}(M)-H_{N,2,\Exp}(M')\bigr)
       =2\bigl(\zeta_M(1)-\zeta_{M'}(1)\bigr).
\]
For an explicit pair take the round sphere $S^5_a\subset\mathbb C^3$
of volume five. Divide by the cyclic groups of order five with generator
weights $(1,1,1)$ and $(1,1,2)$, respectively. A weight $j$ acts on its
coordinate by multiplication by $e^{2\pi i j/5}$. The quotients have
volume one and scalar curvature $20/a^2$. The calculation for these lens spaces
in \cref{sec:cov-examples} compares the spherical Green function on the two sets of deck translates
and obtains $\zeta_{(1,1,1)}(1)>\zeta_{(1,1,2)}(1)$. The limiting
difference is therefore strictly positive in the order displayed.
\end{example}
The strict inequality uses the spherical calculation
below.

\begin{proof}[Calculation for the two lens spaces]
Take the round $S^5_a\subset\mathbb C^3$ scaled to
volume $5$. Form the two quotients of order five with
generator weights $(1,1,1)$ and $(1,1,2)$, respectively,
where weight $q$ multiplies the coordinate by
$e^{2\pi i q/5}$. Both actions are free and both quotient
metrics have volume one and scalar curvature $20/a^2$.
Write $g(c)$ for the zero-mean sphere Green function
with $c$ the cosine of spherical separation. Its radial
equation away from the pole is
$(1-c^2)g''-5c g'=a^2/5$, giving
\[
 g'(c)=\frac{a^2}{5}(1-c^2)^{-5/2}
                   \int_{-1}^c(1-s^2)^{3/2}\,ds.
\]
This is strictly increasing. To verify it, substitute
$s=-1+(1+c)t$ and differentiate the integrand in
$(1-c)^{-5/2}\int_0^1 t^{3/2}(2-(1+c)t)^{3/2}dt$.
Its logarithmic derivative is at least $1/(1-c)>0$.
For any point $z$ put $\lambda_j=|z_j|^2/a^2$.
The deck cosines in the mixed quotient are
$\sum_j\lambda_j\cos(2\pi k q_j/5)$ for $1\le k\le4$.
Jensen and permutation of $k$ by multiplication
by the units $q_j$ give
\[
 \sum_{k=1}^4 g\left(\sum_j\lambda_j\cos(2\pi kq_j/5)\right)
 \le \sum_{k=1}^4 g(\cos(2\pi k/5)).
\]
The inequality is strict for almost every $z$ because
there is a $k$ with distinct cosines in the mixed
quotient. The fiber Green identity \eqref{eq:cov-fiber-sum} therefore gives
$\zeta_{(1,1,1)}(1)>\zeta_{(1,1,2)}(1)$.
In particular the limiting cost difference in
the displayed limit of the example is strictly positive for this pair.
More explicitly, put $a_+=\cos(2\pi/5)$ and
$a_-=\cos(4\pi/5)$. For a uniformly distributed point
on the sphere, $\lambda_3$ has density $2(1-u)$ on
$[0,1]$, as follows by normalizing three independent
exponential squared complex Gaussian norms. The two
orientations of the pair $(a_+,a_-)$ occur twice each
in the mixed deck sum. Their symmetrized weight is
uniform in $u$. Thus the positive limiting difference
can also be written
\[
 4\left(g(a_+)+g(a_-)
        -\frac{2}{a_+-a_-}\int_{a_-}^{a_+}g(c)\,dc\right).
\]

\end{proof}

% End sections/flat_expansions

\clearpage
\setcounter{secnumdepth}{3}
\section{Diagonal response and curvature}\label{part:diagonal}\label{sec:out-curvature}

% Begin sections/curved
In the fixed-count recurrence on a single manifold the repeated
insertions coincide, so the response measures the graph Green
diagonal. Its short-time part depends on the local optimized cells.
The comparison with a reference geometry must treat that part on the
two actual diagrams. At longer times the common exterior heat
normalization supplies the spectral term.

The paired comparison closes the exponential-mark quadratic expansion
in dimension three.

\subsection{Fixed-count diagonal response}\label{sec:diag-replacement}

Fix a closed connected smooth manifold \(X\) of volume one and dimension
\(d\ge3\). Write \(H_N=H_{N,2,m}(X)\) for the mean normalized cost with
marks \(m\) of law \(\Exp(1)\) or unit mass. Set \(q=\E m^2\),
\(h=N^{-1/d}\) and \(L=(2N)^{1/d}\). The physical metric is \(L^2g\)
and the physical source density is \(\rho=S/(2N)\) for total raw mass \(S\).
Replace the \(N\) coincident shared pairs one at a time by independent
pairs. The background at step \(k\) has \(k\) independent pairs and
\(N-1-k\) coincident pairs, the latter merged into single sites of raw
mass \(2m\). Let \(J_{N,k}^{\rm i}\) and \(J_{N,k}^{\rm c}\) be the mean
raw physical mixed increments. The fixed-manifold specialization of
\eqref{eq:resp-telescope} gives
\begin{equation}\label{eq:diag-exact-recurrence}
 L^2(H_{2N}-H_N)=\tfrac12(\overline J_N^{\rm i}-\overline J_N^{\rm c}),
\end{equation}
where the bars average over \(k\). Division by the physical volume \(2N\)
normalizes the total cost. The single insertions cancel in expectation.
By \cref{thm:resp-xu}, the exponential-mark cost equals the expected
bipartite cost per pair. Unit marks give the semi-discrete cost.

Use the doubled conductance convention of \cref{rem:cov-convention}
in the macroscopic metric. On a face \(F_{ij}\) let
\(\ell_{ij}=|\nabla(c_i-c_j)|/2\), so \(A\) has conductances
\(\int_{F_{ij}}\ell_{ij}^{-1}\dd S\) and energy \(\cE(v)=v^{\mathsf T}Av\).
For \(p_i=|C_i|\), the speed is
\[
 b_i=p_i+\frac1{2d}\sum_j\int_{F_{ij}}\ell_{ij}\,\dd S,
 \qquad B=\sum_i b_i .
\]
Write \(p=(p_i)\), \(\xi_i=e_i-p\) and
\(\mathcal G_A(c,c')=c^{\mathsf T}A^+c'\) for zero-sum charges.
The heat density \(P_t\) is relative to \(b\), for the generator
\(-\operatorname{diag}(b)^{-1}A\) in graph time. The physical conductance matrix is \(L^{d-2}A\).
The raw physical mass Hessian is therefore
\(2L^{2-d}\rho^{-1}\mathcal G_A(\xi_i,\xi_j)\).
For coincident insertions, the mixed increment is \(q\) times the mean
diagonal Hessian under the merged tag law of \cref{prop:resp-tags},
whose densities we denote by
\begin{equation}\label{eq:diag-marks}
 w_{\exp}(u)=e^{-u/2}-e^{-u}\quad(u>0),\qquad
 w_1(u)=u\,\one_{(0,1)}+(2-u)\,\one_{(1,2)} .
\end{equation}
Here \(q=2\) and \(q=1\), respectively. The two independent tag
masses each have density \(e^{-s}\) on \(s>0\) or \(\one_{(0,1)}(s)\),
respectively. The original background marks have no tag tilt.

\begin{proposition}[Fixed-count recurrence]\label{prop:diag-recurrence}
At each background site, merged or singleton, add independent uniform
jitter in \((0,N^{-4})\) to its raw capacity. The jitter is independent
of marks and positions and common to the four terms of the mixed increment.
For \(h=N^{-1/d}\), choose \(0<\epsilon<2/(d+2)\).
The event \(\mathcal A\) is the intersection of the complete-family
reach and mass event from \cref{prop:cov-reach}, the exponential
truncation, and the checks on the actual tagged diagram
\[
  R_{\rm reach}\le R_0=h^{1-\epsilon},\qquad S=2N+O(\sqrt N\log N),
  \qquad b_{\min}\ge h^\beta.
\]
Use a sufficiently large fixed \(\beta\). In the slice integral the
exponential truncation keeps endpoints at most \(C\log N\). In the
integrated tag law one may instead keep actual tag masses at most
\(2C\log N\), with the \(o(1)\) error estimated below. This truncation
is vacuous for unit marks. Write \(\langle\cdot\rangle_N\) for the expectation averaged
over steps and over the merged tag law. Define
\begin{equation}\label{eq:diag}
 D_N(X)=
 \big\langle \one_{\mathcal A}\rho^{-1}\mathcal G_A(\xi_i,\xi_i)
 \big\rangle_N.
\end{equation}
Then for either mark law,
\begin{equation}\label{eq:diag-recurrence}
 N(H_{2N}(X)-H_N(X))=-\frac q2 D_N(X)+o(1).
\end{equation}
The errors tend to zero over all integers \(N\) for each fixed \(X\).
Any two admissible good-event and jitter choices give values of \(D_N\)
that differ by \(o(1)\), by subtracting \eqref{eq:diag-recurrence} for
the same cost and mark law.
\end{proposition}

\begin{proof}
The unjittered telescope \eqref{eq:diag-exact-recurrence} is exact.
Adding jitter to the background changes each macroscopic raw mixed
increment by \(O(N^{-3})\) by the diameter Lipschitz bound
\cref{lem:resp-dual}. Multiplication by \(N\), after removing the
physical metric factor \(L^2\) in \eqref{eq:diag-exact-recurrence}, gives
\(O(N^{-2})\). All sites are distinct almost surely after merging
coincident labels. The integrated capacities have a joint density
conditional on the fixed sites and original background marks.
The short pair-level null-set argument in \cref{sec:cov-proof} applies,
including the merged tag as one coordinate. Consequently the graph
Hessian represents the slice integral at almost every set of
positive integrated capacities on the reach event. At zero tag mass
the integrated slice identities of \cref{prop:resp-slice} justify
the boundary by continuity and its absolute integral bound.

Before differentiating, discard backgrounds for which the
complete-family reach or total-mass event fails and, for exponential
marks, endpoint marks above \(C\log N\). The complete-family event
is independent of the two tag locations and masses and is uniform
over the admissible insertion rectangles. To apply
\cref{prop:cov-reach}, represent a merged background site by its
two coincident original labels and assign its single jitter to one
of those labels. Each complete family has two labels with the
required marginals, and the proposition explicitly permits coincidence.
The number of stages is \(N\), and the simultaneous reach failure
has probability \(O(h^K)\) for any prescribed \(K\). The total mass
has the stated deviation by concentration of independent family
sums and the bound on endpoint masses. Unit marks also satisfy the
same bound. On excluded backgrounds or truncated endpoints the
dimension-independent bound \(C(a+b)\) on the absolute mixed slice
integral, at endpoint masses \(a,b\), pays for the discard before
the rescaling by \(N\). Choose \(K\) and \(C\) so this cost is \(o(1)\).
In the integrated laws one can also discard mass above the
logarithmic cutoff inside the allowed rectangles. For exponential
marks the part of the untruncated integrated law lost by imposing a
cutoff on the original endpoints (even at small integrated tag
masses) is \(O(N^{-A})\) in every inverse-moment bound used below.
Indeed the independent and repeated densities are survival averages
and their differences on the retained range have exponentially small
upper bounds in the endpoint cutoff. For instance the repeated joint
difference is at most \(\tfrac12 e^{-\max(C\log N,s,t)}\) after the
\(q\)-normalization, bounded by
\(\tfrac12 N^{-C/2}e^{-(s+t)/4}\). Inverse moments of the merged
variable of order less than two are integrable against this
two-coordinate bound.

For the minimum speed restriction use \(b_j\ge |C_j|\ge c m_j/N\)
on the total-mass event. All positive marks, including the independent
tag masses, have at least linear lower-tail bounds, and the merged
tag is even better by \eqref{eq:diag-marks}. A union bound gives
arbitrarily small polynomial failure by increasing \(\beta\). Remove
this set inside the Hessian integral using the uniform gap on the
short-reach graph, which does not require the minimum speed bound,
as in \hyperref[step:cov-green-speed-and-cuts]{Step~1} of the proof of \cref{prop:cov-green}. The absolute quadratic
form is bounded by \(C(1+b_i^{-1})\), and the mixed form by
\(C(1+b_i^{-1/2})(1+b_j^{-1/2})\).
The diagonal inverse moment for the merged tag and the product
inverse half-moments for the independent tags are in \(L^{1+\eta}\)
for some \(\eta>0\) after removing their factor \(O(N)\). H\"older's
inequality thus makes the removal \(o(1)\) on the macroscopic Green
scale. The constants in these arguments are uniform in the step.

It remains to show that the integrated independent pairing is
\(o(1)\) on that scale. Use \hyperref[step:cov-green-integration]{Steps~4}--\hyperref[step:cov-green-early-times]{6} of the proof of \cref{prop:cov-green}.
Their tag hypotheses hold: the two positions are independently
uniform, their integrated masses are independent of their positions
with finite inverse half-moments, and their speeds dominate their
cell volumes. This argument needs no exchangeability of fractional
unit tags with the unit background. Up to burn-in
\(\tau_0=CR_0^2\log(1/h)\), the expectation of the heat integral
on the good event is bounded by a constant times
\(h^{2-(d+2)\epsilon}\log^{d+1}(1/h)=o(1)\), using a split at
distance \(CR_0\log(1/h)\) and the graph Davies bound. After burn-in
and up to \(\tau=h^{\gamma_0}\), with
\(\gamma_0=\kappa_1/[4(\varsigma+1)]\) from \hyperref[step:cov-green-integration]{Step~4} of the proof of \cref{prop:cov-green}, the analogous bound is
\(C\tau\log^{d/2}(1/h)=o(1)\), using the heat supremum estimate
and the distance \(C\sqrt{t\log(1/h)}\). Positive times and the
large-time tail converge to the mean of the centered continuum
kernel by \hyperref[step:cov-green-heat-estimate]{Steps~3}--\hyperref[step:cov-green-volume-centering]{5} of that proof. This mean is zero, since both positions
are uniform and independent. Restoring the good-event indicator
in this integral has negligible cost by the polynomial supremum
estimate above \(\tau\) and the arbitrarily high polynomial
probability of failure. Removing the density uses
\(\rho=1+O(N^{-1/2}\log N)\) and the integrable continuum absolute
mean, which follows from positivity up to time one and the gap
afterwards. These steps apply to both laws.

Substitute the averaged physical Hessian into
\eqref{eq:diag-exact-recurrence}, including the factor \(q\) in the
coincident term. The factor \(1/2\) in that equation and the factor
\(2\) in the physical Hessian cancel. Converting to the probability
cost and multiplying by \(N\) contributes \(N L^{-d}=1/2\).
This proves \eqref{eq:diag-recurrence}.
\end{proof}

For \(\delta H_N=H_N(X)-H_N(Y)\) and
\(\delta D_N=D_N(X)-D_N(Y)\), \eqref{eq:diag-recurrence} yields
\begin{equation}\label{eq:diag-dyadic}
 \delta H_N=\frac q2\sum_{j\ge0}\frac{\delta D_{2^jN}}{2^jN}
       +o(N^{-1}).
\end{equation}
The sum converges by the finite telescopes since \(H_n\to0\);
for example the almost-sure weighted empirical convergence on the
compact space follows by the strong law, and the squared distance is
bounded. The dyadic sum of the recurrence errors is bounded by
\(2N^{-1}\sup_{n\ge N}|o(1)_n|\). Thus convergence of
\(\delta D_N\) to \(z\) is equivalent to
\(N\delta H_N\to qz\). The reverse implication follows by taking the cost difference at
\(2N\) and \(N\) in the recurrence.
At logarithmic precision, if \(\delta D_N=c\log N+o(\log N)\),
then in \eqref{eq:diag-dyadic} the leading dyadic sum is
\(\sum_{j\ge0}2^{-j}c\log(2^jN)=2c\log N+O(1)\).
The remainder sums to \(o(\log N)\) by bounding
\(|\delta D_n-c\log n|/\log n\) uniformly over \(n\ge N\).
Thus \(\delta H_N=qc(\log N)/N+o((\log N)/N)\).
Conversely, substituting this cost expansion at \(N\) and \(2N\)
into \eqref{eq:diag-recurrence} gives \(\delta D_N=c\log N+o(\log N)\).

\subsection{Exterior heat normalization}\label{sec:diag-heat}
The deterministic heat estimates give a normalization of the exterior
part of the full response using a time cutoff. The remaining return
integral extends over \([0,2t_N]\), including microscopic and
mesoscopic times. The estimate gives no signed bound on that integral
and no quantitative comparison with a spatially localized energy.

\begin{proposition}[Exterior after a shrinking time]\label{prop:diag-heat}
In the notation of Proposition~\ref{prop:diag-recurrence}, choose
\(t_N=h^\gamma\), where
\[
  0<\gamma<\frac{\kappa_1}{\varsigma-1},
  \qquad \frac{\gamma(d-2)}{d}<1 .
\]
Here \(\kappa_1,\varsigma,s_0\) are the constants of \cref{lem:cov-heat}.
For \(d\ge3\), \(\varsigma-1>1\) and \(\kappa_1<s_0\), so
\(\gamma<s_0\). Define
\[
 \mathcal T_N^{\rm heat}(X;t_N)=\left\langle \one_{\mathcal A}\rho^{-1}
       \int_0^{2t_N}\bigl(P_t(i,i)-1/B\bigr)\dd t\right\rangle_N .
\]
Then for either mark law and every fixed \(d\ge3\),
\begin{equation}\label{eq:diag-heat-decomp}
 D_N(X)= \mathcal T_N^{\rm heat}(X;t_N)
       +\int_{t_N}^{\infty}(\Tr e^{t\Delta_X}-1)\dd t+o(1).
\end{equation}
For two fixed manifolds take the same sufficiently small \(\gamma\)
for both. Constants are allowed to depend on those manifolds and
on \(d\).
\end{proposition}

\begin{proof}
Replace \(p\)-centering by \(b/B\)-centering in the full inverse
pairing, at cost \(O(R_{\rm reach})\) by \hyperref[step:cov-green-volume-centering]{Step~5} of the proof of \cref{prop:cov-green}.
This leaves the averaged integral of \(P_t(i,i)-1/B\).
For the integral over \(t\ge 2t_N\), \cref{lem:cov-heat} compares
\(P_t(i,i)\) with \(\tfrac12 K_{t/2}(y_i,y_i)\) with error
\(Ch^{\kappa_1}(1+t^{-\varsigma})\) up to
\(T_N=C_T\log(1/h)\). Since \(\gamma<s_0\), eventually
\(2t_N\ge4h^{s_0}\), the lower threshold of that estimate. Its
integrated error is \(O(h^{\kappa_1}(T_N+t_N^{1-\varsigma}))=o(1)\).
Also \(1/B-1/2=O(R_{\rm reach}^2)\) on the good event. The gap bounds the
centered tails after \(T_N\) by \(o(1)\). Consequently the
remaining continuum contribution on the good event is, by
the change of variable \(t\mapsto t/2\),
\(\int_{t_N}^\infty(K_t(y_i,y_i)-1)\dd t\).
The bound \(C(1+t_N^{1-d/2})\) holds uniformly in \(y_i\).
The density error costs
\(O(N^{-1/2}\log N(1+t_N^{1-d/2}))=o(1)\) by
\(\gamma(d-2)/d<1\).
The same bound and the arbitrarily high polynomial probability
of excluded events permit removal of the indicator here.
The tag is uniform before restriction. Integrating it now
gives the trace in \eqref{eq:diag-heat-decomp}.
\end{proof}

There is an exact energy interpretation of this time split. On a
fixed diagram write \(T_t=\exp(-tb^{-1}A)\) for the operator on
functions, and \(v=G_A^b(\cdot,i)\) for the speed-centered potential.
Since \(A v=e_i-b/B\), reversibility gives
\[
  \cE(T_\tau v)=\int_{2\tau}^{\infty}
       \bigl(P_t(i,i)-1/B\bigr)\dd t .
\]
Indeed, write \(f=b^{-1}e_i-1/B\), so \(b^{-1}A T_\tau v=T_\tau f\).
The derivative of the energy is \(-2\|T_\tau f\|_{2,b}^2\).
By the semigroup law this equals \(-2(P_{2\tau}(i,i)-1/B)\). The energy tends to zero
by the gap, proving the identity. Thus the exact inner energy in
the time split is the energy lost by smoothing the point potential.
Spatial killing instead projects in the same energy space.
Neither operation requires a graph approximation at time zero.

For normalization, write
\[
 \Tr e^{t\Delta_X}\sim\sum_{j\ge0} c_j(X)t^{j-d/2},\qquad
 c_0=(4\pi)^{-d/2},\qquad
 c_1=(4\pi)^{-d/2}\tfrac16\int_X\Scal\dd V .
\]
The trace coefficients are for the scalar Laplacian \cite{MS}.
Let \(k_* = d/2-1\),
\(a_X=\Res_{s=1}\zeta_X(s)\), \(Z_X=\FP_{s=1}\zeta_X(s)\).
Then \(a_X=c_{k_*}(X)\) if \(k_*\) is an integer and \(a_X=0\)
in odd dimension. Directly,
\begin{equation}\label{eq:diag-heat-mellin}
 \int_u^\infty(\Tr e^{t\Delta_X}-1)\dd t
 =\sum_{0\le j<k_*}\frac{c_j(X)}{k_*-j}u^{j-k_*}
  +a_X\log(1/u)+Z_X-\gamma_{\rm E}a_X+o(1) .
\end{equation}
To check the finite term, subtract all \(j\le k_*\) terms for
\(0<t<1\). Their remainder is integrable near zero, since the
next exponent is strictly greater than \(-1\). The Mellin
continuation adds \(c_j(X)/(s+j-d/2)\) to the subtracted integral.
The finite term of \(\Gamma(s)\zeta_X(s)\) at \(1\) is both the
regular integral plus \(-\sum_{j<k_*}c_j/(k_*-j)\), and
\(Z_X-\gamma_{\rm E}a_X\) since
\(\Gamma(1)=1\) and \(\Gamma'(1)=-\gamma_{\rm E}\).
Integrating each subtracted power between \(u\) and one now
gives \eqref{eq:diag-heat-mellin}. Thus the finite part for a heat-time
cutoff includes a prescribed universal residue shift. It need
not coincide with the finite part for a spatial cutoff.

Use \(\delta\) for differences between \(X\) and \(Y\) of the
same dimension and volume. Equations \eqref{eq:diag-heat-decomp} and
\eqref{eq:diag-heat-mellin} give the common formula
\begin{align}
 \delta D_N
 &=\delta \mathcal T_N^{\rm heat}(t_N)
   +\sum_{1\le j<k_*}\frac{\delta c_j}{k_*-j}t_N^{j-k_*}
   +\delta a\,\log(1/t_N)+\delta Z-\gamma_{\rm E}\delta a+o(1).
                                                        \label{eq:diag-common-signed}
\end{align}
The \(j=0\) term cancels exactly between unit-volume continua.
In dimensions \(d\ge6\), matching the continuum heat coefficients
leaves the signed short-time term
\(\delta\mathcal T_N^{\rm heat}(t_N)\) to be estimated on the optimized
graphs.
This formula retains the density in the short-time term even though
it can be removed in the exterior term. For any two admissible
sequences \(t_N,t_N'\), subtracting \eqref{eq:diag-heat-decomp} gives
\[
  \delta \mathcal T_N^{\rm heat}(t_N')-\delta \mathcal T_N^{\rm heat}(t_N)
      =\int_{t_N}^{t_N'}\delta \Tr e^{t\Delta}\dd t+o(1).
\]
Thus the change between these two cutoffs is determined to additive
\(o(1)\) by the continuum. Also, if a spatial argument
uses a different good event or no jitter, its averaged full
diagonal differs from \(D_N\) by \(o(1)\) whenever both give
\eqref{eq:diag-recurrence} for the same cost and mark law. This follows
by subtracting the two recurrences and uses no comparison of
individual jittered and unjittered point potentials.

\subsection{Spatial comparison in dimension three}\label{sec:diag-applications}

\paragraph{Dimension three.}
The volume term cancels in \eqref{eq:diag-common-signed}, the other heat
terms are integrable, and \(Z_X=\zeta_X(1)\). For either law the signed
cost correction \(q(\zeta_X(1)-\zeta_Y(1))/N+o(N^{-1})\)
is equivalent to
\(\delta\mathcal T_N^{\rm heat}(t_N)\to0\).
For exponential marks, Appendix~\ref{proof:curved-three-exp} proves the
signed full-diagonal limit \(\zeta_M(1)-\zeta_T(1)\) by the paired Green
comparison on the actual optimizers. The affine Campanato estimate,
integration by parts in the inserted mass and the paired commutator
identify this limit with the difference of the mean regular Green
parts. With \(q=2\) in \eqref{eq:diag-dyadic} and the cubic torus
expansion of Appendix~\ref{proof:quadratic}, this gives the absolute
correction \(2\zeta_M(1)/N\) of \cref{thm:intro-three}.
The corresponding signed estimate for unit marks is not available here.

% End sections/curved

\clearpage
\section{Conjectures and outlook}\label{part:scope}\label{sec:outlook}

% Begin sections/outlook
We list the open directions that delimit the response formulas, state the general
conjectural curvature expansion together with the part of it that this paper establishes,
and recall the known fluctuation laws of the quadratic cost on the torus.

\subsection{Open directions}\label{sec:out-summary}
The quadratic comparison in \cref{cor:cov-planar} recovers the surface heat
coefficient directly from cell conductances. For $p\ne2$ the relation between
the planar Bellman response and a separated cell-graph response is open.
The next-order coefficient at planar distance cost ($p=1$) remains open, as do
the absolute curved three-dimensional expansions at nonquadratic powers and
for unit marks. For unit marks on transient tori, the open cases include
$p>1$ with $p\ne2$ and the distance cost. The quadratic expansion is
\cref{cor:intro-flat}, with the bulk constant defined by the fixed-count limit.
For exponential marks on the cubic three-torus, the concave-cost results are
one-sided for $0<p<1/2$ and $1/2<p<1$. A full expansion remains open there.
The signed neutral-charge estimate in dimension four, the signed killed
Green-diagonal comparison in dimension five and the absolute microscopic
curvature coefficients in dimensions four and above also remain open
(\cref{conj:intro-hierarchy}).

\subsection{The conjectural expansion on curved manifolds}\label{sec:intro-conjectures}

In dimension two the corresponding expansion is Theorem~\ref{thm:intro-A}:
on a closed surface the geometry enters the next order only through the heat
finite part. In dimensions $d\ge3$ the results include flat manifolds, relative comparisons,
and the absolute three-dimensional expansion. On a curved manifold the response at a single point also involves the Green
function at the pole, and hence the local geometry. Write
$\Tr(e^{t\Delta})\sim(4\pi t)^{-d/2}\sum_{j\ge0}A_jt^j$ for the heat trace
expansion of a unit-volume closed manifold. The physical cutoff is the
microscopic length $\varepsilon=N^{-1/d}$. Heuristically, integrating the
heat kernel from time $\varepsilon^2$ produces a term of order
$\varepsilon^{2j+2-d}$ from the coefficient $A_j$ when $2j<d-2$. Multiplied
by the spectral scale $N^{-1}$, this gives the order $N^{-(2+2j)/d}$, and a
logarithm appears at the threshold $2j=d-2$. These considerations motivate the following
conjectures. They are not consequences of any result of this paper.

\begin{conjecture}[Absolute expansion for quadratic bipartite matching, $d>2$]\label{conj:intro-hierarchy}
For a smooth closed connected manifold of volume one,
\[
\begin{aligned}
H_{N,2,\Exp}(M)={}&e_dN^{-2/d}+\sum_{0<2j<d-2}N^{-(2+2j)/d}\,\mathcal I_{2j}(M)\\
&+\mathbf 1_{d\text{ even}}\frac4d\,\Res_{s=1}\zeta_M(s)\,\frac{\log N}{N}
+\frac{2\,\FP_{s=1}\zeta_M(s)+\mathcal I^{\rm crit}_{d-2}(M)}{N}+o(N^{-1}).
\end{aligned}
\]
Here $e_d=e_{d,2,\Exp}$, the $\mathcal I_{2j}$ are conjectural local
invariants with microscopic coefficients, and the critical finite local term
$\mathcal I^{\rm crit}_{d-2}$ is allowed in even dimension (and set to zero in
this schematic formula in odd dimension).
\end{conjecture}

A change of the renormalization convention can shift a local finite term. The
power-divergent microscopic coefficients must not be inferred by simply
imposing a continuum cutoff; they are not determined by the heat trace alone.
The global term $2\FP_{s=1}\zeta_M(s)/N$ is the term that the finite-cover
mechanism isolates.

\begin{conjecture}[General powers and marks]\label{conj:intro-general}
In a nondegenerate homogenization regime, the global spectral scale is
$N^{-(p+d-2)/d}$, with amplitude $q/(2k_{d,p,m})$ (for $H_{N,p,m}$), the
local scales are $N^{-(p+2j)/d}$, and the critical logarithmic amplitude is
$q/(dk_{d,p,m})$ times the residue $\Res_{s=1}\zeta_M(s)$. For $p=2$ the
critical coefficient reduces to $(2q/d)\Res_{s=1}\zeta_M(s)$, which equals
$\frac4d\Res_{s=1}\zeta_M(s)$ for exponential marks.
\end{conjecture}

Everything in \cref{conj:intro-hierarchy,conj:intro-general} beyond the
explicit theorems of the paper is a hypothesis. For quadratic bipartite
matching the predicted scales are those of \cref{tab:intro-scales}.

\begin{table}[htbp]
\centering\small
\caption{Scales predicted by \cref{conj:intro-hierarchy} for quadratic
bipartite matching (orders of magnitude of $H_{N,2,\Exp}$, not theorems).}\label{tab:intro-scales}
\medskip
\begin{tabular}{@{}cllll@{}}
\toprule
$d$ & Quadratic bulk & First local curvature scale & Nonlocal spectral scale \\
\midrule
2 & $N^{-1}\log N$ & none at displayed order & $N^{-1}$ \\
3 & $N^{-2/3}$ & below spectral scale & $N^{-1}$ \\
4 & $N^{-1/2}$ & $N^{-1}\log N$ & $N^{-1}$ \\
5 & $N^{-2/5}$ & $N^{-4/5}$ & $N^{-1}$ \\
6 & $N^{-1/3}$ & $N^{-2/3}$; then $N^{-1}\log N$ & $N^{-1}$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{What is established here.}
A finite Riemannian cover has the same local heat coefficients per unit
volume as its base. This gives the relative spectral term in
\cref{thm:intro-C,cor:cov-common}. Write $Z_X=\FP_{s=1}\zeta_X(s)$ and
$a_X=\Res_{s=1}\zeta_X(s)$. For quadratic cost and either mark law,
the leading term of $H_{rN,2,m}(D,g_D)-H_{N,2,m}(M)$ is
$q(Z_D/r-Z_M)/N$, with $q=1$ for unit marks and $q=2$ for exponential marks.
Here $Z_D$ is computed in the pulled-back metric. For the volume-one
rescaling $D_1=(D,r^{-2/d}g_D)$ the same spectral difference is
$r^{2/d-1}Z_{D_1}-Z_M+(2/d)a_M\log r$, since $a_D=ra_M$
(\cref{lem:cov-homothety}).

For exponential marks, $d\ge3$ and $p>1$, the degree-two comparison of
the scaled costs $\beta_{2N,p,\Exp}(D_1)-\beta_{N,p,\Exp}(M)$ has leading term
$(Z_D/2-Z_M)N^{-(d-2)/d}/\kappa_{d,p}$. In the normalized costs it compares
$2^{p/d}H_{2N,p,\Exp}(D_1)$ with $H_{N,p,\Exp}(M)$ at scale
$N^{-(p+d-2)/d}$, with amplitude $1/\kappa_{d,p}=q/(2k_{d,p,\Exp})$.

The absolute results concern surfaces (\cref{thm:intro-A}), the flat regimes
of \cref{cor:intro-flat,thm:intro-B}, and the quadratic exponential-mark
case on closed three-manifolds (\cref{thm:intro-D}). In dimension four the
absolute logarithmic coefficient remains a conjecture. In dimension five,
the conjectural comparison at equal total scalar curvature uses the
prediction that the local term at order $N^{-4/5}$ depends on the manifold
only through its total scalar curvature.

\subsection{Quadratic fluctuations on the flat torus}\label{sec:out-fluctuations}

The established laws on the flat torus concern the random cost
$W_N=W_2^2(\dd x,N^{-1}\sum_i\delta_{Y_i})$ for independent uniform
sites on the unit cubic torus. Feng and Mordant prove that in $d=2,3$,
$N(W_N-\E W_N)$ converges to
$\sum_{[k]}2\lambda_k^{-1}(E_{[k]}-1)$, with independent
$E_{[k]}\sim\Exp(1)$ and $[k]$ indexing the nonzero lattice vectors
modulo sign. The limit of $N^2\operatorname{Var}(W_N)$ is
$2\sum_{k\ne0}\lambda_k^{-2}$. In $d=4$ the normalization
$N/\sqrt{\log N}$ gives a centered Gaussian of variance $1/(16\pi^2)$
and $N^2\operatorname{Var}(W_N)/\log N$ has the same limit. Their
proof uses a Fourier analysis of the Hoeffding decomposition
\cite[Theorems~1.1--1.2 and \S1.2]{FengMordant2026}.
In $d\ge5$, Feng proves a standard Gaussian limit after centering
and dividing by the actual standard deviation, with the variance
bounded above and below by positive dimension-dependent multiples of
$N^{-1-4/d}$ \cite[Theorem~1.1]{Feng2026}.

% End sections/outlook

\clearpage
\appendix
\hypersetup{bookmarksdepth=2}
\addtocontents{toc}{\protect\value{tocdepth}=1\relax}
\crefalias{section}{appendix}
\pagestyle{myheadings}

% Begin proofs/powers
\section{Stationary recovery and graphs for strictly convex powers}\label{proof:powers}
The first subsection states the cubic results, including the ranges
proved using the endpoint estimates in \cref{proof:power-endpoints}.
The rest of this appendix develops the insertion, allocation and graph
arguments for $p>1$ and the derivative at $p=2$.

\begingroup
\markright{Appendix~\thesection\quad Stationary recovery and graphs for strictly convex powers}
\renewcommand{\theequation}{\thesubsection.\arabic{equation}}
\renewcommand{\theHsubsection}{proof.powers.\thesubsection}
\renewcommand{\theHequation}{\theHsubsection.\arabic{equation}}
\renewcommand{\theHtheorem}{\theHsubsection.\arabic{theorem}}
\appendixsubsectionstatements

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{The coefficient}\label{proof:powers-s1}
Let $T=\mathbb R^d/\mathbb Z^d$ with shortest Euclidean distance $d_T$. For independent uniform points $X_i,Y_i$, $1\le i\le N$, set
\[
 \beta_{N,p}=N^{p/d}\,\mathbb E\min_{\sigma\in S_N}
             \frac1N\sum_i d_T(X_i,Y_{\sigma(i)})^p,\qquad
 \gamma_d=(d-2)/d .
\]
Let $Z_d(s)$ be the meromorphic continuation of $\sum_{0\ne k\in\mathbb Z^d}|k|^{-2s}$ from $\Re s>d/2$. Write $R_T=Z_d(1)/(4\pi^2)$.

\begin{theorem}\label{powers:thm:power-main}
Suppose either $d\ge4$ and $0<p<\infty$, or $d=3$ and $1\le p<\infty$. There are constants $e_{d,p}$ and $0<\kappa_{d,p}<\infty$ such that
\begin{equation}
 \beta_{N,p}=e_{d,p}+\frac{R_T}{\kappa_{d,p}}\,N^{-\gamma_d}
                       +o(N^{-\gamma_d}) .\label{powers:eq:power-main}
\end{equation}
Equivalently the subleading term in the expected \emph{unscaled} cost per pair is $(R_T/\kappa_{d,p})N^{-(p+d-2)/d}$. The conductivity is specified by the stationary variational problem below. It equals $1/2$ at $p=2$.
\end{theorem}

The stationary conductivity and cost intensity are those of
\cref{sec:tra-stationary} with exponential marks:
\begin{equation}\label{powers:eq:power-coeff}
 \kappa_{d,p}=k_{d,p,\Exp},\qquad e_{d,p}=e_{d,p,\Exp}.
\end{equation}
The stationary formula \eqref{eq:tra-kappa} is identified with the limit
of the original finite periodic affine minima in
Sections~\ref{powers:sec:hybrid-homogenization} and~\ref{powers:sec:allpower-graph}
for $p>1$. For $p\le1$ the corresponding identifications are given in
Sections~\ref{powers:sec:endpoint-graph} and~\ref{powers:sec:concave-graph}.
In the notation of Caracciolo, Lucibello, Parisi and Sicuro~\cite{CLPS},
where the amplitude relative to the quadratic one is defined through
the scaling ansatz \cite[eq.~(26)]{CLPS}, it equals
$A_d^{(p)}=1/(2\kappa_{d,p})$ within the ranges in which the expansion is
proved here. The present comparison establishes constancy of the ratio
as a response coefficient. The scaling ansatz in \cite{CLPS} leaves
this constancy to be proved.

For example the four-square identity $Z_4(s)=8(1-4^{1-s})\zeta(s)\zeta(s-1)$ \cite[Example~A.2]{BBS} gives $R_{\mathbb T^4}=-2\log 2/\pi^2$. Thus in $d=4$ the coefficient at every fixed positive power is $-2\log 2/(\pi^2\kappa_{4,p})$.

In dimension three $R_T=Z_3(1)/(4\pi^2)\simeq -0.22578496$ (for the value of $Z_3(1)$ see \cite[eq.~(6.14)]{BCS}), so the coefficient in \eqref{powers:eq:power-main} is strictly negative. For the distance cost, Caracciolo, Lucibello, Parisi and Sicuro report $-0.233(2)$ as a numerical fit \cite[Table II]{CLPS}. The conductivity $\kappa_{3,1}$ has no elementary evaluation here, but it is bounded below explicitly. For a unit vector $v$ take the divergence-free edge currents $I_{ij}=\int_{F_{ij}}v\cdot n_{ij}$. Their intensity pairing with the affine increment $v\cdot(y_j-y_i)$ equals one, by integrating the divergence of $(v\cdot(x-y_i))v$ on each cell, while stationary bounded gradients have pairing zero. Cauchy--Schwarz against the trial gradients in \eqref{eq:tra-kappa} gives
\[
 \kappa_{3,1}^{-1}\le\Big\langle\sum_F I_F^2/a_F\Big\rangle
 \le\Big\langle\sum_F\int_F h(v\cdot n)^2\Big\rangle
 =\tfrac23\,\mathbb E_{\rm vol}|q|^{-1}.
\]
The final identity uses isotropy and $\sum_F\int_F h=2\int |q|^{-1}$ per unit volume, which follows from the cellwise divergence of $q/|q|$. A volume point is at least as far from its assigned site as from the nearest Poisson site, whose distance has survival probability $e^{-(4\pi/3)t^3}$. Consequently
\[
 \kappa_{3,1}\ge \frac{3}{2(4\pi/3)^{1/3}\Gamma(2/3)}
      =0.68718219\ldots,\qquad
 -0.328567<\frac{R_T}{\kappa_{3,1}}<0.
\]
Section~\ref{powers:sec:one-stiffness} also expresses $\kappa_{3,1}$ through ordinary unweighted optimal matchings. For $n$ independent points of each color in a cubic torus of volume $n$, let $q_j$ be the shortest displacement of the $j$th matched source from its target and $u_j=q_j/|q_j|$. Then
\begin{equation}\label{powers:eq:one-ordinary}
 \kappa_{3,1}
 =\lim_{n\to\infty}
 \left\{\frac23\mathbb E|q_n|+\frac{2}{3n}
       \mathbb E\left[\Big(\sum_j q_j\Big)\cdot\Big(\sum_j u_j\Big)\right]\right\}.
\end{equation}
This characterization does not require resolving an $n^{-1/3}$ difference of matching costs.

The exact two-dimensional leading asymptotics for $p\ge1$ in~\cite[Theorem~1.1]{AGGT} (the planar bipartite result on the flat torus for every finite $p\ge1$, including the distance endpoint) are context only and concern a different scaling regime. In $d>2$ microscopic displacements remain of order one at unit density, and their cell interfaces enter the coefficient. The deterministic example in Section~\ref{powers:sec:power-stiffness} shows why replacing the quadratic conductances by a fixed universal multiple fails. Here the periodic double cover measures the signed difference needed to recover a coefficient. In $d\ge3$ the convergence of the scaled mean uniform bipartite cost on the cube to a leading constant is proved in \cite[Theorem~1.1]{GT} for every $p\ge1$ (the restriction $p<d/2$ discussed there concerns earlier results and the more general density setting); that statement is for $p\ge1$, and the periodic marked local recovery and the finite-size correction do not follow from that paper; to our knowledge the predicted finite-size coefficient of order $N^{-\gamma_d}$ had not previously been identified rigorously. Homogenization of random walks on stationary point processes, with site-dependent speeds, is treated in \cite[Theorems~4.1 and~4.4]{Faggionato}, for the quenched rescaling of an almost surely typical fixed stationary point process (with spatially averaged semigroup convergence under its integrability assumptions); it is cited as context only, and not for uniformity over all converging finite hybrid arrays or for observation at exact deck-related poles; the environments here are instead triangular arrays on periodic tori that converge only locally to a stationary limit.

\paragraph{Proof structure.}
The exact finite-volume identity is \eqref{powers:eq:power-mass-hess}. After each of the two insertions, the mass response is an entry of the inverse network Laplacian. An independent pair samples the centered continuum Green function at two uniform points and has vanishing mean response. A deck pair samples it at a fixed nonzero separation. For $p>1$, local transport approximation, variational convergence, and short-time heat bounds justify this passage to the limit. For $p\le1$ in $d\ge4$, moment estimates for the dual potential replace the transport approximation. For $p=1$ in $d=3$ these moments are only available below order two; we obtain all of them by comparing the rescaled distance potential on large cubes with minimizers of a deterministic radial convex integral under the constraint $|\nabla u|\le1$, and by an interior slope estimate for such minimizers (Section~\ref{powers:sec:one3-reach}).

\paragraph{Organization.}
Section~\ref{powers:sec:power-comparison} reduces the finite-size coefficient to the inverse network Laplacian at two inserted sites, and Section~\ref{powers:sec:power-stiffness} records finite-volume bounds on the conductivity. Sections~\ref{powers:sec:hybrid-recovery}--\ref{powers:sec:power-mean} treat $p>1$. They cover, in turn, the local limit of the allocation, uniform displacement moments, homogenization of the cell network (Section~\ref{powers:sec:allpower-graph} for $p\ge3$), heat-kernel bounds at the tagged sites, and the summation over covers, which proves Theorem~\ref{powers:thm:power-main} for $p>1$. Sections~\ref{powers:sec:hybrid-recovery} and~\ref{powers:sec:restricted-maximal-displacement}
also give the curved bulk limit, local approximation with a relative cost error,
displacement moments for the curved arrays and the iid three-dimensional model,
and contact localization for the curved arrays.
Section~\ref{powers:sec:actual-alpha-derivative} computes the derivative of the coefficient at $p=2$. \Crefrange{powers:sec:one-calibrated-rays}{powers:sec:one-conditional-heat} carry out the same program for the distance cost, conditionally on uniform displacement moments. These moments are proved for $d\ge4$ in Section~\ref{powers:sec:one-moments-four} and for $d=3$ in \crefrange{powers:sec:one3-reach}{powers:sec:one3-interior}. Section~\ref{powers:sec:one-stiffness} proves \eqref{powers:eq:one-ordinary}. \Crefrange{powers:sec:concave-graph}{powers:sec:snowflake-macro-iso} treat $0<p<1$ in $d\ge4$ and complete the proof of Theorem~\ref{powers:thm:power-main}.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{The two insertion sites}\label{proof:powers-s2}\label{powers:sec:power-comparison}
Let $D=LD_0$ be the rectangular double cover of $B=LB_0$, with nonzero deck shift $a=La_0$ and respective volumes $V=2n$ and $n$. We use the cost per volume $F_p(D)$ for two independent $V$-point uniform samples in $D$. Write
\[
 \mathcal C(\mathbf m)=\operatorname{OT}_{c_p}
    \big((M/V)\,dx,\ \sum_i m_i\delta_{y_i}\big),\qquad M=\sum_i m_i .
\]
By \cref{thm:resp-xu,prop:resp-normalization},
$F_p(D)=V^{-1}\mathbb E\mathcal C(E_1,\ldots,E_V)$ for independent unit
exponential marks. Xu's identity is used conditionally on the fixed target
sites and identifies annealed expectations. Statements about the optimizer
law require a further argument, such as differentiating bounded cost
perturbations (Section~\ref{powers:sec:actual-alpha-derivative}) or the tree
construction of Section~\ref{powers:sec:one-stiffness}.

Take $n$ independent groups $((U,E),(U+a,E))$, with $U$ uniform and $E$
unit exponential. At step $k$, $0\le k<n$, the background has $k$
independent groups and $n-1-k$ repeated groups. Let $J_k^{\rm i},J_k^{\rm r}$
be the expected mixed add-one differences of the two group laws.
The degree-two case of \cref{prop:resp-replacement} gives
\begin{equation}
 F_p(D)-F_p(B)=\frac1V\sum_{k=0}^{n-1}(J_k^{\rm i}-J_k^{\rm r}).\label{powers:eq:power-tel}
\end{equation}

Write $\rho=M/V$ and $b_i=m_i/M$ for the mass shares in this subsection. On the Euclidean lift an interface has outward
normal speed $(\dd w_i-\dd w_j)/|g_i-g_j|$ under a weight variation,
where $g_i$ is the gradient of the lifted cost to site $i$.
The coarea calculation of \cref{thm:resp-hessian} applies in the lifted
charts, adding all contact orbits between distinct labels and assigning
zero variation to contacts between lifts of the same label. The relevant
level sets of differences of distinct lifted costs are volume-null. This
gives the dual objective derivative (cf.\ \cite[Theorem~2.1]{KMT} for
continuous costs with null pair levels and a bounded absolutely continuous
source). The cell-volume derivative additionally uses the periodic
face regularity as follows. For $p\ne2$, two-site contacts are regular
hypersurfaces and triple ties have zero surface measure, including
collinear lifts. For $p>1$ this uses the analytic continuation argument of
Section~\ref{powers:sec:hybrid-homogenization}, valid on both sides of $2$.
Sections~\ref{powers:sec:one-calibrated-rays} and~\ref{powers:sec:concave-graph}
give the regularity for $0<p\le1$. For $p=2$ the cells are polyhedral.
A positive-area triple facet for collinear generators would force the
intermediate cell to have zero volume. Thus the face integrals vary
continuously in the positive-cell diagram, and the volume derivative is
the full-gradient Laplacian $A$. Its positive-area graph is connected
by the positive perimeter of each nontrivial union of positive-volume
cells. These facts apply also at exact deck symmetries.

With the periodic volume derivative established, \eqref{eq:resp-bilinear}
gives, for the distinct inserted labels $i,j$,
\begin{equation}
 H_{ij}:=\partial_{m_i}\partial_{m_j}\mathcal C=
      \rho^{-1}(e_i-b)^{\mathsf T} A^+(e_j-b).\label{powers:eq:power-mass-hess}
\end{equation}
By \cref{prop:resp-slice,prop:resp-tags}, $J_k^{\rm i}=\mathbb E H_{ij}$ for
independent uniform sites with independent unit exponentials, and
$J_k^{\rm r}=2\mathbb E H_{ij}$ at $U,U+a$ with joint tag density
$\tfrac12e^{-\max(s,t)}$. Only the two distinguished sites carry this
exceptional tag law. Section~\ref{powers:sec:powerheat} supplies the
integrability estimates for the graph kernels. The following sections
establish the graph limits for arbitrary sequences of background types.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Cell conductivity and geometric identities}\label{proof:powers-s3}\label{powers:sec:power-stiffness}
Let $c_p(q)=|q|^p$ and $g_p(q)=p|q|^{p-2}q$. Work in physical
coordinates on a fixed periodic torus of volume $V$. For a regular
interface $F_e$ between two lifted cells let
$q_i=x-y_i$, $q_j=x-y_j$, $d_e=y_j-y_i=q_i-q_j$, and
\[
 h_e(x)=|g_p(q_i)-g_p(q_j)|,\qquad
 n_{i,e}(x)=\frac{g_p(q_i)-g_p(q_j)}{h_e(x)},\qquad
 c_e=\int_{F_e}h_e(x)^{-1}\,dS(x).
\]
Assume each cell has positive volume, the finite lifted diagram has
piecewise smooth interfaces and multiple ties have zero facet measure.
These formulas apply when $p>1$. They apply at $p=1$ provided the
interfaces are regular and the conductances finite. All subsequent
identities sum unoriented facet orbits once.
The stationary problem is \eqref{eq:tra-kappa}. For this finite periodic
diagram define the conductivity matrix by
\[
 v^\mathsf T K_p v=
 \frac1V\min_{\phi\,\mathrm{periodic}}
 \sum_{e=ij}c_e\big(v\cdot d_e+\phi_j-\phi_i\big)^2 .
\]
The positions and masses are fixed as $p$ is varied. The cell diagram
and its conductances are those for that $p$.

For a prescribed vector $u$, consider the current
$J_e(u)=\int_{F_e} u\cdot n_{i,e}\,dS$. It has zero divergence by
the face formula of each cell, and $\sum_e d_e J_e=Vu$.
The latter follows by summing the divergence identity for
$(x-y_i)\otimes n_{i,e}$ over all cells. By Thomson's principle and
Cauchy--Schwarz on each face,
\[
 u^\mathsf T K_p^{-1}u
 \le V^{-1}\sum_e J_e(u)^2/c_e
 \le V^{-1}\sum_{e}\int_{F_e}h_e(u\cdot n_{i,e})^2\,dS
 =V^{-1}\sum_i\int_{C_i} u^\mathsf T D^2c_p(q_i)u\,dx .
\]
The equality follows by the divergence theorem applied to $g_p(q_i)$
on every cell, since the oriented jump is $h_en_{i,e}$. The isolated
singularity at $q_i=0$ for $p<2$ is integrable; the surface term from a
deleted ball of radius $s$ is $O(s^{d+p-2})$. In an isotropic ensemble
this upper bound on mean directional resistivity is
$p(p+d-2)\mathbb E|q|^{p-2}/d$, where $q$ is the displacement seen
from a uniform source position. If the ensemble has unit site density,
the negative moment for $1\le p<2$ is uniformly bounded by integrating
over the unit ball of each site; for $p\ge2$ it is bounded by the
$p$-cost moment.

For $1<p<3$ set $B_p(q)=|q|^{2-p}q$. The polar-coordinate expansion gives
\[
 [B_p(a)-B_p(b)]\cdot[g_p(a)-g_p(b)]\ge c_p|a-b|^2 .
\]
In fact, with radii $r,s\ge0$, by positive homogeneity and compactness the
product $(r^{3-p}-s^{3-p})(r^{p-1}-s^{p-1})$ bounds $(r-s)^2$ from
below by a positive factor; at $r=s>0$ the ratio has limit
$(3-p)(p-1)$. The remaining angular term dominates
$2rs(1-\cos\angle(a,b))$ by the arithmetic--geometric mean inequality.
Using the affine trial voltage and then the divergence theorem applied to
$B_p$, we obtain
\[
 \operatorname{tr}K_p\le V^{-1}\sum_e c_e|d_e|^2
 \le C_p (d+2-p)V^{-1}\sum_i\int_{C_i}|q_i|^{2-p}\,dx .
\]
The moment on the right is uniformly bounded in expectation if the mean
$p$-cost and site density are bounded. At $p=2$ both variational bounds are equal: the affine field and the constant physical flux are dual minimizers, and $K_2=I/2$ for every diagram.

\paragraph{A rectangular lattice example.}
Take sites on a rectangular Bravais lattice of spacings $a_1,\ldots,a_d$
and equal masses at density one. The cells are ordinary Voronoi boxes
for all $p>0$. With $Z_j$ uniform on the box face perpendicular to coordinate
$j$ measured from its generator, periodic affine voltages are harmonic and
\[
 (K_p)_{jj}=p^{-1}\mathbb E |Z_j|^{2-p}.
\]
If $a_1>a_2$, use the same uniform $U\in[0,1]$ for the free absolute
coordinate of the two faces, keeping the other coordinates fixed. The
squared radii then differ by $(a_1^2-a_2^2)(1-U^2)/4>0$ almost surely.
Thus these two conductivity eigenvalues differ for every $p\ne2$.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Repairing the source of a stationary approximation}\label{proof:powers-s4}

The following auxiliary lemma concerns flat tori
$D_L=L D_0$, with fixed rectangular shape $D_0$. The cost is
$|x-z|^p$ with $1<p<\infty$. For a random field on $D_L$ put
$\|v\|_{p,L}^p=|D_L|^{-1}\mathbb E\int_{D_L}|v|^p$.

\paragraph{Lemma.}
Let $\eta_L$ be random transport plans of mass $|D_L|$ whose second
marginal is Lebesgue measure and whose first marginal is $g_L$.
Choose a uniform origin in each torus and periodically extend the plans,
lifting individual displacements by shortest paths. Assume that the
resulting plans converge locally in law, jointly in the two endpoints,
to an ergodic stationary plan $\eta$ on $\mathbb R^d$ with both
marginals Lebesgue measure. Suppose that
\[
 \lim_{K\to\infty}\limsup_{L\to\infty}
 \frac{1}{|D_L|}\mathbb E\int_{|x-z|>K}|x-z|^p\,d\eta_L=0.
\]
Then $|D_L|^{-1}\mathbb E W_p^p(g_L,dx)\to0$.

\paragraph{Proof.}
Choose $K$ outside the at most countable set of atoms of the limiting
mass-weighted displacement-length law. For pairs longer than $K$,
move the first endpoint to the second one, and denote the resulting
first marginal by $g'_{K,L}$, retaining the second marginal.
The cost of this move is bounded by the displayed tail. To the
remaining short segments associate the spatial current
\[
 J_{K,L}(v)=\int_{|x-z|\le K}\int_0^1
       v(z+t(x-z))\cdot (x-z)\,dt\,d\eta_L(x,z).
\]
Its divergence is $dx-g'_{K,L}$. Its total variation in a fixed ball
is bounded by $K$ times the volume of the ball enlarged by $K$,
since every contributing second endpoint belongs to the enlargement.
The same holds on the limit space. Thus these currents converge
locally in distribution to $J_K$, the current of the short pairs of
$\eta$. Their convolutions with the heat kernel $P_s$ at a fixed
positive time $s$ are uniformly bounded by a constant depending on
$K,s,D_0$.

Let $\mathcal P_L$ be the zero-constant Helmholtz projection onto
gradients on $D_L$. Its $L^p$ operator norm is bounded independently
of $L$ by dilation and the periodic Riesz-transform bound. The
stationary counterpart $\mathcal P$ has the same boundedness property
by transference for the translation action \cite{CW}. We claim that
\[
 \lim_{L\to\infty}\|\mathcal P_LP_s J_{K,L}\|_{p,L}
   =\|\mathcal P P_s J_K(0)\|_{L^p(\mathbb P)} .
\]
Indeed, for $T>s$ the operator
$\mathcal P_L(P_s-P_T)$ has the periodization of the integrable
Euclidean matrix kernel $-\int_s^T D^2 p_t\,dt$, up to the sign
convention for the Helmholtz projection.
At fixed $s,T$ it is smooth and rapidly decaying. Local convergence
and the deterministic local mass bound give convergence of the
$p$th moments of the corresponding convolutions. For the remaining
low-frequency term, subtract the deterministic mean $c=\mathbb
E[P_s J_K(0)]$, since $\mathcal P_L c=0$. Its norm is bounded by
$C_p\|P_TJ_{K,L}-c\|_{p,L}$, whose limit is
$C_p\|P_TJ_K(0)-c\|_p$. The latter tends to zero by the spatial
mean ergodic theorem as $T\to\infty$. The same argument applies to
the stationary Helmholtz projection, proving the claim.

The divergence of the short-pair current of $\eta$ is the negative
of the long-pair marginal difference, because the full plan has
identical marginals. Let $\mathbb E_{\rm vol}$ denote expectation of
a stationary mass-transport integral per unit volume, with either
endpoint as anchor. For any bounded smooth stationary scalar test $f$,
the pointwise Sobolev inequality (see \cite{Hajlasz}, or its usual
Euclidean proof by ball averaging) gives
\[
 |f(x)-f(z)|\le C_d|x-z|
 \{\mathcal M|\nabla f|(x)+\mathcal M|\nabla f|(z)\},
\]
where $\mathcal M$ is the spatial Hardy--Littlewood maximal operator.
Both marginals of the long-pair subplan are bounded by Lebesgue
measure. Its expected pairing with $f(x)-f(z)$ is consequently at
most
\[
 C_{p,d}\big(\mathbb E_{\rm vol}\!
       \int_{|x-z|>K}|x-z|^p\,d\eta\big)^{1/p}
       \|\nabla f(0)\|_{L^{p/(p-1)}(\mathbb P)}.
\]
Here the maximal theorem for stationary fields follows by transference,
or by applying the Euclidean theorem on growing boxes for a truncated
maximal operator and then increasing the truncation. Applying the
bound to heat-smoothed tests and using $L^p$ duality yields the
same upper bound, without its last factor, for
$\|\mathcal P P_s J_K(0)\|_p$. For a direct density argument, test
against bounded stationary vector fields $v$, and approximate
$\mathcal P v$ by $\mathcal P(P_a-P_b)v$ as $a\downarrow0$ and
$b\to\infty$. These band-pass projections are gradients of bounded
smooth stationary potentials and have $L^{p/(p-1)}$ norm at most
$C_p\|v\|_{p/(p-1)}$. The limiting tail tends to zero by the assumed
uniform integrability.

Finally $P_sg'_{K,L}$ differs from $g'_{K,L}$ by a transport at
normalized expected cost at most $C_{p,d}s^{p/2}$. For a smooth
density $g$ with the same mass as $dx$ and a vector field $j$ with
$\operatorname{div}j=1-g$, the dynamic transport formula gives
$W_p(dx,g)^p\le p^p\int|j|^p$. Indeed interpolate the densities by
$(1-t)^p+(1-(1-t)^p)g$ and the flux by $p(1-t)^{p-1}j$.
Use $j=\mathcal P_LP_sJ_{K,L}$, whose divergence is $1-P_sg'_{K,L}$.
The triangle inequality and the bounds already established prove
the claim, first letting $L\to\infty$, then $K\to\infty$, and
finally $s\downarrow0$. \hfill$\square$

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Local limits of flat and curved marked allocations}\label{proof:powers-s5}
\label{powers:sec:hybrid-recovery}

Fix $d>2$ and $1<p<\infty$. Let $D_L$ be one of the rectangular
flat tori in the double-cover comparison, with sides $L$ or $2L$ and
volume $V=2n$. Each of the $n-1$ ordinary independent families has
either two independent uniform sites with independent exponential marks,
or two sites separated by the deck translation with a common
exponential mark. The last pair has either the independent insertion
law or the repeated insertion law of the mass integration. In the
latter case the joint mark density is $e^{-\max(s,t)}/2$. The
types may be specified arbitrarily for each $L$. Let $\omega_L$ be
the resulting measure, $\rho_L=\omega_L(D_L)/V$, and use the
normalized target $\nu_L=\omega_L/\rho_L$ so that the source
is exactly Lebesgue measure. Multiplying both marginals by the same
scalar leaves the allocating regions unchanged.

Let $\omega$ denote the unit-intensity Poisson process on
$\mathbb R^d$ with independent unit-exponential marks. Among all
stationary joint laws of $\omega$ and plans $\Pi$ from Lebesgue
measure to $\omega$, write $e_*$ for the infimum of their expected
$p$-cost per unit volume. We prove that the stationarized optimal
plans from $dx$ to $\nu_L$ converge locally in law to the unique
stationary minimizer $\Pi^*$, and that their mass-weighted
displacements have convergent $p$th moments and uniformly
integrable $p$-costs along $L\to\infty$. The same holds with their
unscaled masses, in the sense of intensive expectations and local
convergence. The graph convergence arguments below use this local identification.

\paragraph{Local inputs and a feasible reference allocation.}\label{powers:par:flat-local-input}
Stationarize all constructions by a common uniform translation of
the torus, and retain independent Haar shifts for any dyadic grid.
For every fixed bounded window, the marked sites converge in total
variation to the marked Poisson input, uniformly in the sequence
of types. Indeed, for sufficiently large $L$ a repeated pair can
contribute at most one site to the window, and its conditional
location is uniform there. An independent pair contributes two with
probability $O(V^{-2})$. Dropping these events and the exceptional
last family costs $O(V^{-1})$ for a fixed window. The remaining
independent rare Bernoulli occurrences converge in total variation
to the Poisson count with the correct mean, with independent
uniform sites and exponential marks. The total density satisfies
$\rho_L\to1$ exponentially in probability at any fixed threshold,
and $\rho_L,\rho_L^{-1}$ have bounded moments of each fixed
order for all sufficiently large $L$. This follows from Bernstein
concentration above and from the domination of the total mass by
at least $n-1$ independent mean-one exponential marks below.

We give a common construction of reference plans $B_L$ from $dx$
to $\nu_L$, and $B$ from $dx$ to $\omega$ in infinite volume.
Repeatedly bisect all sides of the fundamental rectangle, down to
leaves with shortest side $\ell_L\in[1,2)$. Randomize the entire
grid by a uniform translation. It suffices to prove subsequential
claims, so first pass to $\ell_L\to\ell\in[1,2]$. If needed,
dilate each torus by $\ell/\ell_L$ to give the fixed leaf side
$\ell$. The resulting site intensity tends to one, the individual
marks are unaltered, and all distances and density normalizations
differ by factors tending to one. Thus all finite collections of
grid boxes can be identified on a fixed physical scale.

Construct the reference transport in reverse. A site first sends
its mass uniformly to its leaf. At each successive parent of shortest
side $r$, redistribute its piecewise-constant child densities to the
constant parent density by the coordinate-splitting affine maps.
If the $2^d$ child masses are all within a fraction $\varepsilon$
of their common average with $\varepsilon\le1/2$, each map moves
every point at most $C_d r\varepsilon$. This follows at once from
the recursive child proportions in each of the $d$ coordinates.
Without this condition their displacement is always at most $C_dr$;
empty parents carry no mass.

For every fixed $q\ge1$ the expected mass-weighted $L^q$ norm of
the displacement at this level, normalized by total volume, is
bounded by $C_{d,q}r^{1-d/2}$. Here and below the $L^q$ norm includes
the expectation, before taking its $q$th root. To verify the bound,
the masses of a child and its parent have mean comparable to $r^d$,
and their centered moments of fixed order $b\ge2$ are at most
$C_b r^{db/2}$. A single ordinary family contributes a
variable of $j$th moment at most $C^j j!\,r^d/V$ for $j\ge2$
since its marks and positions are independent. Bernstein's inequality
and integration of its tail prove the moment bound. The exceptional
family has the same exponential-tail bound with different constants.
Mean site intensity is spatially constant. Bad parents, in which a
child or parent differs from its mean by a fixed positive fraction,
have probability $O(e^{-c r^d})$ for $r$ above a fixed constant.
Multiply the displacement bound by the parent mass, use these higher
moments and Cauchy--Schwarz on the bad event, and sum over parents.
This gives the level estimate, also for the normalized mass:
on $\rho_L\ge1/2$ normalization costs a constant factor, while on
its complement the deterministic level displacement is at most
$C_dr$ and the normalized total mass is exactly $V$.

Since $d>2$, the sum of these norms for parent sizes $r\ge R$ is
$O_q(R^{1-d/2})$. Consequently the $B_L$ displacement has bounded
moments of every fixed order. The construction truncated after any
fixed level is a local measurable function of the input and grid.
The infinite nested grid uses the projective limit of the uniform
shifts at each level. Running the same construction on the marked
Poisson input and summing the displacement increments in the Palm
$L^q$ norm gives a limiting source endpoint for each mass particle
of a typical site. The limiting second endpoint marginal in this
reverse construction is Lebesgue: at the last retained level it is
the boxwise density $\omega(Q)/|Q|$, which tends locally to one in
$L^1$ by the same count bounds. The displacement tail estimate
permits passage to the limit in bounded compactly supported tests
(use a bounded Lipschitz test and then exhaust the space). Reversing
the plan gives $B$. It is an ergodic stationary function of the
input and its independent nested grid. Indeed Haar translation of
the inverse limit of the grid tori is ergodic, as Euclidean
translations are dense in that compact group; its product with
the mixing Poisson translation action is ergodic. These arguments
also prove local convergence of the reference plans and their
per-site source kernels: first test the fixed-level plans using
local input convergence, then use the $L^q$ tail to remove the
truncation. A per-site source kernel is the distribution of the
reverse endpoint conditional on its site; equivalently retain an
independent uniform point in its leaf to sample it. The statement
holds jointly for any fixed finite list of independent samples
from the same site's kernel, using the same tail estimate.

\paragraph{The infinite stationary minimizer.}\label{powers:par:stationary}
Existence and uniqueness in this setting are also covered by
\cite[Theorem~1.1 and Section~2.10]{Hues}: the source and target are
equivariant (stationary) random measures, the source is absolutely
continuous, the intensities agree, the mean transport cost is finite, and the
standing assumption there on uniqueness of optimal maps for compactly
supported absolutely continuous sources holds for $p>1$ by
\cite{GM}. For unmarked Poisson targets see also \cite{HS}, which gives
context for Poisson unit-volume cells; its Poisson result is not the hybrid
finite-volume recovery theorem proved here. For $p\le1$ optimal maps to an
arbitrary discrete target need not be unique, and the direct argument for the
distance and snowflake costs given below is what verifies the uniqueness that is needed.
We give the argument for this atomic target here.
The reference plan proves $e_*<\infty$. A minimizing sequence is
tight in the local vague topology for the joint law of input and
plan: mass with first endpoint in a fixed bounded window is bounded
by its volume, and the target masses there have a fixed integrable
law. The expected mass of edges of length greater than $R$ anchored
at either endpoint in that window is $O(R^{-p})$ times its volume,
by stationarity and the mean cost bound. The equality of the two
anchored intensities follows by the stationary mass transport
principle. Thus no mass escapes in either marginal; stationarity
is closed and the expected cost is lower semicontinuous by compact
truncations. There is a stationary minimizer.

Any stationary minimizer is locally optimal almost surely. Indeed,
in each cell of an independent uniformly shifted grid of side $A$
one may replace the part of the plan in $Q\times Q$ by an optimal
plan between its own two restricted marginals, leaving all other
edges untouched. A measurable choice is available, for instance by
selecting a minimizing probability kernel on the compact closure
of the cell. The replacement is stationary after grid averaging.
Its cost cannot decrease in expectation, so the nonnegative saving
in a typical cube is zero almost surely. For a countable sequence
of growing $A$, any finite violating cycle of support pairs would
have all endpoints in the interior of one such cube with positive
conditional probability over its shift. This would contradict
optimality of the restriction. In particular two-cycle
monotonicity holds.

Two-cycle monotonicity forces the coupling to be a map out of
Lebesgue measure. In fact if a set of positive Lebesgue measure
split between two particular sites $y_i,y_j$, then on their common
projection of support pairs the function
$x\mapsto |x-y_i|^p-|x-y_j|^p$ would be constant by applying the
two-cycle inequality in both directions. Its level sets are null:
along lines in direction $y_j-y_i$ it is strictly monotone by strict
monotonicity of $z\mapsto p|z|^{p-2}z$. Take the countable union
over pairs of sites. Finally condition any stationary optimum on
the marked input and average the conditional plan. This operation
preserves stationarity and cost; since the resulting optimum must
be a map, the conditional plan was already a factor of this input
almost surely. Averaging two possible optima in the same way proves
that the factor is unique. Write it $\Pi^*$; it is ergodic.

\paragraph{A trial plan with the exact finite target.}
For a grid tile $Q$ of fixed physical size $R$, choose a regular
conditional kernel
\[
 K_Q(\xi)=
 \mathbb E\!\left[\Pi^*|_{\{y\in Q\}}
                    \mid \omega|_Q=\xi\right],
\]
where $y$ is the target endpoint. Use translated versions of one
kernel for all translates of the same rectangle. The target
marginal is exactly $\xi$. For the empirical finite model this
kernel is defined almost surely: for large $L$ no repeated family
has both sites in the tile, and conditional on the number of sites
their positions and marks have a density relative to the corresponding
conditional Poisson law. On a null input, one can instead match
the sites separately to uniform mass in their tile. That fallback
has cost at most $C R^p\xi(Q)$ and also has exactly the right target.

Use the fallback too when the conditional $p$-cost of $K_Q$ exceeds
a deterministic threshold $A_R$. Choose $A_R$ so large that, for
the Poisson tile law, the expected conditional cost lost, the
expected fallback cost, and the expected affected mass, all divided
by $|Q|$, are less than $1/R$. This is possible by integrability
for each fixed $R$. In each tile of the finite torus use this
modified kernel at its observed raw marked configuration. Fold its
source endpoint back into the torus, sum all tile plans, and divide
by $\rho_L$. Denote the plan by $Q_{R,L}$; its target is exactly
$\nu_L$. Its source, denoted by $g_{R,L}$, is unconstrained.

We spell out the limits used with this construction. At fixed $R$,
laws of finite collections of tile inputs converge in total
variation, so their conditional kernels, including any finite
number of samples from a given site kernel, converge jointly in law
with the local input and each fixed-level reference allocation.
This applies to arbitrary measurable kernels. For intensive
expectations one may anchor at a tile and sum over its target
sites: on the truncation the cost is bounded by $A_R+C R^p\xi(Q)$
and the input masses have moments of every fixed order. This also
handles the factor $\rho_L^{-1}$, using the concentration above.
Any lost information from far source endpoints is controlled by the
mass-weighted displacement tails, or for testing a bounded window
by first restricting to targets in a larger window. As $R$ tends
to infinity along dyadic levels, the unmodified conditional kernels
on the nested tile of a given site converge locally to the kernel
of $\Pi^*$ by conditional martingale convergence, since $\Pi^*$
is a function of the full marked input. The increasing tiles exhaust
Euclidean space almost surely for the randomized nested grid.
This reasoning applies under the point Palm law as well: a site
chosen according to its mass in a bounded observation region has
a bias measurable in the local tile data, so conditioning on those
data is unchanged. Equivalently test the kernels by summing over
all observed sites using Campbell's formula. The fallback changes
the stationary expected affected mass and cost by $O(1/R)$.
Before the fallback, the expected per-volume cost of the conditional
kernel, and each of its expected $p$-cost tails at a fixed
truncation length, are exactly those of $\Pi^*$ by the tower
property. Folding cannot increase these upper bounds.
Therefore a diagonal choice $R=R(L)\to\infty$ sufficiently slowly
gives trial plans $Q_L$ with
\[
 \limsup_L V^{-1}\mathbb E\!\int d_{D_L}(x,y)^p\,dQ_L
 \le e_*,
 \qquad
 \lim_{K\to\infty}\limsup_L V^{-1}\mathbb E\!
        \int_{d_{D_L}(x,y)>K}d_{D_L}(x,y)^p\,dQ_L=0.
\]
Their per-site kernels converge jointly with those of $B_L$ to the
kernels of $\Pi^*,B$. For the diagonal selection one can use a
countable determining family of bounded local tests, integer
displacement thresholds, and the expected cost, testing first at
fixed tiling level. Compact local input convergence is taken before
removing any truncation.

\paragraph{Source repair and convergence of the optimizers.}\label{powers:par:flat-recovery}
Glue $Q_L(dx,dy)$ and $B_L(dz,dy)$ conditionally on their common
target $y$, taking the two source endpoints conditionally
independent for each site. Denote the resulting $(x,z)$ plan by
$\eta_L$. Its first marginal is the source of $Q_L$ and its second
marginal is Lebesgue measure. The kernel convergence just proved
and the displacement tail bounds imply local convergence in law
to the analogous gluing of $\Pi^*$ and $B$. To see this, one may
restrict all three endpoints to a large window and use finitely
many conditional samples at each of its finitely many sites;
independent sampling tests products of the two conditional kernels.
Then enlarge the window. A remotely located shared target with a
source in a fixed window costs a long edge for one of the two
original plans, controlled by the anchored tail estimates and
stationarity. The limit is an ergodic stationary plan with both
marginals Lebesgue. Also the $p$-cost of $\eta_L$ is uniformly
integrable along the sequence: when $d(x,z)>K$ the larger of
$d(x,y),d(z,y)$ exceeds $K/2$, and
$d(x,z)^p\le 2^p\max(d(x,y)^p,d(z,y)^p)$.
The stationary source-repair lemma thus gives
$V^{-1}\mathbb E W_p^p(g_L,dx)\to0$, with $g_L$ the source of
$Q_L$. By the triangle inequality in Wasserstein distance and then
in probability $L^p$, the intensive optimal cost has
$\limsup$ at most $e_*$.

Conversely, any joint local subsequential limit of the normalized
optimal plan and the input is a stationary coupling to $\omega$,
using the cost bound and two-ended tightness exactly as in the
existence argument. Lower semicontinuity gives $\liminf\ge e_*$.
Uniqueness identifies the entire local limit with $\Pi^*$ and
convergence of expected costs implies uniform integrability of the
$p$th powers of mass-weighted displacement lengths. Finally,
un-normalizing the cost leaves the limit unchanged: on
$|\rho_L-1|\le\epsilon$ the relative discrepancy is at most
$\epsilon$, and on its complement the torus diameter and a
Cauchy--Schwarz estimate give an exponentially small error.

\begin{lemma}\label{powers:lem:midpoint}
Let $p>1$ and let $U$ be the displacement of an optimal allocation
from volume. If $(x,y)$ is a dual-active pair of length $b>0$, then
almost every source in the ball of radius $c_p b$ about a geodesic
midpoint of $(x,y)$ travels at least $c_p b$. This holds on a flat
rectangular torus and on a fixed closed Riemannian manifold under metric
dilation. In the periodic Euclidean lift the same conclusion holds
for shortest lifted pairs. If a length-$b$ contact has either endpoint
in a window $W$, its midpoint ball lies in the $2b$-enlargement of $W$.
For any $q>0$ the integral of $|U|^q$ over that enlargement is at least
$c_{p,q}b^{d+q}$, with the geometric constants fixed under dilation.
\end{lemma}
\begin{proof}
If a source $z$ in this midpoint ball is assigned to $y'$ with
$d(z,y')<c_p b$, the two crossed distances are bounded by
$(1/2+2c_p)b$. Choose $c_p>0$ with $2(1/2+2c_p)^p<1$.
Dual equality at the active pair and at almost every allocated pair
implies the two-cycle inequality, contradicted by this strict saving.
The argument in a periodic lift uses the Euclidean crossed distances
as upper bounds on the periodic crossed distances. The midpoint ball
has volume at least $cb^d$ in the fixed-shape periodic geometry or the
dilated manifold, since $b$ is at most the physical diameter. Its
containment follows from its distance to either endpoint.
\end{proof}

\paragraph{What local allocation convergence gives for interfaces.}\label{powers:par:flat-contact}
For $p>1$ the lengths of all optimal edges having either endpoint
in a fixed bounded window are tight in probability. By
\cref{powers:lem:midpoint}, for an edge touching a window of diameter $A$
and of length in $[s,2s]$ the cost within its $O(s)$-enlargement is at
least $c s^{d+p}$.
Its expectation is $O((A+s)^d)$ by stationarity and the intensive
cost bound, also if the enlargement covers the torus. A dyadic
sum over $s\ge K>A$ proves a bound $C K^{-p}$.

On bounded windows with all active sites at bounded distance, the
finite source potentials $\min_i\{|x-y_i|^p-w_i\}$, normalized at
a point, are locally equi-Lipschitz. In a joint local realization,
an exhaustion and subsequence identify the limiting potential up
to constants: at Lebesgue almost every $x$ of its limiting
allocation region the gradient is $g_p(x-T^*(x))$. This follows
by passing the supporting inequalities on bounded sets for convergent
sites and weights. The identified gradient determines the normalized
potential on connected windows. For an active site its weight is
therefore determined by any allocated support pair. At a pair of
distinct bounded sites the difference-of-costs level surfaces are
graphs over the hyperplane orthogonal to their separation: the
normal derivative in this direction is strictly positive, and on
compact regions with a fixed positive site separation it is bounded
away from zero by continuity. They vary in $C^1$ locally as sites
and relative weights converge. Restricting a face to competing
inequalities is harmless away from triple ties. Almost surely no
three distinct Poisson sites are collinear. For any three such
sites the two cost differences have linearly independent gradients
outside their affine plane, because the three displacement vectors
are linearly independent there. In the plane a pair equality set
has at most one-dimensional area, by strict monotonicity along the
direction of the site separation. Thus the triple-tie locus has
zero $(d-1)$-dimensional area for $d\ge3$. Dominated convergence
in the local graph charts proves local convergence in law of the
interface conductance measures, tested on compactly supported
continuous functions. This assertion concerns a typical spatial
window; it is not a uniform estimate on remote poles or a
homogenized Green-kernel theorem.

\paragraph{Curved integrated replacement arrays.}\label{powers:par:curved-array}
Let $D$ be a fixed connected two-sheeted Riemannian cover of a smooth
closed connected volume-one manifold, with nontrivial deck isometry
$\gamma$. Write $X=D_1$ for its volume-one rescaling. For a base count
$n$, put $V=2n$ and $L=V^{1/d}$. The physical dilation $X_L$ has
volume $V$. At step $j$ the non-tag labels are
$2j$ independent exponential singletons and $n-1-j$
independent deck pairs, each ordinary deck family carrying
one shared exponential mark. The two integrated tags
are independent uniform labels with independent exponential
marks, or lie on one uniform deck pair with joint
mass density $e^{-\max(s,t)}/2$. Indeed,
$\int_0^\infty\!\int_0^\infty e^{-\max(s,t)}\,\dd s\,\dd t
=2\int_0^\infty u e^{-u}\,\dd u=2$.
These are the normalized insertion laws of \cref{prop:resp-tags}. Set $S=\sum_i m_i$,
$\rho=S/V$, $v_i=m_i/\rho$ and $\pi_i=v_i/V$. The
volume-source optimizer has cell volumes $v_i$. The raw
balanced cost multiplies that cost by $\rho$.

The locations and mark vector are independent. If a
physical window has diameter less than the deck separation,
the factorial moment measure of the sites, restricted
to that window, is bounded by the Lebesgue product of
the corresponding order. Any tuple containing both deck
mates contributes zero there. All other ordered tuples
have independent uniform marginals and there are at most
$(V)_k$ of order $k$. This gives the close-pair count
$O(a^d)$ per physical volume at distances $a<1$, and all
count moments on fixed windows. Counts in growing balls
of radius $R\ge1$ have $b$th moments $O_b(R^{db})$ up to
the diameter, by independent-family moment bounds.
The same estimates with a fixed number of families
exposed apply to site roots. Bernstein yields
$\rho\to1$ exponentially at fixed thresholds. The
integrated tag marginals either are exponential or have
density $(1+u)e^{-u}/2$, so both their positive moments
and inverse moments below one are uniformly bounded.

In a fixed physical chart window an ordinary deck
family can hit only once, an iid pair hits twice with
probability $O(V^{-2})$, and a tag hits with probability
$O(V^{-1})$. Thus the rare-family calculation gives the
unit-intensity exponentially marked Poisson law along
every sequence of stages. For two volume roots the
two-window input law converges to a product away from
the product-null diagonal and deck-partner locus. In
particular independent stages do not require a mixture
of stationary mark laws.

\paragraph{Global intensive cost moments.}\label{powers:par:curved-intensive}
Let $U$ denote the actual displacement vector in
physical coordinates, using its length globally.
On unit $X$ regularize the normalized marked measure
by heat time $L^{-2}$. The gradient of the smoothed
Green kernel is bounded by
$C(d_X(x,y)+L^{-1})^{1-d}$ by the local heat gradient
estimate integrated in time and the spectral gap.
Its $q$th moment against uniform $y$ is bounded
by $C_q L^{q(d-1)-d}$ for $q\ge2$ when $d>2$, and the
kernel is centered. Apply Rosenthal to the independent
family vectors, using the sum of the two vector moment
bounds for a deck family. The standard-deviation term
is $O((V L^{d-2})^{1/2})=O(L^{d-1})$. The higher-moment
term is $O((VL^{q(d-1)-d})^{1/q})=O(L^{d-1})$.
In the first term $q=2$ gives the centered second-moment bound.
With the normalized marked measure $\nu=S^{-1}\sum_i m_i\delta_{y_i}$
on unit $X$, put $\phi=(-\Delta)^{-1}(e^{L^{-2}\Delta}\nu-1)$.
After dividing by $S$ on $\rho\ge1/2$, the Poisson flux
has norm $O(L^{-1})$ in each fixed $L^q$, including
integration in $x$. To repair to the uniform source
interpolate with weight $1-(1-s)^p$ on the smoothed
measure and flux $\lambda'(s)\nabla\phi$ with
$\lambda(s)=1-(1-s)^p$. The weak continuity equation follows from
$-\Delta\phi=e^{L^{-2}\Delta}\nu-1$. The $p$-action is bounded by $p^p$ times the
$p$th flux integral because the interpolated density
is at least $(1-s)^p$. The marked-to-smoothed heat
coupling costs $O(L^{-p})$. The diameter bound on
$\rho<1/2$ absorbs its exponentially small probability.
Thus
\begin{equation}\label{powers:eq:curved-intensive-moments}
 \sup_{L,j}\E\left(L^{-d}\int_{X_L}|U|^p\right)^b<\infty
 \qquad(1\le b<\infty)
\end{equation}
under both integrated laws.

The same intensive estimate in dimension three holds for iid uniform
sites on any fixed closed connected smooth volume-one manifold with
independent Exp marks and at most one designated independent
$\Gamma(2,1)$ replacement mark, with $L=n^{1/3}$ for every integer $n$.
Indeed, centered independent singleton terms give the same two
Rosenthal terms, with $q$th mark moments bounded for both laws. Removing
the designated label if present leaves at least $n-1$ independent
Exp marks, which give the exponentially small lower tail for $S<n/2$.
The flux, smoothing and diameter estimates then apply as above.

\begin{proposition}\label{powers:prop:curved-bulk}
For every fixed $d\ge3$ and $p>1$, take either of the two integrated
replacement laws above, along any deterministic sequence of stages.
The expected intensive optimal $p$-cost converges to $e_{d,p,\Exp}$,
both with source volume and normalized atom masses and with the raw
balanced cost. Rooted at uniform volume in local orthonormal frames,
the marked input and the optimal allocation converge locally to the
stationary Poisson input and its unique optimal allocation,
conditionally on the macroscopic root. At two independent uniform roots, conditional on their macroscopic
positions away from the product-null diagonal and deck-partner locus,
the local limits are independent. Bounded local tests averaged over
volume roots converge in probability to their stationary expectations,
also with a bounded continuous test of the macroscopic root.
\end{proposition}

\begin{proof}
\emph{Cube recovery and curved histogram.}
For a dyadic cube of physical side $R$, the uniform-to-marked
normalized cube cost has expected intensive limsup at
most the stationary energy $e_*$ of \cref{powers:sec:hybrid-recovery}. The recovery construction is as follows. Condition the unique
stationary optimizer on the marked input in the cube
at the target end, fold its source into the cube and
divide by the raw mass density there. Folding contracts
distance to the target inside the cube. Concentration of
that density and the folded diameter bound on the bad
event transfer the mean cost and uniform $p$-tails.
Glue this trial to the dyadic reference with the same
target by conditionally independent source kernels.
For any fixed microscopic window away from the boundary
the trial kernels converge by martingale convergence
of the conditional law as the observed marked region
exhausts space. The dyadic kernels converge by local
finite-level tests and the displacement tails of the
remaining levels. The level norm is $O(r^{1-d/2})$ at
side $r$, because cell-mass deviations are $O(r^{d/2})$
in every fixed moment and the histogram move is at
most the relative deviation times $Cr$ on a balanced
parent. This is summable for $d>2$. At uniform roots
the grid phases tend to the nested Haar grid. The
glued law is ergodic as a factor of the mixing Poisson
input and the independent ergodic translation action
on that grid, and has two Lebesgue marginals. Its
$p$-tail follows from those of the two source kernels.
Reflect into the torus of side $2R$; a uniform root
is away from the seam with probability tending to one
for each fixed window, and reflection preserves the
limit law and tails. The source repair of Section~\ref{proof:powers-s4} costs
$o(R^d)$ in expectation. Folding that repair back gives
the stated cube upper bound. An empty cube can use
the identity in the repair. The raw cube cost per
volume has the same limsup because the cube density
concentrates and the normalized cube cost is at most
$CR^p$.

For the curved upper bound take finitely many separated
coordinate cubes of total volume $1-\epsilon$ or more,
with volume-preserving $(1+\epsilon)$-bi-Lipschitz
charts. Such families are obtained by local charts
and Vitali selection, shrinking a finite selected family
slightly for separation. In unit coordinates subdivide
to scale $\ell\asymp R/L$, with physical side tending
to $R$ at fixed $R$. Cover the residual by restricted
Voronoi cells of a maximal $\ell$-net. The pieces all
have diameter $O(\ell)$ and volume comparable to
$\ell^d$. For residual cells this follows from a
small ball at the net center and the exterior
half-space of a nearby coordinate cube. The constants
are uniform in the chosen family, with a threshold
on $\ell$ depending on its positive separation and
chart buffers.

Let the histogram spread each cell's normalized
mass on its own volume. Average the Green-gradient
kernel on such a cell $Q$. The average is bounded by
$C(d_X(x,Q)+\ell)^{1-d}$ using the integrable singularity
and the cell volume bound. The resulting kernel
at a uniform site's cell is centered because all
cell averages weighted by cell volume sum to zero.
Its $q$th moment is $O(\ell^{d-q(d-1)})$ for $q\ge2$.
The family Rosenthal calculation after scaling gives
the flux norm on $\rho\ge1/2$ bounded by
\[
 C_q\bigl(R^{1-d/2}+R^{1-d+d/q}\bigr)
 \le C_q R^{1-d/2}.
\]
The same density interpolation repairs the histogram
at this order in physical Wasserstein distance.
For each fixed $R$ the local Poisson law and uniform
integrability of the raw cube mass give the cube cost
limit. Residual cells cost at most $C\epsilon R^p$ per
volume in expectation because their mean normalized
mass equals their volume. Take $L\to\infty$, then
$\epsilon\downarrow0$, then dyadic $R\to\infty$.
This gives the bulk limsup $e_*$.

For the bulk lower bound, take local vague limits of
plans rooted at uniform volume. The bound
\eqref{powers:eq:curved-intensive-moments} gives two-ended tightness by
Fubini and removal of long edges. The local
input law and $\rho\to1$ give the exact marked
target marginal. Rerooting by a fixed physical
vector in smooth local frames gives a stationary
limit conditional on the macroscopic root.
Lower semicontinuity of the cost and the bulk limsup
force the stationary optimum at almost every
anchor. By \cref{powers:sec:hybrid-recovery} the law is the
unique allocation factor of the Poisson input.
At two roots the limiting allocations are
therefore independent whenever the inputs are
independent. The second-moment argument for
bounded local tests gives anchored empirical
convergence in probability. All arguments hold
along arbitrary deterministic stage sequences.
For the raw intensive cost, use $\rho\to1$ and the uniform intensive
moments in \eqref{powers:eq:curved-intensive-moments}, with the same
concentration of the total mass.
\end{proof}

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Uniform moments of the optimal displacement for every strictly convex power}\label{proof:powers-s6}
\label{powers:sec:restricted-maximal-displacement}

\paragraph{Flat rectangular arrays.}
Let $d>2$, $1<p<\infty$, and let $D_L$ be a flat rectangular torus
of volume $V$ with sides between $L$ and $2L$. Let $T$ be the
optimal map for the cost $d_{D_L}(x,y)^p$ from $dx$ onto
$\nu=\omega_L/\rho_L$, with the hybrid family and integrated
insertion laws of Section~\ref{powers:sec:hybrid-recovery}. Write $u(x)$
for the shortest lift of $T(x)-x$. For every $0<q<\infty$,
\begin{equation}
 \sup_{L,\text{ family types}}\mathbb E\fint_{D_L}|u|^q\,dx<\infty .
 \label{powers:eq:power-disp-all-moments}
\end{equation}
All constants below may depend on $d,p$ and the fixed aspect bound.
The argument uses an unshifted approximation theorem and thus applies
also to $1<p<2$. For a comparison, Theorem~1.2 of~\cite{GKT} gives bipartite displacement moment bounds up to logarithmic factors for $p\ge2$, and its deterministic Theorem~1.3 also has $p\ge2$ and a different shifted iteration. These are context only and are not used: they would not by themselves give the uniform marked-hybrid estimate proved here, especially for $1<p<2$.

\paragraph{Required input estimates.}
For an injective deterministic ball $B=B(z,R)$, compute transport in its Euclidean lift and define
\[
 D(B)=|B|^{-1}W_p^p(\nu|_B,\kappa_B\,dx|_B)
       +R^p|\kappa_B-1|^p/\kappa_B^{p-1},
 \qquad \kappa_B=\nu(B)/|B|;
\]
take $D(B)=\infty$ if $\kappa_B=0$. The proof uses only
\begin{align}
 &\mathbb E\bar v^b\le C_b,\qquad
    \bar v=V^{-1}\int_{D_L}|u|^p\,dx, \qquad 1\le b<\infty,
       \label{powers:eq:power-gl-global}\\
 &\mathbb P(D(B)>D_*)\le C_m R^{-m}
   \quad(1\le R\le c_d L,\ m<\infty)
       \label{powers:eq:power-gl-ball}
\end{align}
for some fixed $D_*<\infty$, uniformly over the indicated balls.
The two inputs are verified below. In particular no inverse moment is
assumed for the mass of a ball that can be empty.

\paragraph{Deterministic estimates.}
Extend the graph periodically to $\mathbb R^d$ using shortest lifts.
It is Euclidean $c$-cyclically monotone, $c(w)=|w|^p$, since the
alternative Euclidean costs dominate their torus counterparts.
Use \cref{powers:lem:midpoint} in the full periodic lift.

Put $v=|u|^p$ and, for a constant $M\ge1$ to be chosen, define the
open periodic set
\[
 O_t=\left\{x:\sup_{r\ge Mt}
         |B_r|^{-1}\int_{B(x,r)}v>t^p\right\},\qquad t\ge1.
\]
All the integrals are over lifted Euclidean balls, with periodic $v$.
Their maximal operator satisfies a weak $(1,1)$ bound on the torus
with an aspect-uniform constant: for $r\le L$ this is the usual
periodic covering argument, and for $r>L$ all averages are
$\le C\bar v$ by tiling. The set is open by continuity in the center
at each positive radius. If $|u(x)|=h>C_0 Mt$, the midpoint ball
above is contained in $B(x,2h)$ and yields an average at least
$c h^p>t^p$. Thus
\begin{equation}
 V^{-1}|\{|u|>C_0 M t\}|\le V^{-1}|O_t|.
 \label{powers:eq:power-gl-witness}
\end{equation}

We will prove, writing $A(t)=\mathbb E|O_t|/V$, that for a fixed
$K>1$ independent of $\delta\in(0,1)$, one can choose $M=M(\delta)$,
$T_\delta<\infty$ such that
\begin{equation}
 A(Kt)\le C\delta K^{-p} A(t)+C_{\delta,m}t^{-m}
 \qquad(t\ge T_\delta,\ m<\infty).
 \label{powers:eq:power-gl-recursion}
\end{equation}
On $\bar v\ge c t^p$ charge the entire torus to this event, whose
probability is $O_m(t^{-m})$ by \eqref{powers:eq:power-gl-global}. Choose
$c$ small enough that otherwise the weak maximal inequality gives
$|O_t|<c_1 V$ with $c_1$ as small as needed below. If $O_t$ is
empty there is nothing to prove. Form a periodic dyadic Whitney
decomposition of $O_t$ into disjoint rectangles with side lengths
comparable to $a$ and with a point $z\notin O_t$ at distance $\le C_Wa$
from every point of each rectangle $Q$. For example take the
maximal dyadic rectangles whose fixed concentric enlargement is
contained in $O_t$ and disregard their null boundaries. Because
$|O_t|<c_1 V$, every rectangle has $a<c_2 L$ with $c_2$ arbitrarily
small by choice of $c_1$. The rectangles come from a deterministic
dyadic grid on the fundamental torus.

Suppose $x\in Q\cap O_{Kt}$ has a witness ball of radius $r\ge MKt$.
If $r\ge a$, then
\[
 \fint_{B(x,r)}v\le(1+C_W)^d\fint_{B(z,r+C_Wa)}v
                  \le (1+C_W)^d t^p .
\]
Choose $K^p>(1+C_W)^d$. Thus every witness has $r<a$, and every
relevant $Q$ has $a>MKt$. Set $R=C_Ra$, with $C_R$ fixed large
enough that all such balls lie in $B_R$ centered at the deterministic
center of $Q$. Choose $c_2$ so small that $4R\le c_d L$.

For any edge of length $h$ having either endpoint in $B_{4R}$,
\cref{powers:lem:midpoint} and the estimate at $z\notin O_t$ give
\[
   c h^{d+p}\le \int_{B(z,C(a+h))}v
                 \le C (a+h)^d t^p .
\]
The estimating radius can be taken at least $a>Mt$. If $h\ge a$,
this gives $h\le C t$ and thus $h\le C a$ also in this case.
Consequently all sources of the edges with either endpoint in
$B_{4R}$ belong to a ball of radius $C'a$ around $z$. Their
two-ended energy therefore satisfies
\begin{equation}
 E(B_{4R}):=|B_{4R}|^{-1}
       \int_{\{x\in B_{4R}\ \mathrm{or}\ y\in B_{4R}\}}|x-y|^p\,d\pi
       \le C_E t^p .
 \label{powers:eq:power-gl-ends}
\end{equation}
This counts each source at most once in the lifted pair graph.

Use \cite[Theorems~1.1 and~7.1]{Koch} for $c(w)=|w|^p$. In physical coordinates,
if $(E(B_{4R})+D(B_{4R}))/R^p\le\epsilon(\delta)$, they give
a field $\xi$ on $B_R$ satisfying
\begin{align*}
 \sup_{B_R}|\xi|^p &\le C\big(E(B_{4R})+D(B_{4R})\big),\\
 \fint_{B_R}|u-\xi|^p\,dx
      &\le \delta E(B_{4R})+C_\delta D(B_{4R}).
\end{align*}
The sign of $\xi$ is chosen according to the orientation of $u$.
The first constant is independent of $\delta$: it is the constant of the supremum bound $\sup_{B_1}|D\varphi|^{p'}\lesssim E(4)+D(4)$, $p'=p/(p-1)$, in \cite[Theorem~1.1]{Koch}, transferred to $\xi=\nabla c^*(D\varphi)$ by the identity $|\xi|^p=p^{-p'}|D\varphi|^{p'}$ (for $c(w)=|w|^p$ one has $|\xi|=(|D\varphi|/p)^{p'-1}$ and $p(p'-1)=p'$). The implicit constant of \cite[Theorem~1.1]{Koch} depends only on $d$, $p$ and the constants of the strong $p$-convexity and controlled-duality $p$-growth of the cost, namely the cost conditions in \cite[Sections~1.1 and~2.1, (1.11)--(1.14)]{Koch}. It carries no dependence on the tolerance $\tau$, which enters only through the excess prefactor of \cite[Theorem~7.1]{Koch}.
The theorem is for $1<p<\infty$ and finite equal-mass marginals, and its
local energy $E$ counts both endpoints, as in \eqref{powers:eq:power-gl-ends}.
The source part of Koch's data is zero. Rescaling both endpoints by $1/R$ and their
mass by $R^{-d}$ gives the displayed physical formulas.
For the finite-measure hypothesis, restrict the periodic plan to
pairs with an endpoint in $B_{4R}$: this is a finite $c$-cyclically
monotone plan with bounded support, hence optimal for its own
marginals; both its marginals on $B_{4R}$ and all the energy there
are unchanged.

If $D(B_{4R})\le D_*$, take $t\ge T_\delta$ such that
$D_*\le t^p$ and $C_\delta D_*\le\delta t^p$.
Choose $M=M(\delta)$ sufficiently large that
$(C_E+1)t^p/R^p\le\epsilon(\delta)$ whenever $a>MKt$.
It follows that $|\xi|\le C_3 t$ on $B_R$, where $C_3$ is
independent of $\delta,M$, and
$\int_{B_R}|u-\xi|^p\le C\delta t^p a^d$.
Choose $K$ additionally so large that $K^p>2^p C_3^p$, entirely
independently of $\delta$. For any witness ball in $B_R$ its average
of $|u-\xi|^p$ is then at least $2^{-p}K^p t^p$, by the triangle
inequality for normalized $L^p$. The Euclidean weak $(1,1)$ maximal
inequality for $|u-\xi|^p\mathbf 1_{B_R}$ gives
\[
      |Q\cap O_{Kt}|\le C\delta K^{-p}|Q| .
\]
On rectangles failing the data condition use their full volume.
At a fixed side length the deterministic grid rectangles tile the
torus, so the expected fraction charged to all bad rectangles at that
level is $\le C_m a^{-m}$ by \eqref{powers:eq:power-gl-ball}, without
conditioning on a random Whitney center. Summation over the dyadic
levels $a>MKt$ gives $O_m(t^{-m})$. The good rectangles are disjoint
and sum to at most $|O_t|$ since $O_{Kt}\subset O_t$. This proves
\eqref{powers:eq:power-gl-recursion}.

\paragraph{Iteration of the tail bound.}\label{powers:par:tail-iteration}
Let $A(t)$ be the expected normalized volume of the witness set $O_t$,
with $0\le A(t)\le1$ and $A$ nonincreasing. Suppose that displacements
above $C_0M(\delta)t$ belong to $O_t$ up to a null set. Fix $K>1$
before choosing $\delta$. Suppose that for each $\delta\in(0,1)$ the
bound $A(Kt)\le C\delta K^{-p}A(t)+C_{\delta,m}t^{-m}$ holds for
$t\ge T_\delta$ and every finite $m$, with $C$ independent of $\delta$.
Choose $m>q+1$ and $\delta$ small enough that
$C\delta K^{-p}<K^{-q-1}$. Iteration on
$T_\delta K^j$, using $A\le1$ and monotonicity between levels, gives
$A(t)\le C_{q,\delta}t^{-q-1}$. The witness scale $M(\delta)$ is fixed
at this point, so layer-cake integration yields the spatial $q$th moment.
In the flat setting this proves \eqref{powers:eq:power-disp-all-moments}
given the two inputs \eqref{powers:eq:power-gl-global}
and \eqref{powers:eq:power-gl-ball}.

\paragraph{Ball data for the marked hybrids.}\label{powers:par:flat-ball-data}
For completeness we verify the two probabilistic inputs without an
iteration theorem for nonlinear matching. First,
\eqref{powers:eq:power-gl-global} follows by optimality from the dyadic
reference coupling of Section~\ref{powers:sec:hybrid-recovery}, which has
annealed displacement moments of every order, and Jensen.

We record the dyadic construction on a ball for an ordinary marked
Poisson sample of intensity $\lambda\in[1/2,2]$ with independent
unit exponential marks. Identify the cube $[-R,R]^d$ with $B(0,R)$
by $F(z)=z\|z\|_\infty/|z|$ and $F(0)=0$. It and its inverse are
dimensionally bi-Lipschitz. Write the pulled-back Lebesgue measure
as $J dz$, $c\le J\le C$. A dyadic subcube $P$ has chart volume
$w_P=\int_P J\asymp s^d$ at side $s$. The chart mass density at a
given level is $J\omega(P)/w_P$ on $P$.
In a parent with every child density $\omega(C)/w_C$ between
$\lambda/2$ and $2\lambda$, the child-to-parent displacement is
bounded pointwise by
\[
 C s\max_{C\text{ child of }P}|\omega(C)/w_C-\lambda|.
\]
Indeed on the parent the difference of the two histogram densities
has integral zero and supremum bounded by the displayed maximum
times a constant. Solving its divergence equation by coordinate
averaging and integrating each successive mean-zero component in
its own coordinate gives a zero-normal-flux field of supremum at
most $Cs$ times that difference. The linear density interpolation
is bounded below, hence the dynamic transport representation
(or the superposition principle for its bounded velocity) gives
the stated displacement bound. On other parents use the trivial
diameter bound $Cs$. Terminal cells of side comparable to one
match to their marked points at bounded distance.

At deterministic $s\ge1$ the raw child masses have centered
$k$th absolute moment $\le C_k s^{dk/2}$ for $k\ge2$, and the
bad-parent event has probability $\le C\exp(-c s^d)$ by compound
Poisson Bernstein estimates. The parent $p$-cost per chart
volume at this step thus has $L^b$ norm $\le C_b s^{p(1-d/2)}$
for every $b\ge1$: weight the preceding displacement power by
$\omega(P)/w_P$, use H\"older with the higher count moments and
the exponential bound on the bad event. Convex averaging over
parents preserves this bound. Minkowski's inequality first for
$W_p$ and then for the random normalized distance in $L^{pb}$
sums the $p$th roots of the level bounds; their dyadic sum is
finite since $d>2$. These arguments apply equally to one chart
subcube. Thus its raw marked-to-uniform cost per chart volume,
denoted by $Z_P$, has all moments uniformly bounded.

For $R$ sufficiently large group a ball's chart into mesoscopic
dyadic leaves of sides $s\asymp\sqrt R$. The variables $Z_P$ are
independent in these leaves, with uniformly bounded means and
moments. The chart-volume-weighted average exceeds a fixed threshold
above the means with probability $O_m(R^{-m})$ for every $m$:
Rosenthal's inequality \cite{Rosenthal} of arbitrarily high order applies to the
centered variables, the weights being $O((s/R)^d)$. On all the
larger dyadic levels, Bernstein and a union bound over at most
$C R^d$ children give, outside an event $O_m(R^{-m})$,
\[
     |\omega(C)/w_C-\lambda|\le C b^{-d/2}\log R
      \quad\text{for each child of side } b\ge c\sqrt R .
\]
The total coarse redistribution displacement is then at most
$C\sum_{b\ge c\sqrt R} b^{1-d/2}\log R=o(1)$, summing over
dyadic $b$. Also $\omega(B)/|B|$ is bounded there. Pushing back
to the ball, the triangle inequality gives a fixed threshold
with $O_m(R^{-m})$ failure probability for the raw ball
transport cost per volume, uniformly in $\lambda$.

Choose $c_d$ small enough that a deck pair cannot have both sites in
the ball. Given the entering labels and total count $k$, their
locations are independent uniform in the ball, whether the ordinary
families are independent or repeated. The entering marks are
independent exponentials except possibly the single entering member
of an exceptional deck pair. Its marginal density is
$(1+t)e^{-t}/2$, whose ratio to the exponential density has every
finite moment. Thus a Cauchy--Schwarz change of measure costs only a
fixed power in the probability estimates. The count lies in
$[|B|/2,2|B|]$ outside an $O(e^{-c R^d})$ event by independent
family Bernstein. For each $k$ in this interval the ordinary
conditional input law equals the Poisson law of intensity
$\lambda=k/|B|$ conditioned on its count $k$, which costs at most
$C R^{d/2}$ in probability by Stirling's estimate. Hence the
raw transport threshold bound transfers to the hybrid.

Finally $\kappa_B=\omega(B)/(|B|\rho_L)$. Finite exponential
family moments, with single-family tails localized by the entering
probability, give for $R\le c_dL$
\[
 \mathbb P\left(
   |\omega(B)/|B|-1|>C/R\ \text{or}\ |\rho_L-1|>C/R
 \right)\le C\exp(-c R^{d-2}).
\]
The exceptional family changes either mean density by $O(V^{-1})$.
Outside this exceptional event at large $R$, $\rho_L^{-1}$ and
$\kappa_B^{-1}$ are bounded, the density term in $D$ is $O(1)$,
and the normalized transport term is the raw one times
$\rho_L^{-1}$. This proves \eqref{powers:eq:power-gl-ball}, with bounded
$R$ absorbed in the constants, and completes the proof.

\paragraph{Reach in the flat integrated arrays.}\label{powers:par:flat-reach}
For the flat integrated laws of \cref{powers:sec:hybrid-recovery},
\cref{powers:lem:midpoint} and \eqref{powers:eq:power-disp-all-moments}
give $H\le L^\zeta$ for every fixed $\zeta>0$ with failure
$O_{\zeta,A}(L^{-A})$ for each $A>0$, where $H$ is the maximum active
reach. Indeed $H^{d+q}\le C_{p,q}\int_{D_L}|u|^q$ and
$V\asymp L^d$, so one can take $q$ arbitrarily large in Markov's
inequality. The same window argument as in
\hyperref[powers:par:flat-contact]{the flat bulk proof}, now with
the $q$th spatial moment, supplies all-order tails for contacts
at a uniform volume root.

\paragraph{Local approximation with a relative cost error.}
\begin{lemma}\label{powers:lem:relative-approximation}
Let $d\ge3$ and $p>1$. Use Euclidean balls in $\R^d$ and write \(c(z)=|z|^p\), \(p'=p/(p-1)\).
Let \(\Pi\) be a finite plan supported on \(B_5\times B_5\), with
marginals \(\lambda,\mu\) and \(\lambda|_{B_4}=dx|_{B_4}\).
Suppose the segments have length at most \(h\le1/4\). Write
\(E=\int c(y-x)\,d\Pi\), and assume
\begin{equation}
 E\le \int c(y-x)\,d\widetilde\Pi+\omega E
 \qquad\text{for every coupling of }\lambda,\mu .
 \label{powers:eq:relative-slack}
\end{equation}
For \(b\in[2,4]\), set \(\kappa_b=\mu(B_b)/|B_b|\) and
\[
 d_b=W_p^p(\mu|_{B_b},\kappa_b dx|_{B_b})
                  +|\kappa_b-1|^p/\kappa_b^{p-1},
\]
with \(d_b=\infty\) for an empty ball. Suppose \(d_4\le d_0\),
and \(d_b\le d_0\) on a set of radii \(b\in[2,3]\) of measure
at least \(3/4\). For any \(\delta>0\), if \(h,\omega,d_0\)
are small enough depending on \(d,p,\delta\), there is a field
\(\xi_*\) on \(B_1\) with
\begin{equation}\label{powers:eq:relative-approximation}
 \|\xi_*\|_{L^\infty(B_1)}^p\le C(E+d_0),\qquad
 \int_{x\in B_1}|y-x-\xi_*(x)|^p\,d\Pi
             \le\delta E+C_\delta d_0 .
\end{equation}
The first \(C\) is independent of \(\delta\). Transport costs of
finite measures of equal mass use their full mass.
\end{lemma}

\begin{proof}
Use straight segments \(X_s=x+s(y-x)\), with \(\Omega_b\)
the segments meeting \(B_b\), and \(f_b,g_b\) the entry
and exit measures on its sphere. Choose radii carrying no
endpoint mass. Clipping to \(\overline B_b\) gives marginals
\(\lambda|_{B_b}+f_b,\mu|_{B_b}+g_b\). The integral over
\(b\in[2,3]\) of crossing energy is at most \(hE\), by the
length of the interval of radii crossed. For every such
radius crossing segments have mass \(O(h)\), since their
sources lie in the \(h\)-annulus inside \(B_4\).

Use the boundary projection in
\cite[proof of Lemma~5.1]{Koch}. Glue the target
in \(B_4\) to
\(\kappa_4 dx|_{B_4}\) by one fixed optimal repair, extended
by the identity off \(B_4\). For each exit segment, project the
repaired endpoint \(z\) radially onto \(\partial B_b\) to form
\(\bar g_b\). Project original source endpoints for entries to
form \(\bar f_b\). Crossing endpoints are in \(B_4\); the
projected measures have the same masses as \(g_b,f_b\).
Before projection each endpoint marginal has bounded volume
density. If such a measure \(\nu\) projects to sphere density
\(G_b\), then
\[
 \int_{\partial B_b}|G_b|^p\,dA
     \le C\int_{B_4}\bigl||z|-b\bigr|^{p-1}\,d\nu(z).
\]
On each ray the radial density is bounded, using the Jacobian factor
$(|z|/b)^{d-1}\le 2^{d-1}$. The weighted moment of a given ray mass is bounded
below by filling the interval closest to \(b\) first. Integrate
over crossing radii using
\[
 \int_{\{b:\ {\rm segment\ crosses}\ b\}}
       \bigl||z|-b\bigr|^{p-1}\,db
 \le |y-x|(|y-x|+|y-z|)^{p-1}
 \le C(|y-x|^p+|y-z|^p).
\]
For entries take \(z=x\). If the crossing is at \(w\), the
projection moves \(w\) by at most \(2|z-w|\). Hence the
transport cost to the boundary repair is at most \(C\)
times the crossing energy plus \(C d_0\). By discarding sets
of radii of measure at most \(1/8\) for each of the crossing
energy and the sum of the boundary norms, choose \(b\) such that
\begin{align*}
 \int_{\rm crossings}|y-x|^p\,d\Pi&\le C hE,\\
 \|\bar f_b\|_{L^p(\partial B_b)}^p+\|\bar g_b\|_{L^p(\partial B_b)}^p
    &\le C(E+d_0),\\
 W_p^p(f_b,\bar f_b)+W_p^p(g_b,\bar g_b)&\le C(hE+d_0),
 \qquad d_b\le d_0 .
\end{align*}

Let \(e=E+d_0>0\), the zero case being immediate.
Choose the mean-zero Neumann potential with
\(\xi=\nabla c^*(\nabla\phi)\) and
\begin{equation}
 \int_{B_b}\xi\cdot\nabla v
   =(\kappa_b-1)\int_{B_b}v+\int_{\partial B_b}v(\bar g_b-\bar f_b).
 \label{powers:eq:relative-neumann}
\end{equation}
The right hand side kills constants by mass balance.
Convex minimization of \(\int c^*(\nabla\phi)\) minus this
functional gives the equation. Testing with \(\phi\) and
using the trace and Poincar\'e inequalities yields
\(\|\nabla\phi\|_{p'}\le C e^{1/p'}\). The interior estimate
in \cite[Lemma~1.2(ii), equation~(1.32)]{Koch} gives
\(\sup_{B_{3/2}}|\nabla\phi|\le C e^{1/p'}\).
It applies to the \(p'\)-power dual, with a constant volume
right hand side and an \(L^p\) boundary flux on a ball.

For every \(\varepsilon>0\) we can choose a smooth \(\psi\) with
\begin{equation}\label{powers:eq:relative-smoothing}
 \|\nabla(\psi-\phi)\|_{L^{p'}(B_b)}\le \varepsilon e^{1/p'},\quad
 \|\psi\|_{C^2(\overline B_b)}\le C_\varepsilon e^{1/p'},\quad
 \|\nabla\psi\|_{L^\infty(B_1)}\le C e^{1/p'} .
\end{equation}
For uniform approximation, set \(u(z)=e^{-1/p'}\phi(bz)\) on
\(B_1\). Homogeneity and \(2\le b\le3\) imply that these
normalized potentials have uniformly bounded \(L^p\) flux data
and bounded constant volume data. They are precompact in
\(W^{1,p'}\): extract strong \(L^{p'}\) convergence in volume
and of traces by compact embedding. Test the difference of
two rescaled equations with the difference of the potentials.
The bounded data make the right hand side tend to zero.
Monotonicity then gives strong convergence of the gradients,
directly for \(p'\ge2\) and by H\"older and bounded gradient
norms for \(p'<2\). Fix a bounded Sobolev extension from the unit
ball to \(\mathbb R^d\) and mollify the extensions. The mollification
operators are uniformly bounded in \(W^{1,p'}\) and converge strongly
to the identity there. A finite net in the compact closure of the
normalized extensions gives uniform convergence over the whole family.
Choose one scale \(\ell=\ell(\varepsilon,d,p)\le1/12\) on the unit ball,
small enough for the first bound of \eqref{powers:eq:relative-smoothing}
after scaling back, where all scaling factors in \(b\) are bounded.
At this fixed scale the uniform \(W^{1,p'}\) bound gives the
\(C^2\) estimate by convolution. For evaluation on the physical
\(B_1\subset B_b\) in these coordinates, the convolution uses only
points at distance at most \(b\ell\le1/4\) from that ball, and
thus only the interior gradient bound on \(B_{3/2}\).
The resulting supremum constant is independent of \(\varepsilon\).

For the cost bound, write the boundary densities as measures on
\(\partial B_b\), and on \(\mathbb R^d\) set
\[
 \sigma_s=(1-s+s\kappa_b)\,dx|_{B_b}+(1-s)\bar f_b+s\bar g_b,
 \qquad J_s=\xi\,dx|_{B_b},\qquad 0\le s\le1 .
\]
For every \(\varphi\in C_c^1(\mathbb R^d)\), equation \eqref{powers:eq:relative-neumann}
gives \(\frac{d}{ds}\int\varphi\,d\sigma_s=\int\nabla\varphi\cdot dJ_s\).
Thus the pair satisfies the whole-space continuity equation, including
the varying sphere masses through the normal flux. The total mass
is constant. Since \(1-s+s\kappa_b\ge\min(1,\kappa_b)>0\),
\(J_s\ll\sigma_s\). Its density is \(\xi/(1-s+s\kappa_b)\)
on the volume part and zero on the sphere part. The dynamic
transport inequality, applied after dividing both measures by
their common mass and then restoring that mass, gives
\[
 W_p^p(\sigma_0,\sigma_1)
 \le \int_0^1\int_{\mathbb R^d}\left|\frac{dJ_s}{d\sigma_s}\right|^p
                        \,d\sigma_s\,ds
 \le \min(1,\kappa_b)^{1-p}\int_{B_b}c(\xi)
 \le (1+C d_0^{1/p})\int_{B_b} c(\xi).
\]
Glue to the actual trace marginals, and then attach the
exterior pieces of the original segments conditionally on
their entry and exit points. This restores the original
marginals on \(\Omega_b\). Keep \(\Pi|_{\Omega_b^c}\) and
apply \eqref{powers:eq:relative-slack}, canceling its unchanged cost. The exterior
pieces cost \(O(h E)\) before attaching. Using
\(|v+w|^p\le(1+\nu)|v|^p+C_\nu|w|^p\) in the gluings,
for \(0<\nu<1\) this gives
\[
 \int_{\Omega_b}c(y-x)\,d\Pi-\int_{B_b}c(\xi)
 \le C(\nu+d_0^{1/p}+\omega)e+C_\nu(hE+d_0).
\]

Integrate the Fenchel difference
\(c(y-x)+c^*(\nabla\psi(X_s))-(y-x)\cdot\nabla\psi(X_s)\)
over segment portions inside \(B_b\) in parameter time. Its
first term is bounded by the cost on \(\Omega_b\). The
second differs from \(\int_{B_b}c^*(\nabla\psi)\) by at most
\(C_\varepsilon he\): the crossing mass is \(O(h)\), and
on interior segments evaluate at the source using the
\(C_\varepsilon e\) Lipschitz bound and \(h\)-displacement.
The signed pairing of \(\nabla\psi(X_s)\) with \(y-x\) equals
\(\int\psi(d\mu|_{B_b}-d\lambda|_{B_b}+dg_b-df_b)\) by segment
integration. Its difference from \(\int_{B_b}\xi\cdot\nabla\psi\)
is bounded by \(C_\varepsilon e^{1/p'}(hE+d_0)^{1/p}\) by
\eqref{powers:eq:relative-neumann}, the data and trace repairs, and their bounded masses.
Finally
\[
 \int_{B_b}\big(c(\xi)+c^*(\nabla\psi)-\xi\cdot\nabla\psi\big)
       \le C\varepsilon e ,
\]
by subtracting the zero value at \(\nabla\phi\) and using
H\"older and \eqref{powers:eq:relative-smoothing}. First take
\(\nu,\varepsilon\) small, then \(h,\omega,d_0\) small.
Young's inequality for the error containing \(d_0^{1/p}\)
then gives an integrated Fenchel bound
\(\delta_1 E+C_{\delta_1}d_0\) for any prescribed \(\delta_1>0\).
For a source in \(B_1\) the whole segment lies in \(B_b\).
Replacing \(\nabla\psi(X_s)\) by \(\nabla\psi(x)\) costs at
most \(C_\varepsilon h e\) by the \(C^2\) bound, power growth
and \(\int_{x\in B_1}|y-x|\,d\Pi\le C E^{1/p}\).
Set \(\xi_*=\nabla c^*(\nabla\psi)\). Strong \(p\)-convexity
bounds the last Fenchel difference below by a constant times
\((|y-x|+|\xi_*|)^{p-2}|y-x-\xi_*|^2\). This controls the
\(p\)-power directly for \(p\ge2\). For \(p<2\), H\"older
bounds its integral to the power \(p/2\) times
\((C e)^{1-p/2}\). Young's inequality gives the second part
of \eqref{powers:eq:relative-approximation} with any desired \(\delta\)
by choosing \(\delta_1\) sufficiently small. The first part
follows from the interior bound in \eqref{powers:eq:relative-smoothing}.
\end{proof}

\paragraph{Ball data in volume coordinates.}\label{powers:par:curved-ball-data}
Straighten the volume form of an ordinary normal
chart by integrating its density in the last
coordinate. The derivative of the volume
correction differs from the identity by
$O((R/L)^2)$ at radius $CR$ for $R\le cL$.
A buffered chart gives the relative distance
and power-cost error $O((R/L)^2)$, including
the minimizing geodesic in the buffer. With $c$
small these charts cannot contain a deck pair.
Condition on the entering labels. Within a fixed
ball their locations are independent uniform in
volume coordinates. Ordinary marks there are
exponential; there can be one changed deck tag,
with density ratio $(1+u)/2$ relative to an
exponential. The distinct independent tags
need no density change.

For a deterministic physical chart ball $B$ of radius $R\ge1$ and
volume $v=|B|\asymp R^d$, use the flat definition of $D(B)$, with the
normalized target and Euclidean cost in volume coordinates. We will
obtain the probability bound \eqref{powers:eq:power-gl-ball} for this
chart ball. The
entering count is in $[v/2,2v]$ off exponential
error for large $R$. Conditional on a count $k$
there, the Poisson ball data of \hyperref[powers:par:flat-ball-data]{the flat Poisson ball estimate} at intensity
$k/v$ transfer by conditioning at the mean count
with cost $O(v^{1/2})$ and by the bounded
second moment of the tag likelihood ratio.
The flat bound follows from dyadic
histogram costs on independent subcubes of
side comparable to $R^{1/2}$ and a coarser
level sum $O(R^{(1-d/2)/2}\log R)$.
Polynomial losses preserve the bound
$O_m(R^{-m})$ for all $m$ at one fixed data
threshold. Raw ball and global mass densities
are within $C/R$ of one off
$O(\exp[-c R^{d-2}])$ by Bernstein:
the variance-scale mass is $O(R^d)$ locally,
the deviations are $O(R^{d-1})$, and
$L^d/R^2\gtrsim R^{d-2}$ for the whole
sample. This controls the normalized density
term and the normalization by $\rho$.
Fubini and Markov give the same bad-data
order for the event that more than $1/4$
of the radii scaled from $[2,3]$ fail,
together with the outer-ball test. Thus
$d_0=O(R^{-p})$ for the rescaled good chart.

\paragraph{Iid ball data in dimension three.}
For the iid three-dimensional input specified after
\eqref{powers:eq:curved-intensive-moments},
the conditional count and Poisson conditioning argument is the same.
If the ball contains the designated $\Gamma(2,1)$ mark, its likelihood
ratio relative to an exponential mark is $u$, which has bounded second
moment against the exponential law. The ball Bernstein bound uses
a variance scale $O(R^3)$ and a mass deviation of order $R^2$. The
total-density bound uses $L^3/R^2\gtrsim R$. Thus the two density tests
fail with probability $O(e^{-cR})$. These data and \eqref{powers:eq:curved-intensive-moments} are the separate inputs
for the iid application. The same Fubini and Markov step supplies
$d_0=O(R^{-p})$ for the admissible radii and the outer ball.

\paragraph{Displacement moments on closed manifolds.}
\begin{theorem}\label{powers:thm:curved-moments}
Fix $d\ge3$ and $p>1$. For the two integrated replacement laws in the \hyperref[powers:par:curved-array]{curved array construction}, let $U$ be the displacement of the
optimal allocation with physical source volume. Then for every
$0<q<\infty$,
\begin{equation}\label{powers:eq:curved-spatial-moments}
 \sup_{L,j}\E L^{-d}\int_{X_L}|U|^q\,\dd x<\infty ,
\end{equation}
uniformly in the replacement stage $j$.
\end{theorem}

\begin{theorem}\label{powers:thm:iid-three-moments}
On any fixed smooth closed connected unit-volume three-manifold, take
$n$ iid uniform sites and independent exponential marks with at most
one designated independent $\Gamma(2,1)$ replacement mark. Let $X_L$
be the dilation of this manifold by $L=n^{1/3}$. Then
\eqref{powers:eq:curved-spatial-moments} holds
for every fixed $p>1$ and $0<q<\infty$, with the supremum over integers
$n$ in place of the stage and size supremum.
\end{theorem}

\begin{proof}[Proof of \cref{powers:thm:curved-moments,powers:thm:iid-three-moments}]
Put \(v(x)=d_{X_L}(x,T(x))^p\), \(\bar v=L^{-d}\int v\),
and let \(O_t\) be the set where some metric ball centered
at the point, of radius at least \(Mt\), has average \(v>t^p\).
The weak maximal estimate has a constant uniform under metric
dilation by the volume-doubling covering argument. Each
ball average is continuous in the center for integrable data,
since geodesic spheres are volume-null. Thus \(O_t\) is open.
The midpoint swap implies
\(\{d_{X_L}(x,T(x))>C_0 Mt\}\subset O_t\) up to a null set.
A ball of radius comparable to the edge length centered at
the source contains the midpoint ball where displacements
are at least a constant times that length. The intensive moment estimate in \hyperref[powers:par:curved-intensive]{the intensive cost estimate}
gives all fixed moments of \(\bar v\) for each fixed \(p>1\).

Fix a finite atlas of inner coordinate cubes with larger
outer cubes, and work in the dilated atlas. On
\(\bar v\le c_\delta t^p\), the volume of \(O_t\) is a small
fraction of \(L^d\). Take a Euclidean Whitney decomposition
of its preimage in each outer chart, retaining cubes meeting
the inner chart. Every such cube has side
\(a\le C c_\delta^{1/d}L\). There is a point \(z\) outside
\(O_t\) at distance \(\le C_Wa\) from each cube point, within
the outer chart by its buffer and the bound on \(a\).
The cubes belong to fixed deterministic dyadic grids.
All volume and distance comparisons are uniform in the atlas.
The excluded global event costs \(O_{\delta,m}(t^{-m})\)
in probability by the moments of \(\bar v\).

For a point in one such cube and in \(O_{Kt}\), any witness
ball of radius \(r\ge MKt\) must have \(r<a\) when \(K\)
is larger than a fixed constant. For \(r\ge a\), the witness
is contained in the ball at \(z\) of radius \(r+C_Wa\),
with bounded volume ratio, and the latter ball has average
at most \(t^p\). Thus relevant cubes have \(a>MKt\). Center
volume coordinates at the cube center and take \(R=C_R a\)
with fixed \(C_R\) large enough for \(B_R\) in that chart
to contain the cube and all its witnesses. Write
\(a\le C_{\rm atl}c_\delta^{1/d}L\) for the Whitney size bound.
Choose \(c_\delta\) so that the chart buffer contains the Whitney
witness point and
\(5C_R C_{\rm atl}c_\delta^{1/d}\le c\), where \(cL\) is the
lower of the chart and ball-data radius thresholds. In particular
\(5R\le cL\), so the entire coordinate construction is valid. In the deck case
choose the same threshold small enough that the ball-data tests have
diameter less than the deck separation.
Shrink \(c_\delta\) further for the required \(O((R/L)^2)\)
distortion threshold. All these restrictions come after \(K\)
and \(\delta\) are fixed.

By \cref{powers:lem:midpoint}, for each active edge of metric length
\(\ell\) touching the chart ball \(B_{4R}\), the midpoint cost ball and the ball
estimate at \(z\) give
\[
 c\ell^{p+d}\le \int_{B(z,C(R+\ell))}v
                    \le C(R+\ell)^dt^p .
\]
The estimating radius can be taken \(\ge Mt\).
If \(\ell\ge R\), then \(\ell\le Ct\), impossible for \(M\)
large enough. Hence \(\ell/R\le C(t/R)^{p/(p+d)}\).
All sources of the edges touching \(B_{4R}\) lie in a
ball about \(z\) of radius \(CR\). Their total energy is at
most \(C R^dt^p\). Keep these edges as a finite subplan,
preserving the original marginals on \(B_{4R}\). Their
endpoints lie in \(B_{5R}\) for \(M\) sufficiently large.
Optimality for the Riemannian cost survives the restriction
between the subplan's own marginals. The relative distortion
proves \eqref{powers:eq:relative-slack} for any Euclidean competitor after scaling
by \(R\), with \(\omega=O((R/L)^2)\) and \(E\le C(t/R)^p\).
This permits comparison with a Euclidean competitor while
retaining the original Riemannian optimizer.

On the good data event, take \(t\ge T_\delta\) so large
that \(D_*\le t^p\) and \(C_\delta D_*\le\delta t^p\).
Taking \(M\) large ensures the segment length threshold
of \eqref{powers:eq:relative-approximation}. The bound on \(a/L\)
ensures its distortion threshold by choice of \(c_\delta\).
The field in physical coordinates has supremum at most
\(Ct\) on \(B_R\), with constant independent of tolerance,
and integrated error at most \(C\delta R^dt^p\). Chart
distortion compares \(|T(x)-x|_{\rm chart}\) and \(v(x)^{1/p}\)
by a fixed factor. For \(K\) also larger than a fixed multiple
of the field supremum constant, a witness ball has error
average at least \(c K^p t^p\) by the \(L^p\) triangle
inequality. Applying the weak maximal estimate to the chart
error supported on \(B_R\) bounds the volume of the cube
belonging to \(O_{Kt}\) by \(C\delta K^{-p}a^d\).
The choice order is \(K\), then \(\delta\), then
\(c_\delta,M,T_\delta\). The constant in the good-cube
estimate is independent of \(\delta\).

The good Whitney cubes in each chart are disjoint and lie
in \(O_t\). Charge bad data cubes their full volume. At a
fixed scale there are at most \(C(L/a)^d\) deterministic
cubes to charge in the atlas. By the ball-data estimate
and its Fubini version their expected charged volume is at
most \(C_m a^{-m}L^d\). This uses no conditional data bound
at the selected Whitney centers. Summing over \(a>MKt\)
yields, with \(A(t)=L^{-d}\E|O_t|\),
\[
 A(Kt)\le C\delta K^{-p} A(t)+C_{\delta,m}t^{-m}
        \qquad(t\ge T_\delta).
\]
Apply the \hyperref[powers:par:tail-iteration]{tail iteration above} with these
inputs. The constants for the cover are uniform over its prescribed
stages and both integrated tag laws. For the iid application the
Whitney argument uses the same deterministic hypotheses in $d=3$
and the separate iid data verified above.
\end{proof}

\paragraph{Contact localization in the curved arrays.}
\begin{proposition}\label{powers:prop:curved-contact}
Under the hypotheses of \cref{powers:thm:curved-moments}, let $H$ be the
maximum length of any dual-active contact. For every fixed $\zeta>0$
and $A>0$,
\[
 \P(H>L^\zeta)\le C_{\zeta,A}L^{-A}.
\]
In particular $0<\zeta<1$ gives reach $o(L)$, hence short contacts.
These probabilities are uniform in the stage, for the actual integrated
arrays. At a uniform volume root the displacement has every finite
moment. For any fixed root-window radius, the maximum length of a
contact having either endpoint in the window has tails $O_q(s^{-q})$
for every $q>0$. This window estimate also holds at a typical site
root (with site intensity sampling). In particular it bounds the reach
of entire incident stars and the radius needed to observe their cells.
\end{proposition}

\begin{proof}
By \cref{powers:lem:midpoint}, a contact of length $b$ pays at least
$c_{p,q} b^{d+q}$ in $q$-energy in its midpoint ball. Ball volumes are
comparable to radius to the power $d$ up to the physical diameter,
with constants determined by the fixed geometry. This yields
$H^{d+q}\le C_{p,q}\int|U|^q$ and the asserted global tail by choosing
$q$ large enough in \eqref{powers:eq:curved-spatial-moments}.
At a uniform volume root use \eqref{powers:eq:curved-spatial-moments}
directly for its displacement. For contacts of length $b\in[s,2s]$
touching the root window, the ball paying $cb^{q+d}$ lies in the
$Cb$-enlargement for $s$ larger than the fixed window radius.
Uniform-root Fubini bounds the expected energy there by $C_q b^d$.
Summing at dyadic sizes proves the window estimate. To sample a site
root, count sites in a unit ball of a uniform root and enlarge the
observation window by one. Integrating the site count against the
bad-window indicator, H\"older's inequality and the count moments of the \hyperref[powers:par:curved-array]{curved array construction} give the same all-order tails. The
site intensity is one, since the total count and the physical volume
both equal $V=L^d$.
\end{proof}

\paragraph{Short faces and local contact weights.}\label{powers:par:curved-face-bounds}
Use the original interface matrix $A_{\rm phys}$
with $a_e=\int_{F_e}h_e^{-1}\,dA$,
$h_e=|g_p(Q_i)-g_p(Q_j)|$ and
$Q_i=-\log_x y_i$ at the face,
$g_p(q)=p|q|^{p-2}q$. Put
$r=d_{X_L}(y_i,y_j)$ and $S_e=|Q_i|+|Q_j|$.
The outward unit normal of cell $i$ is $n_{i,e}=(g_p(Q_i)-g_p(Q_j))/h_e$.
On the short-reach event of \cref{powers:prop:curved-contact}, take $\zeta<1$,
so no active tie can contain both sites of a deck family. The separation of
the two deck partners from a common active point and the independence
between families give \cref{prop:resp-triple}. Explicitly its
collinear-gradient incidence has dimension $3d+1$
over $3d$ site coordinates; the exceptional
regular fibers have dimension one, which is
$\mathcal H^{d-1}$-null for $d\ge3$. Off that
locus the two cost gaps have a rank-two
simultaneous level. Points at foci have zero
face area. The volume derivative and Hessian on these diagrams are those of
\cref{thm:resp-hessian}.

On windows of physical radius $R=o(L)$,
the log-map difference in a common chart is the
intersite vector, up to a relative
$O((R/L)^2)$ error (differentiate in the
site variable). The radial comparison gives
\begin{equation}\label{powers:eq:curved-face-angle}
 h_e\asymp_p r S_e^{p-2},\qquad
 (Q_i-Q_j)\cdot n_{i,e}\ge c_p r .
\end{equation}
Indeed the directional Hessian of $|q|^p$
has eigenvalues comparable to $|q|^{p-2}$,
and its integral along the segment joining
the displacements is comparable to
$S_e^{p-2}$ for $p>1$. The singularity at
zero along such a segment is integrable.
Consequently the pair gap has a fixed
positive angle with the intersite direction
in a bounded enlarged chart ball. Its level
sets there have area $O(R^{d-1})$ by projection,
even after restriction by the other cells.
The local radius needed to observe all
candidate faces and cells has every fixed
moment by \cref{powers:prop:curved-contact}. Polynomial
bounds on the number of sites inside this
random radius follow by dyadic summation,
H\"older and the deterministic-ball count
moments. Thus on the good event the local
intensities of the weights
\[
 \int_{F_e}h_e\,dA,\qquad r|F_e|,\qquad
 a_e\one_{\{r\ge t\}}\quad(t>0)
\]
have all fixed moments. For the conductance
at fixed $t$, use \eqref{powers:eq:curved-face-angle} and the
local radius bound, which suffices also for
$p<2$. For $1<p<3$, $r^2/h_e$ is bounded
on $r,S_e\le CR$ by a polynomial in $R$:
for $p<2$ it is $O(rS_e^{2-p})$, and for
$2\le p<3$ it is $O(r^{3-p})$.
Small-separation contributions to these
intensities vanish by close-pair counting,
local moment bounds and H\"older.
The conductance moment assertion here is for a fixed positive
truncation.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{A triangular-array limit for the periodic conductivity}\label{proof:powers-s7}
\label{powers:sec:hybrid-homogenization}
This section gives a qualitative homogenization criterion at fixed
$1<p<3$. The quadratic case uses the positive-cell polyhedral faces; all other steps apply at $p=2$. All lengths in the proof are physical.
We write $V_L=|D_L|$ for a family of rectangular flat tori of fixed shape
and diverging linear size, $C_i$ for a lifted cell, $y_i$ for its generator,
$U(x)=x-T(x)$ for its displacement, and $S=|x-y_i|+|x-y_j|$,
$r=|y_i-y_j|$ on a face $F_{ij}$. Let
\[
 h=|g_p(x-y_i)-g_p(x-y_j)|,\qquad
 a_{ij}=\int_{F_{ij}}h^{-1}\,dA,\qquad g_p(z)=p|z|^{p-2}z.
\]
Zero-area faces are omitted; sums count unoriented faces once with their
periodic lifts. A rooted environment is observed after translating a
uniform Lebesgue point to zero. Spatial intensity of a nonnegative
vertex or edge observable means its expected sum per physical unit volume;
edges are assigned to either endpoint with half weight. We denote
intensities by $\langle\cdot\rangle$.

\paragraph{Assumptions.}
Suppose the site processes have asymptotic intensity one, local point
counts uniformly integrable to every fixed finite power, and the mean
number per unit volume of pairs with $r\in[t,2t)$ is $O(t^d)$ for
$0<t<1$. Deterministic translates at distances comparable to $L$ are
allowed. Assume
\begin{equation}\label{powers:eq:hybrid-p-moment}
 \sup_L V_L^{-1}\mathbb E\int_{D_L}|U_L|^p<\infty .
\end{equation}
For the limit theorem assume that the jointly rooted marked sites and
allocation measures $dx\,\delta_{T_L(x)}(dy)$ converge locally in law to
a stationary ergodic marked allocation $dx\,\delta_{T(x)}(dy)$, whose
sites are distinct and whose individual cells have positive finite
volume. We use a consistent choice of periodic lifts on bounded sets.
This assumption can equivalently be checked on subsequences by identifying
every rooted subsequential optimal allocation. Only annealed local
convergence is needed. The theorem below concerns the case in which the
resulting unmarked environment law is ergodic; randomness in a subsequential
corrector need not be ergodic.

\paragraph{Localization and regularity of the faces.}
There are constants $c,C>0$ depending only on $p,d$ with the following
property. If an assigned pair $(x,y)$ has lifted length $H$, $e=(y-x)/H$,
and $0<t\le cH$ is below a fixed fraction of the injectivity radius, then
$|U(z)|\ge cH$ for a.e. $z\in B_{ct}(x+te)$. Indeed, throughout that ball
\[
 |x-y|^p-|z-y|^p\ge c t H^{p-1},\qquad
 |x-T(z)|^p-|z-T(z)|^p\le Ct(t+|U(z)|)^{p-1}.
\]
Use the assigned shortest lifts in these inequalities. The two-cycle
inequality and the Euclidean upper bounds on the crossed periodic costs
give the assertion, decreasing $c$ if necessary. In particular an
assigned displacement greater than $H$ with source in $B_R$ forces cost
at least $cR^dH^p$ in $B_{3R}$ when $H\ge CR$ and $R$ is below that
fraction of the period. Applied at dyadic radii it also gives
\[
 \mathbb P\{\text{some cell with generator in } B_1
                  \text{ meets }B_R^c\}\le C R^{-p}.
\]
In fact a source in the annulus $B_{2s}\setminus B_s$ assigned to $B_1$
has length at least $s-1$, and costs $cs^{d+p}$ in $B_{Cs}$ by taking
$t$ a sufficiently small multiple of $s$. The expectation of the latter
cost is $O(s^d)$ by stationarity. The last annuli of a finite torus use
the total cost and fixed shape. These arguments show tightness of the
set of potentially active nearby sites and of the full stars of nearby
generators. They also show local finiteness of cells and boundedness
of the individual cells almost surely in the limiting process, by applying
the same argument to the local limit (two-cycle inequalities pass on
compact subsets of the support).

For distinct $i,j$, the full two-site bisector, at any fixed weight
difference, is a Lipschitz graph perpendicular to $y_j-y_i$ with a
constant depending only on $p$. Along a line parallel to $y_j-y_i$ the
cost difference is strictly increasing onto $\mathbb R$. Its derivative
in that direction is comparable to $rS^{p-2}$, as is the norm of the
whole gradient. This follows by integrating
$p|z|^{p-2}(I+(p-2)\hat z\otimes\hat z)$ on the segment between the
two displacement vectors. In particular the area of its part in
$B_R(y_i)$ is at most $C R^{d-1}$.

For $d\ge3$, $1<p<\infty$, $p\ne2$, no third lifted site ties on a positive-area part of
a two-site bisector. To prove this, the bisector is connected and
real analytic off a finite set of points; deleting them preserves
connectedness since its graph has dimension at least two. A second cost
difference constant on a set of positive surface measure would be
constant on the whole bisector by the identity theorem for real analytic
functions. Put the $i,j$ sites on the same coordinate axis. For transverse
coordinate $Rb$, $b$ a unit transverse vector, let $s$ denote the axial
coordinate on the bisector. The mean value theorem applied to the two
squared axial distances gives
\[
 |x-y_i|^p-|x-y_j|^p=p(y_j-y_i)_{\parallel}
 (s-m_{ij})\,[R^2+\xi]^{(p-2)/2},
\]
where $m_{ij}$ is the axial midpoint and $\xi\ge0$ lies between the
squared axial distances. For $p>2$ this forces $s\longrightarrow m_{ij}$. For $1<p<2$
the global Lipschitz graph bound first gives $|s|=O(R)$, then
$s=O(1+R^{2-p})=o(R)$.
Dividing the other constant cost difference by $R^{p-1}$ thus shows
that $b\cdot(y_k-y_i)=0$. Every transverse $b$ is available, so $y_k$
lies on the same axis. If $p>2$, applying the same identity to $i,k$
forces $s\longrightarrow m_{ik}\ne m_{ij}$, a contradiction.
If $1<p<2$, the displayed identity divided by the signed axial site
separation gives $p s R^{p-2}+o(1)$, as $sR^{p-2}$ is bounded.
Consequently the fixed pairwise height differences divided by the
axial site separations have the same value for the pairs $ij$ and $ik$.
The three heights are affine along their common axis. A triple tie
at even one point would now contradict strict convexity of
$y\mapsto |x-y|^p$ on that axis.
This argument includes deterministic deck translates.

The local rooted convergence of allocations implies local marked graph
convergence, including positive-area face measures and conductances.
Here are details of the usual tight-localization argument. Couple a
convergent subsequence on compact sets. For a fixed finite collection
of sites, select for each a bounded source region bearing positive
limiting mass for that site. The absence of collisions and the local
weak convergence of the allocations give actual source witnesses in
these regions for all sufficiently large indices. The comparisons with
the other finitely many sites, at these witnesses, bound all relative
dual heights. Extract them diagonally. On a fixed observation ball the
preceding maximum displacement estimate, with an arbitrarily small
exceptional probability, restricts all active competitors to a fixed
larger ball. The identical estimate in the limit does the same. Extracting
joint weak limits of these local displacement maxima if necessary makes
the bounds almost sure on each compact ball after coupling. Uniform
convergence of the resulting finite lists of cost differences determines
the limit cells at all points outside their bisectors. For a given pair,
its bisector graphs converge in $C^1$ on compacts by their derivative
bound and the implicit function theorem. Their indicators of strict
competition with every other site converge for surface-a.e. point,
by the triple-tie result. The full face measures and the integrals of
$h^{-1}$ thus converge on the observation region (use continuous compact
spatial cutoffs). Enlarging the region captures the incident stars by
the annular estimate above. The positive-area adjacency graph of the
limit is connected: between two cell interiors, a generic polygonal
path on its compact range meets only finitely many cells and can avoid
the codimension-at-least-two multiple-tie strata. On each compact set
the finitely many analytic bisectors admit this generic path by taking
generic straight segments transverse to their smooth parts. Changing
representatives on null sets has no effect.

\paragraph{Uniform integrability of the weights.}
The needed global tail bounds are sharp enough to use only
\eqref{powers:eq:hybrid-p-moment}. The algebraic inequalities
\[
 h\asymp_p r S^{p-2},\qquad
 (|u|^p u-|v|^p v)\cdot (g_p(u)-g_p(v))/h
                   \ge c_p |u-v| (|u|+|v|)^p
\]
hold for $u=x-y_i,v=x-y_j$. For the second, split the scalar product
of the two radial differences into the radial product
$(|u|^{p+1}-|v|^{p+1})(|u|^{p-1}-|v|^{p-1})$ and the nonnegative
angular term proportional to $1-\cos\angle(u,v)$, with the factor $p$.
After normalizing $|u|+|v|=1$, the resulting quantity bounds
$c_p|u-v|^2$ by compactness, or directly by the positive radial and
tangential eigenvalues near the diagonal. Summation of its normal flux
over cell boundaries yields
\[
 V_L^{-1}\mathbb E\sum_F\int_F r S^p\,dA
 \le C V_L^{-1}\mathbb E\int |U|^p\le C.
\]
The same argument with the vector field $u$ bounds
$V_L^{-1}\sum\int r\,dA$ by a deterministic constant.

The homogenization argument needs only the bending and affine weights,
$h\,dA$ and $r^2h^{-1}\,dA$. Their tails at $S>R$ are respectively
$O(R^{-2})$ and $O(R^{2-2p})$ by the face moment. On $S\le R$ one has
$h\le C_R r^{\min(1,p-1)}$ and
$r^2/h\le C_R r^{\min(1,3-p)}$ when $r<1$, using $S\ge r$.
The Lipschitz area bound and pair counts thus control near-coincident
sites uniformly. On $r\ge\varepsilon$, $S\le R$ the marks have
uniformly integrable local intensities by the local count moments. This
proves uniform integrability and convergence under the local graph law
for both weights in the whole stated range. In particular no bound on
$h^{-1}$ alone is needed. For fixed $t>0$ the degree intensity on
$r\ge t$ is bounded by $t^{-2}$ times the affine intensity.

Here is an additional total-degree estimate for $2<p<d$.
For $r\in[t,2t)$, $0<t<1$, split $S\le t^{-\alpha}$ and
$S>t^{-\alpha}$. In the first part use $S\ge r$, the Lipschitz
area bound of the preceding paragraph, and the pair count. In the second
part use $h^{-1}\le Ct^{-2}r S^p S^{2-2p}$. Thus
\[
 \left\langle\sum_{r\in[t,2t)}a_{ij}\right\rangle
 \le C\big(t^{d-1-(p-2)-\alpha(d-1)}
                  +t^{-2+\alpha(2p-2)}\big).
\]
Here and below the bracket denotes sum intensity, without a second sum
over the root. Choose
\[
 (p-1)^{-1}<\alpha<1-\frac{p-2}{d-1}.
\]
The interval is nonempty precisely for $2<p<d$. Dyadic summation gives
a vanishing degree-weight tail at $r\downarrow0$. At $S>R$, the total
$h$-intensity is $O(R^{-2})$, and the $r^2/h$-intensity is
$O(R^{2-2p})$, by the same face moment. For $r\ge\varepsilon$ the latter
bounds the $1/h$ tail up to $\varepsilon^{-2}$. Small $r$ contributions
to $r^2/h$ are already controlled by the degree bound. Small-$r$
contributions to $h$ with $S$ bounded are controlled by the pair counts
and the Lipschitz area bound, independently of the large-$S$ tail.
After truncating $r\ge\varepsilon$, $S\le R$ the marks are bounded
by a fixed multiple of the number of nearby site pairs. Local count
moments ensure uniform integrability. These statements give convergence
of all three intensity measures in this additional range (degree, affine energy,
and bending $h\,dA$) against bounded local tests continuous almost
surely for the limiting graph. Unweighted area is also uniformly
integrable by Cauchy--Schwarz between $h$ and $h^{-1}$. The midpoint
and interface-point conventions for macro spatial tests are interchangeable
after the same truncation.

\paragraph{Stationary closure in site coordinates.}\label{powers:par:stationary-site-closure}
Consider the limiting stationary ergodic Euclidean allocation. The
argument uses locally finite faces, a connected positive-area graph,
positive bounded cells, finite first displacement moment at a volume
root, and finite bending and affine intensities $\langle\sum_e\int_{F_e}h\,dA\rangle$ and
$\langle\sum_e a_e r^2\rangle$. In particular it applies to the
stationary exponential allocation.
Let $\ell_{ij}=y_j-y_i$, and define the deterministic stationary tensor
by
\[
 q^\mathsf{T}Kq=\inf_f
 \left\langle\sum_{ij}a_{ij}\big(q\cdot\ell_{ij}
                  + f(\tau_{y_j}\omega)-f(\tau_{y_i}\omega)\big)^2
 \right\rangle .
\]
The infimum is over bounded continuous local functions of the graph
rooted at a vertex which vanish at the endpoints of all pairs with
length less than some positive fixed $t=t(f)$; $\tau_y$ shifts $y$ to zero. Equivalently take the
closure of their gradients in the Hilbert space of square-integrable
edge forms with weight $a$. The expression is a quadratic form by
orthogonal projection.

In a joint stationary law with this base allocation, let $G$ be
antisymmetric increments of finite mean $a$-energy and zero circulation
on every finite cycle. The graph admits a primitive $u_i$ with
$u_j-u_i=G_{ij}$. The mean oriented face flux of $G$ is denoted by $q$.
We prove that its mean energy is at least $q^\mathsf{T}Kq$.
Extend $u$ to the piecewise constant function $u(x)=u_i$ on $C_i$.
Its distributional gradient is the locally finite face measure
$\sum_{ij}G_{ij}n_{ij}\,dA$, where $n_{ij}$ points from $C_i$ to $C_j$.
For any collection of face pieces,
\[
 \sum_{ij}|G_{ij}|\int_{F_{ij}^{\rm sel}}dA
 \le \left(\sum_{ij}G_{ij}^2
                    \int_{F_{ij}^{\rm sel}}h^{-1}\,dA\right)^{1/2}
      \left(\sum_{ij}\int_{F_{ij}^{\rm sel}}h\,dA\right)^{1/2}.
\]
In particular $Du$ is stationary with integrable total variation intensity.
Decompose the joint law into translation-ergodic components. In each
component its base unmarked law is still the same ergodic law. Write
$m$ for the component mean of $Du$, so the mixture satisfies
$\mathbb E m=q$. The piecewise-constant vertex primitive with
increments $G_{ij}-m\cdot\ell_{ij}$ is $w_i=u_i-m\cdot y_i$.
On the continuum compare it with $W(x)=u(x)-m\cdot x$. The measure
$DW$ has zero component mean and integrable stationary total variation.
For every fixed cube and any larger concentric fixed dilation, as
$R\to\infty$,
\begin{equation}\label{powers:eq:hybrid-bv-flat}
 R^{-1}\big(W(R\cdot)-\operatorname{median}_{RQ}W\big)
                          \longrightarrow0\quad\hbox{in }L^1(Q).
\end{equation}
The measure ergodic theorem for $|DW|$ gives an almost sure bounded
rescaled variation on any such dilation; applied componentwise to $DW$
it gives distributional convergence of the rescaled derivative to zero
(first on rational cubes, then on compactly supported continuous tests).
The BV compactness theorem and the median Poincar\'e inequality show that
each subsequential $L^1$ limit is a constant with zero median, hence
zero. Using a strictly larger cube gives the same conclusion on adjacent
cubes with the same centering constant. The convergence also holds in
probability when a uniform independent shift of the cube grid is used;
the corresponding block averages have the same distribution as for
a deterministic block by stationarity of increments.

Use an independent uniformly shifted grid of cubes $Q$ of side $R$. In
each cube center $w_i$ at $c_Q=\operatorname{median}_Q W$, and set
\[
 f_i=\eta_Q(y_i)\,[w_i-c_Q]_{-\epsilon R}^{\epsilon R}
 \quad(y_i\in Q),
\]
where $[\cdot]_{-b}^{b}$ denotes clipping, $\eta_Q=0$ on the boundary,
$\eta_Q=1$ at distance greater than $\theta R$ from the boundary, and
$\operatorname{Lip}\eta_Q\le (\theta R)^{-1}$. This is a bounded
stationary vertex observable of the extended law: adjusting the arbitrary
constant of $u$ adjusts $c_Q$ by the same amount, and translations change
$W$ and $w_i$ by the same additive constant.

For fixed $\epsilon>0$ the intensity of sites where clipping acts tends
to zero. To justify the change from volume sampling in
\eqref{powers:eq:hybrid-bv-flat} to site sampling, discard sites of cell
volume below $t$, or whose whole cell fails to lie within distance
$\delta R$ of its generator. Their intensities are bounded by the Palm
probabilities of these events times the site intensity. Let $R\to\infty$,
then $t\downarrow0$, using positivity and boundedness of the cells.
For the other sites $|W(x)-w_i|=|m\cdot(x-y_i)|\le |m|\delta R$
on the cell. Take $|m|\delta<\epsilon/2$. Every remaining clipped
site contributes volume at least $t$ to
$\{|W-c_Q|>\epsilon R/2\}$ in the fixed dilation of its block.
The volume fractions tend to zero in expectation by
\eqref{powers:eq:hybrid-bv-flat} and bounded convergence. Consequently the
incident edges of the clipped sites also carry vanishing intensity
with respect to any integrable edge weight on this fixed stationary
law (truncate the associated endpoint weight). The same holds for edges
with endpoints in different cubes as $R\to\infty$ by dominated
convergence on each fixed edge after independent grid shifting. The
expected fraction of each fixed stationary edge weight touching the
$\theta R$ boundary strip is at most $4d\theta$.

Inside a common cube, clipping is $1$-Lipschitz; away from marked sites
and the strip the increment of $f$ equals the increment of $w$.
The additional term from $\eta$ is bounded on every edge by
$\epsilon r/\theta$. For edges going between different cubes this last
bound holds with factor two for $|f_i-f_j|$, using the distance of either
endpoint to its own boundary. Hence
\[
 \limsup_{R\to\infty}\left\langle\sum a_{ij}
        |f_j-f_i-(G_{ij}-m\cdot\ell_{ij})|^2\right\rangle
 \le C_d\theta\left\langle\sum a_{ij}
              |G_{ij}-m\cdot\ell_{ij}|^2\right\rangle
       +C\epsilon^2\theta^{-2}\left\langle\sum a_{ij}r^2\right\rangle .
\]
First send $\epsilon\downarrow0$, then $\theta\downarrow0$.
This proves approximation by stationary vertex tests on the extended
law. Project each bounded test conditionally onto the base rooted
graph, using a translation-covariant disintegration of the marked law.
For instance, disintegrate at a Lebesgue root using stationary
translations and then use the Palm formula to evaluate at endpoints.
The edge weight is measurable on the base graph, so Jensen's inequality
shows that the mean energy of $m\cdot\ell+\nabla f$ can only decrease.
Projected bounded tests of finite gradient energy are approximable
in gradient norm without assuming an integrable total degree. Let
$D_t$ be the spatial set of endpoints of all site pairs with separation
less than $t$, and $\chi_t(y)=\min\{1,\operatorname{dist}(y,D_t)\}$,
with value one for the empty set. This is stationary, locally observable
and $1$-Lipschitz in $y$. Local finiteness implies $\chi_t(y)\to1$
at every vertex as $t\downarrow0$. For bounded $f$ of finite energy,
the gradient error of $\chi_t f$ is dominated in squared edge norm by
a constant times $a_{ij}(|\nabla f|^2+\|f\|_\infty^2r^2)$ and converges
pointwise to zero. Choose $t$ outside the at most countably many atoms
of pair lengths in the limiting rooted law. At this value $\chi_t$ is
continuous on a set of full rooted measure. On edges of length below
$t$ every masked test has zero increment. On the remaining edges the
endpoint measure with density $\sum_{j:r_{ij}\ge t}a_{ij}$ relative to
vertex Palm intensity is finite. Bounded continuous local functions
are dense in scalar $L^2$ of this finite measure by regularity of the
rooted graph space. Approximate $f$ there by such functions and multiply
them by the same $\chi_t$; the squared gradient error is bounded by
four times the scalar squared error. This gives the stated core, with
continuity understood almost surely for the masks. On $r\ge t$ the
degree is bounded by $t^{-2}$ times the affine weight.
Together with the clipping construction this gives the stationary
closure and core in the range $1<p<3$.
It follows on every component that
\[
 m^\mathsf{T}K m\le \left\langle\sum a_{ij}G_{ij}^2\right\rangle_{\rm component}.
\]
Averaging over the components and using $\mathbb E m=q$ and
quadratic convexity gives $q^\mathsf{T}Kq\le
\langle\sum a_{ij}G_{ij}^2\rangle$.

The same face pairing inequality applied to the slope of any stationary
trial yields $q^\mathsf{T}Kq\ge |q|^2/\langle\sum_F\int_F h\,dA\rangle$.
For a bounded stationary trial its face gradient has mean
zero, and for the affine vertex values $q\cdot y_i$ the piecewise
constant extension differs from $q\cdot x$ by the integrable stationary
function $-q\cdot U(x)$. This verifies the slope used in the last bound.

\paragraph{Continuity of the affine periodic variational problem.}
With the flat periodic hypotheses above, the periodic affine
minimum $q^\mathsf{T}K_Lq$ converges in probability and in $L^1$ to
$q^\mathsf{T}Kq$ for every $q$. The tensor is positive definite.
For the upper bound evaluate the periodic energy at a bounded trial
from the stationary core. The mask and the affine and bending
intensity bounds give convergence of its expected energy through
the weighted local limits. The empirical spatial laws also
converge in probability: every random subsequential limit of the
unweighted empirical rooted laws is translation invariant and has
barycenter the limiting ergodic law, which is an extreme invariant
probability. Truncating and restoring the bending and affine weights gives the same
convergence in probability for the weighted tests. In particular the
affine and bending total masses per volume converge in $L^1$ (truncate
by a bounded local test, using the uniform intensity tails). This bounds
the periodic minima by a uniformly integrable family.

For the lower bound, pass to typical subsequences along which
the empirical laws,
the two weighted masses with their truncations, and the candidate
energies converge. This suffices for a liminf in probability by the
subsequence criterion. Form the empirical law of the periodic affine
minimizer's marked increments
\[
 G_{ij}=q\cdot\ell_{ij}+v_j-v_i
\]
with $v$ periodic, and take a subsequential weak limit. The energy bound
gives tightness on finite edges with $a\ge\varepsilon$ and bounded
length, by Markov's inequality. Diagonal truncation yields a stationary
joint law on the marked graph. At the limit $G$ is antisymmetric and
sums to zero on every finite cycle. Indeed each positive edge in a fixed
finite window persists on the approximants, and a bounded-window cycle
cannot wind around tori of diverging periods. Thus $G$ has a primitive
$u_i$, unique up to one common constant. Lower semicontinuity gives
\[
 \left\langle\sum a_{ij}G_{ij}^2\right\rangle
                         \le\liminf q^\mathsf{T}K_Lq .
\]
On each finite torus the gradient of the lifted quasi-periodic
piecewise-constant primitive integrates to $V_L q$. The stationary
face pairing bound and the bending tails allow restriction
to locally bounded positive edges before taking the empirical limit.
On that restriction large values of $G$ can be truncated, since the
bounded $a$-energy implies uniform integrability of the first power of
$G$ away from $a=0$. Edges with small positive $a$ but fixed length
and bounded $S$ have vanishing bending intensity as their area tends
to zero, since $h$ is uniformly bounded there and the local pair counts
are integrable. Thus the limiting mean face flux is $q$.

Apply the stationary closure of
\hyperref[powers:par:stationary-site-closure]{the stationary site-coordinate argument}
to this limiting marked law. This gives the lower bound and identifies
the original periodic minima with the stationary tensor.

\paragraph{Macroscopic Mosco convergence and site speeds.}
Put $D_L=LD_0$, $z_i=y_i/L$, and use the macroscopic energy
\[
 \mathcal E_L(f)=L^{-d}\sum_{ij}a_{ij}\big[L(f_j-f_i)\big]^2.
\]
Let the node speed be $b_i=L^{-d}B_i$, where $B_i\ge |C_i|$. Assume
$B_i$ is a nonnegative local mark in the above convergence, allowing
approximation with vanishing total-intensity error by bounded local
marks. Then $\sum b_i\delta_{z_i}\to b_0\,dx$ weakly in probability,
where $b_0$ is its limiting intensity. This applies in particular to
the sum of volume, $m_i^{1-\epsilon}$, and the half endpoint sums of
the bending and affine weights: the marks have finite moments, and
the face-weight assertion was proved above. For each macroscopic spatial
test, the local empirical graph law converges to $dx$ times the same
ergodic law. Indeed, root within a fixed macroscopic cube of positive
volume. Every subsequential random empirical law is invariant, since
a fixed physical translation changes the cube by a vanishing relative
volume. Its barycenter is the original stationary rooted limit; extremality
again forces the deterministic limit. Rational cubes, approximation of
continuous spatial tests, and the established tail truncations apply to
all weighted marks simultaneously.

On typical subsequences there is uniform absolute continuity of speed
with respect to node volume at vanishing volume fractions. Put
$w_L(S)=L^{-d}\sum_{i\in S}|C_i|$. For each $M>0$,
\begin{equation}\label{powers:eq:hybrid-macro-speed}
 b_L(S)\le M w_L(S)
      + L^{-d}\sum_i B_i\mathbf1_{\{B_i>M|C_i|\}}.
\end{equation}
The limsup of the last term tends to zero as $M\to\infty$. Indeed first
truncate $B_i$ in its converging intensity measure, then use local marked
convergence and the positivity of every limiting cell volume, taking
continuity thresholds for the ratio. Also $H_L/L\to0$ in probability
for the maximal periodic displacement $H_L$. The midpoint version of
the two-cycle argument yields $H_L^{d+p}\le C\int_{D_L}|U_L|^p$;
thus $\mathbb P(H_L>\eta L)\le C_\eta L^{-p}$. A smooth function
sampled at $z_i$ is therefore uniformly close to its source-cell
interpolant along the same typical subsequences.

We use the conventional varying-space weak convergence: a bounded
sequence in $L^2(b_L)$ converges weakly to $f$ if its scalar products
against all sampled smooth tests converge to those of $f$ in
$L^2(b_0dx)$. Strong convergence additionally requires convergence
of the squared norms, equivalently approximation by the samples of
smooth functions in the natural double-limit norm. Then the closed
forms $\mathcal E_L$ Mosco-converge in probability to
\[
 \mathcal E(f)=\int_{D_0}\nabla f^\mathsf T K\nabla f\,dx,
 \qquad f\in H^1(D_0).
\]
\paragraph{Compactness of cell lifts.}\label{powers:par:form-cell-compactness}
The compactness step below uses the domination of cell volume,
\eqref{powers:eq:hybrid-macro-speed}, the bounded intensive bending
weight and the vanishing macroscopic reach. It also holds on
a closed reference manifold with these properties. For the
lower bound let $f_L$ have bounded
$L^2(b_L)$ norm and bounded energy, and denote its source-cell
interpolant by $F_L$. Since $B_i\ge |C_i|$, its volume $L^2$ norm
is bounded. The face pairing estimate also gives
\[
 |DF_L|(D_0)\le \mathcal E_L(f_L)^{1/2}
           \bigg[L^{-d}\sum_F\int_F h\,dA\bigg]^{1/2}.
\]
Hence, along a subsequence, $F_L\to F$ strongly in volume $L^1$.
The varying-space weak limit equals $F$. For bounded $|f_L|\le J$,
approximate $F$ in volume by bounded smooth functions, use convergence
in measure of the site values with respect to $w_L$ (the sampled smooth
functions agree asymptotically with their interpolants), and transfer
the exceptional sets by \eqref{powers:eq:hybrid-macro-speed}. This even gives
strong $b_L$ convergence for uniformly bounded sequences.
For unbounded $f_L$ apply this to their clipping at $\pm J$, since it
does not increase energy; the difference of scalar products against a
bounded test is at most $C\|\phi\|_\infty/J$ by the $L^2(b_L)$ bound.
The volume limit after clipping is the corresponding clipping of $F$.
Let $J\to\infty$.

\paragraph{The lower bound on flat tori.}
Root the marked increments $G^L_{ij}=L(f_j-f_i)$ jointly with their
macroscopic root coordinate. The same finite-edge energy tightness and
diagonal argument as in the periodic-affine proof gives a limit with
conditional stationary marked laws at almost every $x\in D_0$. For
invariance translate both the root and the microscopic environment by
a fixed physical vector; bounded continuous macroscopic tests change
by $o(1)$ and the graph remains rooted in the same torus. The base
graph conditional at $x$ still has the same stationary ergodic law
by macroscopic local convergence. Each limiting $G$ is exact on
finite cycles, and its conditional weighted energy $e(x)$ satisfies
$\int e(x)dx\le\liminf\mathcal E_L(f_L)$ by truncated lower
semicontinuity. The conditional mean intensity $m(x)$ of
$\sum G_{ij}n_{ij}\,dA$ is the distributional gradient of $F$.
Indeed integrate a smooth vector test against $DF_L$. This is the
normalized edge sum of $G^L$ paired with its face normal and the test
evaluated at the interface point. Replacing the latter point by the
macroscopic endpoint changes nothing in the limit: truncate lengths
and $S$, use uniform continuity there, and bound the discarded integrals
by global energy to the half-power times the bending tail to the
half-power. The same estimate and truncation of large $G$ on retained
positive-area edges justify passage to the joint local limit exactly
as for the affine mean slope. Testing $DF_L$ against that same smooth
function also gives the distributional gradient of $F$ by strong
volume $L^1$. Thus $DF=m(x)\,dx$.

\paragraph{Energy of the limiting flux.}\label{powers:par:form-flux-bound}
For conditional stationary laws with exact increments and mean flux
$DF=m\,dx$, the face pairing bound gives
$|m(x)|^2\le e(x)\langle\sum_F\int_F h\,dA\rangle$.
Hence finite integrated energy implies $F\in H^1$. At each anchor
apply the stationary closure,
\hyperref[powers:par:stationary-site-closure]{\ref*{proof:powers-s7}} in site coordinates
or \hyperref[powers:par:stationary-centroid-closure]{\ref*{proof:powers-s8}} in centroid
coordinates. This bounds $e(x)$ below by $m(x)^\mathsf{T}K m(x)$.
Integration proves the lower bound whenever the conditional
energies integrate to at most the liminf of the finite energies.
On a manifold the argument is applied in orthonormal frames,
with volume measure and the components of the weak gradient.

\paragraph{Recovery on flat tori.}
For the upper bound take a smooth periodic $F$ and bounded masked
local trials $f^1,\ldots,f^d$ approximating the optimal stationary
gradients in the $d$ coordinate directions in $L^2(a)$. Each exists
by the Hilbert-space definition of $K$. Take the finite-array trial
\[
 F^L_i=F(z_i)+L^{-1}\sum_{k=1}^d
                \partial_k F(z_i) f^k(\tau_{y_i}\omega_L).
\]
Its $b_L$ distance from the smooth sample vanishes. Its scaled edge
increment differs from
$\sum_k\partial_k F(z_i)[(\ell_{ij})_k+\nabla_{ij}f^k]$ by at most
\[
 r\,\omega_{\nabla F}(r/L)+ C_F r L^{-1}\sum_k\|f^k\|_\infty,
\]
where $\omega_{\nabla F}$ is the modulus of continuity on the periodically
extended torus. The error tends to zero in normalized edge energy by
the uniform affine-weight tail and the macro smoothness. The squared
energy of the main term converges by the localized empirical limits.
For each of its finitely many trials the squared edge weight is bounded
by a constant times $a r^2$, because the trial difference is zero at
$r<t$ and is bounded at $r\ge t$. The limiting expression is the
integral of the corresponding stationary trial-energy matrix acting on
$\nabla F$. Taking the Hilbert approximants to the coordinate minimizers
makes this matrix tend to $K$. A diagonal choice gives the desired
strong recovery. Smooth approximation in $H^1(D_0)$ and a second
diagonal argument give recovery for general $F$; outside $H^1$ only
strong density is needed. Positivity of $K$ was proved above.

In particular the resolvents and heat semigroups converge strongly when
applied to sampled smooth terminal data. This is an instance of the
equivalence between Mosco convergence and strong resolvent and semigroup
convergence in the varying-space framework of \cite{KS}, applied along
almost surely converging subsequences. For clarity, the resolvent of
a positive shift is the unique minimizer of the energy plus the shifted
squared norm minus a continuous linear test. The two Mosco inequalities,
weak compactness, and uniqueness give convergence of the minimum and
of the weak minimizers; the Euler identity and lower semicontinuity
give convergence of their norms. This also holds for strongly convergent
forcing by contraction. Iterate the resolvents and use the uniform scalar
approximation of $e^{-t\lambda}$ on $[0,\infty)$ by
$(1+t\lambda/n)^{-n}$ to obtain the semigroup statement, with continuum
generator $b_0^{-1}\nabla\cdot K\nabla$.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{\texorpdfstring{Corrected coordinates for all powers $p\ge3$}{Corrected coordinates for all powers p >= 3}}\label{proof:powers-s8}
\label{powers:sec:allpower-graph}
Keep the locally convergent, stationary hybrid arrays of
Sections~\ref{powers:sec:hybrid-recovery} and~\ref{powers:sec:hybrid-homogenization}.
Section~\ref{powers:sec:restricted-maximal-displacement} gives, at a uniformly sampled source,
\[
 \sup_L |D_L|^{-1}\mathbb E\int_{D_L}|U_L(x)|^q\,dx<\infty
 \qquad(q<\infty,\ q>0).
\]
Only finitely many sufficiently large moments, depending on the desired
integrability, are used in each argument. The statement concerns the
actual optimizing allocation, rather than moments of its total cost.
We prove the same affine-energy and macroscopic Mosco conclusions as in
Section~\ref{powers:sec:hybrid-homogenization}, using the following coordinates.

\paragraph{Finite clusters and local integrability.}
Join sites at original lifted separation less than a fixed small $r_0$.
Set $\widehat y_i$ equal to the centroid of the vertices of the cluster
of $y_i$, using consistent periodic lifts; in infinite volume these
are ordinary finite Euclidean clusters. Write $D_i$ for the cluster
diameter, $\ell_{ij}=y_j-y_i$, and $\widehat\ell_{ij}=\widehat y_j-
\widehat y_i$, taking the same edge lifts for all three differences.
Uniformly at typical sites, $D_i$ has an exponential tail up to a small
fixed fraction of the period. An excursion of length $s$ produces a
self-avoiding path of at least $s/r_0$ edges before exiting the ball of
radius $s$ about its first vertex. For $s$ below that fraction a path in
this ball cannot see both members of any deck-repeated group. The
remaining allowed distinct site positions along a labeled path are
independent uniform points (two members of an independent-position
group are also independent). Counting ordered paths and integrating each
next vertex in an $r_0$-ball gives a geometric series with ratio at
most $C_d r_0^d<1$. This proves the stated bound and, by a union bound,
an $O(|D_L|e^{-cL})$ probability of any cluster with diameter comparable
to $L$. On that event only, use the smaller joining distance
$L_{\min}/(10N_L)$, where $L_{\min}$ is the shortest period and
$N_L$ the number of sites. Every cluster then has a consistent lift:
a simple cycle has length less than $L_{\min}/10$. Every surviving
intercluster edge has original length at least this smaller joining
distance. In both choices, distinct periodic images of a single site
receive consistently translated coordinates.

At a fixed unit observation cube there is a random radius $R\ge1$
with moments of every order, uniformly in $L$, that contains the
cells, face points and neighboring generators incident to each generator
in the cube, and their cluster centroids. One can also start with
faces meeting the cube. Indeed the two-cycle estimate in
Section~\ref{powers:sec:hybrid-homogenization} makes a displacement of length
between $s$ and $2s$, touching a fixed cube at either endpoint, force
displacements at least $c s$ on a ball of volume $c s^d$ in its
$Cs$-enlargement. Using its $q$th moment, the probability is at most
$C_q s^{-q}$. For incident neighbors, first bound the displacements of
the cells at the original cube, then those incident to sources in its
enlargement. Equivalently if no displacement of length at least $s$
touches $B_{Cs}$ then all those stars fit in a fixed multiple of $s$;
the preceding ball estimate and dyadic summation apply with the same
polynomial tail for this growing observation ball. The probability
some cluster with a vertex in that enlargement has radius at least $s$
is $O((1+s)^d e^{-cs})$, by the path count. The number of sites in
$B_R$ also has moments of every fixed order: sum over dyadic $R$,
use Cauchy--Schwarz and the polynomial moments of binomial window
counts with fixed-size possibly repeated families. Periodic lifts add
only fixed shape constants at radii comparable to $L$.

Let $a_e=\int_{F_e} h_e^{-1}\,dA$. On every surviving
$r=|\ell_e|\ge r_0$, $h_e\ge c_p r^{p-1}$ since $p\ge2$.
On the other edges $\widehat\ell=0$. Each face in the preceding
window has area $O_p(R^{d-1})$ by the global Lipschitz bisector
bound. Both displacement vectors at its face, and the corrected edge
length, are $O(R)$. Consequently the local intensities of
\[
 \sum_{e}\int_{F_e}h_e\,dA,\qquad
 \sum_e a_e|\widehat\ell_e|^2,\qquad
 \sum_{e:|\ell_e|\ge t}a_e \quad(t>0\text{ fixed})
\]
have bounded moments of every fixed order, whether counted by face
locations or physical generator endpoints. In the last assertion use
$h_e\ge c_p t^{p-1}$; it includes endpoints lying in a common cluster.
On the exceptional fallback event the same sums are polynomially bounded
in $L$, with constants depending on $p,t$: the diameter, number of
lifted faces meeting a fundamental rectangle and their areas are
polynomial, and surviving intercluster conductances are bounded using
the fallback separation. Its exponentially small probability absorbs
all fixed powers. Cluster centroids and these weights therefore converge
locally with uniformly integrable intensities, by localization in $R$,
local convergence of the allocation faces, and continuous dependence
of a finite cluster on its points away from distance ties at $r_0$.
The geometric triple-tie proof for $p>2$ in
Section~\ref{powers:sec:hybrid-homogenization} applies without its former
upper restriction $p<3$.

\paragraph{Stationary closure in centroid coordinates.}
\label{powers:par:stationary-centroid-closure}
For the stationary Euclidean allocation use the centroid coordinates
of \cref{sec:tra-stationary}. The preceding cluster and local estimates
give a finite corrected affine intensity
$\langle\sum_e a_e|\widehat\ell_e|^2\rangle$, finite bending intensity,
and finite degree intensity at every fixed positive separation threshold.
The stationary inequality of
\hyperref[powers:par:stationary-site-closure]{\ref*{proof:powers-s7}} holds with the tensor
defined by the corrected affine increments. The mean slope is the
face flux computed from the actual increments $G$.

In the infinite graph the cell extension of $q\cdot\widehat y_i$
differs from $q\cdot x$ by the stationary integrable function
$q\cdot(\widehat y_i-x)$ on $C_i$. Its gradient has mean slope $q$.
The face pairing bound therefore gives the same positive-definiteness
estimate in terms of the bending intensity. Finite corrected affine
intensity gives finiteness of the tensor.
For the stationary closure in an ergodic component of slope $m$, use
$w_i=u_i-m\cdot\widehat y_i$, and evaluate the shifted grid cutoff
at $\widehat y_i$. Assign each vertex to the grid block containing
its corrected coordinate. The comparison with $W(x)=u(x)-m\cdot x$
on $C_i$ has error at most $|m|\,|x-\widehat y_i|$.
The site-Palm probability this exceeds $\epsilon R$ somewhere in
$C_i$ tends to zero as block side $R\to\infty$, by the preceding
localization. The same BV compactness and positive-volume argument
therefore applies, allowing the harmless extra $\epsilon R$ enlargement
of the block for cells at its boundary. Across each edge the cutoff
commutator is bounded by $C\epsilon |\widehat\ell_e|/\theta$.
In particular it vanishes on all edges collapsed in the corrected
coordinates. Clipping the vertex primitive still retains its full
increment on the unmarked interiors, even on these edges. We never
restrict the minimizing voltages to be constant inside a cluster.

For clarity, the local scalar core must also retain these internal
increments. For $0<t<r_0$, let $D_t$ consist of the corrected coordinates of sites with another original site closer than $t$. Put
\[
 \chi_t(i)=\min\{1,\operatorname{dist}(\widehat y_i,D_t)\}.
\]
Use value one when $D_t$ is empty. For any bounded stationary vertex
test $f$ of finite gradient energy, $\nabla(\chi_t f)\to\nabla f$
in $L^2(a)$ as $t\downarrow0$. Indeed $|\chi_t(i)-\chi_t(j)|
\le |\widehat\ell_e|$. The spatial set of all cluster centroids with
multiplicity is locally finite a.s.: by stationarity the intensity
of sites relocated to their centroid equals the original site intensity
by the mass-transport principle. Only finitely many such clusters can
affect a fixed $1$-ball, and each contains finitely many distinct sites.
Therefore $\chi_t(i)\to1$ at every vertex. Domination is by a constant
times $a_e(|\nabla f|^2+\|f\|_\infty^2|\widehat\ell_e|^2)$.
For fixed $t$ the increment of every masked test vanishes at original
edge lengths less than $t$. On its complement the endpoint degree
measure has finite intensity by the third local bound above, regardless
of whether $\widehat\ell_e$ vanishes. Approximate the unmasked scalar
in $L^2$ of that measure by bounded continuous local scalar functions
and apply the same mask. The mask is a.s. continuous under local
convergence after localization of the finitely many relevant clusters;
clusters originating far away with centroid in a fixed ball are also
excluded with probability tending to one by a dyadic shell sum of
the exponential radius bound. Use distance thresholds with no atoms,
as before. This proves gradient density in the stationary law. For
sufficiently small $t$, each fixed finite $r_0$-cluster is unmasked.

The cutoff and projection argument of
\hyperref[powers:par:stationary-site-closure]{\ref*{proof:powers-s7}}, with this corrected
commutator and core, yields the energy inequality on each ergodic
component. Averaging uses the original mean face flux. In particular
there is no condition on $G$ inside a cluster besides finite energy
and exactness on cycles.

For two sufficiently small joining radii, the two affine increments
differ by the gradient of the stationary site observable
$q\cdot(\widehat y_i^{(2)}-\widehat y_i^{(1)})$.
This gradient has finite $a$-energy by the two corrected affine
bounds. Clipping the observable at increasing heights gives
bounded stationary observables with gradients converging in $L^2(a)$,
by the contraction property of clipping and dominated convergence.
The two affine increments belong to the same coset modulo the
gradient closure in \eqref{eq:tra-kappa}, proving the radius
independence asserted in \cref{sec:tra-stationary}.

\paragraph{Periodic affine and macroscopic recovery.}
In a finite torus the substitution of $q\cdot\widehat\ell_e$ for
$q\cdot\ell_e$ leaves the original affine minimum unchanged:
$q\cdot(\widehat y_i-y_i)$ is a periodic corrector. The finite-array
lower bound uses the original edge increments and the bending
intensity, by the extraction and flux computation of \ref{proof:powers-s7} and the
centroid closure above. For the upper bound, the corrected affine
intensity and the degree intensity truncated at the mask threshold
allow passage of every fixed stationary masked trial. This gives
convergence of the periodic affine minima as in \ref{proof:powers-s7}, with uniform
integrability from the corrected affine trial bound.

For macroscopic $F$ use the smooth sampling coordinate
$\widehat z_i=\widehat y_i/L$ and the recovery sequence
\[
 F(\widehat z_i)+L^{-1}\sum_k\partial_kF(\widehat z_i)
                                      f^k(\tau_{y_i}\omega_L).
\]
The scaled Taylor remainder is bounded by
$|\widehat\ell_e|\omega_{\nabla F}(|\widehat\ell_e|/L)
 +C_F L^{-1}|\widehat\ell_e|\sum_k\|f^k\|_\infty$.
For the main term, bound the fixed corrected affine contributions by
$a_e|\widehat\ell_e|^2$ and the bounded masked increments by a constant
times $a_e\mathbf1_{\{|\ell_e|\ge t\}}$; the latter cannot in general
be replaced by the corrected affine weight on an internal edge.
All weighted local limits therefore pass. The uniform difference between
the corrected and original samples of any smooth macroscopic function
vanishes in probability, since the largest cluster diameter divided by
$L$ tends to zero. The macroscopic liminf, for arbitrary original
vertex functions, needs no Taylor expansion and uses only the bending
weight and the stationary closure already established.

Finally one can use the speed
\[
 B_i=|C_i|+m_i^{1-\epsilon}
      +\tfrac12\sum_{e\sim i}
          \left(\int_{F_e}h_e\,dA+a_e|\widehat\ell_e|^2\right),
 \qquad b_i=L^{-d}B_i .
\]
It has locally convergent uniformly integrable intensities and dominates
cell volume. The absolute-continuity estimate and clipping argument
in Section~\ref{powers:sec:hybrid-homogenization} therefore transfer strong
compactness of bounded tests to $L^2(b)$ and identify weak limits of
unbounded energy-bounded sequences. The two Mosco inequalities and
strong convergence of the smooth-data semigroups follow for every
fixed $p\ge3$.

The speed enters this argument only through two properties: $B_i\ge|C_i|$, and $B_i$ is a local mark whose intensities converge locally and are uniformly integrable, with approximation by bounded local marks. The lower bound uses them through \eqref{powers:eq:hybrid-macro-speed}. In the recovery sequence the corrected samples differ from the original ones by at most $\|\nabla F\|_\infty\max_iD_i/L$, which tends to zero in probability while the total speed stays bounded in probability. The conclusions of this section therefore hold for every speed with these two properties. The corrected coordinates enter only the stationary tensor and the recovery sequence. In particular they hold for the speed used in Section~\ref{powers:sec:powerheat}, which has no corrected affine term; the two properties are verified there.

\subsection*{Weighted face passage and affine recovery on curved covers}
\paragraph{Weighted face convergence on the curved covers.}
\label{powers:par:curved-weighted-faces}
Let $X=D_1$ be the volume-one cover of the base in the curved array
construction, and endow $X_L=LX$ with the dilated metric. Fix $d\ge3$,
$p>1$, and either integrated replacement law of
\cref{powers:prop:curved-bulk}. Root the diagrams in smooth local
orthonormal frames. All passages below hold along arbitrary
deterministic sequences of replacement stages. We work on the short
diagrams of \cref{powers:prop:curved-contact}. Their probability tends
to one, so this restriction suffices for convergence in probability.

On a fixed bounded physical window, enlarge the site catalogue using
the contact localization so that it contains the relevant cells, their
incident faces and the sites competing there. The probability of
missing any of these tends to zero as the enlargement increases.
On a coupled local subsequence of the allocation laws in
\cref{powers:prop:curved-bulk}, use a source witness in a bounded
positive-volume part of each retained limiting cell. Comparing reduced
costs at witnesses in the two cells bounds the difference of the
two dual heights. Fixing a common additive gauge and extracting
the relative heights gives a limiting finite catalogue of gaps.
The active envelope is identified by the limiting allocation. Its
gradient almost everywhere is $\nabla_x|x-T(x)|^p$ in the Euclidean
limit, so the envelope on a connected window is determined up to a
constant. Equality in the retained positive-volume cells then
identifies their heights in that gauge. This also applies in a
larger window containing the witnesses. The localized comparison
therefore gives the Euclidean stationary cell and face description
of \ref{proof:powers-s7}--\ref{proof:powers-s8}.

On a retained pair with separation bounded below, the gaps and
their first derivatives converge in the chart. The directional
bound of \eqref{powers:eq:curved-face-angle} permits the pair level
to be written as a graph on the bounded chart, with converging
normals and area element. At a strict limiting pair tie all the
other comparisons persist. The exceptional multiple ties on the
limiting pair face have zero surface measure by the Euclidean
face result of \ref{proof:powers-s7}. Thus the local face measures, their normal
fluxes, and the integrals weighted by $h_e$ or $h_e^{-1}$ converge
on the retained part. Continuous spatial cutoffs and continuity
thresholds for separation and area suffice, since we integrate over
the whole face of a pair. This avoids any choice of matching between
connected pieces of that face.

For $1<p<3$ use the affine intensity $a_e r^2$.
For $p\ge3$ join pairs at distance less than the sufficiently
small fixed $r_0\le\epsilon$ of \ref{proof:powers-s8} and \ref{proof:powers-s9}. The zero-cost paths in the factorial
estimate of \hyperref[powers:sec:shortcut-metric]{\ref*{proof:powers-s9}} give an
exponential cluster-radius tail and an $O_A(\log L)$ maximum
cluster diameter of the $\epsilon$-clusters, hence of the
$r_0$-clusters, with probability $1-O_A(L^{-A})$. One may use
recovery only on this event. In a bounded chart the cluster
catalogue and its Euclidean centroids pass to the limit at
continuity values of the joining radius. The probability that
a cluster based far from a fixed observation window reaches it
or has a centroid there tends to zero by the exponential radius
bound summed over dyadic shells.

Writing $D_i$ for the physical diameter of the cluster $\mathcal C(i)$
of site $i$, the weight
\[
 a_e(r+D_i+D_j)^2\one_{\{\mathcal C(i)\ne\mathcal C(j)\}}
\]
has uniformly integrable local intensity. In fact $r\ge r_0$ on
these edges, so $h_e^{-1}\le C_{p,r_0}$ there by
\eqref{powers:eq:curved-face-angle}. Use the area bound on the
localized stars and the cluster-radius moments. In particular a
bounded observation region can be enlarged to include those
clusters, by applying the exponential tail on its unit pieces.
The curved affine samples below are dominated by this weight.
The limiting affine intensity in the fitted frames is
$a_e|\widehat\ell_e|^2$. Internal edges still occur in the
original graph and in the degree truncated at $r\ge t$.

For bounded local tests the two-root argument of
\cref{powers:prop:curved-bulk} gives convergence in probability
of the anchored empirical averages after localization. The two
retained catalogues converge to independent stationary catalogues
off the product-null diagonal and deck-partner locus. The local
moment bounds of \hyperref[powers:par:curved-face-bounds]{\ref*{proof:powers-s6}},
together with the cluster bound above, allow removal of the
truncations. In this way the bending, length, fixed positively
truncated degree and appropriate affine weights converge against
bounded local tests that are almost surely continuous in the
limiting graph. The same holds with continuous tests of the
macroscopic position, including tests in a local frame. The small
pair cutoff can be removed for the bending, length and affine
intensities by their uniform integrability and the small-pair count.
The conductance on retained pairs suffices for passing to the
limit on any fixed finite cycle of positive-area limiting faces.
In particular the argument does not require finite intensity of the
untruncated degree.

\paragraph{Curved form convergence.}
\label{powers:par:curved-mosco}
On the diagrams just considered use the original conductances.
Write $z_i=y_i/L$ for the site in $X$ and set
\[
 \mathcal E_L(u)=L^{-d}\sum_e a_e[L(u_j-u_i)]^2 .
\]
Let $b_i=L^{-d}B_i$, where $B_i\ge |C_i|$ is a local mark of
the anchored convergence. Assume its converging intensities are
approximable by bounded local tests with vanishing total-intensity
error. One can take $B_i=|C_i|$. The limiting speed is $b_0\,d\vol_X$ for a constant
$b_0>0$. In the varying spaces of \ref{proof:powers-s7} the forms Mosco-converge in
probability to
\[
 u\longmapsto\kappa_{d,p}\int_X |\nabla u|^2\,d\vol_X,
 \qquad u\in H^1(X).
\]
We verify the lower and upper bounds in local frames.

The lower bound starts with the cell lifts. The comparison
\eqref{powers:eq:hybrid-macro-speed} holds with curved cell
volumes: the tail of $B_i/|C_i|$ in speed intensity vanishes by
uniform integrability and positivity of the limiting cell volumes.
By short reach, smooth site samples and their cell lifts agree
uniformly up to $o(1)$. The bending bound on the variation of
the cell lifts and the compactness and clipping argument in
\hyperref[powers:par:form-cell-compactness]{\ref*{proof:powers-s7}} consequently
identify the volume $L^1$ limit $u$ with the weak speed limit.

Mark actual edges by $G_{ij}^L=L(u_j^L-u_i^L)$ for the sequence
of voltages $u^L$. Rooted Fubini with a compactly supported physical
root bump of integral one bounds the local mean energy by the
intensive form bound. In a fixed frame patch, integrating the
transported bump in the macroscopic root has mass $L^{-d}(1+o(1))$
by the volume Jacobian in a bounded physical window. Thus the
limiting conditional energy density $e(x)$ satisfies
$\int_X e\,d\vol_X\le\liminf_L\mathcal E_L(u^L)$.
Here the finite positive-conductance catalogue gives tightness
of the increments by the energy bound, and diagonal extraction
and lower semicontinuity pass to the limit as in the periodic
argument. Every finite positive-area limiting cycle persists,
so the increments in the limit are exact. A fixed physical
translation of the root within its patch asymptotically translates
the tangent window, with a Jacobian tending to one and a vanishing
change in the macroscopic test. The increments are marks of the
same underlying edges under this rerooting. The joint limiting
law is therefore stationary conditionally on the macroscopic
root. Its base law is the ergodic Euclidean allocation from the
anchored weighted passage.

For the conditional slope, test the distributional derivative
of the cell lift against a smooth vector field on $X$. The
normalized face sum is the sum of $G_{ij}^L$ times the oriented
normal and the physical face area, divided by $L^d$. Truncate
the catalogue first and move the macroscopic test to the
anchor, with vanishing error by uniform continuity in the
frame. The discarded part of the sum is bounded by the square
root of the energy times the square root of the discarded
bending intensity. In bounded windows with separation bounded
below, $\int_{F_e}h_e\,dA\le C_R a_e$, and hence small
conductance can be discarded after local count truncation.
On retained edges the flux contribution of $|G^L|>J$ is at
most $C_R\mathcal E_L(u^L)/J$, since face area is bounded by
$C_R a_e$. These bounds justify the limiting flux calculation.
Writing $m(x)$ for the mean oriented face flux in the conditional
law, we obtain $Du=m\,d\vol_X$ from the volume convergence
of the cell lifts. The energy comparison of
\hyperref[powers:par:form-flux-bound]{\ref*{proof:powers-s7}} applies to these
conditional laws with $K=\kappa_{d,p}I$. This yields the curved
lower bound through the stationary laws in the tangent windows.

For the upper bound let $F$ be smooth on $X$. Take site samples
$S_i(F)=F(z_i)$ for $1<p<3$.
In the centroid regime take $S_i(F)$ to be the average of $F$
over the sites in $\mathcal C(i)$. Across an internal edge this
sample is constant. Across an intercluster edge,
$L|S_j(F)-S_i(F)|\le C_F(r+D_i+D_j)$. In each bounded physical
window, Taylor expansion in the local frame identifies the
first-order increment with the differential of $F$ applied to
the intersite vector or to the difference of the Euclidean
centroids, respectively. The expansion of each sample in a
window of radius $R$ has scaled remainder $O_F(R^2/L)$.
The corrected affine intensity above allows removal of the
window truncation. For site samples the corresponding bound is
$L|S_j(F)-S_i(F)|\le C_Fr$ and the weight is $a_e r^2$.

Choose bounded stationary masked trials $f^1,\ldots,f^d$ from
the appropriate core for the frame directions. Use a finite
frame cover and a nonnegative smooth partition of unity
$\theta_\alpha$ subordinate to it. In frame $\alpha$ let
$c_{\alpha k}$ be the components of $\nabla F$, and
$f_{\alpha k,i}^L$ the local realization of the trial at site
$i$ in this frame, including the cluster catalogue for
$p\ge3$. Approximate these tests on bounded physical windows.
For the common fixed mask threshold $t$ one can use the
smallest of the finitely many trial thresholds. Include an
extra continuous site factor which is zero when the nearest
other site is at distance at most $t/2$ and one when it is
at distance at least $t$. This factor leaves the limiting
masked tests unchanged. In the centroid case the original mask
vanishes on an entire cluster containing a pair of distance
less than $t$.

The candidate voltage is
\[
 S_i(F)+L^{-1}\sum_{\alpha,k}
       \theta_\alpha(z_i)c_{\alpha k}(z_i)f_{\alpha k,i}^L .
\]
The compact support of each $\theta_\alpha$ inside its frame
patch allows its term to be extended by zero. The correction
is uniformly $O(L^{-1})$. The difference of $S_i(F)$ from
the original site sample tends uniformly to zero by the maximum
cluster bound. This proves strong speed convergence.
On an edge of separation less than $t/2$ both corrector
values vanish in every frame. On the other edges the fixed
truncated degree pays the bounded corrector terms, including
the internal increments in the centroid regime. On retained
physical windows the two endpoints have the same limiting
macroscopic position. The differences of the smooth frame
coefficients and partition weights across the edge therefore
have vanishing energy after using the truncated degree and
removing the localization. This transfers the corrector increments
to the limit without imposing any constancy of the voltages
inside clusters.

The limiting scaled increment at a root is the
$\theta_\alpha$-weighted sum of the frame trials applied to
$\nabla F$. The uncorrected part is common to these trials,
by the first-order sampling computation. Jensen bounds its
squared energy by the weighted sum of the limiting trial
energies. For fixed trials first pass to the anchored weighted
limit. Then approximate the stationary minimizers in $L^2(a)$
in each frame. Isotropy makes their energy matrix
$\kappa_{d,p}I$ in every frame. Diagonal selection and smooth
density give the upper bound. The common constant is given by
\eqref{eq:tra-kappa}; its positivity and finiteness follow from
the stationary flux and affine bounds, and its independence
of the joining radius is the stationary comparison of
\hyperref[powers:par:stationary-centroid-closure]{\ref*{proof:powers-s8}}.
Strong resolvent and smooth-data semigroup convergence follow
from the Mosco implication in \ref{proof:powers-s7}. The limiting nonnegative
operator is $-b_0^{-1}\kappa_{d,p}\Delta_X$.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{The intrinsic pseudometric}\label{proof:powers-s9}
\label{powers:sec:shortcut-metric}
Write $X_L=LX$ for the physical cover. In the flat case $X$ is one of
the rectangular tori in the coordinate-period doubling of the cube
in \ref{proof:powers-s5}--\ref{proof:powers-s6}. In the curved case $X=D_1$ is the volume-one rescaling
of the pulled-back cover. The arrays have unit physical site
intensity. The argument in this subsection concerns the positions
of the two integrated exponential replacement laws.

Give all pairs of sites the travel cost
$g(r)=r\one_{\{r\ge\epsilon\}}$ for physical site distance $r$.
Let $d_\epsilon$ be the shortest path pseudometric in this complete
graph. Choose the fixed $\epsilon>0$ small enough for the
estimate below. Any sufficiently small joining radius is admissible
in \ref{proof:powers-s8}, so we take the joining radius $r_0\le\epsilon$. Every
$r_0$-cluster is then contained in an $\epsilon$-cluster. For each
$A>0$, outside an event of probability $O_A(L^{-A})$,
\begin{equation}
 d_\epsilon(i,j)\ge c\,d_{X_L}(y_i,y_j)
 \quad\text{if }d_{X_L}(y_i,y_j)\ge C_A\log L .
 \label{powers:eq:shortcut-macro}
\end{equation}

The factorial measure of distinct labels restricted to any ball
of diameter below the deck separation is bounded by the product
of volume measures. A tuple containing both deck mates cannot
occur, while the other tuples have independent uniform locations
and there are at most $(|X_L|)_k$ ordered $k$-tuples. Let $Q$ be a
bounded start region and use a ball of radius $c_0L$ about it with
diameter below deck separation and injectivity radius. On flat tori
use the consistent lifts in this ball. Uniform volume growth on
both geometries gives
\[
 \sup_x\int_{X_L}\exp\big(d_{X_L}(x,z)
              -\lambda g(d_{X_L}(x,z))\big)\,d\vol(z)<1/2
\]
by choosing $\epsilon$ small and then $\lambda$ large. In fact the
free region has volume at most $C\epsilon^d$ and the remaining
integral tends to zero by the polynomial shell bound. Successive
integration over the ordered path vertices in the ball bounds
the expected sum of the weights
$\exp(\sum r_k-\lambda\sum g(r_k))$ by
$|Q|\sum_{k\ge0}2^{-k}$. Hence the chance of a simple path
there with traveled length at least $s$ and paid length at most
$s/(2\lambda)$ is at most $2|Q|e^{-s/2}$.

For endpoints at distance $D\ge C_A\log L$, erase loops from a
path of paid length at most $cD$ and stop on first reaching
distance $s$ from its start. Here $s$ is the largest dyadic
radius at most $\min(D/2,c_0L/4)$. Since $D=O(L)$, $s\ge c_XD$.
Choose $c$ so that $cD\le\min(s/2,s/(2\lambda))$. Every jump,
including the exiting one, has length at most $\max(\epsilon,cD)$.
The last vertex is therefore within $3s/2$ of the start for large
$L$. The bounded offset of the start in $Q$ fits within the remaining
margin in the $c_0L$ ball. The stopped path has traveled length at
least $s$ and cost at most $s/(2\lambda)$. Sum its probability
bound over dyadic radii and $O(L^d)$ start regions. This proves
\eqref{powers:eq:shortcut-macro}, including for paths that
could subsequently wind around a period. The zero-cost paths
are the joining graph of radius $\epsilon$. For such paths
the same stopped bound applies at any radius $s\ge 2\epsilon$
up to a fixed small fraction of $L$, giving the exponential
cluster-radius tail at a bounded start region. A union bound over
the start regions gives the $O_A(\log L)$ maximum cluster bound
used in recovery.

\paragraph{Speed and intrinsic inequality.}
On each short face put $Q_i=x-\widetilde y_i$ in flat lifts, and
$Q_i=-\log_x y_i$ in the curved case. Let
$h_e=|g_p(Q_i)-g_p(Q_j)|$ and $a_e=\int_{F_e}h_e^{-1}\,dA$.
The flat active cells use lifts about their own sites and adjacent
faces use a common chart. The paired lifts are the unique shortest
ones when $2H$ is below injectivity radius, where $H$ is the maximum
active displacement. Periodic seam fluxes cancel. Write $r_e$ for
the resulting site separation and for the physical intersite
distance in the curved case. The angular and size bounds of
\ref{proof:powers-s7} and \eqref{powers:eq:curved-face-angle} hold with
$T_e=|Q_i|+|Q_j|$.

For the two exponential laws use
\[
 b_i=L^{-d}\left[|C_i|+m_i^{1-\eta}
  +\tfrac12\sum_{e\sim i}\int_{F_e}
  \big(h_e+r_e+\one_{\{p<2\}}r_e^2/h_e\big)\,dA\right],
  \qquad 0<\eta<1/d .
\]
For $r_e\ge\epsilon$ and $p\ge2$,
$g(r_e)^2/h_e\le C r_eT_e^{2-p}\le C_{p,\epsilon}r_e$.
For $p<2$ it is at most $r_e^2/h_e$. Since
$d_\epsilon(i,j)\le g(r_e)$, with both sides zero on free
edges, these bounds give
\[
 \sum_{e\sim i} L^{2-d}a_e(d_\epsilon(i,j)/L)^2\le C b_i .
\]
A constant rescaling makes $d_\epsilon/L$ intrinsic, with graph
jumps bounded by $CH/L$. The weights and the form use the full
original graph, including edges internal to the joining clusters.
For every fixed positive reference separation, \eqref{powers:eq:shortcut-macro}
gives a fixed positive intrinsic separation. Its comparison applies
down to the stated logarithmic physical threshold.

\paragraph{Verification of the speed hypotheses.}
The bending and subquadratic affine terms have the convergent
intensities of \ref{proof:powers-s7}--\ref{proof:powers-s8} and
\hyperref[powers:par:curved-weighted-faces]{the curved face passage}.
For the length term at every $p>1$, take a radius $R\ge1$
containing the stars at a tested unit region. The two-ended
displacement and contact estimates of \ref{proof:powers-s6} give all fixed moments
of $R$ along stages. The count $N_R$ in the enlarged ball also has
all fixed moments, by dyadic summation using the deterministic-ball
count moments and the tail of $R$. Each pair face has area
$O(R^{d-1})$ and $r_e\le2R$, so the length incidence is bounded by
$C(1+N_R)^2 R^d$. Truncate the radius and count first. At
$r_e<t$ the length integrand is at most $t$, and on retained
faces convergence follows from the flat or curved area limit.
Removing the truncations gives convergent uniformly integrable
length intensities, including for $1<p<2$. The volume and mark
terms converge by the rooted law and the mark moments.

Thus $L^db_i$ dominates cell volume and is an admissible local
mark for the speed change in \ref{proof:powers-s7}--\ref{proof:powers-s8} and for
\hyperref[powers:par:curved-mosco]{curved form convergence}. In
particular \eqref{powers:eq:hybrid-macro-speed} transfers small
volume sets to small speed sets, using joint convergence with
positive limiting cell volumes. Cell BV compactness, clipping and
strong speed recovery are those of
\hyperref[powers:par:form-cell-compactness]{the form argument}.
The finite graphs retain the weighted face inputs and affine
samples of their respective geometries. The form limit has
conductivity $\kappa_{d,p}=k_{d,p,\Exp}$ from \eqref{eq:tra-kappa}.
The measures $\sum_i b_i\delta_{z_i}$, $z_i=y_i/L$, converge
to $b_0\,d\vol_X$ without a probability normalization.

\paragraph{Flat subquadratic speed and distance.}
\label{powers:par:flat-subquadratic-speed}
There is also a flat variant for $1<p<2$ with the incident weight
$h_e+r_e^2/h_e$, keeping the cell and mark terms. The squared
full rescaled site distance in the intrinsic inequality is
bounded on every edge by $r_e^2/L^2$, which this speed pays.
Thus Davies' inequality in this variant uses the full rescaled
torus distance, including at shrinking separations. Its cut bound
below uses the bending and $r_e^2/h_e$ divergences.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{From form convergence to heat kernels}
\label{proof:powers-s10}\label{powers:sec:powerheat}
\paragraph{Cut bound for the exponential arrays.}
Let $c_e^L=L^{2-d}a_e$ and $\mathcal E$ be its form.
For a set $S$ of vertices put $w(S)=L^{-d}\sum_{i\in S}|C_i|$
and $P(S)=L^{1-d}\sum_{e\in\partial S}|F_e|$. Write $\rho$
for total mass divided by physical volume. On $1/2\le\rho\le2$
and the short event, the speed of \ref{proof:powers-s9} satisfies
\begin{equation}
 b(S)\le W w(S)^\alpha+C\delta P(S),\qquad
 \delta=L^{-1}(1+H)^{a_p},\qquad a_p=\max(1,p-1,3-p).
 \label{powers:eq:powercut}
\end{equation}
Here $\alpha>1-1/d$ and $W\ge1$ has bounded moments of every
fixed order along the integrated laws.

To prove this, sum the divergences over the cells of $S$. The
normal $n_{i,e}=(g_p(Q_i)-g_p(Q_j))/h_e$ gives the jump $h_e$
for $g_p(Q_i)$ and $(Q_i-Q_j)\cdot n_{i,e}\ge c_pr_e$ for
$Q_i$. For $p<2$ also use $B(Q_i)=|Q_i|^{2-p}Q_i$.
The radial inequality of \cref{powers:sec:power-stiffness}
gives $(B(Q_i)-B(Q_j))\cdot n_{i,e}\ge c_p r_e^2/h_e$.
These jumps pay the internal face weights. At the foci the
fluxes on shrinking spheres tend to zero; for $g_p$ the bound
is $O(s^{d+p-2})$ on a sphere of radius $s$. In a flat lift
$\nabla Q_i=I$. In curved short charts it equals
$I+O(|Q_i|^2/L^2)$ in orthonormal frames. The divergences are
therefore bounded by $C$, $C|Q_i|^{p-2}$ and $C|Q_i|^{2-p}$,
respectively. Exterior fluxes and the half-weights on the cut
faces are bounded by $C(1+H)^{a_p}|F_e|$, producing the
boundary term of \eqref{powers:eq:powercut}.

Use a spatial H\"older exponent $s>d$, with $(2-p)s<d$ when
$p<2$. Positive powers are controlled by the all-order displacement
moments. For the negative power, split into the unit balls about
the sites and their complement, and use unit physical site intensity
to bound the intensive integral deterministically.
The mark term is bounded by $C w(S)^{1-\eta}$ by H\"older
and $|C_i|=m_i/\rho$. Thus one can take
$\alpha=\min(1-1/s,1-\eta)$. For $p\ge2$ the spatial exponent
$s$ can be arbitrarily large. For the flat subquadratic variant
of \ref{proof:powers-s9} the same proof omits the $Q_i$ jump and gives the same
cut inequality. In particular $|X|\le B_L:=\sum_i b_i\le CW$.

\paragraph{A deterministic heat estimate.}
\label{powers:par:deterministic-heat}
The next argument uses a reversible graph with speeds $b_i$,
form $\mathcal E$ and an intrinsic pseudometric of jump at most $j_L$.
It uses a cut perimeter $P(S)=\sum_{e\in\partial S} P_e$
with $\sum_{e\sim i}P_e^2/c_e^L\le Cb_i$, and the profile
\[
 P(S)\ge c\min(W^{-\gamma}a^{1-1/D},\delta^{-1}a),
 \qquad a=b(S)\le B_L/2,\quad 0<\gamma<1,\quad D=(1-\gamma)^{-1}.
\]
For \eqref{powers:eq:powercut} the profile follows from relative
isoperimetry on the fixed $X$. The smaller-volume side of the
cut has speed at least $a$ and perimeter at least
$c\min(w(S),w(S^c))^{1-1/d}$. Applying the cut bound to this side
gives the profile with $\gamma=(d-1)/(d\alpha)$.
The edge inequality for the exponential arrays follows from
$(L^{1-d}|F_e|)^2/c_e^L\le L^{-d}\int_{F_e}h_e\,dA$.

Coarea of $f^2$ followed by Cauchy--Schwarz gives
\[
 \mathcal E(f)\ge c\min(W^{-2\gamma}a^{-2/D},\delta^{-2})
 \|f\|_{2,b}^2
 \qquad (b(\mathrm{supp}f)\le a\le B_L/2).
\]
Indeed coarea gives a lower bound on
$\sum_e P_e|f_i^2-f_j^2|$ by
$c\min(W^{-\gamma}a^{-1/D},\delta^{-1})\|f\|_{2,b}^2$.
The edge inequality bounds it above by
$C\mathcal E(f)^{1/2}\|f\|_{2,b}$.
Median splitting gives gap $cW^{-C}$ when $\delta\le1$ and
$B_L\le CW$. It also gives a polynomial inverse gap if $W$,
$B_L$ and $\delta$ are polynomially bounded.

Write $P_t$ for the semigroup and $p_t(i,j)$ for its density
relative to $b_j$. For $u=p_t(i,\cdot)$ and
$z=\|u\|_{2,b}^2\ge8/B_L$, the cutoff $(u-z/4)_+$
has support of speed at most $4/z$ and squared norm at
least $z/2$, by the unit row mass. Its energy is at most
that of $u$. This yields
$z'\le-cz\min(W^{-2\gamma}z^{2/D},\delta^{-2})$.
The exponential branch lasts at most
$C\delta^2[1+\log(B_L/b_*)]$, with $b_*:=\min_i b_i$.
The power branch and bisection give
\[
 \sup_{i,j}p_t(i,j)\le C W^C(1+t^{-D/2}),\qquad
 t\ge C\delta^2[1+\log(B_L/b_*)],
\]
in the regimes used here, where $B_L$ is bounded below.
This use of Faber--Krahn smoothing \cite{Grigoryan,Coulhon}
depends only on the cut profile and the edge bound.

For the exponential arrays, for every fixed $\zeta>0$ the \ref{proof:powers-s6}
flat midpoint and moment estimates and
\cref{powers:prop:curved-contact} give
$\mathbb P(H>L^\zeta)=O_{\zeta,A}(L^{-A})$ for each $A$.
Choose
\[
 0<\zeta<1/a_p,\qquad
 0<\sigma<2\min(1-a_p\zeta,1-\zeta),\qquad
 \tau_L=L^{-\sigma}.
\]
In both integrated laws the mark densities are bounded at zero,
the total density concentrates in $[1/2,2]$, and the speed gives
$b_i\ge L^{-d}m_i^{1-\eta}$. For any prescribed failure order
one can impose polynomial bounds on $W$ and $b_*^{-1}$.
Together with the short-reach and path events these are invariant
under permutations of independent singleton labels.
On these events, $\delta=O(L^{a_p\zeta-1})$ and
$j_L=O(L^{\zeta-1})$. Thus
$\delta^2[1+\log(B_L/b_*)]=o(\tau_L)$ and
$j_L^2\lesssim\tau_L$, with the same $\sigma$ for every failure order.
In particular smoothing holds from $\tau_L/4$ for large $L$.

\paragraph{Separated heat and positive-time row limits.}
The $L^2$ Davies bound requires none of the smoothing or polynomial
conditions below. It uses only that the metric is an intrinsic
pseudometric for the form and speed (the intrinsic inequality of \ref{proof:powers-s9})
with jumps at most $j_L$. For sets at intrinsic distance at least $r$,
\cite[Theorem~1.1 and Definition~2.1]{BHY} gives
\[
 \|\one_{B_0}P_t\one_{A_0}\|_{2,b\to2,b}
 \le \exp[-cr^2/(t+j_Lr)] .
\]
The pointwise row estimates that follow apply once the deterministic
smoothing bound holds from $\tau_L/4$ for a polynomial time cutoff
$\tau_L=L^{-\sigma}$, $j_L^2\lesssim\tau_L$, and $W$ and
$b_*^{-1}$ are bounded by powers of $L$.
Fix $r>0$. At intrinsic separation at least $r$, on the indicated
events,
\begin{equation}
 p_t(i,j)\le C_rW^Ct^{-D/2}e^{-c_r/t}+O_{r,A}(L^{-A})
 \quad(4\tau_L\le t\le1).
 \label{powers:eq:poweroffhk}
\end{equation}
To see this, take the $L^2(b)$ row tail outside intrinsic radius
$r$ at time $t$. Split the row at time $t/2$ inside and outside
radius $r-s$. The inner contribution is bounded by
$CW^C t^{-D/4}\exp[-cs^2/(t+j_Ls)]$ and the outer contribution
by the row tail at time $t/2$ and radius $r-s$. Iterate at
$t_k=2^{-k}t$, spending decrements $s_k=c_0r2^{-k/4}$ whose sum
is at most $r/2$, until $t_k\in[\tau_L,2\tau_L)$.
The exponent at step $k$ is bounded below by
$c\min\{(r^2/t)2^{k/2},(r/j_L)2^{-k/4}\}$.
The second term is at least $c_r j_L^{-1/2}$, so its exponential
absorbs the polynomial cutoffs and the number of steps. The first
term sums against the factors $2^{kD/4}$ to give
$C_rW^Ct^{-D/4}e^{-c_r/t}$ after shrinking $c_r$.
At the terminal step direct Davies bounds the tail by
$b_i^{-1/2}e^{-c_r/(\tau_L+j_L)}$.
Bisection pairs the tail at radius $r/2$ with the smoothing norm
at the other endpoint. Below $4\tau_L$ the direct estimate is
$(b_i b_j)^{-1/2}e^{-c_r/(4\tau_L+j_L)}$.
For the exponential arrays \eqref{powers:eq:shortcut-macro}
transfers these bounds to each fixed reference site separation.
The bisection here is at fixed separation.

For pointwise identification, assume the speed measures converge
to $b_0d\vol_X$, smooth-data semigroups converge strongly, and
intrinsic separation bounds from below every fixed macroscopic
separation. Assume also the ordinary cell-lift BV bound by
$C\sqrt{B_L\mathcal E(f)}$ (or by the same estimate with the
intensive unweighted bending mass in place of $B_L$).
These bounds hold for the exponential arrays by the ordinary
face Cauchy--Schwarz estimate. Energy of a heat row at a fixed
positive time is bounded by $C t^{-1}\|p_{t/2}(i,\cdot)\|_{2,b}^2$.
On bounded $W$-levels the row lifts are precompact in volume
$L^2$ by their sup and BV bounds. Apply the speed-ratio transfer
of \ref{proof:powers-s7} to compare them strongly in speed with bounded smooth
samples. Equivalently, if one has a cut upper bound of the form
\eqref{powers:eq:powercut}, with $P$ bounded by the ordinary
perimeter, transfer strong compactness by layer cake:
\[
 \sum_i b_i|v_i|^2
 \le W\|v\|_\infty^{2(1-\alpha)}\|V\|_2^{2\alpha}
      +C\delta\|v\|_\infty |DV|(X).
\]
Here $v$ is the row minus a smooth sample and $V$ its cell lift.
This argument uses bounded variation of the sampled smooth tests,
which is the content of the next paragraph.

\paragraph{Variation of the sampled smooth tests.}\label{powers:par:sampled-variation}
Let $\phi$ be smooth on $X$ and let $\Phi$ be the piecewise constant
extension of $\phi(y_i/L)$ on the cells $C_i$. Its variation is
$|D\Phi|(X)=L^{1-d}\sum_e|F_e|\,|\phi(y_j/L)-\phi(y_i/L)|
\le\|\nabla\phi\|_\infty L^{-d}\sum_e r_e|F_e|$,
where $r_e$ is the lifted site separation of the face. In every flat
configuration, whatever the speed and the marks, this sum is bounded
deterministically. Indeed, for $g=g_p$ one has
$(g(a)-g(b))\cdot(a-b)\ge c_p(|a|+|b|)^{p-2}|a-b|^2$ and
$|g(a)-g(b)|\le C_p(|a|+|b|)^{p-2}|a-b|$. With $Q_i=x-y_i$ on the
face this gives, for every $p>1$, the angular bound
$r_e\le C_p\,(y_j-y_i)\cdot n_{ij}$ with $n_{ij}=(g(Q_i)-g(Q_j))/|g(Q_i)-g(Q_j)|$.
Moreover $\sum_e|F_e|\,(y_j-y_i)\cdot n_{ij}=d\,|X_L|$ by
the divergence theorem applied to $x-y_i$ on each cell, since the
contributions on the two sides of a face add up to
$(y_j-y_i)\cdot n_{ij}$ and the seam fluxes of the periodic lifts cancel.
Hence
\[
 L^{-d}\sum_e r_e|F_e|\le C_p\,d\,|X|,\qquad
 |D\Phi|(X)\le C_p\,d\,|X|\,\|\nabla\phi\|_\infty .
\]
This holds for every configuration and for either flat speed of
\ref{proof:powers-s9} (the speed with the length term and the flat subquadratic speed),
so the layer-cake argument above applies to both. On the curved
covers the same quantity is controlled by the length term of the
speed of \ref{proof:powers-s9}, since $L^{-d}\sum_e r_e|F_e|\le B_L$.

For every sequence of starting labels with $z_i\to x$, test the
row at time $t$ by pairing its row at time $u\in(0,t)$ with
$P_{t-u}$ applied to a smooth sample. The latter converges
strongly at fixed $u$. The earlier row concentrates about $x$
as $u\downarrow0$ after taking $L\to\infty$, by the fixed-radius
row tail and Cauchy--Schwarz with $B_L\le CW$. This identifies
the limiting row with delta initial data. Pair the strongly
converging rows at $t/2$ to identify the kernel at all positive
times for arbitrary endpoint sequences. On the exponential
arrays the limit kernel is $b_0^{-1}K_X(\kappa_{d,p}t/b_0;x,y)$,
with $K_X$ relative to Riemannian volume. Compactness of $X$ and
tightness of $W$ give uniformity over endpoint labels in probability
along any stage sequence. At large times the centered kernel and
its pairings with cell shares have bound $CW^Ce^{-ct/W^C}$ after
fixed-time smoothing and the gap. Indeed the smoothing controls
the $L^2(b)$ norms of the two centered rows at a fixed time, and
$\pi_i/b_i\le1/|X|$ bounds the speed norm of the share density.
The spectral gap acts on all the resulting mean-zero factors.
The integrated annealed tail vanishes uniformly by the moments of $W$.

\paragraph{Exceptional slices for exponential marks.}
\label{powers:par:power-exceptional-slices}
We use the original mass slice $f(s,t)$ of
\cref{prop:resp-slice}. On the regular event the scaled Hessian
is the neutral inverse pairing for $L^{2-d}A_{\rm phys}$
multiplied by $\rho^{-1}$, by \cref{thm:resp-hessian}.
For the discarded diagrams one can estimate the derivative
without regular faces. In reference coordinates the difference
of the reduced-cost minima of two blocks has Lipschitz bound
$CL^p$. In the proof of \cref{prop:resp-monotone}, suppose all
old and new shares are at least $v_*>0$. Between the old upper
block and the new complement the switch strip has measure
at least $cL^{-p}\theta v_*^{(d-1)/d}$ by coarea and relative
isoperimetry, where $\theta$ is the largest gap between consecutive
weight increments. Each switch there contributes at least $\theta$
to the monotonicity pairing. In the zero-sum gauge,
$\theta\ge\|w'-w\|_2/((N_L-1)\sqrt{N_L})$, where $N_L$ counts the sites.
Cauchy--Schwarz gives the inverse weight Lipschitz bound
$CL^p N_L^3v_*^{-(d-1)/d}$ in the share variables.

Let $M$ be the total raw mass and $m_*$ the minimum raw mark.
The share derivative has norm at most $2/M$, and the raw dual
slope in \eqref{eq:resp-grad} is Lipschitz in the weights.
Taking a local difference quotient at positive masses yields,
with $\xi=(d-1)/d$,
\[
 |L^{d-2}f_{st}|\le C L^{p+d-2} N_L^3 M^{-1/d}m_*^{-\xi}
 \qquad\text{almost everywhere}.
\]
The slice identity includes the zero-mass boundaries and the
two integrated tag laws are absolutely continuous on the
positive quadrant. The ordinary and independent tag mark
densities are $e^{-m}$, and the repeated tag marginal is
$(1+m)e^{-m}/2$. Thus $\E m_*^{-u}\le C_uN_L$ for $u<1$.
The background dominates a sum of $n-1$ independent unit
exponentials, by choosing one ordinary mark per background
group. This bounds fixed negative moments of $M$ at large
$n$. It also follows from the independent group exponential
moment bounds that $\rho\to1$ and the density cutoff fails
with exponentially small probability. Choose $q,b>1$ with
$qb\xi<1$. H\"older gives a polynomial $L^q$ bound on the
scaled Hessian, uniformly along stages. A further H\"older
inequality against the arbitrarily high polynomial failure
probability makes the discarded expectation $o(1)$.
This establishes the exceptional contribution for the strictly
convex exponential comparison.

\paragraph{Neutral inverse bound from a polynomial gap.}
\label{powers:par:polynomial-gap-integrability}
Let $G_b$ be the zero-$b$-mean Green kernel. For a graph speed with $b_i\ge L^{-d}m_i^{1-\eta}$ and
$\sum_i\pi_i^2/b_i\le C$, suppose the inverse gap is bounded
by $C(1+L+\rho)^C$. On the zero-mean speed subspace, Cauchy--Schwarz
for the inverse gives the bound
\[
 |(e_i-\pi)^{\mathsf T}G_b(e_j-\pi)|
 \le C(1+L+\rho)^C
       \big(1+L^d m_i^{-(1-\eta)}+L^d m_j^{-(1-\eta)}\big).
\]
Indeed each charge divided by the speed has squared norm
at most $2/b_i+2\sum_k\pi_k^2/b_k$, and the inverse operator
norm is the inverse gap. The neutral form is speed-independent.
Under the integrated exponential laws, the tag inverse moments
of each fixed order less than one, positive density moments and
the background lower bound for $M$ imply a polynomial
$L^{1+\epsilon'}$ bound after multiplication by $\rho^{-1}$,
by choosing $\epsilon'>0$ sufficiently small and using H\"older
with $(1-\eta)(1+\epsilon')<1$. Consequently an event of
sufficiently high polynomial failure order contributes $o(1)$.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Tagged responses and the cubic recurrence}\label{proof:powers-s11}
\label{powers:sec:power-mean}

\begin{proposition}\label{powers:prop:integrated-tag-response}
Fix $d\ge3$ and $p>1$. Let $X$ be the rectangular cover $D_0$
from a single coordinate doubling in the period-doubling family
of \ref{proof:powers-s5}, or the volume-one rescaling $D_1$ of the curved double
cover in \hyperref[powers:par:curved-array]{\ref*{proof:powers-s5}}. Write $v=|X|$,
$V=vL^d=2n$ with $n\in\mathbb N$, and let $\gamma$ be the
nontrivial deck isometry of $X$. Use the actual integrated
exponential replacement laws at stages $0\le \mathsf j<n$.
The background has $\mathsf j$ independent groups and
$n-1-\mathsf j$ shared-mark deck groups, with ordinary
$\Exp(1)$ marks. Write $J_{\mathsf j}^{\rm i}$ and
$J_{\mathsf j}^{\rm r}$ for the expected mixed differences under
independent and shared marks as in \cref{prop:resp-tags}.
If $G_X$ is the Green kernel for $-\Delta_X$ of integral zero
against $d\vol_X$, then along the admissible sizes,
\begin{align}
 \sup_{0\le\mathsf j<n}
 \left|L^{d-2}J_{\mathsf j}^{\rm r}
 -\frac{2}{\kappa_{d,p}v}\int_X G_X(x,\gamma x)\,d\vol_X(x)\right|
 &\longrightarrow 0,\label{powers:eq:exp-deck-response}\\
 \frac1n\sum_{\mathsf j=0}^{n-1} L^{d-2}J_{\mathsf j}^{\rm i}
 &\longrightarrow 0.\label{powers:eq:exp-independent-response}
\end{align}
Here $\kappa_{d,p}=k_{d,p,\Exp}$ is the full-gradient stationary
conductivity of \eqref{eq:tra-kappa}.
\end{proposition}

\begin{proof}
Let $f(s,t)$ be the raw mass slice at the two tag labels $i,i'$.
By \cref{prop:resp-slice,prop:resp-tags} the expected mixed
differences are integrals of $f_{st}$ against survival densities
$e^{-s-t}$ and $e^{-\max(s,t)}$, respectively, with positions
sampled under the corresponding location laws. The independent
density has mass one and the shared density has mass
$2\int_0^\infty u e^{-u}\,du=2$. Thus the normalized
shared law in \ref{proof:powers-s5} carries the factor two in $J_{\mathsf j}^{\rm r}$.

On the regular event, use $A^L=L^{2-d}A_{\rm phys}$ and the speed
$b_i$ of \ref{proof:powers-s9}. Here $A_{\rm phys}$ differentiates physical volumes
in the physical dual weights, with each unoriented contact
counted once. Write $D_b=\operatorname{diag}(b_i)$ and
$\widetilde b_i=L^db_i$. The nonnegative walk generator is
$D_b^{-1}A^L=L^2D_{\widetilde b}^{-1}A_{\rm phys}$. Thus time $t$
in \ref{proof:powers-s10} corresponds to physical walk time $L^2t$ for speed
$\widetilde b$. Its density $p_t(i,i')$ relative to $b_{i'}$
is $L^d$ times the physical density at time $L^2t$. The
stationary probability is $b_i/B_L$ with $B_L=\sum_i b_i$.
In the $b$-density the constant mode is $1/B_L$, and $B_L$
tends to $b_0v$. The form limit is $\kappa_{d,p}\int_X|\nabla u|^2
\,d\vol_X$ relative to $b_0\,d\vol_X$. The physical intensity
is one and the factor $L^{-2}$ from squared smooth increments
combines with $L^{2-d}$ to give the volume intensity
normalization $L^{-d}$.

Let $\rho$ be the total raw mass divided by $V$, and
$\pi_i=|C_i|/V$ the cell shares. The capacity derivative in the
mass variables is $\rho^{-1}(I-\pi\mathbf1^{\mathsf T})$, so
\eqref{eq:resp-bilinear} and \eqref{eq:resp-finite-green} give
\[
 L^{d-2}f_{st}=\rho^{-1}(e_i-\pi)^{\mathsf T}(A^L)^+(e_{i'}-\pi)
             =\rho^{-1}\int_0^\infty Q_t(i,i')\,dt
\]
on the good event, where $Q_t(i,i')=(e_i-\pi)^{\mathsf T}p_t(e_{i'}-\pi)$
and $p_t$ here denotes the density matrix. The constant mode
drops out by neutrality, and the inverse pairing is independent
of the positive speeds. The full-slice estimate of
\hyperref[powers:par:power-exceptional-slices]{\ref*{proof:powers-s10}} bounds the
scaled expectation on the complement by $o(1)$ uniformly in stage,
under both normalized laws.

Each of the three cell-share centering terms in $Q_t$ is bounded
in absolute value by $1/v$ at all times. This follows from
$\pi_i/b_i\le1/v$, symmetry and conservation of the semigroup.
By short reach the shares sampled at their reference sites converge
weakly to $d\vol_X/v$. For every fixed $t>0$, the uniform
positive-time kernel identification of \ref{proof:powers-s10}, the convergence
$\rho\to1$ and the smoothing moment bound therefore identify
the good-event expectations of $\rho^{-1}Q_t$ with the
expectations of
\[
 b_0^{-1}\big[K_X(\kappa_{d,p}t/b_0;x,y)-1/v\big]
\]
at the reference tag locations, up to $o(1)$ along any stage
sequence. Here $K_X$ is the heat kernel relative to $d\vol_X$.
The smoothing estimate bounds the integrand in mean on each
compact time interval away from zero. The centered large-time
bound of \ref{proof:powers-s10} gives an integrable annealed tail, uniformly
in stage.

The deck pair has a positive minimum separation by compactness
and freeness of $\gamma$. The separated short-time estimate
\eqref{powers:eq:poweroffhk} and its direct Davies bound below
$4\tau_L$ give a uniformly negligible integral at zero as the
cutoff decreases after $L\to\infty$. The centering terms cost
only the length of the time interval. Pass first on a fixed
positive time interval and then remove its endpoints using
these estimates and the large-time tail. Substituting
$u=\kappa_{d,p}t/b_0$ cancels $b_0$ in the heat integral and
gives $G_X(x,\gamma x)/\kappa_{d,p}$, since
$-\Delta_XG_X(\cdot,y)=\delta_y-1/v$.
The deck root is uniform with law $d\vol_X/v$, and the shared
survival factor is two. The argument holds along arbitrary stage
sequences, proving the supremum in
\eqref{powers:eq:exp-deck-response}.

For independent insertion, the $K=2(\mathsf j+1)$ marked singleton
labels, including the two tags, form an exchangeable set $I$.
The good event of \ref{proof:powers-s10} is invariant under their permutations.
For $g_a=\one_{\{a\in I\}}/(K b_a)$, positivity and contraction in
$L^2(b)$ imply
\[
 \frac{1}{K(K-1)}\sum_{a\ne b\in I}p_t(a,b)
 \le \frac{K}{K-1}\langle g,P_tg\rangle_b
 \le \frac{1}{K(K-1)}\sum_{a\in I}b_a^{-1}.
\]
Since $b_a^{-1}\le L^d m_a^{-(1-\eta)}$ and the inverse moment
of order $1-\eta$ is finite for the ordinary exponential law,
symmetry bounds the expected tag entry on the good event by
$CL^d/K\le C_X n/(\mathsf j+1)$. Integrate before $\tau_L$
and average over stages to get $O(\tau_L(1+\log n))$.
After $\tau_L$ also use the expected smoothing bound
$C(1+t^{-D/2})$, where $D$ is the Faber--Krahn exponent of
\ref{proof:powers-s10}. Splitting the sum at $n/Y$ gives
$n^{-1}\sum_{k=1}^n\min(n/k,Y)\le C(1+\log Y)$ for $Y\ge1$.
Thus the stage-averaged good-event integral of
$|\rho^{-1}Q_t|$ up to $\varepsilon\in(0,1)$ is bounded by
\[
 C\tau_L(1+\log n)+C\varepsilon(1+|\log\varepsilon|).
\]
The centering terms are bounded and $\rho^{-1}\le2$ there.
At fixed positive times independent uniform endpoints give
zero expectation of $K_X(u;x,y)-1/v$. Integrate on a compact
positive time interval, then remove the cutoffs using the
stage-averaged small-time estimate and the uniform large-time
tail. Adding the full-slice exceptional estimate proves
\eqref{powers:eq:exp-independent-response}.
\end{proof}

For $p>1$, the response on the curved double cover gives
\cref{thm:cov-exp}. For the rectangular family it gives
\eqref{powers:eq:exp-rectangular-increment}. The period summation in
\cref{prop:tra-transfer} and the stationary bulk limit of \ref{proof:powers-s5}
prove Theorem~\ref{powers:thm:power-main} in this range. The
distance and concave cases use the tagged estimates of the following
sections with the same period summation.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Derivative of the finite-size coefficient at the quadratic exponent}\label{proof:powers-s12}
\label{powers:sec:actual-alpha-derivative}

This argument uses the identification $\alpha_{d,p}=b_d/\kappa_p$
from Theorem~\ref{powers:thm:power-main}. Here $b_d=Z_d(1)/(4\pi^2)$, and $\kappa_p I$
is the isotropic stationary effective conductivity for the physical
facet conductances $\int_F|g_p(q_i)-g_p(q_j)|^{-1}\,dS$. With this
convention $\kappa_2=1/2$. Let $R_p$ now denote the length of the
stationary $p$-optimal displacement at a uniform location in the
unit-intensity exponential-marked model. We obtain
\[
 \left.\frac{d}{dp}\alpha_{d,p}\right|_{p=2}
 =\frac{Z_d(1)}{2\pi^2}
    \left(\frac12+\frac1d+\mathbb E\log R_2\right).
 \tag{A1}
\]

Write $\varepsilon=p-2$, $M_t=\mathbb E R_p^t$,
\[
 D_p=\frac{p(d+\varepsilon)}d M_\varepsilon,\qquad
 U_p=\frac{d-\varepsilon}{dp(1-\varepsilon^2)}M_{-\varepsilon}.
\]
The stationary Dirichlet and Thomson principles imply
$\kappa_p\le U_p$ and $\kappa_p^{-1}\le D_p$ for $|\varepsilon|<1$.
Indeed, test the former with the affine voltage on generators, and
the latter with the divergence-free unit macroscopic current obtained
by taking the normal flux of a constant vector through every cell
interface. Its pairing with an affine voltage is the Euclidean
scalar product per unit volume. For the affine estimate the two radial factors are $r^{1+\varepsilon}$ and $r^{1-\varepsilon}$. The product of their increments at $r,s$ is at least $(1-\varepsilon^2)(r-s)^2$ by Cauchy--Schwarz on the integrals of $t^{\pm\varepsilon}$; the angular contribution is bounded below by $2rs(1-\cos\theta)$ by AM--GM. Applying the divergence identities of Section~\ref{powers:sec:power-stiffness} and dividing the isotropic trace by $d$ gives the displayed constants. In the stationary version one integrates the
face identities with a smooth compactly supported spatial cutoff of
integral one and takes expectations. The extra divergence terms are
integrals of its gradient against a constant mean field, hence vanish.
All bulk terms are integrable for $|\varepsilon|\le1/4$: the needed
positive moments have order at most $p$, and a unit ball around
each generator bounds the negative moments of order less than $d$
by stationarity and the unit site intensity. The divergence-free
flux has finite expected dissipation by the stated upper bound;
the affine voltage has finite energy by the other radial inequality.
Equivalently these same inequalities pass from periodic cell problems
when these converge to $\kappa_p I$.

The elementary scalar inequality $1/x\ge4-4x$ for $x>0$ gives
\[
 0\le D_p-\kappa_p^{-1}\le D_p-4+4U_p=O_d(\varepsilon^2).
\]
Indeed the constant and linear terms in
$p(d+\varepsilon)M_\varepsilon/d-4+
4(d-\varepsilon)M_{-\varepsilon}/[dp(1-\varepsilon^2)]$
cancel for the \emph{same} $p$-cell displacement law. Expanding
$r^{\pm\varepsilon}$ costs at most
$C\varepsilon^2(1+r+r^{-1})$ in the indicated exponent range.
$\mathbb E(R_p+R_p^{-1})$ is uniformly bounded near $2$: the
negative moment follows from the nearest-site bound, and the positive
moment from the uniform bulk $p$-cost upper bound. Consequently
\[
 \kappa_{2+\varepsilon}^{-1}
 =2+\varepsilon\left(1+\frac2d+2\mathbb E\log R_{2+\varepsilon}\right)
       +O_d(\varepsilon^2).
\]
To see that $R_{2+\varepsilon}\Rightarrow R_2$, use the stationary quadratic optimum as competitor. Its moment of every fixed order is finite by Section~\ref{powers:sec:restricted-maximal-displacement} and the local convergence. Thus $\limsup_{p\to2}e_{d,p}\le e_{d,2}$ by dominated convergence. Every subsequential stationary local limit is admissible (the first moment is bounded uniformly near $2$), and compact truncation gives quadratic cost at most $\liminf_{p\to2}e_{d,p}$. Uniqueness identifies its law. The moment bounds
make $|\log R_p|$ uniformly integrable. Substitution into
$\alpha_{d,p}=b_d/\kappa_p$ proves (A1). This derivation does not
differentiate a thermodynamic limit of finite matrices or require
rates in an off-diagonal Green estimate.

The number $\mathbb E\log R_2$ can also be read from the actual
bipartite quadratic optimizer. In a fixed finite torus apply Xu's
exact averaging identity to the cost $r^2+t\psi(r)$ for an arbitrary
bounded continuous function $\psi$. Uniqueness at $t=0$ on both
sides and bounded difference quotients show that their derivatives
agree. Thus the annealed law of a uniformly selected matched edge
length equals the law of a volume-sampled radius in the quadratic
exponential-marked cells. The logarithmic moment passes to the
bulk by the same compactness and uniform integrability.

\endgroup

% End proofs/powers

% Begin proofs/cover_graphs
\clearpage
\section{Quantitative quadratic graphs for finite covers}\label{proof:cover-graphs}
\markright{Appendix~\thesection\quad Quantitative quadratic graphs for finite covers}
We use the graph and speed of \cref{def:cov-graph}. The reach bound is
probabilistic and holds on the complete replacement families. The
subsequent estimates are deterministic under their diagram and speed
hypotheses. The cover proof and the diagonal comparisons use these
estimates at their stated time and separation scales.

\subsection{Short reach for the replacement families}\label{sec:cov-reach}

The graph estimates require that every active contact of the optimal transport between volume and the atomic target is short. The relevant targets are those produced by the replacement scheme of \cref{prop:resp-replacement}: a prescribed number of stages, each consisting of nearly $N$ independent complete families of bounded size, together with a bounded number of arbitrarily placed tagged sites. The estimate below concerns exactly these prescribed stages.

\begin{proposition}[Short reach]\label{prop:cov-reach}
Let $D$ be a fixed closed connected smooth Riemannian $d$-manifold,
$d\ge2$, of volume $V$. At each of a prescribed collection of $O(N)$ stages,
take $N-O(1)$ independent complete families. Each has a deterministic number
of labels between one and a fixed bound, with each location marginally
uniform on $D$. The marks are either all one or marginally exponential
of mean one, independent of the locations. Dependence within a family
is allowed, including coincident sites. A bounded number of additional sites may be placed arbitrarily, with nonnegative marks at most $C\log N$. Every existing mark may also be perturbed by an arbitrary amount in $[0,N^{-4}]$. Normalize the resulting atomic target $\nu$ to total mass $V$ and transport volume optimally to it for the squared Riemannian distance. Put $h=N^{-1/d}$. For every $\varepsilon,K>0$, the maximum distance $H$ of any dual-active source--target pair obeys
\[
H\le h^{1-\varepsilon}
\]
with failure probability $O(h^K)$, simultaneously at all prescribed stages, for all allowed additional sites, marks and jitters. The constants may depend on the fixed geometry, the family bound, $C$, $\varepsilon$ and $K$. The statement covers the prescribed replacement stages; it does not assert uniformity over arbitrary data-dependent choices of subsets of complete families.
\end{proposition}

\begin{proof}
Fix $0<\delta<\min\{1,\varepsilon\}$. In volume-preserving normal coordinates, obtained by integrating the normal volume density in the last coordinate, the coordinate map differs from the identity by $O(|z|^3)$ and its derivative by $O(|z|^2)$; hence $g=I+O(|z|^2)$. All small balls below are coordinate balls in such charts. Write $S$ for the unnormalized total mass and $\kappa=\nu(B_R)/|B_R|$, and let $\Pi$ be the optimal plan. Define
\[
\begin{aligned}
\mathrm{Dis}(R)&=R^{-d}W_2^2\bigl(\nu|_{B_R},\kappa\,\dd x|_{B_R}\bigr)+R^2(\kappa-1)^2,\\
\mathsf e(R)&=R^{-d}\int_{x\in B_R}d_g(x,y)^2\,\dd\Pi(x,y).
\end{aligned}
\]
Here the local transport cost is Euclidean in the chart. We first establish concentration simultaneously on any prescribed polynomial collection of balls of radii $R\ge ch^{1-\delta}$ and stages.

\emph{Step 1: concentration.} For one unjittered complete family $f$, put $\omega_R=|B_R|/V$ and
\[
Y_f=\sum_{i\in f}m_i\bigl(\one_{B_R}(X_i)-\omega_R\bigr),\qquad
X_f=\sum_{i\in f}m_i\one_{B_R}(X_i)\bigl(P^B_{h^2}\delta_{X_i}-|B_R|^{-1}\dd x\bigr),
\]
where $P^B$ is Neumann heat flow. Uniform counting intensity, independence of marks and locations, and heat invariance center both variables, including for fiber families. Bounded multiplicity gives, for $\varpi\ge2$,
\[
\E|Y_f|^{\varpi}\le C_\varpi R^d,\qquad
\E\|X_f\|_{H^{-1}(B_R)}^{\varpi}\le C_\varpi R^dA^{\varpi},
\quad A=\begin{cases}h^{1-d/2},&d>2,\\ (1+\log(R/h))^{1/2},&d=2.\end{cases}
\]
Indeed, the squared mean-zero Neumann norm of a smoothed atom equals $\int_{2h^2}^\infty\bigl(K_t^B(a,a)-|B_R|^{-1}\bigr)\dd t$. The diagonal bound $Ct^{-d/2}$ for $t\le R^2$ follows by dilation
from the Gaussian upper bound for the Neumann heat kernel on the unit ball
\cite{ChoulliKayserOuhabaz}. On that ball the volumes of intersections
with balls of radius at most one are comparable to the Euclidean volumes.
Bisection at times comparable to $R^2$ and the rescaled Neumann gap give
the centered bound $CR^{-d}e^{-ct/R^2}$ for $t\ge R^2$. Integrating gives
the stated $A$. For $2\varpi>2$ apply Rosenthal's scalar inequality~\cite{Rosenthal} to the
first sum and the Hilbert-space moment inequality~\cite[Corollary~2]{Pinelis}
to the second. The Hilbert space is $2$-smooth, and independence makes
the conditional variance bound the deterministic sum of second moments.
At $2\varpi=2$ the centered independent summands are
orthogonal in $L^2$. Thus for each fixed $\varpi\ge1$,
\[
\begin{aligned}
\Bigl\|\sum_fY_f\Bigr\|_{2\varpi}&\le C_\varpi\bigl((NR^d)^{1/2}+(NR^d)^{1/(2\varpi)}\bigr),\\
\Bigl\|\sum_fX_f\Bigr\|_{L^{2\varpi}(H^{-1})}&\le C_\varpi A\bigl((NR^d)^{1/2}+(NR^d)^{1/(2\varpi)}\bigr).
\end{aligned}
\]
The additional sites change these norms by at most $C\log N$ and $CA\log N$, respectively; all jitters change them by at most $CN^{-3}$ and $CAN^{-3}$. These bounds are deterministic and uniform in the choices. The complete total mass is its mean plus $O(\sqrt N\log N)$ with arbitrarily high polynomial probability, by exponential concentration. Its mean is the number of complete labels, and after adding tags and jitters $S$ is comparable to $N$. Thus
\[
\|\kappa-1\|_{2\varpi}\le C_\varpi\Bigl((NR^d)^{-1/2}+\frac{\log N}{NR^d}\Bigr)
\]
on the total-mass event, with the left side understood as the uniform envelope over the allowed additions and jitters. Since $NR^d\ge ch^{-d\delta}$, arbitrarily high moments and a polynomial union bound ensure $1/2\le\kappa\le2$ on all chosen balls with failure $O(h^K)$.

\emph{Step 2: discrepancy.} Neumann heat smearing costs at most $2dh^2$ per unit mass: differentiation of the squared distance to the initial point gives $2d$ minus a nonnegative boundary term, by convexity of the ball. If $u$ is the smeared density, solve $-\Delta\phi=u-\kappa$ with Neumann boundary condition. The path $\rho_t=\kappa+\mathsf p(t)(u-\kappa)$, $j_t=\mathsf p'(t)\nabla\phi$, with $\mathsf p(t)=1-(1-t)^2$, has action at most $4\kappa^{-1}\|u-\kappa\|_{H^{-1}}^2$. The triangle inequality and the preceding moments therefore yield on the density event
\[
\|\mathrm{Dis}(R)\|_{\varpi}\le C_\varpi\bigl(h^2+h^dA^2+h^dR^{2-d}\bigr)\le C_\varpi h^2(1+|\log h|).
\]
The tag contributions are absorbed since $\log^2N/(NR^d)=o(1)$. The analogous global estimate is
\[
\|W_2^2(\nu,\vol)\|_{\varpi}\le C_\varpi h^2(1+|\log h|).
\]
For this use the compact-manifold heat kernel and spectral gap; the smearing cost is $O(h^2)$ by applying the heat semigroup to a smooth uniform majorant of $d_g(a,\cdot)^2$ equal to it near $a$, constant outside a fixed normal neighborhood, and with uniformly bounded Laplacian. Arbitrarily high moments and Markov's inequality now give, simultaneously on the prescribed polynomial family,
\begin{equation}\label{eq:cov-good}
\mathrm{Dis}(R)\le h^{2-\delta/2},\qquad W_2^2(\nu,\vol)\le h^{2-\delta/2},
\end{equation}
with failure $O(h^K)$. The event is constructed from the complete families and is uniform over all allowed additions and jitters.

\emph{Step 3: contact estimate.} For a dual-active pair $(x,y)$ with either endpoint in $B_{3R/4}$, let $\ell=d_g(x,y)$ and take $s=c\min\{\ell,R\}\le\ell/8$. Move distance $s$ from the interior endpoint toward the other along a minimizing geodesic. A ball of radius $s/16$ about the resulting point lies in $B_R$. If a source in that ball were paired to a target within $s/16$ of it, the swapped squared cost would be strictly smaller than the original cost, contradicting two-cycle monotonicity. This argument also applies to active ties, by the dual inequalities. The source marginal is volume, so
\begin{equation}\label{eq:cov-contact}
\mathsf e(R)\ge cR^{-d}\min\{\ell,R\}^{d+2}.
\end{equation}
In particular, if $\mathsf e(R)/R^2$ is small, every such pair has length at most $CR(\mathsf e(R)/R^2)^{1/(d+2)}$.

\emph{Step 4: localization.} Set $\bar R=R/8$ and let $\Pi_*$ be the
restriction to pairs with either endpoint in $B_{6\bar R}$.
By \eqref{eq:cov-contact}, for $\mathsf e(R)/R^2$ small both endpoints
are in a strictly smaller ball than $B_{7\bar R}$, and the Euclidean
reach is at most $\bar R\varrho$ with
$\varrho\le C(\mathsf e(R)/R^2)^{1/(d+2)}$. The restricted marginals
$\mu_*,\nu_*$ agree with the original ones in $B_{6\bar R}$ and
$\mu_*\le\dd x$. The restriction is optimal for the manifold cost
between its own marginals, by splicing. The metric comparison
$d_g(x,y)^2=(1+O(R^2))|x-y|^2$ holds on $B_{7\bar R}^2$.
The straight segment gives the upper bound. For the lower bound a
minimizing geodesic stays in $B_{4R}$, since otherwise its length
would exceed the straight-segment upper bound. Comparing to a
Euclidean optimizer with the same supported marginals gives
\[
 \int |x-y|^2\,\dd\Pi_*\le W_2^2(\mu_*,\nu_*)+\mathcal R,
 \qquad \mathcal R=CR^{d+2}\mathsf e(R).
\]
Here and in Step~5, $W_2$ for the restricted marginals uses the Euclidean
distance.

\emph{Step 5: harmonic approximation for the atomic target.}
Write $X_t=(1-t)x+ty$ and let $(\rho,j)$ be the spacetime density and flux
obtained by pushing forward $\dd t\,\dd\Pi_*$ and
$(y-x)\,\dd t\,\dd\Pi_*$ by $(t,X_t)$. Write $\mathcal A(\rho,j)$ for
$\int|\dd j/\dd\rho|^2\dd\rho$. By the Benamou--Brenier formula
(cf. \cite[Lemma~1.12]{OPR}), every global competitor with endpoints
$\mu_*,\nu_*$ has action at least $W_2^2(\mu_*,\nu_*)$.
Together with Jensen's inequality for the interpolation this gives
\begin{equation}\label{eq:cov-atomic-global}
 \mathcal A(\rho,j)\le \int|y-x|^2\,\dd\Pi_*
 \le \mathcal A(\widetilde\rho,\widetilde j)+\mathcal R
\end{equation}
for any such competitor, including $(\rho,j)$.

For every radius $r'\in(3\bar R,4\bar R)$ outside the finitely many
target-atom radii, define the signed measure $f_{r'}$ on
$[0,1]\times\partial B_{r'}$ by integrating over $\Pi_*$ the exit
point masses minus the entry point masses of the affine paths.
There are at most two crossings per path. Integrating the derivative of
$\zeta(t,X_t)$ along the part inside the ball gives, for smooth $\zeta$,
\[
 \int_{[0,1]\times B_{r'}} (\partial_t\zeta\,\dd\rho+\nabla\zeta\cdot\dd j)
 =\int_{B_{r'}}\zeta(1)\,\dd\nu_*-
   \int_{B_{r'}}\zeta(0)\,\dd\mu_*+\int\zeta\,\dd f_{r'}.
\]
The source marginal does not charge the sphere. The interpolation
assigns it zero spacetime mass, since nonstationary segments spend
zero time there and stationary segments there start on the sphere.
The exterior restriction has the opposite trace. Extend any local
competitor for this identity by adding that exterior restriction.
The boundary terms cancel and the endpoints sum to the full marginals.
Action is subadditive under addition of density-flux pairs, and the
original action splits into its interior and exterior parts.
Applying \eqref{eq:cov-atomic-global} and subtracting the exterior action gives
\begin{equation}\label{eq:cov-atomic-local}
 \mathcal A_{B_{r'}}(\rho,j)
 \le \mathcal A(\widetilde\rho_{\rm in},\widetilde j_{\rm in})+\mathcal R.
\end{equation}

The estimates through (5.4) in the proof of \cite[Theorem~1.13]{OPR}
use finite marginals, the trajectory reach, and the small energy and
Wasserstein discrepancy. Their competitor has the original restricted
endpoints, including the atomic endpoint. Its radius is selected by
averaging, so \eqref{eq:cov-atomic-local} applies there and gives (5.5).
At scale $\bar R$, the dimensionless energy is at most
$CR^{-2}\mathsf e(R)$ and the dimensionless discrepancy is at most
$CR^{-2}\mathrm{Dis}(3R/4)$, since the first marginal is exactly volume
there and the two restricted marginals are the data in the definition
of the discrepancy. Also $\mu_*(B_{7\bar R})\le |B_{7\bar R}|$.
These bounds check the assumptions for (1.41)--(1.42), with action
defect $\bar R^{-(d+2)}\mathcal R$ and $M=\varrho$.

The passage to velocities along the segments uses the same defect.
Indeed, writing $v=\dd j/\dd\rho$, the integrated conditional variance
of $y-x$ given $(t,X_t)$ is
$\int |y-x|^2\dd\Pi_*-\mathcal A(\rho,j)\le\mathcal R$ by
\eqref{eq:cov-atomic-global} with the original pair.
For paths with an endpoint in $B_{\bar R}$ every $X_t$ is in
$B_{2\bar R}$. Over all paths at positions in $B_{2\bar R}$,
orthogonal decomposition into the conditional mean and the variance
bounds their integrated squared error from $\nabla\Phi(X_t)$ by the
Eulerian error on $B_{2\bar R}$ plus $\mathcal R$. Thus (1.41) gives
\[
\int_{\mathrm{cross}_{\bar R}}\!\int_0^1
 |y-x-\nabla\Phi(X_t)|^2\,\dd t\,\dd\Pi_*
\le CR^d\bigl[(\tau+\varrho/\tau+R^2)\mathsf e(R)
                   +C_\tau\mathrm{Dis}(3R/4)\bigr],
\]
where $\mathrm{cross}_{\bar R}$ is the set of pairs with an endpoint
in $B_{\bar R}$ and $\Phi$ solves the constant-Laplacian Neumann
problem (1.40) of \cite{OPR}. By (1.42),
$\sup_{B_{2\bar R}}|\nabla\Phi|^2\le
C(\mathsf e(R)+\mathrm{Dis}(3R/4))$ with $C$ independent of $\tau$.
For $\theta\le1/8$, the paths from $B_{\theta R}$ have total source mass
$|B_{\theta R}|$, and they are unchanged by the restriction. Using
metric comparability in their squared cost gives
\begin{equation}\label{eq:cov-iteration}
\mathsf e(\theta R)\le
\bigl[C+C\theta^{-d}(\tau+\varrho/\tau+R^2)\bigr]\mathsf e(R)
+C\theta^{-d}(1+C_\tau)\mathrm{Dis}(3R/4).
\end{equation}

\emph{Step 6: iteration.} Choose a universal $C_0>C$ and then $\theta\le1/8$ such that $\log(2C_0+2)/|\log\theta|<\delta/2$. Choose $\tau$ small relative to $\theta^d$, then a fixed initial $R_0$ with $R_0^2$ small relative to $\theta^d$. Let $R_j=R_0\theta^j$ and stop at the last $R_J\ge h^{1-\delta}$. Choose a deterministic maximal geodesic net of mesh $ch^{1-\delta}$, with $c$ small; it has polynomial cardinality and every source belongs to the final $B_{3R_J/4}$ of a net center. Include all balls of radii $R_j$ and $3R_j/4$ in the good event. The global bound gives $\mathsf e(R_0)\le R_0^{-d}h^{2-\delta/2}$. Induction in \eqref{eq:cov-iteration} yields
\[
\mathsf e(R_j)\le C_{\theta,R_0}(2C_0+2)^jh^{2-\delta/2}\le C_{\theta,R_0}h^{2-\delta}.
\]
At every step this implies $(\mathsf e(R_j)+\mathrm{Dis}(3R_j/4))/R_j^2\le Ch^\delta$, ensuring all OPR smallness conditions and making $\varrho$ small enough to absorb its contribution into $C_0$. Since $R_J<\theta^{-1}h^{1-\delta}$, \eqref{eq:cov-contact} gives $H\le Ch^{1-\delta}\le h^{1-\varepsilon}$ for small $h$. The union over the prescribed $O(N)$ stages, centers and scales is polynomial. A zero tag is simply omitted. This completes the proof.
\end{proof}

\subsection{Graph Green convergence}\label{sec:cov-green}

For a deterministic Laguerre diagram satisfying the following two hypotheses, the graph of \cref{def:cov-graph} has heat kernel and Green function converging, after the normalization of \cref{rem:cov-convention}, to those of the continuum with generator $\frac12\Delta$.

\begin{hypothesis}[Short reach and minimum speed]\label{hyp:cov-diagram}
Let $D$, $\{C_i\}$, $H$, $a_{ij}$, $b_i$, $B$ be as in \cref{sec:cov-graph}. For fixed $0<\varepsilon<1$ and $\beta>0$,
\[
H\le H_0:=h^{1-\varepsilon}\qquad\text{and}\qquad b_i\ge h^\beta\ \text{ for all }i .
\]
Here $\beta$ is the minimum-speed exponent and is unrelated to the total graph speed $B$.
\end{hypothesis}

\begin{hypothesis}[Independent tags]\label{hyp:cov-tags}
The number of sites is $O(h^{-d})$. Two tagged sites $i,j$ are independent uniform points of $D$, and the pair of their positive marks $(s_i,s_j)$ is independent of the pair of positions $(y_i,y_j)$ and satisfies $\E(s_i^{-1/2}s_j^{-1/2})<\infty$. Moreover $b_i\ge ch^ds_i$ and $b_j\ge ch^ds_j$. The diagram may depend on the tags. A good event is given on which \cref{hyp:cov-diagram} holds.
\end{hypothesis}

\begin{proposition}[Conditional graph Green convergence]\label{prop:cov-green}
Fix $0<\varepsilon<1$ and $\beta>0$. There are $\alpha>0$, depending only on $D$, $d$, $\varepsilon$ and $\beta$, and a function $\omega(h)\to0$ as $h\downarrow0$, depending only on the same data, such that for every diagram satisfying \cref{hyp:cov-diagram},
\[
\sup_{d(y_i,y_j)\ge h^\alpha}\bigl|G^p_{ij}-G_D(y_i,y_j)\bigr|\le\omega(h),
\]
where $G_D$ is normalized by \eqref{eq:cov-green-norm}; that is, the convergence is uniform over all diagrams satisfying the hypotheses. Moreover, under \cref{hyp:cov-tags}, and when $\varepsilon<2/(d+2)$, the averaged centered graph heat integral over an initial interval $[0,\tau]$, $\tau\to0$ as in the proof, tends to zero, on the good event.
\end{proposition}

The hypotheses are stated in \cref{hyp:cov-diagram,hyp:cov-tags}; the short-reach hypothesis is supplied by \cref{prop:cov-reach} and the minimum-speed hypothesis by the tag averaging of \cref{sec:cov-proof}. The graph Davies estimate of~\cite{BHY} and continuum heat-kernel estimates are used. The constants depend only on the fixed manifold, the dimension and the indicated exponents, uniformly over all diagrams satisfying the hypotheses. Control of the complement of the good event is a separate obligation, treated in \cref{sec:cov-proof}.

The proof is organized in six steps.

\begin{proof}
\phantomsection\label{step:cov-green-speed-and-cuts}
\emph{Step 1: speed, cuts and Faber--Krahn inequality.} With $Q_i=-\log_xy_i$, one has $\diver Q_i=d+O(H^2)$ and, on $F_{ij}$,
\[
Q_i\cdot n_{ij}=\frac{\ell_{ij}}2+\frac{w_i-w_j}{2\ell_{ij}},\qquad|w_i-w_j|\le2H\ell_{ij}.
\]
Cellwise divergence gives
\begin{equation}\label{eq:cov-speed}
v_i+\eta_i=\vartheta_i+\frac{(Aw)_i}{2d},\qquad|\eta_i|\le CH^2v_i,\qquad B=2V+O(H^2).
\end{equation}
Therefore, for the cellwise lift of $f$,
\begin{equation}\label{eq:cov-variation}
\Bigl|\sum_i(b_i-2v_i)f_i\Bigr|\le CH\sum_{i<j}|F_{ij}||f_i-f_j|+CH^2\|f\|_{1,b},\qquad|Df|(D)\le C\cE(f)^{1/2}.
\end{equation}
The second inequality follows from Cauchy--Schwarz and $\sum_{i<j}\int_{F_{ij}}\ell_{ij}=O(1)$, which follows from \eqref{eq:cov-speed}. For $b(S)\le B/2$, choose the smaller-volume side $U\in\{S,S^c\}$. Then $b(U)\ge b(S)$ and \eqref{eq:cov-variation} applied to its indicator gives $b(S)\le3v(U)+CH\Per(U)$. Relative isoperimetry yields
\[
\Per(S)\ge c\min\{b(S)^{(d-1)/d},\,b(S)/H\}.
\]
Apply the coarea formula to $f^2$ and Cauchy--Schwarz, using $|F_{ij}|^2/a_{ij}\le\int_{F_{ij}}\ell_{ij}$ and $\sum_{i<j}\int_{F_{ij}}\ell_{ij}(f_i^2+f_j^2)\le C\sum_ib_if_i^2$. This gives
\begin{equation}\label{eq:cov-fk}
\cE(f)\ge c\min\{s^{-2/d},H^{-2}\}\|f\|_{2,b}^2\qquad\text{if }b(\operatorname{supp}f)\le s\le B/2.
\end{equation}
Median truncation gives a uniform spectral gap. For a heat row $u=P_t(i,\cdot)$, the quantity $z=\|u\|_{2,b}^2$ obeys $z'=-2\cE(u)$. Truncating at $z/4$ and applying \eqref{eq:cov-fk} yields $z'\le-cz\min\{z^{2/d},H_0^{-2}\}$ whenever $z\ge8/B$. Since $z(0)=b_i^{-1}\le h^{-\beta}$, there is $\tau_0=CH_0^2\log(1/h)$ such that for $t\ge\tau_0$,
\begin{equation}\label{eq:cov-ultra}
P_t(i,j)\le C(1+t^{-d/2}),\qquad\cE(P_t(i,\cdot))^{1/2}\le C(1+t^{-1/2-d/4}).
\end{equation}
The energy bound follows by spectral calculus applied between $t/2$ and $t$, after enlarging the constant in $\tau_0$ so that the row bound is available at $t/2$. The gap gives exponential convergence to $1/B$ after time one.

\phantomsection\label{step:cov-green-intrinsic-distance}
\emph{Step 2: intrinsic distance and weak consistency.} If $i,j$ share a face, $d(y_i,y_j)\le2H$. Moreover $\ell_{ij}\ge c\,d(y_i,y_j)$ uniformly on the short-contact region, so
\[
\sum_ja_{ij}d(y_i,y_j)^2\le C\vartheta_i\le Cb_i.
\]
Thus a fixed small multiple of site distance is intrinsic for $(a,b)$,
with jump size at most $CH_0$. By \cite[Theorem~1.1]{BHY}, the $L^2(b)$
operator norm of the heat semigroup between sets at intrinsic distance
$r'$ is at most $e^{-\zeta_s(t,r')}$, where $s$ is the jump size.
The bottom of the spectrum is zero. Since
$\zeta_s(t,r')=s^{-2}\int_0^{sr'}\operatorname{arsinh}(v/t)\,\dd v
\ge c(r')^2/(t+sr')$, testing on the two point masses of unit $b$-mass gives
\begin{equation}\label{eq:cov-davies}
P_t(i,j)\le(b_ib_j)^{-1/2}\exp\Bigl[-\frac{c\,d(y_i,y_j)^2}{t+H_0\,d(y_i,y_j)}\Bigr].
\end{equation}

For smooth $\phi$, set $\phi_i=\phi(y_i)$.
In $T_xD$ on a face, take the difference of the linearizations of
$\phi\circ\exp_x$ at $\log_x y_i$ and $\log_x y_j$.
The gradient of the Taylor remainder is bounded by $CH\|\phi\|_{C^2}$
on the segment between these two vectors, so their remainder difference
is $O(H\ell_{ij}\|\phi\|_{C^2})$. Consequently
$(\phi_j-\phi_i)/\ell_{ij}=\partial_{n_i}\phi+O(H\|\phi\|_{C^2})$.
Pair with $f_i-f_j$, sum over faces, and apply cellwise divergence.
The leading term is $\sum_i f_i\int_{C_i}\Delta\phi$ and the error is
at most $CH\|\phi\|_{C^2}\cE(f)^{1/2}$ by \eqref{eq:cov-variation}.
Sampling $\Delta\phi$ at the sites costs $CH\|\phi\|_{C^3}\|f\|_{1,b}$.
Apply the speed estimate in \eqref{eq:cov-variation} to
$f_i\Delta\phi(y_i)$ to replace $v_i$ by $b_i/2$. In the face variation
of this product, the difference of the smooth factors contributes at
most $C\|\phi\|_{C^3}\sum_i\vartheta_i|f_i|$, since site distance on
an edge is bounded by $C\ell_{ij}(x)$ at each face point.
We obtain
\begin{equation}\label{eq:cov-flux}
\bigl|\langle f,\mathcal L\phi-\tfrac12\Delta\phi\rangle_b\bigr|
\le CH\|\phi\|_{C^3}\bigl(\cE(f)^{1/2}+\|f\|_{1,b}\bigr),
\end{equation}
where $\Delta\phi$ in the pairing is sampled at the sites.

\phantomsection\label{step:cov-green-heat-estimate}
\emph{Step 3: weak Duhamel and smoothing.} Put
\[
\sigma_0=1-\varepsilon,\quad\mu=\tfrac12+\tfrac d4,\quad s_0=\frac{\sigma_0}{4(\mu+1)},\quad\eta=h^{s_0},\quad T=C_T\log(1/h),
\]
and fix an integer $k_0>d+6$. Since $\eta\gg\tau_0$, \eqref{eq:cov-davies} at radius $\eta^{1/3}$, including the polynomial factor $h^{-\beta}$ and summing over sites, shows that the expected distance from the initial site at time $\eta$ is $O(\eta^{1/3})$. For $t\ge\eta$, compare $P_t\phi(i)$ and $(e^{t\Delta/2}\phi)(y_i)$ by differentiating
\[
u\longmapsto\sum_jb_jP_u(i,j)\,(e^{(t-u)\Delta/2}\phi)(y_j),\qquad\eta\le u\le t.
\]
Use \eqref{eq:cov-flux}, \eqref{eq:cov-ultra}, $\|P_u(i,\cdot)\|_{1,b}=1$, and uniform $C^3$ bounds on continuum heat applied to a $C^{k_0}$ function. The missing initial interval costs $O(\eta^{1/3})$ by the preceding distance estimate and continuum heat continuity. Thus, uniformly for $\eta\le t\le T$,
\begin{equation}\label{eq:cov-duhamel}
\bigl|P_t\phi(i)-(e^{t\Delta/2}\phi)(y_i)\bigr|\le Ch^{s_0/3}\|\phi\|_{C^{k_0}}.
\end{equation}
Indeed $H\int_\eta^T(1+u^{-\mu})\,\dd u\le Ch^{s_0/3}$ with the above choice of $s_0$.

Let $F_i$ be the cellwise lift of $P_{t/2}(i,\cdot)$ and set
\[
m_*=d+k_0,\qquad\kappa_1=\frac{s_0}{12m_*},\qquad\xi=h^{\kappa_1},\qquad\varsigma=\mu+\frac d2.
\]
For $4\eta\le t\le T$, apply \eqref{eq:cov-duhamel} at time $t/2$
to $\psi=K_{\xi^2}(x,\cdot)$, with
$\|\psi\|_{C^{k_0}}\le C\xi^{-m_*}$.
In the speed estimate \eqref{eq:cov-variation} for $F_i\psi$, the
variation from $F_i$ costs at most $C\|\psi\|_\infty\cE(F_i)^{1/2}$.
The variation from $\psi$ costs at most
$C\|\psi\|_{C^1}\|F_i\|_{1,b}$ because
$\sum_j |F_{ij}|d(y_i,y_j)\le C\vartheta_i$,
where $F_{ij}$ denotes the face as above. Sampling $\psi$ within each
cell costs at most $CH\|\psi\|_{C^1}\|F_i\|_{1,b}$.
Using \eqref{eq:cov-ultra}, we obtain
\begin{equation}\label{eq:cov-smooth}
\bigl\|2e^{\xi^2\Delta}F_i-K_{t/4+\xi^2}(\cdot,y_i)\bigr\|_\infty
\le C\xi^{-m_*}\bigl[h^{s_0/3}+H(1+t^{-\mu})\bigr].
\end{equation}
Put $D_i=2F_i$ and $k_i=K_{t/4}(y_i,\cdot)$, and write
$S_\xi=e^{\xi^2\Delta}$. By the graph semigroup property,
$P_t(i,j)=\sum_\ell b_\ell F_i(\ell)F_j(\ell)$.
Apply \eqref{eq:cov-variation} to the product. Its energy norm is bounded
by $\|F_i\|_\infty\cE(F_j)^{1/2}+\|F_j\|_\infty\cE(F_i)^{1/2}$,
and its $L^1(b)$ norm is bounded by $\|F_i\|_\infty$.
By \eqref{eq:cov-ultra} the difference from $\tfrac12\int_D D_iD_j$
is at most $CH(1+t^{-\varsigma})$.

For $F\in BV(D)$ we use
$\|(e^{u\Delta}-I)F\|_1\le C\sqrt u\,|DF|(D)$ for $0<u\le1$.
Indeed, test against a bounded smooth function and integrate the
heat equation in time, moving one derivative onto $DF$.
The estimate $\|\nabla e^{v\Delta}\phi\|_\infty\le
Cv^{-1/2}\|\phi\|_\infty$ gives the bound by duality.
By \eqref{eq:cov-variation}, $|DD_i|(D)\le C(1+t^{-\mu})$.
Replacing both factors in the volume overlap by their heat smoothings
costs $C\xi(1+t^{-\varsigma})$ by the supremum bounds and heat contraction.
The smoothed $D_i$ have $L^1$ norm at most two, and the smoothed $k_i$ have
mass one. Hence replacing both smoothed factors by $S_\xi k_i,S_\xi k_j$
costs at most a constant times the sup error in \eqref{eq:cov-smooth}.
Their half-overlap is $\tfrac12K_{t/2+2\xi^2}(y_i,y_j)$.
The heat time derivative controls removal of the extra time at cost
$C\xi^2(1+t^{-1-d/2})$.

Since $\varsigma\ge 1+d/2$, $\mu\le\varsigma$, and
\[
 s_0/3-m_*\kappa_1=s_0/4>\kappa_1,\qquad
 \sigma_0-m_*\kappa_1=\sigma_0-s_0/12>\kappa_1 ,
\]
the four errors give the uniform pointwise estimate
\begin{equation}\label{eq:cov-heat}
\bigl|P_t(i,j)-\tfrac12K_{t/2}(y_i,y_j)\bigr|
\le Ch^{\kappa_1}(1+t^{-\varsigma}),\qquad4\eta\le t\le T .
\end{equation}
The factor $1/2$ reflects the weak limit of the graph speed, twice volume.

\phantomsection\label{step:cov-green-integration}
\emph{Step 4: centering and Green integration.} Set
\[
\gamma_0=\frac{\kappa_1}{4(\varsigma+1)},\qquad\tau=h^{\gamma_0},\qquad\alpha=\gamma_0/4.
\]
Then $\tau\gg\eta$, $h^{\kappa_1}\tau^{-\varsigma}T\to0$, and $\alpha<\sigma_0$. Choose $C_T$ large enough that both centered graph and continuum tails after $T$ tend uniformly to zero by their spectral gaps. Integrating \eqref{eq:cov-heat} over $[\tau,T]$ gives convergence of the centered heat integrals, since $B^{-1}-(2V)^{-1}=O(H^2)$. For $d(y_i,y_j)\ge h^\alpha$, \eqref{eq:cov-davies} and the continuum Gaussian bound give superpolynomially small \emph{uncentered} off-diagonal integrals over $[0,\tau]$: both $h^{2\alpha}/\tau$ and $h^\alpha/H_0$ diverge as powers of $h^{-1}$. The two centered small-time constants contribute separately $\tau/B=O(\tau)$ and $\tau/(2V)=O(\tau)$. Finally,
\[
\int_0^\infty\Bigl(\tfrac12K_{t/2}(x,y)-\tfrac1{2V}\Bigr)\dd t=G_D(x,y).
\]
This proves the assertion with $b/B$ in place of $p$.

\phantomsection\label{step:cov-green-volume-centering}
\emph{Step 5: from $b/B$ to $p$.} By \eqref{eq:cov-speed},
\[
p-\frac bB=\frac{Aw}{2dB}+r,\qquad
r_i=\frac{(B-2V)v_i}{VB}-\frac{\eta_i}{B},\qquad
\sum_ir_i=0,\quad |r_i|\le CH^2b_i .
\]
The envelope $u(x)=\min_i\{d(x,y_i)^2-w_i\}$ is $2H$-Lipschitz, and $|u(y_i)+w_i|\le2H^2$; hence $\osc(w)\le CH$. Applying the graph inverse to $Aw$ produces a potential of oscillation $O(H)$. The potential of $r$ is $O(H^2)$ by Markov contraction on bounded functions up to time one and uniform mixing thereafter. Consequently replacing $b/B$ by $p$ changes every Green pairing by $O(H)$, which proves the first assertion of the proposition.

\phantomsection\label{step:cov-green-early-times}
\emph{Step 6: early times with independent tags.} Under \cref{hyp:cov-tags}, assume the reach and minimum-speed hypotheses on the good event. The bounds below apply with the good-event indicator and do not require conditional independence of the diagram and the tags. On $[0,\tau_0]$, split at $R=CH_0\log(1/h)$. Outside $R$, \eqref{eq:cov-davies} and the minimum-speed bound give an arbitrarily high power of $h$ by taking $C$ large. Inside $R$, $P_t(i,j)\le(b_ib_j)^{-1/2}\le Ch^{-d}(s_is_j)^{-1/2}$; the independent-position probability is $O(R^d)$. The near contribution is therefore
\[
C\tau_0h^{-d}R^d=O\bigl(h^{2-(d+2)\varepsilon}\log(1/h)^{d+1}\bigr)=o(1)
\qquad\text{when }\varepsilon<\tfrac2{d+2}.
\]
For $\tau_0\le t\le\tau$, split at $R_t=C\sqrt{t\log(1/h)}$. Since $t\ge CH_0^2\log(1/h)$, the exterior is again arbitrarily small by \eqref{eq:cov-davies}, while the interior has expectation at most $Ct^{-d/2}R_t^d\le C\log(1/h)^{d/2}$ by \eqref{eq:cov-ultra} and independent uniform positions. Integration gives $O(\tau\log(1/h)^{d/2})=o(1)$. The graph centering contributes $O(\tau)$, as does the continuum centering. This proves the claimed averaged early-time assertion on the good event.
\end{proof}

\begin{lemma}[Pointwise heat estimate]\label{lem:cov-heat}
Under \cref{hyp:cov-diagram}, let \(\sigma_0=1-\varepsilon\),
\(\mu=\tfrac12+\tfrac d4\), \(s_0=\sigma_0/[4(\mu+1)]\),
\(\varsigma=\tfrac12+\tfrac{3d}4\), and
\(\kappa_1=s_0/[12(d+k_0)]\) for the fixed integer \(k_0>d+6\)
in \hyperref[step:cov-green-heat-estimate]{Step~3} of the proof of \cref{prop:cov-green}. For every fixed \(C_T>0\),
\eqref{eq:cov-heat} holds uniformly for all entries, including \(i=j\),
on \(4h^{s_0}\le t\le C_T\log(1/h)\).
\end{lemma}
\begin{proof}
The overlap estimate in \hyperref[step:cov-green-heat-estimate]{Step~3} of the proof of \cref{prop:cov-green} bounds the
product of two heat rows by their smooth continuum overlap with the
stated error. Its row estimates and product bound apply also when
the two rows coincide, so \eqref{eq:cov-heat} gives the assertion.
\end{proof}

% End proofs/cover_graphs

% Begin proofs/quadratic
\clearpage
\section{Quadratic matching on cubic tori}\label{proof:quadratic}
Quadratic torus reference used for the comparison with curved manifolds.

\begingroup
\markright{Appendix~\thesection\quad Quadratic matching on cubic tori}
\renewcommand{\theequation}{\thesubsection.\arabic{equation}}
\renewcommand{\theHsubsection}{proof.quadratic.\arabic{subsection}}
\renewcommand{\theHequation}{\theHsubsection.\arabic{equation}}
\renewcommand{\theHtheorem}{\theHsubsection.\arabic{theorem}}
\appendixsubsectionstatements

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Statement and proof strategy}\label{proof:quadratic-s1}
Write $T=\mathbb R^d/\mathbb Z^d$ and $d_T$ for its geodesic distance. Let $X_1,\dots,X_N,Y_1,\dots,Y_N$ be independent and uniform on $T$. Set
\[
 h_N=\mathbb E\left[\frac1N\min_{\pi\in S_N}\sum_{i=1}^N d_T(X_i,Y_{\pi(i)})^2\right],
 \qquad \beta_N=N^{2/d}h_N .
\]
The thermodynamic constant is denoted by $e_d=\lim_{N\to\infty}\beta_N$.
The zeta function $Z_d(s)$ is the meromorphic continuation of
$\sum_{k\in\mathbb Z^d\setminus\{0\}} |k|^{-2s}$, initially defined for
$\operatorname{Re}s>d/2$.
\begin{theorem}\label{quadratic:thm:main}
For each fixed integer $d\ge3$, as $N\to\infty$ through the integers,
\begin{equation}
 \beta_N=e_d+\frac{Z_d(1)}{2\pi^2}N^{-(d-2)/d}
              +o\!\left(N^{-(d-2)/d}\right).
 \label{quadratic:eq:result}
\end{equation}
Equivalently, $h_N=e_d N^{-2/d}+Z_d(1)/(2\pi^2 N)+o(N^{-1})$.
\end{theorem}

Caracciolo, Lucibello, Parisi and Sicuro predicted this coefficient in their periodic model \cite{CLPS}. The multiscale constructions in \cite{AGGT} motivate tracking a current with prescribed divergence. Here that current describes the change in the optimal transport when two target masses vary. Its conductance across each facet of the optimal partition is determined by the area of the facet and the separation of its two generators. A periodic cover allows a two-sided comparison without introducing a boundary and leaves the microscopic bulk cost unspecified.

For a fixed rectangular torus $D_0$ and its two-sheeted quotient $B_0$, let $a_0$ be the nonzero deck translation and $G_{D_0}(x)$ the zero-mean Green function for $-\Delta$. If $F(LD_0)$ denotes the expected cost per volume at unit intensity, the direct quadratic comparison gives
\begin{equation}
 F(LD_0)-F(LB_0)=-2L^{2-d}G_{D_0}(a_0)+o(L^{2-d}).
 \label{quadratic:eq:central}
\end{equation}
Here $L^d|B_0|$ is an integer. The comparison starts with Xu's exact averaging identity \cite[Theorem 2]{Xu2026}. The following sections give the quadratic graph estimates for the two insertion laws. Section~\ref{quadratic:sec:finish} proves the fixed-count bulk limit and applies the cover transfer to obtain the expansion.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{A double-cover comparison by inserting weighted sites}\label{proof:quadratic-s2}
\label{quadratic:sec:cover}

Let $B$ be a rectangular flat torus of volume $n\geq2$, and let $D$ be
the rectangular double cover obtained by doubling one side of $B$.
Write $V=|D|=2n$, and let $a$ be the nonzero deck translation in $D$.
The intensity is one. Let $\mathcal C_D$ be the raw balanced cost
\eqref{eq:resp-C} with cost $d_D^2$, omitting zero-mass sites.
Let $F(D)$ be the expected bipartite matching cost per volume for
$V$ independent uniform sites of each color in $D$, and define $F(B)$
analogously. By \cref{thm:resp-xu,prop:resp-normalization},
$F(D)=V^{-1}\mathbb E\mathcal C_D(E_1,\ldots,E_V)$ for independent unit
exponential marks, independent of the sites.
The initial $n$ groups are independent copies of $((U,E),(U+a,E))$.
The cost multiplier in \cref{lem:resp-cover-cost} identifies their
expected cost per volume with $F(B)$. The final groups consist of
independent uniform sites with independent exponential marks.

For $k=0,\ldots,n-1$ let the background $\omega_k$ consist of $k$
independent groups and $n-1-k$ repeated groups. Write
$D_{z,s}\mathcal C(\omega)=\mathcal C_D(\omega+s\delta_z)
-\mathcal C_D(\omega)$, and set
\[
 J_k^{\mathrm i}=\mathbb E\,D_{U,S}D_{U',T}\mathcal C(\omega_k),
 \qquad
 J_k^{\mathrm r}=\mathbb E\,D_{U,E}D_{U+a,E}\mathcal C(\omega_k),
\]
where $U,U'$ are independent uniform sites, $S,T,E$ are independent
unit exponentials, and these variables are independent of $\omega_k$.
The degree-two case of \cref{prop:resp-replacement} gives
\begin{equation}
 F(D)-F(B)=\frac1V\sum_{k=0}^{n-1}(J_k^{\mathrm i}-J_k^{\mathrm r}).
 \label{quadratic:eq:cover-telescope}
\end{equation}

For the periodic Laguerre diagram use the doubled quadratic Laplacian
$A$ with conductances $|H|/\ell$ for a lifted facet $H$, where $\ell$ is
the lifted site separation. Contacts between two distinct labels
contribute additively over periodic orbits. Contacts between lifts of
the same label have zero voltage increment.

For positive masses every cell has interior and the periodic polyhedral
construction is locally finite. A positive-area triple facet would
require three collinear gradients of the lifted affine cost
differences (after subtracting $|x|^2$). The middle function could then
have no full-dimensional minimization region. The facet motion is
$(\dd w_i-\dd w_j)/(2\ell)$, so the cell-volume derivative is $A/2$.
The areas vary continuously, including at the creation of a facet
with zero area. These observations apply at exact deck symmetries and
give the volume derivative on periodic lifts without a short-contact
condition in the torus metric. The inverse of the volume derivative
$A/2$ on the zero-sum subspace is $2A^+$. With $\rho=M/V$,
$M=\sum_i m_i$ and $p_i=m_i/M=|C_i|/V$, \eqref{eq:resp-bilinear} gives
\begin{equation}
 \partial_{m_i}\partial_{m_j}\mathcal C_D
   =\frac{2}{\rho}
   (e_i-p)^{\mathsf T}A^+(e_j-p).
 \label{quadratic:eq:cover-hessian}
\end{equation}

For positive insertions $s,t$, denote the scalar on the right of
\eqref{quadratic:eq:cover-hessian} for their two site labels by
$H(\omega;z,z';s,t)$. An integrated version of
\eqref{quadratic:eq:cover-hessian} gives
\begin{align}
 J_k^{\mathrm i}
 &=\mathbb E H(\omega_k;U,U';S,T),\label{quadratic:eq:cover-independent}\\
 J_k^{\mathrm r}
 &=2\,\mathbb E H(\omega_k;U,U+a;S_*,T_*),
 \label{quadratic:eq:cover-repeated}
\end{align}
where $(S_*,T_*)$ has joint density
$\tfrac12 e^{-\max(s,t)}$ on $(0,\infty)^2$ and is independent of
the other variables. In \eqref{quadratic:eq:cover-independent} the variables
$S,T$ remain independent unit exponentials. These are the mass slice
and tag laws of \cref{prop:resp-slice,prop:resp-tags}. The Green-kernel
bounds below give the quantitative integrability estimates.
In \eqref{quadratic:eq:cover-independent} the two insertions are
exchangeable with all $2k$ independent background sites, including
their marks.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{The Green kernel of a periodic Laguerre graph}\label{proof:quadratic-s3}
\label{quadratic:sec:laguerre-heat}

Let $D=\mathbb R^d/\Lambda$ be a fixed rectangular flat torus of volume $v$,
where $d>2$.  Take distinct sites $x_i$ modulo $\Lambda$ and strictly positive
Laguerre cell volumes $v_i$, with $\sum_i v_i=v$.  In the periodic lift, take
the polytope $C_i$ assigned to a chosen lift of $x_i$.  Put
\[
 H=\max_i\sup_{z\in C_i}|z-x_i|.
\]
The site can lie outside its cell.  For each face of positive
$(d-1)$-measure between lifted cells, let $a_e$ be its area, let $b_e$ be
its centroid, let $\ell_e$ be the distance between the two generators and
let $n_e$ be the unit normal pointing from the cell of the first generator
towards that of the second.  Then $x_{j,\mathrm{lift}}-x_i=\ell_e n_e$
and $\ell_e\le 2H$.  Sums over $e$ count unoriented edge orbits once.
Sums over $e\sim i$ count face incidences.  This convention includes
parallel edges and both incidences of an edge to a periodic image of the
same site.  Zero-area faces contribute nothing.
Define the conductances, speed measure, energy and unnormalized positive
graph Laplacian by
\[
 c_e=\frac{a_e}{\ell_e},\qquad
 \theta_i=\frac{1}{2d}\sum_{e\sim i}a_e\ell_e,\qquad
 \mathcal E(f)=\sum_{e=ij}c_e(f_i-f_j)^2=f^\mathsf T A f .
\]
The Markov generator is $\mathcal L=-\mathrm{diag}(\theta)^{-1}A$.
Write $p_t(i,j)$ for the transition density relative to $\theta_j$,
$\theta_* = \min_i\theta_i$, and
\[
 \mathcal G(i,j)=\int_0^\infty [p_t(i,j)-v^{-1}]\,dt.
\]
For any two vectors $b,b'$ of zero (counting) sum,
$b^\mathsf T A^+b'=b^\mathsf T\mathcal G b'$.
Indeed $A\mathcal G=I-v^{-1}\theta\boldsymbol 1^\mathsf T$.
If the Hessian uses conductances $a_e/(2\ell_e)$, its inverse contributes
$2\mathcal G$ on these vectors.

\paragraph{Deterministic conclusion.}
Consider any sequence of such diagrams with
$H(1+\log (v/\theta_*))\to0$. If $x_i\to x$ and $x_j\to y$ with $x\ne y$,
then
\[
 \mathcal G(i,j)\longrightarrow G_D(x,y),
 \qquad G_D(x,y)=\int_0^\infty[p_t^D(x,y)-v^{-1}]\,dt ,
\]
where $p_t^D$ is the heat kernel for $\Delta$ and volume measure on $D$.
At every fixed $t>0$ we will also prove $p_t(i,j)-p_t^D(x_i,x_j)\to0$ uniformly over all site pairs, allowing coincident limits. The Green convergence is uniform over pairs with any fixed positive minimum
separation, in the sense that the difference from $G_D(x_i,x_j)$ tends to
zero. With $p_i=v_i/v$, the same conclusion holds for
$(e_i-p)^\mathsf T A^+(e_j-p)$.  Constants below may depend on $D$ and $d$.

\paragraph{Face identities and cut estimates.}
The divergence theorem on each lifted polytope gives
\[
 \sum_{e\sim i}a_e n_{i,e}=0,\qquad
 \sum_{e\sim i}a_e(b_e-x_i)\otimes n_{i,e}=v_i I .
\]
On pairing the two faces of an edge the second summand, with both
incidences, becomes $a_e\ell_e n_e\otimes n_e$.  In particular
$\sum_i\theta_i=v$.  Set
$B_i=\tfrac12\sum_{e\sim i}a_e\ell_e n_e\otimes n_e$.  The discrepancy
at each face between its contribution to $B_i$ and to $v_iI$ has magnitude
at most $2Ha_e$.  The discrepancy from its other incidence is its negative.
Thus for any scalar $f$, componentwise,
\begin{equation}
 \label{quadratic:eq:intrinsic-face-difference}
 \left|\sum_i f_i(B_i-v_iI)\right|
 +\left|\sum_i f_i(\theta_i-v_i)\right|
 \le C H\sum_{e=ij}a_e|f_i-f_j|,\qquad
 \sum_e a_e|f_i-f_j|\le (dv\mathcal E(f))^{1/2}.
\end{equation}
The trace of $B_i$ is $d\theta_i$.  For a node set $S$ write $P(S)$
for the sum of the areas of its boundary faces, and $w(S)=\sum_{i\in S}v_i$.
Then
$|w(S)-\theta(S)|\le C H P(S)$.
The relative isoperimetric inequality on the torus for the union of its cells
gives $P(S)\ge c\min(w(S),v-w(S))^{(d-1)/d}$.  If $\theta(S)\le v/2$,
either $CHP(S)\ge \theta(S)/2$, or both $w(S)$ and $v-w(S)$ are at least
$\theta(S)/2$. Consequently
\[
 P(S)\ge c\min\{\theta(S)^{(d-1)/d},\theta(S)/H\}.
\]
In particular the graph on positive cells is connected.  For $g$ supported
on a set of $\theta$-mass $s\le v/2$, weighted coarea applied to $g^2$
and Cauchy--Schwarz prove
\begin{align*}
 \min(s^{-1/d},H^{-1})\sum_i\theta_i g_i^2
 &\le C\sum_{e=ij} a_e |g_i^2-g_j^2|\\
 &\le C \mathcal E(g)^{1/2}
 \left(\sum_{e=ij}a_e\ell_e(|g_i|+|g_j|)^2\right)^{1/2}
 \le C \mathcal E(g)^{1/2}\|g\|_{2,\theta}.
\end{align*}
This yields $\mathcal E(g)\ge c\min(s^{-2/d},H^{-2})\|g\|_{2,\theta}^2$.
Applied to the positive and negative parts after subtracting a
$\theta$-median, it gives a spectral gap bounded below uniformly, since
$H$ is bounded by a constant of $D$ (the comparison with the generator's
own periodic images bounds its cell).

\paragraph{Heat bounds.}
Put $\tau=C H^2[1+\log(v/\theta_*)]$ with a sufficiently large constant.
For $u=p_t(i,\cdot)$, $z=\|u\|_{2,\theta}^2$ obeys
$z'=-2\mathcal E(u)$.  If $z\ge 8/v$, $(u-z/4)_+$ has support of
$\theta$-mass at most $4/z$ and squared norm at least $z/4$,
since $u^2\le 2(u-z/4)_+^2+(z/2)u$.
Thus $z'\le-cz\min(z^{2/d},H^{-2})$.  Starting with
$z(0)=1/\theta_i$, scalar integration and semigroup bisection yield
\[
 \sup_{i,j}p_t(i,j)\le C(1+t^{-d/2})\quad (t\ge 2\tau).
\]
For all $t$, $p_t(i,j)\le(\theta_i\theta_j)^{-1/2}$ by $L^2$ contraction.

Lift the walk with jump rates $c_e/\theta_i$ on each face incidence.
The first face identity makes each coordinate a martingale and the trace
of its bracket has deterministic rate $2d$. In particular, each coordinate
has bracket rate at most $2d$ and jumps bounded by $2H$. The exponential
martingale bound for bounded jumps implies, for $r>0$,
\[
 \mathbb P_i\{\sup_{s\le t}|X_s-X_0|\ge r\}
 \le 2d\exp[-c r^2/(t+Hr)].
\]
For example, the exponential compensator in any coordinate at parameter
$0<\lambda\le (2H)^{-1}$ is bounded by $C\lambda^2t$, by
$e^a-1-a\le Ca^2$ for $|a|\le1$. Optimizing $\lambda$ gives the display.
Periodic quotient distance is bounded by the lifted distance. In
$p_t(i,j)=\sum_k\theta_k p_{t/2}(i,k)p_{t/2}(j,k)$, at least one of
the two endpoint distances to $k$ is at least $r/2$ when
$r=\mathrm{dist}_D(x_i,x_j)$. Therefore, for $r>0$,
\begin{equation}
 \label{quadratic:eq:intrinsic-heat-offdiag}
 p_t(i,j)\le C e^{-c r^2/(t+Hr)}
 \begin{cases}
  \theta_*^{-1},&0<t<4\tau,\\
  1+t^{-d/2},&t\ge4\tau .
 \end{cases}
\end{equation}
If $\tau\to0$, the spectral gap and bisection at a fixed positive time
also give $|p_t(i,j)-v^{-1}|\le C e^{-ct}$ for $t\ge 2$.

\paragraph{Identification of the heat kernel.}
For a smooth periodic test function $\phi$, let $\phi_i=\phi(x_i)$.
Taylor expansion on each edge uses harmonicity of the site coordinates.
It yields $\theta_i(\mathcal L\phi)_i=B_i:D^2\phi(x_i)+
O(H\theta_i\|D^3\phi\|_\infty)$. Applying
\eqref{quadratic:eq:intrinsic-face-difference} to the components of
$f_iD^2\phi(x_i)$ and using $|x_{j,\mathrm{lift}}-x_i|=\ell_e$ yields
\[
 |\langle f,\mathcal L\phi-\Delta\phi\rangle_\theta|
 \le C H\left(\sqrt{\mathcal E(f)}\|D^2\phi\|_\infty
            +\|f\|_{1,\theta}\|D^3\phi\|_\infty\right).
\]
Also $|(\mathcal L\phi)_i|\le d\|D^2\phi\|_\infty$ for every $i$,
by the undifferentiated Taylor bound and the bracket trace.
For each $\varepsilon>0$, the heat estimate and the spectral theorem give
uniform $L^\infty$ and energy bounds for $p_s(i,\cdot)$ at
$s\in[\varepsilon,\varepsilon^{-1}]$, once $\tau<\varepsilon/8$.
Specifically $\mathcal E(p_s(i,\cdot))\le(C/s)\|p_{s/2}(i,\cdot)\|_{2,\theta}^2$.
Integrate the derivative of
$\langle p_s(i,\cdot), (P^D_{t-s}\phi)(x_\cdot)\rangle_\theta$
from $0$ to $t$. The absolute error on $[0,\varepsilon]$ is $O_\phi(\varepsilon)$,
and the consistency bound gives $O_{t,\phi,\varepsilon}(H)$ on
$[\varepsilon,t]$.  Hence each endpoint heat measure converges weakly to
the continuum heat measure at its limiting site at every fixed $t>0$.

For $f_i=p_t(i_0,i)$ extend $f$ to a function $F$ constant on each
Laguerre cell. Its total variation is at most
$\sum_e a_e|f_i-f_j|\le C\sqrt{\mathcal E(f)}$.
The compactness theorem for $BV$ on $D$ and uniform $L^\infty$ bounds give
compactness in $L^2(D)$ at each fixed $t>0$.
The weak limit is the same heat density just obtained. Indeed, replacing
$\theta_i$ by $v_i$ in $\sum_i\theta_i f_i\phi(x_i)$ incurs $O_{t,\phi}(H)$
by \eqref{quadratic:eq:intrinsic-face-difference}. Replacing the value of the test
function at the generator by its value in the cell costs $O_{t,\phi}(H)$.
For two such heat densities $f,g$, the same argument applied to $f_ig_i$
replaces $\sum_i\theta_i f_i g_i$ by $\int_D F G$ with an $O_t(H)$ error.
The semigroup identity at times $t/2,t/2$ now proves
$p_t(i,j)\to p_t^D(x,y)$ for arbitrary convergent pairs of sites,
including coincident limiting endpoints.

For $r\ge r_0>0$ and $H[1+\log(v/\theta_*)]\to0$,
$\tau=o(H)$, and the contribution from the first branch of
\eqref{quadratic:eq:intrinsic-heat-offdiag} to the time integral tends to zero,
since $\theta_*^{-1}\exp(-c_{r_0}/H)\to0$.  On
$[4\tau,H r_0]$ the bound is a polynomial in $H^{-1}$ times
$\exp(-c_{r_0}/H)$, using $\tau\ge cH^2$.
On $[H r_0,\varepsilon]$ it is bounded by
$C_{r_0}(1+t^{-d/2})\exp(-c'_{r_0}/t)$, since the separations on the
fixed torus are uniformly bounded. The integral over $[0,\varepsilon]$
of the subtracted constant is $\varepsilon/v$.  Together with the uniform
large-time bound and fixed-time convergence this proves the Green limit.

\paragraph{The exact change of centering.}
With $w_i$ denoting the Laguerre weight on the fixed torus $D$, the
signed normal distance from $x_i$ to the face shared with $x_j$ is
$\ell_e/2+(w_i-w_j)/(2\ell_e)$. Applying the divergence theorem to
$z-x_i$ on $C_i$ yields the vector identity
\[
 (v_i-\theta_i)_i=(2d)^{-1}A w .
\]
The function $\min_i\{d_D(z,x_i)^2-w_i\}$ is $2H$-Lipschitz, by its
gradient bound inside each cell. Each weight is minus a value of this
function on its cell plus a squared distance at most $H^2$. Thus
$\operatorname{osc}(w)\le 2H\operatorname{diam}(D)+H^2$.
Set $p=(v_i/v)_i$ and $s=p-\theta/v$. Since $s=A w/(2dv)$,
for each zero-sum vector $b$, $b^\mathsf T A^+s=b^\mathsf T w/(2dv)$.
Applying this to the difference between the two centerings proves
\begin{equation}
 \left|(e_i-p)^\mathsf TA^+(e_j-p)-\mathcal G(i,j)\right|\le C H .
 \label{quadratic:eq:center}
\end{equation}

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Geometry and tails for the random diagrams}\label{proof:quadratic-s4}
\label{quadratic:sec:geometry}
Fix $D_0$ of volume $v$. In this section all lengths, face areas and intrinsic masses $\theta_i$ are measured on $D_0$, with $D=LD_0$, $V=vL^d=2n$ and $\rho=M/V$. The cell volume is $v_i=v m_i/M$. We use either of the two positive-mark laws in \eqref{quadratic:eq:cover-independent} and \eqref{quadratic:eq:cover-repeated}. All estimates are uniform in $0\le k<n$. In the repeated insertion law the two exceptional marks have density $e^{-\max(s,t)}/2$ and each has marginal $(1+s)e^{-s}/2$. All marks are independent of the site positions, with the dependencies within each specified pair retained.

\begin{lemma}\label{quadratic:lem:geometry}
For all sufficiently large $n$ the following estimates hold. There exists $c>0$ such that for each $K_0>0$ one can choose $b<\infty$ so that, except on an event of probability $O(n^{-K_0})$,
\[
 |\rho-1|\le n^{-c},\qquad H\le n^{-c},\qquad \theta_*\ge n^{-b}.
\]
Moreover, for some $q>1$ and $C<\infty$ independent of $k,n$,
\[
 \mathbb E[(\rho^{-1}\theta_*^{-1})^q]\le C n^C .
\]
\end{lemma}
\begin{proof}
Partition $D_0$ into rectangular boxes of side lengths comparable to $n^{-1/(2d)}$. For each box the expected ordinary background mass is $(2n-2)|Q|/v$, of order $n^{1/2}$. For an ordinary independent group or a repeated group, its contribution $Z$ has
$\mathbb E |Z|^j\le (|Q|/v) C^j j!$ for $j\ge2$. A repeated group hits the box with probability at most $2|Q|/v$ and its contribution is bounded by twice its independent exponential mark. The same estimate follows by the triangle inequality for an independent group. The exponential moment bound for the sum of centered independent groups (Bernstein's inequality) shows that deviations larger than $C n^{3/8}$ in a box have probability at most $2\exp(-c'n^{1/4})$. The two exceptional masses sum to less than $n^{1/8}$ with exponentially high probability under both laws. A union bound over $O(n^{1/2})$ boxes gives, simultaneously,
\[
 \left|\frac{\sum_{y_i\in Q}m_i}{V |Q|/v}-1\right|\le C n^{-1/8}.
\]
It follows that $\rho=1+O(n^{-1/8})$. After normalization to probability, match within each box the common amount of source and target mass, then match the remaining $O(n^{-1/8})$ mass at cost per mass at most $\operatorname{diam}(D_0)^2$. This gives a coupling with mean squared length at most
$C(n^{-1/d}+n^{-1/8})$.

To control the longest optimal displacement, use the periodic lift of the optimal map from the uniform source. It is monotone in Euclidean coordinates. On the lift it is the gradient of the convex function $\tfrac12\max_y(2x\cdot y-|y|^2+w_y)$, where the maximum runs over lifted generators. If a support displacement $y_0-x_0$ has length $R$, all source points in the ball of radius $\epsilon R$ about its midpoint have displacement at least $\epsilon R$. Indeed for $x$ in that ball and $|y-x|<\epsilon R$ the dot product $(x-x_0)\cdot(y-y_0)$ is negative for any sufficiently small fixed $\epsilon$. One may take $\epsilon$ small enough that the ball injects into $D_0$, since $R\le\operatorname{diam}(D_0)$. The optimal mean squared length therefore dominates $c' R^{d+2}$. Taking a supremum proves the stated mesh bound with a sufficiently small $c$.

Let $s_*$ be the minimum lifted site separation, including the shortest nonzero period. For small $r$, $\mathbb P(s_*<r)\le C n^2 r^d$. Each pair from different groups is independent uniform, each independent within-group pair has the same small-ball bound, and the deck translation is fixed and nonzero. If $m_* = \min_i m_i$, then $\mathbb P(m_*<r)\le C n r$. Relative isoperimetry of a single cell on the torus and its total incident area give, with $\alpha=(d-1)/d$,
\begin{equation}
 \theta_i\ge c' s_* \min(v_i,v-v_i)^\alpha
              \ge c' s_* (v m_*/M)^\alpha .
 \label{quadratic:eq:speed-lower}
\end{equation}
When a face joins copies of the same label, counting that face can only increase the available total area. Since $M=O(n)$ with overwhelming probability, the three good-event bounds follow.

For clarity, the preceding small-ball estimates imply polynomial bounds in $n$ for $\mathbb E s_*^{-u}$ when $u<d$ and $\mathbb E m_*^{-u}$ when $u<1$. Also $M$ dominates a sum of $n-1$ independent unit exponentials, one from each ordinary group. Hence it has controlled negative moments of any fixed order for sufficiently large $n$. Combining \eqref{quadratic:eq:speed-lower} with $\rho=M/V$ gives
\[
 (\rho\theta_*)^{-1}\le C V s_*^{-1} M^{-(1-\alpha)}m_*^{-\alpha}.
\]
Positions and marks are independent. Choose $1<q<\min(d,1/\alpha)$ and apply H\"older's inequality to the two mark factors with the exponent for $m_*^{-\alpha q}$ sufficiently close to one. This proves the moment estimate.
\end{proof}

The uniform spectral gap from Section~\ref{quadratic:sec:laguerre-heat} implies
$|\mathcal G(i,j)|\le C/(\theta_i\theta_j)^{1/2}$ for every diagram by applying the $L^2(\theta)$ bound on the inverse of $-\mathcal L$ on mean-zero functions to the two normalized point evaluations. It follows that the cell-volume-centered kernel has absolute value at most $4C/\theta_*$. By Lemma~\ref{quadratic:lem:geometry} and H\"older's inequality, its product with $\rho^{-1}$ has expectation $o(1)$ on the bad event, by taking $K_0$ large enough. This also justifies integration of the mixed Hessian at zero insertion masses in Section~\ref{quadratic:sec:cover}.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Averaging the Green kernels along the comparison}\label{proof:quadratic-s5}
\label{quadratic:sec:ensemble}

Work on a fixed torus $D_0$ with $D=L D_0$, and write
$V=|D|=2n$. Use the facet conductances $|H|/\ell$ in the scaled
coordinates. Denote the intrinsic vertex masses by
\[
 \theta_i=\frac1{2d}\sum_{H\sim i}|H|\ell_H,
 \qquad \Theta=\sum_i\theta_i=|D_0|.
\]
The heat kernel for these masses is written $p_t(i,j)$, so that
$\sum_j p_t(i,j)\theta_j=1$. It is independent of the arbitrary
common additive normalization of the Laguerre weights.
Its centered Green kernel is
\[
 H^\theta(i,j)=\int_0^\infty\{p_t(i,j)-\Theta^{-1}\}\,dt .
\]
In this section all Green kernels are in the coordinates on $D_0$.
The matching Hessian in physical coordinates is $2L^{2-d}/\rho$
times the cell-volume-centered kernel in those coordinates.

Use the good events for the hybrid samples on which the mesh size
is polynomially small in $n$, the least intrinsic mass is
bounded below by $n^{-b}$, and $\rho=1+o(1)$.
The geometric bounds give a deterministic burn-in time $b_n$ with
$b_n\log(en)\to0$ such that
\[
 \sup_{i,j}p_t(i,j)\le C t^{-d/2}\quad (b_n\le t\le1).
\]
The heat kernel has uniform exponential convergence to $\Theta^{-1}$
for $t\ge2$. At every fixed positive separation the deterministic
Green estimate gives convergence to $G_{D_0}(x-y)$ uniformly on
these events. Centering by cell volumes rather than intrinsic masses
changes the kernel by $o(1)$ uniformly. In the following applications
the good-event complements have negligible expected contribution by
the moment and probability estimates for the hybrid samples.

In the repeated insertion law of \eqref{quadratic:eq:cover-repeated} the two
marked sites have deterministic nonzero separation $a/L$ on $D_0$,
for every background. This proves
\begin{equation}
 \frac1n\sum_{k=0}^{n-1}L^{d-2}J_k^{\mathrm r}
  =4G_{D_0}(a/L)+o(1).
 \label{quadratic:eq:replicated-kernel-limit}
\end{equation}
For the independent insertion law of \eqref{quadratic:eq:cover-independent},
the poles can be arbitrarily close. Integrability of their averaged
short-time contribution is needed before applying the
positive-separation convergence.

There are $K=2k+2$ exchangeable independent singleton sites, including
the two marked sites. Write $I$ for their index set and
$f_i=\mathbf1_{\{i\in I\}}/(K\theta_i)$. By exchangeability,
nonnegativity, and contraction of the heat semigroup $P_t$ in
$\ell^2(\theta)$ we have, for every $t>0$,
\begin{align*}
 \mathbb E\,p_t(1,2)
 &=\frac1{K(K-1)}\mathbb E\!
      \sum_{i,j\in I,\ i\ne j}p_t(i,j)\\
 &\le\frac K{K-1}\mathbb E\langle f,P_t f\rangle_\theta
 \le\frac1{K(K-1)}\mathbb E\sum_{i\in I}\frac1{\theta_i}
 \le C\frac VK.
\end{align*}
Here $1,2$ denote the two insertions. The last step uses
$\sup_i\mathbb E[(V\theta_i)^{-1}]\le C$ for a singleton.
In physical coordinates, let $R_i$ be the
distance to the closest other site or period image. Isoperimetry
for the cell gives
\[
 V\theta_i\ge c R_i
  \left(\frac{\min(m_i,M-m_i)}{\rho}\right)^{(d-1)/d}.
\]
The marginal small-ball estimate $\mathbb P(R_i<r)\le Cr^d$ for
$r\le1$ follows by summing over other sites, including their period
images. The singleton mark is an independent unit exponential, and
the other groups provide bounded negative moments for $M-m_i$ for
all sufficiently large $n$. The positions are independent of the
marks, and the density $\rho$ has bounded moments of every fixed
positive order. Since $(d-1)/d<1$, H\"older's inequality gives
the stated inverse-mass moment, in fact with exponent $1+\eta$
for a sufficiently small $\eta>0$ depending on $d$.

For $0<t<b_n$ the last semigroup bound, averaged over $k$, is
$O(\log(en))$. For $b_n\le t\le1$ the good-event expectation is
bounded both by $CV/K$ and by $Ct^{-d/2}$. Consequently it has
average bounded by
\[
 \frac Cn\sum_{r=1}^n\min\{n/r,t^{-d/2}\}
 \le C_d\big(1+\log(1/t)\big).
\]
In particular, writing $\mathcal G_k$ for a good event, we obtain
for every $0<\tau<1/2$,
\begin{equation}
 \limsup_{n\to\infty}\frac1n\sum_{k=0}^{n-1}
  \mathbb E\!\left[\mathbf1_{\mathcal G_k}
           \int_0^\tau p_t(1,2)\,dt\right]
 \le C_d\tau\{1+\log(1/\tau)\}.
 \label{quadratic:eq:independent-uniform-integrability}
\end{equation}
This argument does not require a uniform comparison of an individual
cell volume with its intrinsic vertex mass.

For fixed $0<\tau<T<\infty$, the deterministic positive-time convergence,
including at coincident limiting points, and the uniform heat bound allow
replacement of $p_t(1,2)$ by $p_t^{D_0}(U/L,U'/L)$ in the integral over
$[\tau,T]$, in averaged expectation on the good event. Indeed at each
fixed $t$ the supremum of the error on the good events tends to zero by
the sequential convergence on the compact torus. The factor $1/\rho$
converges uniformly to one there. The continuum kernel is bounded on this
time interval, and the exceptional probability tends to zero. For two
independent uniform arguments its expectation equals $\Theta^{-1}$.
For $t\ge T\ge2$ the centered tail is uniformly $O(e^{-cT})$. On
$[0,\tau]$, positivity bounds the averaged absolute integral by
\eqref{quadratic:eq:independent-uniform-integrability} plus $\tau/\Theta$, up to
a bounded factor from $1/\rho$. The contribution of bad configurations
to the full Green kernel is $o(1)$ by Section~\ref{quadratic:sec:geometry},
and the change of centering on the good event is $o(1)$ by
\eqref{quadratic:eq:center}. Sending $T$ to infinity and $\tau$ to zero proves
that the averaged independent insertion term vanishes. It follows that
\begin{equation}
 \frac1n\sum_{k=0}^{n-1} L^{d-2}J_k^{\mathrm i}=o(1).
 \label{quadratic:eq:independent-kernel-limit}
\end{equation}
Combining \eqref{quadratic:eq:replicated-kernel-limit},
\eqref{quadratic:eq:independent-kernel-limit}, and
\eqref{quadratic:eq:cover-telescope} proves the two-sided increment
$F(D)-F(B)=-2G_D(a)+o(L^{2-d})$.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{The bulk limit and the quadratic expansion}\label{proof:quadratic-s6}
\label{quadratic:sec:finish}

Let $P\sim\operatorname{Poisson}(V)$ and, conditionally on $P$, take two independent uniform $P$-point samples in a cube of volume $V$. Theorem~4.3 of \cite{HGT} is a statement about the Poissonized semi-discrete ordinary and boundary-relaxed costs; it holds under its Assumption~4.1 for $d>2+\alpha$. Item (iii) of that assumption is an $L^q$ bound, $\|\int_Q\eta\,d\mu-\mathbb E\int_Q\eta\,d\mu\|_{L^q}\lesssim_q\operatorname{diam}(Q)^{(d+\alpha)/2}\|\eta\|_\infty$ for cubes with $\operatorname{diam}(Q)\ge1$ and bounded Borel $\eta\ge0$. For the exponential compound Poisson process it holds with $\alpha=0$: split $Q$ into at most $\lceil|Q|\rceil$ subcubes of volume at most $1$; the centered contributions are independent, have $L^q$ norm at most $C_q\|\eta\|_\infty$, and have total variance $2\int_Q\eta^2\le2\|\eta\|_\infty^2|Q|$, so Rosenthal's inequality gives the bound $C_q\|\eta\|_\infty(1+|Q|)^{1/2}\le C\|\eta\|_\infty\operatorname{diam}(Q)^{d/2}$ for $q\ge2$, and $q<2$ follows by Lyapunov. The same bound is verified from the Poisson exponential formula in \cite[Appendix~A.2]{Xu2026}. Hence Theorem~4.3 of \cite{HGT} applies for every $d\ge3$. By \cite[Appendix A.2, equation (A.1) and the paragraph following it]{Xu2026}, which converts these semi-discrete costs into the Poissonized bipartite costs, the expected Euclidean and boundary-relaxed total matching costs divided by $V$ tend to the same constant $e$ for $d\ge3$. The two steps below, the periodic sandwich and the monotone fixed-count squeeze, are what turn this into the limit on the torus. The boundary-relaxed assignment has pair cost $\min\{|x-y|^2,r(x)^2+r(y)^2\}$, where $r$ is distance to the cube boundary. This bounds periodic squared distance from below, since a wrapping path must travel at least $r(x)+r(y)$. The Euclidean cost bounds periodic squared distance from above. Scaling the periodic cost to the unit torus therefore gives
\[
 V^{2/d-1}\mathbb E[P h_P]\longrightarrow e,\qquad 0h_0:=0.
\]

To pass to fixed counts, delete a uniformly chosen point from each of two samples of size $j+1$. The conditional averages of the two remaining empirical probability measures are the original empirical measures. Joint convexity of $W_2^2$ thus gives $h_{j+1}\le h_j$ for $j\ge1$. With $V=(1-\epsilon)N$ this yields $\mathbb E[P h_P]\ge h_N\mathbb E[P\mathbf1_{\{P\le N\}}]$. With $V=(1+\epsilon)N$ it gives
\[
 \mathbb E[P h_P]\le V h_N+\operatorname{diam}(T)^2
 \mathbb E[P\mathbf1_{\{P<N\}}].
\]
For fixed $0<\epsilon<1$ the omitted upper tail in the first bound and the lower tail in the second are exponentially small. The Poisson limit gives $\limsup_N\beta_N\le (1-\epsilon)^{-2/d}e$ and $\liminf_N\beta_N\ge (1+\epsilon)^{-2/d}e$. Sending $\epsilon\downarrow0$ yields $F(N^{1/d}T)=\beta_N\to e=e_d$. This is the actual limit required for the absolute expansion, and it is proved here separately from the cover asymptotics. Its identification with the stationary cost intensity $e_{d,2,\Exp}$ of \cref{sec:tra-setting} is made by the recovery argument of \cref{proof:powers-s4,proof:powers-s5} at $p=2$ and is not used in the expansion itself.

\begin{proof}[Proof of Theorem~\ref{quadratic:thm:main}]
The recurrence \eqref{quadratic:eq:cover-telescope} and the averaged limits \eqref{quadratic:eq:replicated-kernel-limit} and \eqref{quadratic:eq:independent-kernel-limit} give the cover hypotheses of \cref{prop:tra-transfer} with $q=2$ and $k=1/2$. In particular the repeated insertion limit is $4G_{D_0}(a_0)$. With the fixed-count bulk limit just proved, the proposition gives $F(LT)=e_d+2R_T L^{2-d}+o(L^{2-d})$ for $L^d\in\mathbb N$. Now use $R_T=Z_d(1)/(4\pi^2)$ from \cref{sec:tra-robin} and set $L=N^{1/d}$.
\end{proof}

\begin{remark}[Unit marks]\label{quadratic:rem:unit}
This appendix is for exponential marks. For unit marks the deck survival weight is $1$ instead of $2$, which gives the coefficient $R_T$ instead of $2R_T$; for the quadratic cost this unit-mark coefficient is obtained without this appendix by the finite-cover comparison (\cref{cor:intro-flat}, \cref{cor:cov-flat}). The tag estimates above cannot be repeated for unit marks without change: the exchangeability argument for independent tags uses an exponential background, and the ordinary unit background is not exchangeable with its two uniform tags.
\end{remark}

\endgroup

% End proofs/quadratic

% Begin proofs/three
\clearpage
\section{Laguerre graph estimates in dimension three}\label{proof:three}
Baseline estimates for the quadratic Laguerre graph on a closed three-manifold: the fixed-manifold doubling identity, heat kernels at positive times, common good events, the quantitative positive-time comparison with separated Green functions, and the near-microscopic bound on the cell displacement. The absolute expansion for exponential marks on a general curved manifold, which uses these estimates as inputs, is proved in Appendix~\ref{proof:curved-three-exp}.

\begingroup
\markright{Appendix~\thesection\quad Laguerre graph estimates in dimension three}
\renewcommand{\theHsubsection}{proof.three.\arabic{subsection}}
\renewcommand{\theHequation}{\theHsubsection.\arabic{equation}}
\renewcommand{\theHtheorem}{\theHsubsection.\arabic{theorem}}

\subsection{Target and scope}\label{proof:three-s1}

Let $M$ be a smooth closed connected Riemannian three-manifold of volume
one. For independent uniform samples of size $N$, let $h_N(M)$ be the
expected mean squared matching distance. By \cref{thm:resp-xu},
\(h_N(M)=H_{N,2,\Exp}(M)\). Write
$\beta_N(M)=N^{2/3}h_N(M)$. The target is
\begin{equation}\label{three:eq:target}
 \beta_N(M)=e_3+2\zeta_M(1)N^{-1/3}+o(N^{-1/3}),
\end{equation}
where $\zeta_M$ is the spectral zeta function of $-\Delta_g$ with the
constant mode removed. Its value at $1$ is regular in dimension three.
This is the expansion of \cref{thm:intro-three}, proved in
Appendix~\ref{proof:curved-three-exp}. The square-sided unit
three-torus is denoted by $T$; we use its expansion from
Appendix~\ref{proof:quadratic} as an input there.

This appendix collects the estimates on which that proof relies: the exact fixed-manifold doubling identity, which compares
$N$ and $2N$ using coincident marked pairs (\cref{proof:three-s2}); the geodesic
Laguerre graph with its heat kernels at positive times (\cref{proof:three-s3}); the
common good events (\cref{proof:three-s4}); the quantitative positive-time heat
comparison and the separated Green-kernel limit (\cref{proof:three-s5}); and the bound on
the cell displacement down to a small power loss (\cref{proof:three-s7}).
The relative cover comparison in dimension three follows from
\cref{thm:cov-main}.

\subsection{Exact comparison on one fixed manifold}\label{proof:three-s2}

This is the specialization of \cref{sec:diag-replacement} to $d=3$ and exponential marks.
Use \(L=(2N)^{1/3}\) and write \(\cC\) for the raw physical cost
with constant source density \((\sum_i m_i)/(2N)\) on \(L^2g\).
Since $L^2H_{2N}=\beta_{2N}(M)$ and $L^2H_N=2^{2/3}\beta_N(M)$,
the identity \eqref{eq:diag-exact-recurrence} reads
\begin{equation}\label{three:eq:double}
 \beta_{2N}(M)-2^{2/3}\beta_N(M)
    =\frac1{2N}\sum_{k=0}^{N-1}(J^i_{N,k}-J^c_{N,k}),
\end{equation}
where the \(J\)'s are the independent and coincident mean mixed
increments of \(\cC\). In the coincident insertion ensemble the factor
\(q=2\) multiplies the response under the tagged mass density
\(w_{\exp}(u)=e^{-u/2}-e^{-u}\), \(u>0\), of \eqref{eq:diag-marks}
(\cref{prop:resp-tags}). We verify the graph and event estimates
used for this specialization below.

\subsection{Geodesic Laguerre heat kernels at positive times}\label{proof:three-s3}

The deterministic discussion takes place on a fixed closed connected
Riemannian three-manifold $D$ of volume $v$, in the macroscopic metric.
Write $C_i$ for the quadratic cells with weights $w_i$ and generators
$y_i$, $v_i=|C_i|$, and $H=\max_{x\in C_i}d(x,y_i)$. In this section
assume $H$ is smaller than a fixed fraction of the injectivity radius.
At a regular face between two cells, write
\[
 Q_i(x)=-\log_x y_i,\qquad
 \ell(x)=|Q_i(x)-Q_j(x)|,\qquad
 n_i(x)=(Q_i(x)-Q_j(x))/\ell(x).
\]
The normal $n_i$ points out of $C_i$. The exponential map in its short
ball gives $\ell\asymp d(y_i,y_j)$ and $\ell\le 2H$.
Use the conductance $a_{ij}=\int_{F_{ij}}\ell^{-1}dS$ and write $A$
for its positive graph Laplacian. Introduce the speed
\begin{equation}\label{three:eq:speed}
 \theta_i=\frac16\sum_{j}\int_{F_{ij}}\ell\,dS,\qquad
 b_i=v_i+\theta_i,\qquad B=\sum_i b_i.
\end{equation}
The extra cell volume is convenient for changes of centering.
The graph generator is $\mathscr L=-\operatorname{diag}(b)^{-1}A$.
Denote its heat density relative to $b$ by $P_t(i,j)$.

\paragraph{Regularity for the random configurations.}
For three distinct sites in short contact, the pair level sets are
smooth hypersurfaces because their two log vectors are distinct.
Where the normals of two pair level sets are dependent, the three
log vectors are collinear. For a generic site triple the set of
such base points has dimension at most one. To see this, parametrize
the incidence by $(x,u,v,s)$ with the log vectors $u,v,u+s(v-u)$,
and project to the three sites via $\exp_x$. The source has dimension
ten, the target dimension nine, and Sard gives the asserted fiber
dimension for almost every triple. Thus triple ties carry no
two-dimensional area, for all weights at once. For iid sites this
is an almost-sure statement. An optimal diagram with
positive masses is therefore a finite perimeter partition with the
specified regular two-cell faces up to null sets for the perimeter.
The face differentiation formula applies in a neighborhood of the
optimal weights by coarea in short charts and dominated convergence.
In particular a face integral varies continuously there, because
the portion excluded by a changing third-cell comparison converges
pointwise outside the null set of multiple ties. All contacts stay
short in this neighborhood by compactness and the strict gap to
minimizers at larger distance.

The graph is connected because relative isoperimetry gives a positive
interface between any two complementary unions of positive cells.
The derivative of the cell volume vector in the weights is $A/2$,
as the level-set gradient has norm $2\ell$. Modulo constants this
derivative is invertible. The implicit function theorem and the dual
envelope formula therefore give, in physical coordinates $L^2g$,
\begin{equation}\label{three:eq:hess}
 \partial_{m_i}\partial_{m_j}\cC
 =\frac{2}{L\rho}\,(e_i-p)^{\mathsf T}A^+(e_j-p),
 \qquad p_i=v_i/v=m_i/\textstyle\sum_\ell m_\ell ,
\end{equation}
where $\rho=(\sum_\ell m_\ell)/(L^3v)$. In fact the dual value is
$\sum_i w_i m_i+\rho\int\min_i(d^2-w_i)$ in physical coordinates.
Its derivative in $m_i$ is $w_i$ plus the spatial average of this
minimum. Differentiating the cell volumes and then this expression
gives the two centered factors in \eqref{three:eq:hess}. Physical
conductances are $L$ times those on $D$, accounting for $L^{-1}$.
This proof also applies to the diagonal after coincident labels
are merged.

\paragraph{Face identities with curvature error.}
The dimension-three specialization of \eqref{eq:cov-speed} is
\begin{equation}\label{three:eq:center}
 v_i+\eta_i=\theta_i+\frac16(Aw)_i,\qquad
 |\eta_i|\le C H^2 v_i.
\end{equation}
In particular $\sum_i\theta_i=v+O(H^2)$. The corresponding
variation estimate \eqref{eq:cov-variation} reads
\begin{align}
 \left|\sum_i f_i(\theta_i-v_i)\right|
 &\le C H\sum_{i<j}|F_{ij}|\,|f_i-f_j|+CH^2\sum_i v_i|f_i|,\label{three:eq:weakspeed}\\
 \sum_{i<j}|F_{ij}|\,|f_i-f_j|
 &\le C \cE(f)^{1/2},\qquad
 \cE(f)=\sum_{i<j}a_{ij}(f_i-f_j)^2.\notag
\end{align}
The first bound follows directly from \eqref{eq:cov-speed} by pairing
the terms of $Aw$ and using $|w_i-w_j|\le 2H\ell_{ij}$.

\paragraph{Heat bounds.}
The cut and Faber--Krahn estimates in \hyperref[step:cov-green-speed-and-cuts]{Step~1} of the proof of \cref{prop:cov-green}, specialized to $d=3$, give
\[
 \cE(f)\gtrsim \min\{s^{-2/3},H^{-2}\}\sum_i b_i f_i^2
 \quad\text{if }b(\operatorname{supp}f)\le s\le B/2.
\]
The median and heat-row argument in \hyperref[step:cov-green-speed-and-cuts]{Step~1} of the proof of \cref{prop:cov-green} gives a common spectral gap and, for
$b_*\le\min_i b_i$,
\[
 \sup_{i,j}P_t(i,j)\le C(1+t^{-3/2})
 \quad(t\ge C H^2(1+\log(B/b_*))).
\]
At fixed positive times the heat densities have bounded energy by
the spectral theorem. Bisection and the gap give uniform exponential
convergence to $1/B$ after time two, once the displayed burn-in
time is small.

A fixed multiple of the site geodesic distance is intrinsic for
the weighted graph: $\sum_j a_{ij}d(y_i,y_j)^2\lesssim\theta_i\le b_i$.
It has graph jump size $O(H)$. The graph Davies--Gaffney estimate
\cite[Theorem 1.1]{BHY} gives an $L^2(b)$ off-diagonal bound
$\exp[-c r^2/(t+Hr)]$ for sets at separation $r$. In the application
assume $H\le N^{-c_0}$ and $b_*\ge N^{-C_0}$ and choose
$\tau=N^{-\sigma}$ with $\sigma>0$ small so that the smoothing
bound holds by time $\tau/4$ and $H^2\ll\tau$.
For fixed $r>0$, write $T_i(t,r)$ for the $L^2(b)$ norm of the
heat density outside distance $r$ from $y_i$. Applying Davies--Gaffney
after splitting the distribution at time $t/2$ into the balls
of radii $r-s$ and its complement gives
\[
 T_i(t,r)\le C(1+t^{-3/4})e^{-c s^2/(t+Hs)}
             +T_i(t/2,r-s),\qquad t\ge\tau .
\]
Iterate at times $2^{-j}t$ with decrements $s_j=c_1r2^{-j/4}$
whose sum is at most $r/2$, stopping at time comparable to $\tau$.
In the exponent, the two alternative lower bounds are
$c_r2^{j/2}/t$ and $c_r2^{-j/4}/H$. Up to the stopping time
the second is at least a positive power of $N$, by the choice
of $\sigma$. Summing the first exponential contributions absorbs
the factors $2^{3j/4}$ and gives
$C_r(1+t^{-3/4})e^{-c_r/t}$. At the stopping time apply
Davies--Gaffney directly with prefactor $b_*^{-1/2}$.
Bisection for two poles uses the tail of at least one of the
two density factors. Hence for separation at least $r$ and
$4\tau\le t\le1$ their heat entry is bounded by
$C_r(1+t^{-3/2})e^{-c_r/t}+O_{r,A}(N^{-A})$ for every fixed $A$.
Below $4\tau$ use the direct bound
$b_*^{-1}\exp[-c_r/(\tau+H)]$. These estimates also show that at
small positive times a starting heat measure stays near its site,
by Cauchy--Schwarz applied to the $L^2$ tail.

\paragraph{Continuum limit and centerings.}
Use the weak consistency estimate \eqref{eq:cov-flux} in dimension
three, with $\mathscr L=\mathcal L$.
Apply this estimate on $[\epsilon,t]$ to the time derivative of
$\langle P_s(i,\cdot),(e^{(t-s)\Delta_g/2}\phi)(y_\cdot)\rangle_b$.
For fixed $\epsilon>0$ its integral error tends to zero.
Send $\epsilon\downarrow0$ using the tail bound for the early
heat measure. This gives the weak heat law with initial measure
$\delta_{y_i}$ along sequences of converging sites.
The piecewise constant heat densities on the cells are compact in
$L^2(dV_g)$ by their uniform supremum and BV bound from
\eqref{three:eq:weakspeed}. The same inequality applied to their
products transfers the overlap to the $b$-inner product.
The semigroup identity at $t/2,t/2$ therefore identifies the
heat entries, uniformly over all pairs at fixed $t>0$, as
$\tfrac12 K_{t/2}(y_i,y_j)+o(1)$, where $K$ is the heat kernel
for $\Delta_g$ relative to $dV_g$.

Finally $p-b/B=Aw/(6B)+r$ with $\sum_i r_i=0$ and
$|r_i|\le CH^2 b_i$ by \eqref{three:eq:center}. The centered Green
operator applied to $r$ has supremum $O(H^2)$, using preservation
of the $L^\infty(b)$ norm up to time one and exponential
mixing thereafter. The other term changes pairings with
zero-sum charges of bounded $\ell^1$ norm by $O(\operatorname{osc}w)$.
The minimum of the weighted costs is $2H$-Lipschitz, since its
active distances are at most $H$, and each weight is its negative
value on the cell plus a squared distance at most $H^2$.
Thus $\operatorname{osc}w=O(H)$, and the integrated difference
between the cell-share centering and the speed centering is $O(H)$.
The heat off-diagonal bounds now prove convergence of the fully
centered Green entry whenever the poles stay separated. The speed
factor cancels because $\int_0^\infty \tfrac12 K_{t/2}\,dt$
uses continuum time $t/2$.

\subsection{Common good events}\label{proof:three-s4}

In all ensembles partition the macroscopic space into a deterministic
Voronoi net of diameter $O(N^{-1/6})$, with cell volumes comparable
to $N^{-1/2}$. One can take a maximal separated net, so each cell
contains a comparable small ball. The marked mass in a cell has
mean of order $N^{1/2}$ and a Bernstein deviation bound for error
$O(N^{3/8})$ with probability $O(e^{-cN^{1/4}})$. To verify the bound,
each independent group has exponentially bounded moments on its
hit event of probability $O(N^{-1/2})$, including a group with a
doubled exponential mark. A union bound gives the
event simultaneously in the boxes. Take the event on the background
alone and truncate the inserted marks at $N^{1/8}$.
The same bounds then hold for all intermediate insertion masses.
The discarded mark tails in the expected add-one expressions are
exponentially small by the diameter bound for $\cC$.

On this event $\rho=1+O(N^{-1/8})$. One may match the common
mass in each box and send the leftover fraction $O(N^{-1/8})$
arbitrarily. The normalized macroscopic squared cost is
$O(N^{-1/3}+N^{-1/8})$. Two-cycle monotonicity implies
$H^{5}\lesssim$ this cost. At any contact with displacement $h$,
test against the source ball of radius $\varepsilon h$ around
a geodesic midpoint. Every pair starting in that ball must move
at least $\varepsilon h$: otherwise swapping targets gives total
cost at most
$h^2[(1/2+\varepsilon)^2+(1/2+2\varepsilon)^2]<h^2$.
This is true even at a contact of zero volume because all contacts
satisfy the same two-cycle inequalities. The ball has volume
$\gtrsim h^3$. This proves uniformly short contacts and justifies
using the exact differentiated formula on the background event
throughout the interpolation.

Under the integrated mark laws, the least mass and least site
separation have polynomial lower bounds with arbitrarily high
polynomial probability. The former follows from the $O(s)$ small
mark bound, the latter from $O(s^3)$ for an iid pair in a
macroscopic ball.
For the small-mark tails in the Hessian integrals use the bound
\[
 b_i\ge\theta_i\gtrsim s_i\min(v_i,v-v_i)^{2/3},
\]
where $s_i$ is the distance to the closest other generator.
This follows from isoperimetry and $\ell\gtrsim s_i$.
On the background good event and over the truncated mass range,
the total raw mass is comparable to $L^3$. Thus, writing $S$ for the
total and $m_i$ for the mass at a surviving site,
\[
 (L^3 b_i)^{-1}
 \le C(Ls_i)^{-1}
       \bigl(m_i^{-2/3}+(S-m_i)^{-2/3}\bigr).
\]
The small-ball probability for $Ls_i$ is $O(r^3)$ at $r\le1$, by a
union bound over the other surviving sites. The positions are independent
of the integrated masses. Each marginal mass has a bounded density at
zero, and $S-m_i$ dominates a mass of another complete family. The
negative moments on the right are therefore bounded in $L^{1+\eta}$
for any fixed $0<\eta<1/2$. In particular the individual $L^1$
inverse-speed estimate holds with the short-geometry and density
indicator. Bounding the maximum by the sum gives a polynomial
$L^{1+\eta}$ estimate for the inverse minimum on that same event.
H\"older's inequality thus removes the bad-speed set from the
averaged macroscopic Hessian integrals, using its arbitrarily small
polynomial probability. Here the uniform gap gives the point evaluation
bound $C/b_*$ for the centered inverse and requires only short $H$.
Outside that background event use the diameter bound
for the original mixed cost itself. These bounds justify the
integration from the positive quadrant and its limit at the
axes. One may first replace the original marks by their truncations
in the mixed difference. The resulting survival integral uses the
original law inside the truncation rectangle. Its omitted tail
in the continuum limit is exponentially small.

\subsection{Quantitative positive-time comparison and separated Green functions}\label{proof:three-s5}

On the polynomial good events use $H\le N^{-c_0}$ and
$b_*\ge N^{-C_0}$ for fixed $c_0,C_0>0$, and let $r_*=N^{-\eta}$ with
$0<\eta\ll c_0$.

\paragraph{Mesoscopic separated heat bounds.}
Use the same dyadic tail proof as in \cref{proof:three-s3},
but allow $r\ge r_*$ to tend to zero. Choose the
burn-in $\tau=N^{-\sigma}$ with $2\eta<\sigma<c_0/2$.
For $4\tau\le t\le r^2$ the two alternative lower bounds in the
dyadic exponent are $c(r^2/t)2^{j/2}$ and $c(r/H)2^{-j/4}$.
The first gives $Ct^{-3/2}e^{-c'r^2/t}$ after summation and
bisection because $r^2/t\ge1$. Up to the stopping time
$2^{-j}t\gtrsim\tau$, the second is at least
$c(r_*/H)(\tau/t)^{1/4}\gtrsim N^{c_0-\eta-\sigma/4}$ for $t\le1$.
It absorbs all polynomial factors. Direct Davies--Gaffney at and
below the burn-in has polynomially growing exponent
$r^2/(\tau+Hr)$. This gives the mesoscopic heat bound with
superpolynomial error.

The same estimate is applied below with separation $\delta_N$.

\paragraph{Quantitative positive-time comparison.}
To apply \eqref{eq:cov-heat}, set $h=N^{-1/3}$ and take
$0<\varepsilon<1$ with $(1-\varepsilon)/3<c_0$ and $\beta=3C_0$.
In dimension three $\mu=5/4$ and $\varsigma=11/4$. The weak
comparison, BV smoothing and bisection in \hyperref[step:cov-green-heat-estimate]{Step~3} of the proof of \cref{prop:cov-green} give
\[
 \sup_{i,j}\bigl|P_t(i,j)-\tfrac12 K_{t/2}(y_i,y_j)\bigr|
 \le C N^{-\kappa_1/3}(1+t^{-11/4}),
 \qquad 4N^{-s_0/3}\le t\le1.
\]
Choose $\gamma>0$ with
$\gamma<\min\{s_0/3,4\kappa_1/33,\sigma,4\eta\}$, and set
$t_N=N^{-\gamma}$ and $\delta_N=t_N^{1/4}$. The error is a
negative power of $N$ throughout $[t_N,1]$.
The bound $\gamma<4\eta$ ensures $\delta_N\ge r_*$.

\paragraph{Separated Green functions.}
Let $G_N(i,j)=\int_0^\infty(P_t(i,j)-1/B)\,dt$. The
mesoscopic separated heat bound above
applies with radius $\delta_N$ and the same burn-in
$\tau$. For $t\le t_N$ and distance at least $\delta_N$,
the heat entry is $O_A(N^{-A})$: after the burn-in
use $\delta_N^2/t_N=N^{\gamma/2}$ in the Gaussian term,
and before the burn-in use the direct estimate. The
continuum kernel also has a negligible heat integral
below $t_N$ at that separation, by the Gaussian bound.
The constant terms contribute $O(t_N)$. Use the
quantitative heat comparison on $[t_N,1]$, and
positive-time convergence with the gap above $1$.
It follows that
\begin{equation}\label{three:eq:sep-green}
 \sup_{d(y_i,y_j)\ge \delta_N}
        |G_N(i,j)-G_M(y_i,y_j)|=o(1).
\end{equation}
The $O(H)$ centering comparison in \cref{proof:three-s3} gives the same estimate
with volume shares. The estimate \eqref{three:eq:sep-green} is invoked in Appendix~\ref{proof:curved-three-exp}.

\subsection{Cell displacement down to a small power loss}\label{proof:three-s7}

Write $h=N^{-1/3}$. In each of the marked ensembles
used above, for every $\epsilon,A>0$ the reach satisfies
\begin{equation}\label{three:eq:near-microscopic-reach}
 \mathbb P\{H> N^{-1/3+\epsilon}\}=O_{\epsilon,A}(N^{-A}).
\end{equation}
The probability bound is uniform in the replacement
step. It can also be imposed on the background before
adding a fixed number of tags at arbitrary locations
with masses at most $C_A\log N$. The lost exponential
mark tails are then smaller than any specified polynomial
by increasing $C_A$. In this section a plan is
normalized to have volume as its source, so a raw
target of masses $m_i$ is divided by its total mass on
a unit-volume manifold.

Apply \cref{prop:cov-reach} in dimension three with reach
exponent $\varepsilon<3\epsilon$. The complete families in the
doubling argument have two labels. They are either independent
uniform sites with independent exponential marks, or copies of a
single uniform site with a shared exponential mark. Both fit the
family moment bounds. A doubled site can be left as two labels for the
linear mass and heat-smearing estimates and merged for the transport
problem. The additional tags, including a merged pair of bounded
capacities, fit the uniform additive bounds in that proof.

For clarity, the deterministic step used by the proposition is
\eqref{eq:cov-iteration}. In dimension three the contact estimate
\eqref{eq:cov-contact} gives relative reach
$O((\mathsf e(R)/R^2)^{1/5})$ on the restricted plan. The
atomic-target trace identity and the exterior-action subtraction in
\eqref{eq:cov-atomic-local} apply to this same restriction. The
global comparison \eqref{eq:cov-atomic-global} controls the loss in
passing from the Eulerian flux to the individual segment velocities.
Given $\theta$, first choose $\tau$ small relative to $\theta^3$,
then make $R$ and the dimensionless energy and discrepancy small in
\eqref{eq:cov-iteration}. This gives
\[
 \mathsf e(\theta R)\le C_0\mathsf e(R)
                       +C_\theta\mathrm{Dis}(3R/4),
\]
with $C_0$ independent of $\theta$. The complete-family event of
\eqref{eq:cov-good} supplies the discrepancy bounds at all the
deterministic net centers and scales and the global initial energy.
The iteration gives $H\le h^{1-\varepsilon}$ on this event.
Taking its failure probability to be $O(N^{-A})$ proves
\eqref{three:eq:near-microscopic-reach}.

\endgroup

% End proofs/three

% Begin sections/three_manifolds
\clearpage
\section[Annular conductance comparison in dimension three]{Graph conventions and the annular conductance comparison on curved three-manifolds}\label{sec:three}
\markright{Appendix~\thesection\quad Annular conductance comparison on curved three-manifolds}

This section fixes the graph conventions for the proof of the exponential-mark quadratic expansion on closed three-manifolds, \cref{thm:intro-three}, and states and proves the conditional annular conductance comparison used there. The complete proof, including the random-model estimates, the estimates on the actual optimizers and the signed diagonal comparison, is in Appendix~\ref{proof:curved-three-exp}. The unit-mark adaptation remains open.

\subsection{Conventions for Laguerre graphs}\label{subsec:three-conventions}

All graph quantities below refer to a finite catalogue of distinct sites $y_i$ in a chart, with cells $C_i$ of the Laguerre (power) diagram of a cost $c$ and weights $w_i$: $C_i=\{x:\ c(x,y_i)-w_i\le c(x,y_j)-w_j\ \forall j\}$. We write $v_i=|C_i|$ for the cell volumes, $F_{ij}=C_i\cap C_j$ for faces, $n_i$ for the unit normal on $F_{ij}$ pointing out of $C_i$, and
\[
 \ell_{ij}=\tfrac12\,\bigl|\nabla_x\bigl(c(x,y_i)-c(x,y_j)\bigr)\bigr|\quad\text{on }F_{ij}.
\]
The \emph{reach} of a diagram is $H=\max_i\sup_{x\in C_i}d(x,y_i)$.

\begin{definition}[Conductance, energy and vertex speed]\label{def:three-conv}
For $c=|x-y|^2$ one has $\ell_{ij}=|y_i-y_j|$. In general put
\[
 a_{ij}=\int_{F_{ij}}\frac{\dd S}{\ell_{ij}},\qquad
 \cE(f,g)=\sum_{i<j}a_{ij}(f_i-f_j)(g_i-g_j)=\sum_{i<j}\int_{F_{ij}}\frac{(f_i-f_j)(g_i-g_j)}{\ell_{ij}}\dd S,
\]
so $\cE(f)=\cE(f,f)=\langle Af,f\rangle$ for the graph Laplacian $A=(A f)_i=\sum_ja_{ij}(f_i-f_j)$. The conductance of an absent face is zero. The \emph{vertex speed} is
\[
 b_i=v_i+\frac16\sum_j\int_{F_{ij}}\ell_{ij}\,\dd S,
\]
and $\|f\|_{2,b}^2=\sum_ib_if_i^2$, $b(S)=\sum_{i\in S}b_i$. Quantities carrying a superscript $\theta$ refer to the cost $c_\theta=c_0+\theta(c_1-c_0)$ interpolating between the flat cost $c_0=|x-y|^2$ and the curved cost $c_1=d_g^2$, as in Appendix~\ref{proof:curved-three-exp}. The graph generator is $-b^{-1}A$.
\end{definition}

\begin{remark}[Relation to the other sections]
The conductance $a_{ij}$ of \cref{def:three-conv} is the face area divided by $\ell_{ij}=\frac12|\nabla_x(c(x,y_i)-c(x,y_j))|$, which equals $|y_i-y_j|$ for $c=|x-y|^2$. The full-gradient conductance of \eqref{eq:resp-a-quad} is $a^{\rm resp}_{ij}=\int_{F_{ij}}\dd S/(2|y_i-y_j|)$ in these Euclidean coordinates. We use the doubled quadratic convention of \cref{rem:cov-convention}, so $a_{ij}=2a^{\rm resp}_{ij}$, $A=2A^{\rm resp}$ and $\cE=2\cE^{\rm resp}$. The vertex speed $b_i$ is defined in \cref{def:three-conv}; it is not a mass share $\pi_i$, and it equals twice the cell volume up to errors controlled by the flux estimates of Appendix~\ref{proof:curved-three-exp}.
This is the specialization of the speed in \cref{def:cov-graph} to $d=3$. The response formula in \cref{thm:resp-hessian} uses the unnormalized Laplacian.
\end{remark}

\subsection{Role in the proof of the three-dimensional expansion}\label{subsec:three-strategy}
The proof of \cref{thm:intro-three} in Appendix~\ref{proof:curved-three-exp} compares the optimized graphs on $M$ and on the cubic torus $T$ at one physical scale $L=(2N)^{1/3}$. It uses the fixed-count recurrence of \cref{sec:diag-replacement} and the baseline graph estimates of Appendix~\ref{proof:three}, the torus expansion of Appendix~\ref{proof:quadratic}, and the conditional annular comparison \cref{prop:three-annular} below, which is applied to the coupled catalogue in the paired Green comparison. The affine residual, the interpolation geometry, the single-graph Green-gradient estimate and the commutator evaluation are proved there directly for the actual optimizers.

\subsection{Annular conductance comparison}\label{subsec:three-conditional}

Let $N\asymp h^{-3}$, $H=H_0=h^{1-\epsilon_0}$, $s=h^{1-\eta}$, $0<\epsilon_0<\eta$ and $s\le r\le C\delta$. Work in a common volume-straightened chart. The \emph{hybrid catalogue} consists of independent identically distributed random positions with bounded constant chart density and independent marks of law $E$ or $2E$, where $E$ is a unit exponential. The independently inserted tag $i$ sits at the origin and has integrated mark measure $q(u)\,\dd u=(e^{-u/2}-e^{-u})\,\dd u$. The two diagrams, superscripts $M$ (curved cost $c_M=d_g^2$) and $T$ (flat cost $c_T$, the squared Euclidean distance), use the same positions and marks. We write $\kappa_c(x,y)=c_M(x,y)-c_T(x,y)$, $m_b$ for the mark of the label $b$ and $d_{jk}=|y_j-y_k|$. In this subsection we denote by $\varrho_b$ the weight residual and by $\Upsilon$ the weight factor (chosen to avoid clashing with $\Gamma_p$ of \cref{sec:planar}).

\begin{hypothesis}[Annular inputs]\label{hyp:three-annular}
Let $\mathcal G$ denote the good event on which the following hold; constants may depend on the fixed parameters and chart bounds but not on $h,r$.
\begin{enumerate}[label=(\alph*)]
\item (Reach) Every cell in both diagrams has reach at most $CH$, including after the inverse translation used in the proof.
\item (Affine residual) For each $j$ with $|y_j|\le Cr$ there is one affine fit $\ell_j$ of $w^M-w^T$ on the required $CH$-catalogue, with $|\nabla\ell_j|\le CH$. Put $\varrho_b=(w_b^M-w_b^T)-\ell_j(y_b)$ on this catalogue. For $m_b>\tau=C_*r^2(H/h)^3$,
\begin{equation}\label{eq:three-residual}
 |\varrho_b|\le C(s/h)^{3/2}m_b^{-1/2}\bigl(h^{3+\kappa}Z+Hr^2s\bigr),\qquad Z\ge0,\quad\|Z\|_{L^Q}\le C.
\end{equation}
\item (Metric comparison) A uniform $O(r^2)$ mixed-derivative comparison between curved and flat quadratic costs in the enlarged $O(H)$ cylinders used below, including the resulting relative $O(r^2)$ comparison of the coarea density in volume coordinates.
\item (Cost gap) $|\kappa_c(x,y_j)-\kappa_c(x,y_b)|\le Cr^2H\,d_{jb}$ whenever $x,y_j,y_b$ lie in the relevant enlarged local cylinder and within $CH$ of each other. This is a separate hypothesis: a mixed-derivative bound alone does not imply it. It is used to control the bisector intercepts.
\item (Law) The hybrid law above.
\end{enumerate}
\end{hypothesis}

\begin{proposition}[Annular conductance comparison]\label{prop:three-annular}
Assume \cref{hyp:three-annular}. For $Q$ sufficiently large and $\nu=10\epsilon_0+\frac52\eta+9/Q$,
\begin{equation}\label{eq:three-target}
 \E\Bigl[\ind_{\mathcal G}\sum_{\substack{|y_j|\le Cr\\ j\ne k}}|a^M_{jk}-a^T_{jk}|\,\Upsilon\Bigr]\le Ch^{-2-\nu}r^3\bigl(r^2+h^{1+\kappa}\bigr),\qquad\Upsilon=1\ \text{or}\ 1+m_i^{-1}.
\end{equation}
The conductance of an absent face is zero by convention, and the sum may be restricted to edges of either graph.
\end{proposition}

This is conditional on \cref{hyp:three-annular}, including the cost-gap hypothesis (d). Its application to the exponential model is given in Appendix~\ref{proof:curved-three-exp}.

\begin{proof}
\emph{Local geometry.} Choose a point in each of the $j$ and $k$ cells. Reach puts these points within $CH$ of their respective sites. Evaluating the two $jk$ cell inequalities at these points gives $|w_j^X-w_k^X|\le CHd_{jk}$ for $d_{jk}\le CH$, $X=M,T$, regardless of whether the two cells share a face. The cost comparison and the affine slope bound give the same intercept bound after adding $\ell_j$ to the flat catalogue. Adding that affine function translates flat cells by $-\nabla\ell_j/2$, preserving conductances. For any candidate point, undo this translation and apply flat reach to locate a global winning label; curved reach gives the analogous statement for the curved catalogue. Thus a sufficiently large fixed $CH$-catalogue around $j$ contains a global winner at every candidate graph point in the enlarged cylinder, and imposing its comparisons gives the global face. The inverse translation remains inside the chart by the slope bound.

Normalize each $jb$ gap by $2d_{jb}$. Its derivative in its own $jb$ normal direction is bounded above and below by positive constants, and the difference of its derivatives between the two catalogues is $O(r^2)$. The intercept bound allows both roots to be extended over a common transverse disk of radius $CH$, within a cylinder of height $CH$ after increasing its fixed constant. Take this disk large enough to contain the projections of all possible active $jk$ faces in both models. The active face in each model is then the subset of the disk where its root satisfies all competitor inequalities, so the two projected faces differ only where some competitor inequality changes sign, and a face absent from one model is the case where that subset is empty. Their normal displacement is at most
\begin{equation}\label{eq:three-shift}
 t_{jb}=C\Bigl(r^2H+\frac{|\varrho_j|+|\varrho_b|}{d_{jb}}\Bigr).
\end{equation}
Indeed, integrate the derivative difference from a base point and divide the gap error by the normal derivative. If a shift is at least $H$, the crude face bound $CH^2/d_{jk}$ suffices.

On the flat $jk$ graph the tangential derivative of the normalized $jb$ gap has magnitude $|\sin\angle(k-j,b-j)|$. Comparing the two graphs changes this inequality by at most $C(t_{jb}+t_{jk})$. Its disagreement set is consequently a strip of area at most $CH(t_{jb}+t_{jk})/|\sin\angle(k-j,b-j)|$, intersected with the disk. The projected domains themselves differ at their outer boundary by area at most $CHt_{jk}$. Volume-preserving coarea expresses conductance as the integral of $1/(d_{jk}|\partial_nF_{jk}|)$ over the projected face, up to a fixed normalization. The assumed metric comparison gives relative $O(r^2)$ distortion of this density. Hence, on the event that all marks in the local catalogue exceed $\tau$,
\begin{equation}\label{eq:three-geom}
 |a^M_{jk}-a^T_{jk}|\le C\frac{r^2H^2}{d_{jk}}+C\frac{H}{d_{jk}}\Bigl(t_{jk}+\sum_{\substack{b\ne j,k:\\ d_{jb}\le CH}}\frac{t_{jb}+t_{jk}}{|\sin\angle(k-j,b-j)|}\Bigr).
\end{equation}
The same inequality holds for a large shift by the crude bound and its corresponding term in the right side. If any mark in the pair or its local competitors is small, use $CH^2/d_{jk}$ and charge the pair to each possible small label. This yields pair and triple sums, with the small label explicitly identified.

\emph{Integrability and counting.} For $n=1,2$, let $I$ impose $|y_j|\le Cr$ and $d_{jb}\le CH$ for each of $n$ distinct neighbors. If all $n+1$ positions are random, its volume is at most $V=Cr^3H^{3n}$; if the tag occupies a slot, it is at most $V=CH^{3n}$ (with the other constraints retained). Let $K$ be any dimensionless kernel occurring in \eqref{eq:three-geom}, formed from $H/d$ factors of total radial degree at most two and at most one inverse sine, multiplied by $\Upsilon$ and at most one factor $m_b^{-1/2}$. For $1<p<4/3$ sufficiently near one,
\begin{equation}\label{eq:three-moment}
 \E[K^p\ind_I]\le CV.
\end{equation}
For random neighbors this follows from polar coordinates: the radial factors have total degree at most two, and $2p<3$ makes them integrable; the inverse sine is integrable since $p<2$ gives $\int_0^\pi(\sin\theta)^{1-p}\dd\theta<\infty$. If the tag is a neighbor, first integrate the other neighbor's angle around $y_j$, then integrate $y_j$ radially around the tag. The mark estimate follows from independence of marks and positions; the worst tag factor is $m_i^{-3/2}$, and $q(u)=O(u)$ at zero makes its $p$th moment finite for $3p/2<2$. Thus any $1<p<4/3$ works. For $Z$, choose $p$ also so that $1/p+1/Q<1$ and apply H\"older to obtain
\begin{equation}\label{eq:three-holder}
 \E[\ind_{\mathcal G}ZK\ind_I]\le CV^{1-1/Q}\le CVh^{-9/Q}.
\end{equation}
The final inequality uses $r,H\ge h$ and $n\le2$. Small marks instead satisfy
\begin{equation}\label{eq:three-small}
 \E[\Upsilon\ind_{\{m_b\le\tau\}}]\le C\tau,
\end{equation}
including $b=i$, since $q(u)/u$ is bounded near zero; if $b\ne i$, use independence. This remains valid for all $\tau$ by enlarging $C$.

There are at most $CN^{n+1}$ ordered tuples of random labels and $CN^n$ tuples with the tag in a specified slot, and each satisfies the constraints of $I$ with probability at most the corresponding $V$. Since $Nr^3\ge1$, both contributions are bounded by $CN^{n+1}r^3H^{3n}$. For triples, multiplied by the conductance scale $H$, this gives
\begin{equation}\label{eq:three-base}
 CN^3r^3H^6H\le Ch^{-2-7\epsilon_0}r^3 .
\end{equation}
The pair count is no larger because $NH^3\ge1$. Dividing \eqref{eq:three-residual} by $H^2$ gives
\begin{equation}\label{eq:three-scales}
 \frac{(s/h)^{3/2}(h^{3+\kappa}Z+Hr^2s)}{H^2}=h^{1+\kappa-3\eta/2+2\epsilon_0}Z+r^2h^{-5\eta/2+\epsilon_0}.
\end{equation}

\emph{Combination.} Consider first an edge such that all marks in the pair and its local competitors exceed $\tau$ and all shifts are below $H$. By \eqref{eq:three-shift},
\[
 \frac{t_{jb}}{H}\le Cr^2+C\frac{H}{d_{jb}}\cdot\frac{|\varrho_j|+|\varrho_b|}{H^2},
\]
so each term on the right of \eqref{eq:three-geom} is $H$ times a kernel $K$ as in \eqref{eq:three-moment}, times either $r^2$ or $m_b^{1/2}|\varrho_b|/H^2$ for a label $b$ of the tuple. The latter is bounded by \eqref{eq:three-scales}. The $Z$-free parts are estimated by \eqref{eq:three-moment} and Jensen's inequality, $\E[K\ind_I]\le CV$, and the part containing $Z$ by \eqref{eq:three-holder}. Summing over tuples, the contribution of such edges is at most
\[
 Ch^{-2-7\epsilon_0}r^3\bigl(r^2h^{-5\eta/2+\epsilon_0}+h^{1+\kappa-3\eta/2+2\epsilon_0-9/Q}\bigr).
\]
If a shift is at least $H$, the crude bound $CH^2/d_{jk}=CH\cdot(H/d_{jk})$ is at most the corresponding shift term of \eqref{eq:three-geom}, so the same estimate applies. If some mark $m_b\le\tau$ in the pair or among the local competitors, the crude bound is charged to $b$. Positions are independent of marks, so \eqref{eq:three-moment} and \eqref{eq:three-small} give $\E[(H/d_{jk})\Upsilon\ind_{\{m_b\le\tau\}}\ind_I]\le CV\tau$, and these edges contribute at most $Ch^{-2-7\epsilon_0}r^3\tau=Ch^{-2-10\epsilon_0}r^5$. The three losses are $h^{-6\epsilon_0-5\eta/2}$, $h^{-5\epsilon_0-3\eta/2-9/Q}$ and $h^{-10\epsilon_0}$, each at most $h^{-\nu}$ for $\nu=10\epsilon_0+\frac52\eta+\frac9Q$. This proves \eqref{eq:three-target}. The bound uses no independence of the optimizers, the residual variable $Z$ or the good event from the position and mark kernels: on $\mathcal G$ the indicator of an edge is bounded by one, and $Z$ enters only through H\"older's inequality.
\end{proof}

\begin{remark}
The exponent $\nu$ can be made arbitrarily small by choosing $\epsilon_0,\eta$ small and $Q$ large. The symbol $\kappa$ in $h^{1+\kappa}$ and in \eqref{eq:three-residual} is an exponent fixed in Appendix~\ref{proof:curved-three-exp}, where $\kappa=1/25$, and should not be confused with the cost difference $\kappa_c$.
\end{remark}

% End sections/three_manifolds

% Begin proofs/curved_three_exponential
\clearpage
\section{Absolute quadratic expansion in dimension three}\label{proof:curved-three-exp}
\markright{Appendix~\thesection\quad Absolute quadratic expansion in dimension three}
We prove \cref{thm:intro-three}. The proof compares the optimized graphs on $M$ and the cubic torus using the fixed-count recurrence of \cref{sec:diag-replacement}. The notation and graph conventions agree with \cref{sec:three}.

\subsection{Fixed-count reduction and estimates on the actual optimizers}

Set $h=N^{-1/3}$, $T=\mathbb R^3/\mathbb Z^3$,
$\beta_N(X)=N^{2/3}H_{N,2,\Exp}(X)$ and
$\Delta_N=\beta_N(M)-\beta_N(T)$. Use the replacement at one fixed
physical scale $L=(2N)^{1/3}$. Its background at step $k$ consists of
$2k$ independent sites of mark $E$ and $N-1-k$ independent sites
of mark $2E$, where the $E$'s are unit exponentials. With the common
background mass denoted by $S$, the coincident insertions merge into
one uniform tag $i$ with mass $u$ under the density
\[
 w_{\exp}(u)=e^{-u/2}-e^{-u},\qquad \rho=(S+u)/(2N).
\]
The diagonal Hessian has the factor \(2\) from the mark law by
\cref{prop:resp-tags}.
Use the conductance $a_{jk}=\int_{F_{jk}}dS/\ell_{jk}$ with
$\ell_{jk}=|\nabla(c_j-c_k)|/2$, the Laplacian $A$, and the speed
$b_j=|C_j|+\frac16\sum_k\int_{F_{jk}}\ell_{jk}\,dS$.
Here $c_j=d_X(\cdot,y_j)^2$, except when explicitly using the local
interpolated costs. Put $B=\sum_jb_j$, $p_j=|C_j|$,
$P_t=\exp(-tb^{-1}A)$ as a density relative to $b$, and
$G_N=\int_0^\infty(P_t-1/B)\,dt$. Thus $AG_N(i,\cdot)=e_i-b/B$
and $G_N$ is symmetric.

We use the \(d=3\), \(q=2\) normalization of
\eqref{eq:diag-recurrence}. The good-event and independent-tag
checks below give this recurrence directly for the unjittered
paired diagrams with their own cutoffs. Their analogue of \(D_N\)
agrees up to \(o(1)\) with the average in \eqref{eq:diag}, by the
recurrence comparison in \cref{sec:diag-heat}. The physical Hessian is
\(2(L\rho)^{-1}(e_i-p)^{\mathsf T}A^+(e_j-p)\) in the macroscopic
graph convention of \cref{sec:diag-replacement}.
On these events the speed--volume centering estimate
\begin{equation}\label{expthree:eq:center}
 \big|f^{\mathsf T}A^+(p-b/B)\big|\le CH\|f\|_1
 \qquad(\textstyle\sum_jf_j=0)
\end{equation}
follows from $p-b/B=Aw/(6B)+r$, $|r_j|\le CH^2b_j$, $\sum_jr_j=0$,
$\osc w\le CH$, and the graph gap and heat mixing estimates.
Write $\langle \cdot\rangle_N$ for the expectation averaged over $k$
under the coincident density. Denote by $\mathcal G$ the intersection
of the good events in the two models. The recurrence takes the form
\begin{equation}\label{expthree:eq:rec}
 \Delta_{2N}-2^{2/3}\Delta_N
 =-2(2N)^{-1/3}
 \left\langle\ind_{\mathcal G}\rho^{-1}
       (G_N^M(i,i)-G_N^T(i,i))\right\rangle_N+o(N^{-1/3}).
\end{equation}
In particular it suffices to prove that the expectation in
\eqref{expthree:eq:rec} tends to $\zeta_M(1)-\zeta_T(1)$. The quantitative
positive-time heat convergence in Appendix~\ref{proof:three} is used below.

\paragraph{Good events and their use.}
All errors here are uniform in $k$. A box net of diameter
$O(N^{-1/6})$ and Bernstein on the background give
$\rho=1+O(N^{-1/8})$ and coarse short reach, uniformly for inserted
masses up to $N^{1/8}$. Coarse reach follows by matching in the
boxes and using the two-cycle test near a geodesic midpoint.
This event permits integration of the Hessian at all positive
intermediate masses in the truncated integrals. Bad backgrounds
in the original replacement telescope and large original
insertion marks are handled by the cost bound
$L^2\operatorname{diam}(X)^2$ times the raw mass.
For restrictions on the actual intermediate diagram, the cutoff
$\min_jb_j\ge h^C$ and every further restriction of arbitrarily
high polynomial probability can be removed in inverse pairings of
charges of bounded $\ell^1$ norm. Indeed, while the reach stays
coarse short, Markov contraction up to time one and the uniform
gap thereafter bound all such pairings by $C/b_*$, where
$b_*=\min_j b_j$. By the isoperimetric bound of
\cref{proof:three-s4},
$b_j\ge c\,s_j\min(p_j,1-p_j)^{2/3}$, where $s_j$ is the distance
from $y_j$ to the nearest other site, and $1-p_j$ is at least the
share of any other label $j'$. On the total-mass event $S\asymp N$,
so in macroscopic units
\[
 b_j^{-1}\le CN^{2/3}s_j^{-1}\bigl(m_j^{-2/3}+m_{j'}^{-2/3}\bigr),
\]
with $j'$ a background label from another family. The distance
factor is a function of the positions and the mark factor a
function of the marks. These are independent once the good-event
indicator is dropped, which only increases the upper bound. Fix
$1<u<3/2$. The small-ball bound $\P(s_j\le t)\le CNt^3$ gives
$\E s_j^{-u}\le CN^{u/3}$, and $\E m^{-2u/3}<\infty$ for the
exponential marks, the doubled marks, the independent inserted marks
and the coincident density $w_{\exp}$, which has inverse moments below two.
Summing over the $O(N)$ labels gives
$\|1/b_*\|_{L^{u}}\le\sum_j\|1/b_j\|_{L^u}\le h^{-C'}$ under each
integrated law. H\"older's inequality against a failure probability
$O(h^K)$ with $K$ large then shows that removing the event changes
the averaged macroscopic inverse by $o(1)$.
This also allows use of the common intersection event in
\eqref{expthree:eq:rec}. All such uses keep the coarse background event
until after integrating the differentiated expression.

\paragraph{Near-interpoint reach and the global cost.}
For every $\epsilon_0>0$ and $K>0$ the actual reach in both models
satisfies $H\le H_0=h^{1-\epsilon_0}$ except with probability
$O(h^K)$, simultaneously over the replacement steps, over the tag
positions and over the tag masses in $[0,C_K\log N]$. This is
\eqref{three:eq:near-microscopic-reach}, that is, \cref{prop:cov-reach}
with $d=3$ applied on $M$ and on $T$. Its hypotheses hold as follows.
At step $k$ the background consists of $N-1$ complete families: $k$
independent groups, each with two independent uniform sites and
independent unit exponential marks, and $N-1-k$ coincident groups,
each with two labels at one uniform site carrying a shared unit
exponential mark. Each label is marginally uniform with a marginally
unit exponential mark independent of the locations, and the
dependence inside a coincident group is allowed in
\cref{prop:cov-reach}. The coincident tag, or the two independent
tags, are additional sites at arbitrary positions with masses at
most $C_K\log N$. The event of \cref{prop:cov-reach} is built from
the complete families alone and is uniform over these additions;
hence the bound holds for all tag masses in the truncated range at
once, which is used when we integrate in the tag mass below. Tag
masses above $C_K\log N$ have probability $O(h^K)$ under each of the
integrated laws used below: $w_{\exp}$, the product exponential law and the
exponential laws of rates $\tfrac12$ and $1$.

In dimension three the global estimate in Step~2 of the proof of
\cref{prop:cov-reach} holds without the logarithm. Let $\nu$ be the
normalized target and $\nu_h=e^{h^2\Delta_g}\nu$. Smearing costs
$W_2^2(\nu,\nu_h)\le Ch^2$. The squared mean-zero $H^{-1}(X)$ norm of
a smoothed centered atom is
$\int_{2h^2}^\infty(K_t(a,a)-1)\,dt\le Ch^{-1}$, by the diagonal bound
$Ct^{-3/2}$ for $t\le1$ and the spectral gap. The family variables
$\sum_{j\in f}m_je^{h^2\Delta_g}(\delta_{y_j}-1)$ are independent and
centered, with all moments of their norms bounded by $C_\varpi
h^{-\varpi/2}$. The Hilbert-space moment inequality
\cite[Corollary~2]{Pinelis} and division by $S\ge cN$ give
$\|\nu_h-1\|_{L^{2\varpi}(\Omega;H^{-1})}\le C_\varpi h$, the tags
adding $O(h^{-1/2}N^{-1}\log N)$. Along
$\rho_t=1+(1-(1-t)^2)(\nu_h-1)$ with flux $2(1-t)\nabla\phi$,
$-\Delta_g\phi=\nu_h-1$, the density is at least $(1-t)^2$ and the
action is at most $4\|\nu_h-1\|_{H^{-1}}^2$. Since the cost is bounded
by $\operatorname{diam}(X)^2$ off the total-mass event, for every
$\varpi$,
\begin{equation}\label{expthree:eq:cost}
 \bigl\|W_2^2(\nu,\vol_X)\bigr\|_{L^\varpi}\le C_\varpi h^2,
\end{equation}
uniformly in the steps and the admissible tags. In particular
$\sup_N|\Delta_N|<\infty$.

\paragraph{The independent insertion contribution.}
The independent mixed difference integrates the two mass derivatives
against the product density $e^{-m_i-m_j}$, by the two survival
probabilities. The coarse-background and actual-diagram restrictions
above permit this integration from the positive quadrant. To bound
early times use the same graph estimates as in the paired comparison
below, with $H_0=h^{1-\epsilon_0}$ and the good event that the total
mass is comparable to $N$. The independent tags are uniform,
and their position pair is independent of the two marks. We do
not impose this independence after conditioning on the diagram
or its good event. Write $\bar S$ for the full total mass, background plus inserted
masses ($\bar S=S+u$ in the coincident setup). Since
$b_i\ge v_i=m_i/\bar S$ and $\bar S\le CN$ on the
total-mass event, $b_i\ge ch^3m_i$ and $b_j\ge ch^3m_j$.
For times up to $\tau_b=C H_0^2(1+\log(B/b_*))$, or the deterministic
upper bound $C'H_0^2\log(1/h)$ on this time, the direct Davies
bound is negligible outside distance $C''H_0\log(1/h)$ with
$C''$ large. Inside that distance the contraction bound is
$P_t(i,j)\le(b_i b_j)^{-1/2}$.
The integrated expected contribution is bounded by
$C\tau_bh^{-3}(H_0\log(1/h))^3\le Ch^{2-5\epsilon_0}\log^4(1/h)$,
since the near-pair probability is $O((H_0\log(1/h))^3)$ and
$\E(m_im_j)^{-1/2}<\infty$. This is $o(1)$ because $\epsilon_0<2/5$. From the deterministic burn-in
bound to a time $\tau=h^{\sigma}$ of suitably small fixed
exponent, use the same direct Davies bound \cite{BHY} outside
$C''\sqrt{t\log(1/h)}$. The smoothing bound inside this
distance is $O(t^{-3/2})$, and the volume probability
cancels the power of $t$. The expected integral is at
most $C\tau\log^{3/2}(1/h)$ plus arbitrarily high powers of
$h$. This is \hyperref[step:cov-green-early-times]{Step~6} of the proof of \cref{prop:cov-green} with $d=3$.
The speed centering $1/B$ contributes $O(\tau)$.

Above $\tau$ we use the uniform pointwise comparison
\eqref{eq:cov-heat}, whose error $Ch^{\kappa_1}(1+t^{-11/4})$
integrates to $o(1)$ over $[\tau,C_T\log(1/h)]$ when $\sigma$ is
small, as in \hyperref[step:cov-green-integration]{Step~4} of the proof of \cref{prop:cov-green}. Beyond
$C_T\log(1/h)$ both centered kernels are controlled by their
spectral gaps. For independent uniform $(U,U')$ one has
$\E[\tfrac12K_{t/2}(U,U')-\tfrac12]=0$ and
$\E|\tfrac12K_{t/2}(U,U')-\tfrac12|\le1$ for every $t>0$; only the
marginal law of the tag positions enters here. Hence the
factor $\rho^{-1}=1+O(N^{-1/8})$ changes the continuum time integral
by $O(N^{-1/8}\log(1/h))$, and restoring the good-event indicator,
whose complement has probability $O(h^K)$, costs
$O(h^K\tau^{-3/2}\log(1/h))$ by the supremum bound for the continuum
kernel. The continuum expectation itself vanishes. Thus the averaged
macroscopic inverse response is $o(1)$, with the centering change
\eqref{expthree:eq:center}, and the corresponding physical mixed
difference is $o(L^{-1})$. All the estimates were uniform
in the replacement step.

\paragraph{Macroscopic potentials.}
In the zero spatial mean gauge write the dual envelope as
$-2\varphi$. On the interior of $C_j$ the envelope equals
$d_X(\cdot,y_j)^2-w_j$, so $\nabla\varphi(x)=\log_xT(x)$ for a.e.\ $x$,
where $T$ is the optimal map, $T=y_j$ on $C_j$; on the reach event
$|\nabla\varphi|\le H$. Let $P=(-\Delta_g)^{-1}(\nu-1)$ with zero
mean. We first show
\begin{equation}\label{expthree:eq:linear}
 \|\varphi-P\|_2\le C\Bigl(\int|\nabla\varphi|^4\Bigr)^{1/2}.
\end{equation}
Let $-\Delta_g\psi=\varphi-P$ with zero mean. For each $x$,
$\gamma_x(t)=\exp_x(t\nabla\varphi(x))$ is the minimizing geodesic from
$x$ to $T(x)$, and Taylor's formula along it gives
\[
 \psi(T(x))-\psi(x)=\nabla\psi(x)\cdot\nabla\varphi(x)
 +\int_0^1(1-t)\nabla^2\psi(\gamma_x(t))[\dot\gamma_x,\dot\gamma_x]\,dt .
\]
Integrate in $x$ and use $T_\#\vol=\nu$. Here $\psi\in H^2$ since
$-\Delta_g\psi=\varphi-P\in L^2$, and $H^2\subset C^0$ in dimension three,
so $\psi$ may be evaluated at the atoms of $\nu$; the Taylor formula is first
applied to smooth functions $\psi_k\to\psi$ in $H^2$ and then passed to the
limit (see below). The linear Green term is written throughout as the
distributional pairing $\int\psi\,d(\nu-1)=\int P(-\Delta_g\psi)$, which does
not require $P\in H^1$. With $\int\nabla\psi\cdot\nabla\varphi=\int\varphi(-\Delta_g\psi)$,
this gives
$\|\varphi-P\|_2^2=\int(\varphi-P)(-\Delta_g\psi)=-R$, where
\[
 |R|\le\int_0^1(1-t)\int|\nabla\varphi(x)|^2
        |\nabla^2\psi(\gamma_x(t))|\,dx\,dt .
\]
For $t<1$ the map $x\mapsto\gamma_x(t)$ is, on each $C_j$, the
geodesic homothety of ratio $1-t$ about $y_j$ in a short normal ball;
it is injective there with Jacobian at least $c(1-t)^3$. It is also
injective across cells up to a null set. Suppose
$\gamma_{x_1}(t)=\gamma_{x_2}(t)=z$ with $T(x_k)=y_k$ and
$\ell_k=d(x_k,y_k)$. The triangle inequality through $z$ and two-cycle
monotonicity of the optimal plan give
\[
 \ell_1^2+\ell_2^2\le(t\ell_1+(1-t)\ell_2)^2+(t\ell_2+(1-t)\ell_1)^2
 =\ell_1^2+\ell_2^2-2t(1-t)(\ell_1-\ell_2)^2 .
\]
Hence $\ell_1=\ell_2$ and equality holds in
$d(x_1,y_2)\le d(x_1,z)+d(z,y_2)$. The broken path from $x_1$ through
$z$ to $y_2$ is then minimizing, hence a smooth geodesic, so
$\gamma_{x_1}$ and $\gamma_{x_2}$ have the same position and velocity
at time $t$ and coincide. Consequently the push-forward of volume
under $x\mapsto\gamma_x(t)$ has density at most $C(1-t)^{-3}$, and
Cauchy--Schwarz gives
\[
 |R|\le C\Bigl(\int|\nabla\varphi|^4\Bigr)^{1/2}\|\nabla^2\psi\|_2
 \int_0^1(1-t)^{-1/2}\,dt .
\]
On the closed manifold $\|\nabla^2\psi\|_2\le C\|\Delta_g\psi\|_2
=C\|\varphi-P\|_2$ by the Bochner formula and the Poincar\'e
inequality. For the passage to the limit in the approximation, the uniform convergence
$\psi_k\to\psi$ (by $H^2\subset C^0$) controls the evaluations at the atoms
and hence $\int\psi_k\,d(\nu-1)\to\int\psi\,d(\nu-1)$, while the density bound
$C(1-t)^{-3}$ for the push-forward and the integrable weight $(1-t)^{-1/2}$
bound the remainder uniformly in $k$ by $C\||\nabla\varphi|^2\|_2\|\psi_k\|_{H^2}$.
This proves \eqref{expthree:eq:linear}.

The centered single-atom potential satisfies
$\|(-\Delta_g)^{-1}(\delta_a-1)\|_2^2=\int_0^\infty t(K_t(a,a)-1)\,dt\le C$,
since $tK_t(a,a)\le Ct^{-1/2}$ for $t\le1$ and the gap controls large
times. Write $\nu-1=(S+u)^{-1}\sum_f\sum_{j\in f}m_j(\delta_{y_j}-1)$ plus the
tag terms. The family summands of $P$ are independent and centered in
$L^2(X)$, so orthogonality and \cite[Corollary~2]{Pinelis} give
$\|P\|_{L^p(\Omega;L^2)}\le C_ph^{3/2}$ on the total-mass event; the
tags contribute $O(N^{-1}\log N)$, and $\|P\|_2\le C$ deterministically.
On the reach event
$(\int|\nabla\varphi|^4)^{1/2}\le H_0W_2(\nu,\vol)$, which is
$O(h^{2-\epsilon_0})$ in every moment by \eqref{expthree:eq:cost}.
Off the reach event $\|\varphi\|_2\le C\operatorname{diam}(X)^2$, and
that event has probability $O(h^K)$. Therefore
\begin{equation}\label{expthree:eq:potential}
 Z=1+h^{-3/2}(\|\varphi^M\|_2+\|\varphi^T\|_2),
 \qquad \|Z\|_{L^p}\le C_p,
\end{equation}
for every $p<\infty$, uniformly in the step and in the admissible tag
masses.

\subsection{Coupled affine residuals and removal of the diagonal}

Couple the tags uniformly and couple the background positions by the
common volume chart centered at each tag, extending the chart
identification to a volume isomorphism of the complements. Conditionally
on the tags, each remaining merged label is an independent uniform
draw, and marks are independent of positions. Use the same marks on
both sides. The chart identification can be made measurable using a
Borel choice of local orthonormal frames and a Borel identification
of the spaces with intervals followed by cumulative volume on the
complements. The two optimal diagrams can have different exteriors.

The volume coordinate change from normal coordinates is identity
up to third order. Thus the local difference
$\kappa_c(x,y)=d_M(x,y)^2-|x-y|^2$ is smooth and vanishes to fourth
order in $(x,y)$ at the origin. Its second derivatives are
$O((|x|+|y|)^2)$. In particular $\partial_y\kappa_c(x,x)=0$ yields
\[
 |\kappa_c(x,y_j)-\kappa_c(x,y_b)|\le Cr^2H_0|y_j-y_b|
\]
on the required $CH_0$ neighborhoods within coordinate distance $Cr$
of the tag. This proves the intercept estimate as well as the
separate derivative comparison. Riemannian coarea for a uniform
volume coordinate chart gives ambient Euclidean coarea for the
same level function, by applying both formulas to the volume of
its thin level strips.

Interpolate the costs and their optimal weights affinely, restricting
to a fixed common chart catalogue and testing on strictly interior
balls. At each endpoint $|w_j^X-w_b^X|\le
CH_0|y_j-y_b|+CH_0^2$ by the envelope Lipschitz bound and endpoint
cell contacts. This bound holds for the interpolated weights, and
comparison with an available site within $CH_0$ of any test point
forces every interpolated winner within $CH_0$. Thus interior cells
and faces are those of the buffered local interpolation. Pair level
sets are transverse by the mixed derivative estimate. For fixed
$\theta$, the map $y\mapsto\nabla_xc_\theta(x,y)$ is locally invertible
and injective in a small chart. Collinear triples in this gradient
space give an incidence of dimension ten over the nine-dimensional
triple of sites, so Sard bounds generic fibers by dimension one.
For triples containing the tag fixed by the conditioning, use
the known first gradient $\nabla_xc_\theta(x,0)$ and parametrize
by $(x,v,t)$, of dimension seven over the six dimensions of
the other two sites. A countable chart cover and Fubini in
$\theta$ give area-null multiple ties for a.e. $\theta$, for all
weights in these diagrams.

For the interpolated graph write $v_j^\theta$ for its cell
volumes and define $\ell_{jb}^\theta,a_{jb}^\theta,b_j^\theta$
by the same formulas as above using Euclidean coordinates and
derivatives for the interpolated cost. Put
$\bar b_j=\int_0^1 b_j^\theta\,d\theta$ and
$\overline{\cE}=\int_0^1\cE_\theta\,d\theta$, where
$\cE_\theta(f,g)=\sum_{j<b}a_{jb}^\theta(f_j-f_b)(g_j-g_b)$.

\paragraph{Perimeter and differentiation in the interpolation.}
Use buffered balls throughout and compactly supported spatial tests in
their interior. Each pair gap, divided by its site separation, has
derivative bounded from zero in the fixed direction of the site
difference, since its gradient is that of the corresponding normalized
flat gap up to $O((|z|+P)^2)$ on $B_{2P}(z)$. The same
holds in a fixed larger chart after decreasing its radius. Each level
set is a graph in this direction locally. On a smaller ball its area
is bounded uniformly in the level, by extending the coordinate
cylinders into the buffer and using the change of variables from
the normal coordinate to the normalized gap. In particular all these
sublevel sets have finite perimeter in the interior. Each cell is a
finite intersection of such sublevel sets. At a winning pair tie with
strict inequalities to all other sites, the two open subregions
are precisely the two pair-gap signs. Thus the relevant part of
the cell perimeter is the two-cell face, with normal given by the
pair gradient. Triple ties are area-null for almost every parameter
by the incidence argument above. Parts of pair level sets that fail
a comparison lie outside the corresponding cell perimeter. These facts
give the finite-perimeter divergence formula on each cell with no
terms on chart boundaries for interior cutoffs.

Here is the differentiation argument for a fixed catalogue. Integrate
a bounded smooth spatial test times the product of pair-sublevel
indicators for cell $i$. To compare its value at $\theta$ and
$\theta+t$, telescope the changes one indicator at a time. Each
term is supported in a strip of thickness $O(|t|)$ in the
normalized pair-gap coordinate. More explicitly, on a subcylinder
where $F_\theta=c_\theta(\cdot,y_i)-w_i^\theta-
c_\theta(\cdot,y_j)+w_j^\theta$ is transverse, the affected slab
lies between its level $F_\theta=0$ and the zero of
$F_\theta+t\partial_\theta F_\theta$. In the gap coordinate the
signed slab width divided by $t$ tends to
$-\partial_\theta F_\theta$ evaluated on the reference zero set,
and the Jacobian on that set is the coarea density.
At almost every reference face point no third site ties with $i$.
The unchanged product factors, evaluated at either parameter
or the corresponding strip points, converge to the indicator
that the remaining comparisons are all satisfied. This is
dominated convergence in the graph coordinates, since the finite
catalogue and the interior chart give finite strip constants.
A partition of unity over the compact support proves the moving
face formula for each test. A strip bound before differentiation
gives absolute continuity in $\theta$. For cell volumes use a
cutoff equal to one on the whole interpolated cell when the site
is interior, which is possible by reach. In particular a finite
catalogue is sufficient here and no uniform inverse minimum site
separation is needed.

In the notation $\kappa_j(x)=\kappa_c(x,y_j)$ and $w=w^M-w^T$,
the face velocity for cell $j$ across the $jb$ face is
$(w_j-w_b-\kappa_j+\kappa_b)/(2\ell_{jb}^\theta)$.
The half factor cancels on integrating the derivative of the
equal endpoint capacities. For compactly supported site tests
$\psi$ the resulting equation is
\begin{equation}\label{expthree:eq:local-flux}
 \overline{\cE}(w,\psi)
 =\int_0^1\sum_{j<b}\int_{F_{jb}^\theta}
       \frac{(\kappa_j-\kappa_b)(\psi_j-\psi_b)}
            {\ell_{jb}^\theta}\,dS\,d\theta .
\end{equation}
Only complete interior cells of sites in the support are used
when deriving this identity. The pair-gap estimates and reach
give the bounds needed in what follows with constants independent
of a catalogue and of its minimum separation.

\paragraph{Flux and balance estimates.}
Write $Q_j^\theta=\frac12\nabla_xc_\theta(x,y_j)$ in volume
coordinates. On a face $(Q_j^\theta-Q_b^\theta)\cdot n_j=
\ell_{jb}^\theta$, and within cells $|Q_j^\theta|\le CH$.
For faces meeting a ball of radius $P\ge KH$, use a cutoff
equal to one on that ball, supported in $B_{2P}$ and with
derivative $O(P^{-1})$. Summation of the cell divergences
of $\chi Q_j^\theta$ bounds the sum of $\int\ell_{jb}^\theta$
over those faces by $C(P^3+HP^2)\le CP^3$.
The same bound for the union of cells of sites in $B_P$
uses an enlarged cutoff, since their faces lie a distance at
most $CH$ from their sites. Their volumes sum to at most
$CP^3$ by reach, so $b^\theta(B_P)\le CP^3$. For each label,
\begin{equation}\label{expthree:eq:local-jump}
 \sum_b a^\theta_{jb}|y_j-y_b|^2
  \le C\sum_b\int_{F_{jb}^\theta}\ell_{jb}^\theta\,dS
  \le C b_j^\theta .
\end{equation}

On rescaling $B_P(z)$ to the unit ball use $P^{-2}c_\theta$
for the costs and $P^{-2}w^\theta$ for the geometric weights.
The new reach is $\varepsilon=H/P$, conductances divide by
$P$, and speeds divide by $P^3$. Write
$\omega=C(|z|+P)^2$. In these units
$\operatorname{div}Q_j^\theta=3+O(\omega)$ on cells.
For a site function $g$ supported on a strictly interior ball,
summation of the cell divergences of $g_j^2Q_j^\theta$ gives
a face contribution
\[
 \tfrac12(g_j^2+g_b^2)\ell_{jb}^\theta
 +\tfrac12(g_j^2-g_b^2)(Q_j^\theta+Q_b^\theta)\cdot n_j .
\]
The first term is three times the face part of
$\sum_j b_j^\theta g_j^2$. The second is bounded in
absolute value by
$C\varepsilon\cE_\theta(g)^{1/2}\|g\|_{2,b^\theta}$:
use Cauchy--Schwarz with the face weights
$(\ell_{jb}^\theta)^{-1}$ and $\ell_{jb}^\theta$, then
$(g_j+g_b)^2\le 2(g_j^2+g_b^2)$. Integrate in $\theta$
and apply Cauchy--Schwarz again to obtain
\begin{equation}\label{expthree:eq:local-balance}
 \left|\|g\|_{2,\bar b}^2-
  2\int_0^1\sum_j v_j^\theta g_j^2\,d\theta\right|
 \le C\varepsilon\overline{\cE}(g)^{1/2}\|g\|_{2,\bar b}
   +C\omega\|g\|_{2,\bar b}^2 .
\end{equation}
These inequalities require no lower bound for individual interpolated
volumes. Empty cells contribute no volume or face terms.

\paragraph{One-step compactness in the speed norm.}
Use the rescaled unit ball. Suppose a site function $u$
satisfies $\sum_{y_j\in B_1}\bar b_j u_j^2\le1$ and
$|\overline{\cE}(u,\psi)|\le
\tau\overline{\cE}(\psi)^{1/2}$ for supported interior tests.
Choose a smooth site cutoff $\xi$ equal to one on $B_{3/4}$
and supported in $B_{7/8}$. For small enough $\varepsilon$,
every edge with a nonzero cutoff difference has both endpoints
in $B_1$. On each edge the identity for the cutoff-square
test gives
\[
 \overline{\cE}(\xi u)
 =\overline{\cE}(u,\xi^2u)
   +\int_0^1\sum_{j<b}a^\theta_{jb}u_j u_b(\xi_j-\xi_b)^2\,d\theta .
\]
The last term in absolute value is at most a constant by
\eqref{expthree:eq:local-jump} and $2|u_ju_b|\le u_j^2+u_b^2$.
Applying the product rule for edge differences to $\xi(\xi u)$
bounds $\overline{\cE}(\xi^2u)^{1/2}$ by
$C(\overline{\cE}(\xi u)^{1/2}+1)$. Absorption therefore
bounds $\overline{\cE}(\xi u)$ by $C(1+\tau^2)$.

Let $F^\theta$ be the piecewise constant interpolation of
$\xi u$ on the $\theta$ cells, extended by zero. Its
integrated squared $L^2$ norm is bounded by the speed norm
since $b_j^\theta\ge v_j^\theta$. For small translation
$\zeta=|\zeta|e$, nonzero translation differences only
arise on segments within the spatial buffer. For almost
every such line, face crossings are transverse and finite,
by the area formula for projection onto $e^\perp$ on the
locally finite-area pair surfaces. The area-null exceptional face sets and tangent crossings have zero
projection measure.
Between crossings $e\cdot Q_j^\theta$ has uniformly
bounded derivative. On crossing from cell $j$ to $b$
in the direction $e$ it drops by $\ell_{jb}^\theta
|e\cdot n_j|$. Since the endpoint field values are
$O(\varepsilon)$, the sum of these drops is
$O(|\zeta|+\varepsilon)$. Use weighted Cauchy--Schwarz
on the jumps of $F^\theta$ on the segment with factors
$\ell_{jb}^\theta |e\cdot n_j|$. Integration over segment
starts gives
\begin{equation}\label{expthree:eq:local-translate}
 \|F^\theta(\cdot+\zeta)-F^\theta\|_2^2
 \le C|\zeta|(|\zeta|+\varepsilon)\cE_\theta(\xi u).
\end{equation}
Indeed, for each face the change of variables from a
crossing point and travel distance to a segment start
has Jacobian $|e\cdot n_j|$, canceling the reciprocal
normal factor in the second Cauchy--Schwarz term.

For a fixed smooth test $\phi$, the derivative of
$\int F^\theta\phi$ has absolute value bounded by
$C\varepsilon\|\phi\|_\infty\cE_\theta(\xi u)^{1/2}$.
To see the velocity bound, active labels are separated
by at most $C\varepsilon$. For either endpoint diagram,
take contacts in the two positive-volume cells, within
$C\varepsilon$ of their generators. Testing the winning
comparisons there and using the bounded second cost
derivatives and $\nabla_yc(x,x)=0$ yields each endpoint
weight gap bounded by $C\varepsilon|y_j-y_b|$ in scaled
units. The same order holds for the scaled cost
perturbation gap on the moving face. Divide by the pair
gradient and then use the local summed face flux for
Cauchy--Schwarz in the derivative formula. Integrating
in $\theta$ bounds the test variation by
$C\varepsilon\|\phi\|_\infty(1+\tau)$.

For sequences with $\varepsilon,\omega,\tau\to0$, apply the
last bound to translates of a fixed spatial mollifier.
At fixed mollification radius, the mollified functions
are uniformly close over $\theta$ to their parameter
average. The parameter averages are equicontinuous in
space by the averaged $L^2$ bound. Jensen and
\eqref{expthree:eq:local-translate} bound the integrated squared
mollification error at radius $t$ by $Ct(t+\varepsilon)$.
Consequently a subsequence converges strongly in
$L^2(dx\,d\theta)$ in the interior to a
$\theta$-independent limit $U$, with bounded $L^2$ norm.
This argument gives compactness at fixed mollification
radius first, then lets the radius decrease.

The face consistency for any smooth $\phi$ supported
in $B_{1/2}$ is
\[
 \frac{\phi(y_j)-\phi(y_b)}{\ell_{jb}^\theta}
    =-\nabla\phi(x)\cdot n_j+O_\phi(\varepsilon+\omega).
\]
It follows from Taylor in the site variable on the face,
using $Q_j^\theta-Q_b^\theta=(y_b-y_j)+O(\omega|y_j-y_b|)$.
Use Cauchy--Schwarz with the local summed face flux and
the attained energy bound to make the error vanish after
summing against the jumps of $\xi u$. The main term equals
$-\int F^\theta\Delta\phi$ by the divergence theorem.
The tests involve only edges where $\xi=1$, so the weak
equation implies $\int U\Delta\phi=0$. Thus $U$ is harmonic.

For $\vartheta<1/8$ fixed, let $L$ be the affine Taylor
polynomial of $U$ at zero and set
$g_j=\zeta_0(y_j)(u_j-L(y_j))$ with $0\le\zeta_0\le1$
equal to one on $B_\vartheta$ and supported in
$B_{2\vartheta}$. The cutoff product bound using
\eqref{expthree:eq:local-jump} and the energy on the region
where $\xi=1$ gives $\overline{\cE}(g)=O_\vartheta(1)$.
Also $\|g\|_{2,\bar b}=O_\vartheta(1)$. Its cell
interpolations converge strongly to $\zeta_0(U-L)$,
since replacing smooth sampled multipliers and affine
values by their values within the cells costs $O(\varepsilon)$
in $L^2$. By \eqref{expthree:eq:local-balance}, the limit of
$\|g\|_{2,\bar b}^2$ is thus
$2\int \zeta_0^2 |U-L|^2$. The harmonic interior Hessian
bound and the fixed bound on $\|U\|_2$ make this at most
$C\vartheta^7$ with a constant independent of $\vartheta$.
It follows by contradiction that for any fixed $0<\alpha<1$
there is $\vartheta$ sufficiently small and then a common
threshold for $\varepsilon,\omega,\tau$ such that
\begin{equation}\label{expthree:eq:step-one}
 D_{u,0}(\vartheta)\le\vartheta^{1+\alpha};
 \qquad
 D_{u,z}(r)=\inf_{L\ {\rm affine}}
   \left(r^{-3}\sum_{y_j\in B_r(z)}\bar b_j
                     |u_j-L(y_j)|^2\right)^{1/2}.
\end{equation}
In fact the limiting normalized error is at most
$C\vartheta^2<\frac12\vartheta^{1+\alpha}$ by the
choice of $\vartheta$. The contradiction uses the
actual normalized residual speed norm, so includes
arbitrarily small or zero cell volumes.

\paragraph{Forcing and iteration for the weight difference.}
In physical units with $P\ge KH$, an affine function
$a\cdot(x-z)+c$ sampled at the sites of $B_P(z)$
has speed norm at least
$c_0 P^{3/2}(|a|P+|c|)$, with $c_0>0$.
For each parameter, the cells of these sites cover
$B_{P/2}(z)$, and on this inner ball sampling the affine
function shifts its value by at most $CH|a|$.
The $L^2$ norm of the affine function on that ball is
comparable to $P^{3/2}(|a|P+|c|)$.
Use $v_j^\theta\le b_j^\theta$ and take $K$ large to
absorb the sampling error, then average the squared
lower bound in $\theta$. On the fitting ball
$\osc w\le CH(P+H)$ by the endpoint envelope bound
and the cell contacts. By the local speed mass estimate,
comparison of the minimizing fit $L_P$ with a constant
now gives $|\nabla L_P|\le CH$.

In \eqref{expthree:eq:local-flux} the cost gap is bounded by
$CH(|z|+P)^2|y_j-y_b|$ for the tested faces.
Cauchy--Schwarz using the $CP^3$ sum of $\ell$ bounds
its right side in absolute value by
$CH(|z|+P)^2P^{3/2}\overline{\cE}(\psi)^{1/2}$.
For $L_P$ the leading constant Euclidean normal flux
cancels by the divergence theorem on each complete
interior cell. Its remaining term has the same bound,
with $H$ replaced by $|\nabla L_P|$, by the mixed cost
derivative estimate in the preceding face consistency
calculation. Scale the geometry to the unit ball while
keeping the values of $w-L_P$ fixed. The conductances
are divided by $P$ so the weak forcing in scaled
energy norm is at most $CH(|z|+P)^2P$. The residual
weighted $L^2$ norm on the unit ball is exactly
$D_{w,z}(P)$. If this is nonzero and the normalized
forcing is below the threshold, apply \eqref{expthree:eq:step-one}.
In the other regime use
$D_{w,z}(\vartheta P)\le\vartheta^{-3/2}D_{w,z}(P)$
and bound $D_{w,z}(P)$ by the forcing divided by the
threshold. If $D_{w,z}(P)=0$, the smaller excess
is zero by the same restriction bound. This gives
\[
 D_{w,z}(\vartheta P)\le
 \vartheta^{1+\alpha}D_{w,z}(P)+CH(P^3+|z|^2P).
\]
A small chart and $P\ge KH$ at the tested scales ensure
the two geometry thresholds. Iteration and the two
geometric series, with exponents $3>1+\alpha>1$,
yield, for $KH\le r\le R$,
\begin{equation}\label{expthree:eq:affine-campanato}
 D_{w,z}(r)\le
 C(r/R)^{1+\alpha}(D_{w,z}(R)+HR^3)+CH|z|^2r .
\end{equation}
For intermediate radii use the restriction bound from the
next larger discrete radius, which is at most $r/\vartheta$.
All the cutoffs used in the iteration are supported
in the fixed initially buffered region. The constants
do not involve the number of sites or their minimum
mass or separation.

For initial
radius $R=h^{2/25}$, the endpoint contact gives
$w_j^X=2\varphi^X(y_j)+O(H_0^2)$ in the specified gauge.
The same approximation holds with any point of an interpolated
cell or face in place of $y_j$. The volume part of the initial
norm bound follows by integration. For the face part, sum
the flux of $Q_j^\theta\chi(|\varphi^X|^2+H_0^4)$, where
$\chi$ is supported in the doubled ball, equals one on the
relevant faces and has derivative $O(R^{-1})$. Its divergence
is bounded in integral by $C(\|\varphi^X\|_2^2+H_0^4 R^3)$,
using $|\nabla\varphi^X|\le CH_0$ and
$H_0^2|\varphi^X|\le C(|\varphi^X|^2+H_0^4)$.
Thus the initial averaged-speed normalized affine excess is
at most $C(R^{-3/2}h^{3/2}Z+H_0^2)$.

Choose $s=h^{1-\eta}$ with fixed small $\eta>\epsilon_0>0$ and
apply \eqref{expthree:eq:affine-campanato} with $\alpha=49/50$. Uniformly for
centers $z$ in the comparison chart, the excess at a fixed
multiple of $s$ is bounded by
\begin{equation}\label{expthree:eq:D}
 D_{w,z}(Cs)\le C(h^{3+\kappa}Z+H_0|z|^2s),
 \qquad \kappa=1/25.
\end{equation}
The curvature exponent from $H_0R^3(s/R)^{1+\alpha}$ is
$3.0616-\epsilon_0-1.98\eta$, the initial potential exponent
is $3.2016-1.98\eta$, and the initial $H_0^2$ term is smaller.
The affine slope is at most $CH_0$. To pass to the individual
mass residuals we bound the averaged speed from below. Fix a label
$j$ with $|y_j-z|\le Cs$, let $\mathsf Q_j$ be the ball of radius
$CH_0$ about $y_j$, which contains the $j$ cells for all $\theta$ by
reach, and put $\varepsilon_j=C(|z|+s+H_0)^2H_0$. Let $\Lambda$ be
the labels $b$ with $|y_j-y_b|\le KH_0$. For $K$ large every other
label loses its comparison with $j$ on $\mathsf Q_j$ at every
$\theta$, by the endpoint bound $|w_j^\theta-w_b^\theta|\le
C(H_0|y_j-y_b|+H_0^2)$. For $b\in\Lambda$ the flat pair function
$\lambda_{jb}(x)=|x-y_j|^2-|x-y_b|^2$ is affine with gradient of norm
$2|y_j-y_b|$, and on $\mathsf Q_j$ the cost-gap estimate gives
$|\kappa_c(x,y_j)-\kappa_c(x,y_b)|\le\varepsilon_j|y_j-y_b|$. Thus
the curved cell is contained in the convex set
$\{x\in\mathsf Q_j:\lambda_{jb}-w_j^M+w_b^M\le\varepsilon_j|y_j-y_b|,
\ b\in\Lambda\}$ and the flat cell in the same set with
$w^T$ and tolerance zero. Since these constraints are affine and the
weights interpolate affinely, the Minkowski combination
$(1-\theta)C_j^T+\theta C_j^M$ lies in the convex set
\[
 \mathsf K^\theta=\bigl\{x\in\mathsf Q_j:\ \lambda_{jb}(x)-w_j^\theta+w_b^\theta
  \le\theta\varepsilon_j|y_j-y_b|,\ b\in\Lambda\bigr\}.
\]
Both endpoint cells have volume $p_j$, so the Brunn--Minkowski
inequality gives $|\mathsf K^\theta|\ge p_j$; the curved cell need not
be convex. On the inner parallel set of $\mathsf K^\theta$ at
distance $\varepsilon_j$ each constraint holds with margin
$2\varepsilon_j|y_j-y_b|$, which absorbs both the tolerance and the
term $\theta(\kappa_c(x,y_j)-\kappa_c(x,y_b))$ of the interpolated
cost. This inner set therefore lies in the interpolated cell
$C_j^\theta$. A convex subset of a ball of radius $CH_0$ has
perimeter at most $CH_0^2$, so the inner set has volume at least
$p_j-C\varepsilon_jH_0^2$. Hence
\[
 \bar b_j\ge\int_0^1v_j^\theta\,d\theta
 \ge p_j-C(|z|+s+H_0)^2H_0^3 .
\]
On the total-mass event $p_j\ge ch^3m_j$. Hence when
$m_j>C_*r^2(H_0/h)^3$, $r\ge s$ and $|z|\le Cr$, the
averaged speed is at least $c h^3 m_j$. Let $\ell_z$ be the affine
fit attaining $D_{w,z}(Cs)$. The definition of $D_{w,z}$ gives
$\bar b_j|w_j-\ell_z(y_j)|^2\le(Cs)^3D_{w,z}(Cs)^2$, and therefore
\[
 |w_j-\ell_z(y_j)|\le C(s/h)^{3/2}m_j^{-1/2}
                (h^{3+\kappa}Z+H_0r^2s)
 \quad (|y_j-z|\le Cs).
\]
For the score below we use this with $z=0$, where the curvature
term in \eqref{expthree:eq:D} vanishes and the mass threshold is
$C_*s^2(H_0/h)^3$.

Choose four disjoint small balls about a regular centered
tetrahedron of radius $2s$. Each has background mark sum
comparable to $Ns^3$ and count at most $CNs^3$, except with
superpolynomial failure. In each assign weights proportional
to the marks with a block coefficient given by the barycentric
coefficients of zero for the four block centroids. These
coefficients are nonnegative, since small perturbations of
the tetrahedron keep zero strictly inside. The resulting
$\lambda\ge0$ satisfies $\sum_j\lambda_j=1$,
$\sum_j\lambda_j y_j=0$, and $\lambda_j/b_j^X\le Cs^{-3}$
on the good total-mass event. It is fixed as $u$ varies.

Let $F_X(u)=(e_i-\lambda)^{\mathsf T}w^X(u)$.
With center $z=0$, the erosion bound applies to each label of
mass at least $h^{19/10}$, since $s^2(H_0/h)^3=o(h^{19/10})$.
By annihilation of the same affine function in both diagrams,
the large-mass contribution to $|F_M-F_T|$ is bounded by
\[
 C h^{3+\kappa-3\eta/2}Z
       (m_i^{-1/2}+\textstyle\sum_{j\in\mathrm{supp}\lambda}
                                              \lambda_j m_j^{-1/2}).
\]
The weighted sum is bounded by a constant by the block
count-to-mass ratios and Cauchy--Schwarz. H\"older handles
$m_i^{-1/2}$ under either exponential tag law. The total
$\lambda$-mass of small labels is $O(h^{19/10})$ and the
probability of a small tag under either law is $O(h^{19/10})$.
The deterministic residual of any such label is
$CH_0s$. The contact and affine slope bounds give this
oscillation on the entire fitting ball, and the residual
has zero averaged-speed mean there by minimization over
the affine intercept. Thus uniformly
under each of these two laws
\begin{equation}\label{expthree:eq:score}
 \E |F_M(u)-F_T(u)|=o(h^3).
\end{equation}
On the bad probability events use the diameter bound for a
projection of the endpoint weights. Set both observables to
zero on tetrahedron selection failure.

Differentiate the endpoint volume equations on the coarse
short-contact background event for $0<u\le N^{1/8}$. With the
same $\lambda$ at every $u$, the exact identity is
\[
 N F_X'(u)=\rho^{-1}(e_i-\lambda)^{\mathsf T}A_X^+(e_i-p^X).
\]
Centering by \eqref{expthree:eq:center} gives
$\rho^{-1}(G_N^X(i,i)-\sum_j\lambda_jG_N^X(j,i))+O(H_0)$
on the good events. In the derivative integral against $w_{\exp}$
remove all restrictions except the coarse background event,
tetrahedron selection and the positive cutoff interval, by the
inverse-speed bounds above. Integration by parts then removes
the derivative. The boundary at zero vanishes by $w_{\exp}(0)=0$
and deterministic bounded weight oscillation for $u>0$.
The upper boundary is exponentially small. Since
$-w_{\exp}'(u)=\frac12e^{-u/2}-e^{-u}$, \eqref{expthree:eq:score} makes the
signed derivative integral multiplied by $N$ tend to zero.
With $\mathcal O_X=\sum_j\lambda_jG_N^X(j,i)$ this proves
\begin{equation}\label{expthree:eq:off}
 \left\langle\ind_{\mathcal G}\rho^{-1}
 (G_N^M(i,i)-G_N^T(i,i))\right\rangle_N
 =\left\langle\ind_{\mathcal G}\rho^{-1}(\mathcal O_M-\mathcal O_T)
 \right\rangle_N+o(1).
\end{equation}

\subsection{Paired Green comparison}

\paragraph{Choice of scales.}
First use the preliminary reach bound $H\le h^{1/2}=N^{-1/6}$, which follows from the fine reach event $H\le H_0=h^{1-\epsilon_0}$ established above, and
the polynomial speed event $b_*\ge N^{-C_0}$. These are the
hypotheses of \cref{proof:three-s5}, with
$c_0=1/6$; that section provides $\gamma>0$ and the separated Green
estimate \eqref{three:eq:sep-green} at separations at least
$\delta_N=N^{-\gamma/4}=h^{3\gamma/4}$. Choose $0<a<3\gamma/4$ and set
$\delta=h^a$. Since $c\delta\ge\delta_N$ for large $N$, for every
fixed $c>0$ one has on the speed event
\begin{equation}\label{expthree:eq:sep}
 \sup_{d_X(y_j,y_b)\ge c\delta}
 |G_N^X(j,b)-G_X(y_j,y_b)|=o(1),\qquad X=M,T.
\end{equation}
The estimate is deterministic and uniform over all diagrams
satisfying the two hypotheses, hence over all entries, including
heat rows started at the environment-dependent compensation sites
introduced below. Take $a$ further small so that
$H_0\delta^{-C}=o(1)$ for the fixed power $C$ in the smooth-test
consistency used in the commutator below.
Then choose $\eta$ small, $0<\epsilon_0<\eta/10$ smaller, and
$Q$ large. With
\[
 \nu=10\epsilon_0+\tfrac52\eta+9/Q,
\]
we require
\[
 3\nu+2\eta<a,\qquad 3\nu+3\eta<\kappa,\qquad
 1-\nu-\tfrac92\eta>0,
\]
together with the inequalities of the previous subsection:
$\epsilon_0+1.98\eta<0.0216$ in \eqref{expthree:eq:D},
$2\eta+3\epsilon_0<1/10$ for the mass threshold $h^{19/10}$, and
$\kappa>3\eta/2$ in the score estimate. For instance
$\eta<\min\{a,\kappa\}/100$, $\epsilon_0=\eta/20$ and $Q>90/\eta$
give $\nu<3.1\eta$ and all these inequalities. The condition
$\epsilon_0<\eta/10$ also places the smoothing time
$CH_0^2\log(1/h)$ below $h^{2-\eta/2}$, which is used below.

\paragraph{Conductance estimate for the actual pair.}
We apply the annular comparison \cref{prop:three-annular}, proved
in \cref{sec:three}, to the coupled catalogue with $H=H_0$, and check
its hypotheses on the intersection of the good events.
Hypothesis~(a) is the near-interpoint reach in both models; adding
the affine fit to the flat weights translates the flat cells by
$-\nabla\ell_j/2$ with $|\nabla\ell_j|\le CH_0$, and undoing this
translation before locating a winner keeps a fixed enlarged
$CH_0$-catalogue complete. Hypothesis~(b) is the pointwise residual
bound above, with $\ell_j=\ell_{y_j}$, threshold
$\tau=C_*r^2(H_0/h)^3$ and the variable $Z$ of
\eqref{expthree:eq:potential}, which has all moments. Hypotheses~(c)
and~(d) are the mixed-derivative, coarea and cost-gap estimates for
$\kappa_c$ proved at the beginning of this subsection. Hypothesis~(e)
holds because, conditionally on the tag, the coupled background
labels are independent uniform points of the volume chart with
independent marks of law $E$ or $2E$, while the tag sits at the
origin with mark density $w_{\exp}$. The proof of \cref{prop:three-annular}
uses no independence between the optimizers, the residual variable
or the good event and the position and mark kernels: $Z$ enters only
through H\"older's inequality. The possible tag singularity is
$m_i^{-3/2}$, with a moment strictly above one since $w_{\exp}(u)=O(u)$, and
$\E[(1+m_i^{-1})\ind_{m_j\le t}]\le Ct$ for all labels,
including the tag. Therefore for $s\le r\le C\delta$,
\begin{equation}\label{expthree:eq:ann}
 \E\left[\ind_{\mathcal G}
  \sum_{\substack{|y_j|\le Cr\\j\ne b}}|a_{jb}^M-a_{jb}^T|\,\Gamma\right]
 \le Ch^{-2-\nu}r^3(r^2+h^{1+\kappa}),
 \quad \Gamma=1\text{ or }1+m_i^{-1}.
\end{equation}
The sums include every edge present in either graph. Their
endpoints are at distance at most $CH_0$ in the common chart.

\paragraph{Green bounds at and away from the core.}
Use $U_N=G_N^M(i,\cdot)$ and
$V_N=\sum_j\lambda_jG_N^T(j,\cdot)$ on the common catalogue
where they are tested. The core is a ball of a sufficiently
large fixed multiple of $s$ containing the tag and all
compensation sites, with a further margin to cover crossing
edges. In the core, and in fact globally, the bounds are
\begin{equation}\label{expthree:eq:core}
 \|U_N\|_\infty\le Ch^{-1-\eta/2}(1+m_i^{-1}),\qquad
 \|V_N\|_\infty\le Cs^{-1}.
\end{equation}
For $U_N$, integrate the initial density bound $1/b_i$ up
to time $h^{2-\eta/2}$ and use smoothing thereafter.
For $V_N$, integrate the initial bound
$\|\lambda/b^T\|_\infty\le Cs^{-3}$ up to time $s^2$
and use smoothing thereafter. Both include the integrated
centered mixing bound for large times.

Away from the core, at distance comparable to $r\ge Cs$,
one has $|U_N|+|V_N|\le C/r$ and, for sites at distance
at most $CH_0$ (including when they are not adjacent in
the tested graph),
\begin{equation}\label{expthree:eq:grad}
 |(U_N)_j-(U_N)_b|+|(V_N)_j-(V_N)_b|
 \le C h^{-\nu}s/r^2.
\end{equation}
Here the heat smoothing holds by time $h^{2-\eta/2}$,
since $H_0^2(1+\log(B/b_*))=o(h^{2-\eta/2})$. In the dyadic
Davies iteration with terminal time of this order and
starting time $t\le r^2$, the terminal distance decrement
divided by $H_0$ is bounded below by
$c r^{1/2}h^{(2-\eta/2)/4}/H_0
\ge c h^{-5\eta/8+\epsilon_0}$. Thus the sub-Gaussian
alternative and the terminal factor with polynomial
$1/b_*$ are superpolynomially small. The other alternative
gives the Gaussian factor $e^{-cr^2/t}$, with the smoothing
prefactor, above burn-in. Below a fixed multiple of burn-in
the direct Davies bound \cite{BHY} has a polynomially large exponent,
as $r^2\gg h^{2-\eta/2}$ and $r/H_0$ grows polynomially.
Bisection yields the heat density bounds for separated
sites. Integration up to $r^2$ and then smoothing and
mixing give the $C/r$ Green bound.

For \eqref{expthree:eq:grad} it remains to transfer affine compactness
to each physical graph and to evaluate it at individual sites.
Take a ball of radius $P$ centered in a source-free comparison
region, using volume-preserving normal coordinates centered
at that ball. The curved graph has the same conductances
as those computed by Euclidean coarea in the volume coordinates.
Indeed, for the pair gap $F$ the chart form of the Riemannian
coarea identity is $dS_g/|\nabla_g F|=dS_e/|\nabla_e F|$:
both sides arise by changing the volume variable normal to the
same level, and the coordinate volume forms agree. The
Riemannian face product $\ell_g dS_g$ equals its coordinate
counterpart $\ell_e dS_e$ multiplied by
$|\nabla_g F|^2/|\nabla_e F|^2=1+O(P^2)$
on the buffered ball. Hence the Riemannian and coordinate
speeds differ by a relative $O(P^2)$ there. The speed includes
the same coordinate volume term in both cases.
In the flat graph centered flat coordinates give exact equality
throughout.

For a single graph omit the $\theta$ integral in the proofs
of \eqref{expthree:eq:local-jump} and \eqref{expthree:eq:local-balance}
with $\omega=CP^2$. The conductances agree exactly and
the relative speed difference adds at most
$CP^2\|g\|_{2,b}^2$ to the right of the balance estimate,
so both estimates hold with the actual Riemannian speed.
The local speed mass estimate follows from the same
cutoff bound and speed transfer. Use the actual speed
for the initial unit norm and in the cutoff energy
bound. For just one cell interpolation,
\eqref{expthree:eq:local-translate} and spatial mollification
alone give strong local $L^2(dx)$ compactness.
No motion estimate is needed. The limit is harmonic
by the same face consistency using exact transfer of
conductances. Finally the transferred speed balance
gives the limiting affine error in the actual speed norm
as in the proof of \eqref{expthree:eq:step-one}. This proves
the one-step improvement with constants uniform over
single graphs in centered charts, using the same geometry
thresholds and no random inputs.

Let now $f=U_N$ or $V_N$, and center a source-free
ball at one of the two sites, with $P_0=cr$ for a small
fixed $c$. The other site is within $CH_0$ of this
center. Increase the fixed ratio defining the core if
necessary so all the scales used fit inside the
source-free ball for $r\ge Cs$. There $Af=-b/B$.
For tests supported in $B_P$ at the scales of this iteration,
the support speed is at most $CP^3$ and in particular
below half the total. Faber--Krahn therefore gives
\[
 |\langle Af,\psi\rangle|
 \le CP^{3/2}\|\psi\|_{2,b}
 \le CP^{5/2}\cE(\psi)^{1/2}.
\]
In this application $\min\{b(\operatorname{supp}\psi)^{-2/3},
H_0^{-2}\}\ge c P^{-2}$ since $P\gg H_0$.
For the affine fit with slope $a_P$, Euclidean constant
normal flux cancels on each complete interior cell.
The mixed derivative defect $O(P^2)$ and local summed
flux $O(P^3)$ bound its weak forcing in physical units
by $C|a_P|P^{7/2}$ times the square root of the energy.
Dividing by $P^{1/2}$ when rescaling gives normalized
forcing $C(P^2+|a_P|P^3)$ for the residual before dividing
by its speed excess. As for the two-graph iteration, if
forcing divided by the excess is too large, the elementary
restriction estimate gives the same one-step bound after
increasing its additive constant.

At discrete radii $P_n=\vartheta^nP_0$ denote the excess
and affine slope by $D_n,a_n$. Use the centered chart
above for every radius, stopping at $P_m$ of order $s$
with comparison ball radius large enough compared with
both the jump size and the separation of the two starts.
The uniform one-step estimate yields
\[
 D_{n+1}\le\vartheta^{1+\alpha}D_n+
     C(P_n^2+|a_n|P_n^3).
\]
The affine sampling lower bound on $B_{P_{n+1}}$ holds
for a single graph because its cells cover the inner
half-ball and $b_j\ge v_j$. Apply it to the difference
of the two sampled fits, whose norm there is bounded
by the two residual norms. Since $\vartheta$ is fixed,
\[
 |a_{n+1}-a_n|\le C(D_n+D_{n+1})/P_n.
\]
Write $S_m=\sum_{n\le m}D_n/P_n$ and
$A_m=\max_{n\le m}|a_n|$. Dividing the recurrence by
$P_{n+1}$ and summing the geometric series gives
$S_m\le C(D_0/P_0+P_0+P_0^2 A_m)$.
The increments yield $A_m\le|a_0|+CS_m$.
Choose the initial chart small to absorb the $P_0^2 A_m$
term. The separated Green bound $|f|\le C/r$ on the
initial ball gives $D_0\le C/r$ and $|a_0|\le C/r^2$
by comparison with a constant and affine sampling.
It follows that $S_m+A_m\le C/r^2$. Subtract the mean
$\bar f$ with respect to the actual speed on the
final ball. Since the affine slope there is at most
$C/r^2$ and the speed mass is at most $Cs^3$,
\[
 \left(\sum_{B_{P_m}}b_j|f_j-\bar f|^2\right)^{1/2}
 \le Cs^{5/2}/r^2.
\]
This mean is a common comparison value for both starts,
regardless of adjacency.

Stop the walk upon exiting the comparison ball and take
time $t=s^2h^{\eta/2}$, which exceeds burn-in. Both
starts are a fixed fraction of the radius from its
boundary. The probability of exit by $t$ is
superpolynomially small. Indeed, after exit there is
probability $1-o(1)$ to be outside the concentric
half-radius ball at time $2t$, by the separated heat
tail estimate uniformly over remaining times in $[t,2t]$.
From either original start that event at $2t$ has
superpolynomially small probability. The stopped
formula for $Af=-b/B$ has a forcing error $O(t)$ and
a superpolynomial stopping error by the polynomial
global Green bound on the good event. Cauchy--Schwarz
with the time-$t$ heat density costs
$O(t^{-3/4}s^{3/2})=O(h^{-3\eta/8})$ times the normalized
oscillation. The forcing term $t$ is smaller than
$s/r^2$. Since $\nu\ge 5\eta/2$, this proves
\eqref{expthree:eq:grad}.

\paragraph{Cutoff and comparison of the two equations.}
Let $\chi$ be a sampled smooth radial cutoff equal to one
on $B_{\delta/2}$ and supported in $B_\delta$ with
derivatives of order $k$ at most $C_k\delta^{-k}$.
The annulus $B_\delta\setminus B_{\delta/2}$ containing the
support of $\nabla\chi$, enlarged by $CH_0$, is called the outer
annulus.
All its graph tests are defined on the common catalogue
and extended by zero as needed. For any two local site
functions $f,g$ put
\[
 C_T(f,g)=\sum_{j<b}a^T_{jb}(\chi_j-\chi_b)(f_j g_b-f_b g_j).
\]
The two Laplacian equations and expansion edge by edge
give the exact identity
\begin{align}
 (V_N)_i-\lambda^{\mathsf T}U_N
  ={}&(\cE_M-\cE_T)(U_N,\chi V_N)+C_T(U_N,V_N)\notag\\
    &+\langle b^M/B_M,\chi V_N\rangle
       -\langle b^T/B_T,\chi U_N\rangle.\label{expthree:eq:comm}
\end{align}
Outside the core, either cross-speed term has size
$O(\delta^2)$ by the annular supremum $C/r$ and the
speed mass bound $Cr^3$. Inside the core, use speed mass
$O(s^3)$ times \eqref{expthree:eq:core}. These products tend to
zero in mean since $\E_q[m_i^{-1}]<\infty$.

On an annulus of radius comparable to $r$ between the
core and the outer annulus, both tested differences
are bounded by $Ch^{-\nu}s/r^2$. On the outer annulus the
cutoff derivative costs $CH_0/\delta$, times $C/r$, and
satisfies the same difference bound. By \eqref{expthree:eq:ann}
the annular expected absolute energy difference is at most
\[
 C h^{-3\nu-2\eta}(r^2+h^{1+\kappa})/r.
\]
Summing a dyadic partition bounds it by
$Ch^{-3\nu-2\eta}(\delta+h^{1+\kappa}/s)=o(1)$.
In the core, \eqref{expthree:eq:core} and \eqref{expthree:eq:ann} with
$\Gamma=1+m_i^{-1}$ bound the expected absolute energy
difference by
\[
 C h^{-3-\nu-\eta/2}s^2(s^2+h^{1+\kappa})
  =O\big(h^{1-\nu-9\eta/2}+h^{\kappa-\nu-5\eta/2}\big)
  =o(1).
\]
Both estimates also hold with the bounded factor
$\rho^{-1}$.

\paragraph{Evaluation of the commutator.}
On the outer annulus replace the two graph functions by
sampled smooth functions $U(z)=G_M(y_i,\Psi(z))$ and
$V(z)=G_T(0,z)$, where $\Psi$ is the volume chart.
The errors are $o(1)$ uniformly there by \eqref{expthree:eq:sep}
and, for $V$, by the continuum error $O(s/\delta^2)$
from moving the pole by $O(s)$. To justify these
replacements, the coefficient of a perturbation
at $j$ in the first argument with second argument $f$
is $\sum_b a^T_{jb}(\chi_j-\chi_b)f_b$.
Write this as $f_j(A_T\chi)_j$ plus the product
difference term. The total absolute coefficient is
at most
\[
 \|f\|_{\infty,\mathrm{out}}\sum_j |(A_T\chi)_j|
 +2\cE_T(\chi)^{1/2}\cE_T(f;\mathrm{out})^{1/2}.
\]
In the flat graph exact affine precision on each
complete cell gives
$\sum_ba^T_{jb}(y_b-y_j)=0$ by integration of the
outward normal. Taylor and the edge second-moment
bound give $|(A_T\chi)_j|\le C\delta^{-2}b_j^T$ on
the outer annulus, hence their sum is $O(\delta)$.
Moreover $\cE_T(\chi)=O(\delta)$, and
$\cE_T(V_N;\mathrm{out})=O(\delta^{-1})$ by testing
its equation with $\xi^2V_N$ for an enlarged outer annulus
cutoff $\xi$. The forcing term is $O(\delta^2)$ and
the product-rule error is $O(\delta^{-1})$ by the
supremum bounds there. For sampled $U$ its smooth
gradient bound gives the same energy bound. This
controls the total coefficient uniformly. For the
second replacement use antisymmetry of $C_T$.
Consequently $C_T(U_N,V_N)=C_T(U,V)+o(1)$.

For the smooth profiles, the flat flux consistency
gives
\[
 C_T(U,V)=\int (V\nabla U-U\nabla V)\cdot\nabla\chi\,dz+o(1).
\]
To see this directly, extend the profiles with smooth
cutoffs outside an enlarged outer annulus. Apply face
consistency and the divergence formula to
$\cE_T(U,\chi V)-\cE_T(\chi U,V)$ with the sampling
error estimated by reach. Smooth norms of the extensions
cost fixed powers of $\delta^{-1}$ and $a$ was chosen
small enough that $H_0\delta^{-C}=o(1)$.

Set $F(z)=(4\pi|z|)^{-1}$ and let
$m_X(x)=\lim_{y\to x}\bigl(G_X(x,y)-(4\pi d_X(x,y))^{-1}\bigr)$ be the
Robin mass of $X$. On this outer annulus,
$U=F+m_M(y_i)+O(\delta^{\gamma'})$ and
$V=F+m_T(0)+O(\delta^{\gamma'})$ for some fixed
$\gamma'>0$, with gradient errors $O(\delta^{\gamma'-1})$.
Subtract the radial singularity in geodesic normal
coordinates to obtain the value bound by elliptic
$W^{2,p}$ regularity for $3/2<p<3$, since the
remainder forcing is $O(|z|^{-1})$. On rescaled
annuli the gradient bound follows by interior elliptic
estimates. The volume chart differs by $O(|z|^3)$,
which keeps these bounds after decreasing $\gamma'$
if necessary. The only order-one term in the integral
is $(m_T(0)-m_M(y_i))\int\nabla F\cdot\nabla\chi$.
This last integral equals one, since $-\Delta F=\delta_0$ and
$\chi=1$ near the origin. Hence uniformly on
the good events
\[
 C_T(U_N,V_N)=m_T(0)-m_M(y_i)+o(1).
\]

By \eqref{expthree:eq:comm}, the previous estimates, and $\rho\to1$
uniformly on the good events, the expectation on the
right of \eqref{expthree:eq:off} tends to
$\int_M m_M\,dV-m_T(0)$. The tag is uniform before restriction to
the good events, whose complement has probability $O(h^K)$, and
$m_M$ is bounded, so restoring the indicator costs $o(1)$.

It remains to identify the Robin masses. Write
$E_t(r)=(4\pi t)^{-3/2}e^{-r^2/4t}$, so that
$\int_0^\infty E_t(r)\,dt=(4\pi r)^{-1}$, and
$G_X(x,y)=\int_0^\infty(K_t(x,y)-1)\,dt$ for $x\ne y$. Hence
\[
 G_X(x,y)-\frac1{4\pi d}
 =\int_0^1\bigl(K_t(x,y)-E_t(d)\bigr)dt-1
  +\int_1^\infty(K_t(x,y)-1)\,dt-\int_1^\infty E_t(d)\,dt ,
 \qquad d=d_X(x,y).
\]
By the local heat parametrix,
$|K_t(x,y)-E_t(d)|\le Ct^{-1/2}+Cd^2t^{-3/2}e^{-d^2/Ct}$ for $t\le1$;
the second term integrates to $O(d)$, so dominated convergence
applies as $y\to x$. Since
$\int_1^\infty(4\pi t)^{-3/2}dt=2(4\pi)^{-3/2}$,
\[
 m_X(x)=\int_0^1\bigl(K_t(x,x)-(4\pi t)^{-3/2}\bigr)dt-1
 +\int_1^\infty(K_t(x,x)-1)\,dt-2(4\pi)^{-3/2}.
\]
On the other hand, for $\Re s>3/2$,
$\Gamma(s)\zeta_X(s)=\int_0^\infty t^{s-1}(\Tr e^{t\Delta_g}-1)\,dt$.
Splitting at $t=1$ and subtracting $(4\pi t)^{-3/2}$ on $(0,1)$ gives
the continuation to $s=1$, where $\int_0^1t^{s-1}(4\pi t)^{-3/2}dt$ and
$-\int_0^1t^{s-1}dt$ continue to $-2(4\pi)^{-3/2}$ and $-1$. Integrating
the formula for $m_X$ over the unit-volume manifold therefore gives
$\int_X m_X\,dV=\zeta_X(1)$. For the torus $m_T$ is constant, so
$m_T(0)=\zeta_T(1)$. Consequently
\begin{equation}\label{expthree:eq:robin}
 \Bigl\langle\ind_{\mathcal G}\rho^{-1}(\mathcal O_M-\mathcal O_T)\Bigr\rangle_N
 \longrightarrow\zeta_M(1)-\zeta_T(1).
\end{equation}

\subsection{Fixed-count conclusion}

By \eqref{expthree:eq:off} and \eqref{expthree:eq:robin}, the signed
diagonal in \eqref{expthree:eq:rec} tends to
\(\zeta_M(1)-\zeta_T(1)\). The left side of that recurrence is
\((2N)^{2/3}\) times the doubling difference of the signed normalized
cost. Since \((2N)^{2/3}/N=2(2N)^{-1/3}\), the sign and factor are
those of \eqref{eq:diag-recurrence}. Applying \eqref{eq:diag-dyadic}
with \(q=2\) gives
\[
 \beta_N(M)=\beta_N(T)+2\bigl(\zeta_M(1)-\zeta_T(1)\bigr)N^{-1/3}
 +o(N^{-1/3}).
\]
For exponential marks the cubic torus satisfies
$\beta_N(T)=e_3+2\zeta_T(1)N^{-1/3}+o(N^{-1/3})$, by
\cref{quadratic:thm:main} in Appendix~\ref{proof:quadratic}, since the nonzero eigenvalues of $T$ are
$4\pi^2|k|^2$ and so $Z_3(1)/(2\pi^2)=2\zeta_T(1)$; the same expansion
follows from \cref{cor:cov-flat} with $q=2$. This gives the claimed
expansion on $M$.

Applying the expansion on $D_1$ at count $rN$ and on $M$ at count
$N$ also gives \eqref{eq:cov-main} for exponential marks in dimension
three. The bulk terms cancel in $\beta$, and
$Z_{D_1}=r^{-2/3}Z_D$ by \cref{lem:cov-homothety}.

% End proofs/curved_three_exponential

% Begin proofs/power_endpoints
\clearpage
\section{Exponential-mark allocations at distance and concave costs}\label{proof:power-endpoints}
The distance proof includes the separate three-dimensional potential
and stiffness estimates. For $0<p<1$ the weighted graph estimates
give the expansion in $d\ge4$.

\begingroup
\markright{Appendix~\thesection\quad Exponential-mark endpoint allocations}
\renewcommand{\theequation}{\thesubsection.\arabic{equation}}
\renewcommand{\theHsubsection}{proof.power-endpoints.\thesubsection}
\renewcommand{\theHequation}{\theHsubsection.\arabic{equation}}
\renewcommand{\theHtheorem}{\theHsubsection.\arabic{theorem}}
\appendixsubsectionstatements

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Local convergence and calibrated rays for the linear distance cost}\label{proof:powers-s13}
\label{powers:sec:one-calibrated-rays}

In the marked hybrid tori of Section~\ref{powers:sec:hybrid-recovery}, the
optimal allocations for $p=1$ converge locally to the unique stationary
optimal allocation of the unit-intensity exponentially marked Poisson
process. Their mass-weighted first moments converge. In addition, in
each fixed window the largest length of an optimal edge with either
endpoint in that window is tight, and the maximum length in the
whole torus is $o_{\mathbb P}(L)$. The local additively weighted
Voronoi diagrams and their conductance measures converge. The following
proof gives the endpoint modification to source repair.

\paragraph{A source-repair lemma in $W_1$.}
Let $D_L$ be fixed-shape tori of diverging size, and let $\eta_L$
be stationary plans on ordered pairs $(x,z)$ of these tori whose
second marginal is $dx$. Use shortest displacement lifts $e=z-x$
and write $g_L$ for the first marginal. Suppose $\eta_L$ converges
locally in law to an ergodic stationary plan $\eta$ having both
marginals Lebesgue measure. Assume uniform integrability of the
intensive first displacement moments:
\[
 \lim_{K\to\infty}\limsup_{L\to\infty}
    V^{-1}\mathbb E\int |e|\mathbf1_{|e|>K}\,d\eta_L=0 .
\]
Then $V^{-1}\mathbb E W_1(g_L,dx)\to0$.

By Kantorovich--Rubinstein duality choose a periodic $1$-Lipschitz
optimizer $f_L$. A measurable choice exists by compactness of the
set of $1$-Lipschitz functions pinned to zero at a fixed point.
Translate the pair $(\eta_L,f_L)$ by a common independent uniform
torus translation, then pin its function by subtracting its value
at the origin. This preserves its cost and gives joint stationarity
of the plan and of the function increments. Along subsequences
the pinned lifted functions converge in the locally uniform topology
jointly with the plans, by Ascoli. Denote a joint stationary limit
by $(\eta,f)$, where stationarity acts on $f$ by re-pinning.
For any nonnegative smooth compactly supported $\zeta$ of integral one,
stationarity, local convergence and the first-moment tails give
\[
 \lim V^{-1}\mathbb E W_1(g_L,dx)
  =\mathbb E\int \zeta(z)[f(x)-f(z)]\,d\eta(x,z)
\]
along that subsequence. The fixed second marginal bounds the mass
on a compact set uniformly; truncate $|e|$ with a continuous cutoff
and then let the cutoff grow. Anchoring instead at $x$ gives the
same limiting spatial intensity by the mass transport principle.

Decompose the joint law into its translation-ergodic components.
In each component $\eta$ has the same ergodic law as before.
Let $m$ be the component expectation of $\nabla f$ at a typical
point, or equivalently its expected spatial integral over a unit
cube. Then $|m|\le1$ and
\begin{equation}
 R^{-1}\sup_{|x|\le C R}|f(x)-m\cdot x|\longrightarrow0
 \quad\text{almost surely for every finite } C.
 \label{powers:eq:one-sublinear-cocycle}
\end{equation}
Indeed the ergodic theorem on rational dilated rectangles gives
$\nabla f(R\cdot)\rightharpoonup m$ distributionally, and the pinned
rescaled functions are equi-Lipschitz. All their locally uniform limits
are $m\cdot x$ by identifying the weak gradient. Across components
$\mathbb E m=0$: the mean increment of every finite periodic $f_L$
over translation by any fixed coordinate vector is zero by the
uniform re-rooting, and these uniformly bounded increments pass to
the joint limit.

Here are details showing that $w(x)=f(x)-m\cdot x$ has zero pairing
intensity against the displacement of $\eta$ on each component.
Take a nonnegative smooth compactly supported $\psi$ of integral one,
set $\psi_R(x)=\psi(x/R)$, and $w_R=[w]_{-\epsilon R}^{\epsilon R}$.
Using the two equal marginals,
\[
 \int \psi_R(x)[w_R(z)-w_R(x)]\,d\eta
    =\int w_R(z)[\psi_R(x)-\psi_R(z)]\,d\eta .
\]
The right-hand side divided by $R^d$ has expected absolute value
at most $\epsilon\|\nabla\psi\|_1\langle |e|\rangle$.
Indeed the annealed intensity of $\eta(dx,x+de)$ has the form
$dx\,\kappa(de)$ by stationarity, and
$\int|\psi_R(x+e)-\psi_R(x)|dx\le R^{d-1}|e|\|\nabla\psi\|_1$.
On $|e|\le K$ with $x$ in the support of $\psi_R$, clipping is
inactive at both endpoints with probability tending to one by
\eqref{powers:eq:one-sublinear-cocycle}; the normalized expected error
there is $o_K(1)$ since each increment is bounded by $2K$ and the
first marginal is $dx$. On $|e|>K$ the two increments are each at
most $2|e|$, and their anchored expectation is bounded by a constant
times $\langle |e|\mathbf1_{|e|>K}\rangle$. Sending $R\to\infty$,
then $K\to\infty$ and $\epsilon\downarrow0$ proves zero intensity.
Consequently the only componentwise pairing comes from the affine
term, namely $-m\cdot\langle e\rangle$. The vector
$\langle e\rangle$ is identical in every component since the
$\eta$-marginal is the same ergodic law. Averaging gives zero
because $\mathbb E m=0$. This proves the source-repair lemma.

\paragraph{Stationary optimality and dual potentials.}
The entirely primal construction in Section~\ref{powers:sec:hybrid-recovery}
now applies with $p=1$: its reference allocation has all finite
moments, restriction to a tile and conditional expectation preserve
the target, and its trial-plan repair uses the preceding lemma.
Uniform integrability of the glued first-moment displacements follows
from the corresponding tails of its two factors, by the triangle
inequality. The lower bound and stationarity under local convergence
use only the first moment. The following establishes the endpoint
uniqueness needed in that construction. A stationary optimum is
locally cyclically monotone by the shifted-box replacement argument.
If its plan split on a positive-volume set between two distinct
sites $a,b$, the two-edge inequality applied in both directions
would force $|x-a|-|x-b|$ to be constant on a set of positive
$d$-volume. Its interior levels are hyperboloids or a hyperplane
and its extreme levels are rays, all of zero volume in $d\ge2$.
The countable atomic target therefore admits only a map in any
stationary optimum. Mixtures of optima and conditioning on the input
give uniqueness and show it is an ergodic factor of the marked
Poisson process. The recovery proof yields local convergence jointly
with the target and convergence of intensive first moments.

On every finite torus take a Kantorovich--Rubinstein potential
$\phi_L$ for $dx-\nu$, so that $\phi_L(x)-\phi_L(y)=d_{D_L}(x,y)$
for every assigned support pair. It is $1$-Lipschitz, and equality
on a shortest segment forces it to be affine of slope one along that
segment with the appropriate sign. The local limit of pinned potentials
exists on subsequences by Ascoli, and calibrates every support pair
of the limiting allocation by joint convergence on bounded sets. Its
gradient is fixed almost everywhere by the allocation:
$\nabla\phi(x)=(x-T(x))/|x-T(x)|$ where the gradient exists and
$x\ne T(x)$. Indeed calibration along the assigned segment gives the
unit directional derivative there and the Lipschitz bound identifies
the full gradient. This pins the limiting potential uniquely up to
constant. Its gradient is a stationary ergodic factor of the allocation.
The isotropic Poisson law and uniqueness make its mean zero. By
\eqref{powers:eq:one-sublinear-cocycle} the pinned limiting potential is
uniformly sublinear on growing balls almost surely.

If a sequence of limiting support edges touches a compact set by
either endpoint while its lengths tend to infinity, extract a limit
of the compact endpoints, directions and orientation. Affineness
on every segment gives a calibrated infinite ray from that point.
This contradicts uniform sublinearity. Thus both endpoint stars
of every compact set are bounded almost surely. The same argument
under local joint convergence gives tightness of these stars in the
finite tori. In detail, if tightness fails, take a subsequence with
the probability of an edge longer than $R_L\to\infty$ bounded
away from zero. Include a selected endpoint, unit direction and
orientation on this event in the compactness argument (use a
cemetery value on its complement). Every fixed finite initial
portion of such a lifted shortest segment is calibrated, so with
positive probability the locally uniform limiting potential has
a calibrated ray, a contradiction.

For the global mesh, the rescaled potential gradients converge weakly
as distributions on the unit macroscopic torus to zero in probability.
One verification is to root the joint potential and allocation at
points of any fixed macroscopic box and take the random empirical
rooted law. Every subsequential limiting law is invariant, since
physical translations change a vanishing fraction of the box.
Its barycenter is the typical local ergodic law by stationarity;
extremality therefore identifies it with that deterministic law.
Test gradients by first using a fixed smooth physical mollifier,
a bounded continuous local observable of the pinned Lipschitz
potential; replacing the mollified gradient by the original one in
the macroscopic distribution test costs $O(1/L)$ by integration
by parts on the test. Using rational boxes gives the claimed
convergence. Ascoli on the rescaled periodic potentials now gives
$\operatorname{osc}\phi_L/L\to0$ in probability. Calibration bounds
every assigned length by this oscillation.

\paragraph{Interfaces and two deterministic bounds.}
For two distinct active sites, their potential value difference
$w_i-w_j$ lies strictly between $-r$ and $r$, $r=|y_i-y_j|$;
equality would confine one of the two cells to a ray by the triangle
inequality, contradicting its positive mass. Heights can be taken as
$w_i=-\phi(y_i)$, so the cell cost is $|x-y_i|-w_i$.
The two-site bisectors are smooth hyperplanes at zero height
difference or single sheets of hyperboloids of revolution at nonzero
difference. A third distinct site cannot tie on a set of positive
surface measure, including for collinear periodic lifts. Indeed the
bisectors are connected analytic graphs. A shared positive-area
set gives coincidence on the first graph by analyticity. A plane
cannot contain an open part of one of the nonplanar quadrics.
Two coincident bisector planes with a shared focus have the same
other focus by reflection. For two nonplanar bisectors use the
irreducible quadratic equations of their two-sheet hyperboloids.
In axial and transverse coordinates about the focal midpoint the
first equation has the form $s^2=a^2(1+|z|^2/b^2)$ with $a,b>0$.
A quadratic vanishing on one open graph sheet is proportional to
that equation: divide by the monic quadratic in $s$; a nonzero
remainder would express $\sqrt{1+|z|^2/b^2}$ as a rational function,
which is impossible even on a generic coordinate line. The center
of either quadric is uniquely its focal midpoint. Coincidence of
the centers and one focus implies equality of the other focus.

With the tight two-ended stars already proved, compact windows have
only finitely many active competitors after localization. Their sites
and pinned heights converge under the local coupling. Strict gaps
and the pair level regularity yield local $C^1$ convergence of the
bisectors; the competitor indicators converge surface-almost
everywhere by the triple-tie result. This proves local convergence
of face area measures and of conductance measures $h^{-1}dA$, where
$h=|\widehat q_i-\widehat q_j|$ and $q_i=x-y_i$. Compact parts of
a fixed strict-gap limiting two-site bisector have $h$ bounded away
from zero. No uniform negative moment over environments is asserted.

Two identities give uniform control of the bending measure $h\,dA$.
Writing $s_i=|q_i|$ and $n=(\widehat q_i-\widehat q_j)/h$, for
$a\ge0$ one has exactly
\[
 (s_i^a\widehat q_i-s_j^a\widehat q_j)\cdot n
   =\tfrac12(s_i^a+s_j^a)h,\qquad
 \sum_F\int_F\tfrac12(s_i^a+s_j^a)h\,dA
   =(d+a-1)\sum_i\int_{C_i}|q_i|^{a-1}\,dx .
\]
The second formula follows by divergence, deleting shrinking balls
around the foci when necessary. It counts each unoriented face once.
For $a=0,1,2$ the three right-hand sides are uniformly bounded per
unit volume in expectation: the negative first power has a
deterministic bound by the site density plus the volume, and
$a=2$ uses the mean optimal $W_1$ cost. In particular the bending
intensity above $s_i+s_j>R$ tends to zero uniformly. The affine
conductivity weight decomposes further as
\[
 \frac{r^2}{h}=s_i s_j h+\frac{(w_i-w_j)^2}{h}.
\]
The tangential term has bounded mean per volume by the preceding
$a=2$ formula. Summed over faces the other term is the graph energy
of the dual heights.

There is a direct uniform pairwise coarea bound in $d\ge3$. For
a ball of radius $H$ at one focus, every strictly interior height
difference satisfies
\[
  \int_{F_{ij}\cap B(y_i,H)} h^{-1}\,dA
      \le C_d(r+H)^d/r .
\]
To verify it use $\mu=(s_i+s_j)/r\ge1$,
$\tau=(s_i-s_j)/r\in(-1,1)$, and a transverse angular variable.
Focal prolate coordinates have volume element
$2^{-d}r^d(\mu^2-\tau^2)
 (\mu^2-1)^{(d-3)/2}(1-\tau^2)^{(d-3)/2}
 \,d\mu\,d\tau\,d\sigma$. This follows by differentiating the
axial coordinate $r\mu\tau/2$ and transverse radius
$(r/2)\sqrt{(\mu^2-1)(1-\tau^2)}$. Coarea in $s_i-s_j=r\tau$
divides by $r$. The ball imposes $\mu\le1+2H/r$; the factor in
$1-\tau^2$ is bounded for $d\ge3$, and integration up to that
upper limit gives the bound. Restricting the bisector by other
competitors only decreases its left-hand side. This bound remains uniform as a positive cell becomes small.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Distance-cost displacement moments in dimensions at least four}\label{proof:powers-s14}
\label{powers:sec:one-moments-four}

For $d\ge4$ the distance-cost optimal allocation in the marked hybrid
tori of Section~\ref{powers:sec:hybrid-recovery} satisfies
\eqref{powers:eq:one-allmom-input}. In fact the largest length of a support
pair with either endpoint in a fixed unit ball has bounded moments of
every order. We prove this in physical coordinates.

\paragraph{Cutoffs for the capacity Laplacian.}
Write $A$ for the capacity Laplacian with conductances
$a_{ij}=\int_{F_{ij}}h^{-1}dS$ of Section~\ref{powers:sec:one-calibrated-rays}.
Use speeds
\[
 b_i=|C_i|+m_i^{1-\epsilon}+\theta_i,\qquad
 \theta_i=\tfrac12\sum_{F\sim i}\int_F h\,dS
          =(d-1)\int_{C_i}|x-y_i|^{-1}dx.
\]
Here $\epsilon>0$ is chosen anew for each moment estimate,
$\mathcal L=b^{-1}A$ is nonnegative in $\ell^2(b)$, and
$R_t=(I+t\mathcal L)^{-1}$. The one-cell equality follows from
$\widehat q_i\cdot n_i=h/2$. Summing the singular kernel on unit
balls and bounding it by one elsewhere gives
$B=\sum b_i\le C V(1+\rho)$, also using Jensen for the mark term.

Fix $A_0>1$. For $t\ge t_0$ call a site bad if $m_i<t^{-A_0}$ or
more than $K=C_{A_0}\log t$ sites lie within distance three of it.
Then $V^{-1}\mathbb E\#\{\mathrm{bad}\}\le C_{A_0}t^{-A_0}$.
Marks have bounded density at zero. Seen from one site, every
other independent family contributes a bounded count and hits its
ball with probability $O(1/V)$. The same bounds hold for all
insertion laws, including the auxiliary independently marked
antipodal law below. Bounded $L$ can be disposed of directly by the
diameter bound on potentials and displacements.

On $1/2\le\rho\le2$, for every union $S$ of good cells of volume
$v(S)$ and perimeter $P_S$, there is the bound
\begin{equation}
 b(S)\le U v(S)+C K P_S,\qquad U=C(K+t^{A_0\epsilon}).
 \label{powers:eq:one-spec-cut}
\end{equation}
Indeed $m_i^{1-\epsilon}\le t^{A_0\epsilon}m_i$. For the singular
integral use $k(x)=\mathbf1_{|x|<1}/|x|=f+\mathrm{div}\,F$, where
$f$ is constant on $B_1$ with the same integral as $k$ and zero
outside, and
$F(x)=x|x|^{-d}\int_0^{|x|}(k(s)-f(s))s^{d-1}ds$ is bounded and
supported on $B_1$. Any unit ball contains at most $K$ good
centers by testing at one such center. Sum the translated $f,F$
over the centers in $S$ and integrate on its cell union, adding
$v(S)$ for the region of each cell outside its own unit ball.
This proves \eqref{powers:eq:one-spec-cut}.

Let $\mathcal L_g$ be the principal Dirichlet compression to good
sites; extend its tests by zero. For $b(\operatorname{supp}f)\le
a\le V/2$,
\[
 \mathcal E(f)\ge c\min\{U^{-2(d-1)/d}a^{-2/d},K^{-2}\}
                              \|f\|_{2,b}^2 .
\]
In fact $v(S)\le b(S)\le V/2$ gives $P_S\ge c v(S)^{1-1/d}$.
Combine this with \eqref{powers:eq:one-spec-cut} to obtain a lower bound
on $P_S$ by the minimum of $c(b(S)/U)^{1-1/d}$ and $c b(S)/K$;
use coarea of $f^2$ and face Cauchy--Schwarz, whose second
factor satisfies $\sum_F\int_Fh(f_i+f_j)^2\le C\|f\|_{2,b}^2$.
The resulting killed heat kernel satisfies
\[
 \sup_{i,j}p_s^g(i,j)\le C/V+C U^{d-1}s^{-d/2}
                   \qquad(s\ge\sqrt t).
\]
To see this set $z(s)=\|p_s^g(i,\cdot)\|_{2,b}^2$. While $z\ge8/V$,
the truncation $(p_s^g-z/4)_+$ has support speed $\le4/z$
and squared norm at least $c z$, since the initial and later
masses are at most one. Thus
$z'\le-cz\min(U^{-2(d-1)/d}z^{2/d},K^{-2})$.
Initially $z\le t^{A_0}$. The exponential regime lasts at most
$C K^2(1+A_0)\log t$, after which integration of the power bound
and semigroup bisection give the assertion for $t_0$ large.

Define $R_{t,g}=(I+t\mathcal L_g)^{-1}$ on the good sites and
extend by zero. For integer $n>d+4$, the gamma integral for
$R_{t,g}^{n-1}$ and the preceding heat bound give
\begin{equation}
 V^{-1}\operatorname{Tr}R_{t,g}^{n-1}
       \le C_n(1/V+U^{d-1}t^{-d/2}).
 \label{powers:eq:one-spec-good}
\end{equation}
Indeed in the gamma integral of $e^{-at\mathcal L_g}$ use the
number of sites as a trace bound for $a<t^{-1/2}$, and use the heat
estimate and $B\le C V$ thereafter. For any vector $h_x$ of bounded
$\ell^1(b)$ and $\ell^2(b)$ norms, the individual quadratic form
$\langle h_x,R_{t,g}^n h_x\rangle_b$ has the same upper bound:
on the initial gamma interval use the squared $\ell^2$ norm, and
on the remainder use the squared $\ell^1$ norm.

\paragraph{Resolvents on smoothed point sources.}
Take a smooth nonnegative unit-mass mollifier $\psi$ supported on
the unit ball, periodically extended. Put
$k_x(i)=b_i^{-1}\int_{C_i}\psi(x-y)dy$ and
$k_*(i)=|C_i|/(V b_i)$. Use either $h_x=k_x-k_*$ (absolute sample)
or $h_x=k_{x+r e}-k_x$ for a unit vector $e$, $1\le r\le C_d L$
(increment sample). These are orthogonal to constants, their
$\ell^1(b),\ell^2(b)$ norms are bounded, and
\begin{equation}
 \int_{D_L}|\langle h_x,F\rangle_b|^2 dx \le C\|F\|_{2,b}^2.
 \label{powers:eq:one-spec-frame}
\end{equation}
This follows by convolution contraction on the cell extension of
$F$ and $b_i\ge|C_i|$.

For the increment sample there is a second inequality. Let $G_t$
consist of starts $x$ such that at most $C_{A_0}(r+\log t)$ sites
lie within distance two of the lifted segment $[x,x+r e]$.
At each fixed $x$ the complementary probability is $O(t^{-A_0})$:
the tube has volume $O(1+r)$, its projection has bounded multiplicity
at these lengths, and the family counts have bounded size. Then
\begin{equation}
 \int_{G_t}|\langle h_x,F\rangle_b|^2 dx
             \le C_{A_0} r(r+\log t)\mathcal E(F).
 \label{powers:eq:one-spec-line}
\end{equation}
For almost every segment from $z$ to $z+r e$ sum the jumps of the
cell extension of $F$. The Cauchy--Schwarz factors in its squared
increment are $\sum_{\rm cross}h|n\cdot e|$ and
$\sum_{\rm cross}|F_i-F_j|^2/(h|n\cdot e|)$. The first is at most
$2+\int_0^r e^\mathsf TD^2|\cdot-y_{i(s)}|(z+se)e\,ds$: the
derivative of the source potential along the line has downward jumps
$h|n\cdot e|$ and endpoint values in $[-1,1]$. Active sites farther
than one from the segment contribute at most $r$ in total to the
integral. Each site within one contributes at most two, since the
line derivative of the Euclidean norm is nondecreasing with range
$[-1,1]$, even on the entire line. For $|z-x|\le1$, $x\in G_t$
this bounds the first factor by $C_{A_0}(r+\log t)$. Integrating
the second over all starts gives at most $r\sum_F\int_F |F_i-F_j|^2/h$
by the area formula for orthogonal projection; nontransverse crossings
occur on a null set of lines. Jensen for the mollifier proves
\eqref{powers:eq:one-spec-line}.

Apply \eqref{powers:eq:one-spec-line} to each good Dirichlet eigenvector
extended by zero. Because
$\lambda(1+t\lambda)^{-n}\le t^{-1}(1+t\lambda)^{-(n-1)}$,
the mean over $x$ in $G_t$ of the good resolvent quadratic form
(with normalization $1/V$) is at most the right-hand side of
\eqref{powers:eq:one-spec-good} times $C r(r+\log t)/t$. Interpolating
with its pointwise bound following \eqref{powers:eq:one-spec-good} gains
in the $L^a$ norm, $a\ge1$, the factor
$D(t,r)=\min(1,[C r(r+\log t)/t]^{1/a})$. For the absolute sample
set $D(t,r)=1$. Bad segment starts cost $O(t^{-A_0/a})$ jointly
over the input and a uniform $x$, using the bounded squared
$\ell^2$ norm.

The full resolvent differs from the zero-extended good resolvent
by a positive contraction of rank at most the number of bad sites,
by the Schur complement of $I+t\mathcal L$ in orthonormal speed
coordinates. Telescoping gives
$\|R_t^n-R_{t,g}^n\|_1\le n\,\#\{\mathrm{bad}\}$ in trace norm.
For each self-adjoint $D$, \eqref{powers:eq:one-spec-frame} implies
$\int|\langle h_x,D h_x\rangle_b| dx\le C\operatorname{Tr}|D|$.
Both resolvent forms are individually bounded by a constant. Thus
the $L^a$ norm of their difference is $O_n(t^{-A_0/a})$. Given
$\xi>0$, choose $A_0$ arbitrarily large, then $\epsilon$ sufficiently
small depending on $A_0,\xi$. We have proved on $1/2\le\rho\le2$
\begin{equation}
 \|\langle h_x,R_t^n h_x\rangle_b\|_{L^a}
 \le C(t^{-d/2+\xi}+V^{-1})D(t,r)+C t^{-A_0/a}.
 \label{powers:eq:one-spec-r}
\end{equation}

For long times use a full-graph bound. Put $K=1+\sup_x N_3(x)$
and $U=C(K+\rho m_{\min}^{-\epsilon})$. Then
\eqref{powers:eq:one-spec-cut} holds for every cut. For $b(S)\le B/2$
apply it on both sides and use
$\min(v(S),v(S^c))\le C P_S^{d/(d-1)}$; coarea and median
decomposition as above give the physical gap
\[
 \lambda_1\ge c\min(U^{-2(d-1)/d}B^{-2/d},K^{-2}).
\]
Fix small $\kappa>0$. Outside an event of probability $O_M(L^{-M})$,
$1/2\le\rho\le2$, $K\le C_M\log L$, and $m_{\min}\ge L^{-B_M}$
by the local counts, mark laws, and density concentration. For the
prescribed finite moment orders, choose $M$ large, then choose
$\epsilon$ small so that the gap is at least $L^{-2-\kappa/2}$
there. Even fixed powers of $(1+\rho+\rho^{-1})\lambda_1^{-2}$
have negligible contribution on the exceptional event. Indeed
$K\le C V$ deterministically and
$\mathbb E m_{\min}^{-s}\le C_s V^s$ for $0<s<1$ by the
mark union bound, while all prescribed positive and inverse moments
of $\rho$ are bounded for sufficiently large $L$. The polynomial
moment bound from the gap can be made independent of the final
small $\epsilon$ by restricting its range first. This allows $M$ to
be chosen before $\epsilon$.

Write $J_x=\langle h_x,\mathcal L_0^{-2}h_x\rangle_b$, the inverse
being on constants' orthogonal complement. By spectral calculus
$J_x=c_n\int_0^\infty t\langle h_x,R_t^n h_x\rangle_b dt$.
Times below $t_0$ give a bounded contribution. Beyond
$T=L^{2+\kappa}$ the integral on the good event is at most
$C_n T^{2-n}\lambda_1^{-n}=o(1)$ if $n$ is chosen sufficiently
large after $\kappa$. Bound the exceptional set by the preceding
gap argument. On $[t_0,T]$ use \eqref{powers:eq:one-spec-r} and
Minkowski. If $d>4$ choose $-d/2+\xi<-2$ and $T^2/V=O(1)$.
This proves uniformly bounded $L^a$ norm for the absolute sample.
If $d=4$ take the increment sample and any prescribed $\delta>0$.
Choose $\xi,\kappa$ sufficiently small in terms of $a,\delta$.
Split at $t=r^2$. For the $t^{-2+\xi}$ term the tail gains
$t^{-1/a}[r(r+\log t)]^{1/a}$ and its integral is
$O_{a,\delta}((1+r)^\delta)$, absorbing logarithms by arbitrarily
small powers of $t$. For the $V^{-1}$ term the initial part costs
$O(r^4/V)=O(1)$, and the tail is at most
$C V^{-1}r^{2/a}T^{2-1/a+o(1)}\le C_{a,\delta}(1+r)^\delta$,
using $r\le C_dL$ and choosing the exponents small enough.
Thus
\begin{equation}
 \|J_x\|_{L^a}\le C_a\ (d>4,\ {\rm absolute}),\qquad
 \|J_x\|_{L^a}\le C_{a,\delta}(1+r)^\delta\
                      (d=4,\ {\rm increments}).
 \label{powers:eq:one-pot-moment}
\end{equation}
These also hold after multiplication by a fixed polynomial in
$1+\rho+\rho^{-1}$ by the exceptional-event proof. For $d=3$
the same integral gives $C_{a,\delta}(1+r)^{1+\delta}$ for
increments if $1\le a<2$: take $\xi<1/a-1/2$. Here
$r^4/V=O(r)$ and the tail $V^{-1}r^{2/a}T^{2-1/a+o(1)}$
is $O((1+r)^{1+\delta})$.

\paragraph{A product Poincar\'e inequality for marked sites.}
For one exponential mass $m$ and independent location parameter $U$,
any differentiable observable with $F(0,U)=F(0)$ satisfies
\[
 \operatorname{Var}F(m,U)
 \le C_\epsilon\mathbb E[(m^{1-\epsilon}+m)|\partial_m F(m,U)|^2].
\]
Indeed bound the variance by the square distance to $F(0)$, integrate
from zero to $m$, and apply Cauchy--Schwarz with
$\int_0^m s^{-1+\epsilon}ds=m^\epsilon/\epsilon$. Reversing
integrals gives the weight
$C_\epsilon s^{1-\epsilon}(1+s)^\epsilon$ relative to the exponential
law. Tensorization over independent families gives the product
inequality with this sum of weighted squared derivatives $\Gamma$.
For each $q\ge2$ it implies
\begin{equation}
 \|F-\mathbb EF\|_q\le C_{q,\epsilon}\|\Gamma(F)^{1/2}\|_q .
 \label{powers:eq:one-poinq}
\end{equation}
Apply the tensorized inequality to $|F-\mathbb EF|^{q/2}$ and
H\"older on its right-hand side, then induct on dyadic ranges of
$q$ starting at $2$; the squared mean of this power is controlled
at the preceding order. The condition at $m=0$ is inherited by
the scalar powers.

Use for $F$ the unit-mollified dual potential with spatial mean
subtracted, or the difference of its unit-mollified samples.
Its mean vanishes by stationarity. For a mark shared by its family
of one or two sites, capacity differentiation gives
\[
 \partial_m F=-\rho^{-1}\sum_{j\ {\rm in\ family}}
                (g_j-\textstyle\sum_i p_i g_i),\qquad
 g=\mathcal L_0^{-1}h_x,\quad p_i=|C_i|/V .
\]
The derivative of target cell volumes is $\rho^{-1}\sum_j(e_j-p)$,
the capacity derivative in heights is $A$, and at a typical
source the potential derivative equals minus its winning height
derivative, up to a common gauge. Testing the height equation with
$g$ gives the formula. For positive masses the strict gaps and
zero-area triple ties proved in Section~\ref{powers:sec:one-calibrated-rays}
give continuous coarea derivatives. The inverse modulo constants exists
by connectivity of positive-area adjacency: generic paths between cell
interiors avoid intersections of distinct analytic bisectors and cross
them transversely. This applies also to repeated positive masses.
As $m\downarrow0$, normalized potentials converge uniformly to that
for the remaining sites, by compactness and uniqueness of the source
gradient. Integrate first away from zero and then send the endpoint
to zero; the weighted integral bound just used permits the limit in
the Poincar\'e argument.

There are at most two sites per family,
$m_i^{1-\epsilon}+m_i\le C(1+\rho)b_i$, and
$\sum p_i^2/b_i\le1/V$. Consequently
\[
 \Gamma(F)\le C\rho^{-2}(1+\rho)(1+B/V)J_x .
\]
The law of the quadratic form at fixed $x$ is its law at uniform $x$
by stationarity. Equations \eqref{powers:eq:one-pot-moment} and
\eqref{powers:eq:one-poinq} give bounded moments of the absolute centered
potential when $d>4$, and in $d=4$ give, for each $q,\delta>0$,
\begin{equation}
 \mathbb E|\phi(x+r e)-\phi(x)|^q
                  \le C_{q,\delta}(1+r)^\delta .
 \label{powers:eq:one-inc-all}
\end{equation}
Removing unit mollification costs a bounded additive term by the
Lipschitz property. In $d>4$ the absolute estimate gives
\eqref{powers:eq:one-inc-all} even with $\delta=0$.

\paragraph{The integrated insertion and the ray bound.}
The independent insertion law is already a product of ordinary
families. For the other law start with just one of the exceptional
sites, at an independent Haar location, with its marginal mark
density $(1+s)e^{-s}/2$, along with all ordinary families. Its cone
Poincar\'e inequality has the same weight up to a constant: on
reversing the weighted Cauchy--Schwarz integral, the ratio of
$\int_s^\infty (1+a)e^{-a}a^\epsilon da$ to $(1+s)e^{-s}$
is at most $C(1+s)^\epsilon$. Thus the preceding estimates apply
to this first ensemble. Add the antipode with its conditional mark
$t$ under the joint density $e^{-\max(s,t)}/2$. At $t=0$ removal
recovers the preceding potential. For $q\ge2$ put
$\alpha=(1-\epsilon)q/[2(q-1)]<1$. Weighted H\"older gives
\[
 |F(t)-F(0)|^q\le
  \left(\int_0^t v^{-\alpha}dv\right)^{q-1}
  \int_0^t v^{(1-\epsilon)q/2}|F'(v)|^q\,dv .
\]
Averaging under the correlated insertion bounds this by the expectation
of a polynomial in $1+s+t$ times $(b_j|\partial_t F|^2)^{q/2}$
under its original joint law: for every $\gamma>0$,
$\int_v^\infty t^\gamma e^{-\max(s,t)}dt/e^{-\max(s,v)}
\le C_\gamma(1+s+v)^{1+\gamma}$. This individual derivative
term satisfies the same $C\rho^{-2}(1+\rho)(1+B/V)J_x$ bound
before raising it to power $q/2$. The resolvent estimates needed
no independence of sites or marks within this one family.
H\"older for its polynomial mark factor and the available higher
fixed moments in $d\ge4$ prove \eqref{powers:eq:one-inc-all}, decreasing
$\delta$ first as necessary. In $d=3$ one may choose the
H\"older exponent arbitrarily close to one so that the moment order
of $J_x$ still lies below two whenever $q<4$. This gives
$\|\phi(x+r e)-\phi(x)\|_{L^q}\le C_{q,\delta}(1+r)^{1/2+\delta}$
for every $2\le q<4$ under both integrated insertion laws.

If a support edge of length $>2r$ touches the unit ball about $x$,
its first $r$ units from that endpoint are calibrated by $\phi$.
The Lipschitz property implies that for some direction $e$ in a
fixed finite $1/8$-net of the unit sphere,
$|\phi(x+r e)-\phi(x)|\ge r/2$, for $r$ sufficiently large.
Equation~\eqref{powers:eq:one-inc-all} and Markov's inequality prove the
asserted arbitrary polynomial reach tails for $d\ge4$.

In $d=3$ the same reasoning gives a tail of order $O_b(r^{-b})$
for every $b<2$, under both insertion laws. It even gives this
bound for the event that a pair longer than $2r$ touches a ball
of radius $r/16$ around a fixed point: its starting position
can then be shifted to the center at a cost at most $r/8$ in the
potential increment. This three-dimensional estimate does not
supply the higher moments of \eqref{powers:eq:one-allmom-input}; they are
obtained in Section~\ref{powers:sec:one3-reach}.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{The distance-cost graph and its macroscopic limit}\label{proof:powers-s15}
\label{powers:sec:endpoint-graph}
Let $d\ge3$, $p=1$, and consider the hybrid tori and their stationary
marked Poisson limit. Assume the all-orders spatial displacement
bound \eqref{powers:eq:one-allmom-input}; equivalently for the graph argument
below one can assume directly that the two-ended radius of every fixed
observation cube has moments of every finite order, uniformly in $L$,
with polynomial growth of the bounds in the size of the cube. The local
radius estimate in Section~\ref{powers:sec:one-conditional-heat} deduces the
latter from the former using positive mark volumes and site separations;
the strictly convex two-cycle cone estimate does not apply at this
endpoint. Local convergence to the unique ergodic marked allocation
is obtained in Section~\ref{powers:sec:one-calibrated-rays} already with the
first displacement moment. We show that the original lifted site
coordinates suffice for the macroscopic variational theorem, even
when the heat estimates use a different intrinsic metric.

\paragraph{Two-site and three-site geometry.}
Write $r=|y_j-y_i|$, $s_i=|x-y_i|$,
$h=|\widehat{x-y_i}-\widehat{x-y_j}|$, and
$a_{ij}=\int_{F_{ij}} h^{-1}dA$. For any two distinct active lifted
sites one has $|w_i-w_j|<r$. Equality confines one of the assigned
cells to a ray by the triangle inequality, contradicting positive
volume; for different lifts of a single site the weight difference
is zero. Thus the unrestricted bisector is a smooth connected graph,
a plane or one sheet of a hyperboloid. It contains neither focus.
Triple ties have zero face area for \emph{all} distinct lifted sites
and all such weights. We also give a direct argument that includes collinear
translates. If three sites are noncollinear then off their affine
two-plane the three unit displacement vectors are linearly independent:
the unnormalized differences span that plane and the first displacement
has an independent normal component. Hence the two tie equations
have independent gradients there. In the affine two-plane the first
equation is a curve (its strict interior level excludes the two extreme
rays): away from the common site axis it has a nonvanishing axial
derivative, and the axis itself is a null set for two-dimensional
measure. This proves the assertion even when $d=3$. For collinear
sites let $e$ be a common axial unit vector. If the third cost difference
were constant on a positive-area part of the first bisector, analytic
continuation would make it constant on that whole sheet. On any sequence
there with transverse coordinate tending to infinity,
\[
 |x-y_i|-|x-y_j|
 =(y_j-y_i)\cdot\frac{x}{|x|}+o(1).
\]
The analogous formula for $i,k$ shows that the two height differences,
each divided by its signed axial separation, coincide, by compactness
of the unit sphere. The three heights are affine along their axis.
At any point of the sheet off that axis the function
$y\mapsto |x-y|$ is strictly convex on the axis, making a three-way
tie impossible. This also covers the plane case.
Consequently fixed finite lists of active pair faces and their
conductances converge locally by the usual smooth bisector charts
and almost-everywhere convergence of competitor indicators, since
each strictly interior limiting bisector has $h>0$ on compact sets.
The local two-ended radius localizes all competitors and their incident
stars, as in Section~\ref{powers:sec:one-calibrated-rays}.

\paragraph{The weighted core in the original coordinates.}
The uniform prolate-coordinate coarea bound from the same section gives
for every ball of radius $R$ about one focus and every interior height
difference
\[
 \int_{F_{ij}\cap B(y_i,R)}h^{-1}dA
 \le C_d (R+r)^d/r .
\]
With $\mu=(s_i+s_j)/r$, $\tau=(s_i-s_j)/r$ the
volume element is
$2^{-d}r^d(\mu^2-\tau^2)(\mu^2-1)^{(d-3)/2}
(1-\tau^2)^{(d-3)/2}d\mu\,d\tau\,d\sigma$. Coarea at
$r\tau=w_i-w_j$ divides by $r$ and the ball requires
$\mu\le1+2R/r$. The resulting bound is uniform up to both extreme
heights when $d\ge3$. In particular a pair restricted to the ball
has original affine weight at most $C_d r(R+r)^d$, and its degree
weight on $r\ge t$ is at most $C_d (R+r)^d/t$. Its bending weight
is bounded by $C_dR^{d-1}$: $h\le2$, and the full graph is a plane
or a convex/concave hyperboloid sheet, whose area in a ball is at
most $C_d R^{d-1}$. For the last elementary bound intersect the
convex side of the sheet with the ball and use the projection
formula for convex-body surface area; the flat case follows directly.

At a physical unit cube localize its graph stars at the random radius
of the hypothesis, enlarging to include both endpoints of all incident
faces. The enlarged radius still has moments of every order: take
dyadic enlargements and use the hypothesized arbitrarily high radius
tail in windows of comparable size, or first enclose one star layer in
a ball of radius $s^a$ with $a$ small, and then apply the same estimate
to its $O(s^{ad})$ unit subcubes at threshold $s$. The number of
generators in the resulting ball has every fixed moment by
Cauchy--Schwarz on its dyadic shells and the binomial count bounds.
There are at most its squared number of distinct pairs; the estimates
just proved apply to the \emph{whole} pair bisector irrespective of
how the competing cells cut its face into pieces. We conclude local
uniform integrability, with every fixed finite moment, of
\[
 \sum_{e}a_e|y_j-y_i|^2,\qquad
 \sum_e\int_{F_e}h_e\,dA,\qquad
 \sum_{e:\,|y_j-y_i|\ge t}a_e\quad(t>0).
\]
This includes face-point and endpoint anchoring. It avoids an inverse
moment of the random angular gap $1-|w_i-w_j|^2/r^2$.

Define $K_1$ by the stationary formula of
Section~\ref{powers:sec:hybrid-homogenization}, with the original edge
increments $q\cdot(y_j-y_i)$ and the above $a_e$. It is positive
definite; it is scalar by rotation invariance of the limiting law.
The periodic affine tensors converge in probability and in $L^1$ to
$K_1$, and the macroscopic energy Mosco-converges to
$\int\nabla f^\mathsf T K_1\nabla f$. To verify precisely the
inputs to that proof (including the positive bounded cells and the
first displacement moment at a volume root, which follow from the
two-ended radius localization), the three local intensity bounds give recovery
of the original affine trial and bending pairings under localized
empirical graph convergence. Gradients of any sequence of
bounded-energy voltages are exact on the persisting finite cycles.
Their piecewise-constant cell extensions have locally integrable BV
gradients by Cauchy--Schwarz against the bending measure, whose uniform
integrability preserves the mean slope. The original affine extension
on $C_i$ differs from $q\cdot x$ by $q\cdot(y_i-x)$, an integrable
stationary offset of mean gradient zero. The connected locally finite
adjacency graph supplies a global primitive, as generic compact paths
avoid the triple strata just proved. Stationary componentwise BV
sublinearity, shifted-block clipping at the original sites, and the
original spatial short-pair mask from Section~\ref{powers:sec:hybrid-homogenization} thus prove
gradient closure. Its commutator is dominated by the original affine
energy, and its approximation of bounded vertex observables on
$r\ge t$ uses the third local bound. The localized slope proof and
smooth recovery sequences are otherwise identical. These arguments
need neither a uniform angle between $y_j-y_i$ and the facet normal,
nor a deterministic bound on $a_e$ for nearly saturated weights.

\paragraph{Compatibility with the heat speed.}
The Mosco statement holds in any varying $L^2(b_L)$ with
$b_i=L^{-d}B_i$, $B_i\ge |C_i|$, whose node marks have convergent
uniformly integrable intensities and a locally stationary ergodic
limit; the limiting speed is their deterministic intensity $b_0dx$.
In particular it admits the speed of
Section~\ref{powers:sec:one-conditional-heat}, using that section's
mark-dependent cluster centroids \emph{only} in the speed. To check
its extra local weight $a_e|\widetilde y_j-\widetilde y_i|^2$, the
good-event unmerged edges have $r\ge r_0$ and all merged edge
increments vanish. Its value in a localized star is therefore bounded
by $C_{d,r_0}(R+r)^d(r+D_i+D_j)^2$ per pair by the same prolate
bound. The star and site counts have every fixed moment and the heat
construction provides the required finite diameter moments by choosing
its tail order before its mark exponent. H\"older with these estimates
proves uniform integrability and localization of this extra intensity.
For fixed parameters the finite-cluster centroids converge locally:
exclude long reaching clusters by their diameter-tail estimate and
dyadic shells, then use the finite-list convergence away from the
null set of exact ball contacts. On the vanishing-probability global
exception one may use the alternative speed from the heat proof.
This has no effect on Mosco convergence in probability. Equivalently
set the extra weight to zero there; the remaining bending and mass
weights have the required uniform integrability independently of the
event. Positive cell volumes then give the speed/volume absolute
continuity bound \eqref{powers:eq:hybrid-macro-speed}. Strong smooth-data
semigroup convergence follows for this speed and the same $K_1$.
Sampling a smooth macroscopic test at original or modified vertices
is interchangeable when their maximum separation is $o(L)$ on the
good events, as proved in the heat section. Thus homogenization does
not require imposing equal voltages within any of the clusters used
by the heat argument. The displacement hypothesis is verified in
Section~\ref{powers:sec:one-moments-four} for $d\ge4$ and in
Section~\ref{powers:sec:one3-reach} for $d=3$.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Heat bounds for the distance cost}\label{proof:powers-s16}
\label{powers:sec:one-conditional-heat}
Here $c(q)=|q|$, $d>2$, and $C_i$ denotes the cell of the lifted site
$y_i$ with dual weight $w_i$ and positive volume $m_i/\rho$. Assume
uniformly under both integrated insertion laws and over hybrid backgrounds that
\begin{equation}
 \mathbb E\fint_{D_L}|q(x)|^s\,dx\le C_s\qquad(1\le s<\infty).
 \label{powers:eq:one-allmom-input}
\end{equation}
Section~\ref{powers:sec:one-moments-four} establishes this estimate for every $d\ge4$, and Theorem~\ref{powers:thm:one3-reach} for $d=3$.

\paragraph{A quantitative angular estimate from a positive cell volume.}
Each lifted power cell in this paragraph is the full Euclidean cell for
all periodic copies, using the distance cost, not squared distance.
For any two distinct lifted sites, $|w_i-w_j|<\ell=|y_j-y_i|$: if the
opposite inequality holds, the site with smaller weight either has no
cell or is confined to a ray, which has zero volume. The reverse triangle
inequality also implies that each $y_i$ belongs to $C_i$.
For $a=w_j-w_i$, $d_{ij}=y_j-y_i$, and $z=x-y_i$, the constraint for
$i$ to beat $j$ is equivalent to
\begin{equation}
 2(d_{ij}\cdot z+a|z|)\le \ell^2-a^2 .
 \label{powers:eq:one-cell-halfcone}
\end{equation}
Squaring $|z-d_{ij}|\ge |z|+a$ is valid even when the right side is
negative: in that case $a<0$ and $|z-d_{ij}|\ge \ell-|z|>-a-|z|$.
In particular if $z_*\in C_i-y_i$, the margin in
\eqref{powers:eq:one-cell-halfcone} at $z_*/2$ is at least $(\ell^2-a^2)/2$;
the left side is $4\ell$-Lipschitz. When $a\ge0$, put $k=a/\ell$. At
radius $r$ the allowed source directions $u=z/r$ satisfy
$1+u\cdot d_{ij}/\ell\le (1-k^2)(1+\ell/(2r))$. Their angular measure
is at most $C_d[(1-k^2)(1+\ell/(2r))]^{(d-1)/2}$. With
$R_i=\sup_{C_i}|q_i|$, radial integration gives
\begin{equation}
 |C_i|\le C_d(1-k^2)^{(d-1)/2}
    ( R_i^d+\ell^{(d-1)/2}R_i^{(d+1)/2}).
 \label{powers:eq:one-radial-cap}
\end{equation}
For $a<0$ apply the same result to $C_j$.

\paragraph{Local maximum radii.}
Under \eqref{powers:eq:one-allmom-input}, the maximum displacement of any
support pair with an endpoint in $B_r(0)$ has tails of arbitrary
polynomial order, allowing a polynomial in $1+r$ in the prefactor.
Here balls are projected metric balls; use the periodic lift for
individual cells. It suffices to treat $r\ge1$, $t\ge4$, and large $L$.
Suppose a pair of length at least $t$ touches this ball. Choose maximal
$R\in\{2^k t:k\ge0\}$ such that a pair of length at least $R$ has an
endpoint in $B_{r+100R}$. Such a maximum exists since all shortest
pairs have length $\le C_D L$. The witness pair has length $<2R$ and
every pair touching $B_{r+150R}$ has length $<2R$, by the $2R$ test.
For its midpoint $z_0$, every cell winning anywhere in $B_1(z_0)$ thus
has its site in $B_{r+110R}$; every one of those sites has $R_j<2R$.
Discard configurations with $\rho>2$ or some mark or site separation
below $(1+r+R)^{-B}$ among sites of $B_{r+120R}$. For $\rho$ one may
instead use $\rho\le (1+r+R)^B$, retaining all tail orders also at
intermediate $R$; the excluded upper tail is $O_M((1+r+R)^{-M})$.
The mark and pair exclusions have this same bound, with $M$ chosen first
and $B=B(M,d)$ then sufficiently large: the first factorial intensity
is bounded, the independent pair factorial intensity is bounded and
repeated deterministic mate distances are $\asymp L$. Distinct lifts
of the same site also have separation at least $L$. Uniformly for all
possible winning competitors and their appropriate lifts, $\ell\le5R+2$
when testing $B_1(z_0)$, since both sites lie in the lifted $3R$ ball about
$z_0$. Thus \eqref{powers:eq:one-radial-cap} bounds $\ell(1-k^2)$ from below
by $(1+r+R)^{-C_B}/C_B$. The midpoint margin in
\eqref{powers:eq:one-cell-halfcone} now places a ball of this radius (after a
fixed reduction) in the witness cell: every possible winner there is
among the just-tested competitors. The displacement on this ball is at
least $R/4$. By stationarity the expected integral of $|q|^s$ in
$B_{r+120R}$ is at most $C_s(1+r+R)^d$. The probability of a witness
at scale $R$ is therefore at most
\[
 C_M(1+r+R)^{-M}+C_{s,B}(1+r+R)^{d+d C_B}R^{-s}.
\]
Summing over the dyadic $R$ and taking $s$ arbitrarily large gives the
asserted bound. This proves in particular $\sup_i R_i\le L^\zeta$ on
events with complements of arbitrarily high polynomially small
probability for any fixed $\zeta>0$, using a unit lattice cover.

\paragraph{The conductance singularity and its suppression.}
At an interface let $r_i=|q_i|$, $u_i=q_i/r_i$, $h=|u_i-u_j|$,
$n=(u_i-u_j)/h$ and $k=|a|/\ell$. Positive volume excludes $h=0$.
Except at a null interface subset,
\[
 h^2=(\ell^2-a^2)/(r_i r_j),\quad
 d_{ij}\cdot n=(r_i+r_j)h/2,\quad
 \frac{\ell^2}{h(d_{ij}\cdot n)}
       =\frac{2r_i r_j}{(r_i+r_j)(1-k^2)}.
\]
For the remaining endpoint heat argument fix the finite list of moment orders needed below. Choose a small $r_0>0$,
then a small $\beta>0$ and a small mark threshold $\eta>0$ as specified
below. Give site $i$ a ball of radius
$b_i=r_0+\mathbf 1_{m_i<\eta}m_i^{-\beta}$, and merge centers whose
balls overlap, transitively. On the event each component is coherently
liftable and of diameter $<c_D L$, use its Euclidean centroid as modified
position for all members. Let $D_i$ be its lifted diameter. An unmerged
edge has $\ell\ge r_0$ and either the lower-weight site has mass $m\ge\eta$
or its mark satisfies $m^{-1}\le\ell^{1/\beta}$. An edge internal to
a lifted component has modified length zero. An edge between different
periodic lifts of one component is treated as unmerged, as is legitimate
when its length is at least $b_i+b_j$. Since $\ell\le R_i+R_j$,
\eqref{powers:eq:one-radial-cap} and the preceding identities on $\rho\le2$ give
\[
 \widetilde\ell^2/h\le C (1+D_i+D_j)^2(1+R_i+R_j)^{A}
                          d_{ij}\cdot n,\quad
 A=1+2(d+1/\beta)/(d-1).
\]
One may bound the product on the right by the sum over $k=i,j$ of
$C[(1+D_k)^4+(1+R_k)^{2A}]$ via Young's inequality.

Here are the needed cluster bounds. Write $b/r_0=B_0$. Choose $r_0$
small, then $\beta$ so that $\beta(2d+T)<1$ at the desired tail order
$T$, then $\eta$ small enough that
$C r_0^d\mathbb E[B_0^{2d+T}]<1/2$. This is possible by dominated
convergence at fixed $r_0,\beta$. The exceptional entering mark's density
ratio $(1+m)/2$ for a correlated insertion is harmless and has the same
small-mark exponent. In a lift of diameter below the deck displacement,
no deterministic mate pair occurs. Conditional on marks, integrating
positions successively along a self-avoiding chain costs at most
$C^n |B_r| r_0^{dn}\prod_{k=0}^n B_{0,k}^{2d}$, where each position
intensity is bounded, $n$ is its number of edges, and the initial site
belongs to $B_r$. Here $b_i+b_j\le2r_0 B_{0,i}B_{0,j}$. The chain's
spatial diameter is at most $2\sum b_k$. Markov's inequality and
$(\sum b_k)^T\le(n+1)^{T-1}\sum b_k^T$ give
$C_T |B_r|(n+1)^{T+1}2^{-n}u^{-T}$ for a chain of diameter $>u$.
To justify the restriction to nonrepeated families when a final jump
could overshoot the deck scale, first discard any ball of radius
$>c_D L/20$. Its probability is $O(V L^{-1/\beta})$. Now stop a chain
on its first exit from the ball of radius $c_D L$ about its starting
site, choosing $c_D$ below one eighth of the shortest period and deck
spacing in units of $L$. All its sites then lie within a ball of
diameter below the deck spacing. This gives the probability of a
nonliftable or too-large component as $O_T(V L^{-T})$; the same
argument gives local component diameter tails $C_T |B_r|u^{-T}$ for
$u\le c_D L$ on the good event. For a fixed finite list of estimates,
$T$ can be selected arbitrarily large before selecting $\beta$. The
resulting larger $A$ costs no extra diameter moment: the additive
Young bound above makes all high powers of $R_i$ payable exclusively
from \eqref{powers:eq:one-allmom-input} and local radius tails.

\paragraph{Cut bound and exceptional sets.}
Take $W_1(x)=1+\sum_i[(1+D_i)^4+(1+R_i)^{2A}]
 e^{-\operatorname{dist}(x,C_i)}$. Then $|\nabla W_1|\le W_1$ and
its moments to any prescribed order are controlled on the good event,
by local endpoint-radius bounds, the cluster bound, and summation over
unit annuli. More explicitly, cells intersecting $B_r$ have a site in
$B_{r+S_r}$ for the maximum endpoint radius $S_r$ just estimated. Use
Cauchy--Schwarz in dyadic shells for $S_r$, bounded site-count moments
in deterministic balls, cluster-diameter tails, and the same endpoint
radius estimate for all sites in the enlarged deterministic ball. All
resulting moments grow at most polynomially in $r$. Stationary integration
and the unit-ball log-Lipschitz estimate for $W_1$ give the required
global $L^s$ and supremum bounds by summing the local bounds on a unit lattice cover: the intensive $L^s$ norms have bounded prescribed moments by Jensen, and a union bound with a sufficiently high moment gives the subpower supremum with the required confidence.
For $\widetilde\ell^2/h$ sum by parts using the field $W_1q$ on each
cell. For $h$, sum using $g(q)=q/|q|$, with trace divergence
$(d-1)/|q|$ as a locally integrable function. To bound its volume term
on a cut, put $K(z)=\mathbf1_{|z|<1}|z|^{-1}$. There is a bounded,
compactly supported radial vector field $F$ and a bounded compactly
supported scalar $f$ with $K=f+\nabla\cdot F$: take a radial bounded
$f$ of the same integral in $B_1$ and set
$F(z)=z|z|^{-d}\int_0^{|z|}(K(s)-f(s))s^{d-1}ds$. Consequently
$|q(x)|^{-1}\le1+\sum_i K(x-y_i)$, and integrating on the union of
cut cells bounds this term by $C\int_{\cup C_i}(1+N_1(x))$ plus
$C(\sup N_1)\operatorname{Per}(\cup C_i)$, where $N_1$ counts sites
within distance one in the full lift. Thus the speed containing
$h+\widetilde\ell^2/h$, site-volume and $m_i^{1-\epsilon}$ satisfies
a scaled cut bound
\[
 b(S)\le W w(S)^\alpha+C\delta P(S),\quad
 \alpha=\min(1-\epsilon,1-1/s)>1-1/d,
\]
where $s>d$, $W$ is controlled by normalized $L^s$ volume norms of
$1+N_1+W_1(1+|q|)$, and
$\delta=C L^{-1}(1+\sup N_1+\sup W_1\max R_i)$. The maximum intrinsic
jump is $\le 2L^{-1}\max_i(R_i+D_i)$ and $\widetilde y_i/L-y_i/L$
vanishes uniformly on good events. The heat estimates of
Section~\ref{powers:sec:powerheat} apply given macroscopic smooth-data
homogenization. In its compactness step sample continuous smooth tests
at the modified sites: their energies are bounded by
$2(\sum_i b_i)\|\nabla f\|_\infty^2$ by the intrinsic-speed definition,
and therefore their cellwise total variations are bounded by the same
energy/coarea Cauchy--Schwarz estimate as for the heat densities.
Their samples at original sites differ by $o(1)$ in uniform norm.
This replaces the deterministic variation bound for sampled tests of
\hyperref[powers:par:sampled-variation]{\ref*{proof:powers-s10}}, which uses the uniform
angular monotonicity valid for $p>1$.
On exceptional configurations one may estimate the
speed-independent centered Green forms using only site-volume,
$m_i^{1-\epsilon}$ and incident $h$ (no intrinsic metric needed).
The $h$ bound just obtained gives an all-configuration cut bound with
$W,\delta$ polynomial in $L+\rho+1$ since $N_1\le C V$ for $L\ge2$.
The Faber--Krahn argument then gives the polynomial inverse-gap bound
for this alternative speed. The neutral inverse estimate of
\hyperref[powers:par:polynomial-gap-integrability]{\ref*{proof:powers-s10}} applies:
its cell-share norm is bounded by domination of cell volume,
its mass term supplies the tag inverse moments, and $\rho^{-1}$
has the same background moment bound. This yields negligible
contribution at the prescribed polynomial failure order.
All polynomial orders required for this exceptional estimate are fixed
before the cluster-tail order $T$ and hence independently of $\beta$.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Distance-cost displacement moments in dimension three}\label{proof:powers-s17}
\label{powers:sec:one3-reach}
In this section and the next four, $d=3$ and $p=1$. Section~\ref{powers:sec:one-moments-four} shows that in three dimensions the potential increment bound gives reach tails only below order two, which does not supply \eqref{powers:eq:one-allmom-input}. We obtain all moments by a multiscale argument. On a large physical cube the rescaled distance potential is uniformly close to a minimizer of a deterministic radial convex integral under the constraint $|\nabla u|\le1$ (Section~\ref{powers:sec:one3-comparison}). An interior estimate for such minimizers (Section~\ref{powers:sec:one3-interior}) converts small oscillation on a large ball into a small slope on a much smaller ball. Iterating this improvement upgrades the weak tail to an arbitrary polynomial tail.

\begin{theorem}\label{powers:thm:one3-reach}
Let $d=3$ and $p=1$. On each of the fixed-shape physical three-tori of the marked hybrid laws, write $R_z$ for the largest length of a support pair of the distance allocation having either endpoint in the unit ball about a deterministic point $z$. For every $A<\infty$,
\[
       \sup_{L,k,z}\mathbb P(R_z>r)\le C_A(1+r)^{-A}\qquad(r\ge1)
\]
under either integrated insertion law and under the ordinary marked laws.
\end{theorem}
By integration and stationarity, Theorem~\ref{powers:thm:one3-reach} gives \eqref{powers:eq:one-allmom-input} in dimension three.

\begin{proof}
We deduce the theorem from the local comparison \eqref{powers:eq:one3-close} of Section~\ref{powers:sec:one3-comparison} and the interior estimate of Section~\ref{powers:sec:one3-interior}. Write $f$ for the untilted distance potential and fix $z$. For $0<\theta<1$ and $r\ge1$ let $E_\theta(r)$ be the event that at some dyadic radius $s\in[r,C_0 L]$ the oscillation of $f$ on $B_s(z)$ is larger than $\theta s$. Take $C_0$ larger than four times the diameter in units of $L$, and use projected metric balls. For each $b<2$,
\begin{equation}\label{powers:eq:one3-weakosc}
 \mathbb P(E_\theta(r))\le C_{b,\theta}r^{-b}.
\end{equation}
Indeed \eqref{powers:eq:one3-dip} at zero tilt gives $\mathbb E|f(x)-f(y)|^q\le C_{q,\delta}(1+d(x,y))^{q(1/2+\delta)}$ for $2\le q<4$. Cover $B_s$ by a net of spacing $c\theta s$ with at most $C\theta^{-3}$ points. Compare its samples to the center, use the deterministic Lipschitz bound, and sum the resulting tail using $q(1/2-\delta)>b$. Moreover the absolute bound \eqref{powers:eq:one3-abs} and a unit net give, at all dyadic $s\ge L^{11/20}$ simultaneously, a probability $O_{A,\theta}(L^{-A})$ for such a witness.

The improvement step is the following. There exists $\eta>0$, independent of $\theta$, such that for every $\theta$ there is a fixed smaller $\theta'(\theta)>0$ with
\begin{equation}\label{powers:eq:one3-step}
  \mathbb P(E_\theta(r))\le C_{A,\theta}r^{-A}
               +\mathbb P(E_{\theta'}(r^{1+\eta})).
\end{equation}
If $c$ is the exponent in \eqref{powers:eq:one3-close}, take $(1+\eta)(1-c)<1$ and $(1+\eta)11/20<3/4$. At each dyadic $s\in[r,L^{11/20}]$ choose a dyadic side $S\in[s^{1+\eta},2s^{1+\eta})$. The centered cube is an injective local chart since $S\le CL^{3/4}$; bounded $L$ or radii are absorbed into the constants. Require the good comparison events for these $S$. Their total failure probability is $O_A(r^{-A})$ by a dyadic sum. Off $E_{\theta'}(r^{1+\eta})$, the oscillation of $f$ on $B_S(z)$ is at most $\theta' S$. Thus the physical version $U$ of the deterministic minimizer given by \eqref{powers:eq:one3-close} has oscillation on $B_{S/4}(z)$ at most $\theta'S+2CS^{1-c}$. Its radial integrand has uniform strong convexity and, on each fixed subinterval of $[0,1)$, a uniform bound on its first slopes. Apply the interior estimate with desired slope $\theta/4$, choose $\theta'$ sufficiently small depending only on $\theta$, then take $r$ larger than a threshold depending on $\theta$. This gives $\Lip_{B_{S/8}}U\le\theta/4$. Since $B_s\subset B_{S/8}$ for large $s$, the oscillation of $f$ on $B_s$ is at most $\theta s/2+2CS^{1-c}\le\theta s$. This proves \eqref{powers:eq:one3-step} for $s\le L^{11/20}$; larger $s$ have already been treated using the absolute bound. For $r>C_0L$ the event is empty.

Iterate \eqref{powers:eq:one3-step} a fixed number $j$ of times so that $(1+\eta)^j\ge A$, then apply \eqref{powers:eq:one3-weakosc} with $b=1$. The thresholds may decrease at each step; there are only finitely many, fixed before taking $r$ or $L$ to infinity. This proves $\mathbb P(E_\theta(r))\le C_{A,\theta}r^{-A}$. Finally, a support segment of length at least $2r$ with one endpoint in $B_1(z)$ is calibrated on its first $r$ units from that endpoint. It creates oscillation at least $r$ on $B_{r+1}(z)$, hence witnesses $E_{1/4}(r)$ for $r\ge2$.
\end{proof}

\paragraph{Completion of the case $d=3$, $p=1$.}
Theorem~\ref{powers:thm:one3-reach} supplies \eqref{powers:eq:one-allmom-input} uniformly over the double-cover replacement ensembles and both integrated insertion laws. Sections~\ref{powers:sec:one-calibrated-rays}, \ref{powers:sec:endpoint-graph} and~\ref{powers:sec:one-conditional-heat} then give the local limit, the macroscopic graph limit with conductivity $\kappa_{3,1}$, and the two-pole heat estimates at $d=3$. Inserting them into \eqref{powers:eq:power-tel} and summing over dyadic covers by \cref{prop:tra-transfer} proves \eqref{powers:eq:power-main} for $d=3$, $p=1$. The quantitative comparison concerns the actual random potentials, uniformly in the boundary trace selected by optimization; positive-time graph convergence alone would not justify evaluation at the two singular point sources.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Tilted potential estimates in dimension three}\label{proof:powers-s18}\label{powers:sec:one3-potential}
For a cubic or fixed-aspect periodic box of physical size $l$, consider the oriented distance with tilt $a$,
\[
 c^a(x,y)=\min_{k\in\Lambda_l}\{|x-y+k|-a\cdot(x-y+k)\},\qquad |a|<1 .
\]
Write $\psi_a$ for the periodic source potential centered by its spatial mean. Its lift plus $a\cdot x$ is one-Lipschitz and $\psi_a$ is two-Lipschitz. Each winning lift is unique for almost every source. For any fixed tilt and $2\le q<4$, $\delta>0$, the increment estimate is
\begin{equation}\label{powers:eq:one3-dip}
 \|\psi_a(x)-\psi_a(y)\|_q\le C_{q,\delta}(1+d(x,y))^{1/2+\delta}.
\end{equation}
For any finite $q\ge2$ the absolute estimate reads
\begin{equation}\label{powers:eq:one3-abs}
 \|\psi_a(x)\|_q\le C_q(1+\log l)^{C_q}l^{1/2}.
\end{equation}
The constants are independent of the fixed tilt. We need \eqref{powers:eq:one3-dip} and \eqref{powers:eq:one3-abs} for the auxiliary iid cubes (their site intensity can be in a fixed compact interval about one), and at zero tilt for the original hybrid tori, including the integrated pair. Unit grids and higher fixed moments in \eqref{powers:eq:one3-abs} show that $\sup_x|\psi_a(x)|\le Cl^{1/2+\delta}$ with failure $O_{A,\delta}(l^{-A})$. A polynomial number of deterministic tilts can be tested simultaneously.

\paragraph{Why tilting preserves the increment argument.}
At $a=0$, equation~\eqref{powers:eq:one3-dip} is the three-dimensional increment bound proved at the end of Section~\ref{powers:sec:one-moments-four}. We list the modifications needed at a nonzero tilt. On lifted faces
$h=|\widehat q_i-\widehat q_j|$ and $\widehat q_i\cdot n_i=h/2$ since the same $a$ subtracts from both cost gradients. Inside cells the Hessian of the cost is $D^2|q|$. Self-contacts of different lifts create no jump of a site voltage and may be included in bending mass. Positive masses imply every lifted cell has positive volume per periodic orbit and all effective height differences are strictly inside their focal separations. Thus the smooth two-focus face charts and negligible triple ties persist. The strict tilts have finite candidate lists on compact charts. At fixed $a$ a cell volume derivative with respect to its heights still uses the capacity Laplacian $A$. Continuity at zero mark follows by deleting that site and using compactness and uniqueness of the remaining centered potentials; uniqueness follows from the winner gradient almost everywhere and positive-cell adjacency. These facts permit the same marked Poincar\'e differentiations at tilt $a$.

In physical coordinates use speed $b_i=v_i+m_i^{1-\epsilon}+\frac12\sum_{F\sim i}\int_F h$ and $\mathcal L=b^{-1}A$. For a smooth mass-one bump shifted between two centers at distance $r\ge1$, let $h_x$ be the two signed cell integrals divided by $b_i$. Its $\ell^1(b),\ell^2(b)$ norms are bounded and $\int |\langle h_x,V\rangle_b|^2dx\le C\|V\|_{2,b}^2$ by convolution of the cell interpolant. At starts whose unit-width enlarged line tube contains at most $C(r+\log t)$ sites, the same integral restricted to those starts is bounded by $Cr(r+\log t)\mathcal E(V)$. Along a typical line sum the jumps of this interpolant and use Cauchy--Schwarz with factors $h|n\cdot e|$ and $|V_i-V_j|^2/(h|n\cdot e|)$. The sum of the former is controlled by the endpoint derivatives of the potential and the integral of $\partial_{ee}|q|$ on the line. Each nearby focal lift contributes at most two, the total variation of the derivative of its distance along the full line. The more distant part contributes $O(r)$. Integrating the latter factor over line starts gives $r\mathcal E(V)$ by projection. Projection of the line tube to a fixed-shape torus has bounded multiplicity for shortest separations.

For clarity, the resolvent estimate from that argument, in dimension three and on a comparably bounded density event, is
\[
 \|\langle h_x,(I+t\mathcal L)^{-n}h_x\rangle_b\|_{L^s}
 \le C(t^{-3/2+\xi}+l^{-3})
       \min\{1,[C r(r+\log t)/t]^{1/s}\}+Ct^{-A},
 \quad t\ge2 .
\]
In this display $A$ and $n$ can be chosen sufficiently large and $\epsilon$ sufficiently small at any prescribed $s,\xi>0$, $s\ge1$. Its proof deletes sites of tiny mass and excessive local site count. The killed heat bound for the remaining graph is obtained by coarea and the good-union cut $b(U)\le C(t^{\xi'}+\log t)|U|+C\log t\operatorname{Per}(U)$. For the singularities sum a bounded-field divergence representation of $\mathbf1_{B_1}/|q|$ centered at the good sites; for every active lift with $|q|\ge1$ the integrand is bounded by one. The deleted rank per volume and the probability of a bad tube start are both $O(t^{-A'})$ for arbitrarily large $A'$. The resolvent trace-norm comparison and the two frame bounds just described give the display; the proof in Section~\ref{powers:sec:one-moments-four} is unchanged. Density cutoffs are chosen to contain the full range of expected intensities in their interior.

Set $J_x=\langle h_x,\mathcal L_0^{-2}h_x\rangle_b$. Integrating $t$ times
the last display up to $l^{2+\eta}$ on the zero-mean subspace gives
\[
 \|J_x\|_{L^u}\le C_{u,\delta}(1+r)^{1+\delta}\qquad(1\le u<2).
\]
To see this, split at $t=r^2$, choose $\xi<1/u-1/2$, and take $\eta$ small.
The full graph gap handles the tail as in Section~\ref{powers:sec:one-moments-four}.
The joint mass-location Poincar\'e inequality there uses that setting a
family's mass to zero deletes its location entirely. The gradient-square
bound for a mass-normalized smeared increment is $C(1+\rho+\rho^{-1})^C J_x$.
At deterministic centers these are annealed bounds by translation invariance.

Write $m_1,m_2$ for the exceptional marks, with joint density
$e^{-\max(m_1,m_2)}/2$. At deletion of the second site the first mark has
marginal $(1+m_1)e^{-m_1}/2$. For the addition of the second site, write
$F(v)$ for the increment with second mark $v$. For $\alpha\in(0,1)$ and the
moment order $2\le q<4$, weighted H\"older gives
\[
 |F(m_2)-F(0)|^q\le C_{q,\alpha}
 m_2^{(1-\alpha)(q-1)}
 \int_0^{m_2}v^{\alpha(q-1)}|\partial_v F(v)|^q\,dv .
\]
Integrating the joint law over $m_2\ge v$ with the weight
$m_2^{(1-\alpha)(q-1)}$ gives a joint occupation density in $(m_1,v)$
bounded by $C(1+m_1+v)^C e^{-\max(m_1,v)}/2$, by splitting at
$\max(m_1,v)$. Take $\alpha=(1-\epsilon)q/[2(q-1)]<1$.
Since $v^{1-\epsilon}\le b_j$ at the inserted site, the weighted squared
derivative is bounded by $C(1+\rho+\rho^{-1})^C J_x$ under the actual
integrated-pair law. The resolvent bound at an order $q/2<u<2$ gives room
for H\"older to absorb the polynomial mark factor. None of these estimates involves a moment of the long winning lift. This proves \eqref{powers:eq:one3-dip} in the required tilted setting.

\paragraph{The absolute bound in three dimensions.}
A cruder heat bound supplies the absolute estimate at every moment order. Drop the $m_i^{1-\epsilon}$ part of the speed for this argument, and write $B_i=v_i+2\int_{C_i}|q|^{-1}$, $B=\sum B_i$, and $M_*=1+\sup_z\#\{y_i\in B_4(z)\}$. Then
\[
 B(U)\le C M_*(|U|+\operatorname{Per}U),\qquad
 V\le B\le C(V+n).
\]
Indeed write $\mathbf1_{B_1}/|z|=f+\operatorname{div}F$ with $f,F$ bounded, compactly supported. One can take a radial bounded $f$ of the same integral and $F(z)=z|z|^{-3}\int_0^{|z|}(s^{-1}\mathbf1_{s<1}-f(s))s^2 ds$. Sum this inequality over the contributing sites, use the bound on overlaps, and include $|U|$ for large active $|q|$. Coarea and torus isoperimetry then give a gap at least $c l^{-2}M_*^{-C}$ and, in physical time, the on-diagonal heat density bound
\[
 p_t(i,i)\le C M_*^C(V^{-1}+t^{-3/2})
 \quad\hbox{for }t\ge T_0=C M_*^C[1+\log(B/\min_i B_i)] .
\]
For a support of speed at most $b\le B/2$ the perimeter is at least $c\min\{(b/M_*)^{2/3},b/M_*\}$ by applying the cut bound on the smaller volume side. Thus squared-function coarea gives a Faber--Krahn lower bound $c\min\{M_*^{-C}b^{-2/3},M_*^{-2}\}$. Apply it to the part of a heat density above one fourth of its squared $L^2$ norm; the initial exponential regime lasts at most $T_0$. Median decomposition gives the gap also when $B$ is large.

For a unit bump minus the spatial mean as a zero-charge vector $h$, divided componentwise by $B_i$, each positive component measure before subtraction has $\ell^1$ mass one and squared $\ell^2(B_i)$ norm bounded since its site share is at most $C v_i$. With $\mathcal L=B_i^{-1} A$ in this paragraph, the squared Green norm is
\[
 \|\mathcal L_0^{-1}h\|_{2,B_i}^2
   =\int_0^\infty t\langle h,e^{-t\mathcal L}h\rangle_{B_i}dt
   \le C[1+M_*+\log(B/\min_i B_i)]^C l .
\]
Use contraction up to $T_0$, then the heat bound up to a constant times $l^2 M_*^C$, and use the gap and time bisection for later times. If $T_0$ exceeds the latter scale, the gap and the stated polynomial prefactor still give the bound.

For one independent family with exponential raw mass, fitting locations as part of its random input, use weight $w(m)=m(1+\log_+^2(1/m))$. An observable having common deleted value at $m=0$ satisfies the anchored Poincar\'e inequality with Dirichlet energy $C\mathbb E w(m)|\partial_m F|^2$, a case of Muckenhoupt's weighted Hardy inequality \cite{Muckenhoupt}. On $[0,1]$ use Cauchy--Schwarz and $\int_0^1 e^s/w(s)ds<\infty$; on $[1,\infty)$ use the exponential Poincar\'e bound anchored at one, by Cauchy--Schwarz with factors $e^{\pm s/4}$ and Fubini. Tensorization and applying the inequality to $|F-\mathbb E F|^{q/2}$ give $\|F-\mathbb EF\|_q\le C_q\|(\sum w(m)|\partial_m F|^2)^{1/2}\|_q$ for dyadic $q$, which suffices. For the smeared centered potential the mass derivative is minus the corresponding entry of $\mathcal L_0^{-1}h$, centered by the cell shares and divided by $\rho$. A repeated family contributes two entries. Since $w(m_i)\le \rho B_i(1+\log_+^2(1/m_{\min}))$ and $\sum_i p_i^2/B_i\le 1/V$, the squared gradient is bounded by the squared Green norm times a fixed polynomial in $1+\rho^{\pm1}$ and $1+|\log m_{\min}|$. All finite moments of the count maximum and log factors are bounded by fixed powers of $1+\log l$, by a union bound for counts and marks. The source-density factors have bounded moments for sufficiently large $l$ at each required order. The centered observable has zero mean by stationarity.

For the single integrated pair interpolate its two raw masses as $s m_1,s m_2$, $0<s<1$. The deterministic Green bound applies throughout. Multiplying a tag derivative by $m_i$ yields at most its Green norm times $C(1+\rho^{\pm1})^C(m_i+\sqrt{m_i/s})$, since $B_i\ge sm_i/\rho$. The cutoff logarithm gains only $C(1+|\log s|+|\log m_1|+|\log m_2|)$. Integrating $s^{-1/2}(1+|\log s|)^C$ and taking moments therefore preserve \eqref{powers:eq:one3-abs}; the integrated mark pair has all required ordinary and logarithmic moments. The deleted-background estimate is the ordinary one. Removing the unit source smoothing costs at most two. This proves \eqref{powers:eq:one3-abs}.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Concentration of current and length on tilted cells}\label{proof:powers-s19}\label{powers:sec:one3-probes}
Let $D$ be a fixed-shape three-dimensional torus of side $l$ and volume $V\asymp l^3$. Take $n\asymp V$ uniform sites with normalized exponential masses, including independent groups of bounded multiplicity of the ordinary deck hybrids and the single exceptional integrated group. The arguments also apply with a fixed site count $n$ in this range (the constants are uniform over a fixed compact range of $n/V$). Let $B(y,x;q)$ be any deterministic measurable functional of a lifted straight segment from the target to the source with $|B|\le |q|$. It need not be continuous. It must take the same value if both lifted endpoints are translated by a period. For instance $B=\int_{[y,x]}b(z)\cdot dz$ for any bounded, Borel, periodic vector field $|b|\le1$, or $B=\int_{[y,x]}b(z)\,d\mathcal H^1(z)$ for a bounded scalar field. For $|a|\le1-\kappa$, $0<\kappa\le1$, set
\[
 F_h=V^{-1}\inf_\Pi\int (|q|-a\cdot q-hB(y,x;q))\,d\Pi ,
 \qquad M_0=V^{-1}\int B(y,x;q_0)\,dx .
\]
Here $q_0$ is the unique lifted optimizer at $h=0$ and competitors may use arbitrary lifts. The notation $B(y,x;q)$ in the optimum always evaluates the selected lifted target as well as the displacement. There are shape constants $c,C,K>0$ independent of all parameters and probes such that, uniformly at $|h|\le c\kappa$,
\[
 0\le\mathbb E F_0-h\mathbb E M_0-\mathbb E F_h\le
        C\kappa^{-K}|h|^{16/15}.\tag{FP1}
\]
For every fixed $s\ge2$ one also has
\[
 \|F_h-\mathbb E F_h\|_s\le C_s l^{-1/2},
 \qquad
 \|M_0-\mathbb E M_0\|_s\le C_s\kappa^{-K}l^{-1/32}.\tag{FP2}
\]
In particular for each $A,\epsilon>0$, the probe error is at most $C\kappa^{-K}l^{-1/32+\epsilon}$ with probability $1-O_{A,\epsilon}(l^{-A})$. Polynomially many deterministic probes or tilts obey the same conclusion. For a vector path test $\mathbb E M_0=\fint_D b\cdot \mu_n(a)$ where $\mu_n(a)=\mathbb E\fint_Dq_0$. For a scalar arclength test replace $\mu_n(a)$ by $\mathbb E\fint_D|q_0|$. This follows from Haar-translation invariance of the expected vector current and length measure, applied along the lifted paths on the torus. Translation invariance is required of the input law, independent of the particular test. For a deterministic total count in an injective local cube, conditioned uniform independent sites and marks and periodic extension give precisely the indicated finite torus.

We give the details. With the periodic source potential $\phi_a=\min_{i,k}(|x-y_i+k|-a\cdot(x-y_i+k)-w_i)$ for the untilted-in-$h$ optimum, one has $\phi_a(y_i)=-w_i$. Indeed every site has positive mass and the oriented periodic distance satisfies the triangle inequality. The pointwise slack $\varsigma=|q|-a\cdot q-\phi_a(x)+\phi_a(y)$ is nonnegative and has mean $\Delta=\mathbb E\langle |q|-a\cdot q\rangle-\mathbb E F_0$ for any plan (source brackets denote division by $V$). The following uniform increment estimate holds at every $2\le s<4$, $\eta>0$ and shortest point separation $r$:
\[
 \mathbb E|\phi_a(x)-\phi_a(x')|^s\le C_{s,\eta}(1+r)^{s(1/2+\eta)}.
\]
This is \eqref{powers:eq:one3-dip}. In particular the oscillation of $\phi_a$ on $B_{2H}(x)$, at a deterministic center, has probability at most $C\kappa^{-K}H^{-3/2}$ of exceeding $\kappa H/2$, $H\ge1$. Cover the ball by a net of spacing $c\kappa H$ of cardinality $C\kappa^{-3}$, project to the torus, and use Markov's inequality with $s$ near four and $\eta$ small. This also works when $H$ exceeds the period since every projected separation is at most $4H$. No independence of actual segments from this oscillation event is assumed.

If $|q|\in[H,2H)$ and $\varsigma\le\kappa|q|/2$, then the source and target exhibit a periodic potential increment at least $\kappa H/2$. The source marginal of every feasible plan is Lebesgue. Summing $2H$ times the oscillation probability over dyadic shells of length $H\ge R$, and bounding lengths with $\varsigma>\kappa|q|/2$ by twice their slack divided by $\kappa$, yield
\[
 \mathbb E\langle |q|\mathbf1_{|q|>R}\rangle\le C\kappa^{-K}R^{-1/2}+2\Delta/\kappa.\tag{FP3}
\]
This estimate also applies to $q_0$ with zero excess. On switches with $\max(|q|,|q_0|)>R$, the total possible probe discrepancy is bounded by twice the length tails of the two plans. For $\max(|q|,|q_0|)\le R$, switches with $\varsigma>\lambda$ cost at most $2R\Delta/\lambda$. On the remaining changes the two chosen sites with their lifts are distinct. The absolute difference of their two ordinary focal radii at the source $x$, after subtraction of a constant depending on the two lifted sites and their heights, is at most $\lambda$: the $a\cdot x$ terms cancel. The corresponding two-focus strip restricted to either ball of radius $R$ has volume at most $C\lambda R^3/\ell$, where $\ell$ is the separation of the sites, since also both radii are at most $R$. Indeed integrating the prolate-coordinate volume element $\ell^3(\mu^2-\tau^2)d\mu\,d\tau\,d\theta/8$ uses $\mu\le 2R/\ell$ and an interval of width at most $2\lambda/\ell$ for $\tau$. This bound is deterministic even though the heights depend on all sites. For $x$ in a cube of side $R\ge1$ all candidate lifts lie in a fixed enlargement thereof. The expected sum of $1/\ell$ over its distinct lifted pairs is at most $C R^5$. For distinct independent families this follows by the factorial bound and $\int_{|z|\le C R}|z|^{-1}dz\le C R^2$, including periodic copies by periodization. Specifically the joint lifted-point intensity summed over distinct families is bounded by a constant times Lebesgue product on the two positions. Within one family, identical labels at distinct periodic shifts and deck-paired labels have nonzero deterministic separations forming a translate of the period lattice with shortest such length $\ge c l$. The sum of their inverse separations up to $CR$ is $\le C R^2/l^3$ if $R\ge cl$, and zero below. Their total first-point intensity is bounded. The same calculation works if two independent members happen to be packaged as a joint resampling group. Distinct labels of a pair coincident by construction, if present in a restricted model, must first be combined as one site; ordinary deck translations do not cause coincidence. Multiplying the strip volume by its maximum discrepancy $2R$ and dividing by the test cube volume proves a bound $C\lambda R^6$ per unit source volume. One may average the source cube center over the torus even for a non-translation-invariant competing plan or probe since the deterministic strip majorant uses only the ordinary unperturbed diagram. No derivative or spatial modulus of $B$ enters this argument.

Combining the three bounds, for $0<\Delta\le1$ choose $R=\Delta^{-1/8}$ and $\lambda=\Delta^{13/16}$ to obtain
\[
 \mathbb E\langle|B(q)-B(q_0)|\rangle
 \le C\kappa^{-K}\Delta^{1/16}.
\]
The case $\Delta=0$ follows by uniqueness or taking limits. A minimizer at $|h|\le c\kappa$ has uniformly bounded mean length $C/\kappa$ by coercivity and the ordinary feasible-plan mean bound. For measurable costs one may take an exact optimum by minimizing separately over the finitely many lifts of length at most $C l/\kappa$ that can beat a shortest lift, and using weak-star compactness of the densities of the finitely many transport choices with fixed marginals; testing them against a bounded measurable cost is continuous in this topology. If a Lipschitz probe is used elsewhere under this measurable input, as in the tests of Section~\ref{powers:sec:one3-comparison}, existence of the exact optimum is still established in this way, by the finite lift cutoff and weak-star compactness of the density coordinates, and no regularity of $B$ is used. The switch estimate below compares two lifted choices at the same source position, so it needs no regularity of the probe either. Thus its excess is at most $C|h|/\kappa\le1$ by the preceding mean length bound and choice of $c$. More sharply optimality gives $\Delta\le |h|\,\mathbb E\langle|B(q)-B(q_0)|\rangle$. Absorb its $1/16$ power to prove (FP1).

For concentration fix $a,B,h$. The minimal cost between any two endpoints lies in $[0,3\operatorname{diam}D]$, since a shortest lift is a competitor and all integrands have nonnegative total cost. Altering one independent family (both positions and raw marks) changes the optimum cost per unit volume by at most $C l(M_i+M'_i)/S_{-i}$. Indeed retain as much as possible of the common normalized target mass and reroute the excess to the sites requiring it using their source fractions. Here $S_{-i}$ is the raw sum outside the family and $M_i,M'_i$ are its old and replacement sums; the total variation estimate follows directly from normalization. Uniformly over $n\asymp V$ there are $\asymp V$ independent exponential marks outside one family, with bounded multiplicities, up to the single integrated tag. In particular $\|S_{-i}^{-1}\|_s\le C_s/V$ at fixed $s$ for all sufficiently large $V$; on the finitely many remaining sizes use the deterministic bound $C l$. The old and new family masses have bounded fixed moments. Applying the martingale square-function moment inequality \cite{Burkholder} to the Doob martingale exposing the families, and estimating its differences by the $L^p$ replacement bound (conditional Jensen), gives $\|F_h-\mathbb E F_h\|_s\le C_s \sqrt n\, l/V\le C_s l^{-1/2}$. There is no factor depending on $B$ or $\kappa$ in this bound.

Finally $M_0$ lies between the positive- and negative-$h$ secants of $F_h$ with the corresponding minus sign. By (FP1) and the concentration of $F_0,F_h,F_{-h}$, it has $L^s$ deviations from its own expectation bounded by $C\kappa^{-K}|h|^{1/15}+C_s l^{-1/2}/|h|$. Take $|h|=c\kappa l^{-15/32}$, enlarging $K$ if necessary, to get (FP2). Markov's inequality with arbitrarily large fixed $s$ proves the stated polynomial-family tail.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{A local variational comparison at a power rate}\label{proof:powers-s20}\label{powers:sec:one3-comparison}
Let $Q$ be a cube of side $S$, concentric with a specified observation ball, in a periodic sample of side lengths comparable to $L$. In this section $S\le c_0 L$, for a sufficiently small fixed $c_0$. Use raw charges $d\xi=\rho\,dx-\sum m_i\delta_{y_i}$. Write $\langle f,\xi\rangle_Q=|Q|^{-1}\int_Q f\,d\xi$ in physical coordinates. An actual distance potential $f$ maximizes this quantity among one-Lipschitz functions on $Q$ with its own boundary trace. Indeed a function with this trace can be pasted to $f$ on the complement and the resulting function remains one-Lipschitz in the torus length metric. Subtract a constant so $|f|\le CS$ in a neighborhood of $Q$.

There are fixed $c>0,C<\infty$ such that, outside events of probability $C_A S^{-A}$ for every fixed $A$, there is a function $u$ on $Q/S$ satisfying
\begin{equation}\label{powers:eq:one3-close}
 \|S^{-1}f(S\cdot)-u\|_{\infty,Q/S}\le C S^{-c}.
\end{equation}
It minimizes a deterministic radial uniformly strongly convex gradient integral with the constraint $|Du|\le1$ and has boundary oscillation at most $S^{-1}\operatorname{osc}_{Q}f+CS^{-c}$. The radial integrand may depend on $S$. On each closed subinterval of $[0,1)$ its slopes are bounded uniformly in $S$. All constants in the exponent in \eqref{powers:eq:one3-close} are independent of any subsequent oscillation threshold. Local coordinates have their origin at the center of $Q$.

\paragraph{Deterministic finite-cell energies.}
Choose a partition mesh $b\asymp S^{19/20}$ with $S/b$ an integer. Put $l=8b$, $n_0=\lfloor l^3\rfloor$. For the auxiliary cubic torus of side $l$, with normalized exponential shares and $n$ iid sites, let $e_{l,n}(t)$ be the expectation per unit volume of $\min\int(|q|-t e_1\cdot q)$ over allocations of unit-density Lebesgue measure. All lifts are allowed. Write $e(\varpi)=e_{l,n_0}(|\varpi|)$ for $\varpi\in\mathbb R^3$, $|\varpi|\le1$ throughout this section. This notation is local to the section. The bulk matching constant is denoted $e_{3,1}$. Evenness and concavity on the axis follow from symmetry and the infimum formula. For $0\le t<1$ the optimum exists; positive cells and the strict two-focus gap give its a.e. uniqueness. In particular the expected flux is axial, $j_n(t)e_1$, with $j_n(t)\ge0$. For $t\le1-\kappa$ the mean unsigned length $k_n(t)$ and $|j_n(t)|$ are bounded by $C/\kappa$, and $e_{l,n}(t)=k_n(t)-t j_n(t)$. These assertions are uniform for $n/l^3\in[1/2,2]$. For existence of the derivative at fixed $t$, only finitely many lifts can win near $t$; compactness of plans and a.e. uniqueness give the envelope derivative. Reflection and concavity likewise give the required sign without using a second derivative.

The function $-e(\varpi)$ is uniformly strongly convex on $|\varpi|\le1$. Indeed translate the Lebesgue source points of any optimal plan by $z$ in physical space while retaining their target and changing the lift to $q+z$. Its linear coefficient at zero is $\fint(\widehat q-t e_1)=0$ since the periodic dual corrector has derivative $\widehat q-t e_1$ almost everywhere. The inequality $|q+z|\le |q|+\widehat q\cdot z+2|z|^2/|q|$ and $\int |q|^{-1} dx\le C(l^3+n)$ bound its quadratic remainder deterministically. For the axial tilt $t+h$, the trial gives $e_{l,n}(t+h)\le e_{l,n}(t)-h j_n(t)-h e_1\cdot z+C|z|^2$. Optimize $z$ to obtain a uniform negative quadratic upper support. The even function $t\mapsto e_{l,n}(|t|)+\mu t^2/2$ is therefore concave and nonincreasing for $t\ge0$, for a fixed $\mu>0$. Composition with the Euclidean norm gives the asserted ball concavity after addition of $\mu |\varpi|^2/2$.

Define $e_{l,n}(1)=0$. This is the continuous endpoint uniformly in $l,n$: a reference allocation $q_*$ for these data has $\mathbb E\fint|q_*|^2\le C$ by the dyadic reference allocation (also obtained by a quadratic transport bound in dimension three). Translate its uniform source by $T e_1$. The elementary inequality $|Te_1+q_*|-(Te_1+q_*)\cdot e_1\le C|q_*|^2/T$ yields
\[
 0\le e_{l,n}(1-\kappa)\le C(\kappa T+T^{-1}+\kappa)\le C\sqrt\kappa .
\]
Together with the interior slope bound $C/\kappa$, this yields the uniform modulus $|e_{l,n}(|\varpi|)-e_{l,n}(|\varpi'|)|\le C|\varpi-\varpi'|^{1/3}$ by cutting off at distance $|\varpi-\varpi'|^{2/3}$ from the unit sphere (the weaker exponent suffices). Adding or deleting one iid marked site changes the expected cost with normalized shares by at most $Cl/n$ by retaining all common mass and using a shortest lift for the excess. Consequently for $|n-l^3|\le l^{3/2+1/100}$,
\begin{equation}\label{powers:eq:one3-ncorr}
 \sup_t|e_{l,n}(t)-e_{l,n_0}(t)|\le C l^{-1/2+1/100}.
\end{equation}

\paragraph{Local probabilistic inputs.}
We use the estimates in Sections~\ref{powers:sec:one3-potential} and~\ref{powers:sec:one3-probes}. Each of a polynomial number of deterministic boxes of size $l$, possibly oriented, is an auxiliary torus built from the actual sites in that box. Conditioning on the counts of entering independent families leaves their local positions iid uniform. Each repeated pair can contribute at most one site since the box and its deck translate are disjoint. Ordinary retained marks are iid exponentials. The one exceptional mark, if present, has marginal density $(1+m)e^{-m}/2$; its effect on a failure probability is bounded by Cauchy--Schwarz against the ordinary law. In particular the deterministic comparisons to $e_{l,n}$ always use the ordinary conditional model, also on boxes containing that exceptional site. No joint independence of the boxes is required.

With probability $1-O_A(S^{-A})$, the local total count equals $l^3+O(l^{3/2+1/100})$, the local raw mass density $\rho_B$ equals $1+O(l^{-3/2+1/100})$, and $|\rho-1|\le S^{-3/2+1/100}$. For the latter estimate inside local charge comparisons we also have $|\rho-1|\le C l^{-3/2+1/100}$. Each is a standard moment or Bernstein bound for sums of independent families of bounded multiplicity with exponential marks; we only use fixed polynomial families of deterministic boxes. In an auxiliary rotated cube use the tilt $a$ along its first axis and normalized unit source. Denote the current on straight segments directed from target to source by $J_a$, and its scalar length measure by $K_a$. Then $\int Dv\cdot dJ_a=\int v(dx-\nu_B/\rho_B)$ for every periodic Lipschitz test; $|J_a|\le K_a$. Both measures are absolutely continuous in volume by the linear parametrization of segments with fixed endpoint and an absolutely continuous other endpoint. The centered periodic potential $\psi_a$ satisfies $a\cdot x+\psi_a$ one-Lipschitz on the lift, and calibrates those segments. The input estimates give $\|\psi_a\|_\infty\le l^{3/5}$ on the event used here, up to a constant. For each of a polynomial family of scalar or vector tests of absolute value at most one, the integrals divided by $l^3$ differ from the constant-density measures $k_n(a)\,dx,j_n(a)\widehat a\,dx$ by at most $C\kappa^{-K} l^{-1/32+1/1000}$ when $|a|\le1-\kappa$. Here and below $j_n(a),k_n(a)$ abbreviate the corresponding scalar functions of $|a|$, and at $a=0$ the mean vector is zero. The exponent $K$ is a fixed finite constant.

The vector conclusion also holds for every test of absolute value $\le C$ and Lipschitz constant $C/b$ on the auxiliary box, including tests selected from the data, with error at most $C\kappa^{-K'} l^{-c_1}$ for some fixed $c_1>0$. To see this, partition each box into $O(l^{3v})$ equal subboxes and include their indicators in the deterministic test list, where $v=1/1000$. Multiplication by bounded arbitrary coefficients costs this number of individual errors. Uniform approximation of a Lipschitz test by constants on these subboxes costs $O(l^{-v}/\kappa)$ by the scalar constant test. This proof only uses low spatial resolution. Individual scalar tests may vary more rapidly.

We shall also use, in axis-parallel subboxes $P$ with bounded aspect ratio and smallest side $t\gg S^{2/3+1/100}$, the following estimates, simultaneously for any prescribed polynomial number of deterministic $P$ and deterministic cutoff weights $0\le\chi\le1$:
\begin{align}
 W_1(\nu_P,\rho_P\,dx|_P)&\le C|P|,&
 |\xi(P)|+|\textstyle\int_P\chi\,d\xi|&\le C |P|t^{-3/2+1/100},\label{powers:eq:one3-boxes}\\
 |\textstyle\int_P\chi(x)(x_i-x_{P,i})\,d\xi|&\le C|P|t^{-1/2+1/100}.&&\nonumber
\end{align}
In the last estimate $x_P$ is the center of $P$. Here $\nu_P$ consists of the raw marks in $P$ and $\rho_P=\nu_P(P)/|P|$. The deterministic test bounds follow from Bernstein or arbitrarily high fixed moments, including the global density error. For the first bound use balanced Euclidean transport on the box. Its expected value per volume is bounded, by the recursive dyadic redistribution construction: at a split at scale $s$ the expected sum of the absolute child/parent mass differences per unit volume is $O(s^{-3/2})$, at distance $O(s)$, summable over dyadic scales $s\ge1$. Connect the measures inside the unit cells directly. Conditional on a typical count, replacing a site and its mass changes the realized optimal transport cost by at most $Ct(m+m')$ because the changed demand and uniform source both change by that total variation. The martingale square-function bound gives an $L^q$ deviation per volume $O_q(t^{-1/2})$ at every fixed $q$. Polynomial union and the exceptional-mark change of measure finish the estimate. For any $G$ on $P$ we consequently have
\begin{equation}\label{powers:eq:one3-localtest}
 |\textstyle\int_P G\,d\xi|/|P|\le \Lip(G) C+C\|G\|_\infty t^{-3/2+1/100}.
\end{equation}
For $G=\chi f$, with $|f|\le CS$, $\Lip(f)\le1$, $\Lip(\chi)\le C/t$, subtract $f(x_P)$ inside $\chi f$ and apply the second estimate of \eqref{powers:eq:one3-boxes} to the constant part. The resulting bound is $C(1+St^{-3/2+1/100})\le C$. These statements will be used on strips tiled into subboxes with sides comparable to $t$; by slightly adjusting side lengths, all tilings below have this property.

\paragraph{Upper bound.}
Cover the interior of $Q$ by a nonnegative smooth partition at mesh $b$ with weights $\chi_i$ supported in concentric boxes of side $3b$, derivatives of orders $k=1,2$ bounded by $C_k b^{-k}$, and bounded overlap. Use translates of a fixed partition on all of space and discard elements meeting the exterior of $Q$. The omitted part of $Q$ lies in a strip of width $Cb$, where its signed score against any $|f|\le CS$, $\Lip(f)\le1$ costs at most $Cb/S$ by \eqref{powers:eq:one3-boxes}, testing the remaining smooth weight after subtracting local constants. For each retained support and each direction of a tilt grid, take the auxiliary rotated cube of side $8b$ centered at that support. All local tests below are zero near its boundary. The finite grid for the ball $|a|\le1-\kappa$ can have mesh $S^{-2}$ and size polynomial in $S$, including zero and an equally fine set of directions. Put $\varpi_i=\int\chi_i Df/\int\chi_i$. First project $\varpi_i$ to the ball of radius $1-\kappa$, then choose an approximating grid point $a$. With $f_i=f$ at the center and $\chi=\chi_i$, integration of $D(\chi(f-f_i))$ against the auxiliary flux gives
\begin{align*}
 \int\chi f\,d\xi
 &\le \rho_B\int \chi\,dK_a+
       \rho_B\int (f-f_i)D\chi\cdot dJ_a
       +O\big(b^3 S b^{-3/2+1/100}\big)\\
 &\le \rho_B\int\chi\,[k_n(a)-j_n(a)\widehat a\cdot \varpi_i]
       +O\big(b^3[S b^{-3/2+1/100}+\kappa^{-K'}l^{-c_1}]\big).
\end{align*}
The error in the first line includes $f_i\int\chi d\xi$ and the difference between the auxiliary and global uniform source densities. The constant-current integration by parts has no boundary term. The test $(f-f_i)D\chi$ is uniformly bounded and $C/b$-Lipschitz. Since $j_n\ge0$, projecting radially outward from $a$ to $\varpi_i$ does not increase the tangent-plane expression. More explicitly it is at most $e_{l,n}(|a|)+C S^{-2}/\kappa$, hence at most $e(\varpi_i)+C(\kappa^{1/3}+S^{-2}/\kappa+l^{-1/2+1/100})$ by \eqref{powers:eq:one3-ncorr}. The additional factor $\rho_B-1$ costs at most $Cb^{-3/2+1/100}/\kappa$ in absolute value.

Extend $f$ to a one-Lipschitz function on all of space, and let $f_d=f*\zeta_d$ for a smooth probability mollifier at $d=S^{39/40}$ in physical units. In $Q$ at distance $2d$ from the boundary put $\varpi(x)=\sum\chi_i(x)\varpi_i$. Its convolution satisfies $\|\varpi*\zeta_d-Df_d\|_\infty\le C b/d$: the integrals of $\chi_i(\varpi_i-Df)$ vanish individually, so subtract the mollifier value at the center of each support and sum, using bounded overlap. Jensen twice, first pointwise in the partition and then under convolution, gives
\[
 |Q|^{-1}\sum_i\int\chi_i\,e(\varpi_i)
       \le \fint_Q e(Df_d)+C[(b/d)^{1/3}+d/S] .
\]
All boundary errors here cost only their relative volume since $0\le e\le C$. In particular, for some fixed $c_2>0$ and sufficiently small fixed $\varepsilon>0$, taking $\kappa=S^{-2\varepsilon}$ gives uniformly in all such $f$
\begin{equation}\label{powers:eq:one3-upper}
       \langle f,\xi\rangle_Q\le \fint_Q e(Df_d)+C S^{-c_2}.
\end{equation}

\paragraph{Recovery with an exact boundary trace.}
The following boundary comparison is useful for the distance cost. For trace data $h_1\le h_2$, let $v_i$ maximize the random linear payoff at its own trace. Then $\min(v_1,v_2)$ maximizes at $h_1$, and $\max(v_1,v_2)$ maximizes at $h_2$. Indeed they are one-Lipschitz, take the respective traces, and preserve the sum of the payoffs. Optimizers exist by compactness. Adding a constant to a trace translates its optimizers, even if $\xi(Q)\ne0$.

Use $\tau=S^{-\varepsilon}$, where $\varepsilon$ is the small fixed exponent in \eqref{powers:eq:one3-upper}, and $h=S^{39/40}$. In physical coordinates set $G=(1-\tau)(f*\zeta_h)$ on $Q$ with $f$ extended one-Lipschitz; then $\Lip G\le1-\tau$, $\|f-G\|_\infty\le C(S\tau+h)=:t_0$. There is an optimizer $f'$ at trace $G$ satisfying $\|f'-f\|_\infty\le t_0$. Take any optimizer at that trace, take its maximum with $f-t_0$, and then its minimum with $f+t_0$. In particular this replacement of the trace incurs no estimate involving the total variation of the signed noise times $t_0$.

Let $U$ minimize $\int_Q -e(DU)$ in the unit Lipschitz class at trace $G$; existence follows from compactness and weak lower semicontinuity, and strong convexity gives uniqueness. Truncation to the range of the trace gives $\osc_Q U\le\osc_{\partial Q}G$. The function $v=(1-\tau)U+\tau G$ has the same trace and Lipschitz constant $1-\tau^2$. Extend it at that same Lipschitz constant to all of space and set $H=v*\zeta_h$. Then
\[
 \|H-v\|_{\infty,Q}\le h,\quad \|D^2H\|_\infty\le C/h,\quad
 \fint_Q e(DH)\ge \fint_Q e(DU)-C(\tau+h/S).
\]
The last inequality follows first by concavity for the convex combination and then by Jensen and a boundary strip of relative measure $O(h/S)$. On each disjoint $b$-cube $P$ in $Q$, choose a grid tilt $a$ within $CS^{-2}$ of $DH(x_P)$, directed along the first axis of its enclosing rotated torus. If the grid uses only tilts $|a|\le1-\kappa$, take $\kappa=\tau^2$ so this choice is possible. Let $\chi_P$ be a deterministic smooth cutoff equal to one at distances at least $2w$ from $\partial P$ and zero at distances at most $w$, with Lipschitz constant $C/w$, where $w=b^{9/10}$. On $P$ put
\[
       V=H+(1-\tau)\chi_P\psi_a .
\]
Each $\psi_a$ is centered by its volume mean. Because $H$ has margin $\tau^2$ and $a\cdot x+\psi_a$ is one-Lipschitz, the gradient of $V$ has norm at most
\[
 1-\tau^3+C(b/h+S^{-2}+b^{3/5}/w)\le1
\]
for sufficiently large $S$. To obtain this bound use the convex combination, with weights $1-(1-\tau)\chi_P$ and $(1-\tau)\chi_P$, of $DH$ and $a+D\psi_a$, and then add the errors from $DH-a$ and $D\chi_P$. We take $3\varepsilon<1/40$. The piecewise formula agrees across boundaries, hence $V$ is admissible in its interior. It satisfies $|V-v|\le h+C b^{3/5}$.

For the local score of $V-H$, integrate the calibration of $a\cdot x+\psi_a$ on each segment in the auxiliary torus. Periodic integration by parts gives, with the global raw charge,
\[
 \int_P\chi_P\psi_a\,d\xi
  =\rho_B\int\chi_P(dK_a-a\cdot dJ_a)
       +\rho_B\int\psi_a D\chi_P\cdot dJ_a
       +(\rho-\rho_B)\int_P\chi_P\psi_a\,dx .
\]
The scalar cutoff in the first term is deterministic and can be included directly among the probes. The two currents have constant expected densities whose difference is $e_{l,n}(|a|)$. Thus the first integral divided by $|P|$ differs from $e(DH(x_P))$ by at most
\[
 C[\kappa^{-K}l^{-1/32+1/1000}+l^{-1/2+1/100}
       +w/b+ S^{-2/3}+|\rho_B-1|].
\]
The second term divided by $|P|$ is $O(b^{3/5}/(w\kappa))$ using the scalar constant test on the entire auxiliary torus. The last term contributes $O(b^{3/5}l^{-3/2+1/100})$. The continuity modulus of $e$ compares $e(DH(x_P))$ to its cube average with error $C(b/h)^{1/3}$. The factor $1-\tau$ costs $O(\tau)$ in the main term since $e$ is bounded.

The smooth random background has small signed score. Subtract on each $P$ the affine Taylor polynomial of $H$ at its center. Its coefficients satisfy $|H(x_P)|\le CS$ and $|DH(x_P)|\le1$; the constant and coordinate tests in \eqref{powers:eq:one3-boxes} cost $O(S b^{-3/2+1/100})$ per unit volume. The remainder has Lipschitz constant at most $C b/h$ and supremum at most $C b^2/h$, so \eqref{powers:eq:one3-localtest} bounds its normalized score by $C(b/h)(1+b^{-1/2+1/100})$.

We impose the exact trace by clamping $V$ between the two extremal one-Lipschitz extensions of $G|_{\partial Q}$,
\[
 V_- (x)=\sup_{y\in\partial Q}\{G(y)-|x-y|\},\qquad
 V_+ (x)=\inf_{y\in\partial Q}\{G(y)+|x-y|\}.
\]
The clamped function is one-Lipschitz. It agrees with $V$ outside a boundary strip of width $W=(h+C b^{3/5})/\tau^2$, since $v$ has trace $G$ and Lipschitz constant $1-\tau^2$. On the union of all $b$-cubes meeting the strip the difference of the two functions is $2$-Lipschitz and bounded by $CS$. Its signed cost per unit volume on each cube is bounded by \eqref{powers:eq:one3-localtest}. Elsewhere the difference vanishes identically. Its total normalized error is therefore $O((W+b)/S)$, which decays as a power if $2\varepsilon<1/40$. The optimality at trace $G$ now yields, with a fixed $c_3>0$,
\begin{equation}\label{powers:eq:one3-lower}
 \langle f',\xi\rangle_Q\ge \fint_Q e(DU)-C S^{-c_3}.
\end{equation}

Apply \eqref{powers:eq:one3-upper} to $f'$, extended at the same Lipschitz constant, and denote its smoothing there by $g=f'*\zeta_d$. To give the continuum competitor the trace $G$, mix $g$ with $G$ in the proportions $1-\tau,\tau$. The mixture is $1-\tau^2$ Lipschitz and differs on the boundary from $G$ by at most $d$. Clamp this mixture between the extremal extensions $V_-,V_+$ to obtain $g_0$. Clamping can affect only the strip of width $d/\tau^2$: for a boundary point $y$, the margin $\tau^2|x-y|$ absorbs the discrepancy $d$. Also $\|g_0-f'\|_{\infty,Q}\le C(d+\tau S)$, since $f'$ is itself between the barriers and clamping cannot increase the distance to it. By concavity for the mixture and $0\le e\le C$ for the strip,
\[
 \fint_Q e(Dg_0)\ge\fint_Q e(Dg)-C(\tau+d/(S\tau^2)).
\]
Together \eqref{powers:eq:one3-upper} and \eqref{powers:eq:one3-lower} bound the energy deficit of $g_0$ relative to $U$ by $CS^{-c_4}$ for some fixed $c_4>0$. The midpoint is an admissible competitor with the same trace, hence strong concavity gives $\fint_Q|Dg_0-DU|^2\le CS^{-c_4}$. Poincar\'e gives $\fint_Q|g_0-U|^2\le CS^2 S^{-c_4}$. A sup difference of $sS$ forces a difference of at least $sS/2$ on a fraction $cs^3$ of the cube by Lipschitz continuity. Thus $\|g_0-U\|_\infty\le CS^{1-c_4/5}$. Combine with the two trace/smoothing approximations and set $u(z)=S^{-1}U(Sz)$ to prove \eqref{powers:eq:one3-close}. In particular this proof requires no bound on the throughput of the true optimal current near the boundary of $Q$.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{An interior slope estimate for a radial constrained integral}\label{proof:powers-s21}\label{powers:sec:one3-interior}
Fix $0<\theta<1$. Let $F:[0,1]\to\mathbb R$ be continuous, convex
and nondecreasing, with $F(|\varpi|)$ strictly convex on the closed unit
ball. Suppose that on an open neighborhood of
$[\theta/4,(1+\theta)/2]$ the function $s\mapsto F(s)-\mu s^2/2$
is convex with $\mu>0$, and that the one-sided slopes of $F$ there
are bounded above by $M$. Shrinking this neighborhood if necessary
only affects the approximation step. There is $m_*(d,\theta,\mu,M)>0$
such that each $1$-Lipschitz local minimizer of
$\int F(|\nabla u|)$ with the hard constraint $|\nabla u|\le1$
in a neighborhood of $\overline B_R$ satisfies
\[
 \operatorname{osc}_{B_R}u\le m_*R\quad\Longrightarrow\quad
 \operatorname{Lip}_{B_{R/2}}u\le\theta.
\]

No upper bound on the second derivative of $F$ is needed.

Rescale to $R=1$, and first assume $F$ smooth on $(0,1)$ and
$F''\ge\mu$, $0<F'\le M$ on the displayed slope band. On this band
write $n(\varpi)=\varpi/|\varpi|$, $P_n=I-n\otimes n$ for a unit vector $n$, and
$\mathcal A(\varpi)=P_{n(\varpi)}+\lambda(\varpi)\,n(\varpi)\otimes n(\varpi)$, where
$\lambda(\varpi)=|\varpi|F''(|\varpi|)/F'(|\varpi|)\ge\lambda_0=\theta\mu/(4M)$.
The minimizer satisfies the viscosity inequalities for
$-\operatorname{tr}(\mathcal A(Du)D^2u)=0$ at test gradients in the band.
For example, if an upper test $v$ violates the subsolution inequality,
then $\operatorname{div} D_pF(|Dv|)<0$ in a small neighborhood of
the contact, where $|Dv|<1$. Make the contact strict and translate
the test slightly down. On the nonempty open set $\{u>v\}$ the
convex tangent inequality and integration by parts give
$\int [F(|Du|)-F(|Dv|)]\ge
-\int(u-v)\operatorname{div}D_pF(|Dv|)>0$.
Truncating $u$ by $\min(u,v)$ is then a strictly improving admissible
competitor. A lower contact is handled with $\max(u,v)$.

We use the doubling of variables of Ishii and Lions \cite{IL}.
Put $m=\operatorname{osc}_{B_1}u$, $\zeta=16m$; the case $m=0$
is immediate. For each $z\in B_{1/2}$ and $x,y\in\overline B_1$ put
\[
  \Phi(x,y)=\Theta(|x-y|)+
      \zeta(|x-z|^2+|y-z|^2),\qquad
  \Theta(r)=\theta r-K\zeta r^2.
\]
Choose $K$ below, then $m_*$ small enough that
$\Theta'\ge3\theta/4$ on $[0,2]$. At any positive maximum of
$u(x)-u(y)-\Phi(x,y)$ one has $r=|x-y|>0$,
$|x-z|,|y-z|<1/4$, and
$\zeta(|x-z|^2+|y-z|^2)\le r$ by the unit Lipschitz bound.
Write $e=(x-y)/r$, $\varpi=D_x\Phi$, $\varpi'=-D_y\Phi$, $n=n(\varpi)$ and $n'=n(\varpi')$.
Both vectors differ from $\Theta'e$ by at most $2\sqrt{\zeta r}$.
Further reduction of $m_*$ puts both strictly inside the slope band
and gives $|n-e|+|n'-e|\le C_\theta\sqrt{\zeta r}$, with
$n\cdot e,n'\cdot e\ge1/2$.

The theorem of sums of Crandall, Ishii and Lions \cite[Theorem 3.2]{CIL} is
applied at the fixed maximum point $(x,y)$, with $B=D^2\Phi(x,y)$ fixed. It gives, \emph{for each} $\eta>0$,
a pair of symmetric matrices $X_\eta,Y_\eta$ in the closed upper and lower
jets at these points, with
$\operatorname{diag}(X_\eta,-Y_\eta)\le B+\eta B^2$. The matrices
may depend on $\eta$; the theorem does not provide one pair serving every $\eta$, and none is used.
Fix $\eta$. The viscosity inequalities yield
$\operatorname{tr}(\mathcal A(\varpi)X_\eta-\mathcal A(\varpi')Y_\eta)\ge0$. For vectors $a,b$,
\[
 B[(a,b),(a,b)]
 = (\Theta'/r)|P_e(a-b)|^2-2K\zeta[(a-b)\cdot e]^2
       +2\zeta(|a|^2+|b|^2).
\]
Apply the upper bound $B+\eta B^2$ for $\operatorname{diag}(X_\eta,-Y_\eta)$ to
$(P_{n}e_k,P_{n'}e_k)$ for an
orthonormal basis $e_k$, and sum. Their total is at most
$C_{d,\theta}\zeta$ since
$|P_{n}-P_{n'}|\le C_\theta\sqrt{\zeta r}$.
Also use the pair
$(\sqrt{\lambda(\varpi)}n,-\sqrt{\lambda(\varpi')}n')$.
Its tangential and penalty terms are at most
$C_\theta\zeta(\lambda(\varpi)+\lambda(\varpi'))$, whereas its axial term
is at most $-(K/2)\zeta(\lambda(\varpi)+\lambda(\varpi'))$.
The paired tests recover precisely the trace on the left.
Thus the trace inequality holds for each pair $(X_\eta,Y_\eta)$, with a
scalar upper error $O(\eta|B|^2)$ coming from $\eta B^2$. Here the smooth
integrand and the positive maximum, hence $x,y$ and $B$, are fixed before $\eta$ is chosen, even when
the smooth approximations have large $\lambda$, so this error is sent to zero with $\eta$. Take $K>C_{d,\theta}(1+\lambda_0^{-1})$ with a
sufficient dimensional factor. The resulting upper bound is
strictly negative, a contradiction. Set $x=z$ in the resulting
two-point bound and use $K\ge1$ to obtain
$u(z)-u(y)\le\theta|z-y|$ for every $y\in B_{1/2}$. Interchange
the points using the corresponding estimate centered at $y$.

For nonsmooth $F$, evenly extend $F$ to $[-1,1]$, convolve in one
dimension at scale $\epsilon/4$, and evaluate the convolution at
$(1-\epsilon)s$, $0\le s\le1$. The convolution uses only arguments
in $(-1,1)$, is even, convex and nondecreasing for $s\ge0$, and
converges uniformly to $F$. On the slope band the approximations
satisfy $F_\epsilon''\ge\mu/2$ and $0<F_\epsilon'\le M+1$ for
sufficiently small $\epsilon$. Strict positivity follows by strong
convexity and the nonnegative slope on a slightly larger interval.
Minimize these smooth radial integrals subject to the same gradient
constraint and the same Dirichlet trace as $u$. The direct method
gives minimizers. Truncation to the range of the boundary trace
does not increase their energies and ensures oscillation at most
$m$. The uniform convergence of the integrands on the admissible
gradient set, convex lower semicontinuity and compactness of the
unit Lipschitz class imply that every locally uniform subsequential
limit is a minimizer for $F$ with this trace. Strict convexity
identifies it with $u$. Pass the proved interior estimate to the
limit. This argument allows a cusp at zero and jumps in $F'$ in the
interior. It relies on strong convexity of the relevant slope band;
strict convexity by itself need not give the uniform $\lambda_0$.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{An exact stiffness identity for the ordinary assignment}\label{proof:powers-s22}
\label{powers:sec:one-stiffness}
Let $V=n$ and let $X_1,\ldots,X_n,Y_1,\ldots,Y_n$ be independent
uniform samples on the cubic torus. For the ordinary optimum write
$q_j=X_j-Y_{\sigma(j)}+\ell_j$ for the selected shortest lifted
displacement, $r_j=|q_j|$, and $u_j=q_j/r_j$. In this section
$K_L(v)$ is the periodic directional conductivity of the distance
cell network on the iid targets, whose target masses have the uniform
simplex law of total $V$. For every unit vector $v$,
\begin{equation}
 \mathbb E K_L(v)=
 \mathbb E[r_n(1-(v\cdot u_n)^2)]
 +\frac2n\mathbb E\!\left[
   \left(\sum_{j=1}^n v\cdot q_j\right)
   \left(\sum_{j=1}^n v\cdot u_j\right)\right].
 \label{powers:eq:one-stiff}
\end{equation}
In the cubic ensemble the first term equals $(d-1)\mathbb E r_n/d$.
By reflection symmetry the two sums have zero means, so their
expectation of the product is a covariance.

\paragraph{The tree conditional on the cell heights.}
Fix the target sample, almost surely in generic position.
For the first $n-1$ sources let $D_i$ be their optimal cost to all
targets except $i$. In the convention $\min_i(c_i-w_i)$ with
$c_i(x)=d(x,Y_i)$, the heights may be taken as
$w_i=-D_i+D_n$. The construction of \cite[Appendix~A.1, Lemma~A.1]{Xu2026}, with $k=0$, a fractional transport with generic cycle costs, shows that each of the $n-1$ sources
lies on exactly one two-target tie and that the resulting marked
edges form a spanning tree on the targets. For every choice of root
$k$, assigning each edge's source to the endpoint farther from $k$
gives the optimum leaving target $k$ unused. The proof of
\cite[Theorem~2]{Xu2026} also shows that the cell shares determined by
these heights have the uniform simplex law, conditionally on the
target sites (the moment computation in that proof). Both statements require that the differences
$d(\cdot,Y_i)-d(\cdot,Y_j)$ have Lebesgue-null level sets, which holds
on the flat torus for distinct target sites for the nonconstant differences; conditioning on all but one
source in each finite cycle then makes the nonzero gap of that source generic. The face-coarea disintegration
below is an additional argument of this paper and is not a statement of \cite{Xu2026}.

Conditionally on the heights, the tree is the random spanning tree of
the lifted-face multigraph with tree probabilities proportional to
$\prod_{e\in T}a_e$, $a_e=\int_{F_e}h_e^{-1}\,dA$.  Conditionally
on its edges as well, the split source locations on them are independent
with respective laws $a_e^{-1}h_e^{-1}\,dA$, up to their exchangeable
labeling. Here is a direct disintegration. Prescribe a labeled
tree, its contact lifts, and which base source belongs to each edge.
The independent source coordinates occur separately in the $n-1$
equations $c_i(x_e)-c_j(x_e)=w_i-w_j$. Coarea on the fixed
shortest-lift charts gives one factor $h_e^{-1}\,dA$ for each
equation. The reduced incidence matrix of a tree has determinant
$\pm1$, so passage from the edge differences to the gauged heights
adds no factor. On the corresponding face enforce the remaining
competitor inequalities. Conversely, points chosen from these
faces really produce the prescribed heights: rooting the tree at
each target gives a feasible matching attaining the dual equality
bound, thereby recovering the differences $D_i-D_n$. The boundaries
of the charts, extra ties, and zero-gradient difference levels
have null probability for iid sources and a generic target set.
A tree never includes a periodic self-contact; different lifted
contacts of two targets are retained as parallel edges. All common
factors, including the source-label permutations and the density
of the product uniform law, cancel on conditioning.

\paragraph{The mass derivative and the choice of root.}
Let $P_i=-\int_{C_i}v\cdot (x-y_i)/|x-y_i|\,dx$ and
$J=\int v\cdot(x-T(x))\,dx$. Periodicity gives $\sum_iP_i=0$,
since the radial integrand is $v\cdot\nabla\phi$ almost everywhere.
Thus $DP$ acts on the tangent space of the mass simplex; its trace
$D=\operatorname{div}_{m}P$ is independent of the root. Indeed, in
the basis $e_i-e_k$, $i\ne k$, it reads
$D=\sum_{i\ne k}D_{e_i-e_k}P_i$.  The last paragraph of this section verifies the required differentiations and boundary integrations.

For this derivative fix $i\ne k$ and solve
$A\,w'=e_i-e_k$, with arbitrary additive gauge.  The shape
derivative of $P_i$ is
\[
 D_{e_i-e_k}P_i
 =-\sum_{e=(i,j)} I_{i e}\,
 \frac1{a_e}\int_{F_e}\frac{v\cdot (x-y_i)}{|x-y_i|h_e}\,dA,
 \qquad I_{i e}=a_e(w'_i-w'_j)\ge0 .
\]
The coefficient $I_{i e}$ is the probability that $e$ is the first
edge on the tree path from $i$ to $k$. Indeed, the expected signed unit flow along the tree
path from $i$ to $k$, for the spanning tree weighted by $\prod_e a_e$,
is the unit current from $i$ to $k$; multiple edges are allowed. This is the
signed tree-path-current form of Kirchhoff's theorem in
\cite[Chapter~4]{LP}; the edge-inclusion (transfer-current) formula alone would
not suffice, since the sign of the crossings is used. Here is a direct check. Let
$\theta(e)$ be the expectation of the signed indicator that the tree path from $i$ to $k$ traverses the oriented edge $e$.
Its divergence is $\delta_i-\delta_k$, since every path from $i$ to $k$ has this divergence.
Pairs $(T,e)$ with $e$ on the path of the tree $T$ correspond bijectively to pairs $(\mathsf F,e)$ in which $\mathsf F=T\setminus e$ is a forest with two
components separating $i$ from $k$ and $e$ is an edge reconnecting them, and $w(T)=w(\mathsf F)a_e$. Hence $\theta(e)/a_e$
equals $Z^{-1}\sum_{\mathsf F}\pm w(\mathsf F)\mathbf1_{\{e\ \text{reconnects}\ \mathsf F\}}$, with $Z=\sum_Tw(T)$ and the sign given by the orientation of $e$ from the
component of $i$ to that of $k$. Summed with orientation along any cycle, the signed number of crossings between the two components of $\mathsf F$
vanishes forest by forest, so $\theta/a$ has zero circulation. A flow with divergence $\delta_i-\delta_k$ and zero circulation after division by the conductances is the unit
electrical current, and the argument is unchanged for parallel edges, which are distinct edges. The
path leaves $i$ through exactly one incident edge, so the current
through an edge at $i$ is the probability that this edge comes first.
Consequently for any fixed root $k$, conditionally on the heights,
$-D$ is the expected sum of the projected unit displacements of
the base sources in the assignment leaving $k$ unused.

Now introduce the independent last source $Z=X_n$. Its target in
the full optimum is the winning cell $k=T(Z)$, since the cost for
this choice is $c_k(Z)+D_k$. Given the heights and $Z$, this root
is fixed and $q_n$ is known, while the conditional split tree has
the law just proved. Rerooting gives precisely the remaining $n-1$
edges in the full optimum. Therefore
\[
 -V^{-1}\mathbb E[J D]
 =\mathbb E[(v\cdot q_n)\sum_{j<n}v\cdot u_j] .
\]
This equality even holds conditionally on the fixed target positions.
All terms are integrable at fixed volume, as $|D|\le n-1$ by the
preceding probability representation. Substituting in the annealed
finite-volume tilt identity
$\mathbb E K_L(v)=\mathbb E[r_n(1+(v\cdot u_n)^2)]
-2V^{-1}\mathbb E[J D]$ and using exchangeability of the sources
gives \eqref{powers:eq:one-stiff}. The graph limit in Section~\ref{powers:sec:endpoint-graph} gives convergence of the left side. Taking three coordinate directions and averaging gives \eqref{powers:eq:one-ordinary}.

\paragraph{A first-order identity on the unchanged torus.}
The following short argument proves the averaged conductivity identity
using only first derivatives and keeps the period lattice fixed.
Take $V=n$, pin $y_n=0,w_n=0$, and use $m_i,i<n$, on the mass
simplex of total $V$. Let $v$ be a fixed unit vector,
$q_i=x-y_i$ with the winning lift understood, $r_i=|q_i|$ and
$s_i=v\cdot q_i/r_i$. Use the cost $r_i+\tau v\cdot q_i$.
For its optimized cells define $J(\tau,y,m)=\sum_i\int_{C_i}
v\cdot q_i\,dx$. On an original lifted face from $i$ to $j$
write $d_e=v\cdot(y_j-y_i)$, $a_e=\int_{F_e}h_e^{-1}$ and
$\partial_e b=b_i-b_j$. At fixed positions and masses, the
normal velocity of the face under differentiation in $\tau$
has integral $a_e(\partial_e w'-d_e)$. Thus
$\partial w'$ is the weighted gradient projection of $d$, by
preservation of the cell volumes, and
\[
 J_\tau(0,y,m)
 =\sum_e a_e d_e(\partial_e w'-d_e)
 =-\sum_e a_e(d_e-\partial_e w')^2=-V K_L(v).
\]
Self-contacts between distinct periodic lifts have zero gradient but
their affine increments and their contributions to $J_\tau$ are retained.

Set $\phi=\min_i(r_i-w_i)$, $P_i=-\int_{C_i}s_i\,dx$ and change
coordinates by
\[
 x'=x-\tau\phi(x)v,\qquad y_i'=y_i+\tau w_i v.
\]
The first map is periodic modulo periods and bi-Lipschitz for
$|\tau|<1$. On an original cell it pushes $q_i$ to $q_i-\tau r_iv$
and $dx$ to $(1-\tau s_i)dx$. Keep heights fixed at $w_i$ and form
the new cells for the cost $r'+\tau v\cdot q'$. Their symmetric
differences with the pushed original cells have volume
$O_{y,m}(\tau^2)$. Indeed for competitor $j$ let
$g=r_j-w_j-\phi(x)\ge0$. Then
$q_j'=q_j-\tau(r_j-g)v$ and
\[
 |q_j'|+\tau v\cdot q_j'-w_j
  =\phi(x)+g+O(|\tau|g+\tau^2r_j).
\]
This follows by the Lipschitz cost bound to remove $\tau gv$ and
the uniform Taylor expansion of $|u-\tau v|$ at $|u|=1$.
For bounded $|\tau|\le1/4$ only finitely many lifts, all with
$r_j\le C_L$, can win. Thus a switch requires a two-site gap of
size $O_L(\tau^2)$. The relevant pair level is strictly interior
by positivity of both cell volumes (and by distinct displacements
for periodic self-cuts); its strip in the bounded chart has
volume $O_{y,m}(\tau^2)$ by coarea. The same estimate counts
changes of the selected lift. In particular the new positive
cell masses satisfy $m_i'=m_i+\tau P_i+O_{y,m}(\tau^2)$.
These are the masses whose optimized cells have the provisional
heights. Integrating the pushed directed displacement gives
\[
 J(\tau,y',m')=J(0,y,m)-\tau\sum_i\int_{C_i}
                   r_i(1+s_i^2)\,dx+O_{y,m}(\tau^2).
\]
All derivatives here are classical in the positive-mass region
with distinct generic sites. The coarea face integral derivatives
of cell volumes and of the bounded cell observables extend through
changes of incidence, since triple coincidences have zero area and
the fixed strict-level bisectors control all candidate charts.
The mass derivatives follow by the implicit function theorem for
the grounded volume Laplacian. Hence with
$X=\sum_{i<n}(w_iD_{y_i,v}+P_i\partial_{m_i})$,
\[
 V K_L(v)=\sum_i\int_{C_i}r_i(1+s_i^2)\,dx+XJ .
\]

For the ordinary untilted total cost $C$, envelope differentiation
gives $C_{m_i}=w_i$ and $D_{y_i,v}C=P_i$ in the pinned coordinates.
Consequently $\operatorname{div}X=2D$ with
$D=\sum_{i<n}\partial_{m_i}P_i$. The uniform simplex measure and
relative Haar positions have constant density. On each of the $n$
simplex faces the normal mass velocity vanishes: $|P_i|\le m_i$,
$\sum_{i\le n}P_i=-\int\partial_v\phi=0$, including the dependent
face $m_n=0$. To integrate by parts insert cutoffs vanishing for
$m_i<\epsilon$ and equal to one for $m_i>2\epsilon$.
Their derivatives along $X$ are bounded on these sets of vanishing
volume. A cutoff at site collisions costs
$O_{n,L}(\epsilon^{d-1})$ in boundary flux. Collinear triples of
distinct independent sites with bounded chart lifts can if needed
be excluded by codimension-two cutoffs away from pair collisions
in $d=3$. Forced collinear translates cause no extra face areas.
The fields $w,P,J$ are bounded for fixed $n,L$.
The integrands are integrable since $|D|\le n-1$ by the weighted
tree identity above, while
$V K_L(v)\le\sum_e a_e d_e^2\le C_{n,L}$ by the finite-lift
prolate bound $a_e\le C_L/|y_i-y_j|$.
Passing the cutoffs to the boundary therefore proves
\[
 V\,\mathbb E K_L(v)=
 \mathbb E\sum_i\int_{C_i}r_i(1+s_i^2)\,dx-2\mathbb E[J D].
\]

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{\texorpdfstring{Local geometry and macroscopic graph convergence for $0<p<1$}{Local geometry and macroscopic graph convergence for 0 < p < 1}}\label{proof:powers-s23}
\label{powers:sec:concave-graph}
Work in $d\ge3$, at unit physical intensity, with the marked hybrid
arrays on fixed-shape rectangular tori $D_L=LD_0$. For the conditional
graph theorem assume the following two-ended localization. In a fixed
physical unit observation cube the maximal length of an actual support
edge meeting it at either endpoint has uniformly bounded moments of any
prescribed order, under both integrated tag laws and every replacement
background. By stationarity this gives a polynomial volume factor in
larger windows. Only finitely many orders are needed in each argument.
This assumption concerns maximal local reaches; the first moment of
the displacement at a typical source does not imply it by the strictly
convex cone argument.

\paragraph{Recovery and local law.}
The distance $d(x,y)^p$ is a metric and the endpoint repair argument
simplifies. For completeness let $\eta_L$ be the translated gluing of
a trial and a reference plan, with second marginal $dx$, converging
locally to a stationary bistochastic plan $\eta$, and with uniformly
integrable intensive $p$th displacement moments. Choose a dual potential
for $d^p$, then anchor it at the observation origin. Its increments
are stationary, and its $p$-H\"older constant is at most one, so its
anchored lifts are locally uniformly precompact jointly with the plans.
In a joint limiting law, with $e=z-x$, the normalized repair cost is
the stationary pairing of $f(z)-f(x)$ with $\eta$, up to sign, by
testing locally and removing the displacement tail. This pairing
vanishes. In detail sum it over $x$ in a cube $Q_R$ centered at the
origin. Its two equal marginals leave only pairs crossing $\partial Q_R$.
On an incoming pair $|f(z)|\le C R^p$, and on an outgoing one
$|f(z)|\le CR^p+|e|^p$. For a fixed displacement $e$, the proportion
of translates crossing the cube is at most $C\min(|e|/R,1)$, by
stationarity of the two-point plan. Thus the absolute expected pairing
per volume is at most
\[
 C\left\langle (R^p+|e|^p)\min(|e|/R,1)\right\rangle\to0.
\]
Indeed $R^p\min(|e|/R,1)\le |e|^p$ and tends to zero pointwise
since $p<1$. This argument does not require a first moment of $|e|$.
The construction of exact-target trials and their reference gluing
therefore works as in Section~\ref{powers:sec:hybrid-recovery}, with the
ordinary triangle inequality for the transport cost $W_{d^p}$.
For a stationary optimal coupling, local cycle optimality and the
nullity of every two-site level yield a map out of Lebesgue measure.
Averaging conditional on the marked input and averaging competing
optima imply uniqueness, hence an ergodic allocation factor. The
converging locally marked target and optimized allocation have this
unique limit; intense $p$th costs converge by the trial construction.

\paragraph{Pair interfaces.}
Let $r=|y_j-y_i|$, $s_i=|x-y_i|$, $S=s_i+s_j$ and
$g(z)=p|z|^{p-2}z$. Use original lifted sites and
$h=|g(x-y_i)-g(x-y_j)|$, $a_{ij}=\int_{F_{ij}}h^{-1}\,dA$.
Strict subadditivity of $u^p$ implies
$|s_i^p-s_j^p|\le r^p$, with either extreme attained only at one
focus. Thus positive cell volume forces $|w_i-w_j|<r^p$ for every
distinct active pair, including periodic copies (same-label copies
have equal heights). The bisector contains neither focus at a strictly
interior level. Its normal gradient is nonzero since $g$ is injective
on $\mathbb R^d\setminus\{0\}$. A stronger bound useful below is
\[
 h\ge c_p r S^{p-2}.
\]
To see this normalize $S=1$. Off the diagonal, injectivity and compactness
give a lower bound on $h/r$, including neighborhoods of either vanishing
displacement, where one gradient diverges and the other stays bounded.
Near the diagonal both radii stay near $1/2$, and the derivative of
$g$ has uniformly invertible eigenvalues $p|z|^{p-2}$ and
$p(p-1)|z|^{p-2}$. Uniform first-order Taylor expansion on that compact
annulus bounds the ratio from below.

The zero level is the perpendicular bisector plane. Every positive level
$t<r^p$ is a connected real-analytic radial graph about $y_j$.
Indeed on a ray of radius $u>0$ from $y_j$, on the region $s_i>u$,
\[
 \partial_u(s_i^p-u^p)\le p(s_i^{p-1}-u^{p-1})<0.
\]
The value starts at $r^p$ and tends to zero at infinity; the positive
side is a single interval by the ordinary perpendicular-plane
description of $s_i>u$. Thus exactly one radius solves the level
condition in every direction, analytically by the implicit function
theorem. Exchange the sites for a negative level.

There are no triple ties of positive face area, including collinear
lifts. With three noncollinear sites the three nonzero vectors $g(x-y_i)$
are linearly independent outside the affine two-plane of the sites,
so the two tie equations have independent gradients there. In that
two-plane a two-site equality is a nonconstant analytic level off the
foci and has zero two-dimensional measure. For collinear sites, a
positive-area triple tie makes the third cost difference constant on the
whole connected first bisector by real analyticity. If one level is
zero, on the perpendicular midpoint plane the other difference is
$(v^2+A)^{p/2}-(v^2+B)^{p/2}$ with transverse radius $v$;
constancy forces equal squared axial offsets, incompatible with a
third distinct focus. Otherwise take the two distinct axial intersections
$b_-<b_+$ of the first compact radial sheet. Each of the three axial
site coordinates $y$ must solve
\[
 |b_+-y|^p-|b_--y|^p=k
\]
with the same $k$, by subtracting the equalities at the two axial
points. There are at most two real solutions: the function is strictly
increasing on either exterior ray, taking opposite signs there,
and strictly decreasing on the middle interval. This excludes a
third distinct site.

There is a uniform area bound in every spatial ball,
\[
 \mathcal H^{d-1}(F_{ij}\cap B_R(x_0))\le C_d R^{d-1},
\]
independent of the heights, separation and center. For details restrict
the full bisector to a generic straight line with parameter $t$.
The two distance powers become $[(t-c_k)^2+A_k]^{p/2}$,
$A_k>0$. Where $t-c_i$ and $t-c_j$ have the same nonzero sign, the
derivative of their difference vanishes precisely at zeros of
\[
 \log |t-c_i|-\log |t-c_j|
 +(p/2-1)\log\!\frac{(t-c_i)^2+A_i}{(t-c_j)^2+A_j}.
\]
Its derivative is a rational function of uniformly bounded degree.
Unless the logarithmic derivative is identically zero, Rolle's theorem
gives a uniform finite bound on the number of critical points on
these intervals; on opposite-sign intervals no critical point is
possible. In the identically-zero case the logarithmic expression is
constant on each interval, giving either no critical points or an
identically constant analytic distance difference on the whole line.
The latter can occur only on a line contained in the ordinary zero-level
plane, since the difference tends to zero at infinity. Such lines are
negligible for the integral-geometric formula. The bounded number of
critical points gives a bounded number of intersections with any level.
The Crofton formula over lines meeting the ball proves the bound.

\paragraph{Local weighted convergence and original-coordinate Mosco.}
On the stated two-ended localization assumption, a fixed physical
observation cube sees finitely many competitors and incident stars
after truncation at a radius with moments of all fixed orders.
To adjoin additional star layers, first restrict one layer to
$B_{s^a}$, $0<a<1$, and bound a reach above $s$ over its
$O(s^{ad})$ unit subcubes by the union bound. The site count in
the enclosing random ball also has every fixed moment by dyadic
truncation of its radius, Cauchy--Schwarz and the deterministic-window
count moments. Normalized local dual heights are tight: at each active
site use a positive-mass witness for its limiting cell and the
two-site comparisons. After diagonal extraction these heights determine
the limiting cells away from the finitely many tie surfaces. Equivalently,
the source potentials are equi-$p$-H\"older and equal $-w_i$ at
each site, and their limiting active ties are identified by the
allocation. Local $C^1$ convergence of any fixed strictly interior
bisector near its limiting compact face follows from the nonzero
gradient. Competitor indicators converge almost everywhere on that
surface by the triple result. Thus all the positive-area edges and
their face weights converge locally, for both endpoint and physical
face anchoring.

On a star contained in $B_R$ with its endpoints, $r\le CR$, and the
full pair's original affine weight is at most
$C r R^{2-p}R^{d-1}$ by the lower bound on $h$ and the area estimate.
On $r\ge t>0$ its degree weight is at most $C t^{-1}R^{2-p}R^{d-1}$.
For bending, $h\le p(s_i^{p-1}+s_j^{p-1})$; dyadically applying the
same area bound in balls about each focus gives a per-pair bound
$C R^{d+p-2}$ because $d+p-2>0$. Consequently original affine
energy, bending energy, and degree restricted to $r\ge t$ have all
finite local intensity moments, uniformly in $L$. Near-collision
truncations of affine/bending weights can be removed by the local
count and reach bounds and the simple limiting site process.
No angular monotonicity of $g$ is used.

The stationary scalar tensor $K_p$ is defined as in
Section~\ref{powers:sec:hybrid-homogenization}, using $a_{ij}$ above and
the original affine coordinates $q\cdot(y_j-y_i)$. Under the
two-ended localization input that section's affine convergence and
macroscopic Mosco theorem hold with this tensor. In detail, the
locally finite positive-area adjacency graph is connected across
generic polygonal paths, by the smooth pair interfaces and the
lower-dimensional multiple-tie strata. Finite cycles persist when
their conductances are positive. Energy-bounded rooted increments
therefore yield exact limiting cocycles. The Cauchy--Schwarz bound
for their source-cell BV gradients uses the just-proved bending
intensity. Its uniform integrability preserves their component-averaged
spatial slope, by pairing increments with oriented face normals.
The original affine site function differs from the continuum affine
function by the integrable stationary displacement offset. In each
ergodic component, BV sublinearity and shifted-grid clipping supply
the gradient closure. Original short-pair spatial masks converge in
that closure by the affine moment and are transferred using the
truncated degree intensity. These are exactly the hypotheses of the
stationary closure and conditional slope argument in that section.
Its positive bounded cells and first displacement moment at a volume
root follow from the two-ended localization input.
They give the macroscopic liminf at weak limits. Sampling a smooth
macro function at the original vertices plus the bounded stationary
local trial correctors gives the limsup via the original affine and
truncated degree weights. Rotation invariance makes $K_p$ scalar;
the face-pairing inequality makes it strictly positive. This
susceptibility describes a density perturbation; the separate
flatness of the homogeneous mean-flux tilt for a concave cost
does not identify this scalar by tilt curvature.

Any speed $b_i=L^{-d}B_i$ with $B_i\ge |C_i|$ and locally convergent
uniformly integrable intensities is compatible with the same Mosco
limit. In particular a heat construction may use the factor
$D(x)^2$ in its bending speed, $D(x)=\min(1,\operatorname{dist}(x,Y))$,
since it only decreases the bending weight; it is continuous as a
function of the localized site set. If it additionally uses a
cluster-corrected affine weight $a_e|\widetilde y_j-\widetilde y_i|^2$,
assume the merging construction has the finite local diameter moments
required for uniform integrability, is stable under rooted local
convergence and merges all original pairs shorter than a fixed $r_0>0$
on its good event. Its surviving edges then have degree bounded per
pair by $C r_0^{-1}R^{d+1-p}$ and corrected length bounded by original
length plus the two cluster diameters. This verifies its intensity
condition by H\"older and local counts. An alternative speed on a
vanishing-probability exceptional global event does not affect Mosco
convergence in probability. Positivity of every limiting cell volume
gives the universal speed/volume absolute-continuity estimate
\eqref{powers:eq:hybrid-macro-speed}. Hence bounded-energy bounded sequences
compact in volume transfer to strong $L^2(b_L)$ compactness, and
clipping identifies the weak $L^2(b_L)$ limits of unbounded
energy-bounded sequences. The resulting smooth-data semigroups converge
to those of $b_0^{-1}\nabla\cdot K_p\nabla$, with $b_0$ the speed
intensity. The geometric short-time heat estimates and the probabilistic
two-ended localization input are separate from the present result.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{A weighted perimeter and the concave-power resolvent}\label{proof:powers-s24}
\label{powers:sec:concave-resolvent}
Fix $0<p<1$ and suppose $d\ge4$. (The weighted-speed compression, the
relative isoperimetry with sparse exceptional volume, the good Dirichlet
compression and the heat and rank estimates of this section use $d$ only
through the isoperimetric exponents and the integrability $d+p-2>0$ of the
singular powers, and no reach estimate; they hold verbatim for $d=3$. The
moment and increment conclusions that follow below are those for $d\ge4$.) This section assumes the finite-model
capacity derivative and graph connectivity on positive masses; its
geometric estimates do not assume prior uniform bounds on optimized
lengths or the size of remote cells. We use the marked hybrid laws,
product Poincar\'e inequality, and resolvent notation of
Section~\ref{powers:sec:one-moments-four}. All quantities here are physical.
Write $D(x)=\min(1,\min_{j}|x-y_j|)$ in the periodic lift. At a
face $F_{ij}$ let $g_i=p|x-y_i|^{p-2}(x-y_i)$, $h=|g_i-g_j|$, and
$n_i=(g_i-g_j)/h$. Choose speeds
\[
 b_i=|C_i|+m_i^{1-\epsilon}+\tfrac12\sum_{F\sim i}\int_F D^2h\,dS,
 \qquad P_D(S)=\int_{\partial^* U}D\,dS,\quad U=\bigcup_{i\in S}C_i.
\]
Since $D|g_i|\le C$ and
$|\nabla\cdot(D^2g_i)|\le C$ in the cell, summing by parts gives
\begin{equation}
 b(S)\le (1+C) |U|+\sum_{i\in S}m_i^{1-\epsilon}+C P_D(S).
 \label{powers:eq:conc-cut-simple}
\end{equation}
Indeed each internal face counts its full jump $D^2h$; on external
faces the difference between the one-sided flux and the half jump is
bounded by $CD$. The divergence computation follows from
$|Dg_i|\le C|x-y_i|^{p-2}$ (here $Dg_i$ denotes the derivative of
$g_i$, not multiplication by $D$) and $|\nabla D|\le1$. The vanishing
of $D$ makes all terms harmless at the nuclei: deleting radius-$s$
balls about them produces a boundary contribution $O(s^{d+p})$ per
focus. Thus $B=\sum b_i\le C V(1+\rho)$ deterministically.

\paragraph{Relative isoperimetry with sparse exceptional volume.}
Partition the physical rectangle into a periodic cubical grid of side
lengths between one and two, including bounded-aspect rectangular boxes
if necessary. Call a box hot if its fixed three-box neighborhood in
every coordinate contains more than $K$ sites. Let $H_K$ be the union
of all hot boxes and their immediate neighbors. Then for any union of
cells (indeed for any finite perimeter set) $U$ there is a constant
$C_d$ such that whenever $v=|U|\le V/2$,
\begin{equation}
 \min(v,v^{1-1/d})\le C_d K^{1/(d-1)} P_D(U)+C_d |U\cap H_K|.
 \label{powers:eq:conc-weighted-iso}
\end{equation}
Here and below bounded periods may be dealt with by changing the fixed
constants or directly using the diameter bound.

To prove it, let $Q$ be one nonhot box or a union of two face-adjacent
nonhot boxes, and $s=\min(|Q\cap U|,|Q\setminus U|)$. Every site
within distance one of $Q$ is among at most $C_d K$ sites. Remove
from $U\cap Q$ the balls of radius
$\delta=c_d K^{-1/(d-1)} s^{1/d}$ about these sites, taking $c_d$
small enough that $\delta\le1$. Their total volume is at most $s/2$
and their total boundary area at most a small constant times
$s^{1-1/d}$. The relative isoperimetric inequality on the rectangle
then bounds $P(U;Q\setminus\cup B_\delta)$ below by
$c s^{1-1/d}$. One may slightly vary $\delta$ for regular traces.
On this region $D\ge\delta$, so $P_D(U;Q)\ge c_d K^{-1/(d-1)}s$.

For details of the grid aggregation, let $s_Q$ be each box's minority
volume, $I$ the set of boxes with majority in $U$, and write
$s_0=\sum_Q s_Q$. The last local bound controls the nonhot contributions
to $s_0$, and $s_Q\le |U\cap Q|$ controls the hot contributions by
$|U\cap H_K|$. A grid face with different majority signs and both boxes
nonhot has $s\ge c_d$ in its two-box rectangle; hence the number of
such faces is at most $C_d K^{1/(d-1)}P_D(U)$ by bounded overlap.
Each other differing face is incident with a positive-majority box
in $H_K$ (possibly a neighbor of the hot one); that box pays a
fixed positive volume to $|U\cap H_K|$, with bounded multiplicity.
The grid isoperimetric inequality bounds
$\min(\#I,\#I^c)^{1-1/d}$ by the total number of differing faces.
If $s_0\ge c_d v$ the conclusion follows directly; otherwise both
$\# I$ and $\#I^c$ exceed $c'_d v$, since the total minority error
in approximating either $U$ or $U^c$ by its majority boxes in volume
is $s_0$ and $|U^c|\ge v$. This proves \eqref{powers:eq:conc-weighted-iso}.
The obvious version with $\min(v,V-v)$ holds on replacing $U$ by its
smaller side and counting its corresponding hot volume.

\paragraph{Good Dirichlet compression without a reach assumption.}
At resolvent scale $t\ge t_0$, choose $A_0,B'>1$ as large fixed
numbers and $K=C_{A_0,B'}\log t$. The expected volume fraction of
$H_K$ is $O_N(t^{-N})$ for any prescribed $N$ by increasing the
constant: each independent family contributes a bounded count to any
fixed neighborhood and hits it with probability $O(1/V)$. Put
$d_i=|C_i\cap H_K|$, so $\sum_i d_i=|H_K|$ regardless of the cells.
Work on $1/2\le\rho\le2$. Delete every site with $m_i<t^{-A_0}$
or $d_i>t^{-B'}b_i$. The expected fraction deleted on this event is
$O(t^{-A_0})$: every site passing the mark cutoff has
$b_i\ge|C_i|\ge t^{-A_0}/2$, and hence the second test deletes at
most $2t^{B'+A_0}|H_K|$ more. No site is charged merely because a
small portion of its cell intersects a hot neighborhood.

For any retained set $S$ with $a=b(S)\le\min(V/2,t^{d/2})$ put
$M=C(1+t^{A_0\epsilon})$. We have $v\le a$ and
$a\le M v+C P_D(S)$ by \eqref{powers:eq:conc-cut-simple}. Thus
$\min(1,a^{-1/d})a\le C M\min(v,v^{1-1/d})+C P_D(S)$:
use $\min(1,a^{-1/d})v\le\min(v,v^{1-1/d})$.
Since $|U\cap H_K|\le t^{-B'}a$, absorb the hot term from
\eqref{powers:eq:conc-weighted-iso} using
$C M t^{-B'}\ll\min(1,a^{-1/d})$ (which is at least $t^{-1/2}$).
We obtain
\[
 P_D(S)\ge c M^{-1}K^{-1/(d-1)}\min(1,a^{-1/d})a .
\]
Coarea of $f^2$ uses this weighted perimeter. Its Cauchy--Schwarz
bound is $\mathcal E(f)^{1/2}(\sum_F\int_F hD^2(f_i+f_j)^2)^{1/2}$,
at most $C\mathcal E(f)^{1/2}\|f\|_{2,b}$. Hence on the support
range just used, the principal Dirichlet compression satisfies
\[
 \mathcal E(f)\ge c M^{-2}K^{-2/(d-1)}
              \min(1,a^{-2/d})\|f\|_{2,b}^2 .
\]
For its heat density $z(s)=\|p_s^g(i,\cdot)\|_{2,b}^2$, apply this
to the truncation $(p_s^g-z/4)_+$ when $z\ge 8/V+8t^{-d/2}$.
The initial $z(0)$ is at most $2t^{A_0}$. Write
$M'=C M K^{1/(d-1)}$. The exponential burn-in is at most
$C(M')^2(1+A_0)\log t$, less than $\sqrt t/10$ by choosing
$A_0\epsilon$ small. Integration and semigroup bisection give
\[
 \sup_{i,j}p_s^g(i,j)\le C/V+C t^{-d/2}+C(M')^d s^{-d/2}
                      \qquad(s\ge\sqrt t).
\]
The harmless extra $t^{-d/2}$ from the support cutoff preserves the
resolvent trace and individual good-form bounds of
\eqref{powers:eq:one-spec-good} with $U^{d-1}$ replaced by $C(M')^d$.
The Schur-complement rank estimate on restoring deleted sites and
convolution frame inequality \eqref{powers:eq:one-spec-frame} are purely
linear-algebraic and unchanged. The full gap uses $K=1+C\sup_x N_{10}(x)$,
$M=C(1+\rho m_{\min}^{-\epsilon})$, so there are no hot boxes or
deleted sites. For $a=b(S)\le B/2$ apply \eqref{powers:eq:conc-cut-simple}
on whichever side has smaller volume, with speed at least $a$. Its
volume is at most its speed but might exceed $a$; if $P_D\ge c a$
the assertion is immediate, otherwise its volume is at least $ca/M$.
Thus isoperimetry and coarea give a full gap bounded below by
$c K^{-2/(d-1)}M^{-2}\min(1,B^{-2/d})$. The exceptional-event and
long-time arguments of Section~\ref{powers:sec:one-moments-four} still apply,
choosing $\epsilon$ small after fixing the desired probabilities and
moments.

\paragraph{Increments in dimension four.}
For $d=4$, the line estimate \eqref{powers:eq:one-spec-line} uses one
modification. The derivative $g_i\cdot e$ of the source potential
along almost every unit-speed line has downward jumps $h|n\cdot e|$.
Its smooth derivative need not be positive but is bounded above by
$C|z-y_i|^{p-2}$. Endpoint derivatives have size at most
$C|z-y_i|^{p-1}$. These bounds have integrable spatial singularities.
Apply Cauchy--Schwarz jointly over all crossings and the unit mollifier
start $z$ about $x$, before taking a supremum in $x$. The first factor
in the square of the smoothed increment is the mollifier average of
$\sum_{\rm cross}h|n\cdot e|$. Its upper bound is $C(1+r)$ plus
$C$ per site within distance two of the lifted segment $[x,x+re]$.
Indeed endpoint singularities have finite integrals on unit balls.
For the interior singular term integrate over mollifier starts and
line parameters; each site contributes at most a fixed constant,
since the time during which its unit ball meets a translated unit
mollifier is at most four, and $d+p-2>0$. The corresponding second
factor averaged over all $x$ remains at most $Cr\mathcal E(f)$ by
projection coarea. Thus the good-start trace interpolation, resolvent
$\mathcal L_0^{-2}$ bounds, and high-moment concentration carry over
to $d=4$ exactly as in \eqref{powers:eq:one-pot-moment}. In $d>4$ only the
absolute sample is required. These yield for the centered potentials
uniform moments of every prescribed order of the absolute sample in
$d>4$ and
\[
 \mathbb E|\phi(x+r e)-\phi(x)|^q\le C_{q,\delta}(1+r)^\delta
 \quad(d=4,\;\delta>0).
\]
In applying marked deletion one uses uniform $p$-H\"older continuity of
source potentials in the physical metric, as follows from the triangle
inequality for the distance raised to $p$. This also bounds the error
from removing the unit mollification. Positive masses imply
$|w_i-w_j|<|y_i-y_j|^p$ (equality of the strict snowflake triangle
can hold only at a nucleus), so every site wins at its own position.
Consequently an assigned source $x$ satisfies
$|\phi(x)-\phi(y_i)|=|x-y_i|^p$. For a long support pair of length
in $[r,2r]$ touching a fixed unit ball about $z$, its remote endpoint's
offset from $z$ can be approximated within $\eta r+1$ by one of a
fixed finite list of offsets $r v$ with $|v|\le3$ (use an $\eta$-net
in this annulus, with $\eta$ small depending on $p$). The H\"older
bound and the calibrated endpoint values then force
$|\phi(z+rv)-\phi(z)|\ge c_p r^p$ for one such $v$, for large $r$.
Markov's inequality and the preceding estimates give any desired
inverse power of $r$ by taking $q$ large. Dyadic summation proves
uniform all-order reach and displacement moments, including both
integrated insertion laws. The bound uses endpoint calibration only.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Speed and compactness for the snowflake graph}\label{proof:powers-s25}
\label{powers:sec:snow-macro-speed}

Fix $0<p<1$ and $d\ge4$. In this section lengths and cell and face
measures are physical unless a factor of $L$ is shown. Let
$D(x)=1\wedge\operatorname{dist}(x,\{y_i\})$, $V=|LD_0|$,
$v_i=|C_i|=m_i/\rho$ and $a_e=\int_{F_e}h^{-1}dA$.
Section~\ref{powers:sec:concave-resolvent} gives all finite moments of the
reach of cells incident to a unit ball, for all our marked laws.
For a ball of radius $u\ge1$ the probability bound for its maximum
reach has an extra factor $C(1+u)^d$, by a unit-ball covering. In
particular the physical maximum reach $H$ is at most $L^\zeta$
outside an event of probability $O_M(L^{-M})$, for each fixed
$\zeta>0$ and $M$.

\paragraph{The speed on the configurations used for the heat limit.}
Use the lifted overlapping-ball clusters of
Section~\ref{powers:sec:one-conditional-heat}. Their site radii are
$r_0+\mathbf1_{m_i<\eta}m_i^{-\beta}$.
Given a finite required tail order $T$, choose $r_0$, then $\beta>0$
with $\beta(2d+T)<1$, then $\eta>0$ small enough for the subcritical
path count there. On the successful event every cluster has a coherent
lift of diameter less than $c_D L$; in addition exclude oversized
individual balls, as in that argument. Write $D_i$ for its diameter
and $\widetilde y_i$ for the centroid lifted consistently at vertex $i$.
For an individual lifted face set
$\widetilde\ell_e=|\widetilde y_{j,\mathrm{lift}}-\widetilde y_i|$.
The local diameter tail, anchored at sites in a physical ball $B_u$,
is at most $C_T(1+u)^d t^{-T}$ on this event, and the global exception
has probability $O_T(V L^{-T})$. These estimates hold for the integrated
insertion laws: a stopped chain below the deck scale contains at most
one member of each repeated-location family, and its exceptional
single mark has density $(1+m)e^{-m}/2$.

Put
\[
 J_i=\frac12\sum_{e\sim i}a_e\widetilde\ell_e^2,\qquad
 B_i=v_i+m_i^{1-\epsilon}
       +\frac12\sum_{e\sim i}\int_{F_e}D^2h\,dA+J_i,
 \qquad b_i=L^{-d}B_i .
\]
Here $0<\epsilon<1/d$ can be made arbitrarily small. All edges with
$\widetilde\ell_e\ne0$ have original lifted length $r_e\ge r_0$.
Moreover, if $m_i<\eta$ and such an edge is incident to $i$, then
\[
 m_i^{-1}\le r_e^{1/\beta}.
\]
Indeed otherwise the two lifted site balls overlap and their corrected
coordinates are equal. This also covers an edge to a different lift of
the same cluster: an overlap would join those two lifts. In particular,
the reciprocal mark only occurs below when $J_i>0$, and there it is
bounded by $\eta^{-1}+\max_{e\sim i}r_e^{1/\beta}$.

For $s>d$ fixed, define
\[
 X_L=L^{-d}\sum_i J_i^s v_i^{1-s}.
\]
On the successful cluster event with $1/2\le\rho\le2$, $X_L$ has as
many uniformly bounded moments as prescribed in advance. Here are the
local estimates furnishing this assertion. A random physical radius
$R\ge1$ with all uniform finite moments bounds the cell stars of
generators in any fixed unit cube, including all their incident face
points and neighboring generators. First bound the reach at that cube,
then the reach for sources in the resulting enlarged window. For a
deterministic threshold $t$, the failure that either step has size
larger than a constant times $t$ is bounded by the unit-ball tail
times $C(1+t)^d$ by covering the enlargement. The number of sites and
relevant lifts in $B_R$ has every prescribed moment by summing dyadic
shells, using the all-order reach tail and count moments in deterministic
balls. For each pair in that star the prolate-coordinate bound is
\[
 \int_{F_e\cap\{s_i+s_j\le C R\}}h^{-1}dA
          \le C_{p,d} R^{d+1-p}/r_e.
\]
It follows by coarea in $\tau=(s_i-s_j)/r_e$: with
$\mu=(s_i+s_j)/r_e$ the derivative
$\partial_\tau(s_i^p-s_j^p)$ is at least $c_p r_e^p\mu^{p-1}$
and the volume element is at most $C_dr_e^d\mu^{d-1}d\mu\,d\tau\,d\sigma$.
The estimate bounds the entire pair level, irrespective of its
subdivision by competitors.

Let $D_{\max,R}$ be the largest cluster diameter at sites in $B_R$.
On the successful event its moments to any fixed order $k$ are bounded
by choosing $T$ sufficiently large in terms of $k,d$. For example,
sum over dyadic values of $R$, apply Cauchy--Schwarz using the
$2k$ diameter bound on each deterministic ball from the cluster tail,
and absorb the resulting polynomial in the radius with its all-order
reach tail. The local contributions to $X_L$ are consequently bounded
by a polynomial in the count, $1+R$, and $1+D_{\max,R}$: retain only
$r_e\ge r_0$ in $J_i$, use
$\widetilde\ell_e\le r_e+D_i+D_j$, and use the preceding inverse-mark
bound when $J_i>0$. The power of $1+D_{\max,R}$ in this polynomial
is at most $2s$. The power involving $1/\beta$ acts solely on $1+R$.
H\"older separates these factors, so selecting $T$ before $\beta$ is
legitimate. Jensen over unit cubes proves the asserted bound on
the intensive sum. The same computation gives the required local
moments for the $J_i$-intensities, with physical sites as anchors.

For a cut $S$ set $w(S)=L^{-d}\sum_{i\in S}v_i$ and
$P_D(S)=L^{1-d}\int_{\partial^*(\cup_{i\in S}C_i)}D\,dA$.
H\"older gives
$L^{-d}\sum_{i\in S}J_i\le X_L^{1/s}w(S)^{1-1/s}$.
The mark term is bounded by $Cw(S)^{1-\epsilon}$ by the fixed total
site density and the bound on $\rho$. By \eqref{powers:eq:conc-cut-simple}, on these
events we obtain
\[
 b(S)\le W w(S)^\alpha+C L^{-1}P_D(S),\qquad
 W=C(1+X_L^{1/s}),\qquad
 \alpha=\min(1-\epsilon,1-1/s).
\]
In particular $\alpha$ may be selected arbitrarily close to one.
Also $\sum_{e\sim i}L^{2-d}a_e(\widetilde\ell_e/L)^2\le2b_i$.
The largest modified jump is at most
$2(H+\max_i D_i)/L$. Given any fixed $\zeta>0$ and desired polynomial
exception order, $T$ may be chosen to give $\max_iD_i\le L^\zeta$
with that exception by a union bound over initial unit boxes. The
alternative speed with $D^{2-p}h$ and a fixed mark exponent
$0<\epsilon_0<p/(2d)$ may be used when controlling the centered
inverse form on the exceptional configurations. This form depends
only on the unaltered conductance matrix.

\paragraph{The unweighted bending measure and variational compatibility.}
The unweighted total bending is bounded deterministically by $CV$.
Indeed for any smooth periodic scalar $\chi$,
\[
 \sum_e\int_{F_e}\chi h\,dA
 =\sum_i\int_{C_i}
  \big[p(d+p-2)\chi |x-y_i|^{p-2}
             +\nabla\chi\cdot p|x-y_i|^{p-2}(x-y_i)\big]\,dx .
\]
Truncation at a shrinking ball about a site is legitimate since its
flux is $O(t^{d+p-2})$. Take $\chi=1$, integrate the singularity on
the unit ball of each site and use the volume outside these balls.
Taking a cutoff which is one on a unit cube and zero outside a
fixed enlargement gives a local bound by a constant times one plus
the number of sites in the further unit enlargement: both
$|q|^{p-2}$ and $|q|^{p-1}$ are locally integrable and bounded
for $|q|\ge1$. This proves local uniform integrability for the
face-point bending measure, and the star localization above transfers
it to endpoint anchoring. It also proves for every vertex function $f$
the macroscopic volume-BV estimate
\[
 |D f^{\rm cell}|(D_0)
 \le \bigg[L^{2-d}\sum_e a_e(f_j-f_i)^2\bigg]^{1/2}
      \bigg[L^{-d}\sum_e\int_{F_e}h\,dA\bigg]^{1/2}.
\]

The speed marks above converge locally in the rooted hybrid limits.
For the extra $J_i$ localize the original stars and all associated
clusters to a fixed radius using the bounds already proved. On this
truncation the centroids are continuous in the marked inputs except
for exact ball contacts. Random cross-family positions have zero
probability of such a contact. Deterministic deck mates are outside
the fixed window for large $L$. The mark threshold $\eta$ also has
zero equality probability. Thus local face convergence, with strictly
distinct limiting sites, gives the truncated local convergence
of $J_i$; uniform intensity integrability removes the truncation.
The weight $D^2h$ is handled by the same local face convergence
and the unweighted bending bound. For the original affine weight
$a_e r_e^2$ use the prolate bound multiplied by $r_e^2$, which
is at most $C R^{d+1-p}r_e$ even as $r_e\downarrow0$.
On $r_e\ge t>0$ the same bound gives integrable intensity for
$a_e$ using $1/t$. These are precisely the three weights needed in
the original-coordinate stationary gradient closure and the smooth
recovery sequence. In particular the physical affine tensor uses
the original site differences; only the heat pseudometric requires
the changed coordinates.

Since $B_i\ge v_i>0$ and the speed marks have locally convergent
uniformly integrable intensities, their spatial averages converge to
the constant limiting speed intensity by ergodicity as in
Section~\ref{powers:sec:hybrid-homogenization}. On typical subsequences speed
is uniformly absolutely continuous with respect to node volume at
vanishing volume fractions: for fixed $M$, sum first over
$B_i\le Mv_i$, and then bound the complementary sum by the empirical
intensity of $B_i\mathbf1_{B_i>Mv_i}$. Its limiting upper bound tends
to zero as $M\to\infty$ by positivity of the limiting cell volumes and
speed intensity integrability. Combined with the unweighted BV estimate,
this transfers volume compactness of uniformly bounded positive-time heat
densities to strong compactness in the varying speed spaces. Smooth
samples at original sites agree uniformly with their cell interpolants
when $H/L\to0$; samples at modified sites agree as well when
$\max_iD_i/L\to0$. Thus the speed is compatible with the macroscopic
Mosco and positive-time heat identification.

\setcounter{equation}{0}\setcounter{theorem}{0}
\subsection{Macroscopic weighted perimeter and uniform heat smoothing}\label{proof:powers-s26}
\label{powers:sec:snowflake-macro-iso}
Let $D(x)=\min(1,\mathrm{dist}(x,\{y_i\}))$ in the physical torus.
For a finite-perimeter $U$ put $P_D(U)=\int_{\partial^*U}D\,dS$.
For every $A>0$, except on an event of probability $O_A(L^{-A})$,
simultaneously for all such sets,
\begin{equation}
 \min(|U|,|D_L\setminus U|)\le C P_D(U)^{d/(d-1)}
                   +C_A (\log(2+L))^{C_d} P_D(U) .
 \label{powers:eq:snow-macro-iso}
\end{equation}
The coefficient of the first term is independent of $A,L$. The result
allows arbitrary dependence of the set on both the points and the marks.

The argument below uses only the site-count tails, the enumeration of
connected families of grid faces, and the filling of small cycles modulo two
in contractible rectangles. None of these requires $d\ge4$, and the
exponent bookkeeping is dimension-free. The section therefore applies
for $d=3$ with $\gamma=(d-1)/d=2/3$ and $D_*=(1-\gamma/\alpha)^{-1}$. The exceptional probability $O(L^{-A})$ is fixed first,
before the exponent $B_1$, the bulk exponent $\alpha$ and the good-speed mark
exponent.

\paragraph{One- and two-box comparisons.}
Use the unit-volume-comparable periodic cubical grid of
Section~\ref{powers:sec:concave-resolvent}, including its bounded-aspect
rectangular version. For a box or pair of face-adjacent boxes $Q$,
write $s=\min(|U\cap Q|,|Q\setminus U|)$ and let $K_Q\ge1$ bound the
number of sites within distance one of $Q$. Uniformly for $0<\nu\le1$,
\begin{equation}
 P_{D^\nu}(U;Q)\ge c_d K_Q^{-\nu/(d-1)}s^{(d-1+\nu)/d} .
 \label{powers:eq:snow-macro-local}
\end{equation}
For $s=0$ this is immediate. Otherwise remove balls of radius
$c_d K_Q^{-1/(d-1)}s^{1/d}$ about those sites, choosing $c_d$ small.
Their total area is at most a sufficiently small multiple of
$s^{1-1/d}$ and their volume at most $s/2$. Unweighted relative
isoperimetry applied to the set outside the balls leaves perimeter
at least $c s^{1-1/d}$ away from them. There $D$ is bounded below
by the radius. This proves \eqref{powers:eq:snow-macro-local}; a tiny
perturbation of the chosen radius avoids trace ambiguities.

\paragraph{Uniformity on large grid boundaries.}
Fix a large number $K$, depending only on the dimension, the fixed
torus shape, and the bounded family size. Call a grid face hot if the
one-neighborhood of its two incident boxes contains more than $K$
sites. Connect distinct faces when they have a common $(d-2)$-face.
Uniformly outside the preceding exceptional event, two properties hold:
\begin{enumerate}
 \item Every one- or two-box $K_Q$ is at most $C_A\log(2+L)$.
 \item Any connected family of $k\ge C_A\log(2+L)$ distinct faces has
       fewer than $k/2$ hot members.
\end{enumerate}
The first follows from count tails and a union over $O(V)$ boxes.
For the second, the union of the tested neighborhoods of a fixed
$k$-family has volume at most $C_d k$, and any point is counted in
at most $C_d$ different face neighborhoods. If half are hot, their
union therefore contains at least $Kk/C_d$ sites. Independent groups
contribute bounded counts to this union with total expected count
at most $C_d k$. The exponential Markov inequality gives probability
at most $\exp[-c_d K k+C_d k]$ (one may use any fixed positive
exponential parameter). The number of connected $k$-families is at most
$C_d V C_d^k$, by bounded-degree path exploration. Taking $K$ large,
then summing from $C_A\log(2+L)$ proves the assertion. The argument
allows deck-repeated pairs, any marks and the exceptional insertion
family. No independence of adjacent grid labels is required.

Label the boxes by majority in $U$, breaking ties consistently, and
let $I$ be the union of positive boxes. The total minority error satisfies
\[
 |I\triangle U|\le C_A(\log(2+L))^{1/(d-1)} P_D(U)
\]
by \eqref{powers:eq:snow-macro-local} with $\nu=1$. For every boundary face
of $I$, its two-box rectangle has minority volume at least $c_d>0$,
so the local estimate gives a cost of at least $c_d K_Q^{-1/(d-1)}$.
These two-box relative perimeters sum to at most $C_d P_D(U)$ by
bounded overlap. Consequently the total number of boundary faces is
at most $C_A(\log(2+L))^{1/(d-1)}P_D(U)$, and the number of nonhot
boundary faces is at most $C_d K^{1/(d-1)}P_D(U)$ with a fixed
coefficient. Each connected component of $\partial I$ of size
$\ge C_A\log(2+L)$ has at least half its boundary faces nonhot.
The total size of these large components is therefore at most $C P_D(U)$.

To remove small components use cubical chains with coefficients modulo
two. The boundary of the box chain $I$ is a cycle. Each of its components
in the stated face adjacency is itself a cycle, since all faces incident
to a given $(d-2)$-face belong to the same component. A component of
$n<C_A\log(2+L)$ faces has diameter $O_d(n)$ and, for large $L$, has
a coherent lift contained in a cubical rectangle of side $O_d(n+1)$.
That rectangle has zero $(d-1)$st homology, so the lifted cycle is the
boundary of a box chain supported there, of size at most $C_d(n+1)^d$.
Project it to the torus and flip all these chains in $I$, obtaining a
set $I'$ whose boundary is exactly the large components. Overlap of the
flipped chains only improves the symmetric-difference estimate. We have
\[
 |I'\triangle I|\le C_A (\log(2+L))^{d+1} P_D(U),\qquad
 P(I')\le C P_D(U).
\]
Using the unweighted torus isoperimetric inequality on $I'$ now gives
\eqref{powers:eq:snow-macro-iso}. Bounded values of $L$ can be absorbed by
adjusting constants or omitted in the limit.

\paragraph{Faber--Krahn at the macroscopic scale.}
Write $w=L^{-d}|U|$ and $P=L^{1-d}P_D(U)$. Set $\gamma=(d-1)/d$.
On this event the smaller-volume side satisfies
\[
 w_{\mathrm{small}}\le C P^{1/\gamma}+\delta_1 P,
 \qquad \delta_1=C_A L^{-1}(\log(2+L))^{C_d} .
\]
Use the corrected-coordinate speed in the preceding section; assume
its cut bound $b(S)\le W w(S)^\alpha+CL^{-1}P$, where
$\alpha>\gamma$ can be arbitrarily close to one and the prescribed
finite moments of $W\ge1$ are bounded. This bound includes original
cell volume and the final good-speed mark power $m^{1-\epsilon}$.
When $a=b(S)\le (\sum b_i)/2$, the smaller-volume side has speed at
least $a$, by applying the cut bound to either $S$ or $S^c$. Therefore
\[
 P\ge c\min\{(a/W)^{\gamma/\alpha},\
                 \delta_1^{-1}(a/W)^{1/\alpha},\ La\}.
\]
Fix a probability exponent $A$ sufficient for the separate fallback
estimate below. First choose $B_1$ to guarantee $b_{\min}\ge L^{-B_1}$
with failure probability $O_A(L^{-A})$, by $b_i\ge L^{-d}m_i^{1-\epsilon}$
and the bounded lower mark densities. This $B_1$ can be independent of
any $0<\epsilon<1/2$. Next choose the bulk exponent and good-speed mark
power so that $B_1(1/\alpha-1)<1/8$, and restrict to $W\le L^\zeta$
with $\zeta/\alpha<1/8$, using the required sufficiently high moment.
For every nonempty set the middle term then bounds $c_A L^{1/2}a$
for large $L$. With $D_*=(1-\gamma/\alpha)^{-1}$ this gives
\begin{equation}
 P\ge c\min\{W^{-\gamma/\alpha}a^{1-1/D_*},\ L^{1/2}a\}.
 \label{powers:eq:snow-macro-final-profile}
\end{equation}
Cauchy--Schwarz for the coarea of $f^2$ uses $P_D$ and the speed's
$D^2 h$ term. Thus the Faber--Krahn, heat smoothing, and spectral gap
proofs of Section~\ref{powers:sec:powerheat} apply with a polynomial burn-in
scale (one may take the cut parameter $C L^{-1/2}$). The heat upper
bound retains $C W^{C}(1+t^{-D_*/2})$, with uniform moments of every
fixed power actually used. Intrinsic distances use the corrected
coordinate affine speed; enlarge the polynomial burn-in scale to
dominate the corrected maximum jump if necessary. The Davies bisection,
all-pair positive-time compactness, and independent-tag estimates then
apply with no new logarithmic prefactor in the macroscopic heat kernel.
The volume-to-speed comparison for differences with smooth samples uses
$P_D\le P$ for ordinary BV; their BV bound follows from the integrated
unweighted $h$ divergence and the energy, as in the speed argument.

\paragraph{A fallback gap without inverse minimum marks.}
The centered Green form is independent of the auxiliary speed. On all
configurations use the alternative speed consisting of scaled cell
volume, $L^{-d}m_i^{1-\eta_0}$ with $\eta_0=p/(4d)$, and half the
incident scaled $D^{2\nu}h$ integrals, where $\nu=1-p/2<1$. Now
$D^{2\nu}|Dg_i|$, $|\nabla D^{2\nu}||g_i|$, and $D^{\nu}|g_i|$
are bounded because $2\nu+p-2=0$ and $\nu+p-1\ge0$.
The same divergence therefore gives a cut bound
\[
 b'(S)\le C(1+\rho)^C w(S)^{1-\eta_0}+C L^{-1}P_0(S),\qquad
 P_0=L^{1-d}P_{D^\nu} .
\]
No joining-radius event is needed. With $K_Q\le C V$ for all
boxes, \eqref{powers:eq:snow-macro-local} yields globally
\[
 P_0\ge c(1+L)^{-C}
       \min(w,w^c)^{\beta_0},\qquad \beta_0=1-p/(2d)<1-\eta_0.
\]
In detail, if the smaller physical volume is less than a fixed
constant below half the minimum box volume, every box has that side as
minority. Summing $s_Q^{\beta_0}$ then bounds the total small volume
to the power $\beta_0$ from below. Otherwise the previous majority-grid
proof with the deterministic bound $K_Q\le C V$ and all faces counted
as controlled gives a polynomial-in-$L$ lower bound on the physical
weighted perimeter (at least one differing face or a fixed positive
amount of total minority volume). The claimed normalized estimate then
follows because $w,w^c$ are uniformly bounded on the fixed torus.
Apply both cut inequalities to the smaller-volume side for any set of
speed $a\le(\sum b'_i)/2$. The total alternative speed is at most
$C(1+\rho)^C$. Since $\beta_0/(1-\eta_0)<1$, the resulting Cheeger
ratio satisfies $P_0/a\ge c(1+L+\rho)^{-C}$ even for arbitrarily
small positive $a$. The weighted coarea and median proof give a
spectral gap at least $c(1+L+\rho)^{-C}$, with no dependence on the
smallest mark. Each tag speed is at least $L^{-d}m_i^{1-\eta_0}$,
so the centered raw Green form times $\rho^{-1}$ has a polynomial
$L^{1+\epsilon_0}(\mathbb P)$ norm for some $\epsilon_0>0$ by the
same negative-mark and total-density estimates as at $p>1$. This
fixes the exceptional probability order before $B_1,\alpha$ and
all good-speed choices and completes the rare-event estimate.

\paragraph{Completion of the metric-cost cases.}
In every $d\ge4$, the potential increment arguments give all fixed local reach moments for each $0<p\le1$. The local recovery, graph convergence and two-pole estimates of the respective sections apply uniformly over the double-cover replacement ensembles. The mass Hessian, centering, and the weights $1$ and $2$ of the two insertion laws are unchanged for these costs. Inserting the heat limits into \eqref{powers:eq:power-tel} and summing over the dyadic covers by \cref{prop:tra-transfer} proves \eqref{powers:eq:power-main} in the remaining stated range.\hfill$\square$

\endgroup

% End proofs/power_endpoints

\clearpage
\markright{References}

\end{document}